\documentclass[11pt]{article}
\usepackage[a4paper,left=19.5mm,right=19.5mm,top=21.5mm,bottom=20.5mm,headheight=16pt,headsep=11pt,footskip=25pt]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\input{t1lmr.fd}\DeclareFontShape{T1}{lmr}{bx}{sc}{<->ssub*cmr/bx/sc}{}
\usepackage{textcomp}
\usepackage[french,english]{babel}
\usepackage[leqno]{amsmath}\usepackage{amssymb,mathtools,bm,mathrsfs}
\usepackage{array,booktabs,tabularx,longtable,graphicx,needspace,enumitem}
\usepackage[protrusion=true,expansion=false]{microtype}
\microtypesetup{letterspace=150}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,intersections,patterns,decorations.markings,positioning,bending,angles,quotes}
\graphicspath{{fig/}}
\usepackage[unicode,colorlinks=true,bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=0,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage,lastpage]{zref}
\input{glyphtounicode}\pdfgentounicode=1
\newcommand{\BookTag}{HP}
\newcommand{\BookShort}{Poincaré}
\newcommand{\CodeO}{FRANÇAIS}
\newcommand{\NameO}{French}
\newcommand{\HeadO}{{Table}{Glossaire}{Errata}}
\usepackage{bookmark}
\usepackage{etoolbox}
\definecolor{Ink}{HTML}{182D3E}
\definecolor{Sea}{HTML}{185966}
\definecolor{Ochre}{HTML}{88471F}
\definecolor{Hairline}{HTML}{A8BCC0}
\hypersetup{pdflinkmargin=0pt,pdfdisplaydoctitle=true,pdfstartview=FitH,linkcolor=Sea,urlcolor=Sea}
\pdftrailerid{}
\makeatletter
\newcommand{\AtKey}[1]{\Hy@raisedlink{\hypertarget{#1}{}}\zref@labelbyprops{#1}{abspage}}
\newcommand{\PageFor}[1]{\zref@extractdefault{#1}{abspage}{--}}
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Drop}[3]{\AtKey{#1}\bookmark[dest=\BookTag-#1,level=#2]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .48pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[97]{#1}}}
\newcommand{\Banner}[2]{\par\noindent\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\noindent #2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\Subhead}[1]{\par\addvspace{12pt}\Needspace{5\baselineskip}\noindent{\large\bfseries\color{Ink}#1\strut}\par\nobreak\vskip 1pt}
\newmarks\UnitMarks
\newcommand{\Here}{o}\newcommand{\Other}{e}
\newcommand{\HeadWords}[3]{\def\HW@c{#1}\def\HW@g{#2}\def\HW@m{#3}}
\HeadWords{Contents}{Glossary}{Misprints}
\newcommand{\EnterLanguage}[3]{\ifnum\pdfstrcmp{#1}{o}=0 \expandafter\HeadWords\HeadO\fi\renewcommand{\Here}{#1}\renewcommand{\Other}{#2}\selectlanguage{#3}\setcounter{footnote}{0}\setcounter{equation}{0}}
\newcommand{\UnitName}[4]{\@namedef{U@#1@#2}{#3}\@namedef{B@#1@#2}{#4}}% language, unit, words of the header, words of the bookmark
\newcommand{\Lang@one}[2]{\ifnum\pdfstrcmp{#1}{\Here}=0 {\bfseries #2}\else\Go{#1-\Current}{#2}\fi}
\newcommand{\HeadLinks}{\Go{list-1}{\HW@c}\quad\Go{glossary}{\HW@g}\quad\Go{misprints}{\HW@m}}
\newcommand{\ReadHeader}{\begingroup\normalfont\sffamily\footnotesize\color{Ink}\edef\Current{\firstmarks\UnitMarks}%
 \vbox{\hbox to\textwidth{\Go{cover}{\bfseries\BookShort}\quad\ifx\Current\@empty\else\@nameuse{U@\Here @\Current}\fi
 \hfil\HeadLinks\ifx\Current\@empty\else\qquad\Lang@one{o}{\CodeO}\hskip.6em\Lang@one{e}{ENGLISH}\fi}\kern4pt\Rule}\endgroup}
\newcommand{\GuideHeader}{\vbox{\hbox to\textwidth{\normalfont\sffamily\footnotesize\color{Ink}\Go{cover}{\bfseries\BookShort}\quad Editorial appendix\hfil\HeadLinks\quad\Go{edition}{Text and credits}}\kern4pt\Rule}}
\def\ps@reading{\def\@oddhead{\ReadHeader}\let\@evenhead\@oddhead\def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\def\ps@guide{\def\@oddhead{\GuideHeader}\let\@evenhead\@oddhead\def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\newif\ifJoined \newcommand{\Joined}{\global\Joinedtrue}
\newenvironment{headc}{\@endparpenalty\@M\center}{\endcenter}
\newenvironment{headu}{\@beginparpenalty\@M\@endparpenalty\@M\center}{\endcenter}% a heading under a heading
\newenvironment{quoteu}{\@beginparpenalty\@M\quote}{\endquote}% an indented block under a heading
\newcommand{\Vanish}[1]{\par\begingroup\setbox\z@\vbox{\vskip 9pt\hbox to\hsize{\hfil#1\hfil}\vskip 9pt}\dimen@\dimexpr\ht\z@+\dp\z@+.1pt\relax\cleaders\box\z@\vskip\dimen@\endgroup}
\newcommand{\ChapHead}[2]{\begin{headc}{\Large #1}\par\vskip 8pt{\large #2\par}\vskip 9pt\rule{18mm}{.4pt}\end{headc}}
\newcommand{\Stmt}{\par\addvspace{6pt plus 2pt minus 1pt}}% before and after a theorem, before a remark

\newcommand{\Unit}[1]{\par\addvspace{20pt plus 5pt minus 4pt}\if@nobreak\else\ifJoined\else\Needspace{11\baselineskip}\fi\fi\global\Joinedfalse\marks\UnitMarks{#1}\Drop{\Here-#1}{1}{\@nameuse{B@\Here @#1}}\nobreak}
\newcommand{\Sect}[1]{\par\addvspace{12pt plus 4pt minus 3pt}\if@nobreak\else\Needspace{8\baselineskip}\fi\Drop{\Here-#1}{2}{\@nameuse{B@\Here @#1}}\nobreak}
\newcommand{\PlacePrint}[4]{\csgappto{PrintSide@#3}{\put(192mm,\dimexpr#4sp-\paperheight\relax){\makebox[15mm][l]{\normalfont\sffamily\footnotesize\Go{#1-f-#2}{\FolioName{#2}}}}}}
\AddToHook{shipout/foreground}{\csname PrintSide@\number\c@page\endcsname}
\newcommand{\FolioHere}[1]{\AtKey{\Here-f-#1}\pdfsavepos\begingroup\edef\X{\endgroup\noexpand\write\noexpand\@auxout{\string\PlacePrint{\Other}{#1}{\noexpand\number\noexpand\c@page}{\noexpand\number\noexpand\pdflastypos}}}\X}
\newcommand{\Folio}[1]{\ifvmode\AddToHookNext{para/begin}{\FolioHere{#1}}\else\FolioHere{#1}\fi}% between two paragraphs the mark waits for the first line of the next one
\def\@makefnmark{\hbox{\kern.06em\@textsuperscript{\normalfont\sffamily\color{Sea}(\@thefnmark)}}}
\long\def\@makefntext#1{\parindent1em\noindent\hspace*{1em}\@makefnmark\enspace#1}
\newcommand{\Sic}[1]{\hyperlink{sic-#1}{\textcolor{Ochre}{\raisebox{.72ex}{\scalebox{.62}{$\circ$}}}}}
\newcommand{\Slp}[1]{\hyperlink{slip-#1}{\textcolor{Ochre}{\raisebox{.62ex}{\scalebox{.62}{$\bullet$}}}}}

\newlength{\PageCol}
\newcommand{\THead}{\noindent\hbox to\linewidth{\sffamily\footnotesize\bfseries\color{Ink}\hfil\makebox[\PageCol][r]{\NameO}\makebox[\PageCol][r]{English}}\par\vskip 6pt\Rule}
\newcommand{\CPages}[1]{\hfil\makebox[\PageCol][r]{\sffamily\small\Go{o-#1}{\PageFor{o-#1}}}\makebox[\PageCol][r]{\sffamily\small\Go{e-#1}{\PageFor{e-#1}}}}
\newcommand{\CRow}[4]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}\vskip 1.2pt\noindent\hbox to\linewidth{\makebox[13mm][l]{\sffamily\footnotesize\color{Ink}\strut#2}%
\parbox[t]{61mm}{\raggedright\small\Go{o-#1}{\strut#3\strut}}\hspace{4mm}\parbox[t]{61mm}{\raggedright\small\itshape\Go{e-#1}{\strut#4\strut}}\CPages{#1}}\vskip 1.2pt\Rule\end{minipage}\par}
\newcommand{\PHead}[1]{\par\addvspace{13pt}\Needspace{8\baselineskip}\noindent\Series{#1}\par\nobreak\vskip 4pt\Rule\nobreak}
\newcommand{\ContentsFoot}{\par\nobreak\nointerlineskip\vbox to\z@{\vskip 12pt\noindent\hbox to\linewidth{\sffamily\small\strut\Go{cover}{Title}\hfill\Go{glossary}{Glossary}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Text and credits}}\vss}\par}% takes no room, so that it never goes to a page of its own
\newcommand{\TermHeading}{\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.045\linewidth][l]{No.}\makebox[.375\linewidth][l]{Term of the original}English\hfill\makebox[.082\linewidth][r]{\NameO}\makebox[.091\linewidth][r]{English}}\par\smallskip\Rule}
\newcommand{\TermRow}[5]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}\vspace*{4pt}\noindent\AtKey{g-#1}\makebox[.045\linewidth][l]{\strut\sffamily\footnotesize\color{Ochre}#1}\parbox[t]{.36\linewidth}{\raggedright\Go{o-#4}{\bfseries\boldmath\strut#2\strut}}\hspace{.015\linewidth}\parbox[t]{.39\linewidth}{\raggedright\Go{e-#4}{\itshape\strut#3\strut}}\hfill\makebox[.082\linewidth][r]{\sffamily\Go{o-#4}{\PageFor{o-#4}}}\makebox[.091\linewidth][r]{\sffamily\Go{e-#4}{\PageFor{e-#4}}}\par
\ifnum\pdfstrcmp{\detokenize{#5}}{}=0 \else\vskip 1pt\begingroup\raggedright\leftskip=.045\linewidth\small\color{Ink}\noindent\strut #5\strut\par\endgroup\fi\vskip 4pt\Rule\end{minipage}\par\penalty0}
\newcommand{\MisHeading}{\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.11\linewidth][l]{Page}\makebox[.30\linewidth][l]{Print}\makebox[.29\linewidth][l]{Read}\hfill\makebox[.28\linewidth][l]{Note}}\par\smallskip\Rule}
\newcommand{\Mis}[6]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}\vskip 2.8pt\small\AtKey{sic-#1}\parbox[t]{.10\linewidth}{\raggedright\sffamily\footnotesize\strut\Go{o-#2}{#3}\strut}\hspace{.01\linewidth}\parbox[t]{.29\linewidth}{\raggedright\strut #4\strut}\hspace{.01\linewidth}\parbox[t]{.28\linewidth}{\raggedright\strut #5\strut}\hfill\parbox[t]{.28\linewidth}{\raggedright\footnotesize\strut #6\strut}\vskip 2.8pt\Rule\end{minipage}\par\penalty0}
\newcommand{\Rem}[5]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}\vskip 2.8pt\small\AtKey{slip-#1}\parbox[t]{.10\linewidth}{\raggedright\sffamily\footnotesize\strut\Go{e-#2}{#3}\strut}\hspace{.01\linewidth}\ifnum\pdfstrcmp{\detokenize{#4}}{}=0 \parbox[t]{.88\linewidth}{\raggedright\strut #5\strut}\hfil\else\parbox[t]{.31\linewidth}{\raggedright\strut #4\strut}\hfill\parbox[t]{.56\linewidth}{\raggedright\strut #5\strut}\fi\vskip 2.8pt\Rule\end{minipage}\par\penalty0}
\newcommand{\GRef}[2]{\par\addvspace{5pt}\noindent\AtKey{ref-#1}\hangindent=9mm\hangafter=1\makebox[9mm][l]{\sffamily\small\bfseries\color{Ochre}[#1]}{\small\raggedright #2\par}}

\newcommand{\KSym}[3]{\par\addvspace{8pt}\noindent\begin{minipage}{\linewidth}\raggedright
 \noindent{\color{Ink}\large #2}\hfill{\sffamily\small p.~\FolioName{#1}\quad\Go{o-f-#1}{\NameO}\quad\Go{e-f-#1}{English}}\par\smallskip\leavevmode\strut #3\strut\par\vskip 3.6pt\Rule\end{minipage}\par}
\newcommand{\ReadingChoice}[3]{\par\vskip 6pt\noindent\Go{#1}{\hbox to\linewidth{\vbox{\hbox{\fontsize{18}{22}\selectfont #2}\kern 4pt\hbox{\large\color{Ink}#3}}\hfil\raisebox{10pt}{\large\sffamily PDF p.~\PageFor{#1}\enspace{\Large\(\longrightarrow\)}}}}\par\vskip 6pt\Rule}
\newcommand{\Place}[2]{\Go{#1}{#2}\par\smallskip}
\newcommand{\Coord}[1]{\vskip 3mm\Rule\vskip 3mm\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\par\vskip 1.2mm\noindent{\sffamily\scriptsize\color{Ink}\raggedright #1\par}}
\makeatother
\AtBeginDocument{\allowdisplaybreaks[1]\lineskiplimit=.6pt\lineskip=2.5pt\abovedisplayskip=7pt plus 3pt minus 4pt\belowdisplayskip=7pt plus 3pt minus 4pt\abovedisplayshortskip=3pt plus 3pt\belowdisplayshortskip=5pt plus 3pt minus 2pt}
\hypersetup{pdftitle={Henri Poincaré, Œuvres, volume I (1928), edited by Paul Appell with Jules Drach. French text with an AI translation into English},pdfsubject={The whole volume: Poincaré's papers on differential equations, his thesis, the memoirs on curves defined by differential equations and on irregular integrals, in French and in English. Generated under the coordination of Floris Alderliefste.},pdfauthor={Henri Poincaré}}
\newcommand{\ornament}{\Vanish{\rule{2.5em}{0.4pt}\,\raisebox{0.1ex}{\tiny$\bullet\bullet\bullet$}\,\rule{2.5em}{0.4pt}}}
\newcommand{\shortline}{\Vanish{\rule{3.5em}{0.4pt}}}
\expandafter\def\csname FW@1\endcsname{0.255}
\expandafter\def\csname FW@2\endcsname{0.443}
\expandafter\def\csname FW@3\endcsname{0.280}
\expandafter\def\csname FW@4\endcsname{0.400}
\expandafter\def\csname FW@5\endcsname{0.451}
\expandafter\def\csname FW@6\endcsname{0.423}
\expandafter\def\csname FW@7\endcsname{0.379}
\expandafter\def\csname FW@8\endcsname{0.495}
\expandafter\def\csname FW@9\endcsname{0.491}
\expandafter\def\csname FW@10\endcsname{0.338}
\expandafter\def\csname FW@11\endcsname{0.274}
\expandafter\def\csname FW@12\endcsname{0.380}
\expandafter\def\csname FW@13\endcsname{0.275}
\expandafter\def\csname FW@14\endcsname{0.419}
\expandafter\def\csname FW@15\endcsname{0.286}
\expandafter\def\csname FW@16\endcsname{0.400}
\expandafter\def\csname FW@17\endcsname{0.337}
\expandafter\def\csname FW@18\endcsname{0.385}
\expandafter\def\csname FW@19\endcsname{0.552}
\expandafter\def\csname FW@20\endcsname{0.450}
\expandafter\def\csname FW@21\endcsname{0.341}
\expandafter\def\csname FW@22\endcsname{0.476}
\expandafter\def\csname FW@23\endcsname{0.392}
\expandafter\def\csname FW@24\endcsname{0.494}
\expandafter\def\csname FW@25\endcsname{0.507}
\expandafter\def\csname FW@26\endcsname{0.432}
\expandafter\def\csname FW@27\endcsname{0.576}
\expandafter\def\csname FW@28\endcsname{0.637}
\expandafter\def\csname FW@29\endcsname{0.390}
\expandafter\def\csname FW@30\endcsname{0.222}
\expandafter\def\csname FW@31\endcsname{0.310}
\expandafter\def\csname FW@32\endcsname{0.306}

\newcommand{\FigIn}[1]{\includegraphics[width=\csname FW@#1\endcsname\textwidth]{fig#1.png}}
\newcommand{\Fig}[1]{\begin{center}{\small Fig.~#1.}\par\nobreak\vskip 3pt\FigIn{#1}\end{center}}
\newcommand{\FigPair}[2]{\begin{center}\begin{tabular}{@{}c@{\hspace{14mm}}c@{}}{\small Fig.~#1.}&{\small Fig.~#2.}\\[3pt]\FigIn{#1}&\FigIn{#2}\end{tabular}\end{center}}
\newcommand{\publisheremblem}{\begin{center}{\scriptsize\scshape alendo et promovendo}\end{center}}

\UnitName{o}{tit}{Titres}{Titres}
\UnitName{o}{pref}{Préface de Paul Appell}{Préface de Paul Appell}
\UnitName{o}{part}{Première section. Analyse pure}{Première section. Analyse pure}
\UnitName{o}{analysis}{Analyse des travaux}{Analyse des travaux}
\UnitName{o}{an1}{Analyse, I. Généralités}{Analyse, I. Généralités}
\UnitName{o}{an2}{Analyse, II. Fonctions fuchsiennes}{Analyse, II. Fonctions fuchsiennes}
\UnitName{o}{an3}{Analyse, III. Équations non linéaires}{Analyse, III. Équations non linéaires}
\UnitName{o}{an4}{Analyse, IV. Fonctions algébriques et abéliennes}{Analyse, IV. Fonctions algébriques et abéliennes}
\UnitName{o}{an5}{Analyse, V. Courbes}{Analyse, V. Courbes}
\UnitName{o}{anb}{Bibliographie}{Bibliographie}
\UnitName{o}{early}{Note de 1878}{Note de 1878}
\UnitName{o}{thesis}{Thèse. Introduction}{Thèse. Introduction}
\UnitName{o}{th1}{Thèse. Lemmes préliminaires}{Thèse. Lemmes préliminaires}
\UnitName{o}{th2}{Thèse. Première partie}{Thèse. Première partie}
\UnitName{o}{th3}{Thèse. Deuxième partie}{Thèse. Deuxième partie}
\UnitName{o}{cr80}{Courbes. Note de 1880}{Courbes. Note de 1880}
\UnitName{o}{memoire}{Mémoire sur les courbes}{Mémoire sur les courbes}
\UnitName{o}{ch1}{I. Définitions et généralités}{I. Définitions et généralités}
\UnitName{o}{ch2}{II. Voisinage d’un point}{II. Voisinage d’un point}
\UnitName{o}{ch3}{III. Distribution des points singuliers}{III. Distribution des points singuliers}
\UnitName{o}{ch4}{IV. Théorie des contacts}{IV. Théorie des contacts}
\UnitName{o}{ch5}{V. Théorie des conséquents}{V. Théorie des conséquents}
\UnitName{o}{ch6}{VI. Théorie des cycles limites}{VI. Théorie des cycles limites}
\UnitName{o}{ch7}{VII. Exemples de discussions complètes}{VII. Exemples de discussions complètes}
\UnitName{o}{ch8}{VIII. Recherche des cycles sans contact}{VIII. Recherche des cycles sans contact}
\UnitName{o}{ch9}{IX. Exemples de discussions incomplètes}{IX. Exemples de discussions incomplètes}
\UnitName{o}{cr81}{Courbes. Note de 1881}{Courbes. Note de 1881}
\UnitName{o}{cr84}{Courbes. Note de 1884}{Courbes. Note de 1884}
\UnitName{o}{curves3}{Courbes, chapitres X–XIV}{Courbes, chapitres X–XIV}
\UnitName{o}{ch10}{X. Stabilité et instabilité}{X. Stabilité et instabilité}
\UnitName{o}{ch11}{XI. Théorie des centres}{XI. Théorie des centres}
\UnitName{o}{ch12}{XII. Équations de degré supérieur}{XII. Équations de degré supérieur}
\UnitName{o}{ch13}{XIII. Distribution des points singuliers}{XIII. Distribution des points singuliers}
\UnitName{o}{ch14}{XIV. Généralisation des deux premières parties}{XIV. Généralisation des deux premières parties}
\UnitName{o}{xv}{XV. Étude particulière du tore}{XV. Étude particulière du tore}
\UnitName{o}{sing}{Points singuliers}{Points singuliers}
\UnitName{o}{byseries}{Intégration par les séries}{Intégration par les séries}
\UnitName{o}{trig}{Séries trigonométriques}{Séries trigonométriques}
\UnitName{o}{curves4}{Courbes, chapitres XVI–XIX}{Courbes, chapitres XVI–XIX}
\UnitName{o}{ch16}{XVI. Équations du second ordre}{XVI. Équations du second ordre}
\UnitName{o}{xvii}{XVII. Intégration par les séries}{XVII. Intégration par les séries}
\UnitName{o}{xviii}{XVIII. Distribution des points singuliers}{XVIII. Distribution des points singuliers}
\UnitName{o}{xix}{XIX. Étude des courbes fermées}{XIX. Étude des courbes fermées}
\UnitName{o}{poly}{Séries de polynomes}{Séries de polynomes}
\UnitName{o}{linear}{Équations linéaires}{Équations linéaires}
\UnitName{o}{lin1}{Équations linéaires, I. Intégrales irrégulières}{Équations linéaires, I. Intégrales irrégulières}
\UnitName{o}{finite}{Équations linéaires, II. Différences finies}{Équations linéaires, II. Différences finies}
\UnitName{o}{lin3}{Équations linéaires, III. Laplace}{Équations linéaires, III. Laplace}
\UnitName{o}{lin4}{Équations linéaires, IV. Intégrales irrégulières}{Équations linéaires, IV. Intégrales irrégulières}
\UnitName{o}{lin5}{Équations linéaires, V. Groupe}{Équations linéaires, V. Groupe}
\UnitName{o}{lin6}{Équations linéaires, VI. Généralisation}{Équations linéaires, VI. Généralisation}
\UnitName{o}{lin7}{Équations linéaires, VII. Séries de polynomes}{Équations linéaires, VII. Séries de polynomes}
\UnitName{o}{lin8}{Équations linéaires, VIII. Résumé}{Équations linéaires, VIII. Résumé}
\UnitName{o}{irreg}{Intégrales irrégulières}{Intégrales irrégulières}
\UnitName{o}{irr1}{Intégrales irrégulières, I. Séries asymptotiques}{Intégrales irrégulières, I. Séries asymptotiques}
\UnitName{o}{irr2}{Intégrales irrégulières, II. Séries normales}{Intégrales irrégulières, II. Séries normales}
\UnitName{o}{irr3}{Intégrales irrégulières, III. Premier ordre}{Intégrales irrégulières, III. Premier ordre}
\UnitName{o}{irr4}{Intégrales irrégulières, IV. Intégrales normales}{Intégrales irrégulières, IV. Intégrales normales}
\UnitName{o}{irr5}{Intégrales irrégulières, V. Second ordre}{Intégrales irrégulières, V. Second ordre}
\UnitName{o}{irr6}{Intégrales irrégulières, VI. Généralisation}{Intégrales irrégulières, VI. Généralisation}
\UnitName{o}{thome}{Réponse à M. Thomé}{Réponse à M. Thomé}
\UnitName{o}{extract}{Extrait d’un mémoire inédit}{Extrait d’un mémoire inédit}
\UnitName{o}{drach}{Notes et errata de Jules Drach}{Notes et errata de Jules Drach}
\UnitName{o}{contents}{Table des matières du tome I}{Table des matières du tome I}
\UnitName{e}{tit}{Title pages}{Title pages}
\UnitName{e}{pref}{Preface by Paul Appell}{Preface by Paul Appell}
\UnitName{e}{part}{First section. Pure analysis}{First section. Pure analysis}
\UnitName{e}{analysis}{Analysis of his work}{Analysis of his work}
\UnitName{e}{an1}{Analysis, I. Generalities}{Analysis, I. Generalities}
\UnitName{e}{an2}{Analysis, II. Fuchsian functions}{Analysis, II. Fuchsian functions}
\UnitName{e}{an3}{Analysis, III. Nonlinear equations}{Analysis, III. Nonlinear equations}
\UnitName{e}{an4}{Analysis, IV. Algebraic and Abelian functions}{Analysis, IV. Algebraic and Abelian functions}
\UnitName{e}{an5}{Analysis, V. Curves}{Analysis, V. Curves}
\UnitName{e}{anb}{Bibliography}{Bibliography}
\UnitName{e}{early}{Note of 1878}{Note of 1878}
\UnitName{e}{thesis}{Thesis. Introduction}{Thesis. Introduction}
\UnitName{e}{th1}{Thesis. Preliminary lemmas}{Thesis. Preliminary lemmas}
\UnitName{e}{th2}{Thesis. First part}{Thesis. First part}
\UnitName{e}{th3}{Thesis. Second part}{Thesis. Second part}
\UnitName{e}{cr80}{Curves. Note of 1880}{Curves. Note of 1880}
\UnitName{e}{memoire}{Memoir on curves}{Memoir on curves}
\UnitName{e}{ch1}{I. Definitions and generalities}{I. Definitions and generalities}
\UnitName{e}{ch2}{II. Neighborhood of a point}{II. Neighborhood of a point}
\UnitName{e}{ch3}{III. Distribution of singular points}{III. Distribution of singular points}
\UnitName{e}{ch4}{IV. Theory of contacts}{IV. Theory of contacts}
\UnitName{e}{ch5}{V. Theory of consequents}{V. Theory of consequents}
\UnitName{e}{ch6}{VI. Theory of limit cycles}{VI. Theory of limit cycles}
\UnitName{e}{ch7}{VII. Examples of complete discussions}{VII. Examples of complete discussions}
\UnitName{e}{ch8}{VIII. Finding cycles without contact}{VIII. Finding cycles without contact}
\UnitName{e}{ch9}{IX. Examples of incomplete discussions}{IX. Examples of incomplete discussions}
\UnitName{e}{cr81}{Curves. Note of 1881}{Curves. Note of 1881}
\UnitName{e}{cr84}{Curves. Note of 1884}{Curves. Note of 1884}
\UnitName{e}{curves3}{Curves, chapters X–XIV}{Curves, chapters X–XIV}
\UnitName{e}{ch10}{X. Stability and instability}{X. Stability and instability}
\UnitName{e}{ch11}{XI. Theory of centers}{XI. Theory of centers}
\UnitName{e}{ch12}{XII. Equations of higher degree}{XII. Equations of higher degree}
\UnitName{e}{ch13}{XIII. Distribution of singular points}{XIII. Distribution of singular points}
\UnitName{e}{ch14}{XIV. Generalization of the first two parts}{XIV. Generalization of the first two parts}
\UnitName{e}{xv}{XV. The particular case of the torus}{XV. The particular case of the torus}
\UnitName{e}{sing}{Singular points}{Singular points}
\UnitName{e}{byseries}{Integration by series}{Integration by series}
\UnitName{e}{trig}{Trigonometric series}{Trigonometric series}
\UnitName{e}{curves4}{Curves, chapters XVI–XIX}{Curves, chapters XVI–XIX}
\UnitName{e}{ch16}{XVI. Second-order equations}{XVI. Second-order equations}
\UnitName{e}{xvii}{XVII. Integration by series}{XVII. Integration by series}
\UnitName{e}{xviii}{XVIII. Distribution of singular points}{XVIII. Distribution of singular points}
\UnitName{e}{xix}{XIX. Study of closed curves}{XIX. Study of closed curves}
\UnitName{e}{poly}{Series of polynomials}{Series of polynomials}
\UnitName{e}{linear}{Linear equations}{Linear equations}
\UnitName{e}{lin1}{Linear equations, I. Irregular integrals}{Linear equations, I. Irregular integrals}
\UnitName{e}{finite}{Linear equations, II. Finite differences}{Linear equations, II. Finite differences}
\UnitName{e}{lin3}{Linear equations, III. Laplace}{Linear equations, III. Laplace}
\UnitName{e}{lin4}{Linear equations, IV. Irregular integrals}{Linear equations, IV. Irregular integrals}
\UnitName{e}{lin5}{Linear equations, V. The group}{Linear equations, V. The group}
\UnitName{e}{lin6}{Linear equations, VI. Generalization}{Linear equations, VI. Generalization}
\UnitName{e}{lin7}{Linear equations, VII. Series of polynomials}{Linear equations, VII. Series of polynomials}
\UnitName{e}{lin8}{Linear equations, VIII. Summary}{Linear equations, VIII. Summary}
\UnitName{e}{irreg}{Irregular integrals}{Irregular integrals}
\UnitName{e}{irr1}{Irregular integrals, I. Asymptotic series}{Irregular integrals, I. Asymptotic series}
\UnitName{e}{irr2}{Irregular integrals, II. Normal series}{Irregular integrals, II. Normal series}
\UnitName{e}{irr3}{Irregular integrals, III. First order}{Irregular integrals, III. First order}
\UnitName{e}{irr4}{Irregular integrals, IV. Normal integrals}{Irregular integrals, IV. Normal integrals}
\UnitName{e}{irr5}{Irregular integrals, V. Second order}{Irregular integrals, V. Second order}
\UnitName{e}{irr6}{Irregular integrals, VI. Generalization}{Irregular integrals, VI. Generalization}
\UnitName{e}{thome}{Reply to Mr. Thomé}{Reply to Mr. Thomé}
\UnitName{e}{extract}{Excerpt from an unpublished memoir}{Excerpt from an unpublished memoir}
\UnitName{e}{drach}{Notes and errata by Jules Drach}{Notes and errata by Jules Drach}
\UnitName{e}{contents}{Contents of Volume I}{Contents of Volume I}
\expandafter\def\csname FN@U901\endcsname{}
\expandafter\def\csname FN@U903\endcsname{}
\expandafter\def\csname FN@U904\endcsname{}
\expandafter\def\csname FN@U1130\endcsname{}
\newcommand{\FolioName}[1]{\ifcsname FN@#1\endcsname\else#1\fi}

\begin{document}

\Drop{cover}{0}{Poincaré, Œuvres I}
\noindent\Series{READING EDITION, FRENCH AND ENGLISH}\hfill{\sffamily\small\color{Sea}1928}\par
\vspace*{6mm}
\noindent{\LARGE\color{Ink}Henri Poincaré}\par
\vskip 4mm
\noindent{\fontsize{25}{30}\selectfont\color{Ink}\raggedright Œuvres, tome I\par}
\vskip 1.5mm
\noindent{\Large\itshape\color{Ink}Works, Volume I: Differential Equations\par}
\vskip 3mm
\noindent{\large\color{Ink}Edited by Paul Appell with Jules Drach\par}
\vskip 4mm\Rule\vskip 4mm
\noindent\begin{minipage}[c]{.62\linewidth}\raggedright
{\large Few differential equations can be solved by known functions. Poincaré therefore asked what the curves they define look like: which of them are closed, which end in a singular point, which wind toward a limit cycle. His memoir on this question, nineteen chapters in four parts, is the main work of the volume. Around it stand his first paper and his thesis, the study of linear equations in which he defines asymptotic series, and a memoir of 1880 that he left unpublished. The volume opens with his own account of this work.\par}
\end{minipage}\hfill\begin{minipage}[c]{.34\linewidth}\raggedleft\Go{e-f-72}{\includegraphics[width=.94\linewidth]{fig28.png}}\end{minipage}\par
\vskip 4mm
\noindent\Series{READ THE TEXT}\par\vskip 5pt\Rule
\ReadingChoice{o-tit}{French text, AI-transcribed}{After the printing of 1928}
\ReadingChoice{e-tit}{English translation}{AI translation of the whole volume}
\vskip 4mm
\noindent\begin{minipage}[t]{.55\linewidth}
\Series{IN ENGLISH}\par\vskip 6pt
\large\raggedright
\Place{list-1}{Contents: papers and chapters}
\Place{e-analysis}{Poincaré on his own work}
\Place{e-an5}{The curves, in his own summary}
\Place{e-ch3}{The index and the singular points (III)}
\Place{e-ch6}{Limit cycles (VI)}
\Place{e-ch10}{Stability and instability (X)}
\Place{e-xv}{The torus (XV)}
\Place{e-irr1}{Asymptotic series}
\Place{e-extract}{The unpublished memoir}
\end{minipage}\hfill
\begin{minipage}[t]{.43\linewidth}
\Series{EDITORIAL APPENDIX}\par\vskip 6pt
\large\raggedright
\Place{glossary}{Glossary}
\Place{symbols}{Notation}
\Place{misprints}{Misprints and remarks}
\Place{edition}{Text, sources and credits}
\Place{leftout}{What is left out}
\end{minipage}\par
\vfill
\noindent{\raggedright\small The words at the top of a page lead to the same section in the other language. The numbers in the margin are the page numbers of the print and lead to the same page in the other language.\par}
\Coord{AI transcription: ChatGPT at reasoning effort ultra (older parts) and OpenAI GPT-6.2 Sol at reasoning effort max. AI translation: OpenAI GPT-6.2 Sol at reasoning effort max. First assembly: OpenAI GPT-6.3 Astra at reasoning effort max. Readings beside the print and the original: Claude Sonnet 5.6 at effort medium, Claude Opus 5.5 at efforts medium and high, Claude Opus 5.6 at effort max. Corrections, appendix and layout: Claude Opus 5.6 at effort max.}
\clearpage

\Drop{list-1}{0}{Contents}
\Banner{CONTENTS}{The papers and their chapters}
\THead
\PHead{FRONT MATTER}
\CRow{tit}{}{Titres}{Title pages}
\CRow{pref}{}{Préface de Paul Appell}{Preface by Paul Appell}
\PHead{POINCARÉ ON HIS OWN WORK}
\CRow{analysis}{1921}{Analyse des travaux scientifiques de Henri Poincaré, faite par lui-même}{Analysis of the scientific work of Henri Poincaré, by Poincaré himself}
\CRow{an1}{I}{Généralités}{Generalities}
\CRow{an2}{II}{Fonctions fuchsiennes}{Fuchsian functions}
\CRow{an3}{III}{Équations non linéaires}{Nonlinear equations}
\CRow{an4}{IV}{Intégration des équations par les fonctions algébriques et abéliennes}{Integration of equations by algebraic and Abelian functions}
\CRow{an5}{V}{Courbes définies par les équations différentielles}{Curves defined by differential equations}
\CRow{anb}{}{Bibliographie}{Bibliography}
\PHead{FIRST PAPER AND THESIS}
\CRow{early}{1878}{Note sur les propriétés des fonctions définies par les équations différentielles}{Note on the properties of functions defined by differential equations}
\CRow{thesis}{1879}{Thèse. Sur les propriétés des fonctions définies par les équations aux différences partielles}{Thesis. On the properties of functions defined by partial differential equations}
\CRow{th1}{}{Lemmes préliminaires}{Preliminary lemmas}
\CRow{th2}{}{Première partie}{First part}
\CRow{th3}{}{Deuxième partie}{Second part}
\PHead{CURVES DEFINED BY DIFFERENTIAL EQUATIONS, CHAPTERS I TO XV}
\CRow{cr80}{1880}{Sur les courbes définies par une équation différentielle. Note}{On curves defined by a differential equation. Note}
\CRow{memoire}{1881}{Mémoire sur les courbes définies par une équation différentielle}{Memoir on curves defined by a differential equation}
\CRow{ch1}{I}{Définitions et généralités}{Definitions and generalities}
\CRow{ch2}{II}{Étude des caractéristiques dans le voisinage d’un point de la sphère}{Study of the characteristics in the neighborhood of a point of the sphere}
\CRow{ch3}{III}{Distribution des points singuliers}{Distribution of singular points}
\CRow{ch4}{IV}{Théorie des contacts}{Theory of contacts}
\CRow{ch5}{V}{Théorie des conséquents}{Theory of consequents}
\CRow{ch6}{VI}{Théorie des cycles limites}{Theory of limit cycles}
\CRow{ch7}{VII}{Exemples de discussions complètes}{Examples of complete discussions}
\CRow{ch8}{VIII}{Recherche des cycles sans contact}{Finding cycles without contact}
\CRow{ch9}{IX}{Exemples de discussions incomplètes}{Examples of incomplete discussions}
\CRow{cr81}{1881}{Sur les courbes définies par les équations différentielles. Note}{On curves defined by differential equations. Note}
\CRow{cr84}{1884}{Sur les courbes définies par les équations différentielles. Note}{On curves defined by differential equations. Note}
\CRow{curves3}{1885}{Sur les courbes définies par les équations différentielles}{On curves defined by differential equations}
\CRow{ch10}{X}{Stabilité et instabilité}{Stability and instability}
\CRow{ch11}{XI}{Théorie des centres}{Theory of centers}
\CRow{ch12}{XII}{Équations de degré supérieur}{Equations of higher degree}
\CRow{ch13}{XIII}{Distribution des points singuliers}{Distribution of singular points}
\CRow{ch14}{XIV}{Généralisation des deux premières parties}{Generalization of the first two parts}
\CRow{xv}{XV}{Étude particulière du tore}{The particular case of the torus}
\PHead{THREE NOTES}
\CRow{sing}{1882}{Sur les points singuliers des équations différentielles}{On the singular points of differential equations}
\CRow{byseries}{1882}{Sur l’intégration des équations différentielles par les séries}{On the integration of differential equations by series}
\CRow{trig}{1885}{Sur les séries trigonométriques}{On trigonometric series}
\PHead{CURVES DEFINED BY DIFFERENTIAL EQUATIONS, CHAPTERS XVI TO XIX}
\CRow{curves4}{1886}{Sur les courbes définies par les équations différentielles}{On curves defined by differential equations}
\CRow{ch16}{XVI}{Équations du second ordre; points singuliers}{Second-order equations; singular points}
\CRow{xvii}{XVII}{Intégration par les séries}{Integration by series}
\CRow{xviii}{XVIII}{Distribution des points singuliers}{Distribution of singular points}
\CRow{xix}{XIX}{Étude des courbes fermées}{Study of closed curves}
\PHead{POLYNOMIALS AND LINEAR EQUATIONS}
\CRow{poly}{1883}{Sur les séries de polynomes}{On series of polynomials}
\CRow{linear}{1885}{Sur les équations linéaires aux différentielles ordinaires et aux différences finies}{On linear ordinary differential and finite difference equations}
\CRow{lin1}{I}{Étude sommaire des intégrales irrégulières}{A brief study of irregular integrals}
\CRow{finite}{II}{Équations aux différences finies}{Finite difference equations}
\CRow{lin3}{III}{Transformation de Laplace}{Laplace transformation}
\CRow{lin4}{IV}{Étude approfondie des intégrales irrégulières}{A closer study of irregular integrals}
\CRow{lin5}{V}{Étude du groupe de l’équation (1)}{Study of the group of equation (1)}
\CRow{lin6}{VI}{Généralisation des paragraphes I et II}{Generalization of Sections I and II}
\CRow{lin7}{VII}{Des séries de polynomes}{Series of polynomials}
\CRow{lin8}{VIII}{Résumé}{Summary}
\CRow{irreg}{1886}{Sur les intégrales irrégulières des équations linéaires}{On the irregular integrals of linear equations}
\CRow{irr1}{I}{Séries asymptotiques}{Asymptotic series}
\CRow{irr2}{II}{Séries normales}{Normal series}
\CRow{irr3}{III}{Cas du premier ordre}{The first-order case}
\CRow{irr4}{IV}{Intégrales normales}{Normal integrals}
\CRow{irr5}{V}{Cas du second ordre}{The second-order case}
\CRow{irr6}{VI}{Généralisation des paragraphes III et IV}{Generalization of Sections III and IV}
\CRow{thome}{1887}{Remarques sur les intégrales irrégulières des équations linéaires (Réponse à M. Thomé)}{Remarks on the irregular integrals of linear equations (Reply to Mr. Thomé)}
\PHead{AN UNPUBLISHED MEMOIR; NOTES}
\CRow{extract}{1923}{Extrait d’un mémoire inédit de Henri Poincaré}{Excerpt from an unpublished memoir by Henri Poincaré}
\CRow{drach}{}{Notes et errata, par Jules Drach}{Notes and errata, by Jules Drach}
\CRow{contents}{}{Table des matières du tome I}{Contents of Volume I}

\ContentsFoot\clearpage

\pagestyle{reading}
\begingroup\EnterLanguage{o}{e}{french}
\bookmark[dest=HP-o-tit,level=0]{AI-transcribed original}
% Henri Poincare, Oeuvres, volume I, edited by Paul Appell with Jules Drach (Paris: Gauthier-Villars, 1928)
% French text. AI transcription: front matter, pp. I-CXXIX, 1-136 and 182-235 by ChatGPT at reasoning effort ultra, before 24 October 2026; pp. 137-181 and 236-382 by OpenAI GPT-6.2 Sol at reasoning effort max, 27 December 2026.
% Read against photographs of the print by Claude Sonnet 5.6 at effort medium and Claude Opus 5.5 at effort high; corrected by Claude Opus 5.6 at effort max.
% Generated under the coordination of Floris Alderliefste. The original is in the public domain; our part is dedicated to the public domain (CC0 1.0).
% The appendix, section "Text, sources and credits", says who did what. In this file \Sic{...} marks a misprint of the print and \Slp{...} a place with a remark.
\Folio{U901}%
\Unit{tit}

\begin{headc}
{\Large ŒUVRES}\\[1.2em]
{\small DE}\\[1.2em]
{\huge HENRI POINCARÉ}
\end{headc}

\par\vfill

\begin{headc}
PARIS. — IMPRIMERIE GAUTHIER-VILLARS ET C\textsuperscript{ie},\\
Quai des Grands-Augustins, 55.\\
56530-27
\end{headc}

\par\vfill

\begin{headc}
{\Large ŒUVRES}\\[-0.2em]
{\small DE}\\[0.6em]
{\huge HENRI POINCARÉ}\\[-0.2em]
{\small PUBLIÉES}\\[0.8em]
{\normalsize SOUS LES AUSPICES DE L’ACADÉMIE DES SCIENCES}\\[0.8em]
{\small PAR}\\[0.4em]
{\Large PAUL APPELL}\\[-0.1em]
{\scriptsize MEMBRE DE L’ACADÉMIE DES SCIENCES}\\[1.1em]
{\Large TOME I}\\[0.8em]
{\small PUBLIÉ AVEC LA COLLABORATION}\\[0.5em]
{\small DE}\\[0.4em]
{\large JULES DRACH,}\\[-0.1em]
{\scriptsize PROFESSEUR A LA FACULTÉ DES SCIENCES DE PARIS}\\[1.0em]
\publisheremblem
{\Large PARIS,}\\
{\large GAUTHIER-VILLARS ET C\textsuperscript{ie}, ÉDITEURS,}\\[-0.1em]
{\scriptsize LIBRAIRES DU BUREAU DES LONGITUDES, DE L’ÉCOLE POLYTECHNIQUE,}\\
{\small Quai des Grands-Augustins, 55.}\\[0.4em]
{1928}
\end{headc}

\par\vfill

\begin{headc}
Tous droits de traduction, de reproduction et d’adaptation réservés pour tous pays.
\end{headc}
\clearpage

\Folio{U903}%
\par\Needspace{13\baselineskip}
\clearpage
\Unit{pref}
\begin{headc}
{\Large PRÉFACE}
\end{headc}
\shortline

La publication des Œuvres de Henri Poincaré entreprise par Gaston Darboux, sous les auspices du Ministère de l’Instruction publique et commencée dès la mort de l’illustre géomètre (le Tome II seul est paru), a été interrompue par la guerre ainsi que par la mort de Gaston Darboux et de Pierre Boutroux qui avaient assumé la plus grande partie de la tâche à accomplir.

Les difficultés économiques actuelles auraient rendu difficile la reprise de cette publication, si nécessaire cependant à la science mathématique, si l’Académie des Sciences n’avait décidé, sur la proposition unanime de sa section de Géométrie, d’y consacrer une somme importante prélevée sur les fonds recueillis dans la Journée Pasteur.

Grâce à cette décision de l’Académie, la section de Géométrie espère pouvoir, avec le concours de M. Jules Drach professeur à la Faculté des Sciences de Paris qui a bien voulu se charger de revoir les manuscrits et les épreuves, faire paraître régulièrement les tomes successifs.

La maison d’édition Gauthier-Villars, dont l’habileté est universellement connue, continue d’apporter son aide appréciée à la publication.

La France élèvera ainsi à Henri Poincaré le monument le plus digne de sa mémoire. Grâce à ses Œuvres, les jeunes mathématiciens pourront connaître la pensée du maître incomparable dont l’influence sur les mathématiques a été si considérable et continuer à progresser dans les voies fécondes qu’il a ouvertes.

\begin{flushright}
PAUL APPELL.
\end{flushright}
\ornament

\Folio{U904}%
\par\Needspace{13\baselineskip}
\clearpage
\Unit{part}
\begin{headc}
{\small PREMIÈRE SECTION}\\[1.4em]
{\Large ANALYSE PURE}
\end{headc}

\Folio{I}%
\par\Needspace{17\baselineskip}
\Unit{analysis}
\begin{headc}
{\Large ANALYSE}\\[0.6em]
{\small DES}\\[0.6em]
{\huge TRAVAUX SCIENTIFIQUES}\\[0.7em]
{\small DE}\\[0.5em]
{\large Henri POINCARÉ}\\[0.5em]
{\small FAITE PAR LUI-MÊME.}\\[0.8em]
\shortline
\emph{Acta mathematica}, t. 38, p. 1-135, 1921.\\
\shortline
{\Large RÉSUMÉ ANALYTIQUE}\\[0.8em]
\shortline
{\large INTRODUCTION.}
\end{headc}

J’ai classé les travaux que j’ai à résumer sous les sept rubriques suivantes :

\begin{enumerate}[label=\arabic*\textsuperscript{o}, leftmargin=3em, itemsep=0pt]
\item Équations différentielles;
\item Théorie générale des Fonctions;
\item Questions diverses de Mathématiques pures (Algèbre, Arithmétique, Théorie des Groupes, Analysis situs);
\item Mécanique céleste;
\item Physique mathématique;
\item Philosophie des Sciences;
\item Enseignement, vulgarisation, divers (Bibliographie, rapports divers).
\end{enumerate}

Inutile d’ajouter que je n’ai pas poursuivi tous ces buts différents indépendamment les uns des autres et qu’il y a entre eux plus d’une connexion imprévue.

\Folio{II}%
On s’apercevra, en effet, que quelques Mémoires ont dû figurer plusieurs fois, sous deux ou trois rubriques différentes.

Les chiffres entre parenthèses, en caractères gras, renvoient aux numéros de la bibliographie.

\ornament

\begin{headc}
{\Large PREMIÈRE PARTIE.}\\[0.4em]
{\large ÉQUATIONS DIFFÉRENTIELLES.}
\end{headc}
\shortline

\Joined\Unit{an1}
\begin{headc}
\textbf{I. — Généralités (64, 78, 83, 57, 73, 182, 278, Chap. II).}
\end{headc}

Dès que les principes du Calcul infinitésimal furent établis, l’analyste se trouva en face de trois problèmes :

\begin{headc}
Résolution des équations algébriques;\\
Intégration des différentielles algébriques;\\
Intégration des équations différentielles.
\end{headc}

L’histoire de ces trois problèmes est la même. Après de longs et vains efforts pour les ramener à des problèmes plus simples, les géomètres se sont enfin résignés à les étudier pour eux-mêmes, et ils en ont été récompensés par le succès.

Longtemps on a pu espérer que l’on pourrait résoudre toutes les équations par radicaux. On y a renoncé, et aujourd’hui les fonctions algébriques nous sont aussi bien connues que les radicaux auxquels on voulait les ramener. De même les intégrales de différentielles algébriques, que l’on a cherché longtemps à ramener aux fonctions logarithmiques ou trigonométriques, s’expriment aujourd’hui à l’aide de transcendantes nouvelles.

Il devait en être à peu près de même des équations différentielles. Le nombre des équations intégrables par quadratures est extrêmement restreint, et tant qu’on ne s’est pas décidé à étudier les propriétés des intégrales en elles-mêmes, tout ce domaine analytique n’a été qu’une vaste \emph{terra incognita} qui semblait à jamais interdite au géomètre.

\Folio{III}%
C’est Cauchy qui y a pénétré le premier, grâce à l’invention d’une méthode ingénieuse qu’il a appelée \emph{calcul des limites}. A sa suite, MM. Fuchs, Briot et Bouquet, et M\textsuperscript{me} Kowalevski ont employé avec succès la même méthode.

Ce sont donc les travaux de ces géomètres qui m’ont servi de point de départ.

En présence d’un problème si compliqué, ces divers savants, au lieu d’étudier la manière d’être des intégrales des équations différentielles ou des équations aux dérivées partielles \emph{pour toutes les valeurs de la variable}, c’est-à-dire dans tout le plan, se sont d’abord occupés de déterminer les propriétés de ces intégrales \emph{dans le voisinage d’un point donné}. Ils avaient ainsi reconnu que ces propriétés sont très différentes selon qu’il s’agit d’un point ordinaire ou d’un point singulier. Dans le voisinage d’un point ordinaire, l’équation différentielle peut se mettre sous la forme
\begin{equation}
\frac{dy}{dx}=f(x,y)
\end{equation}

[où $f(x,y)$ est holomorphe en $x-x_0$, $y-y_0$], et $y$ peut se développer suivant les puissances de $x-x_0$.

Dans le voisinage d’un point singulier, l’équation différentielle peut se mettre sous l’une des deux formes
\begin{align}
(x-x_0)\frac{dy}{dx}&=f(x,y),\\
(x-x_0)^m\frac{dy}{dx}&=f(x,y)
\end{align}
si elle est du premier ordre ou, sous des formes analogues, si elle est d’un ordre supérieur ou aux dérivées partielles. Dans le cas où l’équation différentielle se met sous la forme (2) (ou sous des formes analogues pour le second ordre ou les ordres supérieurs), MM. Briot et Bouquet avaient signalé certaines propriétés des intégrales, et M. Fuchs en avait donné le développement en séries dans le cas particulier des équations linéaires.

J’ai complété les résultats de Cauchy relatifs aux points ordinaires (278, Chap. II) en montrant dans quelles conditions la solution peut être développée non seulement suivant les puissances de la variable indépendante, mais suivant celles des valeurs initiales, ou celles d’un petit paramètre arbitraire, dans le cas où les équations différentielles dépendent d’un pareil paramètre. J’ai montré comment ces séries procédant suivant les puissances de ce paramètre ou des valeurs initiales peuvent encore rester convergentes non seulement pour les
\Folio{IV}%
petites valeurs de la variable indépendante, mais pour des valeurs quelconques de cette variable. Mais je me suis surtout occupé d’étudier ce qui se passe dans le voisinage d’un point singulier.

J’ai cherché d’abord à étudier l’équation (2), supposée non linéaire et à trouver le développement en série de ses intégrales. J’ai reconnu (78)\footnote{Les chiffres placés entre parenthèses renvoient aux numéros de la Bibliographie générale qui accompagne le Résumé analytique; ils sont reproduits, pour la première Partie, à la suite de l’article.} que ces intégrales peuvent se développer suivant les puissances de $(x-x_0)$ et de $(x-x_0)^\lambda$, $\lambda$ étant une constante facile à déterminer ou, dans un cas particulier, suivant les puissances de $(x-x_0)$ et de $\log(x-x_0)$. Le résultat peut d’ailleurs s’étendre aux équations d’ordre supérieur.

J’ai voulu ensuite (64) étudier du même point de vue les équations aux dérivées partielles du premier ordre. Cauchy et M\textsuperscript{me} Kowalevski nous avaient appris comment on peut développer en séries les intégrales de ces équations dans le voisinage d’un point ordinaire. Il restait à étudier ces intégrales dans le voisinage d’un point singulier, comme l’avaient fait MM. Briot et Bouquet pour les équations différentielles. En abordant ce problème, je rencontrai deux sortes de singularités : les premières accidentelles et spéciales à l’intégrale particulière que l’on envisage, les secondes essentielles et provenant de l’équation aux dérivées partielles elle-même. Dans le premier cas, je vis aisément que les intégrales satisfont à des équations algébriques, dont les coefficients sont holomorphes par rapport aux variables. Dans le second cas, les difficultés à surmonter étaient plus grandes.

J’ai envisagé d’abord l’équation
\begin{equation}
\mathrm{X}_1\frac{dz}{dx_1}+\mathrm{X}_2\frac{dz}{dx_2}+\cdots+\mathrm{X}_n\frac{dz}{dx_n}=\lambda z,
\end{equation}
où les $\mathrm{X}$ sont des fonctions holomorphes de $x_1$, $x_2$, ..., $x_n$ (quand ces variables sont suffisamment voisines de zéro) et s’annulent avec ces variables.

Pour que cette équation admette une intégrale holomorphe, il faut d’abord que $\lambda$ satisfasse à une certaine équation algébrique de degré $n$; mais cette condition n’est pas suffisante; les racines de cette équation doivent de plus être assujetties à une condition spéciale : le polygone convexe qui contient tous les points du plan qui représentent ces racines ne doit pas contenir l’origine. Si
\Folio{V}%
cette condition est remplie, il y a toujours une intégrale holomorphe, et il n’y en a pas, en général, dans le cas contraire. Nous verrons plus loin quelles sont les conséquences de ce fait dans la théorie générale des fonctions.

Considérant ensuite les équations
\[
\frac{dx_1}{\mathrm{X}_1}=\frac{dx_2}{\mathrm{X}_2}=\cdots=\frac{dx_n}{\mathrm{X}_n},
\]
je reconnus que les intégrales de ce système sont de la forme
\[
\frac{\mathrm{T}_1^{\lambda_1}}{\mathrm{K}_1}=\frac{\mathrm{T}_2^{\lambda_2}}{\mathrm{K}_2}=\cdots=\frac{\mathrm{T}_n^{\lambda_n}}{\mathrm{K}_n}\Sic{h1005a},
\]
où les $\mathrm{T}$ sont des fonctions holomorphes par rapport aux $x$, où les $\lambda$ sont les racines de l’équation algébrique dont nous venons de parler et les $\mathrm{K}$ des constantes d’intégration.

Cela n’est vrai d’ailleurs que si les $\lambda$ satisfont à la condition énoncée plus haut, et, dans ce cas, il est possible de trouver le développement des diverses intégrales particulières de l’équation (4).

Tout ce que je viens de dire ne s’applique qu’aux points singuliers les plus simples, analogues à celui de l’équation (2). Pour les singularités d’ordre plus élevé, telles que celle que présente l’équation (3), on ne sait presque rien. Ces singularités d’ordre supérieur se présentent en particulier dans l’étude des équations linéaires, dont les intégrales sont dites alors \emph{irrégulières}; mais, même dans ce cas spécial, nous ne savons à leur sujet que fort peu de chose.

M. Thomé, qui les a étudiées, a montré que les équations sont alors satisfaites formellement par des séries de la forme suivante :
\[
e^{\mathrm{P}(x)}\varphi\!\left(\frac{1}{x}\right),
\]
$\mathrm{P}(x)$ étant un polynome entier en $x$ et $\varphi\!\left(\dfrac{1}{x}\right)$ étant une série ordonnée suivant les puissances décroissantes de $x$. (Je suppose ici, pour fixer les idées, qu’on a rejeté le point singulier à l’infini.) Mais, pour que ces séries représentassent les intégrales cherchées, il faudrait qu’elles fussent convergentes, ce qui n’a lieu que dans des cas particuliers. J’eus l’idée d’appliquer à ces intégrales irrégulières la transformation de Laplace (104, 83, 73 et 182), et j’obtins ainsi sous une forme nouvelle et simple la condition de convergence de ces séries; mais le
\Folio{VI}%
cas de la convergence n’était qu’exceptionnel, et il semblait que, dans le cas général, on ne pût rien tirer des développements de M. Thomé. Il n’en était rien. On connaît depuis longtemps une série, celle de Stirling qui, bien que divergente, peut être légitimement employée pour représenter la fonction
\[
\frac{\Gamma'(x)}{\Gamma(x)};
\]
car, si $x$ est très grand, l’erreur commise sur cette fonction en s’arrêtant dans la série à un terme de rang convenable est extrêmement petite. J’ai montré que les séries de M. Thomé jouissent de la même propriété. Alors même qu’elles sont divergentes, elles représentent les intégrales des équations proposées de la même manière que la série de Stirling représente la fonction $\dfrac{\Gamma'(x)}{\Gamma(x)}$. J’ai trouvé en outre, en passant, un certain nombre de propriétés des équations linéaires, entre autres celle-ci :

Si une équation linéaire d’ordre $n$ a pour coefficients des polynomes entiers d’ordre $m$ ($m<n$), elle admettra $n-m$ intégrales holomorphes dans tout le plan.

Mais l’étude des intégrales des équations différentielles \emph{dans le voisinage d’un point donné}, quelle que soit son utilité au point de vue du calcul numérique, ne saurait être regardée que comme un premier pas. Ces développements, qui ne sont valables que dans un domaine très limité, ne nous apprennent pas, au sujet de ces équations, ce que nous apprennent les fonctions $\theta$ au sujet des intégrales des différentielles algébriques : ils ne peuvent pas être considérés comme une véritable intégration.

Il faut donc les prendre comme point de départ dans une étude plus approfondie des intégrales des équations différentielles où l’on se proposera de sortir des domaines limités où l’on s’était systématiquement cantonné, pour suivre les intégrales dans toute l’étendue du plan.

Mais cette étude peut être faite à deux points de vue différents :

1\textsuperscript{o} On peut se proposer d’exprimer les intégrales à l’aide de développements \emph{toujours} valables et non plus limités à un domaine particulier. On est conduit ainsi à introduire dans la Science de nouvelles transcendantes; mais cette introduction est nécessaire, car les fonctions anciennement connues ne permettent d’intégrer qu’un très petit nombre d’équations différentielles.

2\textsuperscript{o} Mais ce mode d’intégration, qui nous fait connaître les propriétés des
\Folio{VII}%
équations au point de vue de la théorie des fonctions, ne saurait suffire à lui seul si l’on veut appliquer les équations différentielles, par exemple, à des questions de Mécanique ou de Physique. Nos développements ne nous apprendraient pas, à moins d’un travail considérable, si par exemple la fonction va constamment en croissant, ou si elle oscille entre certaines limites, si elle peut croître au delà de toute limite, \ldots{} En d’autres termes, si l’on considère la fonction comme définissant une courbe plane, on ne saurait pas quelle est la forme générale de cette courbe. Dans certaines applications, toutes ces questions ont autant d’importance que le calcul numérique, et il y avait là un nouveau problème à résoudre.

Dans les paragraphes qui vont suivre, je vais exposer les efforts que j’ai faits pour trouver la solution de ces deux problèmes.

\Unit{an2}
\begin{headc}
\textbf{II. — Fonctions fuchsiennes (6, 9, 11, 13, 15, 16, 17, 18, 19, 22, 25, 26, 27, 28, 30, 34, 36, 37, 59, 61, 65, 66, 68, 69, 70, 101, 104, 174, 191, 197).}
\end{headc}

Désirant, comme je l’ai expliqué plus haut, exprimer les intégrales des équations différentielles à l’aide de séries \emph{toujours} convergentes, j’étais naturellement conduit à m’attaquer d’abord aux équations linéaires. Ces équations, en effet, qui ont été dans ces derniers temps l’objet des travaux de MM. \textsc{Fuchs}, \textsc{Thomé}, \textsc{Frobenius}, \textsc{Schwarz}, \textsc{Klein} et \textsc{Halphen}, étaient les mieux connues de toutes; on possédait depuis longtemps les développements de leurs intégrales \emph{dans le voisinage d’un point donné} et, dans un assez grand nombre de cas, on était parvenu à les intégrer complètement à l’aide des fonctions anciennement connues. C’était donc en abordant leur étude que j’avais le plus de chances d’arriver à un résultat.

Mais il était nécessaire de plus de faire une hypothèse au sujet des coefficients des équations que je voulais étudier. Si j’avais pris, en effet, pour coefficients des \emph{fonctions quelconques}, j’aurais obtenu également pour les intégrales des \emph{fonctions quelconques} et, par conséquent, je n’aurais pu dire quelque chose de précis au sujet de la nature de ces intégrales, ce qui était mon but. J’étais donc conduit à examiner les équations linéaires à coefficients rationnels et algébriques. Je supposerai, pour simplifier un peu l’exposé qui va suivre, que les coefficients sont rationnels.

Voici maintenant la classification que j’ai adoptée pour ces équations linéaires
\Folio{VIII}%
et qui est la plus naturelle au point de vue du problème que nous voulons résoudre (28, 70). Soit $y$ une intégrale d’une équation linéaire d’ordre $n$ à coefficients rationnels. Posons
\begin{equation}
 z=e^{\int \lambda\,dx}\left(\mathrm{F}_{n-1}\frac{d^{n-1}y}{dx^{n-1}}+\mathrm{F}_{n-2}\frac{d^{n-2}y}{dx^{n-2}}+\cdots+\mathrm{F}_1\frac{dy}{dx}+\mathrm{F}_0y\right),
\tag{5}
\end{equation}
$\lambda$ et les $\mathrm{F}$ étant des fonctions rationnelles de $x$. Il est clair que $z$ satisfera comme $y$ à une équation linéaire d’ordre $n$ à coefficients rationnels. Je dirai que ces deux équations appartiennent à la même \emph{famille}. On voit aisément, en effet, que la connaissance des propriétés de la fonction $y$ entraîne celle des propriétés de la fonction $z$.

Il y a dans chaque famille une infinité d’équations différentes, mais certaines fonctions des coefficients ont même valeur pour les équations d’une même famille; en d’autres termes, il y a, comme je l’ai montré dans ma Note du 22 mai 1882, des \emph{invariants} qui demeurent inaltérés par la substitution représentée par l’équation (5). Ces invariants ne sont pas les mêmes que ceux de M. \textsc{Halphen}. Ce savant géomètre envisage la transformation qui consiste à remplacer $x$ par une fonction \emph{quelconque} de $x'$ et à multiplier $y$ par une autre fonction \emph{quelconque} de $x'$. Au contraire, les fonctions qui entrent dans ma substitution (5) ne sont pas \emph{quelconques}, mais \emph{rationnelles}. Rien ne saurait mieux faire comprendre la différence du point de vue de M. \textsc{Halphen} et du mien. M. \textsc{Halphen} cherche avant tout des relations entre diverses intégrales, et il peut impunément introduire dans ses calculs des fonctions quelconques; au contraire, mon but étant d’étudier la \emph{nature} de l’intégrale elle-même, cette nature serait évidemment altérée, si je multipliais l’intégrale par une fonction quelconque, comme le fait M. \textsc{Halphen}.

Mais cette étude intime de la nature des fonctions intégrales ne peut se faire que par l’introduction de transcendantes nouvelles, dont je vais maintenant dire quelques mots. Ces transcendantes ont une grande analogie avec les fonctions elliptiques, et l’on ne doit pas s’en étonner, car si j’imaginais ces fonctions nouvelles, c’était afin de faire pour les équations différentielles linéaires ce qu’on avait fait à l’aide des séries $\theta$ elliptiques et abéliennes, pour les intégrales des différentielles algébriques.

C’est donc l’analogie avec les fonctions elliptiques qui m’a servi de guide dans toutes mes recherches. Les fonctions elliptiques sont des fonctions uniformes qui ne sont pas altérées quand on augmente la variable de certaines
\Folio{IX}%
périodes. Cette notion est tellement utile dans l’Analyse mathématique, que tous les géomètres ont dû penser depuis longtemps qu’il conviendrait de la généraliser en cherchant des fonctions uniformes d’une variable $x$ qui demeurent inaltérées, quand on fait subir à cette variable certaines transformations; mais ces transformations ne peuvent pas être choisies d’une manière quelconque. Elles doivent évidemment former un groupe, et, de plus, on ne doit pas pouvoir trouver dans ce groupe une transformation infinitésimale, c’est-à-dire qui ne fasse varier $x$ que d’un infiniment petit. Sans cela, en répétant indéfiniment cette transformation, on ferait varier $x$ d’une façon continue, et notre fonction uniforme, qui ne serait pas altérée quand la variable augmenterait d’une manière continue, se réduirait à une constante. En d’autres termes, notre groupe doit être \emph{discontinu} (104, 6, 65). Le premier problème à résoudre est donc de trouver tous les groupes discontinus que l’on peut former.

Dans le cas des fonctions elliptiques, les transformations du groupe (qui est évidemment discontinu) consistent à ajouter à $x$ certaines constantes. Ici encore une nouvelle analogie avec les fonctions elliptiques peut nous venir en aide. Pour étudier ces fonctions, on divise le plan en une infinité de parallélogrammes connus sous le nom de \emph{parallélogrammes des périodes}. On peut obtenir tous les parallélogrammes en transformant l’un d’eux par les diverses substitutions du groupe, de sorte que la connaissance de la fonction à l’intérieur de l’un des parallélogrammes entraîne sa connaissance dans tout le plan. De même, si nous envisageons un groupe discontinu plus compliqué, engendrant une transcendante d’ordre plus élevé, nous pourrons partager le plan (ou la région du plan où la fonction existe) en une infinité de régions ou de polygones curvilignes, de telle façon qu’on puisse obtenir toutes ces régions en appliquant à l’une d’elles toutes les transformations du groupe. La connaissance de la fonction à l’intérieur d’un de ces polygones curvilignes entraîne sa connaissance pour toutes les valeurs possibles de la variable.

Il est aisé de voir quelle est l’espèce particulière de groupes discontinus qu’il convient d’introduire. On se rappelle quel est le mode de génération des fonctions elliptiques : on considère certaines intégrales appelées \emph{de première espèce}, ensuite, par un procédé connu sous le nom d’\emph{inversion}, on regarde la variable $x$ comme fonction de l’intégrale; la fonction ainsi définie est uniforme et doublement périodique.

De même ici, nous envisagerons une équation linéaire du second ordre et, par une sorte d’inversion, nous regarderons la variable $x$ comme fonction, non
\Folio{X}%
plus d’une intégrale, mais du \emph{rapport} $z$ des deux intégrales de notre équation. Dans certains cas, la fonction ainsi définie sera uniforme, et alors elle demeurera inaltérée par une infinité de substitutions linéaires changeant $z$ en $\dfrac{\alpha z+\beta}{\gamma z+\delta}$.

Pour cela, le groupe formé par ces substitutions doit être discontinu, et il est aisé de voir que les polygones curvilignes dont il a été question plus haut sont limités par des arcs de cercle. J’ai supposé d’abord que les coefficients des substitutions $\left(z,\dfrac{\alpha z+\beta}{\gamma z+\delta}\right)$ étaient réels ou, ce qui revient au même, que ces substitutions n’altéraient pas un certain cercle appelé \emph{fondamental}. Dans ce cas, les arcs de cercle qui servent de côtés à nos polygones curvilignes sont orthogonaux à ce cercle fondamental.

Quelle est alors la condition pour que le groupe engendré par un polygone curviligne donné soit discontinu? Pour résoudre ce problème, il y avait à surmonter une difficulté spéciale que je veux expliquer en quelques mots. Partant du polygone curviligne générateur, on construit aisément les polygones voisins, puis les polygones voisins de ceux-ci, et ainsi de suite. On a ainsi une sorte de surface qui va sans cesse en s’accroissant, et ce qu’il s’agit de faire voir, c’est que cette surface ne va pas se recouvrir elle-même partiellement ou totalement, c’est-à-dire qu’un polygone nouvellement annexé à notre surface ne va pas recouvrir en partie un polygone anciennement construit. Pour cela, il ne suffit pas de remarquer que notre surface est simplement connexe et sans point de ramification (\emph{unverzweigt}). Cette façon de raisonner n’est qu’un paralogisme qui a déjà entraîné quelques savants dans diverses erreurs et qui, dans le problème qui nous occupe, nous égarerait certainement. Il faut encore faire voir que la surface recouvre une partie du plan qui est elle-même simplement connexe (le contraire pourrait avoir lieu et une surface simplement connexe pourrait, en se recouvrant plusieurs fois elle-même, couvrir une région plane à connexion multiple). Ici la région simplement connexe, recouverte une fois et une seule par notre surface, est la superficie du cercle fondamental.

Il s’agit donc de démontrer qu’en construisant successivement tous nos polygones, comme je l’ai dit plus haut, on ne sortira jamais de ce cercle et qu’on atteindra forcément un point \emph{quelconque} du cercle. La seconde de ces propositions m’aurait peut-être arrêté longtemps sans l’aide que j’ai trouvée dans une théorie fort différente : je veux parler de la \emph{Géométrie non euclidienne}. Cette Géométrie, fondée sur l’hypothèse que la somme des angles d’un triangle est plus petite que deux droits, ne semble d’abord qu’un simple jeu de l’esprit qui
\Folio{XI}%
n’a
d’intérêt que pour le philosophe, sans pouvoir être d’aucune utilité au mathématicien. Il n’en est rien; les théorèmes de la géométrie de \textsc{Lowatschevski} sont aussi vrais que ceux de la géométrie d’\textsc{Euclide}, à la condition qu’on les interprète comme ils doivent l’être. Ainsi, par exemple, ces théorèmes ne sont pas vrais de la ligne droite, telle que nous la concevons, mais ils le deviennent si, partout où \textsc{Lowatschevski} dit « une droite », nous disons un cercle qui coupe orthogonalement le cercle fondamental. Je me trouvais donc en présence de toute une théorie, imaginée, il est vrai, dans un but métaphysique, mais dont chaque proposition, convenablement interprétée, me fournissait un théorème applicable à la Géométrie ordinaire. Il se trouva qu’en combinant tous ces théorèmes, j’obtins aisément la solution de la difficulté dont j’ai parlé plus haut.

Je pus ainsi construire tous les groupes discontinus formés de substitutions n’altérant pas le cercle fondamental, et je les appelai \emph{groupes fuchsiens}.

Mais un problème important se posait : étant donné un groupe fuchsien, existe-t-il des fonctions uniformes inaltérées par les substitutions de ce groupe (66)? C’est ce que j’ai démontré et j’ai donné à ces fonctions le nom de M. \textsc{Fuchs}. Pour arriver à ce résultat, il eût été possible, dans certains cas particuliers, d’appliquer la proposition connue sous le nom de \emph{principe de Dirichlet}, si souvent appliquée par \textsc{Riemann} et démontrée plus récemment par M. \textsc{Schwarz}. Je ne connaissais pas ce principe à cette époque, mais l’eussé-je connu, que je ne m’en serais pas servi; car il ne pouvait me donner la solution du problème que dans certains cas particuliers et, même dans ces cas, il pouvait servir à démontrer l’existence de la fonction, mais il n’en donnait pas le développement analytique.

C’est encore à l’analogie avec les fonctions elliptiques que j’ai dû faire appel. On sait que ces fonctions peuvent être regardées comme le quotient de deux transcendantes, non plus seulement uniformes, mais encore entières, et que l’on appelle les séries $\theta$. Ces fonctions ne sont plus doublement périodiques, mais elles sont multipliées par une exponentielle quand la variable augmente d’une période. De même ici, je devais chercher à exprimer les fonctions fuchsiennes par le quotient de deux transcendantes finies et uniformes, tout à fait analogues aux fonctions $\theta$, et se reproduisant multipliées par un facteur simple, quand la variable $z$ subit une des transformations du groupe.

Je trouvai aisément des séries satisfaisant à ces conditions et je les appelai \emph{thêtafuchsiennes}. Le quotient de deux pareilles séries était évidemment une
\Folio{XII}%
fonction fuchsienne : j’avais donc du même coup démontré l’existence de ces fonctions et trouvé leur expression analytique. Le quotient de l’unité par une série thêtafuchsienne est susceptible aussi d’un développement simple, et c’est la considération de ces développements nouveaux qui m’a permis de démontrer réciproquement que toute fonction fuchsienne peut être regardée comme le quotient de deux séries thêtafuchsiennes.

Ces fonctions fuchsiennes sont de deux sortes, les unes existant dans tout le plan, les autres n’existant qu’à l’intérieur du cercle fondamental. Dans les deux cas, il y a entre les deux fonctions fuchsiennes qui ont même groupe une relation algébrique. La détermination du \emph{genre} de cette relation est d’une importance capitale; je l’ai obtenue d’abord par des procédés analytiques, et plus simplement ensuite par la géométrie de situation.

Grâce à ces relations algébriques, il est possible d’utiliser les fonctions fuchsiennes pour l’étude des fonctions et des courbes algébriques. Ainsi, \emph{l’on peut exprimer les coordonnées des points d’une courbe algébrique par des fonctions fuchsiennes, c’est-à-dire uniformes, d’un même paramètre.} On peut alors se servir de ces expressions des coordonnées pour arriver à un certain nombre de théorèmes sur ces courbes. On peut s’en servir également pour exposer d’une façon plus simple la théorie des fonctions abéliennes.

Si, dans une intégrale abélienne de première espèce, on remplace la variable par une fonction fuchsienne de $z$, cette intégrale devient à son tour une fonction uniforme de $z$ dont on trouve aisément le développement analytique. Ainsi ces intégrales, qu’on savait déjà obtenir à l’aide des fonctions $\theta$, sont susceptibles d’une expression analytique entièrement différente, où entrent des transcendantes ne dépendant que d’une seule variable.

Mais ce n’est pas tout. Toute fonction fuchsienne peut être regardée comme provenant de l’inversion d’une équation du second ordre à coefficients algébriques, c’est-à-dire qu’on peut l’obtenir en regardant la variable $x$ comme fonction du rapport $z$ des intégrales de cette équation. Nos transcendantes nous fournissent donc immédiatement l’intégration d’une infinité d’équations linéaires que l’on peut appeler \emph{fuchsiennes}.

Pour que l’analogie avec les fonctions elliptiques fût complète, il faudrait que les autres propriétés de ces fonctions, telles que les lois d’addition, de multiplication et de transformation, pussent s’étendre aux nouvelles transcendantes.

La théorie de la transformation se généralise immédiatement, avec cette
\Folio{XIII}%
différence toutefois que le groupe des fonctions fuchsiennes étant beaucoup plus compliqué que celui des fonctions elliptiques, les cas à considérer sont beaucoup plus nombreux et variés. Ce qui en fait surtout l’intérêt, c’est qu’on peut s’en servir pour jeter quelque lumière sur la question de la réduction des intégrales abéliennes (59). J’y reviendrai plus loin.

Au contraire, le théorème d’addition ne peut pas s’étendre à toutes les fonctions fuchsiennes. Cela n’est possible que dans un cas particulier et pour une classe spéciale de ces transcendantes (61, 191). Je veux parler de ces fonctions fuchsiennes qui tirent leur origine de la considération des formes quadratiques ternaires indéfinies et sur lesquelles je reviendrai dans le paragraphe relatif à l’Arithmétique.

Les substitutions linéaires dont les coefficients ne sont plus réels, mais quelconques, peuvent aussi former des groupes discontinus que j’ai appelés \emph{kleinéens} (15, 16, 68). Pour démontrer l’existence de ces groupes, je rencontrais la même difficulté que pour les groupes fuchsiens, et il semblait au premier abord impossible d’appliquer la géométrie non euclidienne. Dans certains cas particuliers la difficulté était facile à surmonter; mais, dans le cas général, elle subsistait tout entière. J’imaginai alors un artifice qui me permît de me servir de la géométrie non euclidienne, non plus à deux, mais à trois dimensions, et je démontrai aisément l’existence des groupes kleinéens. Je n’avais plus qu’à appliquer les méthodes qui m’avaient réussi une première fois pour trouver une nouvelle catégorie de fonctions tout à fait analogues aux fonctions fuchsiennes. La seule différence digne d’être signalée est celle qui résulte de la forme du domaine à l’intérieur duquel ces fonctions existent. Ce domaine, au lieu d’être un cercle, est limité par une courbe non analytique qui n’a pas de rayon de courbure déterminé. Dans d’autres cas, ce domaine est limité par une infinité de circonférences.

Les fonctions fuchsiennes sont susceptibles d’un autre mode de généralisation : je veux parler des fonctions hyperfuchsiennes imaginées par M. \textsc{Picard}. Mais, comme elles ne peuvent guère s’appliquer aux équations différentielles proprement dites, je me réserve d’y revenir dans la deuxième Partie, consacrée à la théorie générale des fonctions.

Les résultats déjà obtenus faisaient dès lors pressentir quel intérêt il y aurait à déterminer les coefficients du groupe d’une équation linéaire en fonction des coefficients de l’équation elle-même (34, 36, 69). Ce problème n’était pas nouveau et il avait déjà fait l’objet des travaux de divers mathématiciens
\Folio{XIV}%
allemands, entre autres de MM. \textsc{Fuchs} et \textsc{Hamburger}. J’ai imaginé de nouvelles méthodes de calcul numérique, analogues à celles de ces savants, et j’ai reconnu qu’on pouvait varier ces procédés à l’infini. Mais ces méthodes ne nous apprennent rien, au point de vue de la théorie générale des fonctions, sur les propriétés des transcendantes, dont elles donnent seulement la valeur numérique. Il fallait chercher aussi à résoudre le problème à ce nouveau point de vue. J’ai obtenu dans cette voie divers résultats qui peuvent présenter quelque intérêt. Ainsi les coefficients du groupe considérés comme fonctions de certains coefficients de l’équation (les autres coefficients étant regardés comme constants) en sont des fonctions entières. J’ai étudié également les fonctions inverses qui, dans certains cas, sont uniformes.

Les résultats ainsi obtenus ne donnaient encore qu’une solution bien incomplète du problème que je m’étais proposé, c’est-à-dire de l’intégration des équations différentielles linéaires. Les équations que j’ai appelées plus haut \emph{fuchsiennes}, et qu’on peut intégrer par une simple inversion, ne sont que des cas très particuliers des équations linéaires du second ordre. On ne doit pas s’en étonner si l’on réfléchit un peu à l’analogie avec les fonctions elliptiques. Le procédé de l’inversion ne permet de calculer que les intégrales elliptiques de première espèce. Pour les intégrales de deuxième et troisième espèce, il faut procéder d’une autre manière.

Envisageons, par exemple, l’intégrale de deuxième espèce
\[
 u=\int_0^x \frac{x^2\,dx}{\sqrt{(1-x^2)(1-k^2x^2)}}.
\]

Pour l’obtenir, nous considérerons comme équation auxiliaire celle qui donne l’intégrale de première espèce
\[
 z=\int_0^x \frac{dx}{\sqrt{(1-x^2)(1-k^2x^2)}};
\]
d’où par inversion
\[
 x=\operatorname{sn} z.
\]

Remplaçant $x$ par $\operatorname{sn} z$, on trouve que $u$ est égal à une fonction uniforme de $z$, $\mathrm{Z}(z)$, qui augmente d’une constante quand $z$ augmente d’une période. On est donc conduit à employer ici un procédé analogue : étant donnée une équation linéaire $\mathrm{E}$ d’ordre quelconque, à coefficients algébriques en $x$, on se sert d’une équation auxiliaire $\mathrm{E}'$ du second ordre, et cette équation auxiliaire doit
\Folio{XV}%
être choisie de telle façon que $x$ soit fonction fuchsienne du rapport $z$ des intégrales de $\mathrm{E}'$ et que les intégrales de $\mathrm{E}$ soient des fonctions uniformes de $z$.

Est-il toujours possible de faire ce choix de manière à satisfaire à toutes ces conditions? Telle est la question qui se pose naturellement. Cela revient d’ailleurs à demander si, parmi les équations linéaires qui satisfont à certaines conditions, qu’il est inutile d’énoncer ici, il y a toujours une équation fuchsienne. Je suis parvenu à démontrer qu’on devait répondre affirmativement à cette question. Je ne puis expliquer ici en quoi consiste la méthode dont nous nous sommes servis d’abord, M. \textsc{Klein} et moi, dans l’étude de divers exemples particuliers; comment M. \textsc{Klein} a cherché à appliquer cette méthode dans le cas général, ni comment j’ai comblé les lacunes qui subsistaient encore dans la démonstration du géomètre allemand, en introduisant une théorie qui a les plus grandes analogies avec celle de la réduction des formes quadratiques (18, 19, 26, 27, 69).

On peut arriver au même résultat par une voie entièrement différente, comme l’ont reconnu divers savants. Il suffit de démontrer que l’équation
\[
 \Delta u=e^u
\]
admet toujours sur une surface de \textsc{Riemann} donnée une solution présentant des singularités données. M. \textsc{Picard} a donné le premier une démonstration de ce théorème; j’en ai donné une (174, 197) qui est entièrement différente et qui permet de compléter le résultat de M. \textsc{Picard} en l’étendant à un cas que ce géomètre avait laissé de côté et qui est important au point de vue de la théorie des fonctions fuchsiennes. C’est celui où l’un des sommets du polygone générateur se trouve sur le cercle fondamental.

Ainsi, l’équation auxiliaire $\mathrm{E}'$ existera toujours; mais il ne suffit pas de pouvoir démontrer son existence, il faut encore savoir la former. C’est là l’objet de la dernière Partie de mon Mémoire \emph{Sur les groupes des équations linéaires}. J’ai donné, dans cette dernière Partie, des procédés pour calculer les coefficients de l’équation $\mathrm{E}'$, non pas exactement, ce qui est impossible, mais avec une approximation aussi grande que l’on veut.

Si maintenant on considère le rapport $z$ des intégrales de cette équation auxiliaire, $x$ est une fonction fuchsienne de $z$ que j’appelle $f(z)$, et les intégrales de l’équation $\mathrm{E}$ sont des fonctions uniformes de $z$, qui subissent des transformations linéaires lorsque $z$ subit une transformation du groupe, de la même manière que la fonction $\mathrm{Z}(z)$ augmente d’une constante quand $z$ augmente
\Folio{XVI}%
d’une période (70). Ces fonctions uniformes jouent pour l’intégration de l’équation $\mathrm{E}$ le même rôle que la fonction $\mathrm{Z}(z)$ joue pour le calcul des intégrales elliptiques de seconde espèce. C’est pour cette raison que je les ai appelées \emph{zêtafuchsiennes}.

Ces fonctions zêtafuchsiennes sont évidemment susceptibles d’être mises sous la forme du quotient de deux séries ordonnées suivant les puissances croissantes de $z$. Ces deux séries sont convergentes à l’intérieur du cercle fondamental. Si la fonction $f(z)$ n’existe qu’à l’intérieur du cercle fondamental (ce que nous supposons), la variable $z$ ne peut \emph{jamais} sortir de ce cercle, en sorte que nos deux séries sont toujours convergentes. D’ailleurs, les coefficients de ces séries se calculent aisément par récurrence. A ce point de vue, on peut donc déjà dire que ces développements nous donnent l’intégration complète de l’équation $\mathrm{E}$, puisqu’ils sont toujours valables au lieu d’être limités à un domaine particulier. Je ne me suis cependant pas contenté de ce résultat, car li\Sic{h1016a} est possible de donner des fonctions zêtafuchsiennes des développements beaucoup plus satisfaisants pour l’esprit, parce que les termes sont liés les uns aux autres par une loi simple et que, par conséquent, le développement met en évidence les propriétés caractéristiques de ces fonctions. C’est ainsi que l’expression de $\operatorname{sn} z$ par les séries d’\textsc{Eisenstein} est beaucoup plus satisfaisante pour l’esprit (quoique moins convergente) que le développement de cette fonction suivant les puissances de $z$ et de $k^2$. C’est dans ce but que j’ai exprimé les fonctions zêtafuchsiennes, par le quotient de deux séries; le dénominateur est une série thêtafuchsienne et le numérateur est une série à termes rationnels, où l’expression du terme général est fort simple.

Ainsi, il est possible d’exprimer les intégrales des équations linéaires à coefficients algébriques, à l’aide des transcendantes nouvelles, de la même manière que l’on a exprimé, à l’aide des fonctions abéliennes, les intégrales des différentielles algébriques. D’ailleurs, ces dernières intégrales elles-mêmes sont susceptibles d’être obtenues aussi par l’intermédiaire des fonctions fuchsiennes, et l’on a ainsi une expression nouvelle, entièrement différente de celle où entrent les séries $\theta$ à plusieurs variables.

\Unit{an3}
\begin{headc}
\textbf{III. — Équations non linéaires (24, 48, 71).}
\end{headc}

Il resterait à faire pour les équations non linéaires ce que j’ai fait pour les équations linéaires, c’est-à-dire à trouver des développements des intégrales
\Folio{XVII}%
qui soient \emph{toujours} convergents. Je n’ai pu y parvenir; j’ai seulement reconnu que l’on peut, d’une infinité de manières, exprimer ces intégrales par des séries qui convergent pour toutes les valeurs réelles de la variable. Voici comment j’ai opéré (24, 77).

Je mets les équations différentielles sous la forme
\[
\frac{dx_1}{\mathrm{X}_1}=\frac{dx_2}{\mathrm{X}_2}=\cdots=\frac{dx_n}{\mathrm{X}_n},
\]
les $\mathrm{X}_i$ étant des polynomes entiers par rapport aux variables $x$. Cela est toujours possible. J’introduis ensuite une variable auxiliaire $s$ définie par l’équation
\[
\frac{dx_1}{\mathrm{X}_1}=\frac{dx_2}{\mathrm{X}_2}=\cdots=\frac{dx_n}{\mathrm{X}_n}=\frac{ds}{\mathrm{X}_1^2+\mathrm{X}_2^2+\cdots+\mathrm{X}_n^2+1}.
\]

Je puis alors démontrer que si $\alpha$ est convenablement choisi, les variables $x_i$ peuvent se développer suivant les puissances croissantes de
\[
\frac{e^{\alpha s}-1}{e^{\alpha s}+1},
\]
et que les développements restent valables pour toutes les valeurs réelles de $s$.

Si l’on applique ce qui précède au problème des trois corps, on verra que, quand $s$ varie de $-\infty$ à $+\infty$, $t$ varie de $-\infty$ à $+\infty$, de sorte que les développements restent convergents pour toutes les valeurs réelles du temps. Il n’y aurait d’exception que dans l’hypothèse, assez peu vraisemblable d’ailleurs, où deux corps viendraient se choquer à l’époque $t_0$, et les développements ne nous apprendraient rien sur ce qui se passerait après l’époque du choc; le problème d’ailleurs ne se pose même pas. Si de plus on \emph{suppose} que les éléments initiaux aient été choisis de telle sorte que les distances mutuelles restent constamment supérieures à une limite donnée, on peut remplacer la variable auxiliaire $s$ par le temps lui-même et développer suivant les puissances de
\[
\frac{e^{\alpha t}-1}{e^{\alpha t}+1}.
\]

Ainsi que je l’ai dit plus haut, je n’ai donné cette solution qu’à titre d’exemple. Une pareille intégration est d’un caractère bien différent et évidemment beaucoup moins satisfaisante pour l’esprit que l’intégration des équations linéaires par les fonctions fuchsiennes. Aussi y avait-il lieu de se demander si les méthodes qui avaient réussi pour les équations linéaires n’étaient pas
\Folio{XVIII}%
applicables à d’autres classes d’équations, quoiqu’elles ne le fussent pas dans le cas général.

Un peu de réflexion fait tout de suite comprendre quelle est la différence essentielle entre le cas général et celui des équations linéaires. Les équations linéaires n’ont qu’un nombre fini de points singuliers, tandis que les équations non linéaires en ont en général une infinité. On est donc amené à rechercher s’il n’existe pas d’autres classes d’équations dont les points singuliers soient en nombre fini.

M. \textsc{Fuchs} a publié, dans les \emph{Sitzungsberichte} de l’Académie de Berlin, un Mémoire où il expose les conditions nécessaires et suffisantes pour qu’une équation différentielle et, en particulier, pour qu’une équation du premier ordre n’ait qu’un nombre fini de points singuliers. On put croire un instant que l’on était sur la voie d’une nouvelle catégorie de transcendantes uniformes et d’une nouvelle classe d’équations intégrables.

Je fus donc amené à faire un examen plus approfondi de la question (48, 71); mais cet examen m’obligea à renoncer à l’espoir que j’avais conçu. Les équations du premier ordre qui satisfont aux conditions de M. \textsc{Fuchs}, ou bien se ramènent à l’équation de \textsc{Riccati} et par elle aux équations linéaires, ou bien sont intégrables par les fonctions elliptiques ou algébriques. On n’est donc jamais conduit à une classe réellement nouvelle d’équations intégrables. M. \textsc{Painlevé} a été plus heureux en passant aux équations d’ordre supérieur.

Quoi qu’il en soit, le résultat de M. \textsc{Fuchs} conserve encore son intérêt, puisqu’il nous fait connaître une catégorie d’équations différentielles intégrables algébriquement. Mais, en tout cas, le problème de l’intégration des équations non linéaires ne peut être regardé comme résolu.

\Unit{an4}
\begin{headc}
\textbf{IV. — Intégration des équations\\
par les fonctions algébriques et abéliennes (7, 10, 40, 124, 219, 221).}
\end{headc}

Bien que le problème de l’intégration des équations linéaires soit résolu dans le cas général par l’emploi de nos transcendantes nouvelles, ce résultat laisse subsister tout entier l’intérêt qui s’attache aux cas particuliers où l’intégration peut se faire au moyen de fonctions plus simples, telles que les fonctions algébriques, elliptiques et abéliennes. D’ailleurs les procédés d’intégration par les fonctions algébriques et elliptiques rentrent facilement dans la méthode générale qui comprend ainsi comme cas particuliers les procédés déjà
\Folio{XIX}%
connus.
Il en résulte que cette méthode jette quelque lumière sur les difficultés qui se rapportent à l’emploi des procédés particuliers. En ce qui concerne la recherche des cas d’intégrabilité algébrique, le premier problème à résoudre était de former les groupes d’ordre fini contenus dans le groupe linéaire. Ce résultat a été obtenu par M. \textsc{Jordan} il y a quelques années; mais je ne crois pas que ce savant ait démontré qu’à tout groupe d’ordre fini correspond une équation linéaire intégrable algébriquement. L’emploi des fonctions fuchsiennes m’a fait voir aisément (40) qu’à tout groupe d’ordre fini correspond, non pas une, mais une infinité d’équations dont les intégrales sont algébriques. Pénétrant ensuite plus profondément dans la question, j’ai cherché à quelles conditions une fonction algébrique dont on se donne le groupe de \textsc{Galois} satisfait à une équation linéaire d’ordre $p$. J’ai trouvé que certains déterminants dont les éléments s’expriment tantôt à l’aide des racines de l’unité, tantôt à l’aide des périodes des intégrales abéliennes de première espèce correspondant à la fonction algébrique considérée, devaient être nuls à la fois. D’autre part, on peut, sauf dans certains cas exceptionnels, trouver un système fondamental d’intégrales de première espèce, tel que les périodes normales de l’une quelconque d’entre elles soient des fonctions linéaires à coefficients entiers des périodes normales de la première. Je fus ainsi conduit à exprimer la condition cherchée sous la forme de certaines relations entre les périodes normales des intégrales de première espèce qu’on peut former avec la fonction algébrique considérée.

Au contraire, les procédés d’intégration par les fonctions abéliennes ne rentrent pas dans la méthode générale. On y est conduit en cherchant à généraliser les méthodes d’intégration par les fonctions elliptiques (10). On sait que la théorie des fonctions elliptiques permet de calculer les intégrales des équations linéaires du second ordre dans trois cas entièrement différents :

1\textsuperscript{o} Lorsque les coefficients étant rationnels, il y a trois points singuliers tels que la différence des racines des trois équations déterminantes soit respectivement $\frac12$, $\frac13$ et $\frac16$, ou bien $\frac12$, $\frac14$ et $\frac14$, ou bien encore $\frac13$, $\frac13$ et $\frac13$;

2\textsuperscript{o} Lorsque les coefficients étant rationnels, il y a quatre points singuliers tels que la différence des racines de chaque équation déterminante soit $\frac12$;

3\textsuperscript{o} Lorsque les coefficients étant doublement périodiques, les intégrales n’offrent d’autre singularité que des pôles.

\Folio{XX}%
M.
\textsc{Appell} a généralisé le troisième cas en montrant que, lorsque le groupe de l’équation linéaire se réduit à un faisceau, la dérivée logarithmique de certaines intégrales est algébrique et que l’intégration peut s’effectuer par les fonctions abéliennes. J’ai voulu de même généraliser le premier et le second cas.

Je suis arrivé ainsi à une infinité d’équations linéaires du troisième ordre à coefficients algébriques dont les intégrales s’expriment à l’aide des fonctions abéliennes de deux variables. De même, les fonctions abéliennes à $p$ variables permettent d’intégrer une infinité d’équations linéaires d’ordre $p+1$.

J’ai indiqué ensuite succinctement les principales propriétés des groupes de ces équations.

Je me suis préoccupé aussi de rechercher des cas où les équations non linéaires sont susceptibles d’intégration algébrique, mais je me suis restreint aux équations du premier ordre et du premier degré.

La voie avait été ouverte par M. \textsc{Darboux}. Je l’ai suivie à mon tour dans deux Mémoires insérés aux \emph{Rendiconti del Circolo Matematico di Palermo} (219, 221). Le problème doit se poser ainsi : étant donnée une équation différentielle, reconnaître, par un nombre fini d’opérations, si elle est ou non intégrable algébriquement. Ce problème pourrait évidemment être regardé comme résolu si l’on savait déterminer une limite supérieure du degré de l’intégrale générale, si on la suppose algébrique.

Après avoir donné un certain nombre de relations numériques entre le degré de l’intégrale générale, son genre, le nombre des points singuliers des diverses espèces, le nombre des valeurs remarquables pour lesquelles la courbe algébrique qui représente l’intégrale générale se décompose et les degrés des composantes, je résous le problème dans un cas particulier, celui où les deux entiers caractéristiques relatifs à tous les cols sont égaux à 1.

Dans le cas général, je n’ai obtenu que des résultats partiels; j’ai par exemple limité le nombre des valeurs remarquables pour lesquelles notre courbe se décompose et le nombre des composantes; mais il y a encore deux entiers qui jouent un rôle dans le problème et qui restent inconnus, ce qui m’empêche de limiter le degré, sauf dans certains cas particuliers.

Quand on veut aller plus loin, les inégalités algébriques dont je me suis servi ne peuvent plus suffire et les difficultés à vaincre sont d’une nature pour ainsi dire arithmétique; c’est ce que je montre sur un exemple simple où ces difficultés peuvent être surmontées grâce à l’emploi des fonctions elliptiques.

\Folio{XXI}%
Je termine par une étude de ce qui se passe dans le voisinage de certains points singuliers. Dans le voisinage d’un nœud quelconque, on peut trouver deux séries infinies $\mathrm{X}_1$ et $\mathrm{X}_2$ procédant suivant les puissances des variables et qui, égalées à zéro, fournissent deux solutions particulières de l’équation différentielle. On voit alors que l’intégrale générale si elle est algébrique se réduit à une fonction rationnelle homogène de deux puissances entières de $\mathrm{X}_1$ et $\mathrm{X}_2$. Or à chaque nœud correspondra une semblable expression de notre intégrale générale. Si nous égalons deux de ces expressions, la discussion de l’égalité ainsi obtenue, discussion où s’introduisent les fonctions fuchsiennes, conduit à plusieurs résultats importants.

\Unit{an5}
\begin{headc}
\textbf{V. — Courbes définies par les équations différentielles\\
(3, 20, 23, 74, 75, 76, 77).}
\end{headc}

Alors même qu’on parviendrait à faire pour une équation quelconque ce que j’ai fait pour les équations linéaires, c’est-à-dire à trouver des développements des intégrales valables dans toute l’étendue du plan, ce ne serait pas une raison pour laisser de côté les résultats que l’on peut obtenir par d’autres méthodes, car il peut arriver que ces méthodes nous fassent découvrir certaines particularités que les développements ne mettraient pas immédiatement en évidence. C’est ce qui m’a décidé à me placer à un point de vue nouveau et je ne saurais mieux le faire comprendre qu’en reproduisant ce que j’écrivais au moment où je commençais ces recherches\footnote{\emph{Journal de Liouville}, 3\textsuperscript{e} série, t. VII.} :

\begin{quote}
\og Il est donc nécessaire d’étudier les fonctions définies par des équations différentielles en elles-mêmes et sans chercher à les ramener à des fonctions plus simples, ainsi qu’on a fait pour les fonctions algébriques, qu’on avait cherché à ramener à des radicaux et qu’on étudie maintenant directement, ainsi qu’on a fait pour les intégrales de différentielles algébriques, qu’on s’est efforcé longtemps d’exprimer en termes finis.

Rechercher quelles sont les propriétés des équations différentielles est donc une question du plus haut intérêt. On a déjà fait un premier pas dans cette voie en étudiant la fonction proposée \emph{dans le voisinage d’un des points du plan}. Il s’agit aujourd’hui d’aller plus loin et d’étudier cette fonction \emph{dans toute
\Folio{XXII}%
l’étendue du plan}. Dans cette recherche, notre point de départ sera évidemment ce que l’on sait déjà de la fonction étudiée \emph{dans une certaine région du plan}.

L’étude complète d’une fonction comprend deux parties : 1\textsuperscript{o} partie qualitative (pour ainsi dire), ou étude géométrique de la courbe définie par la fonction; 2\textsuperscript{o} partie quantitative, ou calcul numérique des valeurs de la fonction.

Ainsi, par exemple, pour étudier une équation algébrique, on commence par rechercher, à l’aide du théorème de \textsc{Sturm}, quel est le nombre des racines réelles : c’est la partie qualitative; puis on calcule la valeur numérique de ces racines, ce qui constitue l’étude quantitative de l’équation. De même, pour étudier une courbe algébrique, on commence par \emph{construire} cette courbe, comme on dit dans les cours de Mathématiques spéciales, c’est-à-dire qu’on cherche quelles sont les branches de courbe fermées, les branches infinies, etc. Après cette étude qualitative de la courbe, on peut en déterminer exactement un certain nombre de points.

C’est naturellement par la partie qualitative qu’on doit aborder la théorie de toute fonction et c’est pourquoi le problème qui se présente en premier lieu est le suivant : \emph{Construire les courbes définies par des équations différentielles}.

Cette étude qualitative, quand elle sera faite complètement, sera de la plus grande utilité pour le calcul numérique de la fonction, et elle y conduira d’autant plus facilement que l’on connaît déjà des séries convergentes qui représentent la fonction cherchée dans une certaine région du plan, et que la principale difficulté qui se présente est de trouver un guide sûr pour passer d’une région où la fonction est représentée par une série à une autre région du plan où elle est exprimable par une série différente\footnote{Ces considérations m’ont effectivement servi de guide dans des recherches relatives au calcul numérique de la fonction (24).}.

D’ailleurs cette étude qualitative aura par elle-même un intérêt de premier ordre. Diverses questions fort importantes d’Analyse et de Mécanique peuvent en effet s’y ramener. Prenons, par exemple, le problème des trois corps : ne peut-on pas se demander si l’un des corps restera toujours dans une certaine région du ciel ou bien s’il pourra s’éloigner indéfiniment; si la distance de deux corps augmentera, ou diminuera à l’infini, ou bien si elle restera comprise entre certaines limites? Ne peut-on pas se poser mille questions de ce genre, qui seront toutes résolues quand on saura construire qualitativement les trajectoires des trois corps? Et, si l’on considère un nombre plus grand de
\Folio{XXIII}%
corps, qu’est-ce que la question de l’invariabilité des éléments des planètes, sinon une véritable question de géométrie qualitative, puisque faire voir que le grand axe n’a pas de variations séculaires, c’est montrer qu’il oscille constamment entre certaines limites.

Tel est le vaste champ de découvertes qui s’ouvre devant les géomètres. Je n’ai pas eu la prétention de le parcourir tout entier, mais j’ai voulu du moins en franchir les frontières, et je me suis restreint à un cas très particulier, celui qui se présente d’abord tout naturellement, c’est-à-dire à l’étude des équations différentielles du premier ordre et du premier degré. \fg{}
\end{quote}

Je commençai donc mes recherches (3, 74) par l’étude des courbes définies par les équations différentielles de la forme
\begin{equation*}
\frac{dx}{\mathrm{X}}=\frac{dy}{\mathrm{Y}},
\tag{1}
\end{equation*}
où $\mathrm{X}$ et $\mathrm{Y}$ sont des polynomes entiers en $x$ et $y$, et je reconnus d’abord que ces courbes pouvaient présenter la forme de courbes fermées ou celle de spirales. Je démontrai également le théorème suivant :

\begin{quote}
\emph{Si une courbe définie par une équation de la forme (1) n’a pas de point d’arrêt et ne coupe aucune courbe algébrique qu’en un nombre fini de points réels, elle est une courbe fermée.}
\end{quote}

Pour pousser plus loin l’étude de la forme de ces courbes, j’ai dû commencer par rechercher ce qui se passe dans le voisinage d’un point singulier quelconque. En réalité, le problème était résolu par les travaux antérieurs de MM. \textsc{Briot} et \textsc{Bouquet} et par les miens (\emph{Journal de l’École Polytechnique}, XLV\textsuperscript{e} Cahier, et Thèse inaugurale), mais j’avais à approprier la solution à mon nouveau but; dans les Mémoires que je viens de citer, et où je me plaçais au point de vue de la théorie des fonctions, j’attachais une égale importance au réel et à l’imaginaire. Pour mon but nouveau de géométrie qualitative, le réel seul m’intéressait et je devais faire une discussion spéciale qui me conduisit à distinguer quatre sortes de points singuliers (sans parler de points singuliers plus compliqués qui ne se présentent que dans certains cas particuliers et qui peuvent être regardés comme composés de plusieurs points singuliers simples confondus).

J’ai donné à ces quatre sortes les noms suivants

\Folio{XXIV}%
1\textsuperscript{o} Les \emph{cols}, par lesquels passent deux courbes définies par l’équation et deux seulement;

2\textsuperscript{o} Les \emph{nœuds}, où viennent se croiser une infinité de courbes définies par l’équation;

3\textsuperscript{o} Les \emph{foyers}, autour desquels ces courbes tournent en s’en rapprochant sans cesse à la façon d’une spirale logarithmique;

4\textsuperscript{o} Les \emph{centres}, autour desquels ces courbes se présentent sous la forme de cycles fermés s’enveloppant mutuellement et enveloppant le centre. (On ne rencontre les centres que dans des cas très exceptionnels.)

J’ai étudié ensuite la distribution de ces divers points singuliers dans le plan. J’ai montré ainsi qu’il y en avait toujours (à distance finie ou infinie) et qu’il y avait une relation simple entre les nombres des cols, des foyers et des centres\Sic{h1024a} et que, sur la courbe $\mathrm{X}=0$, les cols et les nœuds ou foyers se succédaient alternativement.

Ces problèmes résolus, je me suis occupé des contacts que peut avoir une courbe algébrique donnée avec les courbes définies par l’équation (1) et j’ai vu que, dans un très grand nombre de cas, il existe des branches de courbes fermées qui ne touchent en aucun point aucune des courbes qui satisfont à notre équation différentielle. Je les ai appelées \emph{cycles sans contact} (75).

Il est facile de comprendre l’importance de la détermination des cycles sans contact; on voit aisément, en effet, qu’une courbe définie par l’équation (1) ne peut rencontrer un pareil cycle en plus d’un point. Si donc on imagine un point mobile décrivant notre courbe, dès qu’il sera sorti d’un cycle sans contact, il n’y pourra plus rentrer. En d’autres termes, si ce point a occupé une fois une position donnée, il ne pourra plus jamais y revenir, ni même revenir dans le voisinage immédiat de cette position. Les coordonnées du point n’oscilleront pas entre certaines limites et ne pourront être représentées par des séries trigonométriques, de sorte que, si l’on voulait appliquer à la trajectoire de ce point mobile le même langage qu’emploient les astronomes pour les orbites des planètes, il faudrait dire que l’orbite de ce point est \emph{instable}.

Outre les cycles sans contact, il y a un autre genre de courbes fermées qui jouent un rôle capital dans cette théorie : ce sont les \emph{cycles limites}. J’appelle ainsi les courbes fermées qui satisfont à notre équation différentielle et dont les autres courbes définies par la même équation se rapprochent asymptotiquement sans jamais les atteindre. Cette seconde notion n’est pas moins importante que
\Folio{XXV}%
la première. Supposons, en effet, que l’on ait tracé un cycle limite; il est clair que le point mobile dont nous parlions plus haut ne pourra jamais le franchir et qu’il restera toujours à l’intérieur de ce cycle, ou toujours à l’extérieur. Il est vrai que les cycles limites sont en général des courbes transcendantes qu’on ne saurait tracer exactement. Mais on peut souvent tracer deux courbes algébriques fermées, concentriques l’une à l’autre, déterminant une sorte d’anneau, de telle façon qu’on peut distinguer dans le plan trois régions, l’intérieur de l’anneau, la région annulaire et l’extérieur de l’anneau. Supposons que l’on ait démontré d’une manière quelconque que le cycle limite se trouve dans la région annulaire; on sera certain alors que, si notre point mobile est à l’intérieur de l’anneau, il ne pourra jamais aller à l’extérieur de cet anneau. On peut donc, malgré l’\emph{instabilité} de ce point mobile, assigner des limites supérieures à ses coordonnées.

Je reconnus ensuite qu’on pouvait dans tous les cas sillonner le plan par une infinité de courbes fermées, s’enveloppant mutuellement et rappelant par leur forme et leur disposition les courbes de niveau d’un plan topographique. Pour poursuivre cette comparaison, je dirai que, dans ce plan topographique, les sommets et les fonds seraient représentés par les nœuds et les foyers, et les cols par les points singuliers que j’ai appelés plus haut de ce nom. Parmi ces courbes fermées, les unes sont des cycles sans contact, les autres sont des cycles limites. A part ces cycles limites, les courbes définies par notre équation différentielle sont des spirales se rapprochant asymptotiquement des points singuliers et des cycles limites.

Après avoir démontré que le nombre des cycles limites est fini, sauf dans certains cas exceptionnels, j’ai donné une méthode générale pour déterminer ce nombre et pour tracer des régions annulaires dans lesquelles se trouve un cycle limite, et un seul.

A la fin du Mémoire, j’ai donné plusieurs exemples d’applications de cette méthode. Je citerai seulement le dernier de ces exemples, celui de l’équation
\[
\frac{dx}{-y+x(x^2+y^2-2x-3)(x^2+y^2-2x-8)}=
\frac{dy}{x+y(x^2+y^2-2x-3)(x^2+y^2-2x-8)}.
\]

J’ai divisé le plan en quatre régions, limitées par les trois cercles\footnote{De telle façon que la première région soit intérieure au premier des cercles (2), la deuxième comprise entre le premier et le deuxième de ces cercles, la troisième comprise entre le deuxième et le troisième, et la quatrième région extérieure au troisième cercle.}
\begin{equation*}
 x^2+y^2=1,\qquad x^2+y^2=2x+5,5,\qquad x^2+y^2=16,
\tag{2}
\end{equation*}
\Folio{XXVI}%
qui s’enveloppent mutuellement. De ces quatre régions, la deuxième et la troisième contiennent un cycle limite et n’en contiennent qu’un, les deux autres n’en contiennent pas. Il suit de là que si, à l’origine des temps, notre point mobile est à l’intérieur du premier des cercles (2), il ne pourra jamais sortir du second et que, s’il est à l’intérieur du second, il ne pourra jamais sortir du troisième.

Il y a un cas particulier qui mérite de fixer l’attention, bien qu’il ne se présente que très exceptionnellement : c’est celui où toutes les courbes définies par l’équation (1) sont des courbes fermées qui s’enveloppent mutuellement à la façon des courbes de niveau d’un plan topographique. C’est là le seul cas où, pour employer de nouveau une comparaison empruntée à l’Astronomie, le point mobile dont il a été question plus haut a une orbite \emph{stable}. C’est le seul cas, en effet, où l’on ne puisse pas sillonner le plan de cycles sans contact (76).

Pour que ce cas particulier se présente, il faut une infinité de conditions, et l’on pourrait croire d’abord qu’il est impossible de reconnaître si elles sont toutes remplies à la fois. Cela est, au contraire, le plus souvent très facile, et l’on démontre \emph{a priori} que ces conditions doivent être toutes satisfaites, dans un certain nombre de cas et, en particulier, quand on a
\[
\frac{d\mathrm{X}}{dx}+\frac{d\mathrm{Y}}{dy}=0.
\]

J’ai appliqué ces principes à une équation différentielle rencontrée par \textsc{Delaunay} dans la théorie de la Lune.

J’abordai ensuite (20, 76) l’étude des équations du premier ordre et de degré supérieur de la forme suivante :
\begin{equation*}
\mathrm{F}\left(x,y,\frac{dy}{dx}\right)=0,
\tag{3}
\end{equation*}
$\mathrm{F}$ désignant un polynome entier en $x$, $y$ et $\frac{dy}{dx}$. Pour étudier plus facilement cette équation, j’emploie trois variables auxiliaires $\xi$, $\eta$, $\zeta$, liées aux variables primitives, de telle façon que $x$, $y$ et $\frac{dy}{dx}$ soient des fonctions rationnelles de $\xi$, $\eta$ et $\zeta$, et je considère ces trois variables comme les coordonnées d’un point dans l’espace. L’équation (3) signifie alors que ce point est situé sur une certaine surface algébrique. J’ai soin de choisir mes nouvelles variables, de telle
\Folio{XXVII}%
façon que cette surface n’ait pas de nappes infinies et se réduise à un certain nombre de nappes fermées. J’envisage en particulier une de ces nappes, que j’appelle $\mathrm{S}$. Grâce aux conventions faites, par chaque point non singulier de $\mathrm{S}$ passera une courbe définie par l’équation (3) et une seule. Quant aux points singuliers, ils se subdivisent en cols, en foyers, en nœuds et en centres et jouissent des mêmes propriétés que les points que j’ai appelés plus haut de ces noms.

Une notion qui joue ici un rôle capital, c’est le \emph{genre} de la nappe $\mathrm{S}$. Je dirai que cette nappe est de genre $0$, si elle est convexe à la façon d’une sphère; de genre $1$, si elle présente un \emph{trou} à la façon d’un tore; de genre $2$, si elle présente deux trous, etc.

J’ai démontré une relation très simple entre le genre de cette nappe et le nombre des cols, des foyers et des nœuds qui s’y trouvent. C’est la généralisation d’une relation dont j’ai parlé plus haut et qui s’applique aux équations du premier ordre et de premier degré.

La suite de la discussion est d’ailleurs tout à fait la même que pour les courbes définies par l’équation (1), c’est-à-dire par une équation du premier degré. La nappe $\mathrm{S}$ est sillonnée d’une infinité de courbes fermées, qui sont des cycles sans contact ou des cycles limites; il y a toutefois une différence essentielle sur laquelle je désirerais appeler l’attention. Supposons, par exemple, que la nappe $\mathrm{S}$ soit un tore et qu’un cercle méridien de ce tore soit un cycle sans contact; contrairement à ce que nous avons remarqué dans le cas des équations du premier degré, rien ne s’oppose à ce qu’une courbe définie par notre équation différentielle vienne couper ce cercle méridien en plusieurs points et même en une infinité de points. Si cela arrive et qu’un point mobile décrive cette courbe en partant d’une position initiale donnée, il finira toujours par revenir dans une position aussi voisine qu’on le voudra de cette position initiale. On pourra donc dire que ce point mobile décrit une trajectoire \emph{stable}.

Ainsi la stabilité qui, lorsqu’il s’agissait des équations du premier degré, ne se présentait que dans des cas très particuliers, n’est plus une exception quand il s’agit d’équations de degré supérieur.

D’ailleurs les points, en nombre infini, où le point mobile vient successivement rencontrer le cercle méridien, jouissent d’une propriété arithmétique inattendue.

Appelons $\mu$ un certain nombre incommensurable; appelons $\mathrm{M}_i$ le point où le point mobile vient rencontrer pour la $i^{\text{ième}}$ fois le cercle méridien. Cherchons
\Folio{XXVIII}%
dans quel ordre circulaire ces points $\mathrm{M}_i$ se rencontrent sur ce cercle. \emph{Cet ordre sera le même que celui des nombres $\mu i-\mathrm{E}(\mu i)$.}

Passons maintenant (23, 77) aux équations du second ordre, que j’écrirai sous la forme suivante :
\begin{equation*}
\frac{dx}{\mathrm{X}}=\frac{dy}{\mathrm{Y}}=\frac{dz}{\mathrm{Z}}.
\tag{4}
\end{equation*}
$\mathrm{X}$, $\mathrm{Y}$ et $\mathrm{Z}$ désignant des polynomes entiers en $x$, $y$ et $z$, et les variables $x$, $y$ et $z$ étant regardées comme les coordonnées d’un point dans l’espace. Nous pouvons alors étudier les courbes qui satisfont à ces équations et que j’appellerai les courbes $\mathrm{C}$, et nous verrons que par chaque point de l’espace vient passer une courbe $\mathrm{C}$ et une seule, si toutefois on excepte les points singuliers, c’est-à-dire les points d’intersection des trois surfaces
\begin{equation*}
\mathrm{X}=0,\qquad \mathrm{Y}=0,\qquad \mathrm{Z}=0.
\tag{5}
\end{equation*}

L’étude de ces points singuliers s’imposait tout d’abord. Je reconnus qu’il y en a de quatre sortes (sans parler des points singuliers qui ne se rencontrent que très exceptionnellement, par exemple les centres) :

1\textsuperscript{o} Les \emph{nœuds}, où viennent converger toutes celles des courbes $\mathrm{C}$ qui passent assez près du point singulier;

2\textsuperscript{o} Les \emph{cols}, où viennent converger une infinité de ces courbes dont l’ensemble forme une surface et où passe, en outre, une autre courbe satisfaisant à l’équation et non située sur cette surface;

3\textsuperscript{o} Les \emph{foyers}, où passe une courbe $\mathrm{C}$ et une seule, pendant que les autres courbes se rapprochent asymptotiquement du point singulier à la façon des spirales;

4\textsuperscript{o} Les \emph{cols foyers}, par lesquels passe une courbe $\mathrm{C}$ et une seule, pendant qu’une infinité d’autres, dont l’ensemble forme une surface, se rapprochent asymptotiquement du point singulier.

J’ai étudié également le cas où les trois surfaces (5) ont une courbe commune qui devient alors une \emph{ligne singulière}. J’ai reconnu que les différents points d’une ligne singulière ont des propriétés analogues à celles des points singuliers ordinaires dont nous venons de parler.

Dans le cas des équations du premier ordre, nous avons trouvé une relation entre les nombres des points singuliers des diverses espèces. Il n’en existe
\Folio{XXIX}%
pas de pareille pour les équations du second ordre. Une analyse approfondie montre qu’il doit y en avoir pour toutes les équations d’ordre impair, et qu’au contraire, les équations d’ordre pair n’en possèdent pas.

Néanmoins un assez grand nombre de propriétés des équations du premier ordre s’étendent à celles du second. Les surfaces sans contact sont tout à fait analogues aux cycles sans contact, et l’on peut démontrer par exemple, qu’à l’intérieur de toute surface sans contact (si elles ne sont pas triplement connexes) il y a toujours des points singuliers.

On a vu, plus haut, que c’est l’étude des points singuliers des équations du premier ordre qui nous a fait connaître les principales propriétés des courbes définies par ces équations; au contraire, la théorie des points singuliers des équations du second ordre ne saurait suffire à elle seule pour nous faire pénétrer aussi profondément dans la connaissance des courbes $\mathrm{C}$. Il faut introduire, en outre, une notion nouvelle qui joue, dans une certaine mesure, le même rôle que les points singuliers. Soient $\mathrm{C}_0$ une courbe \emph{fermée} quelconque satisfaisant à notre équation, et $\mathrm{D}$ un domaine comprenant tous les points suffisamment voisins de $\mathrm{C}_0$; nous pouvons étudier la forme et la position générale des courbes $\mathrm{C}$ à l’intérieur de ce domaine. On reconnaîtra ainsi, indépendamment d’un grand nombre de cas moins importants, quatre cas principaux, qui sont les suivants :

1\textsuperscript{o} On peut faire passer par la courbe $\mathrm{C}_0$ deux surfaces que l’on peut sillonner par une infinité de courbes $\mathrm{C}$ satisfaisant aux équations (4). Les autres courbes $\mathrm{C}$, après être entrées dans le domaine $\mathrm{D}$ et s’être rapprochées de $\mathrm{C}_0$, s’en éloignent ensuite et finissent par sortir du domaine. Je n’ai rien à ajouter sur ce premier cas, qui nous apprend peu de chose sur les propriétés de nos courbes.

2\textsuperscript{o} On peut construire une surface $\mathrm{S}$ présentant une forme annulaire analogue à celle du tore, et à l’intérieur de laquelle se trouve la courbe $\mathrm{C}_0$, de la même façon que le cercle, lieu des centres des cercles méridiens, se trouve à l’intérieur d’un tore. De plus, cette surface $\mathrm{S}$ n’est tangente en aucun point, à aucune des courbes $\mathrm{C}$ : c’est une surface sans contact. Considérons un point mobile décrivant une courbe $\mathrm{C}$; dès qu’il sera sorti de la surface $\mathrm{S}$, il n’y pourra plus rentrer; nous avons donc \emph{instabilité}, et cela semble être ici le cas général.

3\textsuperscript{o} On peut construire une surface $\mathrm{S}$ analogue à celle dont nous venons de parler; mais elle ne sera pas une surface sans contact, elle sera au contraire
\Folio{XXX}%
sillonnée par une infinité de courbes $\mathrm{C}$. Alors, si notre point mobile est situé sur la surface $\mathrm{S}$, il y restera toujours; de plus, s’il part d’une position initiale quelconque, il finira toujours par revenir aussi près que l’on veut de cette position. Son orbite est donc \emph{stable}.

4\textsuperscript{o} Dans le quatrième cas enfin, le point mobile peut aller aussi près que l’on veut d’un point \emph{quelconque} du domaine $\mathrm{D}$ et, s’il part d’une position initiale donnée, il finira toujours par revenir aussi près que l’on veut de cette position. Dans ce sens, il y a donc \emph{stabilité}, et la démonstration de cette stabilité serait complète, si l’on savait assigner des limites aux coordonnées du point mobile.

Malheureusement, mes méthodes ne me permettent presque jamais de distinguer le troisième cas du quatrième, ni, dans le quatrième, de trouver les limites entre lesquelles les coordonnées du point mobile restent comprises. C’est là une lacune importante que jusqu’ici j’ai vainement essayé de combler.

Ce troisième et ce quatrième cas ne se présentent que si $\mathrm{X}$, $\mathrm{Y}$ et $\mathrm{Z}$ satisfont à une infinité de conditions, de sorte qu’ils semblent d’abord très exceptionnels. Ils ont néanmoins une grande importance pratique. On peut d’ailleurs démontrer qu’ils se présenteront toujours si le dernier multiplicateur $\mathrm{M}$, défini par l’équation
\[
\frac{d(\mathrm{MX})}{dx}+\frac{d(\mathrm{MY})}{dy}+\frac{d(\mathrm{MZ})}{dz}=0,
\]
est toujours uniforme et positif dans le domaine considéré. Or, cette circonstance se rencontre précisément dans la plupart des applications.

Pour étendre les résultats précédents aux équations d’ordre supérieur au second, il faut renoncer à la représentation géométrique qui nous a été si commode, à moins d’employer le langage de l’hypergéométrie à $n$ dimensions. Mais ce langage est si peu familier à la plupart des géomètres qu’on perdrait ainsi les principaux avantages que l’on peut attendre de la représentation en question. Les résultats n’en subsistent pas moins, et l’on retrouve les quatre cas dont nous avons parlé plus haut. Ce qu’il y a de remarquable, c’est que le troisième et le quatrième cas, c’est-à-dire ceux qui correspondent à la stabilité, se rencontrent précisément dans les équations générales de la Dynamique. Cette circonstance doit nous faire d’autant plus désirer de voir se combler la lacune que j’ai signalée plus haut.

Pour aller plus loin, il me fallait créer un instrument destiné à remplacer
\Folio{XXXI}%
l’instrument géométrique qui me faisait défaut quand je voulais pénétrer dans l’espace à plus de trois dimensions. C’est la principale raison qui m’a engagé à aborder l’étude de l’Analysis situs; mes travaux à ce sujet seront exposés plus loin dans un paragraphe spécial.

J’ai poursuivi ensuite mes recherches sur les courbes définies par les équations différentielles, mais les résultats nouveaux que j’ai obtenus se rapportant avant tout à la Mécanique céleste seront exposés dans la quatrième Partie de cette Notice\footnote{Les autres parties de cette Analyse, faite par H. Poincaré, précéderont, dans les volumes suivants des Œuvres de H. Poincaré, l’ensemble des Mémoires qui y correspondent.\par\hfill J. D.}.

\Folio{XXXII}%
\Unit{anb}
\begin{headc}
{\large BIBLIOGRAPHIE DE LA PREMIÈRE PARTIE :}\\[1em]
{\Large ÉQUATIONS DIFFÉRENTIELLES}\\[1em]
{de l’Analyse des Travaux scientifiques de Henri Poincaré, faite par lui-même.}
\end{headc}
\shortline

\begin{headu}
{\scshape I. — Généralités.}
\end{headu}

\begin{description}[leftmargin=3.4em,labelwidth=2.8em,style=nextline]
\item[64.] Sur les propriétés des fonctions définies par des équations aux différences partielles\Sic{h1032a} (\emph{Thèse inaugurale}, Paris, Gauthier-Villars, 1879).
\item[78.] Note sur les propriétés des fonctions définies par les équations différentielles (\emph{Journal de l’École Polytechnique}, XLV\textsuperscript{e} Cahier, 1878, p. 13-26).
\item[83.] Sur les équations linéaires aux différentielles ordinaires et aux différences finies (\emph{American Journal of Mathematics}, vol. VII, n\textsuperscript{o} 3, 1885, 56 pages).
\item[57.] Sur les intégrales irrégulières des équations linéaires (\emph{Comptes rendus des séances de l’Académie des Sciences}, 9 et 16 novembre 1885).
\item[73.] Sur les intégrales irrégulières des équations linéaires (\emph{Acta mathematica}, t. VIII, 1786\Sic{h1032b}, p. 295-344).
\item[182.] Remarques sur les intégrales irrégulières des équations linéaires (réponse à M. Thomé) (\emph{Acta mathematica}, t. 10).
\item[278.] \emph{Les méthodes nouvelles de la mécanique céleste}, t. I, chap. II (Paris, Gauthier-Villars, 1892).
\end{description}

\begin{headc}
{\scshape II. — Fonctions fuchsiennes.}
\end{headc}

\begin{description}[leftmargin=3.4em,labelwidth=2.8em,style=nextline]
\item[6.] Sur les fonctions fuchsiennes (\emph{Comptes rendus des séances de l’Académie des Sciences}, 14 et 21 février 1881).
\item[9.] Sur une nouvelle application et quelques propriétés importantes des fonctions fuchsiennes (\emph{Ibid.}, 4 avril 1881).
\item[11.] Sur les fonctions fuchsiennes (\emph{Ibid.}, 18 avril 1881).
\item[13.] Sur les fonctions fuchsiennes (\emph{Ibid.}, 23 et 30 mai 1881).
\item[15.] Sur les fonctions fuchsiennes (\emph{Ibid.}, 27 juin 1881).
\item[16.] Sur les groupes kleinéens (\emph{Ibid.}, 11 juillet 1881).
\item[17.]
\Folio{XXXIII}%
Sur une fonction analogue aux fonctions modulaires (\emph{Ibid.}, 18 juillet 1881).
\item[18.] Sur les fonctions fuchsiennes (\emph{Ibid.}, 8 août 1881).
\item[19.] Sur les fonctions fuchsiennes (\emph{Ibid.}, 17 octobre 1881).
\item[22.] Sur les fonctions fuchsiennes (\emph{Ibid.}, 23 janvier 1882).
\item[25.] Sur les groupes discontinus (\emph{Ibid.}, 27 mars 1882).
\item[26.] Sur les fonctions fuchsiennes (\emph{Ibid.}, 10 avril 1882).
\item[27.] Sur les fonctions fuchsiennes (\emph{Ibid.}, 24 avril 1882).
\item[28.] Sur une classe d’invariants relatifs aux équations linéaires (\emph{Ibid.}, 22 mai 1882).
\item[30.] Sur les fonctions fuchsiennes (\emph{Ibid.}, 9 octobre 1882).
\item[34.] Sur les groupes des équations linéaires (\emph{Ibid.}, 12 mars 1883).
\item[36.] Sur les groupes des équations linéaires (\emph{Ibid.}, 30 avril 1883).
\item[37.] Sur les fonctions fuchsiennes (\emph{Ibid.}, 21 mai 1883).
\item[59.] Sur la transformation des fonctions fuchsiennes et la réduction des intégrales abéliennes (\emph{Ibid.}, 4 janvier 1886).
\item[61.] Sur les fonctions fuchsiennes et les formes quadratiques ternaires indéfinies (\emph{Ibid.}, 29 mars 1886).
\item[65.] Théorie des groupes fuchsiens (\emph{Acta mathematica}, t. I, 1882, p. 1-62).
\item[66.] Mémoire sur les fonctions fuchsiennes (\emph{Acta mathematica}, t. I, 1883, p. 193-294).
\item[68.] Mémoire sur les groupes kleinéens (\emph{Acta mathematica}, t. III, 1883, p. 49-92).
\item[69.] Sur les groupes des équations linéaires (\emph{Acta mathematica}, t. IV, 1884, p. 201-312).
\item[70.] Mémoire sur les fonctions zêtafuchsiennes (\emph{Acta mathematica}, t. V, 1884, p. 209-278).
\item[101.] Sur les fonctions uniformes qui se reproduisent par des substitutions linéaires (\emph{Mathematische Annalen}, Bd XXX\Sic{h1033a}, 1882, p. 553-564; Bd XX, 1882, p. 52-53).
\item[104.] Mémoire pour le concours du Grand Prix des Sciences mathématiques, 1880.

« Perfectionner en quelque point important la théorie des équations différentielles linéaires à une seule variable indépendante. »

Ce Mémoire, qui a obtenu une mention très honorable, n’a pas été publié sous sa forme primitive.
\item[174.] Les fonctions fuchsiennes et l’équation $\Delta u=e^u$ (\emph{Comptes rendus des séances de l’Académie des Sciences}, t. 76\Sic{h1033b}, 1898, p. 627).
\item[191.]
\Folio{XXXIV}%
Les fonctions fuchsiennes et l’Arithmétique (\emph{Journal de Mathématiques pures et appliquées} [Journal de Liouville], 4\textsuperscript{e} série, 1887).
\item[197.] Les fonctions fuchsiennes et l’équation $\Delta u=e^u$ (\emph{Journal de Mathématiques pures et appliquées}, 5\textsuperscript{e} série, t. IV, 1898).
\end{description}

\begin{headc}
{\scshape III. — Équations non linéaires.}
\end{headc}

\begin{description}[leftmargin=3.4em,labelwidth=2.8em,style=nextline]
\item[24.] Sur l’intégration des équations différentielles par les séries (\emph{Comptes rendus des séances de l’Académie des Sciences}, 27 février 1882).
\item[48.] Sur un théorème de M. Fuchs (\emph{Comptes rendus des séances de l’Académie des Sciences}, 15 juillet 1884).
\item[71.] Sur un théorème de M. Fuchs (\emph{Acta mathematica}, t. VII, 1885, p. 1-32).
\end{description}

\begin{headc}
{\scshape IV. — Intégration des équations}\\
{\scshape par les fonctions algébriques et abéliennes.}
\end{headc}

\begin{description}[leftmargin=3.4em,labelwidth=2.8em,style=nextline]
\item[7.] Sur les équations différentielles linéaires à intégrales algébriques (\emph{Comptes rendus des séances de l’Académie des Sciences}, 21 mars 1881).
\item[10.] Sur l’intégration des équations linéaires par le moyen des fonctions abéliennes (\emph{Comptes rendus des séances de l’Académie des Sciences}, 11 avril 1881).
\item[40.] Sur l’intégration algébrique des équations linéaires (\emph{Comptes rendus des séances de l’Académie des Sciences}, 5 et 26 novembre 1883).
\item[124.] Sur l’intégration algébrique des équations différentielles (\emph{Comptes rendus des séances de l’Académie des Sciences}, 13 avril 1891).
\item[219.] Sur l’intégration algébrique des équations différentielles du premier ordre et du premier degré (\emph{Rendiconti del Circolo Matematico di Palermo}, t. 5).
\item[221.] Sur l’intégration algébrique des équations différentielles du premier ordre et du premier degré (\emph{Rendiconti del Circolo Matematico di Palermo}, t. 11).
\end{description}

\begin{headc}
{\scshape V. — Courbes définies par les équations différentielles.}
\end{headc}

\begin{description}[leftmargin=3.4em,labelwidth=2.8em,style=nextline]
\item[3.] Sur les courbes définies par une équation différentielle (\emph{Comptes rendus des séances de l’Académie des Sciences}, 22 mars 1880).
\item[20.] Sur les courbes définies par les équations différentielles (\emph{Comptes rendus des séances de l’Académie des Sciences}, 5 décembre 1881).
\item[23.] Sur les points singuliers des équations différentielles (\emph{Comptes rendus des séances de l’Académie des Sciences}, 13 février 1882).
\item[74.]
\Folio{XXXV}%
Mémoire sur les courbes définies par une équation différentielle (première Partie) (\emph{Journal de Mathématiques pures et appliquées}, 3\textsuperscript{e} série, t. VII, p. 375-422, novembre et décembre 1881).
\item[75.] Id. (deuxième Partie) (même recueil, 3\textsuperscript{e} série, t. VIII, août 1882, p. 251-296).
\item[76.] Id. (troisième Partie) (même recueil, 4\textsuperscript{e} série, t. I, 1885, p. 167-244).
\item[77.] Id. (quatrième Partie) (même recueil, 4\textsuperscript{e} série, t. II, 1886, p. 151-217).
\end{description}

\ornament

\Folio{XXXVI}%
\par\Needspace{13\baselineskip}
\clearpage
\Unit{early}
\begin{headc}
{\Large NOTE}\\[0.8em]
{\small SUR}\\[0.8em]
{\LARGE LES PROPRIÉTÉS DES FONCTIONS DÉFINIES}\\[0.8em]
{\small PAR}\\[0.8em]
{\Large LES ÉQUATIONS DIFFÉRENTIELLES.}\\[1.2em]
{\small (\emph{Journal de l’École Polytechnique}, 45\textsuperscript{e} Cahier, 1878, p. 13-26.)}
\end{headc}
\shortline

MM. Briot et Bouquet ont étudié les propriétés des fonctions définies par les équations différentielles. Ils ont démontré que, quand le coefficient différentiel est fonction holomorphe de $y$ et de $x$, l’équation admet une intégrale $y$ fonction holomorphe de $x$. Ils ont examiné ensuite ce qui se passe quand le coefficient différentiel cesse d’être fonction holomorphe de $x$ et de $y$, et ils ont fait voir qu’il pouvait se présenter deux cas :

1\textsuperscript{o} $y$ est fonction holomorphe de $x$ ou de $x^{\frac1n}$, $n$ étant un nombre entier quelconque;

2\textsuperscript{o} $y$ est une fonction présentant des singularités plus complexes. Dans ce cas, l’équation différentielle peut se ramener à l’une des trois formes
\[
\begin{array}{lll}
x\dfrac{dy}{dx}=f(x,y), & \dfrac{df}{dy}\gtrless0, & \text{pour } x=0,\quad y=0,\\\noalign{\vskip 5pt}
x\dfrac{dy}{dx}=f(x,y), & \dfrac{df}{dy}=0, & \text{» } x=0,\quad y=0,\\\noalign{\vskip 5pt}
\cdots\cdots\cdots & \cdots\cdots & \text{» } \cdots\cdots\quad \cdots\cdots,\\\noalign{\vskip 5pt}
x^m\dfrac{dy}{dx}=f(x,y), & &
\end{array}
\]
où $f(x,y)$ est holomorphe en $x$ et en $y$. C’est la première de ces formes qui se présentera si l’équation différentielle donnée, étant algébrique, est la plus générale \emph{de son degré}.

\Folio{XXXVII}%
C’est celle aussi que MM. Briot et Bouquet ont étudiée plus particulièrement, et c’est à elle que se bornera la présente étude.

MM. Briot et Bouquet ont démontré que :

1\textsuperscript{o} Si $\dfrac{df}{dy}$, pour $x=y=0$, n’est pas entier positif, l’équation admet une intégrale holomorphe s’évanouissant avec $x$;

2\textsuperscript{o} Si $\dfrac{df}{dy}$, pour $x=y=0$, est commensurable et positif, mais non entier, l’équation admet une infinité d’intégrales holomorphes en $x^{\frac1m}$, $m$ étant le dénominateur de $\dfrac{df}{dy}$;

3\textsuperscript{o} Si $\dfrac{df}{dy}$, pour $x=y=0$, a sa partie réelle négative, l’équation n’admet pas d’autre intégrale s’évanouissant avec $x$ que l’intégrale holomorphe;

4\textsuperscript{o} Si $\dfrac{df}{dy}$, pour $x=y=0$, a sa partie réelle positive, l’équation admet, outre l’intégrale holomorphe, une infinité d’intégrales non holomorphes s’évanouissant avec $x$.

Mais ces géomètres ont laissé de côté l’étude de ces intégrales non holomorphes; nous démontrons, au sujet de ces intégrales :

1\textsuperscript{o} Que, si $\dfrac{df}{dy}=\lambda$ pour $x=y=0$, elles sont holomorphes en $x$ et $x^\lambda$ si $\lambda$ n’est pas entier positif et a sa partie réelle positive;

2\textsuperscript{o} Que, si $\dfrac{df}{dy}$ pour $x=y=0$, est entier positif, elles sont holomorphes en $x$ et $x\mathrm{L}x$.

Dans quels cas une fonction $y$, définie par une équation différentielle de la forme
\begin{equation*}\tag{1}
x\frac{dy}{dx}=f(x,y),
\end{equation*}
où $f$ est une fonction holomorphe de $x$ et de $y$ dans les environs de $x=0$, $y=0$, peut-elle se représenter dans les environs de $x=0$ par une série à double entrée convergente, suivant les puissances croissantes de $x$ et de $x^\lambda$, où $\lambda$ est un nombre quelconque réel ou imaginaire?

Supposons que cela soit possible, et voyons quels devront être les coefficients de la série. On aura
\[
y\equiv\varphi(x,z),\qquad z=x^\lambda,
\]
\Folio{XXXVIII}%
où $y$ est une fonction holomorphe de $x$ et de $z$ dans les environs de $x=0$ et $z=0$.

Remplaçons, dans l’équation (1), $y$ par sa valeur $\varphi(x,z)$ et $\dfrac{dy}{dx}$ par sa valeur $\dfrac{d\varphi}{dx}+\dfrac{dz}{dx}\dfrac{d\varphi}{dz}$ ou $\dfrac{d\varphi}{dx}+\lambda x^{\lambda-1}\dfrac{d\varphi}{dz}$,
\[
x\frac{dy}{dx}=x\frac{d\varphi}{dx}+\lambda z\frac{d\varphi}{dz}.
\]
Différentions ensuite l’équation (1) ainsi transformée un nombre quelconque de fois par rapport à $x$, un nombre quelconque de fois par rapport à $z$; nous aurons la série d’équations
\begin{align*}
x\frac{d^2y}{dx^2}+\lambda z\frac{d^2y}{dx\,dz}+\frac{dy}{dx}
&=\frac{df}{dx}+\frac{df}{dy}\frac{dy}{dx},\\
x\frac{d^2y}{dx\,dz}+\lambda z\frac{d^2y}{dz^2}+\lambda\frac{dy}{dz}
&=\frac{df}{dy}\frac{dy}{dz},\\
x\frac{d^3y}{dx^3}+\lambda z\frac{d^3y}{dx^2\,dz}+2\frac{d^2y}{dx^2}
&=\frac{d^2f}{dx^2}+2\frac{dy}{dx}\frac{d^2f}{dy\,dx}+\frac{d^2f}{dy^2}\frac{dy^2}{dx^2}+\frac{d^2y}{dx^2}\frac{df}{dy},\\[-0.2em]
&\hspace{6em}\cdots\cdots\cdots\cdots\cdots\cdots
\end{align*}

Voyons la composition de l’équation obtenue par $m$ différentiations par rapport à $x$ et $n$ par rapport à $z$ :

1\textsuperscript{o} Je dis que le premier membre sera
\[
x\frac{d^{m+n+1}y}{d^{m+1}x\,d^nz}+\lambda z\frac{d^{m+n+1}y}{d^m x\,d^{n+1}z}+(m+n\lambda)\frac{d^{m+n}y}{d^m x\,d^nz}.
\]
En effet, si cela est vrai pour les entiers $m$, $n$, ce sera vrai aussi pour les entiers $m+1$, $n$, ou pour $n+1$, $m$. Différentions en effet l’expression précédente successivement par rapport à $x$ et par rapport à $z$; nous aurons
\begin{align*}
x\frac{d^{m+n+2}y}{d^{m+2}x\,d^nz}+\lambda z\frac{d^{m+n+2}y}{d^{m+1}x\,d^{n+1}z}+(m+1+n\lambda)\frac{d^{m+n+1}y}{d^{m+1}x\,d^nz},\\
x\frac{d^{m+n+2}y}{d^{m+1}x\,d^{n+1}z}+\lambda z\frac{d^{m+n+2}y}{d^m x\,d^{n+2}z}+(m+\lambda+n\lambda)\frac{d^{m+n+1}y}{d^m x\,d^{n+1}z}.
\end{align*}

2\textsuperscript{o} Je dis que le second membre sera formé d’une somme de produits ayant pour facteurs : 1\textsuperscript{o} un coefficient constant positif; 2\textsuperscript{o} une dérivée partielle de $f$ par rapport à $x$ et à $y$; 3\textsuperscript{o} différents facteurs de la forme $\dfrac{d^{\alpha+\beta}y}{d^\alpha x\,d^\beta z}$, où $\alpha\le m$, $\beta\le n$.

De plus, $\dfrac{d^{m+n}y}{d^m x\,d^n z}$ n’entre que dans un terme où il est multiplié par $\dfrac{df}{dy}$.

\Folio{XXXIX}%
En effet, il est facile de faire voir, par une simple différentiation par rapport à $x$\Sic{h1039a}, que, si cela est vrai pour les entiers $m$, $n$, cela est vrai encore pour les entiers $m+1$, $n$ et $m$, $n+1$.

Cela posé, voyons comment nous pourrons déterminer les coefficients successifs
\[
\frac{1}{1.2\ldots m\,1.2\ldots n}\frac{d^{m+n}y}{d^m x\,d^nz}.
\]
Remarquons que $x$ et $z$ sont nuls; le premier membre de chaque équation se réduira à $\dfrac{d^{m+n}y}{d^m x\,d^nz}(m+n\lambda)$; la seconde équation deviendra $\lambda=\dfrac{df}{dy}$, $\dfrac{dy}{dz}$ pouvant d’ailleurs prendre une valeur quelconque.

Si l’on fait passer le terme $\dfrac{d^{m+n}y}{d^m x\,d^n z}\dfrac{df}{dy}$ dans le premier membre, celui-ci devient $\dfrac{d^{m+n}y}{d^m x\,d^n z}\,[m+(n-1)\lambda]$, et le second ne contient plus que des termes en $\dfrac{d^{\alpha+\beta}y}{d^\alpha x\,d^\beta y}\Sic{h1039b}$, où $\alpha<m$, $\beta<n$\Sic{h1039c}. On peut donc calculer successivement chacune des dérivées partielles de $y$.

1\textsuperscript{o} $\dfrac{d^{m+n}y}{d^m x\,d^n z}$ est égal à une somme de produits ayant pour facteurs : 1\textsuperscript{o} un coefficient positif; 2\textsuperscript{o} diverses dérivées partielles de $f$; 3\textsuperscript{o} un produit de termes de la forme $\dfrac{1}{\alpha+\beta\lambda}$, où $\alpha=0,1,2,\ldots,m$, $\beta=-1,0,1,2,\ldots,n-1$.

En effet, on voit facilement que, si cela est vrai pour toutes les valeurs de $\dfrac{d^{\alpha+\beta}y}{d^\alpha x\,d^\beta z}$, où $\alpha\le m$, $\beta\le n$, sauf pour $\dfrac{d^{m+n}y}{d^m x\,d^n z}$, en remplaçant dans l’équation qui donne cette dérivée toutes les dérivées connues par leurs valeurs, on obtiendra une expression de même forme.

2\textsuperscript{o} Le facteur $\dfrac{1}{a-\lambda}$ ne peut entrer dans aucun des produits à une puissance supérieure à $\dfrac{m}{a}$.

En effet, nous avons vu que le second membre de ces équations se réduit à
\[
\Sigma \mathrm{KP}\left(\frac{d^{\alpha+\beta}y}{d^\alpha x\,d^\beta z}\right)\frac{d^{\gamma+\delta}f}{d^\gamma x\,d^\delta y},
\]
où $\mathrm{P}$ représente un produit de plusieurs facteurs de même forme.

Si l’on différentie cette expression par rapport à $x$, on obtiendra différents termes. Dans chacun d’eux, ou bien l’un des $\alpha$ sera augmenté d’une unité, ou bien $\gamma$ sera augmenté d’une unité, ou bien $\delta$ augmentera d’une unité, et l’on
\Folio{XL}%
multipliera par $\dfrac{dy}{dx}$. Si l’on différentie par rapport à $z$, aucun des $\alpha$ ne variera.

Donc l’expression $\gamma+\Sigma\alpha$ augmentera d’une unité quand on différentiera par rapport à $x$, ne changera pas dans les différentiations par rapport à $z$. Donc
\[
\gamma+\Sigma\alpha=m,
\qquad
\Sigma\alpha<m\Slp{h1040a}.
\]
Supposons que la puissance à laquelle entre le facteur $\dfrac{1}{a-\lambda}$ soit plus petite que $\dfrac{\alpha}{a}$ pour toutes les valeurs de $\alpha$ plus petites que $m$, et remplaçons ces dérivées connues par leurs valeurs dans l’expression de $\dfrac{d^{m+n}y}{d^m x\,d^n z}$, comme nous l’avons dit plus haut. Le terme $\dfrac{1}{a-\lambda}$ sera à une puissance plus petite que $\dfrac{\Sigma\alpha}{a}$ et, \emph{a fortiori}, plus petite que $\dfrac{m}{a}$. \hfill\mbox{C. Q. F. D.}

Voyons maintenant dans quels cas la série est convergente, et, pour cela, remarquons que chaque terme de la série est formé d’une somme de produits. Considérons chacun de ces produits comme formant un terme de la série, et démontrons que le tableau des modules de la série ainsi constituée est convergent.

\Stmt
\emph{Premier cas.} --- Soit l’équation
\[
x\frac{dy}{dx}=\alpha_0+\beta_0y+\frac{\mathrm{M}}{\left(1-\frac{x}{\mathrm{R}}\right)\left(1-\frac{y}{\mathrm{R}'}\right)},
\]
où $\alpha_0$ et $\beta_0$ sont choisis de telle sorte que, pour $x=y=0$, le second membre s’annule et que $\lambda=\dfrac{df}{dy}=\dfrac1p$, $p$ étant un nombre entier.

Les dérivées partielles du second membre sont toutes positives. Il en est de même des termes $\dfrac{1}{\alpha+\beta\lambda}$, où $\alpha$ est nul ou positif et $\beta>-1$.

Donc tous les termes de la série sont positifs. Si donc on démontre que les termes arrangés d’une certaine manière forment une série convergente, il en sera de même du tableau des modules des termes de la série.

Or, comme $\lambda=\dfrac1p$, en posant $x=z^p$, on a une équation de même forme, où $\lambda=1$ et où, par conséquent, comme l’ont fait voir MM. Briot et Bouquet, $y$ est développable en série convergente suivant les puissances de $z$, c’est-à-dire de $x^{\frac1p}$.

\Folio{XLI}%
Donc, dans ce cas, la série est toujours convergente, car elle l’est lorsqu’on range les termes de façon que $m+n\lambda$ aille toujours en croissant.

\Stmt
\emph{Deuxième cas.} --- Supposons le cas général; seulement la partie réelle de $\lambda$ est positive,
\[
x\frac{dy}{dx}=f(x,y).
\]
On peut toujours choisir $\lambda'=\dfrac1p$ de façon que la partie réelle de $\lambda$ soit plus grande que $\lambda'$.

Considérons maintenant une équation de la forme examinée dans le cas précédent, où $\lambda$ soit égal à la valeur de $\lambda'$, que nous venons de choisir, où $\mathrm{M}$ est le plus grand module que puisse acquérir $f$ quand le module de $x$ reste plus petit que $\mathrm{R}$ et celui de $y$ plus petit que $\mathrm{R}'$. La série relative à cette seconde équation aura son tableau des modules convergent.

Pour passer de cette série à celle qui est relative à l’équation donnée, il suffit de multiplier chaque terme :

1\textsuperscript{o} Par le rapport des dérivées partielles de $f$ à celles du second membre de la seconde équation, rapport toujours plus petit que 1, puisque chaque dérivée de $f$ est plus petite que la dérivée correspondante de $\dfrac{\mathrm{M}}{\left(1-\frac{x}{\mathrm{R}}\right)\left(1-\frac{y}{\mathrm{R}'}\right)}$;

2\textsuperscript{o} Par le rapport $\dfrac{x^m x^{n\lambda}}{x'^m x'^{n\lambda'}}$;

3\textsuperscript{o} Par le rapport $\dfrac{\text{produit des }\alpha+\beta\lambda'}{\text{produit des }\alpha+\beta\lambda}$, où nous ne considérons, pour le moment, que les termes où $\beta$ est positif. La partie réelle de $\alpha+\beta\lambda'$ est plus petite que celle de $\alpha+\beta\lambda$ par hypothèse; de plus, $\alpha+\beta\lambda'$ est réel; donc
\[
\mathrm{mod}.\,\alpha+\beta\lambda'<\mathrm{mod}.\,\alpha+\beta\lambda.
\]
Donc le rapport considéré est plus petit que 1.

4\textsuperscript{o} Par le rapport $\dfrac{\text{produit des }\alpha-\lambda'}{\text{produit des }\alpha-\lambda}$.

D’abord, comme $\alpha-\lambda'$ est réel et que sa partie réelle est plus grande que celle de $\alpha-\lambda$, on peut toujours prendre $\alpha$ assez grand pour que le module de $\dfrac{\alpha-\lambda'}{\alpha-\lambda}$ soit plus grand que 1.

Par conséquent, le rapport considéré peut être représenté, à moins que $\lambda$ ne
\Folio{XLII}%
soit un nombre entier positif, par
\[
\theta^m
\frac{(1-\lambda')^m(2-\lambda')^{\frac m2}\cdots(\alpha-\lambda')^{\frac m\alpha}\cdots}
{(1-\lambda)^m(2-\lambda)^{\frac m2}\cdots(\alpha-\lambda)^{\frac m\alpha}\cdots},
\]
en faisant varier $\alpha$ depuis 1 jusqu’à $\infty$, $\theta$ ne pouvant devenir plus grand qu’une certaine quantité $\mathrm{K}$, pourvu que je démontre que le produit infini en question est convergent.

Considérons sa racine $m^{\text{ième}}$,
\[
\frac{1-\lambda'}{1-\lambda}\frac{(2-\lambda')^{\frac12}}{(2-\lambda)^{\frac12}}\cdots;
\]
son logarithme sera la série
\[
\sum_{\alpha=1}^{\alpha=\infty}\left[\frac1\alpha \mathrm{L}\left(1-\frac{\lambda'}{\alpha}\right)-\frac1\alpha \mathrm{L}\left(1-\frac{\lambda}{\alpha}\right)\right].
\]
Multiplions le terme général par $\alpha^2$; il vient
\[
\mathrm{L}\left(1-\frac{\lambda'}{\alpha}\right)^\alpha-\mathrm{L}\left(1-\frac{\lambda}{\alpha}\right)^\alpha,
\]
dont la limite, pour $\alpha=\infty$, est
\[
\mathrm{L} e^{\lambda'}-\mathrm{L} e^{\lambda}\Sic{h1042a}\qquad \text{ou}\qquad \lambda'-\lambda\Sic{h1042a},
\]
qui est fini. Donc la série est convergente, soit $\mu$ sa valeur. La valeur du produit qui multiplie $\theta^m$ est $e^{m\mu}$.

Donc, pour passer de la série dont nous avons démontré la convergence en étudiant le premier cas à la série que nous avons à examiner maintenant, il suffit de multiplier par un terme qui est toujours plus petit que
\[
\mathrm{K}^m e^{m\mu}\left(\frac{x}{x'}\right)^m\frac{x^{n\lambda}}{x'^{n\lambda'}}.
\]
Or on peut toujours prendre le module de $\dfrac{x}{x'}$ assez petit pour que le module de $\mathrm{K}e^\mu\dfrac{x}{x'}<1$.

Soient $x=\rho e^{i\varphi}$, $x'=\rho'e^{i\varphi'}$;
\[
\frac{x^\lambda}{x'^{\lambda'}}=\left(\frac{\rho^\lambda}{\rho'^{\lambda'}}\frac{e^{i\varphi\lambda}}{e^{i\varphi'\lambda'}}\right).
\]
\Folio{XLIII}%
Soient $\lambda=\alpha+i\beta$, $\rho=e^r$; il vient
\[
\frac{x^\lambda}{x'^{\lambda'}}=\frac{\rho^{\alpha}e^{-\varphi\beta}}{\rho'^{\lambda'}}e^{i(\varphi\alpha-\varphi'\lambda'+z\beta)}\Sic{h1043a},
\]
dont le module est $\rho^{\alpha}e^{-\varphi\beta}\rho'^{-\lambda'}$.

Or on peut toujours, si $\alpha$ est positif, prendre $\rho$ assez petit (quel que soit $\varphi$) pour que ce module soit plus petit que 1. Tous les termes de la première série sont donc multipliés par un facteur plus petit que 1; la série reste donc convergente.

Donc :

\begin{quote}\itshape
Toute fonction définie par une équation différentielle de la forme
\[
x\frac{dy}{dx}=f(x,y),
\]
où $\dfrac{df}{dy}=\lambda$, et où $\lambda$ a sa partie réelle positive et n’est pas entier positif, est développable dans les environs de $x=0$, suivant les puissances croissantes de $x$ et de $x^\lambda$.
\end{quote}

\emph{Limites de convergence.} --- Les deux conditions
\[
\mathrm{K}e^\mu\frac{x}{x'}<1,
\qquad
\rho^\alpha e^{-\varphi\beta}\rho'^{-\lambda'}<1
\]
montrent que la région de convergence est limitée à la fois par un cercle et par une spirale logarithmique; on voit en même temps que la série peut être convergente pour une des valeurs que $x^\lambda$ peut prendre pour une même valeur de $x$, sans l’être en même temps pour d’autres valeurs de $x^\lambda$. Lorsqu’on franchit la spirale logarithmique en allant vers l’origine, le nombre des valeurs de $x^\lambda$ pour lesquelles la convergence a lieu s’augmente d’une unité.

\emph{Du paramètre arbitraire.} --- Le paramètre arbitraire est ici la valeur de $\dfrac{dy}{dz}$ que nous avons pu prendre quelconque. Remarquons que tous les termes de la série sont des polynomes entiers par rapport à ce paramètre, d’où il résulte que la fonction $y$ peut être ordonnée suivant les puissances croissantes de $x$, de $x^\lambda$ et de ce paramètre.

\emph{Équations d’ordre supérieur.} --- Cette démonstration s’étendrait sans difficulté au cas des équations d’ordre supérieur. En effet, ces équations peuvent,
\Folio{XLIV}%
dans les cas où $z$ et $y$ ne sont pas fonctions holomorphes de $x^{\frac1n}$, s’écrire sous l’une des formes
\[
\begin{array}{rcl}
x\dfrac{dy}{dx}&=&\lambda y+\varphi(x,y,z),\\\noalign{\vskip 5pt}
x\dfrac{dz}{dx}&=&\mu z+\psi(x,y,z),
\end{array}
\]
où $\varphi$ et $\psi$ ne contiennent ni terme constant ni termes du premier degré en $x$, $y$, $z$, ou
\[
\begin{array}{rcl}
x^m\dfrac{dy}{dx}&=&f(x,y)\Sic{h1044a},\\\noalign{\vskip 5pt}
x^m\dfrac{dz}{dx}&=&f_1(x,y)\Sic{h1044a}.
\end{array}
\]
Dans le premier cas, si $\lambda$ et $\mu$ ne sont ni entiers positifs ni à partie réelle négative, $y$ et $z$ sont holomorphes en $x$, $x^\lambda$, $x^\mu$. En effet, reprenons la démonstration précédente, il suffira de remplacer $\lambda$ par $\mu$ dans un certain nombre de facteurs des produits en $m+n\lambda$.

La discussion précédente s’appliquera évidemment sans y rien changer.

\begin{headc}
\emph{Cas où $\lambda=1$.}
\end{headc}

Nous avons laissé de côté, dans le résultat que nous venons d’obtenir, deux cas :

1\textsuperscript{o} Celui où la partie réelle de $\lambda$ est négative; or, dans ce cas, MM. Briot et Bouquet ont démontré qu’il n’existait pas de fonction définie par l’équation et s’annulant pour $x=0$\footnote{On sait que ceci suppose certaines restrictions sur la manière dont $y$ tend vers zéro : \emph{voir} aux Notes.\par\hfill (J. D.)};

2\textsuperscript{o} Celui où $\lambda$ est entier positif; ce dernier se ramène facilement à celui où $\lambda=1$ par une transformation très simple, due aussi à MM. Briot et Bouquet. Nous nous réduirons donc à l’étude du cas où $\lambda=1$.

Soient
\begin{equation*}\tag{1}
x\frac{dy}{dx}=f(x,y),\qquad \frac{df}{dy}=1.
\end{equation*}
Considérons l’équation auxiliaire
\begin{equation*}\tag{2}
x\frac{dy}{dx}=\alpha y+f(x,y),\qquad \alpha+\frac{df}{dy}=\lambda.
\end{equation*}
Toutes les dérivées partielles du second membre de l’équation (2) sont les
\Folio{XLV}%
mêmes que pour l’équation (1), sauf la dérivée première par rapport à $y$. De plus, pour l’équation (2), nous avons vu que $y$ était développable suivant les puissances croissantes de $x$ et $x^\lambda$, que le coefficient de chaque terme était une somme de monomes, et que le tableau des modules des termes formés par chacun de ces monomes était convergent.

Soit
\begin{equation*}\tag{3}
\mathrm{A} x^m x^{n\lambda}
\end{equation*}
l’un de ces monomes; soit, pour simplifier, $\lambda$ réel. La série des monomes
\begin{equation*}\tag{4}
\mathrm{mod}.\,\mathrm{A}(\mathrm{mod}.\,x)^m(\mathrm{mod}.\,x)^{n\lambda}
\end{equation*}
est aussi convergente.

Posons
\[
x^\lambda=t+x.
\]
Nous pouvons développer l’expression (3) suivant la formule du binôme; on obtient une suite de termes de la forme
\begin{equation*}\tag{5}
\mathrm{AK}x^{m+p}t^{n-p}.
\end{equation*}
Remplaçons un instant, dans la série, $x^\lambda$ par $z$, qui sera indépendant de $x$; la série est alors convergente quand $x$ et $z$ prennent des valeurs d’un module inférieur à certaines limites $\rho$ et $\rho_1$. Supposons $t$ et $x$ positifs et tels que ces conditions soient remplies; la série (4) aura son tableau des modules convergent; il en sera de même de la série
\[
\mathrm{K}\,\mathrm{mod}.\,\mathrm{A}\,x^{m+p}t^{n-p},
\]
puisque les termes de cette seconde série sont positifs et que, groupés d’une certaine manière, ils reproduisent la série (4). Il en sera de même encore de la série (5), dont les termes ont même module que ceux de la série précédente, et il en sera de même encore quand on remplacera $t$ et $x$ par des quantités imaginaires de même module.

Les limites de convergence sont données par les inégalités
\[
\mathrm{mod}.\,x<\rho,
\qquad
\mathrm{mod}.\,x+\mathrm{mod}.\,(x^\lambda-x)<\rho_1.
\]

Un terme quelconque a la
forme
\[
\mathrm{K}\frac{\mathrm{A}}{\mathrm{P}(m+n\lambda)}x^{m+p}t^{n-p},
\]
\Folio{XLVI}%
où $\mathrm{A}$ est un polynome entier par rapport au paramètre arbitraire $\dfrac{dy}{dz}$, que nous représenterons par $\alpha$\Slp{h1046a}.

Les facteurs de la forme $\dfrac{1}{\beta-\lambda}$ ne peuvent entrer à une puissance supérieure à la puissance $\dfrac{m}{\beta}$ ou, \emph{a fortiori}, à la puissance $\dfrac{(m+p)}{\beta}$.

Considérons la série obtenue directement
\[
\begin{gathered}
t=x^\lambda-x\Slp{h1046b},\\
\frac{dt}{dx}=\lambda x^{\lambda-1}-1,\\
x\frac{dy}{dx}=x\frac{dy}{dx}+(\lambda t-x)\frac{dy}{dt}.
\end{gathered}
\]
Égalons au second membre de l’équation (2), il vient
\[
x\frac{dy}{dx}+(\lambda t-x)\frac{dy}{dt}=\alpha y+f(x,y);
\]
d’où, par différentiations successives et remarquant qu’à l’origine
\[
x=y=t=0,
\]
\begin{align*}
\frac{dy}{dx}-\frac{dy}{dt}&=\frac{df}{dx}+\left(\alpha+\frac{df}{dy}\right)\frac{dy}{dx},\\
\lambda\frac{dy}{dt}&=\left(\alpha+\frac{df}{dy}\right)\frac{dy}{dt},\\[-0.2em]
&\hspace{3em}\cdots\cdots\cdots\cdots\cdots
\end{align*}
Il est facile de voir qu’en déduisant de ces équations les valeurs des dérivées partielles de $y$, on les obtient sous la forme de somme de monomes $\displaystyle\sum\frac{\mathrm{A}_1}{\mathrm{P}(m+n\lambda)}$; que l’un quelconque de ces monomes, multiplié par $x^{m+p}t^{n-p}$, par $\dfrac{1}{1.2\ldots(m+p)}$ et par $\dfrac{1}{1.2\ldots(n-p)}$, est la somme d’un certain nombre de termes de la série que nous venons de considérer.

Donc la série
\[
\sum\frac{\mathrm{A}_1}{1.2\ldots(m+p)\,1.2\ldots(n-p)\,\mathrm{P}(m+n\lambda)}x^{m+p}t^{n-p}
\]
a son tableau des modules convergent.

De plus il est facile de voir que les deux équations écrites en premier lieu donnent toujours
\[
\alpha+\frac{df}{dy}=\lambda,\qquad \frac{dy}{dt}\ \text{demeurant arbitraire},
\]
\Folio{XLVII}%
et si l’on prend
\[
\frac{dy}{dt}=\alpha,
\]
on aura
\[
\frac{dy}{dx}=\frac{\alpha+\dfrac{df}{dx}}{1-\lambda}.
\]
Donc, comme le facteur $\dfrac{1}{1-\lambda}$ ne peut s’introduire dans l’un des monomes que s’il contient à une certaine puissance $\dfrac{dy}{dx}$, si l’un de ces monomes contient le facteur $\dfrac{1}{1-\lambda}$, le numérateur $\mathrm{A}_1$ contiendra à la même puissance le facteur $\alpha+\dfrac{df}{dx}$.

Revenons maintenant à l’équation (1) et cherchons de même les coefficients de la série. Rien ne sera changé dans le calcul précédent, sinon que $\lambda$ devra être remplacé par 1.

Des deux équations écrites en premier lieu, la première donne
\[
-\frac{dy}{dt}=\frac{df}{dx},
\]
et la seconde
\[
\frac{dy}{dt}=\frac{df}{dy}\cdot\frac{dy}{dt}
\]
est vérifiée identiquement. C’est donc $\dfrac{dy}{dx}$ qui deviendra le paramètre arbitraire, puisqu’on peut lui donner une valeur arbitraire $\beta$.

Rien ne sera changé dans la série, sinon que chaquet erme\Sic{h1047a} sera multiplié par
\begin{equation*}\tag{7}
\frac{\beta^q(1-\lambda)^q}{\left(\alpha+\dfrac{df}{dx}\right)^q}\frac{\mathrm{P}(m+n\lambda)}{\mathrm{P}(m+n)}\frac{x'^r t'^s}{x^r t^s}\Slp{h1047b}.
\end{equation*}
où $r=m+p$, $s=n-p$.

Or nous savons que, si l’on suppose $\lambda<1$, la seconde fraction est toujours plus petite que $\mathrm{K}^r$, $\mathrm{K}$ étant une quantité finie.

Comme $q<r$\Sic{h1047c}, il en sera de même du premier facteur.

On peut donc toujours prendre les modules de $x$ et de $t$ assez petits pour que le module de l’expression (7) soit plus petit que 1.

Donc la nouvelle série est convergente.

\begin{quote}\itshape
Toute fonction définie par une équation différentielle de la
forme
\[
x\frac{dy}{dx}=f(x,y),
\]
\Folio{XLVIII}%
où $\dfrac{df}{dy}=1$, est développable suivant les puissances croissantes de $x$ et d’une variable $t$ définie par $x\dfrac{dt}{dx}=t-x$, ou de $x\mathrm{L}x$, dans le voisinage de $x=0$, $y=0$.
\end{quote}

Les limites de convergence sont données par
\[
\mathrm{mod}.\,x<\rho,
\qquad
\mathrm{mod}.\,(x\mathrm{L}x)<\rho_1.
\]

Le paramètre arbitraire est $\dfrac{dy}{dx}$, et la fonction $y$ peut encore se développer suivant les puissances croissantes de $x$, de $t$ et de ce paramètre.

\ornament

\Folio{XLIX}%
\par\Needspace{19\baselineskip}
\clearpage
\Unit{thesis}
\begin{headc}
(THÈSES présentées à la FACULTÉ DES SCIENCES DE PARIS, pour obtenir le grade de Docteur ès Sciences Mathématiques, soutenues le 1\textsuperscript{er} août 1879 devant la Commission d'examen : MM. Bouquet, \emph{Président}; O. Bonnet, Darboux, \emph{Examinateurs}.)
\end{headc}
\shortline

\begin{headu}
{\large PREMIÈRE THÈSE.}
\end{headu}
\ornament

\begin{headc}
{\Large SUR LES PROPRIÉTÉS DES FONCTIONS}\\[0.5em]
{\small DÉFINIES PAR}\\[0.5em]
{\large LES ÉQUATIONS AUX DIFFÉRENCES PARTIELLES.}
\end{headc}
\ornament

\begin{headu}
{\large INTRODUCTION.}
\end{headu}

Le problème de l'intégration des équations aux différences partielles a été abordé dès le siècle dernier par les géomètres; mais ce n'est qu'au commencement de ce siècle que Cauchy et Jacobi sont parvenus à ramener complètement l'intégration des équations aux dérivées partielles du premier ordre à celle des équations différentielles ordinaires.

Toutefois la question n'était point épuisée, car ce dernier problème, l'intégration des équations aux différentielles ordinaires, était loin d'être résolu. L'existence même de l'intégrale n'était pas démontrée d'une manière rigoureuse.

Cauchy aborde ce nouveau problème, et, dans le Tome XIV des \emph{Comptes rendus des séances de l'Académie des Sciences} (p. 1020-1023), il imagine pour le résoudre un nouveau mode de calcul qu'il appelle \emph{calcul des limites}, et il démontre que les équations différentielles ordinaires admettent une intégrale; il définit complètement cette intégrale, ou plutôt un élément de cette intégrale, en montrant qu'elle peut se représenter en général par une série
\Folio{L}%
ordonnée suivant les puissances croissantes de la variable et convergente dans de certaines limites. C'est donc une intégration complète, mais qui ne nous fait pas connaître la valeur que prend la fonction cherchée quand on donne à cette variable une valeur quelconque, mais seulement quand le module de cette variable reste plus petit qu'une quantité donnée.

Dans le Tome XV des \emph{Comptes rendus des séances de l'Académie des Sciences}, il applique les procédés du calcul des limites, d'abord aux équations linéaires aux différences partielles du premier ordre (p. 44-58), puis à un système quelconque d'équations aux différences partielles d'ordre quelconque (p. 85-101). Il recherche quelle est l'intégrale de ces équations qui est assujettie à se réduire, quand l'une des variables s'annule, à certaines fonctions données des autres variables indépendantes, et il démontre que cette intégrale peut encore, en général, se représenter par une série ordonnée suivant les puissances croissantes des variables.

Enfin, dans le Tome XVI (p. 572), il recherche comment on devrait aborder le problème quand l'intégrale particulière que l'on étudie est assujettie à d'autres conditions qu'à celle de se réduire, quand l'une des variables s'annule, à certaines fonctions données des autres variables.

Dans le cas le plus général, le problème qui nous occupe a donc été complètement résolu par Cauchy.

Il a été depuis repris par deux géomètres. Dans une Thèse inaugurale, insérée dans le Tome 80 du \emph{Journal de Crelle} (p. 1 et suivantes), M\textsuperscript{me} de Kowalewski a démontré de nouveau des théorèmes déjà trouvés par Cauchy; enfin M. Darboux en a inséré une démonstration nouvelle dans le Tome LXXX des \emph{Comptes rendus des séances de l'Académie des Sciences} (p. 101). Toutefois, il existe encore des cas où le théorème de Cauchy ne peut pas s'appliquer et où l'intégrale, soit d'une équation différentielle ordinaire, soit d'une équation aux différences partielles, ne peut se représenter par une série convergente ordonnée suivant les puissances croissantes des variables.

Pour les équations différentielles ordinaires, ces cas exceptionnels ont été étudiés par MM. Briot et Bouquet, dans un Mémoire intitulé \emph{Mémoire sur les fonctions définies par les équations différentielles} et inséré dans le Tome XXXVI\Sic{h1050a} du \emph{Journal de l'École Polytechnique}.

Mon but, dans ce travail, est d'étudier de même, pour les équations aux différences partielles du premier ordre, les cas exceptionnels où le théorème de Cauchy ne s'applique plus.

\Folio{LI}%
Ces cas sont de deux sortes : ou bien la difficulté provient, non de la forme même de l'équation proposée, mais de la manière dont est définie l'intégrale particulière que l'on étudie; ou bien elle est due à la forme de l'équation proposée. De là la division naturelle de ce travail en deux Parties. La première est destinée à l'étude des exceptions de la première sorte et nous amènera à reconnaître que l'on peut obtenir l'expression implicite de l'intégrale en égalant à zéro certaines fonctions des variables, de l'intégrale et de ses dérivées du premier ordre, et que ces fonctions peuvent se représenter par des séries ordonnées suivant les puissances croissantes de ces quantités.

Dans la deuxième Partie, on étudie la seconde sorte de singularités; mais je n'ai pu arriver à des résultats que quand certains coefficients satisfont à certaines conditions de signe, et j'ai été obligé de laisser de côté les cas où ces conditions ne sont pas remplies.

Avant d'aborder le problème qui est l'objet principal de ce Mémoire, j'ai dû étudier, dans des lemmes préliminaires, quelques propriétés générales des fonctions, et, en particulier, rechercher ce qui se passe quand on ne peut plus appliquer les théorèmes de MM. Briot et Bouquet, relatifs aux fonctions définies par des équations dont le second membre est zéro, et le premier membre une série ordonnée suivant les puissances croissantes des variables et des fonctions cherchées.

\Unit{th1}
\begin{headc}
{\large LEMMES PRÉLIMINAIRES.}
\end{headc}

On sait qu'une fonction $z$ de $n$ variables $x_1,x_2,\ldots,x_n$ (ou plutôt un élément de cette fonction) est dite \emph{holomorphe} en $x_1-\alpha_1$, $x_2-\alpha_2$, $\ldots$, $x_n-\alpha_n$ quand on peut la représenter dans une certaine étendue par une série convergente ordonnée suivant les puissances croissantes de $x_1-\alpha_1$, $x_2-\alpha_2$, $\ldots$, $x_n-\alpha_n$ ($\alpha_1,\alpha_2,\ldots,\alpha_n$ étant des constantes données).

Pour que cela ait lieu, il faut et il suffit que la fonction $z$ reste finie, continue et monodrome quand les modules de $x_1-\alpha_1$, $x_2-\alpha_2$, $\ldots$, $x_n-\alpha_n$ restent plus petits que certaines quantités données.

\begin{headc}
\textbf{Théorème de MM. Briot et Bouquet.}
\end{headc}

MM. Briot et Bouquet ont démontré que, \emph{si $p$ fonctions $z_1,z_2,\ldots,z_p$ de $n$ variables $x_1,x_2,\ldots,x_n$ sont définies par $p$ équations dont le second}
\Folio{LII}%
\emph{membre est zéro et les premiers membres sont $p$ fonctions holomorphes en $z_1-\beta_1$, $z_2-\beta_2$, $\ldots$, $z_p-\beta_p$, $x_1-\alpha_1$, $x_2-\alpha_2$, $\ldots$, $x_n-\alpha_n$ (les $\alpha$ et les $\beta$ étant des constantes), si ces $p$ équations sont satisfaites quand on fait}
\[
z_1=\beta_1,\quad z_2=\beta_2,\quad \ldots,\quad z_p=\beta_p,
\quad x_1=\alpha_1,\quad x_2=\alpha_2,\quad \ldots,\quad x_n=\alpha_n,
\]
\emph{si pour le même système de valeurs le déterminant fonctionnel des premiers membres des $p$ équations par rapport aux $p$ fonctions $z$ n'est pas nul, les $p$ fonctions $z$ ainsi définies sont holomorphes en $x_1-\alpha_1$, $x_2-\alpha_2$, $\ldots$, $x_n-\alpha_n$.}

Je ferai dans la suite un fréquent usage de ce théorème, et je m'en servirai en particulier pour démontrer les lemmes qui vont suivre.

\Stmt
\emph{Définition.} --- Nous dirons qu'une fonction $z$ de $n$ variables $x_1,x_2,\ldots,x_n$ est \emph{algébroïde} de degré $m$ en $x_1-\alpha_1$, $x_2-\alpha_2$, $\ldots$, $x_n-\alpha_n$ quand elle satisfera à une équation de la forme
\[
(z-\beta)^m+\mathrm{A}_{m-1}(z-\beta)^{m-1}+\cdots+\mathrm{A}_1(z-\beta)+\mathrm{A}_0=0,
\]
où $\mathrm{A}_{m-1},\ldots,\mathrm{A}_1,\mathrm{A}_0$ sont des séries ordonnées suivant les puissances croissantes de $x_1-\alpha_1$, $x_2-\alpha_2$, $\ldots$, $x_n-\alpha_n$, qui restent convergentes quand les modules de $x_1-\alpha_1$, $x_2-\alpha_2$, $\ldots$, $x_n-\alpha_n$ restent plus petits que certaines quantités données et qui s'annulent quand
\[
x_1=\alpha_1,
\quad x_2=\alpha_2,
\quad \ldots,
\quad x_n=\alpha_n.
\]

Dans tout ce qui va suivre, nous supposerons que
\[
\alpha_1=\alpha_2=\cdots=\alpha_n=\beta=0.
\]
Nous pouvons toujours le faire, car si cela n'était pas, on ferait
\[
x_1=y_1+\alpha_1,
\quad x_2=y_2+\alpha_2,
\quad \ldots,
\quad x_n=y_n+\alpha_n,
\quad z=z_1+\beta,
\]
et avec ces nouvelles variables on serait ramené au cas où les $\alpha$ et $\beta$ sont nuls.

\Stmt
\textsc{Lemme I.} --- \emph{Si une fonction $z$ est algébroïde de degré $m$ en $x_1,x_2,\ldots,x_n$, et que l'on y remplace $x_1,x_2,\ldots,x_n$ par des fonctions holomorphes en $t$ s'annulant quand $t=0$, la fonction $z$ est développable en une série convergente dans une certaine étendue et ordonnée suivant les puissances croissantes de $t^{1/p}$, $p$ étant un nombre entier tel que}
\[
p\le m.
\]
En effet, reprenons l'équation
\[
z^m+\mathrm{A}_{m-1}z^{m-1}+\cdots+\mathrm{A}_1z+\mathrm{A}_0=0.
\]
\Folio{LIII}%
Remplaçons dans cette équation $x_1,x_2,\ldots,x_n$ par certaines fonctions
\[
\varphi_1(t),\quad \varphi_2(t),\quad \ldots,
\quad \varphi_n(t)
\]
holomorphes en $t$ et s'annulant avec cette variable. Les $\mathrm{A}$ deviendront des fonctions holomorphes en $t$ et s'annuleront pour $t=0$, puisqu'ils s'annulent pour
\[
x_1=x_2=\cdots=x_n=0.
\]
La fonction $z$ devient ainsi une fonction de $t$ susceptible de $m$ valeurs. Quand on fera varier $t$ de telle manière que le point qui représente sa valeur imaginaire sur un plan décrive un contour autour du point $t=0$, il y aura $p$ de ces $m$ valeurs qui se permuteront circulairement comme les $p$ valeurs de $t^{1/p}$. Il est évident que, si l'on donne à $z$ une de ces $p$ valeurs comme valeur initiale et qu'on fasse décrire à $t$ un chemin tel que $t^{1/p}$ revienne à sa valeur primitive, $z$ reviendra aussi à sa valeur initiale. De plus, $z$ conserve une valeur finie quand le module de $t$ reste inférieur à une limite donnée, et, étant une fonction continue de $t$, est aussi une fonction continue de $t^{1/p}$.

\Stmt
Donc $z$ est holomorphe en $t^{1/p}$, et il est d'ailleurs évident que
\[
p\le m. \qquad \text{C. Q. F. D.}
\]

Dans les deux lemmes qui vont suivre, on considérera une fonction $z$ de $n$ variables $x_1,x_2,\ldots,x_n$ définie par une équation
\[
\varphi(z)=0,
\]
dont le premier membre $\varphi(z)$ est une série
\[
\mathrm{A}_0+\mathrm{A}_1z+\mathrm{A}_2z^2+\cdots
\]
ordonnée suivant les puissances croissantes de $z$ et dont les coefficients $\mathrm{A}_0,\mathrm{A}_1,\ldots$ sont des fonctions holomorphes en $x_1,x_2,\ldots,x_n$.

On supposera que, quand on fait dans les $\mathrm{A}$
\[
x_1=x_2=\cdots=x_n=0,
\]
on ait
\[
\mathrm{A}_0=\mathrm{A}_1=\mathrm{A}_2=\cdots=\mathrm{A}_{m-1}=0
\qquad (\mathrm{A}_m\gtrless0).
\]

\Stmt
\textsc{Lemme II.} --- \emph{Il existe $m$ fonctions $z$ qui satisfont à la définition précédente et qui tendent vers zéro quand $x_1,x_2,\ldots,x_n$ tendent vers zéro.}

\Stmt
\Folio{LIV}%
En effet, soit $\varphi_0(z)$ ce que devient $\varphi(z)$ quand on y fait
\[
x_1=x_2=\cdots=x_n=0.
\]
Si l'on représente les parties réelle et imaginaire de $z$ par les coordonnées d'un point dans un plan, on pourra toujours tracer dans ce plan un cercle C ayant pour centre le point $z=0$ et dont le rayon R soit assez petit pour que $\varphi_0(z)$ ne s'annule pas à l'intérieur de ce cercle, si ce n'est pour $z=0$. Ceci posé, il est évident que, si l'on prend l'intégrale
\[
\int \frac{\varphi'_0(z)}{\varphi_0(z)}\,dz
\]
le long d'un cercle quelconque $\mathrm{C}_1$, concentrique à C et de rayon $\mathrm{R}_1<\mathrm{R}$, cette intégrale sera égale à $2i\pi m$.

Soit maintenant $\varphi_1(z)$ ce que devient $\varphi(z)$ quand on donne à $x_1,x_2,\ldots,x_n$ certaines valeurs déterminées différentes de zéro. On peut toujours prendre les modules de ces valeurs déterminées assez petits pour que :
\begin{enumerate}[label=\arabic*\textsuperscript{o}, leftmargin=3em, itemsep=0pt]
\item $\varphi_1(z)$ diffère aussi peu qu'on veut de $\varphi_0(z)$;
\item $\varphi'_1(z)$ diffère aussi peu qu'on veut de $\varphi'_0(z)$;
\item $\dfrac{\varphi'_1(z)}{\varphi_1(z)}$ diffère aussi peu qu'on veut de $\dfrac{\varphi'_0(z)}{\varphi_0(z)}$;
\item Enfin pour que $\displaystyle\int \frac{\varphi'_1(z)}{\varphi_1(z)}\,dz$ prise le long du cercle $\mathrm{C}_1$ diffère aussi peu qu'on veut de $\displaystyle\int \frac{\varphi'_0(z)}{\varphi_0(z)}\,dz$ prise le long du même cercle, c'est-à-dire, puisque cette intégrale est toujours égale à $2i\pi$ multiplié par un nombre entier, pour qu'elle soit égale à $2i\pi m$.
\end{enumerate}
Donc on peut toujours prendre les modules de $x_1,x_2,\ldots,x_n$ assez petits pour que $\varphi_1(z)$ s'annule $m$ fois dans l'intérieur du cercle $\mathrm{C}_1$, \emph{quelque petit que soit le rayon de ce cercle.}

Donc il existe $m$ fonctions $z_1,z_2,\ldots,z_m$ de $x_1,x_2,\ldots,x_n$ qui annulent la fonction $\varphi(z)$ et qui tendent vers zéro quand $x_1,x_2,\ldots,x_n$ tendent vers zéro.
\[
\text{C. Q. F. D.}
\]

\Stmt
\textsc{Lemme III.} --- \emph{Les $m$ fonctions $z_1,z_2,\ldots,z_m$ sont algébroïdes de degré $m$ en $x_1,x_2,\ldots,x_n$.}

\Stmt
En effet, les $m$ fonctions $z_1,z_2,\ldots,z_m$ sont définies par les $m$ équations
\begin{equation*}\tag{1}
\varphi(z_1)=0,
\quad \varphi(z_2)=0,
\quad \ldots,
\quad \varphi(z_m)=0.
\end{equation*}
\Folio{LV}%
Je vais d'abord remplacer le système (1) par un autre système équivalent. A cet effet, je poserai
\[
f(v)=(v-z_1)(v-z_2)\cdots(v-z_m),
\qquad
f_1(v)=\frac{df}{dv},
\qquad \ldots,
\qquad
f_p(v)=\frac{d^p f}{dv^p}.
\]
Je poserai en outre
\[
\begin{gathered}
\mathrm{B}_1=\sum_{i=1}^{i=m} \frac{\varphi(z_i)f_1(z_i)}{f_1(z_i)},\\
\mathrm{B}_2=\sum_{i=1}^{i=m} \frac{\varphi(z_i)f_2(z_i)}{f_1(z_i)},\qquad \ldots,\\
\mathrm{B}_p=\sum_{i=1}^{i=m} \frac{\varphi(z_i)f_p(z_i)}{f_1(z_i)},\qquad \ldots,\\
\mathrm{B}_m=\sum_{i=1}^{i=m} \frac{\varphi(z_i)f_m(z_i)}{f_1(z_i)}.
\end{gathered}
\]
Il est clair que le système
\begin{equation*}\tag{2}
\mathrm{B}_1=0,
\quad \mathrm{B}_2=0,
\quad \ldots,
\quad \mathrm{B}_m=0
\end{equation*}
est équivalent au système (1).

Les $\mathrm{B}$ sont symétriques par rapport à $z_1,z_2,\ldots,z_m$. De plus, ce sont des fonctions entières par rapport à ces variables. En effet, les dénominateurs $f_1(z_i)$ ne contiennent que des facteurs de la forme $z_i-z_k$ et ne contiennent ces facteurs qu'à la première puissance. Donc les $\mathrm{B}$ seront égaux aux quotients de fonctions holomorphes en $z_1,z_2,\ldots,z_m,x_1,x_2,\ldots,x_n$ par le produit de tous les facteurs tels que $z_i-z_k$. J'aurai donc démontré que les $\mathrm{B}$ sont eux-mêmes des fonctions holomorphes en $z_1,z_2,\ldots,z_m,x_1,x_2,\ldots,x_n$ si je fais voir qu'en les multipliant par $z_i-z_k$ et faisant $z_i=z_k$ on les annule. Or cela est évident, car, les $\mathrm{B}$ étant symétriques par rapport à $z_i$ et à $z_k$, $\mathrm{B}(z_i-z_k)$ change de signe quand on change $z_i$ en $z_k$ et $z_k$ en $z_i$. Donc il s'annule quand $z_i=z_k$. Donc les $\mathrm{B}$ sont holomorphes en $x_1,x_2,\ldots,x_n$, en $z_1,z_2,\ldots,z_m$ et symétriques par rapport à ces $m$ dernières variables.

\Folio{LVI}%
Posons
\[
\mathrm{S}_1=\sum z_i,
\quad \mathrm{S}_2=\sum z_i^2,
\quad \ldots,
\quad \mathrm{S}_m=\sum z_i^m.
\]
Ces $m$ nouvelles variables s'annuleront en même temps que les $z$.

De plus, on sait que tout polynome entier symétrique par rapport aux $z$ et de degré $p$ est un polynome entier en
\[
\mathrm{S}_1,\mathrm{S}_2,\ldots,\mathrm{S}_p,\quad \text{si }p\le m,
\]
et en
\[
\mathrm{S}_1,\mathrm{S}_2,\ldots,\mathrm{S}_m,
\quad \text{si }p\ge m.
\]
Donc les $\mathrm{B}$ seront des fonctions holomorphes en $\mathrm{S}_1,\mathrm{S}_2,\ldots,\mathrm{S}_m,x_1,x_2,\ldots,x_n$.

Les $\mathrm{S}$ sont donc définis en fonction des $x$ par $m$ équations dont le second membre est zéro et les premiers membres sont des fonctions holomorphes en $\mathrm{S}_1,\mathrm{S}_2,\ldots,\mathrm{S}_m,x_1,x_2,\ldots,x_n$ qui s'annulent quand
\[
\mathrm{S}_1=\mathrm{S}_2=\cdots=\mathrm{S}_m=x_1=x_2=\cdots=x_n=0.
\]
Donc, en vertu du théorème de MM. Briot et Bouquet, les $\mathrm{S}$ seront holomorphes en $x_1,x_2,\ldots,x_n$ si le déterminant fonctionnel des $\mathrm{B}$ par rapport aux $\mathrm{S}$ ne s'annule pas quand \[ \mathrm{S}_1=\mathrm{S}_2=\cdots \mathrm{S}_m\Sic{h1056a}=x_1=x_2=\cdots=x_n=0.
\]
Il faut donc calculer le déterminant fonctionnel des $\mathrm{B}$ par rapport aux $\mathrm{S}$ pour ce système de valeurs, et pour cela calculer, toujours pour les mêmes valeurs des variables, les dérivées partielles
\[
\frac{d\mathrm{B}_p}{d\mathrm{S}_k}.
\]

1\textsuperscript{o} Si $k<m-p+1$,
\[
\frac{d\mathrm{B}_p}{d\mathrm{S}_k}=0.
\]
En effet, si dans $\varphi(z)$ on fait
\[
x_1=x_2=\cdots=x_n=0,
\]
$\varphi(z)$ devient
\[
\lambda_m z^m+\lambda_{m+1}z^{m+1}+\cdots.
\]
De même on a, quand les $x$ s'annulent,
\begin{equation*}\tag{3}
\mathrm{B}_p=\sum_{i=1}^{i=m} \frac{\lambda_m z_i^m f_p(z_i)}{f_1(z_i)}+
\sum_{i=1}^{i=m} \frac{\lambda_{m+1}z_i^{m+1} f_p(z_i)}{f_1(z_i)}+\cdots .
\end{equation*}
\Folio{LVII}%
Le premier terme est homogène et de degré $m-p+1$ par rapport aux $z$, le second homogène et de degré $m-p+2$, etc.

Donc, si l'on exprime maintenant les $\mathrm{B}$ en fonction des $\mathrm{S}$, le premier terme de $\mathrm{B}_p$ dans le développement (3) donnera un terme en $\mathrm{S}_{m-p+1}$ et des termes formés par le produit de deux ou plusieurs des $\mathrm{S}_k$ tels que $k<m-p+1$, mais il ne donnera pas de terme en $\mathrm{S}_k$ $(k<m-p+1)$ et indépendant des autres $\mathrm{S}$. Les termes suivants du développement (3) n'en donneront pas davantage pour les mêmes raisons.

Donc $\mathrm{B}_p$, développé en fonction des $\mathrm{S}$, ne contiendra pas de termes en $\mathrm{S}_k$. Donc
\[
\frac{d\mathrm{B}_p}{d\mathrm{S}_k}=0.
\]
Donc le déterminant fonctionnel des $\mathrm{B}$ par rapport aux $\mathrm{S}$ se réduit, au signe près, au produit des
\[
\frac{d\mathrm{B}_p}{d\mathrm{S}_{m-p+1}}.
\]
Il suffit donc, pour faire voir que le déterminant n'est pas nul, de montrer qu'aucune de ces dérivées partielles ne s'annule.

Pour calculer $\dfrac{d\mathrm{B}_p}{d\mathrm{S}_{m-p+1}}$, reportons-nous au développement (3) et cherchons d'où peut provenir, dans le développement de $\mathrm{B}_p$ en fonction des $\mathrm{S}$, un terme en $\mathrm{S}_{m-p+1}$. Il ne peut venir que du premier terme du développement (3), que nous appellerons pour abréger $\mathrm{T}_p$, car les termes suivants de (3) sont homogènes par rapport aux $z$ et de degré supérieur à $m-p+1$.

Il suffit donc de s'occuper des termes provenant de $\mathrm{T}_p$; on a
\[
\mathrm{T}_p=\alpha_p \mathrm{S}_{m-p+1}+\theta,
\]
$\theta$ étant une fonction de $\mathrm{S}_1,\mathrm{S}_2,\ldots,\mathrm{S}_{m-p}$ qui s'annule avec ces variables, et c'est $\alpha_p$ qu'il s'agit de calculer. Comme $\alpha_p$ est une constante indépendante des $z$, il suffira de calculer sa valeur en donnant aux $z$ des valeurs quelconques, par exemple les racines de l'équation
\[
z^m-z^{p-1}-1=0.
\]
Tous les $\mathrm{S}_k$ sont nuls, et $\mathrm{S}_{m-p+1}=m-p+1$. Donc
\[
\mathrm{T}_p=\alpha_p(m-p+1).
\]
Or, on a
\[
2i\pi \mathrm{T}_p=\lambda_m\int \frac{v^m f_p(v)}{f(v)}\,dv,
\]
\Folio{LVIII}%
cette intégrale étant prise le long d'un cercle de rayon suffisamment grand.

En effet, le résidu de la fonction sous le signe $\int$ par rapport à la racine $v=z_i$ est
\[
\frac{z_i^m f_p(z_i)}{f_1(z_i)}.
\]
La somme des résidus de cette fonction est donc la somme de ces quantités, c'est-à-dire $\dfrac{\mathrm{T}_p}{\lambda_m}$. Or, dans le cas particulier où nous nous sommes placés,
\[
f(v)=v^m-v^{p-1}-1,
\quad
f_p(v)=\mathrm{C}_m^p v^{m-p},
\quad \text{où}\quad \mathrm{C}_m^p=m(m-1)\cdots(m-p+1).
\]
Donc
\[
\frac{1}{\lambda_m}2i\pi \mathrm{T}_p=\mathrm{C}_m^p\int \frac{v^{2m-p}}{v^m-v^{p-1}-1}\,dv,
\]
\[
\frac{1}{\lambda_m}2i\pi \mathrm{T}_p=\mathrm{C}_m^p\int v^{m-p}\,dv+\mathrm{C}_m^p\int \frac{v^{m-1}+v^{m-p}}{v^m-v^{p-1}-1}\,dv.
\]
La première intégrale est nulle; en ce qui concerne la seconde, la fonction sous le signe $\int$ est développable (puisque le rayon du cercle le long duquel on prend l'intégrale est très grand) en série ordonnée suivant les puissances croissantes de $\dfrac1v$ et dont le premier terme est $\dfrac1v$. Ce premier terme donnera une intégrale $2i\pi$, les autres une intégrale nulle. Donc
\[
\frac{1}{\lambda_m}2i\pi \mathrm{T}_p=2i\pi \mathrm{C}_m^p,
\qquad
\mathrm{T}_p=\lambda_m \mathrm{C}_m^p,
\qquad
\alpha_p=\frac{\mathrm{C}_m^p\lambda_m}{m-p+1}=\mathrm{C}_m^{p-1}\lambda_m.
\]
Donc les $\alpha_p$ ne sont pas nuls; donc le déterminant fonctionnel des $\mathrm{B}$ par rapport aux $\mathrm{S}$ ne l'est pas non plus; donc les $\mathrm{S}$ sont des fonctions holomorphes en $x_1,x_2,\ldots,x_n$.

Les $m$ valeurs de $z$, à savoir $z_1,z_2,\ldots,z_m$, satisfont à une équation
\[
z^m+\mathrm{A}'_{m-1}z^{m-1}+\cdots+\mathrm{A}'_1z+\mathrm{A}'_0=0,
\]
où les $\mathrm{A}'$ sont des polynomes entiers et symétriques par rapport à $z_1,z_2,\ldots,z_m$; ces polynomes sont donc aussi des polynomes entiers par rapport à $\mathrm{S}_1,\mathrm{S}_2,\ldots,\mathrm{S}_m$, et par conséquent des fonctions holomorphes en $x_1,x_2,\ldots,x_n$.

C'est dire que les $m$ valeurs de $z$ sont algébroïdes de degré $m$ en $x_1,x_2,\ldots,x_n$.
\[
\text{C. Q. F. D.}
\]
La démonstration précédente suppose que l'équation
\[
\varphi(z)=0
\]
\Folio{LIX}%
n'a
pas de racines multiples; mais il est facile de l'étendre à ce cas d'exception.

Soient encore, en effet,
\[
f(v)=(v-z_1)(v-z_2)\cdots(v-z_m)
\quad \text{et}\quad
f_p(v)=\frac{d^p f}{dv^p},
\]
où $z_1,z_2,\ldots,z_m$ représentent pour un instant des quantités quelconques, et soit encore
\[
\mathrm{S}_p=\sum z_i^p;
\]
$f(v)$ et $f_p(v)$ sont des polynomes entiers par rapport à $v$ et aux $\mathrm{S}$.

Soit maintenant
\[
2i\pi \mathrm{B}_p=\int \frac{\varphi(v)f_p(v)}{f(v)}\,dv,
\]
cette intégrale étant prise le long d'un cercle de rayon assez petit pour que $\varphi(v)$ soit convergent pour certaines valeurs des $x$, et assez grand pour contenir les $m$ racines de l'équation
\[
\varphi(v)=0
\]
pour ces mêmes valeurs des $x$.

Supposons, de plus, qu'on ne donne à $z_1,z_2,\ldots,z_m$ que des valeurs dont les points représentatifs soient compris à l'intérieur de ce cercle.

Cela est toujours possible.

Cette intégrale est une fonction continue des $\mathrm{S}$ et des $x$, et l'on a vu que dans le cas où tous les $z$ sont différents, c'est-à-dire où les $\mathrm{S}$ ne prennent pas certains systèmes particuliers de valeurs, cette intégrale se réduit à une fonction holomorphe des $\mathrm{S}$ et des $x$. Il en est donc encore de même dans le cas où les $z$ cessent d'être tous différents.

Pour exprimer que les $z$ se réduisent aux $m$ racines de l'équation
\[
\varphi(z)=0
\]
en tenant compte de leur degré de multiplicité, il faut encore écrire que les $\mathrm{B}_p$ sont nuls, c'est-à-dire qu'il faut égaler à zéro les mêmes fonctions holomorphes des $\mathrm{S}$ et des $x$ que dans le cas où il n'y a que des racines simples, c'est-à-dire que la démonstration précédente s'applique.

\Stmt
\textsc{Corollaire I.} --- \emph{Si $\varphi$ est une fonction algébroïde en $z,x_1,x_2,\ldots,x_n$
\Folio{LX}%
telle, qu'une de ses valeurs s'annule quand on a à la fois}
\[
z=x_1=x_2=\cdots=x_n=0,
\]
\emph{mais qu'aucune de ses valeurs ne s'annule, quel que soit $z$, quand on a à la fois}
\[
x_1=x_2=\cdots=x_n=0,
\]
\emph{si $z$ est défini en fonction des $x$ par l'équation}
\[
\varphi=0,
\]
\emph{$z$ est une fonction algébroïde en $x_1,x_2,\ldots,x_n$.}

\Stmt
En effet, la fonction $\varphi$ étant algébroïde en $z,x_1,x_2,\ldots,x_n$ est donnée par une équation
\[
\varphi^m+\mathrm{A}_{m-1}\varphi^{m-1}+\cdots+\mathrm{A}_1\varphi+\mathrm{A}_0=0,
\]
où les $\mathrm{A}$ sont holomorphes en $z,x_1,x_2,\ldots,x_n$.

L'équation $\varphi=0$ est donc équivalente à l'équation
\[
\mathrm{A}_0=0.
\]
Mais $\mathrm{A}_0$ est une fonction holomorphe en $z,x_1,\ldots,x_n$ qui s'annule quand toutes ces variables s'annulent, puisque $\varphi$ s'annule dans ce cas, mais qui ne s'annule pas, quel que soit $z$, quand tous les $x$ s'annulent, puisque $\varphi$ ne s'annule pas dans ce cas.

Donc $\mathrm{A}_0$ contient un ou plusieurs termes contenant une puissance de $z$ et indépendants des $x$.

Si $z^m$ est celui de ces termes dont le degré est le moins élevé, on retombe sur le cas étudié dans le lemme précédent, et $z$ est une fonction algébroïde de degré $m$ en $x_1,x_2,\ldots,x_n$.
\[
\text{C. Q. F. D.}
\]

\Stmt
\textsc{Corollaire II.} --- \emph{Si, dans une fonction holomorphe $\mathrm{F}$ en $x_1,x_2,\ldots,x_n$, on substitue à la place de ces variables $n$ fonctions $\varphi_1,\varphi_2,\ldots,\varphi_n$ de $p$ variables nouvelles $y_1,y_2,\ldots,y_p$, algébroïdes par rapport à $y_1,y_2,\ldots,y_p$ et s'annulant avec ces variables, la fonction $\mathrm{F}$ devient une fonction algébroïde en $y_1,y_2,\ldots,y_p$.}

\Stmt
En effet, les fonctions $\varphi_1,\varphi_2,\ldots,\varphi_n$ sont respectivement susceptibles de $m_1,m_2,\ldots,m_n$ valeurs différentes. En substituant dans $\mathrm{F}$ un système quelconque de ces valeurs, on donne à cette fonction
\[
m_1m_2\cdots m_n=\mathrm{M}
\]
valeurs différentes.

\Folio{LXI}%
Soient $\mathrm{F}_1,\mathrm{F}_2,\ldots,\mathrm{F}_{\mathrm{M}}$ ces valeurs. Les fonctions
\[
\sum_{i=1}^{i=\mathrm{M}}\mathrm{F}_i,
\quad \sum_{i=1}^{i=\mathrm{M}}\mathrm{F}_i^2,
\quad \ldots,
\quad \sum_{i=1}^{i=\mathrm{M}}\mathrm{F}_i^{\mathrm{M}}
\]
sont holomorphes par rapport aux différentes valeurs de $\varphi_1,\varphi_2,\ldots,\varphi_n$. De plus, elles sont symétriques par rapport aux différentes valeurs de $\varphi_1$, aux différentes valeurs de $\varphi_2$, etc.

Donc, en appelant $\mathrm{S}_{1p}$ la somme des $p^\text{ièmes}$ puissances des diverses valeurs de $\varphi_1$, $\mathrm{S}_{2p}$ la somme des $p^\text{ièmes}$ puissances des diverses valeurs de $\varphi_2$, les fonctions $\sum_{i=1}^{i=\mathrm{M}}\mathrm{F}_i^k$ sont holomorphes par rapport aux $\mathrm{S}$, c'est-à-dire (puisque les $\mathrm{S}$ sont holomorphes par rapport aux $y$) holomorphes par rapport aux $y$. C'est dire que la fonction $\mathrm{F}$ elle-même est algébroïde en $y_1,y_2,\ldots,y_p$.
\[
\text{C. Q. F. D.}
\]

\Stmt
\textsc{Lemme IV.} --- \emph{Si $\varphi_1,\varphi_2,\ldots,\varphi_p$ sont $p$ fonctions holomorphes en $z_1,z_2,\ldots,z_p,x_1,x_2,\ldots,x_n$, si ces fonctions s'annulent quand on annule tous les $z$ et tous les $x$, si les équations}
\[
\varphi_1=\varphi_2=\cdots=\varphi_p=0
\]
\emph{restent distinctes quand on annule tous les $x$, si l'on définit les $z$ en fonction des $x$ par les équations}
\[
\varphi_1=\varphi_2=\cdots=\varphi_p=0,
\]
\emph{les $p$ fonctions ainsi définies sont algébroïdes.}

\Stmt
En effet, supposons $p=2$ pour fixer les idées, $z_1$ et $z_2$ sont alors définis par les équations
\[
\varphi_1=0,
\quad \varphi_2=0;
\]
$\varphi_1$ et $\varphi_2$ ne peuvent s'annuler identiquement tous deux quand on fait
\[
z_2=x_1=x_2=\cdots=x_n=0,
\]
car alors les équations
\[
\varphi_1=\varphi_2=0
\]
cesseraient d'être distinctes quand on annulerait tous les $x$ et se réduiraient toutes deux à
\[
z_2=0.
\]
\Folio{LXII}%
Supposons que ce soit $\varphi_1$ qui ne s'annule pas identiquement quand
\[
z_2=x_1=x_2=\cdots=x_n=0;
\]
on pourra (Lemme III et Corollaire I) tirer de
\[
\varphi_1=0
\]
$z_1$ en fonction algébroïde de $z_2,x_1,x_2,\ldots,x_n$.

Substituons cette valeur de $z_1$ dans $\varphi_2$; cette fonction deviendra algébroïde en $z_2,x_1,x_2,\ldots,x_n$ (\emph{voir} Lemme III, Corollaire II). L'équation
\[
\varphi_2=0
\]
a donc un premier membre algébroïde en $z_2,x_1,x_2,\ldots,x_n$ et qui s'annule avec ces variables. De plus, $\varphi_2$ ne s'annule pas, quel que soit $z_2$, quand $x_1,x_2,\ldots,x_n$ s'annulent. Ce serait dire que les équations
\[
\varphi_1=0,
\quad \varphi_2=0
\]
cessent d'être distinctes quand les $x$ sont nuls. Donc $z_2$ est défini par l'équation $\varphi_2=0$ en fonction algébroïde de $x_1,x_2,\ldots,x_n$. Il en est de même de $z_1$, puisque rien ne le distingue de $z_2$.

Le lemme est donc démontré.

\Stmt
\emph{Remarque.} --- On remarquera que dans le lemme précédent on est obligé de faire une restriction, puisque l'on suppose que les équations
\[
\varphi_1=\varphi_2=\cdots=\varphi_n=0\Sic{h1062a}
\]
restent distinctes quand les $x$ s'annulent.

Les deux lemmes qui vont suivre ont pour but d'examiner ce qui se passe quand cette condition de restriction n'est pas satisfaite.

\Stmt
\textsc{Lemme V.} --- \emph{Si une fonction $z$ est définie en fonction de $x_1,x_2,\ldots,x_n$ par une équation}
\[
\varphi=0
\]
\emph{dont le premier membre est une fonction holomorphe en $z,x_1,x_2,\ldots,x_n$ s'annulant avec ces variables, on peut exprimer $z,x_1,x_2,\ldots,x_n$ par des fonctions algébroïdes de $n$ variables auxiliaires $\mu_1,\mu_2,\ldots,\mu_n$ s'annulant avec ces variables.}

\Stmt
En effet, toutes les dérivées partielles de $\varphi$ ne sont pas nulles, sans quoi cette fonction serait identiquement nulle. Supposons que toutes les dérivées
\Folio{LXIII}%
partielles d'ordre $m$ ne soient pas nulles, mais que toutes les dérivées d'ordre inférieur à $m$ le soient.

Si parmi ces dérivées d'ordre $m$ qui ne s'annulent pas se trouve $\dfrac{d^m\varphi}{dx_1^m}$, par exemple, on pourra exprimer $x_1$ en fonction algébroïde de $z,x_2,x_3,\ldots,x_n$,
\[
x_1=f(z,x_2,x_3,\ldots,x_n),
\]
et alors il suffira de poser
\[
z=\mu_1,
\quad x_2=\mu_2,
\quad x_3=\mu_3,
\quad \ldots,
\quad x_n=\mu_n,
\quad x_1=f(\mu_1,\mu_2,\mu_3,\ldots,\mu_n)
\]
pour satisfaire à l'énoncé du lemme.

Si l'on a, au contraire,
\[
\frac{d^m\varphi}{dz^m}=\frac{d^m\varphi}{dx_1^m}=\cdots=\frac{d^m\varphi}{dx_n^m}=0,
\]
on posera
\[
\begin{gathered}
z=\lambda_1y_1+\lambda_2y_2+\cdots+\lambda_ny_n+\lambda_{n+1}y_{n+1},\\
x_1=\alpha_{1,1}y_1+\alpha_{1,2}y_2+\cdots+\alpha_{1,n+1}y_{n+1},\\
\cdots\cdots\cdots\cdots\cdots\cdots\cdots,\\
x_n=\alpha_{n,1}y_1+\alpha_{n,2}y_2+\cdots+\alpha_{n,n+1}y_{n+1}.
\end{gathered}
\]
On pourra toujours choisir les $\lambda$ et les $\alpha$ de telle sorte que leur déterminant ne soit pas nul et qu'après la substitution
\[
\frac{d^m\varphi}{dy_{n+1}^m}\gtrless0.
\]
On aura alors $y_{n+1}$ en fonction algébroïde de $y_1,y_2,\ldots,y_n$,
\[
y_{n+1}=f(y_1,y_2,\ldots,y_n),
\]
et il suffira encore de poser
\[
y_1=\mu_1,
\quad y_2=\mu_2,
\quad \ldots,
\quad y_n=\mu_n,
\]
\[
\begin{gathered}
z=\sum_{i=1}^{i=n}\lambda_i\mu_i+\lambda_{n+1}f(\mu_1,\mu_2,\ldots,\mu_n),\\
x_1=\sum_{i=1}^{i=n}\alpha_{1,i}\mu_i+\lambda_{n+1}f\Sic{h1063a},\\
\cdots\cdots\cdots\cdots,\\
x_n=\sum_{i=1}^{i=n}\alpha_{n,i}\mu_i+\lambda_{n+1}f\Sic{h1063a}
\end{gathered}
\]
pour satisfaire à l'énoncé du lemme.

\Stmt
\Folio{LXIV}%
\emph{Remarque.} --- Il faut remarquer que cette nouvelle manière de définir la fonction $z$ ne nous en fait connaître qu'un élément plus restreint que ceux que les lemmes III et IV nous permettaient d'étudier. Des fonctions algébroïdes définies par ces lemmes nous connaissions un élément limité par ces conditions que les modules de $x_1,x_2,\ldots,x_n$ restent respectivement plus petits que certaines quantités données.

Les éléments définis par le lemme V seront restreints encore par d'autres conditions, par exemple que, les modules des $x$ restant plus petits que certaines quantités données, les modules de
\[
\frac{x_2}{x_1},\quad \frac{x_3}{x_1},\quad \ldots,
\quad \frac{x_n}{x_1}
\]
soient eux-mêmes plus petits que certaines quantités données.

\Stmt
\textsc{Lemme VI.} --- \emph{Si $p$ fonctions $z_1,z_2,\ldots,z_p$ de $n$ variables $x_1,x_2,\ldots,x_n$ sont définies par $p$ équations}
\[
\varphi_1=0,
\quad \varphi_2=0,
\quad \ldots,
\quad \varphi_p=0
\]
\emph{dont les premiers membres sont des fonctions holomorphes en $z_1,z_2,\ldots,z_p,x_1,x_2,\ldots,x_n$ et s'annulant avec ces variables, les fonctions $z_1,z_2,\ldots,z_p$ et les variables anciennes $x_1,x_2,\ldots,x_n$ peuvent s'exprimer par des fonctions algébroïdes de $n$ nouvelles variables convenablement choisies $\mu_1,\mu_2,\ldots,\mu_n$ et qui s'annulent avec ces nouvelles variables.}

\Stmt
En effet, supposons $p=2$, pour fixer les idées; $z_1$ et $z_2$ sont alors définis par les équations
\[
\varphi_1=0,
\quad \varphi_2=0.
\]
En vertu du lemme V, on peut tirer de $\varphi_1=0$ les $z$ et les $x$ en fonctions algébroïdes par rapport à $n+1$ nouvelles variables que nous appellerons $\nu_1,\nu_2,\ldots,\nu_{n+1}$ et s'annulant avec ces variables. Substituons ces valeurs dans $\varphi_2$; cette fonction deviendra une fonction algébroïde de $\nu_1,\nu_2,\ldots,\nu_{n+1}$ (Lemme III, Corollaire II).

On a donc
\[
\varphi_2^m+\mathrm{A}_{m-1}\varphi_2^{m-1}+\cdots+\mathrm{A}_1\varphi_2+\mathrm{A}_0=0,
\]
où les $\mathrm{A}$ sont holomorphes en $\nu_1,\nu_2,\ldots,\nu_n,\nu_{n+1}$. Donc, égaler $\varphi_2$ à zéro, c'est égaler $\mathrm{A}_0$ à zéro.

Or, en vertu du lemme V, on peut
tirer de
\[
\mathrm{A}_0=0
\]
\Folio{LXV}%
$\nu_1,\nu_2,\ldots,\nu_{n+1}$ en fonctions algébroïdes de $n$ variables nouvelles $\mu_1,\mu_2,\ldots,\mu_n$ et s'annulant avec ces variables.

Donc, les $z$ et les $x$ étant des fonctions algébroïdes des $\nu$, qui sont des fonctions algébroïdes des $\mu$, sont des fonctions algébroïdes des $\mu$. De plus, $z$ et les $x$, s'annulant quand on annule les $\nu$, qui eux-mêmes s'annulent quand les $\mu$ sont égaux à zéro, se réduisent à zéro quand on fait
\[
\mu_1=\mu_2=\cdots=\mu_n=0. \qquad \text{C. Q. F. D.}
\]

\Stmt
\emph{Remarque.} --- La remarque relative au lemme V s'applique également au lemme VI.

\begin{headc}
\textbf{Généralités.}
\end{headc}

Nous nous proposons d'étudier les propriétés d'une fonction $z$ de $n$ variables $x_1,x_2,\ldots,x_n$ qui est liée à ses dérivées partielles du premier ordre, que nous appellerons
\[
p_1=\frac{dz}{dx_1},
\quad p_2=\frac{dz}{dx_2},
\quad \ldots,
\quad p_n=\frac{dz}{dx_n},
\]
par une relation de la forme
\[
\mathrm{F}(z,x_1,x_2,\ldots,x_n,p_1,p_2,\ldots,p_n)=0.
\]
Nous supposerons, pour simplifier, que $\mathrm{F}$ est un polynome entier par rapport à $z$, aux $p$ et aux $x$, et nous poserons, conformément à l'usage,
\[
\mathrm{Z}=\frac{d\mathrm{F}}{dz},
\quad \mathrm{X}_i=\frac{d\mathrm{F}}{dx_i},
\quad \mathrm{P}_i=\frac{d\mathrm{F}}{dp_i}.
\]
Nous nous bornerons, comme l'a fait Cauchy, à étudier un élément de la fonction $z$, c'est-à-dire la série des valeurs que prend cette fonction quand on donne à $x_1,x_2,\ldots,x_n$ des séries de valeurs telles que, si
\[
\alpha_1,\alpha_2,\ldots,\alpha_n
\]
sont des constantes imaginaires données,
\[
\beta_1,\beta_2,\ldots,\beta_n
\]
des constantes réelles et positives, les modules de $x_1-\alpha_1$, $x_2-\alpha_2$, $\ldots$, $x_n-\alpha_n$ restent plus petits respectivement que $\beta_1,\beta_2,\ldots,\beta_n$.

On pourra toujours supposer que
\[
\alpha_1=\alpha_2=\cdots=\alpha_n=0,
\]
\Folio{LXVI}%
car, si cela n'était pas, on poserait
\[
x_1=y_1+\alpha_1,
\quad x_2=y_2+\alpha_2,
\quad \ldots,
\quad x_n=y_n+\alpha_n,
\]
et avec ces nouvelles variables on serait ramené au cas où les $\alpha$ sont nuls.

De même on supposera toujours que la valeur que prend la fonction $z$ quand les $x$ s'annulent est zéro, car, si cela n'était pas, si par exemple $z$ prenait alors une valeur finie $\beta$, on poserait
\[
z=z_1+\beta,
\]
si $z$ prenait une valeur infinie, on poserait
\[
z=\frac1{z_1},
\]
et de toute façon on serait amené au cas où $z$ s'annule avec les $x$.

Il pourrait arriver qu'on soit obligé d'étudier un élément de fonction plus restreint encore, comme on a vu que cela avait lieu, par exemple, dans les cas où s'applique le lemme V (\emph{voir} la Remarque).

L'étude que nous nous proposons de faire de l'équation
\[
\mathrm{F}=0
\]
comprend la résolution de trois problèmes.

\begin{headc}
\textbf{PROBLÈME I.}
\end{headc}

\begin{quoteu}\itshape
Rechercher quelles sont les intégrales $z$ de l'équation $\mathrm{F}=0$ qui sont holomorphes en $x_1,x_2,\ldots,x_n$.
\end{quoteu}

\begin{headc}
\textbf{PROBLÈME II.}
\end{headc}

\begin{quoteu}\itshape
Intégrer les équations différentielles
\end{quoteu}
\begin{equation*}\tag{4}
\frac{dz}{\sum_i p_i\mathrm{P}_i}=\frac{dx_1}{\mathrm{P}_1}=\frac{dx_2}{\mathrm{P}_2}=\cdots=\frac{dx_n}{\mathrm{P}_n}=\frac{-dp_1}{\mathrm{X}_1+p_1\mathrm{Z}}=\cdots=\frac{-dp_n}{\mathrm{X}_n+p_n\mathrm{Z}}:
\end{equation*}
\begin{quote}\itshape
1\textsuperscript{o} Sous la forme
\end{quote}
\begin{equation*}\tag{5}
\varphi_1=\mathrm{K}_1,
\quad \varphi_2=\mathrm{K}_2,
\quad \ldots,
\quad \varphi_{2n}=\mathrm{K}_{2n},
\end{equation*}
\emph{où les $\mathrm{K}$ sont des constantes arbitraires, les $\varphi$ des fonctions connues de $z$, des $x$ et des $p$;}

\begin{quote}\itshape
2\textsuperscript{o} Sous la forme
\end{quote}
\begin{equation*}\tag{6}
x_1=\psi_1,
\quad x_2=\psi_2,
\quad \ldots,
\quad x_{n-1}=\psi_{n-1},
\quad z=\psi_n,
\quad p_1=\psi_{n+1},
\quad \ldots,
\quad p_n=\psi_{2n},
\end{equation*}
\emph{où les $\psi$ sont des fonctions connues de $x_n$ et de $2n$ constantes arbitraires.}

\Folio{LXVII}%
\begin{headc}
\textbf{PROBLÈME III.}
\end{headc}

\begin{quoteu}\itshape
Rechercher quelle est l'intégrale
\[
z=f(x_1,x_2,\ldots,x_n)
\]
qui satisfait à l'équation $\mathrm{F}=0$ et qui se réduit identiquement à une fonction holomorphe donnée en $x_1,x_2,\ldots,x_n$
\[
\beta(x_1,x_2,\ldots,x_n)
\]
quand une autre fonction holomorphe donnée en $x_1,x_2,\ldots,x_n$
\[
\theta(x_1,x_2,\ldots,x_n)
\]
est égale à zéro.
\end{quoteu}

Le problème peut encore s'énoncer d'une autre manière. En effet, les deux équations
\[
z-\beta=0,
\quad \theta=0
\]
nous permettent, en vertu du lemme VI, d'exprimer $z,x_1,x_2,\ldots,x_n$ en fonctions algébroïdes de $n-1$ variables auxiliaires $\mu_1,\mu_2,\ldots,\mu_{n-1}$, ces fonctions s'annulant avec ces nouvelles variables, soit
\[
\begin{gathered}
z=\beta_1(\mu_1,\mu_2,\ldots,\mu_{n-1}),\\
x_1=\theta_1(\mu_1,\mu_2,\ldots,\mu_{n-1}),\\
\cdots\cdots\cdots\cdots,\\
x_n=\theta_n(\mu_1,\mu_2,\ldots,\mu_{n-1}).
\end{gathered}
\]
Le problème III s'énonce alors :

\begin{quote}\itshape
Trouver une intégrale de l'équation $\mathrm{F}=0$ qui se réduise identiquement à $\beta_1$ quand on y remplace respectivement $x_1,x_2,\ldots,x_n$ par $\theta_1,\theta_2,\ldots,\theta_n$.
\end{quote}

Cauchy et Jacobi sont arrivés à peu près en même temps à ramener la résolution du problème III à celle du problème II. Rappelons en quelques mots les résultats auxquels sont arrivés ces deux grands géomètres.

\begin{headc}
\textbf{Équations linéaires.}
\end{headc}

Supposons que l'équation $\mathrm{F}=0$ soit de
la forme
\[
\mathrm{X}_1p_1+\mathrm{X}_2p_2+\cdots+\mathrm{X}_np_n-\mathrm{Z}=0,
\]
\Folio{LXVIII}%
où $\mathrm{X}_1,\mathrm{X}_2,\ldots,\mathrm{X}_n,\mathrm{Z}$ sont des fonctions connues de $x_1,x_2,\ldots,x_n,z$. Les équations différentielles (4), qui portent le nom d'\emph{équations des caractéristiques}, prennent alors la forme
\begin{equation*}\tag{4}
\frac{dx_1}{\mathrm{X}_1}=\frac{dx_2}{\mathrm{X}_2}=\cdots=\frac{dx_n}{\mathrm{X}_n}=\frac{dz}{\mathrm{Z}}.
\end{equation*}
Supposons que le problème II soit résolu, c'est-à-dire que l'on ait les intégrales des équations (4) sous la double forme
\begin{equation*}\tag{5}
\varphi_1=\mathrm{K}_1,
\quad \varphi_2=\mathrm{K}_2,
\quad \ldots,
\quad \varphi_n=\mathrm{K}_n,
\end{equation*}
\begin{equation*}\tag{6}
x_1=\psi_1,
\quad x_2=\psi_2,
\quad \ldots,
\quad x_{n-1}=\psi_{n-1}
\quad z=\psi_n;
\end{equation*}
on trouvera l'intégrale que l'on se propose de chercher dans le problème III, en substituant respectivement, dans $\varphi_1,\varphi_2,\ldots,\varphi_n$, $\beta_1,\theta_1,\theta_2,\ldots,\theta_n$ à la place de $z,x_1,x_2,\ldots,x_n$, ce qui donnera à ces fonctions $\varphi$ la forme
\[
\gamma_1(\mu_1,\mu_2,\ldots,\mu_{n-1}),
\quad
\gamma_2(\mu_1,\mu_2,\ldots,\mu_{n-1}),
\quad \ldots,
\quad
\gamma_n(\mu_1,\mu_2,\ldots,\mu_{n-1});
\]
et, en substituant ensuite respectivement, dans $\psi_1,\psi_2,\ldots,\psi_n$, $\gamma_1,\gamma_2,\ldots,\gamma_n$ à la place de $\mathrm{K}_1,\mathrm{K}_2,\ldots,\mathrm{K}_n$, on aura ainsi l'expression de $z,x_1,x_2,\ldots,x_{n-1}$ en fonction de $x_n$ et des $\mu$. Ce sera l'expression implicite de l'intégrale cherchée, et ensuite, quand cela sera possible, on éliminera les $\mu$ entre les équations qui constituent cette expression et l'on résoudra par rapport à l'intégrale pour en avoir l'expression explicite.

\begin{headc}
\textbf{Équations non linéaires.}
\end{headc}

Cauchy a fait voir d'abord, en ce qui concerne les équations non linéaires, que, si l'intégrale cherchée existe :

1\textsuperscript{o} Les dérivées partielles du premier ordre $p_1,p_2,\ldots,p_n$ doivent se réduire identiquement, quand on y remplace respectivement $x_1,x_2,\ldots,x_n$ par $\theta_1,\theta_2,\ldots,\theta_n$, à certaines fonctions $\omega_1,\omega_2,\ldots,\omega_n$ faciles à déterminer.

2\textsuperscript{o} Si les équations
\begin{equation*}\tag{4}
\frac{dz}{\sum p_i\mathrm{P}_i}=\frac{dx_1}{\mathrm{P}_1}=\cdots=\frac{dx_n}{\mathrm{P}_n}=\frac{-dp_1}{\mathrm{X}_1+p_1\mathrm{Z}}=\cdots=\frac{-dp_n}{\mathrm{X}_n+p_n\mathrm{Z}}
\end{equation*}
ont été intégrées sous la double forme
\begin{equation*}\tag{5}
\varphi_1=\mathrm{K}_1,
\quad \ldots,
\quad \varphi_{2n}=\mathrm{K}_{2n},
\end{equation*}
\begin{equation*}\tag{6}
x_1=\psi_1,
\quad \ldots,
\quad p_n=\psi_{2n},
\end{equation*}
\Folio{LXIX}%
nous obtiendrons l'expression implicite de cette intégrale de la manière suivante.

Dans $\varphi_1,\varphi_2,\ldots,\varphi_{2n}$ remplaçons respectivement
\[
z,p_1,p_2,\ldots,p_n,x_1,x_2,\ldots,x_n
\]
par
\[
\beta_1,\omega_1,\omega_2,\ldots,\omega_n,\theta_1,\theta_2,\ldots,\theta_n;
\]
ces fonctions $\varphi$ deviendront des fonctions des $\mu$, que nous appellerons
\[
y_1,y_2,\ldots,y_{2n}.
\]
Dans $\psi_1,\psi_2,\ldots,\psi_{2n}$, remplaçons respectivement
\[
\mathrm{K}_1,\mathrm{K}_2,\ldots,\mathrm{K}_{2n}
\]
par
\[
y_1,y_2,\ldots,y_{2n},
\]
nous aurons $x_1,x_2,\ldots,x_{n-1},\allowbreak z,\allowbreak p_1,p_2,\ldots,p_n$ en fonction de $x_n$ et des $\mu$, et ce sera l'expression implicite de l'intégrale cherchée, si cette intégrale existe.

Enfin, Cauchy a fait voir que, pour que la fonction $z$ ainsi définie représente \emph{réellement} une intégrale de l'équation $\mathrm{F}=0$, il faut et il suffit que les fonctions
\[
\mathrm{J}_i=\frac{dz}{d\mu_i}-p_1\frac{dx_1}{d\mu_i}-p_2\frac{dx_2}{d\mu_i}-\cdots-p_{n-1}\frac{dx_{n-1}}{d\mu_i}
\]
soient identiquement nulles.

\Stmt
\emph{Remarque I.} --- On peut toujours supposer que $\omega_1,\omega_2,\ldots,\omega_n$ sont algébroïdes en $\mu_1,\mu_2,\ldots,\mu_{n-1}$.

En effet, les fonctions $\omega_1,\omega_2,\ldots,\omega_n$ sont définies par
\[
\mathrm{F}(\beta_1,\theta_1,\theta_2,\ldots,\theta_n,\omega_1,\omega_2,\ldots,\omega_n)=0
\]
et par $n-1$ équations telles que
\[
\frac{d\beta_1}{d\mu_i}=\frac{d\theta_1}{d\mu_i}\omega_1+\frac{d\theta_2}{d\mu_i}\omega_2+\cdots+\frac{d\theta_n}{d\mu_i}\omega_n.
\]
Si ces $n$ équations permettent d'exprimer les $\omega$ en fonctions algébroïdes des $\mu$, il n'y a pas de difficulté.

Si au contraire cela n'a pas lieu, on pourra toujours, en vertu du lemme VI, tirer de ces $n$ équations
\[
\mu_1,\mu_2,\ldots,\mu_{n-1},\omega_1,\omega_2,\ldots,\omega_n,
\]
\Folio{LXX}%
en fonctions algébroïdes de $n-1$ nouvelles variables
\[
\nu_1,\nu_2,\ldots,\nu_{n-1}.
\]
On fera jouer alors à ces variables nouvelles le rôle que jouaient $\mu_1,\mu_2,\ldots,\mu_{n-1}$, et il est facile de voir que $\beta_1$, les $\theta$ et les $\omega$ s'expriment en fonctions algébroïdes de $\nu_1,\nu_2,\ldots,\nu_{n-1}$.

\Stmt
\emph{Remarque II.} --- La remarque qui précède ne s'applique pas aux cas où $\omega_1,\omega_2,\ldots,\omega_n$ ne gardent pas des valeurs finies quand on annule les $\mu$.

\Stmt
\emph{Remarque III.} --- Parmi les intégrales des équations des caractéristiques mises sous la forme
\begin{equation*}\tag{5}
\varphi_1=\mathrm{K}_1,
\quad \varphi_2=\mathrm{K}_2,
\quad \ldots,
\quad \varphi_{2n}=\mathrm{K}_{2n},
\end{equation*}
il y en a une, $\varphi_{2n}$ par exemple, qui n'est autre que le premier membre $\mathrm{F}$ de l'équation $\mathrm{F}=0$. Donc, quand on prendra les intégrales des équations (4) sous la seconde forme
\[
\tag{6} x_1=\psi_1,\quad x_2=\psi_2,\quad \ldots,\quad p_n=\psi_{2n},
\]
on pourra remplacer partout, dans $\psi_1,\psi_2,\ldots,\psi_{2n}$, $\mathrm{K}_{2n}$ par zéro.

\begin{headc}
\textbf{Propriétés des fonctions $\mathrm{J}$.}
\end{headc}

On a vu que la méthode de Cauchy pour l'intégration des équations aux différences partielles était soumise à une restriction.

La fonction à laquelle elle conduit ne représente l'intégrale cherchée que si certaines fonctions $\mathrm{J}_1,\mathrm{J}_2,\ldots,\mathrm{J}_{n-1}$ sont identiquement nulles.

Or Cauchy a démontré :

1\textsuperscript{o} Que ces fonctions sont nulles quand on y remplace $x_n$ par $\theta_n(\mu_1,\mu_2,\ldots,\mu_{n-1})$;

2\textsuperscript{o} Qu'elles satisfont à l'équation
\[
\mathrm{P}_n\frac{d\mathrm{J}}{dx_n}=-\mathrm{JZ},
\]
c'est-à-dire que, $\mathrm{J}_0$ étant la valeur de $\mathrm{J}$ quand $x_n=\theta_n$,
\[
\mathrm{J}=\mathrm{J}_0e^{-\int \frac{\mathrm{Z}}{\mathrm{P}_n}\,dx_n}.
\]
\Folio{LXXI}%
Supposons que l'on ait donné aux $\mu$ des valeurs quelconques, par exemple
\[
\mu_1=\mu_2=\cdots=\mu_{n-1}=0;
\]
l'intégrale sera prise depuis la valeur de $x_n$, qui correspond à $x_n=\theta_n$, c'est-à-dire depuis zéro, jusqu'à une valeur quelconque de cette variable.

Si $\mathrm{P}_n\gtrless0$, il est évident que l'intégrale
\[
\int dx_n\,\frac{\mathrm{Z}}{\mathrm{P}_n}
\]
conserve une valeur finie et déterminée, et, par conséquent, puisque
\[
\mathrm{J}_0=0,
\]
que $\mathrm{J}$ est identiquement nul.

Si $\mathrm{P}_n=0$, mais que $\mathrm{P}_i$ par exemple ne soit pas nul, on fera jouer à $x_i$ le rôle qu'on avait fait jouer à $x_n$, c'est-à-dire que, au lieu de résoudre les équations
\begin{equation*}\tag{5}
\varphi_1=\mathrm{K}_1,
\quad \ldots,
\quad \varphi_{2n}=\mathrm{K}_{2n}
\end{equation*}
en fonction de $x_n$ pour les amener à la forme
\begin{equation*}\tag{6}
x_1=\psi_1,
\quad x_2=\psi_2,
\quad \ldots,
\quad x_{n-1}=\psi_{n-1},
\quad z=\psi_n,
\quad p_1=\psi_{n+1}
\quad \ldots,
\end{equation*}
on les résoudra en fonction de $x_i$; l'intégrale $\displaystyle\int dx_n\,\frac{\mathrm{Z}}{\mathrm{P}_n}$ sera remplacée par l'intégrale $\displaystyle\int dx_i\,\frac{\mathrm{Z}}{\mathrm{P}_i}$, qui conservera une valeur finie, et les fonctions de $\mathrm{J}$\Sic{h1071a} seront encore nulles.

Si
\[
\mathrm{P}_1=\mathrm{P}_2=\cdots=\mathrm{P}_n=0,
\]
mais que
\[
\mathrm{X}_i+p_i\mathrm{Z}\gtrless0,
\]
on résoudra les équations (5) en fonction de $p_i$, et à la place de l'intégrale $\displaystyle\int dx_n\,\frac{\mathrm{Z}}{\mathrm{P}_n}$ on rencontrera l'intégrale $\displaystyle\int dp_i\,\frac{\mathrm{Z}}{\mathrm{X}_i+p_i\mathrm{Z}}$, dont la valeur est aussi finie.

Dans ce cas encore, les fonctions $\mathrm{J}$ sont identiquement nulles.

On n'a donc à se préoccuper de la condition de restriction relative aux fonctions $\mathrm{J}$ que dans les cas où l'on a à la fois
\[
\mathrm{P}_1=\mathrm{P}_2=\cdots=\mathrm{P}_n=0,
\]
\[
\mathrm{X}_1+p_1\mathrm{Z}=\mathrm{X}_2+p_2\mathrm{Z}=\cdots=\mathrm{X}_n+p_n\mathrm{Z}=0.
\]

\ornament

\Folio{LXXII}%
\Unit{th2}
\begin{headc}
{\Large PREMIÈRE PARTIE.}\\[0.8em]
{\small ÉTUDE DES CAS OU L’ON N’A PAS A LA FOIS}\\[0.6em]
$\mathrm{P}_1=\mathrm{P}_2=\cdots=\mathrm{P}_n=0,$\\[0.35em]
$\mathrm{X}_1+p_1\mathrm{Z}=\mathrm{X}_2+p_2\mathrm{Z}=\cdots=\mathrm{X}_n+p_n\mathrm{Z}=0.$
\end{headc}

Dans ces cas on n’a pas, comme on vient de le voir, à se préoccuper de la condition relative aux J.

On suppose d’abord :

1\textsuperscript{o} Qu’on veuille étudier une intégrale autour du point
\[
z=x_1=x_2=\cdots=x_n=0,
\]
cette intégrale étant assujettie à se réduire à
\[
\beta(x_1,x_2,\ldots,x_n)
\]
quand on a
\[
\theta(x_1,x_2,\ldots,x_n)=0,
\]
$\beta$ et $\theta$ étant des fonctions holomorphes des $x$ qui s’annulent avec ces variables;

2\textsuperscript{o} Que les fonctions $\omega_1,\omega_2,\ldots,\omega_n$ auxquelles les dérivées $p_1,p_2,\ldots,p_n$ sont assujetties à se réduire, comme on l’a vu plus haut, quand
\[
\theta=0,
\]
prennent, quand les $x$ s’annulent, des valeurs finies
\[
y_1,\quad y_2,\quad \ldots,\quad y_n;
\]

3\textsuperscript{o} Qu’en substituant
\[
0,\quad 0,\quad 0,\quad \ldots,\quad 0,\quad y_1,\quad y_2,\quad \ldots,\quad y_n,
\]
dans
\[
\mathrm{P}_1,\quad \mathrm{P}_2,\quad \ldots,\quad \mathrm{P}_n,
\]
\[
\mathrm{X}_1+p_1\mathrm{Z},\quad \ldots,\quad \mathrm{X}_n+p_n\mathrm{Z},
\]
à la place de
\[
z,\quad x_1,\quad x_2,\quad \ldots,\quad x_n,\quad p_1,\quad p_2,\quad \ldots,\quad p_n,
\]
toutes ces fonctions ne s’annulent pas à la fois.

\begin{headc}
\textbf{PROBLÈME I.}
\end{headc}

Le problème I a été résolu successivement par Cauchy, par M\textsuperscript{me} de Kowalewski et par M. Darboux.

\Stmt
\Folio{LXXIII}%
\textsc{Théorème de M\textsuperscript{me} de Kowalewski.} — \emph{Si $\theta(x_1,x_2,\ldots,x_n)$ se réduit identiquement à $x_n$, c’est-à-dire si l’on a à étudier une intégrale qui se réduit à $\beta$ pour $x_n=0$, cette intégrale est holomorphe, pourvu que}
\[
\mathrm{P}_n\gtrless0.
\]
(\emph{Journal de Crelle}, t. 80, p. 13.)

\begin{headc}
\textbf{PROBLÈME II.}
\end{headc}

I. \emph{Intégrer les équations} (4) \emph{sous la forme} (5).

Cela revient à chercher $2n$ intégrales distinctes de l’équation linéaire
\begin{equation*}\tag{7}
\sum_i \frac{d\varphi}{dp_i}(\mathrm{X}_i+p_i\mathrm{Z})-\sum_i \frac{d\varphi}{dx_i}\mathrm{P}_i-
\frac{d\varphi}{dz}\sum_i \mathrm{P}_ip_i=0.
\end{equation*}

Or un au moins des coefficients de cette équation, $\mathrm{P}_1$ par exemple, est différent de zéro.

Cherchons donc $2n$ intégrales de l’équation (7) assujetties à se réduire respectivement, quand $x_1=0$, à
\[
\begin{gathered}
f_1(x_2,x_3,\ldots,x_n,\allowbreak z,\allowbreak p_1,p_2,\ldots,p_n),\\
f_2(x_2,x_3,\ldots,x_n,\allowbreak z,\allowbreak p_1,p_2,\ldots,p_n),\\
\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots,\\
f_{2n}(x_2,x_3,\ldots,x_n,\allowbreak z,\allowbreak p_1,p_2,\ldots,p_n).
\end{gathered}
\]

1\textsuperscript{o} Où $f_1,f_2,\ldots,f_{2n}$ sont des fonctions holomorphes en $x_2,x_3,\ldots,x_n,z,p_1-y_1,p_2-y_2,\ldots,p_n-y_n$;

2\textsuperscript{o} Où $f_{2n}$ n’est autre chose que ce que devient le premier membre de $\mathrm{F}=0$ quand on y fait $x_1=0$;

3\textsuperscript{o} Où le déterminant fonctionnel des $f$ par rapport à
\[
x_2,\quad x_3,\quad \ldots,\quad x_n,\quad z,\quad p_1,\quad p_2,\quad \ldots,\quad p_n
\]
ne s’annule pas quand ces variables se réduisent respectivement à
\[
0,\quad 0,\quad \ldots,\quad 0,\quad 0,\quad y_1,\quad y_2,\quad \ldots,\quad y_n.
\]

On peut toujours faire toutes ces suppositions.

Or, en vertu du théorème de M\textsuperscript{me} de Kowalewski, les $2n$ intégrales ainsi définies sont holomorphes en
\[
x_1,\quad x_2,\quad \ldots,\quad x_n,\quad z,\quad p_1-y_1,\quad p_2-y_2,\quad \ldots,\quad p_n-y_n
\]
et, d’ailleurs, la dernière se réduit à $\mathrm{F}$.

\Folio{LXXIV}%
Les intégrales cherchées du système (4) sont donc
\[
\varphi_1=\mathrm{K}_1,\quad \varphi_2=\mathrm{K}_2,\quad \ldots,\quad \varphi_{2n-1}=\mathrm{K}_{2n-1},\quad \mathrm{F}=\mathrm{K}_{2n},
\]
où $\varphi_1,\varphi_2,\ldots,\varphi_{2n-1}$ sont holomorphes en $x_1,x_2,\ldots,x_n,z,p_1-y_1,\ldots,p_n-y_n$.

II. Soit maintenant à \emph{amener les intégrales du système} (4) \emph{sous la forme} (6).

Cela revient à résoudre le système (5) par rapport à toutes les variables qui y entrent en fonction de l’une d’elles, en fonction de $x_1$ par exemple.

Or le déterminant fonctionnel des $\varphi$ par rapport à $x_2,\ldots,x_n,\allowbreak z,\allowbreak p_1,\ldots,p_n$ n’est autre chose, pour les valeurs initiales, que le déterminant fonctionnel des $f$ par rapport aux mêmes variables, qui n’est pas nul, par hypothèse.

Donc le théorème de MM. Briot et Bouquet s’applique, et l’on peut exprimer\[x_2,x_3,\ldots,x_n,\allowbreak z,\allowbreak p_1,p_2,\ldots,p_n\]en fonctions holomorphes de $x_1$ et des K :
\begin{equation*}\tag{6}
\begin{gathered}
z=\psi_1,\quad x_2=\psi_2,\quad \ldots,\quad x_n=\psi_n,\\
p_1=\psi_{n+1},\quad \ldots,\quad p_n=\psi_{2n}.
\end{gathered}
\end{equation*}

\begin{headc}
\textbf{PROBLÈME III.}
\end{headc}

\begin{headu}
\textsc{Premier cas.}
\end{headu}

\Stmt
\textsc{Théorème I.} --- \emph{Dans le cas où}
\[
\sum_i \mathrm{P}_i\frac{d\theta}{dx_i}
\]
\emph{ne s’annule pas pour les valeurs initiales des variables, l’intégrale $z$ est holomorphe.}

\Stmt
En effet, faisons un changement de variables en posant
\begin{equation*}\tag{8}
y=\theta(x_1,x_2,\ldots,x_n).
\end{equation*}
Puisque
\begin{equation*}\tag{9}
\sum \mathrm{P}_i\frac{d\theta}{dx_i}\gtrless0,
\end{equation*}
toutes les valeurs initiales des $\dfrac{d\theta}{dx_i}$ ne sont pas nulles; soit, par exemple,
\[
\frac{d\theta}{dx_1}\gtrless0.
\]
On pourra résoudre alors l’équation (8) par rapport à $x_1$, et l’on
aura
\[
x_1=\mathrm{G}(y,x_2,\ldots,x_n),
\]
$\mathrm{G}$ étant holomorphe.

\Folio{LXXV}%
Soient $q_1,q_2,\ldots,q_n$ les nouvelles dérivées partielles de $z$ par rapport à
\[
y,\quad x_2,\quad \ldots,\quad x_n;
\]
on aura
\[
\begin{gathered}
p_1=q_1\frac{d\theta}{dx_1},\\
p_2=q_1\frac{d\theta}{dx_2}+q_2,\\
\cdots\cdots\cdots\cdots,\\
p_n=q_1\frac{d\theta}{dx_n}+q_n.
\end{gathered}
\]
Soient $\mathrm{Q}_1,\mathrm{Q}_2,\ldots,\mathrm{Q}_n$ les dérivées de $\mathrm{F}$ par rapport à $q_1,q_2,\ldots,q_n$ : on aura
\[
\mathrm{Q}_1=\sum \mathrm{P}_i\frac{d\theta}{dx_i}\gtrless0.
\]

L’intégrale cherchée est donc assujettie à se réduire à une fonction
\[
\beta[\mathrm{G}(y,x_2,\ldots,x_n),x_2,\ldots,x_n],
\]
qui est holomorphe en $y,x_2,\ldots,x_n$ quand
\[
y=0,
\]
et d’ailleurs
\[
\mathrm{Q}_1\gtrless0.
\]
Donc le théorème de M\textsuperscript{me} de Kowalewski s’applique, et $z$ est holomorphe en $y,x_2,\ldots,x_n$ et par conséquent aussi en $x_1,x_2,\ldots,x_n$.
\[
\text{C. Q. F. D.}
\]

\Stmt
\emph{Interprétation géométrique.} --- Supposons que l’on n’ait que deux variables indépendantes $x$ et $y$; l’intégrale
\[
z=f(x,y)
\]
peut alors être considérée comme représentant une surface S.

Il est facile, dans ce cas, de trouver une interprétation géométrique de la condition (9).

L’équation $\mathrm{F}=0$ signifie qu’au point
\[
x=y=z=0,
\]
c’est-à-dire à l’origine, le plan tangent P à la surface S est tangent à un cône donné C.

Dire que l’intégrale $z$ est assujettie à se réduire à $\beta$ quand on a $\theta=0$, c’est dire que S est assujetti à passer par une courbe donnée A qui passe elle-même
\Folio{LXXVI}%
par l’origine, et par conséquent que le plan P passe par la tangente à l’origine T à la courbe A.

On obtiendra donc le plan P en menant par T un plan tangent à C. On pourra en général en mener plusieurs, c’est-à-dire que par la courbe A on pourra faire passer plusieurs surfaces S.

Considérons une de ces surfaces. Dire que $y_1,y_2,\ldots,y_n$ sont finis, c’est dire que le plan P correspondant n’est pas parallèle à l’axe des $z$. Dire que
\[
\sum \mathrm{P}_i\frac{d\theta}{dx_i}\gtrless0,
\]
c’est dire que T n’est pas sur le cône C.

A ces conditions, la surface S est représentable par une équation où $z$ est égalé à une fonction holomorphe de $x$ et de $y$.

\begin{headc}
\textsc{Deuxième cas.}
\end{headc}

$y_1,y_2,\ldots,y_n$ restent finis, mais la condition (9) n’est pas remplie.

Géométriquement, c’est dire que le plan P ne passe pas par l’axe des $z$, mais que T est sur le cône C.

Supposons d’abord que l’équation $\mathrm{F}=0$ est linéaire.

\Stmt
\textsc{Théorème II.} --- Dans ce cas, \emph{l’intégrale $z$ peut s’exprimer en égalant à zéro une fonction $\Phi$ holomorphe par rapport à $z$ et aux $x$, et s’annulant avec ces variables, pourvu que, si}
\[
\varphi_1=\mathrm{K}_1,\quad \ldots,\quad \varphi_n=\mathrm{K}_n
\]
\emph{représentent les intégrales du système} (4), \emph{et si $\varphi_1,\varphi_2,\ldots,\varphi_n$ s’annulent avec $z$ et les $x$, $z-\beta$ et $\theta$ ne s’annulent pas identiquement à la fois quand tous les $\varphi$ sont nuls.}

\Stmt
En effet, si une pareille expression de l’intégrale existe, elle pourra s’écrire
\begin{equation*}\tag{10}
\Phi(\varphi_1,\varphi_2,\ldots,\varphi_n)=0;
\end{equation*}
$\varphi_1,\varphi_2,\ldots,\varphi_n$ étant des fonctions qui, étant égalées à des constantes, représentent les intégrales du système (4), sont, comme on l’a vu (résolution du Problème II), holomorphes par rapport à $z$ et aux $x$ et s’annulent avec ces variables.

De plus, $\Phi$ devra être identiquement nul quand on aura à la fois
\begin{equation*}\tag{11}
z-\beta=0,\quad \theta=0.
\end{equation*}

\Folio{LXXVII}%
Faisons un changement de variables en prenant pour variables nouvelles $x_1,\varphi_1,\varphi_2,\ldots,\varphi_n$; nous aurons
\begin{equation*}\tag{6}
z=\psi_1,
\quad x_2=\psi_2,
\quad \ldots,
\quad x_n=\psi_n,
\end{equation*}
les $\psi$ étant holomorphes par rapport à $x_1$ et aux $\varphi$ et s’annulant avec ces variables. (\emph{Voir} la résolution du Problème II.)

Les équations (11) deviennent alors
\[
\mathrm{B}=0,\quad \mathrm{C}=0,
\]
$\mathrm{B}$ et $\mathrm{C}$ étant holomorphes par rapport à $x_1$ et aux $\varphi$ et s’annulant avec ces variables.

On trouverait l’intégrale (10) en éliminant $x_1$ entre ces deux équations.

Or $\mathrm{B}$ et $\mathrm{C}$ ne peuvent être identiquement nuls, quel que soit $x_1$, quand les $\varphi$ s’annulent, sans quoi on aurait identiquement
\[
z-\beta=0,\quad \theta=0
\]
quand
\[
\varphi_1=\varphi_2=\cdots=\varphi_n=0,
\]
ce qui est contraire aux hypothèses faites en commençant.

On pourra donc tirer (Lemme III) de $\mathrm{C}=0$, par exemple, $x_1$ en fonction algébroïde des $\varphi$; si l’on substitue cette valeur de $x_1$ dans $\mathrm{B}$, cette dernière fonction devient algébroïde par rapport aux $\varphi$, c’est-à-dire qu’elle est liée aux $\varphi$ par une équation de la forme
\[
\mathrm{B}^m+\mathrm{A}_{m-1}\mathrm{B}^{m-1}+\cdots+\mathrm{A}_1\mathrm{B}+\mathrm{A}_0=0,
\]
où les $\mathrm{A}$ sont holomorphes par rapport aux $\varphi$.

L’équation $\mathrm{B}=0$ est alors équivalente à $\mathrm{A}_0=0$, et le premier membre de cette équation, qui n’est autre que l’intégrale (10) cherchée, est holomorphe par rapport aux $\varphi$.

Donc, si l’on remplace les $\varphi$ par leurs valeurs, $\mathrm{A}_0$ devient une fonction $\Phi$ holomorphe en $z,x_1,x_2,\ldots,x_n$ et s’annulant avec ces variables, et l’intégrale cherchée s’exprime en égalant cette fonction à zéro, ce qu’il fallait démontrer.

\begin{headc}
\textsc{Troisième cas.}
\end{headc}

Les $y$ restent finis, la condition (9) n’est pas remplie, mais l’équation $\mathrm{F}=0$ n’est pas linéaire.

\Stmt
\textsc{Théorème III.} --- Dans ce cas, \emph{l’intégrale $z$ peut s’exprimer en égalant
\Folio{LXXVIII}%
à
zéro $n+1$ fonctions $\mathrm{F}_1,\mathrm{F}_2,\ldots,\mathrm{F}_{n+1}$ holomorphes par rapport à $z,x_1,x_2,\ldots,x_n,p_1-y_1,p_2-y_2,\ldots,p_n-y_n$ et s’annulant avec ces variables, pourvu que, si}
\[
\varphi_1=\mathrm{K}_1,\quad \varphi_2=\mathrm{K}_2,\quad \ldots,\quad \varphi_{2n}=\mathrm{K}_{2n}
\]
\emph{représentent les intégrales du système} (4), \emph{si $\varphi_1,\varphi_2,\ldots,\varphi_{2n}$ s’annulent quand $z$ et les $x$ se réduisent à zéro et les $p$ aux $y$, les fonctions $z-\beta$, $p_1-\omega_1$, $p_2-\omega_2$, $\ldots$, $p_n-\omega_n$, $\theta$ ne s’annulent pas identiquement à la fois quand}
\[
\varphi_1=\varphi_2=\cdots=\varphi_{2n}=0.
\]

\Stmt
En effet, en raisonnant comme on l’a fait pour le théorème précédent, on verrait que pour obtenir l’intégrale cherchée il suffit :

1\textsuperscript{o} De changer de variables en posant
\[
z=\psi_1,
\quad x_2=\psi_2,
\quad \ldots,
\quad x_n=\psi_n,
\quad p_1=\psi_{n+1},
\quad \ldots,
\quad p_n=\psi_{2n},
\]
les $\psi$ étant les fonctions qui sont définies dans la résolution des équations (4) sous la forme (6);

2\textsuperscript{o} De faire cette substitution dans les premiers membres des équations
\[
z-\beta=0,
\quad y_1-\omega_1=0\Sic{h1078a},
\quad \ldots,
\quad p_n-\omega_n=0,
\quad \theta=0,
\]
qui deviennent alors
\[
\mathrm{B}_1=0,
\quad \mathrm{B}_2=0,
\quad \ldots,
\quad \mathrm{B}_{n+1}=0,
\quad \mathrm{B}_{n+2}=0,
\]
les $\mathrm{B}$ étant des fonctions holomorphes de $x_1$ et des $\varphi$ s’annulant avec ces variables;

3\textsuperscript{o} D’éliminer $x_1$ entre ces $n+2$ équations.

Or $\mathrm{B}_1,\mathrm{B}_2,\ldots,\mathrm{B}_{n+2}$ ne peuvent être identiquement nuls à la fois, quel que soit $x_1$, quand les $\varphi$ s’annulent, à cause de la condition de restriction posée au début. Supposons, par exemple, que ce soit $\mathrm{B}_{n+2}$ qui ne s’annule pas identiquement dans ce cas.

On pourra tirer, de $\mathrm{B}_{n+2}=0$, $x_1$ en fonction algébroïde des $\varphi$; substituant cette valeur de $x_1$ dans $\mathrm{B}_1,\mathrm{B}_2,\ldots,\mathrm{B}_{n+1}$, ces fonctions deviennent algébroïdes par rapport aux $\varphi$ (Corollaire II du Lemme III).

L’intégrale s’exprime donc en égalant à zéro $n+1$ fonctions algébroïdes des $\varphi$, ou, ce qui revient au même, en annulant $n+1$ fonctions holomorphes des $\varphi$ ou, ce qui revient encore au même, $n+1$ fonctions holomorphes en $z,x_1,x_2,\ldots,x_n,p_1-y_1,p_2-y_2,\ldots,p_n-y_n$.
\[
\text{C. Q. F. D.}
\]

\Stmt
\Folio{LXXIX}%
\textsc{Théorème IV.} --- \emph{Si}, dans le troisième cas, \emph{$z$ ou les $p$ ne prennent pas une forme indéterminée quand les $x$ s’annulent, $z$ est une fonction algébroïde des $x$.}

\Stmt
En effet, on vient de voir que l’intégrale cherchée s’exprimait en égalant à zéro $n+1$ fonctions holomorphes en $z,x_1,x_2,\ldots,x_n,p_1-y_1,p_2-y_2,\ldots,p_n-y_n$ et s’annulant quand on égale $z$ et les $x$ à zéro et les $p$ aux $y$.

Soient
\[
\mathrm{H}_1=\mathrm{H}_2=\mathrm{H}_3=\cdots=\mathrm{H}_{n+1}=0
\]
ces $n+1$ équations. Si ces équations restent distinctes quand les $x$ s’annulent, on pourra leur appliquer le lemme IV.

Mais dire qu’elles ne sont pas distinctes, c’est dire que $z$ ou les $p$ cessent d’être déterminés quand les $x$ s’annulent. Or cela n’a pas lieu, par hypothèse; donc le lemme IV est applicable, donc $z$ est une fonction algébroïde des $x$.
\[
\text{C. Q. F. D.}
\]

\Stmt
\emph{Remarque I.} --- Il est facile, dans le cas de deux variables, de trouver une interprétation géométrique des conditions de restriction posées dans l’énoncé du théorème précédent.

Dire en effet que $z$ cesse d’être déterminé quand $x$ et $y$ s’annulent, c’est dire que la surface S passe par l’axe des $z$.

Dire que $p$ et $q$ cessent d’être déterminés quand $x$ et $y$ s’annulent, c’est dire que la surface S présente un point conique à l’origine.

Si aucun de ces deux cas ne se présente, le théorème IV est applicable.

\Stmt
\emph{Remarque II.} --- Dans le second cas, les $n+1$ équations
\[
\mathrm{H}_i=0
\]
se réduisent à une seule où n’entrent pas les $p$.

Le théorème IV sera donc applicable toutes les fois que $z$ ne deviendra pas indéterminé quand on annulera les $x$.

\Stmt
\textsc{Théorème V.} --- Dans le deuxième et le troisième cas, \emph{l’intégrale cherchée peut s’exprimer en égalant $z$ et les $x$ à des fonctions algébroïdes de $n$ nouvelles variables $\mu_1,\mu_2,\ldots,\mu_n$.}

\Stmt
En effet, il suffit, pour démontrer ce théorème, de se reporter aux équations
\[
\mathrm{H}_1=\mathrm{H}_2=\cdots=\mathrm{H}_{n+1}=0
\]
et de leur appliquer le lemme VI.

\Folio{LXXX}%
Les premiers membres de ces équations sont holomorphes par rapport à $z,p_1-y_1,p_2-y_2,\ldots,p_n-y_n,x_1,\ldots,x_n$. Donc $z,x_1,\ldots,x_n$ peuvent s’exprimer en fonctions algébroïdes de $n$ variables auxiliaires $\mu_1,\mu_2,\ldots,\mu_n$.

\Stmt
\emph{Exemple I.} --- Soit à trouver une intégrale de l’équation
\[
p+q=1
\]
qui se réduise à $x+x^3$ quand on y fait
\[
y=x+x^2.
\]
Les équations (4), qui s’écrivent
\[
\frac{dx}{1}=\frac{dy}{1}=\frac{dz}{1},
\]
ont pour intégrales
\begin{equation*}\tag{5}
z-x=\mathrm{K}_1,
\qquad y-x=\mathrm{K}_2,
\end{equation*}
ou bien
\begin{equation*}\tag{6}
z=x+\mathrm{K}_1,
\qquad y=x+\mathrm{K}_2.
\end{equation*}
En remplaçant $z$ et $y$ par leurs valeurs (6) dans les équations
\[
z=x+x^3,
\qquad y=x+x^2,
\]
il vient
\[
\mathrm{K}_1=x^3,
\qquad \mathrm{K}_2=x^2,
\]
ou, éliminant $x$,
\[
\mathrm{K}_1^2=\mathrm{K}_2^3,
\]
ou
\[
(z-x)^2=(y-x)^3.
\]

On était placé dans le second cas, car l’équation proposée est linéaire et
\[
\mathrm{P}\frac{d\theta}{dx}+\mathrm{Q}\frac{d\theta}{dy}=1-1=0.
\]
C’est pourquoi on est arrivé à exprimer l’intégrale en égalant à zéro une fonction homolorphe\Sic{h1080a} en $x,y,z$ :
\[
(z-x)^2-(y-x)^3;
\]
de plus, cette fonction ne s’annule pas, quel que soit $z$, quand $x=y=0$.

Donc le théorème IV s’applique et $z$ est algébroïde en $x$ et en $y$.

\Stmt
\emph{Exemple II.} --- Soit à trouver une intégrale de l’équation
\[
p+q(1-2z)=1
\]
qui se réduise à $\dfrac{x}{2}$ quand on fait
\[
y=x.
\]
\Folio{LXXXI}%
On est encore placé dans le second cas, car l’équation est linéaire et la condition (9) n’est pas remplie. Le théorème II s’applique donc.

Les équations (4), qui s’écrivent
\[
\frac{dx}{1}=\frac{dz}{1}=\frac{dy}{1-2z},
\]
ont pour intégrales
\begin{equation*}\tag{5}
z-x=\mathrm{K}_1,
\qquad z^2+y-x=\mathrm{K}_2,
\end{equation*}
ou bien
\begin{equation*}\tag{6}
z=x+\mathrm{K}_1,
\qquad y=x+\mathrm{K}_2-(x+\mathrm{K}_1)^2;
\end{equation*}
en remplaçant $y$ et $z$ par leurs valeurs (6) dans les équations
\[
y-x=0,
\qquad z-\frac{x}{2}=0,
\]
il vient
\[
\mathrm{K}_2-(x+\mathrm{K}_1)^2=0,
\qquad x=-2\mathrm{K}_1,
\]
ou, en éliminant $x$,
\[
\mathrm{K}_2-\mathrm{K}_1^2=0,
\]
ou encore
\begin{equation*}\tag{12}
(z^2+y-x)-(z-x)^2=0,
\end{equation*}
qui est l’intégrale cherchée, exprimée par une équation dont le second membre est zéro et le premier une fonction holomorphe en $x,y,z$.

Mais ici l’équation (12) est satisfaite, quel que soit $z$, quand
\[
x=y=0.
\]
Le théorème IV ne s’applique donc pas.

\Stmt
\emph{Exemple III.} --- Soit à trouver l’intégrale de
\[
p^2+q=x+y,
\]
qui se réduit à $\dfrac{x}{2}$ pour $y=\dfrac{x}{2}$.

Les dérivées partielles $p$ et $q$ sont alors assujetties à se réduire, quand $y=\dfrac{x}{2}$, à
\[
p=1\pm\sqrt{\frac{3x}{2}},
\]
\[
q=-1\mp 2\sqrt{\frac{3x}{2}}
\]
[en raison de la relation $\dfrac12=p+\dfrac12q$ (\emph{Remarque I}, p. \textsc{lxiii}\Sic{h1081a})].

Les valeurs initiales de $p$ et $q$ sont $1$ et $-1$, et par conséquent finies; de plus, la condition (9) n’est pas remplie; on est donc dans le troisième cas, et le théorème III s’applique.

\Folio{LXXXII}%
Les équations (4), qui s’écrivent
\[
\frac{dp}{1}=\frac{dq}{1}=\frac{dx}{2p}=\frac{dy}{1},
\]
ont pour intégrales
\begin{equation*}\tag{5}
y-p=\mathrm{K}_1,
\qquad q-p=\mathrm{K}_2,
\qquad p^2+q-x-y=\mathrm{K}_3,
\end{equation*}
ou bien
\begin{equation*}\tag{6}
q=\mathrm{K}_2+p,
\qquad y=\mathrm{K}_1+p,
\qquad x=p^2+\mathrm{K}_2-\mathrm{K}_1-\mathrm{K}_3.
\end{equation*}

Si, dans les équations
\[
y=\frac{x}{2},
\qquad (p-1)^2-\frac{3x}{2}=0,
\]
on remplace $q,y$ et $x$ par leurs valeurs (6), il vient
\[
2\mathrm{K}_1+2p=p^2+\mathrm{K}_2-\mathrm{K}_1-\mathrm{K}_3,
\]
\[
2(p-1)^2-3p^2-3\mathrm{K}_2+3\mathrm{K}_1+3\mathrm{K}_3=0.
\]
Ces équations peuvent s’écrire
\[
2\mathrm{K}_1+1=(p-1)^2+\alpha,
\qquad 2(p-1)^2=3p^2+3\alpha;
\]
en posant, pour abréger,
\[
\mathrm{K}_2-\mathrm{K}_1-\mathrm{K}_3=\alpha,
\]
d’où
\[
4\mathrm{K}_1+2-5\alpha=3p^2,
\]
\begin{equation*}\tag{13}
p=\sqrt{\frac{4\mathrm{K}_1+2-5\alpha}{3}},
\end{equation*}
et remplaçant dans la première équation $p$ par sa valeur, il vient
\begin{equation*}\tag{14}
\frac{4}{3}(4\mathrm{K}_1+2-5\alpha)=
\left(\frac{4\mathrm{K}_1+2-5\alpha}{3}+\alpha-2\mathrm{K}_1\right)^2.
\end{equation*}

Si dans cette relation on remplace $\alpha$ par $\mathrm{K}_2-\mathrm{K}_1-\mathrm{K}_3$, puis $\mathrm{K}_1$ et $\mathrm{K}_2$ par leurs valeurs (5), $\mathrm{K}_3$ par zéro, ce qui peut toujours se faire, puisque
\[
p^2+q-x-y=0;
\]
on aura une équation entre $p,q,x,y$ dont les deux membres sont holomorphes par rapport à ces variables.

Cette relation, jointe à
\[
p^2+q-x-y=0,
\]
définit $p$ et $q$ en fonction de $x$ et de $y$.

Si dans l’équation
\[
z=\frac{x}{2}
\]
\Folio{LXXXIII}%
on avait remplacé $z$ et $x$ par leurs valeurs (6), puis $p$ par sa valeur (13), puis $\mathrm{K}_1,\mathrm{K}_2,\mathrm{K}_3$ par leurs valeurs (5), on aurait obtenu une équation dont les deux membres auraient été holomorphes par rapport à $z,x,y,p,q$.

$z,p$ et $q$ se seraient alors trouvés définis par trois équations ayant leurs deux membres holomorphes en $z,x,y,p,q$, comme l’exige le théorème III.

Voyons maintenant si le théorème IV s’applique.

Pour cela, voyons si, en substituant dans l’équation (14), à la place de $\alpha$, $\mathrm{K}_1-\mathrm{K}_2-\mathrm{K}_3$\Sic{h1083a}, à la place de $\mathrm{K}_1,\mathrm{K}_2,\mathrm{K}_3$ leurs valeurs (5), enfin, en faisant $x=y=0$, l’équation en $p$ et en $q$ que l’on obtient ainsi est distincte de $p^2+q=0$. Mais si, dans les expressions (5), on fait
\[
x=y=0,
\]
il vient
\[
\mathrm{K}_1=-p,
\qquad \alpha=-p^2.
\]
L’équation (14) transformée ne contient pas $q$; donc elle est distincte de $p^2+q=0$, pourvu qu’elle ne se réduise pas à une identité. Or on voit facilement que son premier membre est du degré 2 en $p$, tandis que le second membre est du degré 4. Donc les deux équations sont distinctes. Donc, en vertu du lemme IV, on peut tirer de l’équation (14) non transformée et de
\[
p^2+q=x+y,
\]
$p$ et $q$ en fonctions algébroïdes de $x$ et de $y$.

Donc $z$ sera aussi une fonction algébroïde de $x$ et de $y$. Donc le théorème IV s’applique.

\begin{headc}
{\bfseries Calcul des coefficients.}
\end{headc}

Dans les exemples qui précèdent, on a formé les fonctions $\mathrm{H}_1,\mathrm{H}_2,\ldots,\mathrm{H}_{n+1}$ qui, égalées à zéro, donnent l’expression de l’intégrale par la méthode même qui a servi à en démontrer l’existence; mais, en général, il est préférable d’en calculer directement les coefficients par le procédé que je vais exposer rapidement.

\begin{headc}
{\bfseries Équations linéaires homogènes.}
\end{headc}

Soit l’équation
\[
\mathrm{X}_1\frac{d\varphi}{dx_1}+\mathrm{X}_2\frac{d\varphi}{dx_3}\Sic{h1083b}+\cdots+\mathrm{X}_n\frac{d\varphi}{dx_n}=0,
\]
et soit à en trouver une intégrale qui
se réduise à
\[
\beta(x_1,x_2,\ldots,x_n),
\]
\Folio{LXXXIV}%
quand on a
\[
\theta(x_1,x_2,\ldots,x_n)=0.
\]

On a vu que pour trouver cette intégrale, il faut :

1\textsuperscript{o} Remplacer $x_2,\ldots,x_n$ par les expressions
\begin{equation*}\tag{6}
x_2=\psi_2,\qquad \ldots,\qquad x_n=\psi_n;
\end{equation*}
les expressions $\varphi-\beta,\theta$ deviennent alors holomorphes par rapport à $x_1$ et à $\varphi_1,\varphi_2,\ldots,\varphi_{n-1}$;

2\textsuperscript{o} Résoudre par rapport à $x_1$ l’équation
\[
\theta=0
\]
ainsi transformée et remplacer $x_1$ par sa valeur dans l’équation
\[
\varphi-\beta=0,
\]
également transformée;

3\textsuperscript{o} Remplacer dans l’équation
\[
\varphi-\beta=0,
\]
après cette double transformation, $\varphi_1,\varphi_2,\ldots,\varphi_{n-1}$ par leurs valeurs en fonction de $x_1,x_2,\ldots,x_n$.

Si dans l’équation $\theta=0$, après sa transformation, la première des dérivées partielles de $\theta$ par rapport à $x_1$, qui ne s’annule pas avec les $x$, est $\frac{d^m\theta}{dx_1^m}$, cette équation donne $x_1$ en fonction algébroïde de degré $m$, de $\varphi_1,\varphi_2,\ldots,\varphi_{n-1}$; donc $\varphi$ est également algébroïde de degré $m$ en $\varphi_1,\varphi_2,\ldots,\varphi_{n-1}$, et par conséquent en $x_1,x_2,\ldots,x_n$.

Si, par exemple, on a
\[
\frac{d\theta}{dx_1}=0,\qquad \frac{d^2\theta}{dx_1^2}\gtrless0,
\]
quand les $x$ sont nuls, $\varphi$ sera donné par une équation de la forme
\[
\varphi^2+\mathrm{A}_1\varphi+\mathrm{A}_0=0,
\]
où $\mathrm{A}_0$ et $\mathrm{A}_1$ sont holomorphes en $x_1,x_2,\ldots,x_n$.

Ce sont les coefficients des deux séries $\mathrm{A}_0,\mathrm{A}_1$ qu’il s’agit de calculer.

Pour que ce qui suit soit plus clair, nous emploierons les notations suivantes.

Nous poserons
\[
\Delta u=\mathrm{X}_1\frac{du}{dx_1}+\mathrm{X}_2\frac{du}{dx_2}+\cdots+\mathrm{X}_n\frac{du}{dx_n},
\]
\Folio{LXXXV}%
$u$ étant une fonction quelconque,
\[
\Delta^2u=\Delta(\Delta u),\qquad \ldots,\qquad \Delta^m u=\Delta(\Delta^{m-1}u).
\]

De plus, nous remarquerons que, dans les calculs qui servent à démontrer l’existence des fonctions $\mathrm{A}_0,\mathrm{A}_1$, on a employé deux systèmes de variables :
\begin{align*}
\tag{14}
&x_1,\quad x_2,\quad \ldots,\quad x_n,\\
\tag{15}
&x_1,\quad \varphi_1,\quad \ldots,\quad \varphi_{n-1}.
\end{align*}
Nous représenterons les dérivées partielles par le symbole $d$ quand les variables (14) seront choisies comme variables indépendantes, par le symbole $\partial$ quand ce seront les variables (15) qui joueront le même rôle.

Cela posé, voyons d’abord ce que signifient les conditions
\begin{equation*}\tag{16}
\frac{\partial\theta}{\partial x_1}
=\frac{\partial^2\theta}{\partial x_1^2}
=\cdots=
\frac{\partial^{m-1}\theta}{\partial x_1^{m-1}}=0,
\qquad
\frac{\partial^m\theta}{\partial x_1^m}\gtrless0,
\end{equation*}
qui doivent être remplies pour que $\varphi$ soit algébroïde de degré $m$. On a
\[
\frac{\partial\theta}{\partial x_1}
=
\frac{d\theta}{dx_1}
+\frac{d\theta}{dx_2}\frac{d\psi_2}{dx_1}
+\frac{d\theta}{dx_3}\frac{d\psi_3}{dx_1}
+\cdots+
\frac{d\theta}{dx_n}\frac{d\psi_n}{dx_1}.
\]
Or
\[
\frac{1}{\mathrm{X}_1}
=
\frac{\dfrac{d\psi_2}{dx_1}}{\mathrm{X}_2}
=\cdots=
\frac{\dfrac{d\psi_n}{dx_1}}{\mathrm{X}_n}.
\]
Donc
\[
\mathrm{X}_1\frac{\partial\theta}{\partial x_1}
=
\mathrm{X}_1\frac{d\theta}{dx_1}+\cdots+\mathrm{X}_n\frac{d\theta}{dx_n}
=\Delta\theta.
\]
Or $\mathrm{X}_1$ n’est pas nul, on peut toujours le supposer. Donc la condition
\[
\frac{\partial\theta}{\partial x_1}=0
\]
équivaut à
\[
\Delta\theta=0.
\]
De même,
\[
\mathrm{X}_1^2\frac{\partial^2\theta}{\partial x_1^2}
+\mathrm{X}_1\frac{\partial \mathrm{X}_1}{\partial x_1}\frac{\partial\theta}{\partial x_1}
=\Delta^2\theta.
\]
Donc les conditions
\[
\frac{\partial\theta}{\partial x_1}
=
\frac{\partial^2\theta}{\partial x_1^2}
=0
\]
équivalent à
\[
\Delta\theta=\Delta^2\theta=0.
\]
Donc les conditions (16) équivalent à
\[
\Delta\theta=\Delta^2\theta=\cdots=\Delta^{m-1}\theta=0,
\qquad
\Delta^m\theta\gtrless0.
\]

Donc, si le premier des $\Delta\theta$, qui ne s’annule pas avec les $x$, est $\Delta^m\theta$, $\varphi$
est
\Folio{LXXXVI}%
algébroïde de degré $m$ par rapport aux $x$ et s’exprime par une équation
\[
\varphi^m+\mathrm{A}_{m-1}\varphi^{m-1}+\cdots+\mathrm{A}_1\varphi+\mathrm{A}_0=0.
\]

Je dis qu’on a identiquement
\[
\beta^m+\mathrm{A}_{m-1}\beta^{m-1}+\cdots+\mathrm{A}_1\beta+\mathrm{A}_0=\lambda\theta,
\]
$\lambda$ étant une fonction holomorphe par rapport aux $x$, et, de plus,
\[
\Delta \mathrm{A}_0=\Delta \mathrm{A}_1=\cdots=\Delta \mathrm{A}_{m-1}=0.
\]
En effet, posons
\[
\theta_1=\theta(x_1,\varphi_1,\ldots,\varphi_{n-1})
\]
et considérons $\theta_1$ comme une nouvelle variable. On peut tirer $x_1$, en fonction algébroïde de degré $m$, de $\varphi_1,\ldots,\varphi_{n-1}$ et de $\theta_1$.

Soient
\[
x'_1,\quad x''_1,\quad \ldots,\quad x_1^{(m)}
\]
les $m$ valeurs de $x_1$; toute fonction symétrique de ces $m$ valeurs est holomorphe en $\varphi_1,\ldots,\varphi_{n-1},\theta_1$.

Soient
\[
\beta',\quad \beta'',\quad \ldots,\quad \beta^{(m)}
\]
les $m$ valeurs que prend $\beta$ quand on y remplace $x_1$ par
\[
x'_1,\quad x''_1,\quad \ldots,\quad x_1^{(m)}.
\]

Soient $\mathrm{B}_0,\mathrm{B}_1,\ldots,\mathrm{B}_{m-1}$ les coefficients de l’équation
\begin{equation*}\tag{17}
\beta^m+\mathrm{B}_{m-1}\beta^{m-1}+\cdots+\mathrm{B}_1\beta+\mathrm{B}_0=0,
\end{equation*}
à laquelle satisfont ces $m$ valeurs de $\beta$.

Ces $\mathrm{B}$ seront des fonctions holomorphes en $x'_1,\ldots,x_1^{(m)}$ et en $\varphi_1,\ldots,\varphi_{n-1}$, et symétriques par rapport aux $m$ premières variables. Donc ce seront des fonctions holomorphes en $\varphi_1,\ldots,\varphi_{n-1},\theta_1$.

Éliminer $x_1$ entre les équations
\[
\theta=0,\qquad \varphi-\beta=0,
\]
où l’on considère les variables (15) comme variables indépendantes, c’est éliminer $\theta_1$ entre
\[
\theta_1=0,
\qquad
\varphi^m+\mathrm{B}_{m-1}\varphi^{m-1}+\cdots+\mathrm{B}_1\varphi+\mathrm{B}_0=0.
\]
Donc, en faisant $\theta_1=0$ dans
\[
\mathrm{B}_0,\quad \mathrm{B}_1,\quad \ldots,\quad \mathrm{B}_{m-1},
\]
ces fonctions se réduisent à
\[
\mathrm{A}_0,\quad \mathrm{A}_1,\quad \ldots,\quad \mathrm{A}_{m-1}.
\]

\Folio{LXXXVII}%
Les $\mathrm{A}$ étant fonctions des $\varphi$ seulement, on a identiquement
\[
\Delta \mathrm{A}_0=\Delta \mathrm{A}_1=\cdots=\Delta \mathrm{A}_{m-1}=0.
\]
De plus, on a identiquement
\[
\mathrm{B}_0=\mathrm{A}_0+\lambda_0\theta_1,\qquad
\mathrm{B}_1=\mathrm{A}_1+\lambda_1\theta_1,\qquad
\ldots,\qquad
\mathrm{B}_{m-1}=\mathrm{A}_{m-1}+\lambda_{m-1}\theta_1,
\]
les $\lambda$ étant holomorphes en $\varphi_1,\varphi_2,\ldots,\varphi_{n-1},\theta_1$. Or $\beta$ satisfait identiquement à l’équation (17). Donc on a identiquement
\[
\beta^m+\mathrm{A}_{m-1}\beta^{m-1}+\cdots+\mathrm{A}_1\beta+\mathrm{A}_0=\lambda\theta_1,
\]
$\lambda$ étant holomorphe en $\varphi_1,\varphi_2,\ldots,\varphi_{n-1},\theta_1$, ou, en reprenant les variables (14),
\begin{equation*}\tag{18}
\beta^m+\mathrm{A}_{m-1}\beta^{m-1}+\cdots+\mathrm{A}_1\beta+\mathrm{A}_0=\lambda\theta,
\end{equation*}
$\lambda$ étant holomorphe en $x_1,x_2,\ldots,x_n$.
\[
\text{C. Q. F. D.}
\]

L’existence des fonctions $\mathrm{A}$ qui satisfont à ces conditions est démontrée; il reste à trouver leurs coefficients. Pour cela, nous supposerons que l’on n’ait que trois variables $x_1,x_2,x_3$ et que
\[
\Delta\theta=0,\qquad \Delta^2\theta\gtrless0,
\]
c’est-à-dire $m=2$:

Prenons le $\Delta$ des deux membres de l’équation (18); il viendra, puisque
\[
\Delta \mathrm{A}_0=\Delta \mathrm{A}_1=0,
\]
\begin{equation*}\tag{19}
\Delta\beta^2+\mathrm{A}_1\Delta\beta=\lambda\Delta\theta+\theta\Delta\lambda.
\end{equation*}
Cette équation et celles que l’on obtient en la différentiant un nombre quelconque de fois par rapport à chacune des variables nous donneront, quand on y annulera les $x$, des relations entre les coefficients de $\mathrm{A}_1$ et de $\lambda$, et ce sont ces relations qui vont nous servir à les déterminer.

Si $\mathrm{U}$ est la différence des deux membres de l’équation (19), on calculera donc les coefficients de $\mathrm{A}_1$ et de $\lambda$ à l’aide des équations
\[
0=\frac{d\mathrm{U}}{dx_1}=\frac{d\mathrm{U}}{dx_2}=\frac{d\mathrm{U}}{dx_3}
=\frac{d^2\mathrm{U}}{dx_1^2}
=\frac{d^2\mathrm{U}}{dx_1dx_2}
=\cdots,
\]
où
\[
x_1=x_2=x_3=0.
\]
Mais on peut remplacer le système
\[
\frac{d\mathrm{U}}{dx_1}=\frac{d\mathrm{U}}{dx_2}=\frac{d\mathrm{U}}{dx_3}=0
\]
par le système
\[
\frac{d\mathrm{U}}{dx_1}=\frac{d\mathrm{U}}{dx_2}=\Delta \mathrm{U}=0,
\]
\Folio{LXXXVIII}%
et le système
\[
\frac{d^2\mathrm{U}}{dx_1^2}
=\frac{d^2\mathrm{U}}{dx_2^2}
=\frac{d^2\mathrm{U}}{dx_3^2}
=\frac{d^2\mathrm{U}}{dx_1dx_2}
=\frac{d^2\mathrm{U}}{dx_1dx_3}
=\frac{d^2\mathrm{U}}{dx_2dx_3}=0
\]
par
\[
\frac{d^2\mathrm{U}}{dx_1^2}
=\frac{d^2\mathrm{U}}{dx_1dx_2}
=\frac{d^2\mathrm{U}}{dx_2^2}
=\frac{d\Delta \mathrm{U}}{dx_1}
=\frac{d\Delta \mathrm{U}}{dx_2}
=\Delta^2\mathrm{U}=0,
\]
et ainsi de suite.

Ce seront ces nouveaux systèmes que nous emploierons à la place des anciens.

\begin{headc}
{\scshape Premier cas.}\\[0.3em]
$\Delta\beta\gtrless0.$
\end{headc}

Dans ce cas, l’équation $\mathrm{U}=0$ donne $\mathrm{A}_1=0$; l’équation $\Delta^m\mathrm{U}=0$ ne contient que
\[
\mathrm{A}_1,\quad \lambda,\quad \Delta\lambda,\quad \ldots,\quad \Delta^{m-1}\lambda.
\]
Les équations
\[
0=\Delta \mathrm{U}=\Delta^2\mathrm{U}=\Delta^3\mathrm{U}=\cdots
\]
nous fourniront donc
\[
\lambda,\quad \Delta\lambda,\quad \Delta^2\lambda,\quad \ldots.
\]

L’équation $\dfrac{d\mathrm{U}}{dx_1}=0$ ne contient que $\mathrm{A}_1$ et $\dfrac{d\mathrm{A}_1}{dx_1}$; elle permet donc de calculer ce dernier coefficient.

L’équation $\dfrac{d\Delta^m\mathrm{U}}{dx_1}=0$ ne contient que $\mathrm{A}_1$, des termes de la forme $\Delta^p\lambda$, et
\[
\frac{d\mathrm{A}_1}{dx_1},\quad
\frac{d\lambda}{dx_1},\quad
\frac{d\Delta\lambda}{dx_1},\quad
\ldots,\quad
\frac{d\Delta^{m-1}\lambda}{dx_1}.
\]
Les équations
\[
0=\frac{d\Delta \mathrm{U}}{dx_1}=\frac{d\Delta^2\mathrm{U}}{dx_1}=\cdots
\]
nous permettront donc de calculer
\[
\frac{d\lambda}{dx_1},\quad
\frac{d\Delta\lambda}{dx_1},\quad \ldots.
\]

De même, si $\mathrm{D}$ est le symbole d’un nombre quelconque de différentiations par rapport à $x_1$ et à $x_2$, les équations
\[
0=\mathrm{DU}=\mathrm{D}(\Delta \mathrm{U})=\mathrm{D}(\Delta^2\mathrm{U})=\cdots
\]
permettront de calculer
\[
\mathrm{D}\mathrm{A}_1,\quad \mathrm{D}\lambda,\quad \mathrm{D}(\Delta\lambda),\quad \ldots,
\]
pourvu que l’on ait résolu préalablement le même problème pour les différentielles de $\mathrm{A}_1,\lambda,\Delta\lambda,\ldots$, d’ordre inférieur à celui de $\mathrm{D}$.

\Folio{LXXXIX}%
Quand on connaîtra les coefficients de $\mathrm{A}_1$ et de $\lambda$, rien ne sera plus facile que de calculer ceux de $\mathrm{A}_0$, et alors $\varphi$ sera connu, puisqu’il suffira de poser
\[
\varphi^2+\mathrm{A}_1\varphi+\mathrm{A}_0=0.
\]

\begin{headc}
{\scshape Deuxième cas.}\\[0.3em]
$\Delta\beta\gtrless0,\qquad \Delta\theta=\Delta^2\theta=0,\qquad \Delta^3\theta\gtrless0.$
\end{headc}

Dans ce cas, $\varphi$ se présente sous la forme
\[
\varphi^3+\mathrm{A}_2\varphi^2+\mathrm{A}_1\varphi+\mathrm{A}_0=0,
\]
et l’on a identiquement
\[
\beta^3+\mathrm{A}_2\beta^2+\mathrm{A}_1\beta+\mathrm{A}_0=\lambda\theta,
\qquad
\Delta \mathrm{A}_2=\Delta \mathrm{A}_1=\Delta \mathrm{A}_0=0.
\]

On part, comme précédemment, de l’équation
\[
\mathrm{U}=\Delta\beta^3+\mathrm{A}_2\Delta\beta^2+\mathrm{A}_1\Delta\beta-\lambda\Delta\theta-\theta\Delta\lambda=0
\]
et des équations obtenues en la différentiant, et l’on voit facilement que
\[
\begin{array}{rclcl}
\mathrm{U}&=&0&\text{ donne }&\mathrm{A}_1,\\\noalign{\vskip 5pt}
\Delta \mathrm{U}&=&0&\text{ » }&\mathrm{A}_2,\\\noalign{\vskip 5pt}
\Delta^2 \mathrm{U}&=&0&\text{ » }&\lambda,\\\noalign{\vskip 5pt}
\Delta^3 \mathrm{U}&=&0&\text{ » }&\Delta\lambda,\\\noalign{\vskip 5pt}
\cdots&&&\text{ » }&\cdots,\\\noalign{\vskip 5pt}
\dfrac{d\mathrm{U}}{dx_1}&=&0&\text{ » }&\dfrac{d\mathrm{A}_1}{dx_1},\\\noalign{\vskip 5pt}
\dfrac{d\Delta \mathrm{U}}{dx_1}&=&0&\text{ » }&\dfrac{d\mathrm{A}_2}{dx_1},\\\noalign{\vskip 5pt}
\dfrac{d\Delta^2 \mathrm{U}}{dx_1}&=&0&\text{ » }&\dfrac{d\lambda}{dx_1},\\\noalign{\vskip 5pt}
\dfrac{d\Delta^3 \mathrm{U}}{dx_1}&=&0&\text{ » }&\dfrac{d\Delta\lambda}{dx_1},\\\noalign{\vskip 5pt}
\cdots&&&\text{ » }&\cdots;
\end{array}
\]
et, en général,
\[
\begin{array}{rclcl}
\mathrm{DU}&=&0&\text{ donne }&\mathrm{D}\mathrm{A}_1,\\
\mathrm{D}\Delta \mathrm{U}&=&0&\text{ » }&\mathrm{D}\mathrm{A}_2,\\
\mathrm{D}\Delta^2 \mathrm{U}&=&0&\text{ » }&\mathrm{D}\lambda,\\
\mathrm{D}\Delta^3 \mathrm{U}&=&0&\text{ » }&\mathrm{D}\Delta\lambda,\\
\cdots&&&\text{ » }&\cdots.
\end{array}
\]
Connaissant $\mathrm{A}_1,\mathrm{A}_2$ et $\lambda$, on connaîtra donc $\mathrm{A}_0$.

\Folio{XC}%
\begin{headc}
{\scshape Troisième cas.}\\[0.3em]
$\Delta\beta=\Delta\theta=0,\qquad \Delta^2\beta\gtrless0,\qquad \Delta^2\theta\gtrless0.$
\end{headc}

Dans ce cas, l’équation
\[
\mathrm{U}=0
\]
se réduit à une identité.

Les équations de la forme $\mathrm{DU}=0$ ne contiennent plus $\mathrm{D}\mathrm{A}_1$, mais seulement des dérivées de $\mathrm{A}_1$ d’ordre inférieur à celui de $\mathrm{D}$.

Dans ce cas,
\[
\begin{array}{rclcl}
\Delta^2\mathrm{U}=\dfrac{d\mathrm{U}}{dx_1}=\dfrac{d\mathrm{U}}{dx_2}=\Delta \mathrm{U}&=&0&\text{ donne }&\mathrm{A}_1,\quad \lambda,\quad \Delta\lambda,\\\noalign{\vskip 5pt}
\Delta^3\mathrm{U}&=&0&\text{ » }&\Delta^2\lambda,\\\noalign{\vskip 5pt}
\Delta^4\mathrm{U}&=&0&\text{ » }&\Delta^3\lambda,\\\noalign{\vskip 5pt}
\cdots&&&\text{ » }&\cdots,\\\noalign{\vskip 5pt}
\mathrm{D}_2\mathrm{U}=\mathrm{D}_1\Delta \mathrm{U}=\mathrm{D}_1\Delta^2\mathrm{U}&=&0&\text{ » }&\mathrm{D}_1\mathrm{A}_1,\quad \mathrm{D}_1\lambda,\quad \mathrm{D}_1\Delta\lambda,\\\noalign{\vskip 5pt}
\mathrm{D}_1\Delta^3\mathrm{U}&=&0&\text{ » }&\mathrm{D}_1\Delta^2\lambda,\\\noalign{\vskip 5pt}
\mathrm{D}_1\Delta^4\mathrm{U}&=&0&\text{ » }&\mathrm{D}_1\Delta^3\lambda,\\\noalign{\vskip 5pt}
\cdots&&&\text{ » }&\cdots,\\\noalign{\vskip 5pt}
\mathrm{D}_3\mathrm{U}=\mathrm{D}_2\Delta \mathrm{U}=\mathrm{D}_2\Delta^2\mathrm{U}&=&0&\text{ » }&\mathrm{D}_2\mathrm{A}_1,\quad \mathrm{D}_2\lambda,\quad \mathrm{D}_1\Sic{h1090a}\Delta\lambda,\\\noalign{\vskip 5pt}
\mathrm{D}_2\Delta^3\mathrm{U}&=&0&\text{ » }&\mathrm{D}_2\Delta^2\lambda,\\\noalign{\vskip 5pt}
\mathrm{D}_2\Delta^4\mathrm{U}&=&0&\text{ » }&\mathrm{D}_2\Delta^3\lambda,\\\noalign{\vskip 5pt}
\cdots&&&\text{ » }&\cdots.
\end{array}
\]

Dans le Tableau précédent, $\mathrm{D}_1$ est le symbole d’une seule différentiation par rapport à $x_1$ ou à $x_2$, $\mathrm{D}_2$ celui d’une double différentiation par rapport aux mêmes variables, etc.

Il est à remarquer que l’on a ici plus d’équations qu’il n’en faudrait pour déterminer les inconnues que l’on cherche; mais elles sont évidemment compatibles, puisque l’existence des séries $\mathrm{A}_0,\mathrm{A}_1,\lambda$ est démontrée.

Il est plus rapide de calculer de la façon suivante. Introduisons une nouvelle variable $\alpha$, et supposons que l’on ait à rechercher des fonctions $\mathrm{A}_1,\mathrm{A}_0,\lambda$ de $x_1,x_2,x_3$ et $\alpha$ satisfaisant aux conditions
\[
(\beta+\alpha\gamma)^2+\mathrm{A}_1(\beta+\alpha\gamma)+\mathrm{A}_0=\lambda\theta,
\qquad
\Delta \mathrm{A}_0=\Delta \mathrm{A}_1=0,
\]
$\gamma$ étant une fonction donnée de $x_1,x_2,x_3$ telle que
\[
\Delta\gamma\gtrless0\qquad \text{pour}\qquad x_1=x_2=x_3=0.
\]
Dans ce cas, si
\[
\mathrm{U}=\Delta(\beta+\alpha\gamma)^2+\mathrm{A}_1\Delta(\beta+\alpha\gamma)-\Delta(\lambda\theta)=0,
\]
\Folio{XCI}%
l’équation
\[
\begin{array}{rclcl}
0&=&\dfrac{d\mathrm{U}}{d\alpha}&\text{ donnera }&\mathrm{A}_1,\\\noalign{\vskip 5pt}
0&=&\Delta \mathrm{U}&\text{ » }&\lambda,\\\noalign{\vskip 5pt}
0&=&\Delta^2 \mathrm{U}&\text{ » }&\Delta\lambda,\\\noalign{\vskip 5pt}
\cdots&&&\text{ » }&\cdots,\\\noalign{\vskip 5pt}
0&=&\dfrac{d^2\mathrm{U}}{d\alpha^2}&\text{ » }&\dfrac{d\mathrm{A}_1}{d\alpha},\\\noalign{\vskip 5pt}
0&=&\dfrac{d^2\Delta \mathrm{U}}{d\alpha^2}\Sic{h1091a}&\text{ » }&\dfrac{d\lambda}{d\alpha},\\\noalign{\vskip 5pt}
0&=&\dfrac{d\Delta^2 \mathrm{U}}{d\alpha}&\text{ » }&\dfrac{d\Delta\lambda}{d\alpha},\\\noalign{\vskip 5pt}
\cdots&&&\text{ » }&\cdots,\\\noalign{\vskip 5pt}
0&=&\dfrac{d^2\mathrm{U}}{d\alpha\,dx_1}&\text{ » }&\dfrac{d\mathrm{A}_1}{dx_1},\\\noalign{\vskip 5pt}
0&=&\dfrac{d\Delta \mathrm{U}}{dx_1}&\text{ » }&\dfrac{d\lambda}{dx_1},\\\noalign{\vskip 5pt}
0&=&\dfrac{d\Delta^2 \mathrm{U}}{dx_1}&\text{ » }&\dfrac{d\Delta\lambda}{dx_1},\\\noalign{\vskip 5pt}
\cdots&&&\text{ » }&\cdots
\end{array}
\]
En général, la série d’équations
\[
0=\frac{d}{d\alpha}\mathrm{DU}=\mathrm{D}\Delta \mathrm{U}=\mathrm{D}\Delta^2\mathrm{U}=\cdots
\]
nous donnera
\[
\mathrm{D}\mathrm{A}_1,\quad \mathrm{D}\lambda,\quad \mathrm{D}\Delta\lambda,\quad \mathrm{D}\Delta^2\lambda,\quad \ldots.
\]

Il est à remarquer que $\mathrm{A}_1$ est un polynome du premier degré, $\lambda$ un polynome du second degré en $\alpha$.

Quand on aura ainsi trouvé $\mathrm{A}_0,\mathrm{A}_1,\lambda$ en fonction de $\alpha,x_1,x_2,x_3$, on y fera $\alpha=0$, et l’on aura les valeurs cherchées de $\mathrm{A}_0,\mathrm{A}_1,\lambda$ en fonction de $x_1,x_2,x_3$.

\begin{headc}
{\scshape Quatrième cas.}\\[0.3em]
$\Delta\beta=\Delta\theta=\Delta^2\theta=0,\qquad \Delta^3\theta\gtrless0.$
\end{headc}

Dans ce cas, posant encore
\[
\mathrm{U}=\Delta(\beta+\alpha\gamma)^3+\mathrm{A}_2\Delta(\beta+\alpha\gamma)^2+\mathrm{A}_1\Delta(\beta+\alpha\gamma)-\Delta(\lambda\theta)=0,
\]
on calculera les coefficients de $\mathrm{A}_1,\mathrm{A}_2,\lambda$ à l’aide des équations $\mathrm{U}=0$ et de celles qu’on en tire par différentiations successives.

\Folio{XCII}%
L’équation
\[
\begin{array}{rclcl}
\dfrac{d}{d\alpha}\mathrm{DU}&=&0&\text{ donnera }&\mathrm{D}\mathrm{A}_1,\\\noalign{\vskip 5pt}
\dfrac{d}{d\alpha}\mathrm{D}\Delta \mathrm{U}\Sic{h1092a}&=&0&\text{ » }&\mathrm{D}\mathrm{A}_2,\\\noalign{\vskip 5pt}
\mathrm{D}\Delta^2\mathrm{U}&=&0&\text{ » }&\mathrm{D}\lambda,\\\noalign{\vskip 5pt}
\mathrm{D}\Delta^2\Sic{h1092b}&=&0&\text{ » }&\mathrm{D}\Delta\lambda,\\\noalign{\vskip 5pt}
\cdots&&&\text{ » }&\cdots,
\end{array}
\]
et, faisant ensuite $\alpha=0$, on aura les valeurs cherchées de $\mathrm{A}_0,\mathrm{A}_1,\mathrm{A}_2,\lambda$.

\begin{headc}
{\bfseries Équations linéaires non homogènes.}
\end{headc}

Soit à trouver une intégrale de l’équation
\[
\mathrm{X}_1\frac{dz}{dx_1}+\mathrm{X}_2\frac{dz}{dx_2}+\cdots+\mathrm{X}_n\frac{dz}{dx_n}=\mathrm{Z},
\]
où $\mathrm{X}_1,\mathrm{X}_2,\ldots,\mathrm{X}_n,\mathrm{Z}$ sont holomorphes en $z,x_1,x_2,\ldots,x_n$, cette intégrale étant assujettie à se réduire à
\[
\beta(x_1,x_2,\ldots,x_n)
\]
quand
\[
\theta(x_1,x_2,\ldots,x_n)=0.
\]

Cela revient à chercher une intégrale $\varphi$ de l’équation
\[
\mathrm{X}_1\frac{d\varphi}{dx_1}+\mathrm{X}_2\frac{d\varphi}{dx_2}+\cdots+\mathrm{X}_n\frac{d\varphi}{dx_n}
+\mathrm{Z}\frac{d\varphi}{dz}=0,
\]
qui se réduise à $z-\beta$ quand $\theta=0$, ce qui se fait comme on vient de le voir.

Si cette intégrale $\varphi$ s’exprime par une fonction algébroïde de $z$ et des $x$,
\[
\varphi^2+\mathrm{A}_1\varphi+\mathrm{A}_0=0,
\]
$\mathrm{A}_0=0$ est l’équation qui nous donne l’expression implicite de $z$ en fonction des $x$.

La condition pour que le théorème IV soit applicable, pour que $z$, par exemple, soit algébroïde de degré $m$, c’est que le coefficient de $z^m$ dans $\mathrm{A}_0$, coefficient que l’on calcule comme on vient de le voir, ne soit pas nul.

\begin{headc}
{\bfseries Équations non linéaires.}
\end{headc}

Soit à trouver une intégrale de
\[
\mathrm{F}=0,
\]
\Folio{XCIII}%
qui se réduise à $\beta$ quand $\theta=0$; on calculera les fonctions $\omega_1,\omega_2,\ldots,\omega_n$, auxquelles $p_1,p_2,\ldots,p_n$ doivent se réduire quand $\theta=0$, puis on cherchera, par les procédés que je viens d’exposer, $n+1$ intégrales de
\[
\sum_i (\mathrm{X}_i+p_i\mathrm{Z})\frac{d\varphi}{dp_i}
-\sum_i\left(\frac{d\varphi}{dx_i}+p_i\frac{d\varphi}{dz}\right)\frac{d\mathrm{F}}{dp_i}=0,
\]
qui se réduisent respectivement à
\[
z-\beta,\qquad p_1-\omega_1,\qquad p_2-\omega_2,\qquad \ldots,\qquad p_n-\omega_n
\]
quand
\[
\theta=0.
\]
On obtiendra ainsi $n+1$ fonctions $\varphi_1,\varphi_2,\ldots,\varphi_{n+1}$, qui seront données par des équations de la forme
\[
\varphi_i^m+\mathrm{A}_{m-1}\varphi_i^{m-1}+\cdots+\mathrm{A}_1\varphi_i+\mathrm{A}_0=0,
\]
où les termes $\mathrm{A}_0$ se réduiront respectivement à
\[
\mathrm{H}_1,\qquad \mathrm{H}_2,\qquad \ldots,\qquad \mathrm{H}_{n+1},
\]
qui seront des fonctions holomorphes par rapport à $z$, aux $x$ et aux $p$.

Les équations
\[
\mathrm{H}_1=\mathrm{H}_2=\cdots=\mathrm{H}_n=\mathrm{H}_{n+1}=0
\]
renfermeront l’expression implicite de l’intégrale.

\begin{headc}
{\scshape Cinquième cas.}
\end{headc}

Les $\omega$ ne restent pas finis, mais restent déterminés quand les $x$ s’annulent.

Si l’intégrale est assujettie à se réduire à $\beta$ quand $\theta=0$, les $\omega$ nous seront donnés par les équations
\begin{equation*}\tag{20}
\left\{
\begin{aligned}
\mathrm{F}_1&=0,\\
\omega_1-\frac{d\beta}{dx_1}&=\lambda\frac{d\theta}{dx_1},\\
\omega_2-\frac{d\beta}{dx_2}&=\lambda\frac{d\theta}{dx_2},\\
&\hspace{1.2em}\cdots\cdots\cdots\cdots\cdots,\\
\omega_n-\frac{d\beta}{dx_n}&=\lambda\frac{d\theta}{dx_n},
\end{aligned}
\right.
\end{equation*}
où $\omega_1,\omega_2,\ldots,\omega_n$ sont les inconnues cherchées, $\lambda$ un paramètre à éliminer et $\mathrm{F}_1$ ce que devient $\mathrm{F}$ quand on y remplace $z$ par $\beta$
et $p_1,p_2,\ldots,p_n$ par $\omega_1,\omega_2,\ldots,\omega_n$.

\Folio{XCIV}%
Si, dans les équations (20), on fait
\[
x_1=x_2=\cdots=x_n=z=0,
\]
ces équations deviennent algébriques; elles donnent donc toujours
\[
\frac{\omega_1}{\mathrm{A}_1}=\frac{\omega_2}{\mathrm{A}_2}=\cdots=\frac{\omega_n}{\mathrm{A}_n}=\frac{1}{\mathrm{A}_{n+1}},
\]
$\mathrm{A}_1,\mathrm{A}_2,\ldots,\mathrm{A}_n,\mathrm{A}_{n+1}$ étant des fonctions algébriques des coefficients de $\mathrm{F}_1$, de $\beta$ et de $\theta$, qui restent finies quand ces coefficients restent eux-mêmes finis.

Si
\[
\mathrm{A}_{n+1}\lessgtr0,
\]
$\gamma_1,\gamma_2,\ldots,\gamma_n$, c’est-à-dire les valeurs que prennent $\omega_1,\omega_2,\ldots,\omega_n$ pour $x_1=x_2=\cdots=x_n=0$, sont finis et déterminés. C’est ce que nous avons toujours supposé jusqu’ici.

Si, au contraire,
\[
\mathrm{A}_{n+1}=0,
\]
les $\gamma$ ne restent pas finis; supposons que l’on n’ait pas à la fois
\[
\mathrm{A}_1=\mathrm{A}_2=\cdots=\mathrm{A}_n=\mathrm{A}_{n+1}=0;
\]
soit, par exemple,
\[
\mathrm{A}_1\gtrless0.
\]

On changera de variables, et, au lieu de considérer $z$ comme fonction de $x_1,x_2,\ldots,x_n$, on considérera $x_1$ comme fonction de $z,x_2,\ldots,x_n$.

Soient $q_1,q_2,\ldots,q_n$ les dérivées de $x_1$ par rapport à $z,x_2,\ldots,x_n$; soient $\omega'_1,\omega'_2,\ldots,\omega'_n$ les valeurs que prennent ces dérivées quand on fait $\theta=0$; soit $\mathrm{F}_2$ ce que devient $\mathrm{F}_1$ quand on y remplace $\omega_1,\omega_2,\ldots,\omega_n$ par $\frac{1}{\omega'_1},-\frac{\omega'_2}{\omega'_1},-\frac{\omega'_3}{\omega'_1},\ldots,-\frac{\omega'_n}{\omega'_1}$, et qu’on rend la fonction ainsi obtenue entière en la multipliant par une puissance convenable de $\omega'_1$.

$\omega'_1,\omega'_2,\ldots,\omega'_n$ seront donnés par les équations
\[
\begin{aligned}
\mathrm{F}_2&=0,\\
1-\omega'_1\frac{d\beta}{dx_1}&=\lambda\frac{d\theta}{dx_1}\omega'_1,\\
\frac{d\beta}{dx_2}+\frac{d\beta}{dx_1}\omega'_2+\lambda\frac{d\theta}{dx_1}\omega'_2\Sic{h1094a}&=0,\\
\frac{d\beta}{dx_3}+\frac{d\beta}{dx_1}\omega'_3+\lambda\frac{d\theta}{dx_1}\omega'_3\Sic{h1094a}&=0,\\
&\hspace{1.2em}\cdots\cdots\cdots\cdots\cdots,\\
\frac{d\beta}{dx_n}+\frac{d\beta}{dx_1}\omega'_n+\lambda\frac{d\theta}{dx_1}\omega'_n\Sic{h1094a}&=0,
\end{aligned}
\]
\Folio{XCV}%
ou
\[
\begin{aligned}
\mathrm{F}_2&=0,\\
1-\omega'_1\frac{d\beta}{dx_1}&=\lambda\omega'_1\frac{d\theta}{dx_1},\\
\omega'_2+\omega'_1\frac{d\beta}{dx_2}+\lambda\omega'_1\frac{d\theta}{dx_2}&=0,\\
&\hspace{1.2em}\cdots\cdots\cdots\cdots\cdots,\\
\omega'_n+\omega'_1\frac{d\beta}{dx_n}+\lambda\omega'_1\frac{d\theta}{dx_n}&=0,
\end{aligned}
\]
d’où
\[
\frac{1}{\mathrm{A}_1}
=
-\frac{\omega'_2}{\mathrm{A}_2}
=
-\frac{\omega'_3}{\mathrm{A}_3}
=\cdots=
-\frac{\omega'_n}{\mathrm{A}_n}
=
\frac{\omega'_1}{\mathrm{A}_{n+1}};
\]
$\omega'_1,\omega'_2,\ldots,\omega'_n$ restent donc finis et déterminés quand
\[
x_1=x_2=\cdots=x_n=0.
\]

Il en résulte que l’on est ramené aux cas déjà étudiés, et que l’on peut obtenir l’expression implicite de l’intégrale en égalant à zéro $n+1$ fonctions holomorphes en $z,x_1,x_2,\ldots,x_n,q_1-\gamma'_1,q_2-\gamma'_2,\ldots,q_n-\gamma'_n$, $\gamma'_1,\gamma'_2,\ldots,\gamma'_n$ étant ce que deviennent $\omega'_1,\omega'_2,\ldots,\omega'_n$ pour
\[
x_1=x_2=\cdots=x_n=z=0.
\]

C’est une propriété analogue au théorème III.

\Stmt
\emph{Exemple.} --- Soit l’équation
\[
p_1^2-p_2^2=1,
\]
et supposons qu’on veuille étudier l’intégrale de cette équation, qui est assujettie à se réduire à
\[
2x_1+x_1^2
\]
quand on y fait
\[
x_2=x_1+x_1^2.
\]
$\omega_1$ et $\omega_2$ sont donnés par les équations
\[
\omega_1^2-\omega_2^2=1,\qquad
2+2x_1=\omega_1+\omega_2(1+2x_1);
\]
on en tirerait deux valeurs de $\omega_1$ et deux valeurs de $\omega_2$ en fonctions de $x_1$, et il est aisé de voir que, quand $x_1$ s’annule, l’une des valeurs de $\omega_1$ et l’une des valeurs de $\omega_2$ deviennent infinies.

Considérons alors $x_2$ comme fonction de $x_1$ et de $z$.

Soit
\[
q_1=\frac{dx_2}{dx_1},\qquad q_2=\frac{dx_2}{dz},
\]
\Folio{XCVI}%
d’où
\[
p_1=-\frac{q_1}{q_2},\qquad p_2=+\frac{1}{q_2}.
\]
L’équation donnée devient
\[
q_1^2-1=q_2^2,
\]
et il s’agit d’étudier l’intégrale de cette équation, qui se réduit à $x_1+x_1^2$ quand on fait $z=2x_1+x_1^2$; $\omega'_1$ et $\omega'_2$ sont alors donnés par
\[
\omega_1'^2-\omega_2'^2=1_1\Sic{h1096a},\qquad
1+2x_1=\omega'_1+\omega'_2(2+2x_1),
\]
qui, pour $x_1=0$, se réduisent à
\[
\gamma_1'^2-\gamma_2'^2=1,\qquad 1=\gamma'_1+2\gamma'_2,
\]
d’où
\[
\gamma'_2=0,\qquad \gamma'_1=1,
\]
\[
\frac{d\mathrm{F}}{dq_1}=2q_1,\qquad
\frac{d\mathrm{F}}{dq_2}=-2q_2,\qquad
\theta=-z+2x_1+x_1^2,
\]
\[
\frac{d\theta}{dx_1}=2+2x_1,\qquad
\frac{d\theta}{dz}=-1.
\]
Pour $x_1=0$, il vient
\[
\frac{d\mathrm{F}}{dq_1}=2,\qquad
\frac{d\mathrm{F}}{dq_2}=0,\qquad
\frac{d\theta}{dx_1}=2,\qquad
\frac{d\theta}{dz}=-1,
\]
et enfin
\[
\frac{d\mathrm{F}}{dq_1}\frac{d\theta}{dx_1}
+
\frac{d\mathrm{F}}{dq_2}\frac{d\theta}{dz}=4.
\]

Donc la condition (9), qui se réduit ici à
\[
\frac{d\mathrm{F}}{dq_1}\frac{d\theta}{dx_1}
+
\frac{d\mathrm{F}}{dq_2}\frac{d\theta}{dz}\gtrless0,
\]
est remplie.

Donc $x_2$ est fonction holomorphe de $x_1$ et de $z$.

Soient
\begin{equation*}\tag{21}
x_2=q_1x_1+q_2z+\frac{r_1}{1\cdot2}x_1^2+s_1x_1z+\frac{t_1}{1\cdot2}z^2-\cdots\Sic{h1096b}
\end{equation*}
les premiers termes de la série qui représente cette fonction : $q_2$ est nul; $q_1$ est égal à $1$, comme on l’a déjà vu; quant à $r_1,s_1,t_1$, nous les obtiendrons de la manière suivante. Différentions
\[
q_1^2-q_2^2=1
\]
par rapport à $x$ et à $z$, puis faisons $x=z=0$\Sic{h1096c}; il
viendra
\begin{equation*}\tag{22}
q_1r_1-q_2s_1=0,\qquad q_1s_1-q_2t_1=0.
\end{equation*}
\Folio{XCVII}%
Faisons maintenant dans (21)
\[
x_2=x_1+x_1^2,\qquad z=2x_1+x_1^2,
\]
et égalons les coefficients de $x_1^2$; nous aurons
\begin{equation*}\tag{23}
1=\frac{r_1}{2}+2s_1+2t_1+q_2,
\end{equation*}
mais, si nous remarquons que, pour $x_1=0$, $q_1=1$, $q_2=0$, nous verrons que les équations (22) et (23) se réduisent à
\[
r_1=s_1=0,\qquad t_1=\frac{1}{2}.
\]
Donc $t_1$ n’est pas nul; donc, en vertu du lemme III, $z$ est algébroïde de degré 2 en $x_1$ et en $x_2$.

\Stmt
\emph{Interprétation géométrique.} --- A quoi correspond géométriquement le cas que nous venons d’examiner quand on n’a que trois variables $x_1,x_2$ et $z$ et que, par conséquent, toute expression de $z$ est fonction de $x_1$ et de $x_2$?

Il est aisé de voir, en se reportant à ce qui a été dit à ce sujet à propos des cas précédents et reprenant les mêmes notations, que le plan tangent P, mené par la droite T au cône C, est alors parallèle à l’axe des $z$; mais, comme il ne peut être en même temps parallèle aux trois axes de coordonnées, on peut toujours employer un artifice, qui consiste à étudier la surface S, non plus comme définie par une équation où $z$ est égalé à une fonction de $x_1$ et de $x_2$, mais comme définie par une équation où $x_2$, par exemple, est égalé à une fonction de $x_1$ et de $z$. Comme le plan P n’est plus alors parallèle à l’axe des $x_2$, la difficulté a disparu. Tel est le sens géométrique de l’artifice analytique qui vient de nous permettre de tourner la difficulté.

\begin{headc}
{\scshape Sixième cas.}
\end{headc}

Les $\omega_1,\omega_2,\ldots,\omega_n$ ne restent pas déterminés quand
\[
x_1=x_2=\cdots=x_n=0.
\]
C’est ce qui arrive quand
\[
\mathrm{A}_1=\mathrm{A}_2=\cdots=\mathrm{A}_n=\mathrm{A}_{n+1}=0
\]
\Folio{XCVIII}%
et que, par conséquent, les équations
\begin{equation*}\tag{24}
\left\{
\begin{aligned}
\mathrm{F}\Sic{h1098a}&=0,\\
\omega_1-\frac{d\beta}{dx_1}&=\lambda\frac{d\theta}{dx_1},\\
\omega_2-\frac{d\beta}{dx_2}&=\lambda\frac{d\theta}{dx_2},\\
&\hspace{1.2em}\cdots\cdots\cdots\cdots\cdots,\\
\omega_n-\frac{d\beta}{dx_n}&=\lambda\frac{d\theta}{dx_n}
\end{aligned}
\right.
\end{equation*}
ne restent pas distinctes quand on y annule les $x$.

Soit $\gamma_1,\gamma_2,\ldots,\gamma_n$ un système quelconque de valeurs qui, substitué à la place de $\omega_1,\omega_2,\ldots,\omega_n$ dans les équations (24), y satisfont quand les $x$ s’annulent.

Supposons qu’on veuille étudier un élément de la fonction $z$ tel que $x_1,x_2,\ldots,x_n$ soient suffisamment voisins de zéro et que $p_1,p_2,\ldots,p_n$ soient suffisamment voisins de $\gamma_1,\gamma_2,\ldots,\gamma_n$; par exemple, supposons que l’on se trouve dans le cas de deux variables et que
\[
z=f(x_1,x_2)
\]
soit considéré comme représentant une surface. Puisque $p_1$ et $p_2$ ne sont pas déterminés quand
\[
z=x_1=x_2=0,
\]
la surface présente un point conique à l’origine, et l’on se propose d’étudier, non pas toute la partie de la surface qui est suffisamment voisine du point conique, mais la partie de cette surface qui est limitée par deux courbes se croisant à l’origine.

Il est clair que l’on obtiendra l’intégrale cherchée en égalant à zéro $n$ intégrales de l’équation
\begin{equation*}\tag{25}
\sum_i\left(\frac{d\mathrm{F}}{dx_i}+p_i\frac{d\mathrm{F}}{dz}\right)\frac{d\varphi}{dp_i}
-
\sum_i\frac{d\mathrm{F}}{dp_i}\left(\frac{d\varphi}{dx_i}+p_i\frac{d\varphi}{dz}\right)=0,
\end{equation*}
qui se réduisent respectivement à
\begin{equation*}\tag{26}
\left\{
\begin{aligned}
&z-\beta,\\
&\left(p_1-\frac{d\beta}{dx_1}\right)\frac{d\theta}{dx_2}
-\frac{d\theta}{dx_1}\left(p_2-\frac{d\beta}{dx_2}\right),\\
&\left(p_1-\frac{d\beta}{dx_1}\right)\frac{d\theta}{dx_3}
-\frac{d\theta}{dx_1}\left(p_3-\frac{d\beta}{dx_3}\right),\\
&\hspace{1.2em}\cdots\cdots\cdots\cdots\cdots,\\
&\left(p_1-\frac{d\beta}{dx_1}\right)\frac{d\theta}{dx_n}
-\frac{d\theta}{dx_1}\left(p_n-\frac{d\beta}{dx_n}\right)
\end{aligned}
\right.
\end{equation*}
\Folio{XCIX}%
quand on a
\[
\theta=0.
\]

Les expressions (26) sont holomorphes en $x_1,x_2,\ldots,x_n,z,p_1-\gamma_1,p_2-\gamma_2,\ldots,p_n-\gamma_n$.

Donc les $n$ intégrales de l’équation (25) sont algébroïdes par rapport aux mêmes variables. Si ces intégrales sont $\varphi_1,\varphi_2,\ldots,\varphi_n$, les équations
\[
\varphi_1=\varphi_2=\cdots=\varphi_n=0
\]
sont équivalentes à $n$ équations
\begin{equation*}\tag{27}
\mathrm{H}_1=\mathrm{H}_2=\cdots=\mathrm{H}_n=0,
\end{equation*}
où les $\mathrm{H}$ sont holomorphes en $x_1,x_2,\ldots,x_n,z,p_1-\gamma_1,p_2-\gamma_2,\ldots,p_n-\gamma_n$.

Les équations (27), jointes à l’équation proposée
\[
\mathrm{F}=0,
\]
fournissent l’expression implicite de l’intégrale cherchée $z$ et de ses dérivées du premier ordre $p_1,p_2,\ldots,p_n$ en fonction de $x_1,x_2,\ldots,x_n$, c’est-à-dire que le théorème III est toujours applicable.

\shortline

\Unit{th3}
\begin{headc}
{\bfseries DEUXIÈME PARTIE.}\\[0.8em]
{\scshape Étude des cas où l’on a à la fois}
\end{headc}
\[
\mathrm{P}_1=\mathrm{P}_2=\cdots=\mathrm{P}_n=0,
\]
\[
\mathrm{X}_1+p_1\mathrm{Z}=\mathrm{X}_2+p_2\mathrm{Z}=\cdots=\mathrm{X}_n+p_n\mathrm{Z}=0.
\]

\shortline

\begin{headc}
{\bfseries PREMIÈRE SECTION.}\\[0.8em]
{\bfseries L’équation proposée est de la forme}
\end{headc}
\begin{equation*}\tag{1}
\mathrm{X}_1p_1+\mathrm{X}_2p_2+\cdots+\mathrm{X}_np_n=\lambda_1z,
\end{equation*}
où $\mathrm{X}_1,\mathrm{X}_2,\ldots,\mathrm{X}_n$ sont des fonctions holomorphes en $x_1,x_2,\ldots,x_n$, exprimables par des séries dont les termes de degré zéro sont nuls et dont les termes du premier degré se réduisent respectivement à
\[
\lambda_1x_1,\qquad \lambda_2x_2,\qquad \ldots,\qquad \lambda_nx_n.
\]

\Stmt
\Folio{C}%
\emph{Hypothèse I.} --- Si l’on représente les parties réelles et imaginaires de $\lambda_1,\lambda_2,\ldots,\lambda_n$ par les coordonnées de $n$ points dans un plan, ces $n$ points sont tous d’un même côté d’une certaine droite passant par l’origine, ou, ce qui revient au même, le polygone convexe à l’intérieur duquel se trouvent les points $\lambda_1,\lambda_2,\ldots,\lambda_n$ ne contient pas l’origine.

\Stmt
\emph{Hypothèse II.} --- Les quantités $\lambda_1,\lambda_2,\ldots,\lambda_n$ ne satisfont à aucune relation de la forme
\[
m_2\lambda_2+m_3\lambda_3+\cdots+m_n\lambda_n=\lambda_1,
\]
où $m_2,\ldots,m_n$ sont des nombres entiers positifs.

\Stmt
\textsc{Théorème I.} --- \emph{Si ces hypothèses sont satisfaites, le module de l’expression}
\[
\frac{\sum m_i\lambda_i-\lambda_1}{\sum m_i-1}
\qquad\text{(où l’indice $i$ varie de $1$ à $n$)}
\]
\emph{est toujours plus grand qu’un certain nombre positif $\mathrm{K}$, quand on donne aux $m_i$ des valeurs entières et positives, mais d’ailleurs quelconques.}

\Stmt
En effet :

1\textsuperscript{o} Cette expression n’est jamais nulle, car, pour qu’elle le fût, il faudrait que l’on eût
\[
\sum m_i\lambda_i-\lambda_1=0.
\]
Or, toutes les fois que $m_1>0$, le point dont les coordonnées sont les parties réelles et imaginaires de
\[
\frac{\sum m_i\lambda_i-\lambda_1}{\sum m_i-1}
\]
est à l’intérieur du polygone convexe qui enveloppe tous les points $\lambda_i$; or ce polygone n’enveloppe pas l’origine. (Le cas $m_1=1$, $m_2=\cdots=m_n=0$ est réservé.)

Si au contraire $m_1=0$, on n’aura pas non plus
\[
m_2\lambda_2+m_3\lambda_3+\cdots+m_n\lambda_n-\lambda_1=0,
\]
en vertu de l’hypothèse II. Donc
\[
\frac{\sum m_i\lambda_i-\lambda_1}{\sum m_i-1} \gtrless 0.
\]

2\textsuperscript{o} Cette expression ne tend pas vers zéro quand les $m$ tendent vers l’infini, d’une manière quelconque, mais en restant entiers
positifs.

\Folio{CI}%
En effet, supposons que $m_1,m_2,\ldots,m_n$ tendent vers l’infini, de manière que
\[
\lim\frac{m_i}{m_1}=\frac{\alpha_i}{\alpha_1},
\]
où les $\alpha_i$ et $\alpha_1$ sont des quantités finies, déterminées, positives et d’ailleurs quelconques. On aura
\[
\lim\frac{\sum m_i\lambda_i-\lambda_1}{\sum m_i-1}
=
\frac{\sum \alpha_i\lambda_i}{\sum \alpha_i}.
\]
Or $\frac{\sum \alpha_i\lambda_i}{\sum \alpha_i}$ est représenté par le centre de gravité de $n$ masses égales respectivement à $\alpha_1,\alpha_2,\ldots,\alpha_n$ et placées aux points $\lambda_1,\lambda_2,\ldots,\lambda_n$.

Ce centre de gravité est à l’intérieur du polygone convexe circonscrit aux points $\lambda_1,\lambda_2,\ldots,\lambda_n$. Donc
\[
\frac{\sum \alpha_i\lambda_i}{\sum \alpha_i} \gtrless 0.
\]
\hfill\mbox{C. Q. F. D.}

Donc on peut choisir un nombre positif $\mathrm{K}$ tel que
\[
\operatorname{mod}\frac{\sum m_i\lambda_i-\lambda_1}{\sum m_i-1}>\mathrm{K}.
\]
\hfill\mbox{C. Q. F. D.}

\Stmt
\textsc{Théorème II.} --- \emph{Il existe une infinité de fonctions holomorphes qui satisfont à l’équation}
\begin{equation*}\tag{2}
\sum_{i=1}^{i=n}p_i\left(x_i-\frac{\mathrm{M}\mathrm{S}^2}{1-\alpha \mathrm{S}}\right)=z,
\end{equation*}
où $\mathrm{S}=x_1+x_2+\cdots+x_n$.

\Stmt
En effet, faisons dans l’équation (2)
\[
z=x_i-x_k;
\]
il vient
\[
p_i=1,\qquad p_k=-1,
\]
et l’on voit aisément que l’équation est satisfaite.

Soit maintenant
\[
z=f(\mathrm{S})=\mathrm{S}\left(\frac{1}{1-\mathrm{HS}}\right)^{\frac{\mathrm{H}-\alpha}{\mathrm{H}}},
\]
où $\mathrm{H}=n\mathrm{M}+\alpha$, d’où
\[
f'(\mathrm{S})=\left[\frac{1-\alpha \mathrm{S}}{\mathrm{S}-(n\mathrm{M}+\alpha)\mathrm{S}^2}\right]z;
\]
il viendra
\[
p_i=f'(\mathrm{S}),
\]
\Folio{CII}%
et, par conséquent, le premier membre de l’équation (2) s’écrira
\[
f'(\mathrm{S})\left(\sum x_i-\frac{n\mathrm{M}\mathrm{S}^2}{1-\alpha \mathrm{S}}\right)
=f'(\mathrm{S})\frac{\mathrm{S}-(n\mathrm{M}+\alpha)\mathrm{S}^2}{1-\alpha \mathrm{S}}=z.
\]
Donc la fonction $f(\mathrm{S})$, qui est une fonction holomorphe, satisfait également à l’équation donnée.

Il en sera de même des fonctions
\begin{equation*}\tag{3}
\mathrm{K}_1f(\mathrm{S})+\mathrm{K}_2(x_2-x_1)+\mathrm{K}_3(x_3-x_1)+\cdots+\mathrm{K}_n(x_n-x_1),
\end{equation*}
où $\mathrm{K}_1,\mathrm{K}_2,\ldots,\mathrm{K}_n$ sont des constantes quelconques.

\Stmt
\textsc{Corollaire I.} --- \emph{Parmi ces fonctions, il y en a une qui est représentée par une série dont les termes du premier degré se réduisent à $x_1$.}

\Stmt
En effet, $f(\mathrm{S})$ est représenté par une série dont le premier terme est $\mathrm{S}$.
Si donc on fait dans l’expression (3)
\[
\mathrm{K}_1=\frac1n,\qquad \mathrm{K}_2=\mathrm{K}_3=\cdots=\mathrm{K}_n=-\frac1n,
\]
cette expression devient une série que nous appellerons $\varphi(x)$, et dont les termes du premier degré se réduisent à $x_1$.

\Stmt
\textsc{Corollaire II.} --- \emph{Si $\mathrm{M}$ et $\alpha$ sont réels positifs, $\mathrm{H}$ et $\frac{\mathrm{H}-\alpha}{\mathrm{H}}$ seront réels positifs, et tous les coefficients de la série $\varphi(x)$ sont réels et positifs.}

\Stmt
\textsc{Théorème III.} --- \emph{Si les hypothèses I et II sont satisfaites, l’équation (1) admet une intégrale holomorphe, et une seule, dont les termes du premier degré se réduisent à $x_1$.}

\Stmt
1\textsuperscript{o} Il existe une série, et une seule, qui satisfait formellement à l’équation (1) et dont les termes du premier degré se réduisent à $x_1$.

En effet, si une pareille série existe, on obtiendra le coefficient du terme en
\[
x_1^{m_1}x_2^{m_2}\cdots x_n^{m_n},
\]
en différentiant l’équation (1) $m_1$ fois par rapport à $x_1$, $\ldots$, $m_n$ fois par rapport à $x_n$, et en égalant les $x$ à zéro.

Posons, pour abréger,
\[
\mathrm{DU}=\frac{d^{m_1+m_2+\cdots+m_n}\mathrm{U}}{dx_1^{m_1}dx_2^{m_2}\cdots dx_n^{m_n}};
\]
on aura
\[
\mathrm{D}\mathrm{X}_rp_r=\bigl[(\mathrm{X}_r)_1+(p_r)_1\bigr]^{m_1}\bigl[(\mathrm{X}_r)_2+(p_r)_2\bigr]^{m_2}\cdots\bigl[(\mathrm{X}_r)_n+(p_r)_n\bigr]^{m_n},
\]
\Folio{CIII}%
équation dont le second membre est une expression symbolique où l’on convient d’effectuer la multiplication d’après les règles ordinaires du calcul et de remplacer après l’opération
\[
(\mathrm{X}_r)_1^{\mu_1}(\mathrm{X}_r)_2^{\mu_2}\cdots(\mathrm{X}_r)_n^{\mu_n}
\quad\text{par}\quad
\frac{d^{\mu_1+\mu_2+\cdots+\mu_n}\mathrm{X}_r}{dx_1^{\mu_1}dx_2^{\mu_2}\cdots dx_n^{\mu_n}},
\]
et de même pour $p_r$.
Donc on a
\[
\mathrm{D}(\mathrm{X}_rp_r)=\mathrm{X}_r\frac{d\mathrm{D}z}{dx_r}
+m_1\frac{d\mathrm{X}_r}{dx_2}\mathrm{D}_1z\Sic{h1103a}
+m_2\frac{d\mathrm{X}_r}{dx_2}\mathrm{D}_2z
+\cdots+
 m_n\frac{d\mathrm{X}_r}{dx_n}\mathrm{D}_nz+\sum \mathrm{B}.
\]
Dans cette expression, $\mathrm{D}_i\mathrm{U}$ représente une dérivée partielle de $\mathrm{U}$ qui ne diffère de $\mathrm{DU}$ que parce qu’une différentiation par rapport à $x_i$ a été remplacée par une différentiation par rapport à $x_r$, de telle façon que
\[
\mathrm{D}_1\mathrm{U}=\frac{d}{dx_r}\frac{d^{m_1+m_2+\cdots+m_n-1}\mathrm{U}}{dx_1^{m_1-1}dx_2^{m_2}dx_3^{m_3}\cdots dx_n^{m_n}}.
\]
Les $\mathrm{B}$ sont des termes formés d’un coefficient positif, d’une dérivée de $\mathrm{X}_r$ d’ordre supérieur au premier et d’une dérivée de $z$ d’ordre inférieur à $m_1+m_2+\cdots+m_n$.

Si l’on annule les $x$, $\mathrm{X}_r$ s’annule ainsi que ses dérivées du premier ordre, excepté $\frac{d\mathrm{X}_r}{dx_r}$, qui se réduit à $\lambda_r$. On a donc
\[
\mathrm{D}(\mathrm{X}_rp_r)=m_r\lambda_r\mathrm{D}z+\sum \mathrm{B},
\]
et $\mathrm{D}z$ est donné par l’équation
\[
\sum \mathrm{D}(\mathrm{X}_rp_r)=\lambda_1\mathrm{D}z
\]
ou
\begin{equation*}\tag{4}
(m_1\lambda_1+m_2\lambda_2+\cdots+m_n\lambda_n-\lambda_1)\mathrm{D}z+\sum \mathrm{B}=0.
\end{equation*}
Si l’on connaît les dérivées d’ordre inférieur à celui de $\mathrm{D}z$, cette équation permettra de calculer $\mathrm{D}z$, puisque
\[
m_1\lambda_1+m_2\lambda_2+\cdots+m_n\lambda_n-\lambda_1 \gtrless 0.
\]
Donc, si l’on connaissait les dérivées du premier ordre, on pourrait calculer toutes les autres et l’on ne trouverait pour elles qu’une seule valeur.

Or les dérivées du premier ordre sont données par l’équation
\[
(\lambda_i-\lambda_1)p_i=0.
\]
Si $i\gtrless1$,
\[
p_i=0;
\]
\Folio{CIV}%
si $i=1$,
l’équation est indéterminée. On peut choisir pour $p_1$ telle valeur que l’on veut, et, en particulier, on peut faire
\[
p_1=1.
\]
Donc il existe une série satisfaisant formellement à l’équation (1), dont les termes du premier degré se réduisent à $x_1$, et il n’y en a qu’une.

2\textsuperscript{o} Il existe également une série qui satisfait formellement à l’équation (2) et dont les termes du premier degré se réduisent à $x_1$, et il n’y en a qu’une, car l’équation (2) est de la forme (1).

Les coefficients de cette série sont donnés par les équations
\begin{equation*}\tag{5}
(m_1+m_2+\cdots+m_n-1)\mathrm{D}z+\sum \mathrm{B}_1=0,
\end{equation*}
où les $\mathrm{B}_1$ sont formés avec les dérivées partielles des coefficients des $p$ dans l’équation (2) comme les $\mathrm{B}$ avec les dérivées partielles des $\mathrm{X}$.

Cette série ne peut être autre que $\varphi(x)$; elle est donc convergente.

3\textsuperscript{o} On peut former une équation auxiliaire qui soit de la forme (2) et qui nous aidera à démontrer la convergence de la série définie par les équations (4).

Soit, en effet,
\[
\mathrm{S}=x_1+x_2+\cdots+x_n;
\]
supposons que l’on ait toujours
\[
\operatorname{mod.}\frac{\sum m_i\lambda_i-\lambda_1}{\sum m_i-1}>\mathrm{K}
\qquad\text{($\mathrm{K}$ étant positif)},
\]
ce qui est toujours possible, d’après le théorème I.

Supposons que les fonctions $\mathrm{X}_1,\mathrm{X}_2,\ldots,\mathrm{X}_n$ restent holomorphes quand les modules de $x_1,x_2,\ldots,x_n$ restent plus petits que $\frac1\alpha$ ($\alpha$ étant réel positif) et qu’en même temps les modules de ces fonctions $\mathrm{X}_1,\mathrm{X}_2,\ldots,\mathrm{X}_n$ restent plus petits que $\frac{\mathrm{M}}{\alpha^2\mathrm{K}}$\Sic{h1104a} ($\mathrm{M}$ étant réel positif).

Soit
\[
\mathrm{X}'_r=x_r-\frac{\mathrm{M}\mathrm{S}^2}{1-\alpha \mathrm{S}}.
\]
L’équation
\[
\sum \mathrm{X}'_rp'_r=z'
\]
est de la forme (2); elle admet donc une intégrale holomorphe
\[
z'=\varphi(x),
\]
dont les termes du premier degré se réduisent à $x_1$ et dont on peut calculer les
\Folio{CV}%
coefficients à l’aide des équations (5) ou des équations
\begin{equation*}\tag{5 \textit{bis}}
\mathrm{K}(m_1+m_2+\cdots+m_n-1)\mathrm{D}z'+\sum \mathrm{K}\mathrm{B}_1=0.
\end{equation*}

4\textsuperscript{o} Toutes les dérivées partielles de $\mathrm{K}\mathrm{X}'_r$ d’ordre supérieur au premier sont réelles, négatives et de module supérieur à la dérivée correspondante de $\mathrm{X}_r$.

5\textsuperscript{o} Les $\mathrm{D}z'$ sont positifs et leurs modules sont plus grands que ceux des $\mathrm{D}z$ correspondants.

En effet, supposons que cela soit vrai pour les dérivées d’ordre inférieur à celui de $\mathrm{D}z$ : je dis que cela sera vrai également pour $\mathrm{D}z$.

En effet, soient $\mathrm{B}_i$ l’un des termes $\mathrm{B}$, $\mathrm{B}_{1i}$ le terme $\mathrm{B}_1$ correspondant :
\[
\mathrm{B}_i=h\Delta(\mathrm{X}_r)\Delta_1(z),
\]
où $\Delta$ représente une dérivée d’ordre supérieur à $1$ et $\Delta_1$ une dérivée d’ordre inférieur à celui de $\mathrm{D}z$; de même,
\[
\mathrm{K}\mathrm{B}_{1i}=h\Delta(\mathrm{K}\mathrm{X}'_r)\Delta_1(z').
\]
$\Delta_1(z')$ est positif et de module plus grand que celui de $\Delta_1(z)$; $\Delta(\mathrm{K}\mathrm{X}'_r)$ est négatif et de module plus grand que celui de $\Delta(\mathrm{X}_r)$. Donc $\mathrm{K}\mathrm{B}_{1i}$ est négatif et de module plus grand que celui de $\mathrm{B}_i$.

Donc $\sum \mathrm{K}\mathrm{B}_1$ est négatif et de module plus grand que celui de $\sum \mathrm{B}$.
De plus,
\[
\mathrm{K}(m_1+m_2+\cdots+m_n-1)
\]
est positif et de module plus petit que celui de
\[
m_1\lambda_1+m_2\lambda_2+\cdots+m_n\lambda_n-\lambda_1.
\]
Donc
\[
-\frac{\mathrm{K}\sum \mathrm{B}_1}{\mathrm{K}(m_1+m_2+\cdots+m_n-1)},
\]
c’est-à-dire $\mathrm{D}z'$ est positif et de module plus grand que celui de
\[
-\frac{\sum \mathrm{B}}{\sum m_i\lambda_i-\lambda_1},
\]
c’est-à-dire de $\mathrm{D}z$.

Or la série
\[
\sum
\frac{\mathrm{D}z'\,x_1^{m_1}x_2^{m_2}\cdots x_n^{m_n}}
{1\cdot2\cdots m_1\cdot1\cdot2\cdots m_2\cdots1\cdot2\cdots m_n}
\]
est convergente. Donc la série
\[
\sum
\frac{\mathrm{D}z\,x_1^{m_1}x_2^{m_2}\cdots x_n^{m_n}}
{1\cdot2\cdots m_1\cdot1\cdot2\cdots m_2\cdots1\cdot2\cdots m_n}
\]
l’est également. \hfill\mbox{C. Q. F. D.}

\Folio{CVI}%
\begin{headc}
{\bfseries DEUXIÈME SECTION.}\\[0.8em]
{\bfseries Cas où l’équation proposée est de la forme}
\end{headc}
\[
\mathrm{X}_1p_1+\mathrm{X}_2p_2+\cdots+\mathrm{X}_np_n=\mathrm{Z}.
\]
$\mathrm{X}_1,\mathrm{X}_2,\ldots,\mathrm{X}_n,\mathrm{Z}$ sont des séries ordonnées suivant les puissances croissantes de $x_1,x_2,\ldots,x_n,z$, s’annulant avec ces variables et contenant des termes du premier degré par rapport aux $x$ et à $z$.

\begin{headc}
{\scshape Premier cas.}
\end{headc}

Soit à intégrer les équations différentielles
\[
\frac{dx_1}{\mathrm{X}_1}=\frac{dx_2}{\mathrm{X}_2}=\cdots=\frac{dx_n}{\mathrm{X}_n},
\]
où l’on suppose les $\mathrm{X}$ indépendants de $z$ et où les termes du premier degré de $\mathrm{X}_i$ s’écrivent
\[
\sum \alpha_{ik}x_k.
\]
Pour cela, nous envisagerons l’équation
\begin{equation*}\tag{15}
\mathrm{X}_1p_1+\mathrm{X}_2p_2+\cdots+\mathrm{X}_np_n=\mathrm{S}z,
\end{equation*}
où $\mathrm{S}$ est égalé à l’une des racines de l’équation
\begin{equation*}\tag{16}
\left|
\begin{array}{ccccc}
\alpha_{11}-\mathrm{S}&\alpha_{12}&\alpha_{13}&\cdots&\alpha_{1n}\\
\alpha_{21}&\alpha_{22}-\mathrm{S}&\alpha_{23}&\cdots&\alpha_{2n}\\
\cdots&\cdots&\cdots&\cdots&\cdots\\
\alpha_{n1}&\alpha_{n2}&\alpha_{n3}&\cdots&\alpha_{nn}-\mathrm{S}
\end{array}
\right|=0.
\end{equation*}
Nous appellerons $\lambda_1,\lambda_2,\ldots,\lambda_n$ les $n$ racines de cette équation (16).

\Stmt
\emph{Hypothèse I.} --- L’équation (16) n’a pas de racines multiples.

\Stmt
\emph{Hypothèse II.} --- Si l’on représente les parties réelles et imaginaires des $\lambda$ par les coordonnées de $n$ points dans un plan, ces $n$ points sont d’un même côté d’une certaine droite passant par l’origine.

\Stmt
\emph{Hypothèse III.} --- L’un des $\lambda$ n’est pas égal à une fonction linéaire à coefficients positifs des autres $\lambda$.

\Stmt
\textsc{Lemme I.} --- \emph{Si l’hypothèse I est satisfaite, on peut ramener par un
\Folio{CVII}%
changement de variables l’étude de l’équation (15) à celle d’une équation de même forme, mais où les termes du premier degré de $\mathrm{X}_1,\mathrm{X}_2,\ldots,\mathrm{X}_n$ se réduisent respectivement à}
\[
\lambda_1x_1,\qquad \lambda_2x_2,\qquad \ldots,\qquad \lambda_nx_n,
\]
\emph{c’est-à-dire à une équation de la forme (1).}

\Stmt
Soit, en effet, un changement linéaire de variables
\begin{equation*}\tag{17}
\left\{
\begin{aligned}
x_1&=\beta_{11}y_1+\beta_{12}y_2+\cdots+\beta_{1n}y_n,\\
x_2&=\beta_{21}y_1+\beta_{22}y_2+\cdots+\beta_{2n}y_n,\\
&\hspace{1em}\cdots\cdots\cdots\cdots\cdots\cdots\cdots,\\
x_n&=\beta_{n1}y_1+\beta_{n2}y_2+\cdots+\beta_{nn}y_n.
\end{aligned}
\right.
\end{equation*}
Si le déterminant des $\beta$ n’est pas nul, on pourra écrire les équations (17)
\begin{equation*}\tag{18}
\left\{
\begin{aligned}
y_1&=\gamma_{11}x_1+\gamma_{12}x_2+\cdots+\gamma_{1n}x_n,\\
y_2&=\gamma_{21}x_1+\gamma_{22}x_2+\cdots+\gamma_{2n}x_n,\\
&\hspace{1em}\cdots\cdots\cdots\cdots\cdots\cdots\cdots,\\
y_n&=\gamma_{n1}x_1+\gamma_{n2}x_2+\cdots+\gamma_{nn}x_n.
\end{aligned}
\right.
\end{equation*}
Les équations
\[
\frac{dx_1}{\mathrm{X}_1}=\frac{dx_2}{\mathrm{X}_2}=\cdots=\frac{dx_n}{\mathrm{X}_n}=\frac{dz}{\mathrm{S}z}
\]
deviennent, après la transformation,
\begin{equation*}\tag{19}
\frac{dy_1}{\sum \gamma_{1i}\mathrm{X}_i}
=\frac{dy_2}{\sum \gamma_{2i}\mathrm{X}_i}
=\cdots=
\frac{dy_n}{\sum \gamma_{ni}\mathrm{X}_i}
=\frac{dz}{\mathrm{S}z}.
\end{equation*}
Les conditions pour que les termes du premier degré de $\sum\gamma_{1i}\mathrm{X}_i$ se réduisent à $\lambda_1y_1$ s’écrivent
\[
\frac{\gamma_{11}\alpha_{11}+\gamma_{12}\alpha_{12}+\cdots+\gamma_{1n}\alpha_{1n}}{\gamma_{11}}
=
\frac{\gamma_{11}\alpha_{21}+\gamma_{12}\alpha_{22}+\cdots+\gamma_{1n}\alpha_{nn}}{\gamma_{12}}
=\cdots
\]
\[
=\frac{\gamma_{11}\alpha_{n1}+\gamma_{12}\alpha_{n2}+\cdots+\gamma_{1n}\alpha_{nn}}{\gamma_{1n}}
=\lambda_1\Sic{h1107a},
\]
d’où
\[
\begin{aligned}
(\alpha_{11}-\lambda_1)\gamma_{11}+\alpha_{12}\gamma_{12}+\cdots+\alpha_{1n}\gamma_{1n}&=0,\\
&\hspace{-3em}\cdots\cdots\cdots\cdots\cdots\cdots\cdots,\\
\alpha_{n1}\gamma_{11}+\alpha_{n2}\gamma_{12}+\cdots+(\alpha_{nn}-\lambda_1)\gamma_{1n}&=0\Sic{h1107a}.
\end{aligned}
\]
Ces équations, qui sont linéaires par rapport aux $\gamma_{1i}$, conduisent pour ces variables à des valeurs différentes de zéro, car le déterminant de leurs coefficients est nul, puisque $\lambda_1$ est l’une des racines de l’équation (16).

La condition que les termes du premier degré de $\sum\gamma_{ki}\mathrm{X}_i$ se réduisent à $\lambda_ky_k$ permettrait de même de calculer les $\gamma_{ki}$.

\Folio{CVIII}%
D’après un théorème connu, l’équation (16) n’ayant pas de racines multiples, le déterminant des $\gamma$ n’est pas nul. Donc des valeurs des $\gamma$ on pourra déduire celles des $\beta$.

Donc on aura pu choisir les coefficients du changement de variables (17) de telle façon que les conditions posées à l’énoncé du lemme soient satisfaites, c’est-à-dire qu’après la transformation l’équation (15) devienne
\[
\sum\gamma_{1i}\mathrm{X}_iq_1+\sum\gamma_{2i}\mathrm{X}_iq_2+\cdots+\sum\gamma_{ni}\mathrm{X}_iq_n=\mathrm{S}z
\]
ou
\begin{equation*}\tag{20}
\mathrm{Y}_1q_1+\mathrm{Y}_2q_2+\cdots+\mathrm{Y}_nq_n=\mathrm{S}z,
\end{equation*}
où
\[
q_1=\frac{dz}{dy_1},\qquad q_2=\frac{dz}{dy_2},\qquad \ldots,\qquad q_n=\frac{dz}{dy_n},
\]
et où les termes du premier dégré\Sic{h1108a} des $\mathrm{Y}$ se réduisent respectivement à
\[
\lambda_1y_1,
\qquad \lambda_2y_2,
\qquad \ldots,
\qquad \lambda_ny_n.
\]
\hfill\mbox{C. Q. F. D.}

\Stmt
\textsc{Lemme II.} --- \emph{Si l’hypothèse II est satisfaite pour l’équation (15), elle l’est également pour l’équation (20), et réciproquement.}

\Stmt
Car l’équation (16), tirée de l’équation (15), a les mêmes racines que l’équation analogue tirée de l’équation (20).

\Stmt
\textsc{Lemme III.} --- \emph{S’il existe une série, ordonnée suivant les puissances des $x$, qui satisfait formellement à l’équation (15), cette série satisfera formellement à l’équation (20) après qu’on y aura remplacé les $x$ par leurs valeurs en fonction des $y$, et réciproquement.}

\Stmt
\textsc{Lemme IV.} --- \emph{Pour que l’équation (15) admette une intégrale holomorphe, il faut et il suffit que l’équation (20) en admette une.}

\Stmt
Car toute fonction holomorphe par rapport à $n$ variables $x_1,x_2,\ldots,x_n$ est également une fonction holomorphe de $n$ combinaisons linéaires de ces variables,
\[
\gamma_{i1}x_1+\gamma_{i2}x_2+\cdots+\gamma_{in}x_n,
\]
et la réciproque est vraie pourvu que le déterminant des $\gamma$ ne soit pas nul.

\Stmt
\textsc{Théorème V.} --- \emph{Si les hypothèses I, II et III sont satisfaites pour l’équation (15), cette équation admet une intégrale holomorphe différente de zéro.}

\Stmt
\Folio{CIX}%
En effet, dans ce cas, l’équation (20), qui est de la forme (1), satisfait aussi aux hypothèses I et II, c’est-à-dire aux hypothèses I et II de la première Section. Elle a donc une intégrale holomorphe différente de zéro, d’après le théorème III. Donc, d’après le lemme IV, l’équation (15) admet aussi une intégrale holomorphe.

\begin{headc}
{\bfseries PROBLÈME II.}
\end{headc}

Pour résoudre ce problème, nous allons nous servir d’un théorème dont l’énoncé nous a été communiqué par M. Darboux.

\Stmt
\textsc{Théorème VI.} --- \emph{Si les conditions posées à l’énoncé du théorème V sont satisfaites, les équations}
\[
\frac{dx_1}{\mathrm{X}_1}=\frac{dx_2}{\mathrm{X}_2}=\cdots=\frac{dx_n}{\mathrm{X}_n}
\]
\emph{ont des intégrales de la forme}
\[
\frac{\mathrm{T}_1^{\frac1{\lambda_1}}}{\mathrm{K}_1}
=
\frac{\mathrm{T}_2^{\frac1{\lambda_2}}}{\mathrm{K}_2}
=\cdots=
\frac{\mathrm{T}_n^{\frac1{\lambda_n}}}{\mathrm{K}_n},
\]
\emph{où les $\mathrm{T}$ sont des fonctions holomorphes des $x$ et les $\mathrm{K}$ des constantes arbitraires.}

\Stmt
En effet, considérons les deux équations
\[
\mathrm{X}_1p_1+\mathrm{X}_2p_2+\cdots+\mathrm{X}_np_n=\lambda_1z,
\]
\[
\mathrm{X}_1p'_1+\mathrm{X}_2p'_2+\cdots+\mathrm{X}_np'_n=\lambda_2z'.
\]
Soient
\[
z=\mathrm{T}_1,\qquad z'=\mathrm{T}_2
\]
deux intégrales holomorphes de ces deux équations; la fonction
\[
\varphi=\frac{\mathrm{T}_1^{\frac1{\lambda_1}}}{\mathrm{T}_2^{\frac1{\lambda_2}}}
\]
satisfera à l’équation
\[
\mathrm{X}_1\frac{d\varphi}{dx_1}+\mathrm{X}_2\frac{d\varphi}{dx_2}+\cdots+\mathrm{X}_n\frac{d\varphi}{dx_n}=0,
\]
c’est-à-dire que
\[
\frac{\mathrm{T}_1^{\frac1{\lambda_1}}}{\mathrm{K}_1}
=
\frac{\mathrm{T}_2^{\frac1{\lambda_2}}}{\mathrm{K}_2},
\]
\Folio{CX}%
où $\mathrm{K}_1$ et $\mathrm{K}_2$ sont des constantes arbitraires, sera une intégrale des équations
\[
\frac{dx_1}{\mathrm{X}_1}=\frac{dx_2}{\mathrm{X}_2}=\cdots=\frac{dx_n}{\mathrm{X}_n}=0\Sic{h1110a}.
\]
\hfill\mbox{C. Q. F. D.}

\Stmt
\textsc{Théorème VII.} --- \emph{Si les conditions posées à l’énoncé du théorème V sont satisfaites, les intégrales des équations}
\begin{equation*}\tag{27}
\frac{dx_1}{\mathrm{X}_1}=\frac{dx_2}{\mathrm{X}_2}=\cdots=\frac{dx_n}{\mathrm{X}_n}=\frac{dt}{t}
\end{equation*}
\emph{peuvent s’exprimer en égalant $x_1,x_2,\ldots,x_n$ à $n$ fonctions holomorphes en}
\[
\mathrm{K}_1t^{\lambda_1},\quad \mathrm{K}_2t^{\lambda_2},\quad \ldots,\quad \mathrm{K}_nt^{\lambda_n},
\]
\emph{$\mathrm{K}_1,\mathrm{K}_2,\ldots,\mathrm{K}_n$ étant des constantes arbitraires.}

\Stmt
En effet, les intégrales des équations (27) s’écrivent
\[
\frac{\mathrm{T}_1^{\frac1{\lambda_1}}}{\mathrm{K}_1}
=
\frac{\mathrm{T}_2^{\frac1{\lambda_2}}}{\mathrm{K}_2}
=\cdots=
\frac{\mathrm{T}_n^{\frac1{\lambda_n}}}{\mathrm{K}_n}=t,
\]
d’où
\begin{equation*}\tag{28}
\mathrm{T}_0\Sic{h1110b}=\mathrm{K}_1^{\lambda_1}t^{\lambda_1},
\qquad
\mathrm{T}_2=\mathrm{K}_2^{\lambda_2}t^{\lambda_2},
\qquad \ldots,
\qquad
\mathrm{T}_n=\mathrm{K}_n^{\lambda_n}t^{\lambda_n}.
\end{equation*}
Remplaçons dans $\mathrm{T}_1,\mathrm{T}_2,\ldots,\mathrm{T}_n$ les $x$ par leurs valeurs (17), puis résolvons les équations (28) par rapport aux $y$; $\mathrm{T}_1,\mathrm{T}_2,\ldots,\mathrm{T}_n$ ne contiennent respectivement, en fait de termes du premier degré, que des termes en $y_1,y_2,\ldots,y_n$, et aucun de ces termes n’est nul.

Donc les équations (28) donneront les $y$ en fonction holomorphe de
\[
\mathrm{K}_1^{\lambda_1}t^{\lambda_1},\quad \mathrm{K}_2^{\lambda_2}t^{\lambda_2},\quad \ldots,\quad \mathrm{K}_n^{\lambda_n}t^{\lambda_n}.
\]

Donc les $x$ sont aussi des fonctions holomorphes de ces mêmes quantités. \hfill\mbox{C. Q. F. D.}

\begin{headc}
{\bfseries PROBLÈME I.}\\[0.6em]
{\scshape Deuxième cas.}
\end{headc}

L’équation est de la forme générale
\begin{equation*}\tag{29}
\mathrm{X}_1p_1+\mathrm{X}_2p_2+\cdots+\mathrm{X}_np_n=\mathrm{Z},
\end{equation*}
mais les conditions posées à l’énoncé du théorème V sont remplies pour l’équation
\[
\mathrm{X}_1\frac{d\varphi}{dx_1}+\mathrm{X}_2\frac{d\varphi}{dx_2}+\cdots+\mathrm{X}_n\frac{d\varphi}{dx_n}+\mathrm{Z}\frac{d\varphi}{dz}=\mathrm{S}\varphi.
\]

\Stmt
\Folio{CXI}%
\textsc{Théorème VIII.} --- \emph{L’équation} (29) \emph{admet} en général $n+1$ \emph{intégrales holomorphes.}

\Stmt
En effet, les équations
\[
\frac{dx_1}{\mathrm{X}_1}=\frac{dx_2}{\mathrm{X}_2}=\cdots=\frac{dx_n}{\mathrm{X}_n}=\frac{dz}{\mathrm{Z}}
\]
admettent, en vertu du théorème VI, des intégrales de la forme
\[
\frac{\mathrm{T}_1^{\frac1{\lambda_1}}}{\mathrm{K}_1}
=
\frac{\mathrm{T}_2^{\frac1{\lambda_2}}}{\mathrm{K}_2}
=\cdots=
\frac{\mathrm{T}_n^{\frac1{\lambda_n}}}{\mathrm{K}_n}
=
\frac{\mathrm{T}_{n+1}^{\frac1{\lambda_{n+1}}}}{\mathrm{K}_{n+1}}.
\]
Donc les valeurs de $z$, tirées des équations
\begin{equation*}\tag{30}
\mathrm{T}_1=0,
\qquad
\mathrm{T}_2=0,
\qquad \ldots,
\qquad
\mathrm{T}_n=0,
\qquad
\mathrm{T}_{n+1}=0
\end{equation*}
seront des intégrales de l’équation (29).

Or, \emph{en général}, les quantités
\[
\frac{d\mathrm{T}_1}{dz},\quad \frac{d\mathrm{T}_2}{dz},\quad \ldots,\quad \frac{d\mathrm{T}_n}{dz},\quad \frac{d\mathrm{T}_{n+1}}{dz}
\]
ne seront pas nulles quand $z$ et les $x$ s’annuleront.

On pourra donc tirer des équations (30), de $n+1$ manières, $z$ en fonction holomorphe des $x$. \hfill\mbox{C. Q. F. D.}

\begin{headc}
{\bfseries PROBLÈME III.}
\end{headc}

\emph{Soit à trouver une intégrale $z$ de l’équation (29) qui se réduise à une fonction donnée $\psi(\mu_1,\mu_2,\allowbreak\ldots,\mu_{n-1})$ quand on y remplace respectivement $x_1,x_2,\ldots,x_n$ par des fonctions données $\theta_1,\theta_2,\ldots,\theta_n$ de $\mu_1,\mu_2,\ldots,\mu_{n-1}$.}

On suppose, comme dans la première Partie, que les fonctions $\psi,\theta_1,\theta_2,\ldots,\theta_n$ sont algébroïdes et s’annulent avec les $\mu$.

Reprenons les équations
\begin{equation*}\tag{30}
\mathrm{T}_1=\mathrm{K}_1t^{\lambda_1},
\qquad
\mathrm{T}_2=\mathrm{K}_2t^{\lambda_2},
\qquad \ldots,
\qquad
\mathrm{T}_{n+1}=\mathrm{K}_{n+1}t^{\lambda_{n+1}},
\end{equation*}
\begin{equation*}\tag{31}
\left\{
\begin{aligned}
z&=f(\mathrm{K}_1t^{\lambda_1},\mathrm{K}_2t^{\lambda_2},\ldots,\mathrm{K}_{n+1}t^{\lambda_{n+1}}),\\
x_1&=f_1(\mathrm{K}_1t^{\lambda_1},\mathrm{K}_2t^{\lambda_2},\ldots,\mathrm{K}_{n+1}t^{\lambda_{n+1}}),\\
x_2&=f_2(\mathrm{K}_1t^{\lambda_1},\mathrm{K}_2t^{\lambda_2},\ldots,\mathrm{K}_{n+1}t^{\lambda_{n+1}}),\\
&\hspace{1em}\cdots\cdots\cdots\cdots\cdots\cdots\cdots,\\
x_n&=f_n(\mathrm{K}_1t^{\lambda_1},\mathrm{K}_2t^{\lambda_2},\ldots,\mathrm{K}_{n+1}t^{n+1})\Sic{h1111a}.
\end{aligned}
\right.
\end{equation*}
Il faut, pour trouver l’intégrale, remplacer dans les équations (30) $z$ par $\psi$, $x_1,x_2,\ldots,x_n$ par $\theta_1,\theta_2,\ldots,\theta_n$; et enfin $t$ par une nouvelle variable auxiliaire $\nu$
analogue aux $\mu$.

\Folio{CXII}%
$\mathrm{T}_1,\mathrm{T}_2,\ldots,\mathrm{T}_{n+1}$ deviennent alors algébroïdes par rapport aux $\mu$; de plus
\begin{equation*}\tag{32}
\left\{
\begin{aligned}
\mathrm{K}_1&=\nu^{-\lambda_1}\mathrm{T}_1(\mu_1,\mu_2,\ldots,\mu_{n-1}),\\
\mathrm{K}_2&=\nu^{-\lambda_2}\mathrm{T}_2(\mu_1,\mu_2,\ldots,\mu_{n-1}),\\
&\hspace{1em}\cdots\cdots\cdots\cdots\cdots\cdots\cdots,\\
\mathrm{K}_{n+1}&=\nu^{-\lambda_{n+1}}\mathrm{T}_{n+1}(\mu_1,\mu_2,\ldots,\mu_{n-1}).
\end{aligned}
\right.
\end{equation*}
Il faut ensuite remplacer dans les équations (31) les $\mathrm{K}$ par les valeurs (32); on y posera ensuite
\[
\frac{t}{\nu}=\mu_n.
\]
$z,x_1,x_2,\ldots,x_n$ s’expriment alors en fonctions algébroïdes de $\mu_1,\mu_2,\ldots,\mu_{n-1},\mu_n^{\lambda_1},\mu_n^{\lambda_2},\ldots,\mu_n^{\lambda_{n+1}}$ et s’annulent avec ces variables.

\begin{headc}
{\bfseries TROISIÈME SECTION.}\\[0.8em]
{\bfseries L’équation n’est pas linéaire.}
\end{headc}

Nous supposerons que, si l’équation proposée s’écrit
\[
\mathrm{F}=0,
\]
où $\mathrm{X}_1,\mathrm{X}_2,\ldots,\mathrm{X}_n,\mathrm{Z},\mathrm{P}_1,\mathrm{P}_2,\ldots,\mathrm{P}_n$ sont les dérivées du premier ordre de $\mathrm{F}$ par rapport à $x_1,x_2,\ldots,x_n,\allowbreak z,\allowbreak p_1,p_2,\ldots,p_n$, l’équation
\begin{equation*}\tag{33}
\left\{
\begin{aligned}
&(\mathrm{X}_1+p_1\mathrm{Z})\frac{d\varphi}{dp_1}+(\mathrm{X}_2+p_2\mathrm{Z})\frac{d\varphi}{dp_2}+\cdots+(\mathrm{X}_n+p_n\mathrm{Z})\frac{d\varphi}{dp_n}\\
&\quad-\mathrm{P}_1\frac{d\varphi}{dx_1}-\mathrm{P}_2\frac{d\varphi}{dx_2}-\cdots-\mathrm{P}_n\frac{d\varphi}{dx_n}-(\Sigma p_i\mathrm{P}_i+\mathrm{F})\frac{d\varphi}{dz}=\mathrm{S}\varphi
\end{aligned}
\right.
\end{equation*}
satisfait aux conditions posées à l’énoncé du théorème V.

Nous supposerons que l’intégrale que l’on cherche se réduise à $\psi(\mu_1,\mu_2,\ldots,\mu_{n-1})$ quand on y remplace $x_1,x_2,\ldots,x_n$ par $\theta_1,\theta_2,\ldots,\theta_n$, et que, dans le même cas, $p_1,p_2,\ldots,p_n$ se réduisent aussi à des fonctions connues $\omega_1,\omega_2,\ldots,\omega_n$ de $\mu_1,\mu_2,\ldots,\mu_{n-1}$.

On peut toujours supposer que, quand $\mu_1,\mu_2,\ldots,\mu_{n-1}$ s’annulent, $\omega_1,\omega_2,\ldots,\omega_n$ s’annulent aussi, car, s’ils se réduisaient à $\gamma_1,\gamma_2,\ldots,\gamma_n$, on poserait
\[
z=z'+\gamma_1x_1+\gamma_2x_2+\cdots+\gamma_nx_n,
\]
et l’on serait ramené au cas où les $\omega$ s’annulent.

Quand on fait
\[
z=x_1=x_2=\cdots=x_n=p_1=p_2=\cdots=p_n=0,
\]
\Folio{CXIII}%
on a
\[
\mathrm{X}_1+p_1\mathrm{Z}=\mathrm{X}_2+p_2\mathrm{Z}=\cdots=\mathrm{X}_n+p_n\mathrm{Z}=\mathrm{P}_1=\mathrm{P}_2=\cdots=\mathrm{P}_n=0.
\]

Mais quand l’équation (33) satisfait aux conditions posées à l’énoncé du théorème V, toutes ces quantités ne peuvent être nulles à la fois quand on donne à $z$, aux $x$ et aux $p$ des valeurs suffisamment voisines de zéro et annulant $\mathrm{F}$, c’est-à-dire que les équations
\[
\mathrm{F}=0,
\]
\[
\mathrm{X}_1+p_1\mathrm{Z}=\mathrm{X}_2+p_2\mathrm{Z}=\cdots=\mathrm{X}_n+p_n\mathrm{Z}=0,
\]
\[
\mathrm{P}_1=\mathrm{P}_2=\cdots=\mathrm{P}_n=0
\]
sont distinctes, car, si elles ne l’étaient pas, le déterminant fonctionnel des premiers membres de ces équations par rapport à $z,x_1,x_2,\ldots,x_n,p_1,p_2,\ldots,p_n$ serait nul.

Or l’équation qui correspond à l’équation (16) est formée en égalant à zéro un déterminant qui ne diffère de ce que deviendrait ce déterminant fonctionnel quand on y annulerait $z$, les $x$ et les $p$, que parce que certains termes seraient diminués de l’inconnue $\mathrm{S}$.

Donc, si le déterminant fonctionnel était nul, cette équation admettrait une racine nulle. Donc elle ne satisferait pas aux conditions posées à l’énoncé du théorème V.

\begin{headc}
{\bfseries PROBLÈME II.}
\end{headc}

Les équations
\[
\frac{dx_1}{\mathrm{P}_1}=\frac{dx_2}{\mathrm{P}_2}=\cdots=\frac{dx_n}{\mathrm{P}_n}
=\frac{dz}{\Sigma p_i\mathrm{P}_i+\mathrm{F}}
=\frac{-dp_1}{\mathrm{X}_1+p_1\mathrm{Z}}=\cdots=\frac{-dp_n}{\mathrm{X}_n+p_n\mathrm{Z}}
\]
admettent, d’après ce qu’on a vu dans la deuxième section, des intégrales de la forme
\begin{equation*}\tag{34}
\mathrm{T}_1=\mathrm{K}_1t^{\lambda_1},\qquad \mathrm{T}_2=\mathrm{K}_2t^{\lambda_2},\qquad \ldots,\qquad \mathrm{T}_{2n+1}=\mathrm{K}_{2n+1}t^{\lambda_{2n+1}},
\end{equation*}
où les $\mathrm{K}$ sont des constantes arbitraires, $t$ une variable auxiliaire, les $\lambda$ des constantes données, les $\mathrm{T}$ des fonctions holomorphes de $z$, des $x$ et des $p$ s’annulant avec ces variables.

Ces intégrales peuvent se mettre sous la forme
\begin{equation*}\tag{35}
\left\{
\begin{aligned}
z&=f,& x_1&=f_1,& \ldots,& x_n=f_n,\\
p_1&=f_{n+1},& p_2&=f_{n+2},& \ldots,& p_n=f_{2n},
\end{aligned}
\right.
\end{equation*}
où les $f$ sont des fonctions holomorphes de $\mathrm{K}_1t^{\lambda_1},\mathrm{K}_2t^{\lambda_2},\ldots,\mathrm{K}_{2n+1}t^{\lambda_{2n+1}}$ s’annulant avec ces variables.

\Folio{CXIV}%
\begin{headc}
{\bfseries PROBLÈME III.}
\end{headc}

\emph{Soit à trouver une intégrale de}
\[
\mathrm{F}=0
\]
\emph{qui se réduise à}
\[
\beta(\mu_1,\mu_2,\ldots,\mu_{n-1})
\]
\emph{quand on y fait}
\[
\begin{aligned}
x_1&=\theta_1(\mu_0\Sic{h1114a},\mu_2,\ldots,\mu_{n-1}),\\
x_2&=\theta_2(\mu_1,\mu_2,\ldots,\mu_{n-1}),\\
&\hspace{1em}\cdots\cdots\cdots\cdots\cdots\cdots,\\
x_n&=\theta_n(\mu_1,\mu_2,\ldots,\mu_{n-1}),
\end{aligned}
\]
\emph{$\beta$ et les $\theta$ étant des fonctions holomorphes des $\mu$ s’annulant avec ces variables.}

Quand on fait
\[
x_1=\theta_1,\qquad x_2=\theta_2,\qquad \ldots,\qquad x_n=\theta_n,
\]
les $p$ se trouvent assujettis à se réduire à certaines fonctions des $\mu$: $\omega_1,\omega_2,\ldots,\omega_n$.

Ces fonctions sont déterminées par les équations
\begin{equation*}\tag{37}
\left\{
\begin{aligned}
\mathrm{F}(\beta,\theta_1,\theta_2,\ldots,\theta_n,\omega_1,\omega_2,\ldots,\omega_n)&=0,\\
\frac{d\beta}{d\mu_1}&=\omega_1\frac{d\theta_1}{d\mu_1}+\omega_2\frac{d\theta_2}{d\mu_1}+\cdots+\omega_n\frac{d\theta_n}{d\mu_1},\\
\frac{d\beta}{d\mu_2}&=\omega_1\frac{d\theta_1}{d\mu_2}+\omega_2\frac{d\theta_2}{d\mu_2}+\cdots+\omega_n\frac{d\theta_n}{d\mu_2},\\
&\hspace{1em}\cdots\cdots\cdots\cdots\cdots\cdots\cdots,\\
\frac{d\beta}{d\mu_{n-1}}&=\omega_1\frac{d\theta_1}{d\mu_{n-1}}+\omega_2\frac{d\theta_2}{d\mu_{n-1}}+\cdots+\omega_n\frac{d\theta_n}{d\mu_{n-1}}.
\end{aligned}
\right.
\end{equation*}

\begin{headc}
{\scshape Premier cas.}
\end{headc}

Les équations (37) donnent les $\omega$ en fonctions algébroïdes des $\mu$.
Ce cas ne présente pas de difficulté spéciale, et l’on verra plus loin comment on le traite.

\begin{headc}
{\scshape Deuxième cas.}
\end{headc}

Les équations (37) ne donnent pas les $\omega$ en fonctions algébroïdes des $\mu$.
Les deux membres de chacune des équations (37) sont holomorphes par rapport aux $\mu$ et aux $\omega$. Donc, en vertu du lemme VI (I\textsuperscript{re} Partie), on peut en tirer les $\omega$ et les $\mu$ en fonctions algébroïdes par rapport à $n-1$ nouvelles
\Folio{CXV}%
variables
\[
\nu_1,\qquad \nu_2,\qquad \ldots,\qquad \nu_{n-1}
\]
et s’annulant avec ces variables.

Donc $\beta$, les $\theta$ et les $\omega$ seront algébroïdes par rapport aux $\nu$ et s’annuleront avec eux. On est donc ramené au premier cas.

\Stmt
\emph{Exemple.} --- Un exemple fera mieux comprendre ce qui précède. Soit l’équation
\[
p_3^2=p_1^2+p_2^2.
\]
Soit à trouver une intégrale de cette équation se réduisant à
\[
\mu_1^3+\mu_2^3
\]
quand
\[
\begin{aligned}
x_3&=0,\\
x_2&=\mu_2^2,\\
x_1&=\mu_1^2+\mu_2\mu_1.
\end{aligned}
\]
Les équations (37) s’écrivent
\[
\begin{aligned}
\omega_3^2&=\omega_1^2+\omega_2^2,\\
3\mu_1^2&=\omega_1(2\mu_1+\mu_2),\\
3\mu_2^2&=2\omega_2\mu_2+\omega_1\mu_1.
\end{aligned}
\]
On ne peut tirer de ces équations les $\omega$ en fonctions algébroïdes des $\mu$.
Mais posons
\[
\omega_1=\nu_1,\qquad \omega_2=\nu_2;
\]
il viendra
\[
\begin{aligned}
\omega_3^2&=\nu_1^2+\nu_2^2,\\
3\mu_1^2&=\nu_1(2\mu_1+\mu_2),\\
3\mu_2^2&=2\nu_2\mu_2+\nu_1\mu_1,
\end{aligned}
\]
d’où
\[
\begin{aligned}
3(3\mu_1^2-2\nu_1\mu_1)^2&=2\nu_1\nu_2(3\mu_1^2-2\nu_1\mu_1)+\nu_1^3\mu_1,\\
3(3\mu_2^2-2\nu_2\mu_2)^2&=\nu_1^2(6\mu_2^2-4\nu_2\mu_2+\nu_1\mu_2),
\end{aligned}
\]
équations qui définissent $\mu_1$ et $\mu_2$ en fonctions algébroïdes des $\nu$. De même, $\mu_2^2$, $\mu_1^2+\mu_2\mu_1$, $\mu_1^3+\mu_2^3$ s’exprimeraient en fonctions algébroïdes des $\nu$.

\begin{headc}
{\scshape Cas général.}
\end{headc}

Dans tous les cas on peut donc supposer :

1\textsuperscript{o} Que les $\theta$, $\beta$ et les $\omega$ sont algébroïdes par rapport aux $\mu$;

2\textsuperscript{o} Qu’ils s’annulent avec ces variables.

\Folio{CXVI}%
On
peut toujours supposer que les équations de la forme
\[
\theta_i^m+\mathrm{A}_{m-1}\theta_i^{m-1}+\cdots+\mathrm{A}_1\theta_i+\mathrm{A}_0=0,
\]
qui définissent les $\theta$ par exemple, de même que celles qui définissent $\beta$ et les $\omega$, sont irréductibles, c’est-à-dire ne sont pas un produit de deux équations de même forme.

On remarquera que, pour un même système de valeurs des $\mu$, $\beta$, les $\theta$ et les $\omega$ sont susceptibles de plusieurs valeurs.

Soit
\[
\mu_{1,0},\qquad \mu_{2,0},\qquad \ldots,\qquad \mu_{n-1,0}
\]
un système fixe de valeurs des $\mu$.

Soit
\[
\beta_0,\quad \theta_{1,0},\quad \theta_{2,0},\quad \ldots,\quad \theta_{n,0},\quad
\omega_{1,0},\quad \omega_{2,0},\quad \ldots,\quad \omega_{n,0}
\]
un système fixe de valeurs de $\beta$, des $\theta$ et des $\omega$, tel qu’en substituant dans les équations (37), à la place de
\[
\mu_1,\ \mu_2,\ \ldots,\ \mu_{n-1},\ \beta,\ \theta_1,\ \theta_2,\ \ldots,\ \theta_n,\ \omega_1,\ \omega_2,\ \ldots,\ \omega_n,
\]
\[
\mu_{1,0},\ \mu_{2,0},\ \ldots,\ \mu_{n-1,0},\ \beta_0,\ \theta_{1,0},\ \theta_{2,0},\ \ldots,\ \theta_{n,0},\ \omega_{1,0},\ \omega_{2,0},\ \ldots,\ \omega_{n,0},
\]
ces équations se trouvent satisfaites.

Supposons maintenant que l’on fasse varier les $\mu$ d’une manière quelconque en partant du système fixe de valeurs
\[
\mu_{1,0},\qquad \mu_{2,0},\qquad \ldots,\qquad \mu_{n-1,0}
\]
pour aboutir au système quelconque de valeurs
\[
\mu_{1,1},\qquad \mu_{2,1},\qquad \ldots,\qquad \mu_{n-1,1}.
\]
Supposons que $\beta$, les $\theta$ et les $\omega$ varient d’une manière continue en même temps que les $\mu$, en partant du système initial de valeurs
\[
\beta_0,\quad \theta_{1,0},\quad \theta_{2,0},\quad \ldots,\quad \theta_{n,0},\quad
\omega_{1,0},\quad \omega_{2,0},\quad \ldots,\quad \omega_{n,0},
\]
et qu’ils deviennent égaux respectivement à
\begin{equation*}\tag{37\,\textit{bis}}
\beta_1,\quad \theta_{1,1},\quad \theta_{2,1},\quad \ldots,\quad \theta_{n,1},\quad
\omega_{1,1},\quad \omega_{2,1},\quad \ldots,\quad \omega_{n,1},
\end{equation*}
quand les $\mu$ deviennent égaux respectivement à
\[
\mu_{1,1},\qquad \mu_{2,1},\qquad \ldots,\qquad \mu_{n-1,1}.
\]
Nous appellerons les valeurs (37\,\textit{bis}) valeurs correspondantes de $p$\Sic{h1116a}, des $\theta$ et des $\omega$.

\Folio{CXVII}%
Pour résoudre le problème III, il faut d’abord remplacer dans les $\mathrm{T}$
\[
z,\quad x_1,\quad x_2,\quad \ldots,\quad x_n,\quad p_1,\quad p_2,\quad \ldots,\quad p_n
\]
par
\[
\beta,\quad \theta_1,\quad \theta_2,\quad \ldots,\quad \theta_n,\quad \omega_1,\quad \omega_2,\quad \ldots,\quad \omega_n;
\]
il viendra
\[
\mathrm{T}_1=\psi_1,\qquad \mathrm{T}_2=\psi_2,\qquad \ldots,\qquad \mathrm{T}_{2n+1}=\psi_{2n+1},
\]
les $\psi$ étant algébroïdes par rapport aux $\mu$. Si l’on n’a substitué à $z$, aux $x$ et aux $p$, dans les $\mathrm{T}$, que des valeurs correspondantes de $\beta$, des $\theta$ et des $\omega$, les équations qui définissent les $\psi$ sont irréductibles.

On appellera système de valeurs correspondantes des $\psi$ un système de valeurs de ces fonctions obtenu en substituant dans les $\mathrm{T}$ un même système de valeurs correspondantes de $\beta$, des $\theta$ et des $\omega$.

Il faut ensuite, comme on l’a vu dans la Section précédente, remplacer dans les équations (35) les $\mathrm{T}$\Sic{h1117a} par les $\psi$ et $t$ par $\mu_n$.

$z$, les $x$ et les $p$ s’expriment alors par des fonctions algébroïdes en
\[
\mu_1,\mu_2,\ldots,\mu_{n-1},\mu_n^{\lambda_1},\mu_n^{\lambda_2},\ldots,\mu_n^{\lambda_{2n+1}}.
\]

Si l’on a eu soin de ne donner, dans cette substitution, aux $\psi$ que des valeurs correspondantes, les équations qui définissent $z$, les $x$ et les $p$ sont irréductibles. On dira encore que des valeurs de $z$, des $x$ et des $p$ sont correspondantes quand on les aura obtenues par la substitution dans les équations (35) d’un même système de valeurs correspondantes des $\psi$. Les expressions de $z$, des $x$ et des $p$ que l’on vient d’obtenir donnent-elles l’expression implicite de l’intégrale cherchée?

Pour que cela soit, il faut et il suffit que l’on ait identiquement
\[
\frac{dz}{dx_1}=p_1,\qquad \frac{dz}{dx_2}=p_2,\qquad \ldots,\qquad \frac{dz}{dx_n}=p_n.
\]

1\textsuperscript{o} Je dis que ces conditions sont remplies, pourvu que les $\mu$ ne prennent pas certains systèmes particuliers de valeurs.

En effet, $\omega_1,\omega_2,\ldots,\omega_n,\beta,\theta_1,\theta_2,\ldots,\theta_n$ ne sont pas tous identiquement nuls. Il en résulte que, pourvu qu’on ne donne pas à $\mu_1,\mu_2,\ldots,\mu_{n-1}$ des valeurs qui satisfassent \emph{au moins à une} relation donnée
\[
\gamma(\mu_1,\mu_2,\ldots,\mu_{n-1})=0,
\]
on n’aura pas à la fois
\[
\beta=\omega_1=\omega_2=\cdots=\omega_n=\theta_1=\theta_2=\cdots=\theta_n=0.
\]
On pourra toujours choisir les $\mu$ d’une infinité de manières, de telle façon que
\Folio{CXVIII}%
les modules de $\beta$, des $\omega$, des $\theta$ soient aussi petits que l’on veut et que les $\mu$ ne satisfassent pas à
\[
\gamma=0.
\]
Dans ce cas, comme on l’a vu au commencement de cette Section, les fonctions
\[
\mathrm{F},\quad \mathrm{P}_1,\quad \mathrm{P}_2,\quad \ldots,\quad \mathrm{P}_n,
\]
\[
\mathrm{X}_1+p_1\mathrm{Z},\quad \mathrm{X}_2+p_2\mathrm{Z},\quad \ldots,\quad \mathrm{X}_n+p_n\mathrm{Z}
\]
ne s’annuleront pas à la fois quand on y remplacera $z$, les $p$ et les $x$ par $\beta$, les $\omega$ et les $\theta$. Mais alors les fonctions $\mathrm{J}$ sont identiquement nulles, comme on l’a vu dans les \emph{Généralités} (I\textsuperscript{re} Partie); les équations qui donnent $z,x_1,x_2,\ldots,x_n,p_1,p_2,\ldots,p_n$ en fonction des $\mu$ sont bien l’expression implicite de l’intégrale, et, par conséquent,
\[
\frac{dz}{dx_1}=p_1,\qquad \frac{dz}{dx_2}=p_2,\qquad \ldots,\qquad \frac{dz}{dx_n}=p_n.
\]

Supposons maintenant que l’on donne à
\[
\mu_1,\qquad \mu_2,\qquad \ldots,\qquad \mu_{n-1}
\]
des valeurs qui annulent à la fois
\[
\omega_1,\qquad \omega_2,\qquad \ldots,\qquad \omega_n,\qquad \beta,\qquad \theta_1,\qquad \theta_2,\qquad \ldots,\qquad \theta_n,
\]
et voyons si les expressions que nous avons trouvées représentent encore réellement l’intégrale cherchée.

\Stmt
\emph{Interprétation géométrique.} --- Supposons que l’on n’ait que deux variables indépendantes $x_1$ et $x_2$, et que, par conséquent, l’intégrale soit susceptible de représenter une surface $\mathrm{S}$.

Il s’agit de déterminer la surface $\mathrm{S}$ de telle façon qu’elle passe par une courbe donnée $\mathrm{C}$, passant elle-même par l’origine, et qu’en chacun de ses points son plan tangent $\mathrm{P}$ soit tangent à un cône donné. Nous avons trouvé une expression de la surface $\mathrm{S}$ en égalant $z,x_1,x_2$ à certaines fonctions de deux variables auxiliaires $\mu_1$ et $\mu_2$.

Si, donnant à $\mu_1$ une valeur constante qui n’annule pas
\[
\omega_1,\qquad \omega_2,\qquad \beta,\qquad \theta_1,\qquad \theta_2,
\]
on continue à considérer $\mu_2$ comme une variable, ces expressions de $z,x_1,x_2$ en fonction de $\mu_1$ et $\mu_2$ définiront une courbe $\mathrm{K}_m$ passant par le point
\[
[z=\beta(\mu_1),\ x_1=\theta_1(\mu_1),\ x_2=\theta_2(\mu_1)],
\]
\Folio{CXIX}%
qui est sur la courbe $\mathrm{C}$ et que nous appellerons $m$, et passant aussi par l’origine.

Nous avons vu que, si la surface $\mathrm{S}$ cherchée existe, la courbe $\mathrm{K}_m$ en fait partie, et qu’effectivement, tout le long de cette courbe $\mathrm{C}$, la surface engendrée par les courbes $\mathrm{K}_m$ satisfait aux conditions de la définition de la surface $\mathrm{S}$.

Supposons maintenant que $\mu_1$ tende vers une valeur qui annule à la fois les $\omega$, $\beta$ et les $\theta$, par exemple vers zéro, c’est-à-dire que le point $m$ se déplace sur la courbe $\mathrm{C}$ en se rapprochant indéfiniment de l’origine.

Dans ce cas, ou bien $\mu_2$ restera fini, et alors $z,x_1$ et $x_2$ tendront vers zéro, ou bien $\mu_2$ augmentera indéfiniment et $z,x_1,x_2$ tendront vers des limites finies, c’est-à-dire que, quand le point $m$ tendra vers l’origine, la courbe $\mathrm{K}_m$ se rapprochera indéfiniment d’une certaine courbe limite $\mathrm{K}_0$.

Il s’agit de faire voir :

1\textsuperscript{o} Qu’à l’origine, c’est-à-dire quand
\[
\mu_1=0,
\qquad
\mu_2\gtrless\infty
\]
ou quand
\[
\mu_1\gtrless0,
\qquad
\mu_2=0,
\]
la surface engendrée par les courbes $\mathrm{K}_m$ et par la courbe $\mathrm{K}_0$ satisfait aux conditions de la définition de la surface $\mathrm{S}$;

2\textsuperscript{o} Que le long de la courbe $\mathrm{K}_0$, c’est-à-dire quand
\[
\mu_1=0,
\qquad
\mu_2=\infty,
\]
cette surface satisfait encore à ces conditions.

\Stmt
\emph{Hypothèse I.} --- Supposons donc d’abord que les équations
\[
\theta_1=\theta_2=\cdots=\theta_{n-1}=0
\]
soient distinctes, ce qui est le cas le plus général. Alors, pour que l’on ait
\[
\beta=\omega_1=\omega_2=\cdots=\omega_n=\theta_1=\theta_2=\cdots=\theta_n=0,
\]
et par conséquent
\[
0=\mathrm{F}=\mathrm{P}_1=\mathrm{P}_2=\cdots=\mathrm{P}_n=\mathrm{X}_1+p_1\mathrm{Z}=\mathrm{X}_2+p_2\mathrm{Z}=\cdots=\mathrm{X}_n+p_n\mathrm{Z},
\]
il faudra que l’on ait
\begin{equation*}\tag{$\alpha$}
\mu_1=\mu_2=\mu_3=\cdots=\mu_{n-1}=0.
\end{equation*}
Donc, toutes les fois que ces conditions ($\alpha$) ne seront pas remplies, on aura,
\Folio{CXX}%
si $\mu_n\gtrless=0$\Sic{h1120a},
\[
\frac{dz}{dx_1}=p_1,
\qquad
\frac{dz}{dx_2}=p_2,
\qquad
\ldots,
\qquad
\frac{dz}{dx_n}=p_n.
\]

\Stmt
\emph{Hypothèse II.} --- On peut toujours supposer que les parties réelles des quantités $\lambda_1,\lambda_2,\ldots,\lambda_{2n+1}$ sont positives, car on a supposé que, si $\alpha_i$ et $\beta_i$ sont les parties réelle et imaginaire de $\lambda_i$, les points dont les coordonnées sont $\alpha_i$ et $\beta_i$ sont d’un même côté d’une certaine droite passant par l’origine, c’est-à-dire que l’on a, quel que soit $i$,
\[
\mathrm{A}\alpha_i+\mathrm{B}\beta_i>0,
\]
$\mathrm{A}$ et $\mathrm{B}$ étant deux constantes réelles indépendantes de $i$.

Si les parties réelles des $\lambda_i$ n’étaient pas positives, on multiplierait l’équation $\mathrm{F}=0$ par $\mathrm{A}-i\mathrm{B}$.

$\lambda_1,\lambda_2,\ldots,\lambda_{2n+1}$ deviendraient alors
\[
(\mathrm{A}-i\mathrm{B})\lambda_1,
\qquad
(\mathrm{A}-i\mathrm{B})\lambda_2,
\qquad
\ldots,
\qquad
(\mathrm{A}-i\mathrm{B})\lambda_{2n+1},
\]
dont les parties réelles sont
\[
\mathrm{A}\alpha_1+\mathrm{B}\beta_1,
\qquad
\mathrm{A}\alpha_2+\mathrm{B}\beta_1\Sic{h1120b},
\qquad
\ldots,
\qquad
\mathrm{A}\alpha_{2n+1}+\mathrm{B}\beta_{2n+1},
\]
et sont par conséquent positives.

\begin{headc}
{\scshape Cas à examiner.}
\end{headc}

Le cas où l’on n’a pas
\[
\mu_1=\mu_2=\cdots=\mu_{n-1}=0
\]
ou bien
\[
\mu_n=0
\]
ayant été examiné, il nous reste trois cas à considérer :
\[
\begin{array}{rl}
1^\circ& \mu_1=\mu_2=\cdots=\mu_{n-1}=0,\quad \mu_n=\infty;\\[0.3em]
2^\circ& \mu_n=0;\ \text{mais on n’a pas à la fois}\quad \mu_1=\mu_2=\cdots=\mu_{n-1}=0;\\[0.3em]
3^\circ& \mu_n\ \text{est fini et de plus}\quad \mu_1=\mu_2=\cdots=\mu_{n-1}=0.
\end{array}
\]

\begin{headc}
{\scshape Premier cas.}
\end{headc}

Rappelons de quelle manière on a obtenu l’expression implicite de l’intégrale.

\Folio{CXXI}%
Dans les $\mathrm{T}$, on a remplacé $z$, les $x$ et les $p$ par $\beta$, les $\theta$ et les $\omega$, et les $\mathrm{T}$ sont devenus égaux à des fonctions $\psi$ des $\mu$, définies par des équations de la forme
\[
\psi_i^{m}+\mathrm{A}_{m-1}^{(i)}\psi_i^{m-1}+\cdots+\mathrm{A}_1^{(i)}\psi_i+\mathrm{A}_0^{(i)}=0,
\]
où les $\mathrm{A}$ sont des fonctions holomorphes des $\mu$ s’annulant avec ces variables.

On a ensuite, dans les équations
\[
\mathrm{T}_i=\mathrm{K}_it^{\lambda_i},
\]
remplacé les $\mathrm{K}_i$ par $\psi_i$ et $t$ par $\mu_n$, et les $\mathrm{T}$ se sont trouvés définis par les équations
\begin{equation*}\tag{38}
\mathrm{T}_i^{m}+\mathrm{A}_{m-1}^{(i)}\mu_n^{\lambda_i}\mathrm{T}_i^{m-1}+\cdots+\mathrm{A}_1^{(i)}\mu_n^{(m-1)\lambda_i}\mathrm{T}_i+\mathrm{A}_0^{(i)}\mu_n^{m\lambda_i}=0.
\end{equation*}
Il est clair que, si l’on annule $\mu_n$ ou si l’on annule les $n-1$ premiers $\mu$ sans rendre $\mu_n$ infini, on annule les $\mathrm{T}$, et par conséquent $z$, les $x$ et les $p$.

Nous allons d’abord supposer que $\mu_n$ tende vers l’infini en même temps que les autres $\mu$ tendent vers zéro.

Les équations (38) nous donnent une expression implicite de l’intégrale.
Dans les équations, les $\mathrm{A}$ sont des séries ordonnées suivant les puissances croissantes des $\mu$, de sorte qu’on peut poser
\[
\mathrm{A}=\Sigma\chi,
\]
où
\[
\chi=\mathrm{K}_1\mu_1^{\beta_1}\mu_2^{\beta_2}\cdots\mu_{n-1}^{\beta_{n-1}},
\]
où $\mathrm{K}_1$ est une constante, $\beta_1,\beta_2,\ldots,\beta_{n-1}$ des nombres entiers.

L’équation (38) pourra alors s’écrire
\[
\Sigma\chi\,\mathrm{T}_i^{m-\mathrm{K}}\mu_n^{\mathrm{K}\lambda_i}=0.
\]

Supposons que l’on fasse le changement de variables
\begin{equation*}\tag{39}
\mu_1=\nu^{\alpha_1},\qquad
\mu_2=\nu^{\alpha_2}\xi_2,
\qquad
\mu_3=\nu^{\alpha_3}\xi_3,
\qquad \ldots,\qquad
\mu_{n-1}=\nu^{\alpha_{n-1}}\xi_{n-1},
\qquad
\mu_n=\nu^{-1}\xi_n,
\end{equation*}
où $\alpha_1,\alpha_2,\ldots,\alpha_{n-1}$ sont des constantes dont les parties réelles sont positives et que l’on déterminera plus loin. L’équation (38) s’écrira alors
\[
\Sigma\Xi\xi_n^{\mathrm{K}\lambda_i}\nu^{\mathrm{K}\delta}\mathrm{T}_i^{m-\mathrm{K}}=0,
\]
où
\[
\Xi=\mathrm{K}_1\xi_2^{\beta_2}\xi_3^{\beta_3}\cdots\xi_{n-1}^{\beta_{n-1}}
\]
et
\[
\delta=\frac{\beta_1}{\mathrm{K}}\alpha_1+\frac{\beta_2}{\mathrm{K}}\alpha_2+\cdots+\frac{\beta_{n-1}}{\mathrm{K}}\alpha_{n-1}-\lambda_i.
\]
\Folio{CXXII}%
Remarquons que, dans cette expression,
\[
\frac{\beta_1}{\mathrm{K}},\quad \frac{\beta_2}{\mathrm{K}},\quad \ldots,\quad \frac{\beta_{n-1}}{\mathrm{K}}
\]
sont réels positifs, tandis que $\alpha_1,\alpha_2,\ldots,\alpha_{n-1},\lambda_i$ sont imaginaires.

On peut toujours choisir les quantités $\alpha_1,\alpha_2,\ldots,\alpha_{n-1}$ de telle façon qu’un ou plusieurs des $\delta$ soient nuls pendant que les autres ont leur partie réelle positive.

En effet, posons
\[
\begin{aligned}
\alpha_1&=h_1\alpha+ik_1,& \alpha_2&=h_2\alpha+ik_2,& \ldots,& \alpha_{n-1}=h_{n-1}\alpha+ik_{n-1},\\
\lambda_1&=\eta_1+i\zeta_1,& \lambda_2&=\eta_2+i\zeta_2,& \ldots,& \lambda_{2n+1}=\eta_{2n+1}+i\zeta_{2n+1}.
\end{aligned}
\]
Dans ces expressions, $h_1,h_2,\ldots,h_{n-1}$ sont des quantités positives et d’ailleurs quelconques, choisies arbitrairement; $\alpha$ et les $k$ sont les inconnues qu’il s’agit de déterminer; les $\eta$ et les $\zeta$ sont les parties réelles et imaginaires des $\lambda$.

Dans chacune des équations (38) et dans chacun des coefficients $\mathrm{A}$ qui y entrent, prenons chacun des termes $\chi$ et considérons le $\delta$ correspondant
\[
\delta=\frac{\beta_1}{\mathrm{K}}\alpha_1+\frac{\beta_2}{\mathrm{K}}\alpha_2+\cdots+\frac{\beta_{n-1}}{\mathrm{K}}\alpha_{n-1}-\lambda_i,
\]
dont la partie réelle est
\[
\alpha\left(\frac{\beta_1}{\mathrm{K}}h_1+\frac{\beta_2}{\mathrm{K}}h_2+\cdots+\frac{\beta_{n-1}}{\mathrm{K}}h_{n-1}\right)-\eta_i.
\]
Considérons les diverses quantités
\begin{equation*}\tag{40}
\frac{\mathrm{K}\eta_i}{\beta_1h_1+\beta_2h_2+\cdots+\beta_{n-1}h_{n-1}};
\end{equation*}
comme
\[
\mathrm{K}\leqq m;
\]
ces quantités ne peuvent devenir plus grandes que
\[
\frac{m_1\eta}{h},
\]
$h$ étant le plus petit des nombres $h_1,h_2,\ldots,h_{n-1}$; $\eta$ étant le plus grand des nombres $\eta_1,\eta_2,\ldots,\eta_{2n+1}$; $m_1$ étant le plus grand des nombres $m$ correspondant à chacune des équations (38).

Il y aura donc une ou plusieurs des quantités (40) qui seront plus grandes que toutes les autres.

\Folio{CXXIII}%
\begin{headc}
{\scshape Premier cas.}
\end{headc}

En général, il n’y en a qu’une. Soient
\[
\beta_{1,0},\qquad \beta_{2,0},\qquad \ldots,\qquad \beta_{n-1,0},\qquad \mathrm{K}_0,\qquad \eta_0
\]
les valeurs correspondantes de
\[
\beta_1,\qquad \beta_2,\qquad \ldots,\qquad \beta_n\Sic{h1123a},\qquad \mathrm{K},\qquad \eta_i;
\]
on posera
\[
\alpha=\frac{\mathrm{K}_0\eta_0}{\beta_{1,0}h_1+\beta_{2,0}h_2+\cdots+\beta_{n-1,0}h_{n-1}}.
\]
La partie réelle du $\delta$ correspondant sera
\[
\frac1{\mathrm{K}}\Sic{h1123b}(\beta_{1,0}h_1+\beta_{2,0}h_2+\cdots+\beta_{n-1,0}h_{n-1})\alpha-\eta_0=0;
\]
la partie réelle des autres $\delta$ sera
\begin{equation*}\tag{41}
\frac1{\mathrm{K}}(\beta_1h_1+\beta_2h_2+\cdots+\beta_{n-1}h_{n-1})\alpha-\eta_i,
\end{equation*}
et elle sera positive, puisque
\[
\alpha=\frac{\mathrm{K}_0\eta_0}{\beta_{1,0}h_1+\beta_{2,0}h_2+\cdots+\beta_{n-1,0}h_{n-1}}
>
\frac{\mathrm{K}\eta_i}{\beta_1h_1+\beta_2h_2+\cdots+\beta_{n-1}h_{n-1}}.
\]
Quant aux quantités $k_1,k_2,\ldots,k_{n-1}$, on les assujettira à la condition
\[
\frac1{\mathrm{K}}\Sic{h1123b}(\beta_{1,0}k_1+\beta_{2,0}k_2+\cdots+\beta_{n-1,0}k_{n-1})-\zeta_0=0,
\]
$\zeta_0$ étant la partie imaginaire du $\lambda$ dont $\eta_0$ est la partie réelle.

Alors tous les $\delta$ ont leur partie réelle positive, excepté celui qui correspond à
\[
\beta_{1,0},\beta_{2,0},\ldots,\beta_{n-1,0},\eta_0+i\zeta_0,
\]
et qui est nul.

Si donc on fait la substitution (39) dans les équations (38), ces équations prennent la forme
\begin{equation*}\tag{38\,\textit{bis}}
0=\mathrm{T}_i^m+\xi_n^{\lambda_i}\mathrm{T}_i^{m-1}\mathrm{A}_{m-1}^{\prime(i)}+\cdots+\mathrm{T}_i\mathrm{A}^{\prime(i)}\Sic{h1123c}\xi_n^{(m-1)\lambda_i}+\mathrm{A}_0^{\prime(i)}\xi_n^{m\lambda_i},
\end{equation*}
où les $\mathrm{A}'$ sont holomorphes par rapport à $\xi_2,\xi_3,\ldots,\xi_{n-1}$ et à diverses puissances de $\nu$, dont les exposants ont leurs parties réelles positives.

De plus, dans l’une au moins des équations (38\,\textit{bis}), l’un au moins des $\mathrm{A}'$ ne s’annule pas avec $\nu$, quels que soient les $\xi$.

\Folio{CXXIV}%
\begin{headc}
{\scshape Deuxième cas.}
\end{headc}

Plusieurs des quantités (40) sont égales entre elles et plus grandes que toutes les autres.

Si le nombre de ces quantités n’est pas supérieur à $n-1$, il n’y aura pas de difficulté; mais, quel qu’il soit d’ailleurs, on pourra tourner la difficulté, comme on va le voir.

Égalons encore $\alpha$ à ce nombre positif, qui est égal à plusieurs des quantités (40) et plus grand que toutes les autres. L’expression (41) sera encore nulle pour les $\delta$ qui correspondent à une quantité (40) égale à $\alpha$, positive pour tous les autres. On posera encore
\begin{equation*}\tag{42}
\frac1{\mathrm{K}}(\beta_1k_1+\beta_2k_2+\cdots+\beta_{n-1}k_{n-1})-\zeta_i=0,
\end{equation*}
où l’on donnera aux $\beta$ et à $\zeta_i$ les valeurs qui correspondent aux $\delta$ dont on vient d’annuler la partie réelle.

Si le nombre des équations (42) est
\[
<n-1\qquad \text{ou}\qquad =n-1,
\]
on pourra choisir les $k$ de façon à satisfaire à ces équations, et, comme dans le cas précédent, les équations (38) seront ramenées à la forme (38\,\textit{bis}).

Si le nombre des équations (42) est
\[
>n-1,
\]
on ne pourra plus choisir les $k$ de cette manière, mais on pourra le faire de telle sorte que tous les $\delta$ aient leurs parties imaginaires positives, excepté un nombre fini d’entre eux, que tous ceux dont la partie réelle est déjà nulle aient leur partie imaginaire positive, excepté un ou plusieurs dont la partie imaginaire devra être nulle.

En effet, soit par exemple
\[
k_1=k_2=\cdots=k_{n-1}.
\]
La partie imaginaire d’un $\delta$ s’écrit
\begin{equation*}\tag{42\,\textit{bis}}
\frac1{\mathrm{K}} k_1\Sigma\beta-\zeta_i.
\end{equation*}
Considérons d’abord ceux des $\delta$ dont la partie réelle est déjà nulle; pour l’un au moins d’entre eux, $\zeta_i$ est positif, sans quoi on changerait $\sqrt{-1}$ en $-\sqrt{-1}$;

\Folio{CXXV}%
donc, pour $k_1=0$, toutes les expressions (42\,\textit{bis}) ne sont pas positives : pour $k_1$ positif et très grand, elles le sont toutes. On pourra donc choisir $k_1$ positif de telle sorte qu’il annule une ou plusieurs des expressions (42\,\textit{bis}) en laissant les autres positives.

Considérons maintenant ceux des $\delta$ dont la partie réelle est positive; il n’y en aura qu’un nombre fini pour lesquels
\[
\Sigma\beta<\frac{\text{le plus grand des }\zeta_i\times \text{le plus grand des }\mathrm{K}}{k_1}
\]
et, par conséquent, dont la partie imaginaire peut être nulle ou négative. Tous les autres $\delta$ auront leur partie imaginaire positive.

Posons maintenant
\[
\nu=\nu_1^{1-ib}.
\]
Dans ce cas, les équations (38) s’écrivent
\[
\Sigma\Xi\xi_n^{\mathrm{K}\lambda_i}\nu_1^{\mathrm{K}\delta_1}\mathrm{T}_i^{m-\mathrm{K}}=0,
\]
où
\[
\delta_1=(1-ib)\delta;
\]
si $\delta=\varepsilon+i\varepsilon_1$,
\[
\delta_1=(\varepsilon+b\varepsilon_1)+i(\varepsilon_1-b\varepsilon).
\]

1\textsuperscript{o} Pour un nombre fini des quantités $\delta$,
\[
\varepsilon=\varepsilon_1=0;
\]
alors
\[
\varepsilon+b\varepsilon_1=0,
\qquad
\varepsilon_1-b\varepsilon=0,
\qquad
\delta_1=0.
\]

2\textsuperscript{o} Pour un nombre fini des quantités $\delta$,
\[
\varepsilon_1=0\Sic{h1125a},
\qquad
\varepsilon_1>0;
\]
alors
\[
\varepsilon+b\varepsilon_1>0,
\]
si $b>0$.

3\textsuperscript{o} Pour un nombre fini des quantités $\delta$,
\[
\varepsilon>0,
\qquad
\varepsilon_1\underset{<}{=} 0;
\]
on pourra alors toujours choisir $b$ positif et assez petit pour que
\[
\varepsilon+b\varepsilon_1>0.
\]

4\textsuperscript{o} Pour un nombre fini ou infini des quantités $\delta$,
\[
\varepsilon>0,
\qquad
\varepsilon_1>0;
\]
si $b>0$,
\[
\varepsilon+b\varepsilon_1>0.
\]

\Folio{CXXVI}%
En résumé, tous les $\delta_1$ ont leur partie réelle positive, excepté un ou plusieurs qui sont nuls. Les équations (38) prennent donc encore ici la forme (38\,\textit{bis}), c’est-à-dire que les $\mathrm{T}$ sont fonctions algébroïdes de $\xi_2,\xi_3,\ldots,\xi_{n-1}$, de diverses puissances de $\xi_n$ et de $\nu_1$, dont les exposants ont leur partie réelle positive, et que tous les $\mathrm{T}$ ne s’annulent pas, quels que soient les $\xi$, quand $\nu_1$ s’annule.

\begin{headc}
{\scshape Cas général.}
\end{headc}

Dans les deux cas qu’on vient d’examiner, les équations (38) ont été ramenées aux équations (38\,\textit{bis}). En résolvant ces équations (38\,\textit{bis}) par rapport aux $x$, à $z$ et aux $p$, on trouvera
\begin{equation*}\tag{43}
\left\{
\begin{aligned}
z&=\beta',& x_1&=\theta'_1,& x_2&=\theta'_2,& \ldots,& x_n&=\theta'_n,\\
p_1&=\omega'_1,& p_2&=\omega'_2,&& \ldots,& p_n&=\omega'_n.
\end{aligned}
\right.
\end{equation*}
Ces équations donnent l’expression implicite de l’intégrale, pourvu que l’on n’ait pas
\[
\mu_1=\mu_2=\cdots=\mu_{n-1}=0\qquad \text{ou}\qquad \mu_n=0,
\]
c’est-à-dire pourvu que
\[
\nu\gtrless0,
\qquad
\xi_2\gtrless0,
\qquad
\xi_3\gtrless0,
\qquad \ldots,
\qquad
\xi_n\gtrless0.
\]
Les équations (38\,\textit{bis}) montrent que, quand les $\xi$ tendent d’une certaine manière vers certaines valeurs différentes de zéro,
\[
\xi_{2,0},\qquad \xi_{3,0},\qquad \ldots,
\qquad \xi_{n,0},
\]
pendant que $\nu$ tend d’une certaine manière vers zéro, les $\mathrm{T}$ tendent vers certaines valeurs finies et différentes de zéro,
\[
\mathrm{T}_{1,0},\qquad \mathrm{T}_{2,0},\qquad \ldots,\qquad \mathrm{T}_{2n+1,0},
\]
et que, par conséquent, $z$, les $x$ et les $p$ tendent vers certaines valeurs finies et différentes de zéro,
\[
z_0,\qquad x_{1,0},\qquad x_{2,0},\qquad \ldots,
\qquad x_{n,0},\qquad p_{1,0},\qquad p_{2,0},\qquad \ldots,
\qquad p_{n,0}.
\]
Ces valeurs satisfont évidemment à l’équation
\[
\mathrm{F}(z_0,x_{1,0},x_{2,0},\ldots,x_{n,0},p_{1,0},p_{2,0},\ldots,p_{n,0})=0,
\]
car $\mathrm{F}$ est une fonction continue de $z$, des $x$ et des $p$, et l’on a vu qu’on pouvait satisfaire à l’équation $\mathrm{F}=0$ en donnant à ces variables des valeurs aussi voisines que l’on veut de
\[
z_0,\qquad x_{1,0},\qquad x_{2,0},\qquad \ldots,
\qquad x_{n,0},\qquad p_{1,0},\qquad p_{2,0},\qquad \ldots,
\qquad p_{n,0}.
\]

\Folio{CXXVII}%
Il reste à faire voir que, pour
\[
x_1=x_{1,0},\qquad x_2=x_{2,0},\qquad \ldots,\qquad x_n=x_{n,0},
\]
on a
\[
\frac{dz}{dx_1}=p_1,
\qquad
\frac{dz}{dx_2}=p_1\Sic{h1127a},
\qquad \ldots,
\qquad
\frac{dz}{dx_n}=p_n,
\]
ou que l’on peut prendre $\nu$ et les $\xi$ assez voisins de leurs limites pour que
\[
z-z_0=(x_1-x_{1,0})(p_{1,0}+\varepsilon_1)+(x_2-x_{2,0})(p_{2,0}+\varepsilon_2)+\cdots+(x_n-x_{n,0})(p_{n,0}+\varepsilon_n),
\]
où les modules de $\varepsilon_1,\varepsilon_2,\ldots,\varepsilon_n$ sont aussi petits que l’on veut.

Or on a
\[
p_1=\frac{dz}{dx_1},
\qquad
p_2=\frac{dz}{dx_2},
\qquad \ldots,
\qquad
p_n=\frac{dz}{dx_n}
\]
toutes les fois que
\[
\nu\gtrless0.
\]
Considérons un instant $\nu,\xi_2,\xi_3,\ldots,\xi_n$ comme des fonctions holomorphes quelconques d’une variable $t$ qui tendent vers
\[
0,\qquad \xi_{2,0},\qquad \xi_{3,0},\qquad \ldots,
\qquad \xi_{n,0}
\]
quand $t$ tend vers zéro.

\Stmt
\emph{Remarque.} --- Remarquons qu’on peut toujours supposer que, pour $t=0$,
\[
\frac{dz}{dt},\qquad \frac{dx_1}{dt},\qquad \frac{dx_2}{dt},\qquad \ldots,
\qquad \frac{dx_n}{dt}
\]
ne tendent pas vers l’infini.

En effet, un des $\mathrm{T}$ est donné par l’équation
\begin{equation*}\tag{39}
\mathrm{T}^m+\mathrm{A}_{m-1}\mathrm{T}^{m-1}+\cdots+\mathrm{A}_1\mathrm{T}+\mathrm{A}_0=0,
\end{equation*}
où les $\mathrm{A}$ sont des fonctions holomorphes de diverses puissances de $t$ dont les exposants ont leurs parties réelles positives.

Si $\mathrm{T}_0$ est la valeur de $\mathrm{T}$ pour $t=0$, on aura
\[
(\mathrm{T}-\mathrm{T}_0)^m+\mathrm{B}_{m-1}(\mathrm{T}-\mathrm{T}_0)^{m-1}+\cdots+\mathrm{B}_1(\mathrm{T}-\mathrm{T}_0)+\mathrm{B}_0=0,
\]
où les $\mathrm{B}$ sont de même forme que les $\mathrm{A}$.

Soit $t^{\mathrm{K}(\alpha_{\mathrm{K}}+i\beta_{\mathrm{K}})}$ celle des puissances de $t$ qui entre dans le développement de $\mathrm{B}_{m-\mathrm{K}}$ et dont la partie réelle est la plus petite. Si tous les $\alpha_{\mathrm{K}}$ sont plus grands que $1$, $\dfrac{\mathrm{T}-\mathrm{T}_0}{t}$ tend vers zéro quand $t$ tend vers zéro; or on peut toujours supposer que tous les $\alpha_{\mathrm{K}}$ sont plus grands que $1$, car, si cela n’était pas, on poserait
\[
t=\tau^\lambda,
\]
$\lambda$
\Folio{CXXVIII}%
étant un nombre plus grand que tous les $\frac1{\alpha^{\mathrm{K}}}\Sic{h1128a}$, et l’on aurait
\[
t^{\mathrm{K}(\alpha_{\mathrm{K}}+i\beta_{\mathrm{K}})}=\tau^{\mathrm{K}(\lambda\alpha_{\mathrm{K}}+i\lambda\beta_{\mathrm{K}})},
\]
où $\lambda\alpha_{\mathrm{K}}>1$.

Donc on peut toujours supposer que pour tout $t=0$\Sic{h1128b} on a
\[
\frac{d\mathrm{T}}{dt}=0,
\]
et par conséquent
\[
\frac{dz}{dt}=\frac{dx_1}{dt}=\frac{dx_2}{dt}=\cdots=\frac{dx_n}{dt}=0.
\]
\hfill\mbox{C. Q. F. D.}

Cela posé, soient $t_1$ une valeur quelconque de $t$; $z_1,x_{1,1},x_{2,1},\ldots,x_{n,1}$ les valeurs correspondantes de $z$ et des $x$; on aura
\[
z_1=z_0\Sic{h1128c}\int_0^{t_1}dt\left(\frac{dx_1}{dt}p_1+\frac{dx_2}{dt}p_2+\cdots+\frac{dx_n}{dt}p_n\right).
\]
Cette intégrale existe, puisque les quantités sous le signe $\int$ restent finies.

Or on peut prendre $t_1$ assez petit pour que $p_1,p_2,\ldots,p_n$ soient aussi voisins qu’on voudra de $p_{1,0},p_{2,0},\ldots,p_{n,0}$. Donc
\[
z_1-z_0=\left(\int_0^{t_1}dt\,\frac{dx_1}{dt}\right)(p_{1,0}+\varepsilon_1)+\cdots+\left(\int_0^{t_1}dt\,\frac{dx_n}{dt}\right)(p_{n,0}+\varepsilon_n),
\]
les modules des $\varepsilon$ étant aussi petits que l’on voudra, c’est-à-dire
\[
z_1-z_0=(p_{1,0}+\varepsilon_1)(x_{1,1}-x_{1,0})+\cdots+(p_{n,0}+\varepsilon_n)(x_{n,1}-x_{n,0}).
\]
\hfill\mbox{C. Q. F. D.}

\begin{headc}
{\scshape Deuxième cas.}
\end{headc}

$\mu_1,\mu_2,\ldots,\mu_{n-1}$ ne sont pas nuls à la fois, $(\mu_n=0)$.

Dans ce cas, les équations (38) démontrent que les $\mathrm{T}$ s’annulent, et par conséquent aussi $z$, les $x$ et les $p$. Je dis que l’on a en même temps
\[
\frac{dz}{dx_1}=\frac{dz}{dx_2}=\cdots=\frac{dz}{dx_n}=0.
\]
Pour cela, il faut faire voir que, quels que soient les $n-1$ premiers $\mu$, on peut prendre $\mu_n$ assez petit pour que
\[
z=\zeta_1x_1+\zeta_2x_2+\cdots+\zeta_nx_n,
\]
où $\operatorname{mod}.\,\zeta_1<\varepsilon_1$, $\operatorname{mod}.\,\zeta_2<\varepsilon_2$, $\ldots$, $\operatorname{mod}.\,\zeta_n<\varepsilon_n$, $\varepsilon_1,\varepsilon_2,\ldots,\varepsilon_n$ étant aussi
\Folio{CXXIX}%
petits que l’on veut. Or on a
\[
z=\int_0^{\mu_n}d\mu_n\left(\frac{dz}{dx_1}\frac{dx_1}{d\mu_n}+\frac{dz}{dx_2}\frac{dx_2}{d\mu_n}+\cdots+\frac{dz}{dx_n}\frac{dx_n}{d\mu_n}\right)\mbox{\footnotemark}.
\]
\footnotetext{\emph{Voir} la remarque au bas de la page.}
ou, puisque, toutes les fois que $\mu_n\gtrless0$,
\[
\frac{dz}{dx_1}=p_1,
\qquad
\frac{dz}{dx_2}=p_2,
\qquad \ldots,
\qquad
\frac{dz}{dx_n}=p_n;
\]
d’où
\[
z=\int_0^{\mu_{n,0}}d\mu_n\sum p_i\frac{dx_i}{d\mu_n}.
\]
Or, on aura pu prendre $\mu_{n,0}$ assez petit pour que, $\mu_n$ variant depuis zéro jusqu’à $\mu_{n,0}$ (de manière que son point représentatif décrive une ligne droite), on ait
\[
\operatorname{mod}.\,p_i<\varepsilon_i.
\]
Dans ce cas, on aura
\[
\int_0^{\mu_{n,0}}d\mu_n\,p_i\frac{dx_i}{d\mu_n}=\zeta_i x_i
\qquad(\operatorname{mod}.\,\zeta_i<\varepsilon_i),
\]
d’où
\[
z=\Sigma\zeta_i x_i.
\]
\hfill\mbox{C. Q. F. D.}

\begin{headc}
{\scshape Troisième cas.}
\end{headc}
\[
\mu_1=\mu_2=\cdots=\mu_{n-1}=0,
\qquad
\mu_n\gtrless\infty.
\]
En ce cas, les $\mathrm{T}$ sont nuls, ainsi que les $x$, $z$ et les $p$; je dis que
\[
\frac{dz}{dx_1}=\frac{dz}{dx_2}=\cdots=\frac{dz}{dx_n}=0.
\]
En effet, il suffit de faire la substitution (39) pour être ramené au cas précédent.

\Stmt
\emph{Remarque.} --- La démonstration précédente (deuxième cas) suppose que $\frac{dx_1}{d\mu_n}$, $\frac{dx_2}{d\mu_n}$, $\ldots$, $\frac{dx_n}{d\mu_n}$ sont finis. Or on peut toujours le supposer, ainsi qu’on l’a vu pour le premier cas.

\ornament

\begin{headc}
{\bfseries SECONDE THÈSE.}
\end{headc}

\shortline

\Folio{U1130}%
\begin{headu}
{\Large\bfseries PROPOSITIONS DONNÉES PAR LA FACULTÉ.}
\end{headu}

\shortline

Démontrer qu’un ellipsoïde à trois axes inégaux peut être la forme d’équilibre relatif d’un corps fluide homogène tournant autour d’un axe d’un mouvement uniforme et dont les molécules s’attirent en raison directe des masses et en raison inverse du carré des distances.

\ornament

\Folio{1}%
\par\Needspace{15\baselineskip}
\Unit{cr80}
\begin{headc}
{\Large\bfseries SUR LES COURBES DÉFINIES}\\[1.2em]
{\small PAR}\\[1.2em]
{\large\bfseries UNE ÉQUATION DIFFÉRENTIELLE\footnote{Cette Note est l’extrait, rédigé par Henri Poincaré du Mémoire qu’il avait présenté.}}
\end{headc}

\shortline

\begin{headu}
\emph{Comptes rendus de l’Académie des Sciences}, t. 90, p. 673--675 (24 avril 1880)\Sic{h1a}.
\end{headu}

\shortline

Ce Mémoire a pour but l’étude géométrique des courbes définies par une équation différentielle de la forme
\[
\frac{dx}{\mathrm{X}}=\frac{dy}{\mathrm{Y}},
\]
où X et Y sont des polynomes entiers en $x$ et $y$.

Afin d’éviter les difficultés que présenterait l’étude des branches infinies, j’appelle le point $(x,y)$, non pas le point dont l’ordonnée et l’abscisse dans un plan sont $y$ et $x$, mais la projection gnomonique de ce point sur la sphère. De cette façon, à un système de valeurs de $x$ et de $y$ correspondent deux points de la sphère diamétralement opposés.

Avant d’étudier ces courbes (que j’appelle \emph{caractéristiques}) dans toute l’étendue de la sphère, j’ai dû naturellement rappeler les résultats auxquels a déjà conduit leur étude dans une région restreinte de la sphère. On voit ainsi : 1\textsuperscript{o} que, par tous les points de la sphère, sauf par certains points singuliers, passe une caractéristique et une seule; 2\textsuperscript{o} que, par certains points singuliers, passent deux points caractéristiques\Sic{h1b}; 3\textsuperscript{o} que, par d’autres points singuliers, passent une infinité de caractéristiques; 4\textsuperscript{o} enfin, qu’une troisième sorte de points singuliers est telle, que les caractéristiques voisines tournent comme des spirales autour de ces points sans qu’aucune d’elles aille y passer. J’appelle ces
\Folio{2}%
trois sortes de points singuliers les \emph{cols}, les \emph{nœuds} et les \emph{foyers} de l’équation donnée.

Envisageant la distribution de ces points singuliers sur la sphère, je démontre que le nombre des nœuds et des foyers surpasse de deux le nombre des cols.

Après avoir démontré divers autres théorèmes, dont l’énoncé ne peut trouver place dans ce résumé, j’aborde l’étude des courbes dans toute l’étendue de la sphère, et j’arrive au résultat suivant : la sphère est sillonnée par une série de courbes : fermées\Sic{h2a} telle : 1\textsuperscript{o} que par les points ordinaires passe une de ces courbes fermées et une seule; 2\textsuperscript{o} que chaque col soit un point double d’une courbe fermée; 3\textsuperscript{o} que par les nœuds et les foyers ne passe aucune de ces courbes fermées. Parmi ces courbes fermées, les unes ne sont pas des caractéristiques et ne touchent une caractéristique en aucun point : je les appelle \emph{cycles sans contact}; les autres sont des caractéristiques : je les appelle \emph{cycles limites}, parce qu’elles sont asymptotes aux caractéristiques voisines.

Aucun cycle sans contact ne rencontre une caractéristique en plus d’un point. La connaissance du système des cycles sans contact et des cycles limites fournirait une idée complète de la forme géométrique des caractéristiques. Je donne d’abord des exemples de cas où l’équation de ce système est exprimable en termes finis; mais, comme cela n’a pas lieu en général, je dois avoir recours à un autre procédé. De même que, faute de pouvoir exprimer les racines d’une équation en nombres commensurables, on les sépare et on les resserre ensuite dans des limites de plus en plus étroites, je cherche à diviser la sphère en régions \emph{acycliques}, que ne traverse aucun cycle limite, et en régions \emph{monocycliques}, aussi restreintes que possible, qui contiennent un cycle limite tout entier et n’en contiennent qu’un. Je donne une méthode générale pour arriver à ce résultat, et trois applications de cette méthode.

Les résultats qui sont rapportés dans ce résumé se rapportent au cas le plus général; mais j’ai dû examiner, dans le Mémoire, différents cas exceptionnels, sans pouvoir pourtant envisager tous ceux qui se présentent.

\ornament

\Folio{3}%
\par\Needspace{16\baselineskip}
\clearpage
\Unit{memoire}
\begin{headc}
{\large\bfseries MÉMOIRE}\\[0.8em]
{\small SUR}\\[0.8em]
{\Large\bfseries LES COURBES DÉFINIES}\\[0.8em]
{\small PAR}\\[0.8em]
{\large\bfseries UNE ÉQUATION DIFFÉRENTIELLE}
\end{headc}

\shortline

\begin{headu}
\emph{Journal de Mathématiques}, 3\textsuperscript{e} série, t. 7, p. 375--422 (1881) et t. 8, p. 251--296 (1882).
\end{headu}

\shortline

Une théorie complète des fonctions définies par les équations différentielles serait d’une grande utilité dans un grand nombre de questions de Mathématiques pures ou de Mécanique. Malheureusement, il est évident que, dans la grande généralité des cas qui se présentent, on ne peut intégrer ces équations à l’aide des fonctions déjà connues, par exemple à l’aide des fonctions définies par les quadratures. Si l’on voulait donc se restreindre aux cas que l’on peut étudier avec des intégrales définies ou indéfinies, le champ de nos recherches serait singulièrement diminué, et l’immense majorité des questions qui se présentent dans les applications demeureraient insolubles.

Il est donc nécessaire d’étudier les fonctions définies par des équations différentielles en elles-mêmes et sans chercher à les ramener à des fonctions plus simples, ainsi qu’on a fait pour les fonctions algébriques, qu’on avait cherché à ramener à des radicaux et qu’on étudie maintenant directement, ainsi qu’on a fait pour les intégrales de différentielles algébriques, qu’on s’est efforcé longtemps d’exprimer en termes finis.

Rechercher quelles sont les propriétés des équations différentielles est donc une question du plus haut intérêt. On a déjà fait un premier pas dans cette voie en étudiant la fonction proposée \emph{dans le voisinage d’un des points du plan}. Il s’agit aujourd’hui d’aller plus loin et d’étudier cette fonction \emph{dans toute
\Folio{4}%
l’étendue du plan}. Dans cette recherche, notre point de départ sera évidemment ce que l’on sait déjà de la fonction étudiée \emph{dans une certaine région du plan}.

L’étude complète d’une fonction comprend deux parties :

1\textsuperscript{o} Partie qualitative (pour ainsi dire), ou étude géométrique de la courbe définie par la fonction;

2\textsuperscript{o} Partie quantitative, ou calcul numérique des valeurs de la fonction.

Ainsi, par exemple, pour étudier une équation algébrique, on commence par rechercher, à l’aide du théorème de Sturm, quel est le nombre des racines réelles, c’est la partie qualitative, puis on calcule la valeur numérique de ces racines, ce qui constitue l’étude quantitative de l’équation. De même, pour étudier une courbe algébrique, on commence par \emph{construire} cette courbe, comme on dit dans les cours de Mathématiques spéciales, c’est-à-dire qu’on cherche quelles sont les branches de courbes fermées, les branches infinies, etc. Après cette étude qualitative de la courbe, on peut en déterminer exactement un certain nombre de points.

C’est naturellement par la partie qualitative qu’on doit aborder la théorie de toute fonction et c’est pourquoi le problème qui se présente en premier lieu est le suivant :

\begin{headc}
\emph{Construire les courbes définies par des équations différentielles.}
\end{headc}

Cette étude qualitative, quand elle sera faite complètement, sera de la plus grande utilité pour le calcul numérique de la fonction et elle y conduira d’autant plus facilement que l’on connaît déjà des séries convergentes qui représentent la fonction cherchée dans une certaine région du plan, et que la principale difficulté qui se présente est de trouver un guide sûr pour passer d’une région où la fonction est représentée par une série à une autre région du plan où elle est exprimable par une série différente.

D’ailleurs, cette étude qualitative aura par elle-même un intérêt du premier ordre. Diverses questions fort importantes d’Analyse et de Mécanique peuvent en effet s’y ramener. Prenons pour exemple le problème des trois corps : ne peut-on pas se demander si l’un des corps restera toujours dans une certaine région du ciel ou bien s’il pourra s’éloigner indéfiniment; si la distance de deux des corps augmentera, ou diminuera à l’infini, ou bien si elle restera comprise entre certaines limites? Ne peut-on pas se poser mille questions de ce
\Folio{5}%
genre qui seront toutes résolues quand on saura construire qualitativement les trajectoires des trois corps? Et si l’on considère un nombre plus grand de corps, qu’est-ce que la question de l’invariabilité des éléments des planètes, sinon une véritable question de Géométrie qualitative, puisque, faire voir que le grand axe n’a pas de variations séculaires, c’est montrer qu’il oscille constamment entre certaines limites?

Tel est le vaste champ de découvertes qui s’ouvre devant les géomètres. Je n’ai pas eu la prétention de le parcourir tout entier, mais j’ai voulu du moins en franchir les frontières, et je me suis restreint à un cas très particulier, celui qui se présente d’abord tout naturellement, c’est-à-dire à l’étude des équations différentielles du premier ordre et du premier degré.

Dans ce qui va suivre, je considère les courbes définies par une équation de la forme
\[
\frac{dx}{\mathrm{X}}=\frac{dy}{\mathrm{Y}},
\]
où X et Y sont deux polynomes entiers en $x$ et en $y$. Ces courbes, je les appelle des \emph{caractéristiques}.

Si l’on considère les deux portions d’une même caractéristique qui se trouvent de part et d’autre d’un de ses points, on aura divisé cette caractéristique, à moins qu’elle ne soit une courbe fermée, en deux \emph{demi-caractéristiques} distinctes. Ces deux demi-caractéristiques joueront, dans ce qui va suivre, un rôle de quelque importance. Par exemple, supposons que la caractéristique soit la spirale logarithmique
\[
\rho=e^{\omega};
\]
on pourra la diviser en deux demi-caractéristiques, comprenant, la première, tous ceux de ses points pour lesquels
\[
\rho<1;
\]
la seconde, tous les points pour lesquels
\[
\rho>1.
\]

Afin d’éviter les difficultés que pourrait présenter l’étude des branches infinies, nous supposerons que les courbes sont projetées gnomoniquement sur une sphère. Soient un plan P, et un point quelconque $(x,y)$ dans ce plan; si l’on considère une sphère quelconque divisée en deux hémisphères par un plan parallèle au plan P et que nous appellerons \emph{plan de l’équateur}; si l’on joint
\Folio{6}%
le centre de la sphère au point $(x,y)$, la droite, ainsi déterminée, coupera la sphère en deux points diamétralement opposés; nous appellerons $(x,y,1)$ celui qui est situé dans le premier hémisphère, $(x,y,2)$ celui qui est situé dans le second hémisphère.

Toute ligne droite du plan P se projettera sur la sphère suivant un grand cercle. Aussi, quand nous parlerons de la tangente en un point à la caractéristique, il s’agira de l’arc de grand cercle qui touche la caractéristique en ce point.

Tout grand cercle coupe l’équateur en deux points $\omega_1$ et $\omega_2$; l’angle de direction du grand cercle qui passe par les points diamétralement opposés $\omega_1$ et $\omega_2$ sera l’arc compris entre $\omega_1$ et un point fixe de l’équateur. Le coefficient angulaire sera la tangente de l’angle de direction.

Enfin, les points d’inflexion d’une caractéristique seront les points où elle est osculatrice à un grand cercle.

Il est évident que, dans ces conditions, si l’on excepte quelques points singuliers, par tous les points de la sphère passe une caractéristique et une seule, et le coefficient angulaire de la tangente est donné par l’équation
\[
\frac{dx}{\mathrm{X}}=\frac{dy}{\mathrm{Y}}.
\]

D’ailleurs, tout est symétrique par rapport au centre de la sphère.

\ornament

\Unit{ch1}
\ChapHead{CHAPITRE I.}{DÉFINITIONS ET GÉNÉRALITÉS.}

Avant d’aller plus loin, il est nécessaire de donner certaines définitions et certains théorèmes généraux qui seront d’un grand secours dans l’étude qualitative des courbes sphériques.

Considérons d’abord des courbes sphériques ne présentant ni point double, ni point d’arrêt.

Nous appellerons \emph{cycle sphérique} une courbe telle qu’après en avoir parcouru un arc fini, on revienne au point de départ : par exemple, un petit ou un grand cercle.

\Folio{7}%
Nous appellerons \emph{spirale sphérique} une courbe qui coupe un cycle sphérique en un seul point, par exemple la loxodromie, qui coupe les parallèles en un seul point.

Un cycle sphérique divise la surface de la sphère en deux régions que nous appellerons, l’une, l’\emph{intérieur} du cycle; l’autre, l’\emph{extérieur}; on ne peut passer de l’une à l’autre sans couper le cycle.

Si l’on joint deux points d’une caractéristique par un arc de courbe quelconque qui n’ait avec la caractéristique d’autre point commun que ses deux extrémités, l’arc de courbe et l’arc de caractéristique compris entre les deux points formeront, par leur ensemble, un cycle sphérique. Par exemple, si l’on joint par un arc de grand cercle les deux extrémités d’un arc de petit cercle, ces deux arcs formeront un cycle fermé.

Mais il peut se présenter deux cas.

\Stmt
\emph{Premier cas.} --- Les deux branches de courbes formées par la caractéristique, prolongée au delà des deux points que l’on a réunis par un arc de courbe quelconque, sont toutes deux intérieures ou toutes deux extérieures au cycle formé par les deux arcs.

Dans ce cas, nous dirons que l’arc de courbe \emph{sous-tend} l’arc de caractéristique.

C’est ce qui arrive, par exemple, dans les cas des deux extrémités d’un arc de petit cercle réunies par un arc de grand cercle.

\Stmt
\emph{Deuxième cas.} --- Les deux branches de courbes formées par la caractéristique, prolongée au delà des deux points qu’on a réunis par un arc de courbe quelconque, sont, l’une intérieure, l’autre extérieure au cycle formé par les deux arcs.

Dans ce cas, nous dirons que l’arc de courbe \emph{sur-tend} l’arc de caractéristique.

Supposons, par exemple, que la caractéristique soit une loxodromie; elle coupera un méridien quelconque en une infinité de points. Considérons parmi ces points d’intersection deux points consécutifs et concevons qu’on les joigne d’une part par un arc de loxodromie, d’autre part par un arc de méridien, l’arc de méridien sur-tendra l’arc de loxodromie.

De la définition même des cycles on peut tirer immédiatement les résultats suivants :

\Folio{8}%
1\textsuperscript{o} Deux
cycles se coupent en un nombre pair ou infini de points;

2\textsuperscript{o} Toute courbe algébrique se compose d’un ou plusieurs cycles;

3\textsuperscript{o} Toute courbe algébrique coupe un cycle quelconque en un nombre pair ou infini de points.

\Stmt
\textsc{Théorème I.} --- \emph{Si l’on divise une caractéristique, qui n’offre ni point double, ni point d’arrêt, en deux demi-caractéristiques, si l’une de ces demi-caractéristiques ne coupe aucun des cycles algébriques qu’en un nombre fini de points, la caractéristique donnée est un cycle.}

\Stmt
En effet, construisons une courbe plane C définie de la manière suivante : l’abscisse d’un point $\beta_i$ quelconque de la courbe C sera l’arc de la caractéristique, compté depuis un point fixe $\alpha_0$ jusqu’à un point $\alpha_i$ correspondant à $\beta_i$, et l’ordonnée de $\beta_i$ sera l’angle de direction de la tangente à la caractéristique au point $\alpha_i$.

1\textsuperscript{o} A un point $\beta_i$ de la courbe C correspond toujours un point $\alpha_i$ et un seul de la caractéristique;

2\textsuperscript{o} La caractéristique n’ayant pas de point d’arrêt, la courbe C n’en aura pas non plus;

3\textsuperscript{o} A un point $\alpha_i$ de la caractéristique correspond : ou un point $\beta_i$ de la courbe C, la caractéristique n’est pas un cycle\Sic{h8a}; ou une infinité de points $\beta_i$ si la caractéristique est un cycle;

4\textsuperscript{o} La courbe C ne coupe qu’en un point les droites parallèles à l’axe des $y$;

5\textsuperscript{o} A l’une des demi-caractéristiques correspond la partie de la courbe C située à droite de l’axe des $y$; à l’autre, la partie située à gauche de cet axe. Nous supposerons, pour fixer les idées, que la demi-caractéristique qui, d’après hypothèse\Sic{h8b}, ne coupe aucun cycle algébrique qu’en un nombre fini de points est celle qui correspond à la demi-courbe C, située à droite de l’axe des $y$.

\Stmt
\emph{Première hypothèse.} --- Il y a sur la demi-courbe C une infinité de points $\beta_i$ correspondant à des points $\alpha_i$ situés sur l’équateur.

Comme, par hypothèse, la demi-caractéristique considérée ne coupe l’équateur qui\Sic{h8c} est un cycle algébrique) qu’en un nombre fini de points, il n’y a qu’un nombre fini de points $\alpha_i$ sur l’équateur. Il faut donc qu’à un point $\alpha_i$ correspondent un nombre infini de points $\beta_i$, c’est-à-dire que la caractéristique soit un cycle.

\Stmt
\Folio{9}%
\emph{Deuxième hypothèse.} --- Il y a sur la demi-courbe C une infinité de points $\beta$\Sic{h9a} où la tangente à la courbe C est parallèle à l’axe des $x$.

C’est dire qu’il y a une infinité de points $\beta_i$ correspondant à des points $\alpha_i$, qui sont des points d’inflexion de la caractéristique. Or le lieu des points d’inflexion des caractéristiques est une courbe algébrique; donc, par suite de l’hypothèse faite dans l’énoncé du théorème, il y a seulement un nombre fini de points d’inflexion à la caractéristique donnée. Il faut donc encore qu’à un point $\alpha_i$ corresponde une infinité de points $\beta_i$, c’est-à-dire que la caractéristique soit un cycle.

Si l’on suppose qu’aucune des hypothèses 1 et 2 ne sont remplies, quand l’abscisse du point $\beta_i$ sera plus grande qu’une certaine valeur $x_0$, ce point correspondra à un point $\alpha_i$, qui sera toujours dans un même hémisphère, dans le premier hémisphère par exemple, et l’ordonnée de $\beta_i$ ira toujours en décroissant ou toujours en croissant, toujours en croissant par exemple. On se trouve donc en présence d’un troisième cas qui comporte lui-même deux hypothèses.

\Stmt
\emph{Troisième hypothèse.} --- Quand $x$ varie depuis $x_0$ jusqu’à l’infini, l’ordonnée de $\beta_i$, c’est-à-dire l’angle de direction de la tangente à la caractéristique, va toujours en croissant, mais en restant plus petit qu’une quantité donnée.

\Fig{1}

Soient
\begin{align*}
&\beta_1 \text{ le point de la courbe C dont l’abscisse est } x_0;\\
&\alpha_1 \text{ le point correspondant de la caractéristique;}\\
&\alpha_1\omega_1 \text{ la tangente à la caractéristique en } \alpha_1;\\
&\omega_1 \text{ le point où } \alpha_1\omega_1 \text{ rencontre l’équateur;}\\
&\alpha_i \text{ un point quelconque de la caractéristique correspondant à un point } \beta_i \text{ situé à droite de } \beta_1;\\
&\alpha_i\omega_i \text{ la tangente en ce point;}\\
&\omega_i \text{ le point où cette tangente rencontre l’équateur.}
\end{align*}

\Folio{10}%
Quand $\alpha_i$ s’avancera sur la caractéristique, $\omega_i$ se déplacera vers la droite, mais en restant toujours sur l’arc d’équateur $\omega_1\omega_2$\Slp{h10a}; la demi-caractéristique $\alpha_1\alpha_i$, qui ne peut franchir l’équateur, est convexe par hypothèse, et tout entière comprise dans le triangle sphérique $\alpha_1\omega_1\omega_2$, c’est-à-dire que sa longueur curviligne reste toujours plus petite que $\alpha_1\omega_1+\omega_1\omega_2$, c’est-à-dire qu’elle est finie, ce qui est absurde; la troisième hypothèse est donc inadmissible.

\Stmt
\emph{Quatrième hypothèse.} --- Quand $x$ varie depuis $x_0$ jusqu’à l’infini, l’ordonnée du point $\beta_i$, c’est-à-dire l’angle de direction de la tangente à la caractéristique, va toujours en croissant jusqu’à l’infini.

C’est-à-dire que l’angle de direction de la tangente à la caractéristique peut prendre toutes les valeurs
\[
y_0+n\pi,
\]
où $y_0$ est une constante donnée et $n$ un nombre positif entier quelconque. C’est dire que la tangente de l’angle de direction, c’est-à-dire le coefficient angulaire de la tangente à la caractéristique, est égale à
\[
\operatorname{tang} y_0
\]
pour un nombre infini de points $\beta_i$ différents.

Or le lieu des points où le coefficient angulaire de la tangente à la caractéristique est égal à $\operatorname{tang} y_0$ est une courbe algébrique qui ne peut, d’après l’hypothèse, rencontrer la demi-caractéristique qu’en un nombre fini de points $\alpha_i$. Il faut donc, encore ici, qu’à un point $\alpha_i$ correspondent une infinité de points $\beta_i$, c’est-à-dire que la caractéristique donnée soit un cycle.

En résumé, des quatre hypothèses que l’on peut faire, la première, la deuxième et la quatrième conduisent à ce résultat, que la caractéristique est un cycle; la troisième est inadmissible.

Le théorème est donc démontré.

\Stmt
\emph{Définition.} --- Nous appellerons \emph{polycycle} une courbe fermée comme le cycle, mais présentant des points doubles.

Exemple : intersection de la sphère avec un cylindre qui lui est tangent en un point.

\Folio{11}%
\emph{Système
topographique.} --- Si l’on trace sur la sphère un système de cycles et de polycycles, tel que par chacun des points de la sphère passe un cycle ou un polycycle, et un seul, excepté en quelques points singuliers par lesquels ne passe aucun cycle, nous dirons que ce système de cycles est un \emph{système topographique}, parce qu’il est analogue au système des courbes de niveau d’un terrain.

Les points doubles des polycycles sont alors analogues aux \emph{cols} de ce terrain, les points singuliers par lesquels ne passe aucun cycle sont analogues aux \emph{fonds} et aux \emph{sommets} du terrain; de sorte que nous appellerons ces divers points : \emph{cols}, \emph{fonds} et \emph{sommets} du système.

Par exemple, le système des courbes
\[
f(x,y)=\operatorname{const.},
\]
où $f$ est un polynome entier en $x$ et en $y$, si ces courbes ne coupent pas l’équateur, est un système topographique. Les cols sont les points où l’on a à la fois
\[
\frac{df}{dx}=\frac{df}{dy}=0,
\qquad
\left(\frac{d^2f}{dx\,dy}\right)^2-\frac{d^2f}{dx^2}\frac{d^2f}{dy^2}>0;
\]
les sommets sont les points où l’on a
\[
\frac{df}{dx}=\frac{df}{dy}=0,
\qquad
\left(\frac{d^2f}{dx\,dy}\right)^2-\frac{d^2f}{dx^2}\frac{d^2f}{dy^2}<0,
\qquad
\frac{d^2f}{dx^2}<0;
\]
les fonds sont les points où l’on a
\[
\frac{df}{dx}=\frac{df}{dy}=0,
\qquad
\left(\frac{d^2f}{dx\,dy}\right)^2-\frac{d^2f}{dx^2}\frac{d^2f}{dy^2}<0,
\qquad
\frac{d^2f}{dx^2}>0.
\]

De même, si l’on a entre $z$, $x$ et $y$ une relation algébrique
\[
f(z,x,y)=0,
\]
telle que l’on n’ait jamais
\[
\frac{df}{dz}=0,
\]
et que $z$ ne puisse rester fini et réel quand $x$ et $y$ sont infinis et réels, le système des courbes
\[
z=\operatorname{const.}
\]
est un système topographique.

Par exemple, soit
\[
f(z,x,y)=(z-x)^2-2(x^2+y^2+1)=0;
\]
\Folio{12}%
$\dfrac{df}{dz}$ ne peut être nul que si
\[
x^2+y^2+1=0,
\]
ce qui est impossible.

De plus, si l’on considère $z$ comme une constante, les termes du degré le plus élevé s’écrivent
\[
-(x^2+2y^2),
\]
c’est-à-dire que les courbes $z=\operatorname{const.}$ ne coupent pas l’équateur, c’est-à-dire que ces courbes forment un système topographique.

Le lieu des points où chacun des cycles d’un système topographique est tangent à une caractéristique s’appellera la \emph{courbe des contacts}.

Si le système topographique est algébrique, la courbe des contacts sera elle-même une courbe algébrique.

Si l’on considère un système topographique et l’un des polycycles du système correspondant à un des cols du système, une partie des fonds et des sommets est à l’extérieur du polycycle, une autre partie à l’intérieur, de sorte que chaque col \emph{distribue d’une certaine manière} les fonds et les sommets du système.

Deux systèmes topographiques sont \emph{analogues} lorsqu’ils ont mêmes cols, mêmes fonds, mêmes sommets et que les fonds et les sommets sont \emph{distribués de la même manière par les cols}.

\ornament

\Unit{ch2}
\ChapHead{CHAPITRE II.}{ÉTUDE DES CARACTÉRISTIQUES DANS LE VOISINAGE D’UN POINT DE LA SPHÈRE.}

Avant d’étudier les propriétés des caractéristiques dans toute l’étendue de la sphère, il faut rappeler les résultats déjà acquis relativement à l’étude de ces courbes dans une région limitée de la sphère. Les principaux théorèmes qui se rapportent à cette étude sont énoncés et démontrés dans divers Mémoires de Cauchy, intitulés \emph{Mémoires sur le calcul des limites}, et insérés aux tomes XIV, XV et XVI des \emph{Comptes rendus des séances de l’Académie des Sciences} et dans le célèbre Mémoire de MM. Briot et Bouquet, inséré dans le tome XXXVI\Sic{h12a} du \emph{Journal de l’École Polytechnique}. Je me suis moi-même occupé de cette question dans une Note qui se trouve dans le XLV\textsuperscript{e} Cahier du
\Folio{13}%
\emph{Journal de l’École Polytechnique} et dans une Thèse pour le doctorat que j’ai soutenue devant la Faculté des Sciences de Paris\footnote{\emph{Voir} ce Tome\Sic{h13a}.}.

Supposons d’abord que le point autour duquel on veut étudier les caractéristiques soit
\[
x=\alpha,\qquad y=\beta.
\]
X et Y, qui sont des polynomes en $x$ et en $y$, peuvent être également considérés comme des polynomes en $x-\alpha$ et $y-\beta$.

De sorte que
\[
\begin{aligned}
\mathrm{X}&=a_0+a_1(x-\alpha)+a_2(y-\beta)+\cdots,\\
\mathrm{Y}&=b_0+b_1(x-\alpha)+b_2(y-\beta)+\cdots.
\end{aligned}
\]

\Stmt
\emph{Premier cas.} --- $a_0$ et $b_0$ ne sont pas nuls à la fois; supposons, par exemple,
\[
a_0\gtrless0;
\]
l’équation différentielle peut s’écrire
\[
\frac{dy}{dx}=\frac{\mathrm{Y}}{\mathrm{X}}=f(x,y),
\]
où $f$ est une série ordonnée suivant les puissances croissantes de $x-\alpha$ et $y-\beta$.

Donc, en vertu du théorème démontré par Cauchy (\emph{Comptes rendus}, t. XIV), $y$ peut s’exprimer par une série ordonnée suivant les puissances croissantes de $x-\alpha$ et se réduisant à $\beta$ pour $x=\alpha$.

Donc, par le point $(\alpha,\beta)$ passe une caractéristique et une seule.

\Stmt
\emph{Deuxième cas.} --- $a_0=b_0=0$.

Mais $a_1$, $a_2$, $b_1$ et $b_2$ ne sont pas nuls à la fois.

Le point $(\alpha,\beta)$ est alors un point singulier ordinaire. Commençons par rappeler un théorème relatif à ces points singuliers, théorème que j’ai démontré dans ma Thèse inaugurale.

\emph{Si l’équation}
\[
\begin{array}{r@{\quad}c}
(5)&(a_1-\lambda)(b_2-\lambda)-b_1a_2=0
\end{array}
\]
\emph{a deux racines différentes, $\lambda_1$ et $\lambda_2$;} 

\emph{Si le rapport de ces racines est positif ou imaginaire, l’intégrale
générale de l’équation}
\[
\frac{dx}{\mathrm{X}}=\frac{dy}{\mathrm{Y}}
\]
\Folio{14}%
\emph{est de la forme}
\[
z_1^{\lambda_1}z_2^{-\lambda_2}=\operatorname{const.},
\]
\emph{où $z_1$ et $z_2$ sont des séries ordonnées suivant les puissances croissantes de $x-\alpha$, $y-\beta$ et s’annulant pour}
\[
x=\alpha,\qquad y=\beta.
\]

Supposons que le point $(x,y)$ se rapproche indéfiniment du point $(\alpha,\beta)$, de telle façon que
\[
\lim\frac{y-\beta}{x-\alpha}=\mu;
\]
le coefficient angulaire de la tangente en ce point $(x,y)$ aura pour limite
\[
\frac{b_1+b_2\mu}{a_1+a_2\mu}.
\]

Donc la limite de la droite qui joint les points $(x,y)$ et $(\alpha,\beta)$ et la limite de la tangente à la caractéristique au point $(x,y)$ forment un faisceau homographique.

Les droites doubles de ce faisceau sont données par l’équation
\[
\mu(a_1+a_2\mu)=b_1+b_2\mu.
\]

Soient $\mu_1$ et $\mu_2$ les deux racines de cette équation; on calculera aisément $\lambda_1$ et $\lambda_2$ en fonctions rationnelles de $a_1$, $a_2$, $b_1$, $b_2$, $\mu_1$ et $\mu_2$.

Maintenant on peut diviser le deuxième cas en quatre cas subordonnés principaux.

\Stmt
\emph{Premier cas subordonné.} --- Les droites doubles du faisceau homographique sont réelles, et deux droites conjuguées quelconques du faisceau sont ou toutes deux dans l’angle aigu formé par les deux droites doubles, ou toutes deux dans l’angle obtus.

Dans ce cas, $\lambda_1$ et $\lambda_2$ sont réels et leur rapport est positif; le théorème que nous avons rappelé en commençant est donc applicable, et l’intégrale générale s’écrit
\[
z_1^{\lambda_1}z_2^{-\lambda_2}=\operatorname{const.},
\]
où $z_1$, $z_2$ sont des fonctions réelles de $x$ et de $y$ s’annulant pour
\[
x=\alpha,\qquad y=\beta,
\]
pendant que $\lambda_1$ et $\lambda_2$ sont deux nombres réels positifs.

\Folio{15}%
Il s’ensuit que toutes les caractéristiques vont passer par le point singulier $(\alpha,\beta)$, pourvu qu’elles pénètrent dans une région de la sphère assez voisine de ce point pour que $z_1$ et $z_2$ soient convergents.

Un pareil point singulier s’appellera un \emph{nœud}.

Soit, par exemple, à étudier les caractéristiques qui satisfont à l’équation
\[
\frac{dx}{x}=\frac{dy}{2y}
\]
dans le voisinage du point
\[
x=y=0.
\]

L’équation générale de ces caractéristiques s’écrira
\[
y=kx^2,
\]
où $k$ est une constante. Dans le plan, cette équation représente une série de paraboles ayant même axe et ayant leur sommet à l’origine; sur la sphère, cette même équation représentera les intersections de la sphère avec les cônes, qui ont le centre de la sphère pour sommet et ces paraboles pour base.

Toutes ces intersections passent évidemment par le point
\[
x=y=0.
\]

\Stmt
\emph{Deuxième cas subordonné.} --- Les droites doubles du faisceau homographique sont réelles; mais deux droites conjuguées du faisceau sont situées de part et d’autre de ces deux droites doubles.

Dans ce cas, $\dfrac{\lambda_1}{\lambda_2}$ est réel et négatif, et le théorème dont nous avons parlé n’est plus applicable.

Mais MM. Briot et Bouquet ont fait voir, dans un Mémoire inséré au \emph{Journal de l’École Polytechnique}, XXXVI\textsuperscript{e} Cahier, qu’il passe par le point $(\alpha,\beta)$ deux caractéristiques et deux seulement.

Un pareil point singulier s’appellera un \emph{col}.

Soit, par exemple, à étudier dans le voisinage de l’origine des caractéristiques définies par l’équation
\[
\frac{dx}{x}=-\frac{dy}{y}.
\]

L’intégrale générale s’écrit
\[
xy=\operatorname{const.}
\]
et les seules caractéristiques qui passent par le point
\[
x=y=0
\]
\Folio{16}%
sont les deux grands cercles
\[
x=0,\qquad y=0.
\]

\Stmt
\emph{Troisième cas subordonné.} --- Les droites doubles du faisceau homographique sont imaginaires, et ce faisceau ne se réduit pas à un système de droites en involution.

Dans ce cas, $\lambda_1$ et $\lambda_2$ sont deux imaginaires conjuguées et leur rapport est imaginaire. Le théorème général s’applique et l’intégrale générale s’écrit
\[
z_1^{\lambda_1}z_2^{-\lambda_2}=\operatorname{const.},
\]
où $z_1$ et $z_2$, $\lambda_1$ et $\lambda_2$ sont imaginaires conjuguées.

Soit
\[
\begin{aligned}
z_1&=\xi+i\eta,& \lambda_1&=\gamma+i\delta,\\
z_2&=\xi-i\eta,& \lambda_2&=-\gamma+i\delta\Slp{h16a}.
\end{aligned}
\]

L’intégrale générale s’écrit alors
\[
(\xi^2+\eta^2)^\gamma\left(\frac{\xi+\eta i}{\xi-\eta i}\right)^{i\delta}=\operatorname{const}
\]

Les courbes $\xi^2+\eta^2=\operatorname{const.}$ (où $\xi$ et $\eta$ sont des séries ordonnées suivant les puissances croissantes de $x-\alpha$ et $y-\beta$, et s’annulant pour $x=\alpha$, $y=\beta$) sont évidemment des cycles qui ne se coupent en aucun point et qui forment dans la région voisine du point $(\alpha,\beta)$ un système topographique dont le point $(\alpha,\beta)$ est un sommet.

Or, si l’on remarque que les équations
\[
\xi^2+\eta^2=\mathrm{A},
\qquad
\left(\frac{\xi+i\eta}{\xi-i\eta}\right)^i=\mathrm{B}
\]
ne donnent pour $\xi$ et $\eta$, et par conséquent pour $x$ et $y$, qu’un seul système de valeurs réelles, on reconnaîtra que les caractéristiques ne coupent les cycles
\[
\xi^2+\eta^2=\mathrm{A}
\]
qu’en un seul point et que, par conséquent, ces caractéristiques ne sont autre chose que des spirales; un point qui parcourt ces spirales dans un certain sens va en se rapprochant indéfiniment de l’origine.

Un pareil point singulier s’appellera un \emph{foyer}.

Soit,
par exemple, l’équation
\[
\frac{dx}{x-y}=\frac{dy}{x+y},
\]
\Folio{17}%
dont l’intégrale générale est
\[
(x^2+y^2)\left(\frac{x+iy}{x-iy}\right)^i=\operatorname{const.}
\]

Si l’on passe aux coordonnées polaires, cette intégrale devient
\[
\rho^2e^{-2\omega}=\operatorname{const.},
\]
ce qui nous donne, dans le plan, une spirale logarithmique, et, par conséquent, sur la sphère, une spirale sphérique.

\Stmt
\emph{Quatrième cas subordonné.} --- Les droites doubles du faisceau homographique sont imaginaires et ce faisceau se réduit à un système de droites en involution.

Dans ce cas, $\lambda_1$ et $\lambda_2$ sont imaginaires conjuguées, mais leur rapport est égal à $-1$. Le théorème que nous avons rappelé au début n’est donc pas applicable en général.

Ce quatrième cas est plus particulier que les précédents et il ne se présentera pas si X et Y sont \emph{les polynomes les plus généraux de leur degré}. Bornons-nous donc à quelques remarques.

D’abord, il est impossible qu’une branche de caractéristique vienne passer par le point $\alpha$, $\beta$, puisque sa tangente devrait être précisément l’une des droites doubles de l’involution qui sont imaginaires.

Mais, d’après ce qu’on verra plus loin, toute caractéristique est un cycle ou une spirale; donc, ou bien les caractéristiques seront des spirales, et un point qui les parcourrait tournerait autour du point $(\alpha,\beta)$ en s’en rapprochant indéfiniment : le point $(\alpha,\beta)$ serait alors encore un \emph{foyer}; ou bien les caractéristiques forment un système topographique dont $(\alpha,\beta)$ est un sommet, et alors le point $(\alpha,\beta)$ est un \emph{centre}.

C’est ce qui arrive quand le théorème que nous énoncions au début est applicable, malgré la valeur négative de $\dfrac{\lambda_1}{\lambda_2}$.

En effet, dans ce cas, l’intégrale s’écrit
\[
z_1z_2=\mathrm{A},
\]
où
\[
z_1=\xi+i\eta,
\qquad
z_2=\xi-i\eta;
\]
c’est-à-dire
\[
\xi^2+\eta^2=\mathrm{A};
\]
\Folio{18}%
et les caractéristiques forment évidemment, dans ce cas, un système topographique de cycles.

Par exemple, l’équation
\[
\frac{dx}{y}=\frac{dy}{-x}
\]
a pour intégrale générale
\[
x^2+y^2=\mathrm{A}.
\]

\emph{Cas particuliers laissés de côté.} --- Dans ce qui précède, on a laissé de côté les cas particuliers où
\[
\lambda_1=\lambda_2,
\qquad
\lambda_1=0,
\]
cas qui ne se présenteront pas si X et Y sont \emph{les polynomes les plus généraux de leur degré}.

Or, pour que
\[
\lambda_1=\lambda_2,
\]
il faut et il suffit que
\[
(a_1+b_2)^2-b_1a_2+a_1b_2=0\Sic{h18a}.
\]

Dans ce cas, MM. Briot et Bouquet ont fait voir qu’une infinité de caractéristiques passent par le point $(\alpha,\beta)$, c’est-à-dire qu’on a encore affaire à un \emph{nœud}.

Les cinq cas précédents comprennent tous les points singuliers $\alpha$, $\beta$, tels que les deux courbes
\[
\mathrm{X}=0,\qquad \mathrm{Y}=0
\]
s’y coupent en un seul point et non en plusieurs points confondus. Ces points singuliers s’appelleront \emph{points singuliers de première espèce}, et l’on a vu qu’il y avait quatre sortes de pareils points : les nœuds, les cols, les foyers et les centres.

Reste à examiner les cas où
\[
\lambda_1=0
\]
et ceux où
\[
a_1=a_2=0
\]
ou
\[
b_1=b_2=0.
\]

Ces cas se présentent quand les courbes $\mathrm{X}=\mathrm{Y}=0$ se coupent en plusieurs points confondus au point $(\alpha,\beta)$.

En effet, dire que
\[
a_1=a_2=0,
\]
c’est dire que $\mathrm{X}=0$ offre un point multiple en $(\alpha,\beta)$.

\Folio{19}%
Dire que
\[
b_1=b_2=0,
\]
c’est dire que $\mathrm{Y}=0$ offre un point multiple en $(\alpha,\beta)$.

Dire que
\[
\lambda_1=0,
\]
c’est dire que
\[
\frac{a_1}{a_2}=\frac{b_1}{b_2},
\]
c’est-à-dire que les courbes $\mathrm{X}=0$, $\mathrm{Y}=0$ sont tangentes au point $(\alpha,\beta)$.

De pareils points singuliers s’appelleront \emph{points singuliers de seconde espèce}, et il est évident, d’après ce qui précède, qu’ils pourront toujours être considérés comme la limite d’un système de plusieurs points singuliers de première espèce confondus ensemble.

Les particularités que peuvent présenter de pareils points sont trop nombreuses et trop diverses pour que nous les étudiions en détail. Remarquons que de pareils points ne peuvent exister si X et Y sont les polynomes les plus généraux de leur degré.

\emph{Points situés sur l’équateur.} --- Dans ce qui précède, on a supposé implicitement que $\alpha$ et $\beta$ restent finis, c’est-à-dire que le point $(\alpha,\beta)$ n’est pas sur l’équateur.

Mais le cas où $\alpha$, $\beta$ est sur l’équateur peut se ramener aisément aux cas déjà étudiés.

Considérons d’abord un point de l’équateur non situé sur le grand cercle
\[
x=0;
\]
nous poserons
\[
x=\frac1z,
\qquad
y=\frac{t}{z}.
\]

Si l’on considère ensuite $z$ et $t$ comme les coordonnées d’un point dans un plan, ce point ne sera autre chose que la projection gnomonique du point $(x,y)$ de la sphère sur un plan parallèle au plan du grand cercle
\[
x=0.
\]

Pour le point $(\alpha,\beta)$ de la sphère, ces coordonnées $z$ et $t$ seront finies, c’est-à-dire qu’on sera ramené aux cas étudiés dans le commencement de ce Chapitre.

Si l’on voulait étudier les caractéristiques dans le voisinage de l’intersection
\Folio{20}%
de
l’équateur et du grand cercle
\[
x=0,
\]
on poserait
\[
x=\frac{t}{z},
\qquad
y=\frac1z,
\]
et l’on raisonnerait de la même manière.

\ornament

\Unit{ch3}

\ChapHead{CHAPITRE III.}{DISTRIBUTION DES POINTS SINGULIERS.}

\Stmt
\textsc{Théorème II.} --- \emph{Tout système de caractéristiques admet des points singuliers.}

\Stmt
\emph{Première hypothèse.} --- Les courbes
\[
\mathrm{X}=0,\qquad \mathrm{Y}=0
\]
se coupent en des points non situés sur l’équateur.

Dans ce cas, ces points d’intersection sont évidemment des points singuliers.

\Stmt
\emph{Deuxième hypothèse.} --- Les courbes
\[
\mathrm{X}=0,\qquad \mathrm{Y}=0
\]
se coupent en un point situé sur l’équateur.

Supposons que ce point ne soit pas sur le grand cercle
\[
x=0;
\]
nous poserons
\[
x=\frac1z,\qquad y=\frac{t}{z},
\]
et, si $m$ est le degré de celui des deux polynomes X et Y dont le degré est le plus élevé, nous poserons
\[
z^m\mathrm{X}=\mathrm{X}_1,\qquad z^m\mathrm{Y}=\mathrm{Y}_1.
\]
L’équation différentielle devient alors
\[
\frac{dz}{z\mathrm{X}_1}\Sic{h20a}=\frac{dt}{\mathrm{Y}_1-t\mathrm{X}_1};
\]
\Folio{21}%
pour $t=\alpha$, $z=0$, on a, par hypothèse,
\[
\mathrm{Y}_1=\mathrm{X}_1=0,
\]
et par conséquent
\[
z\mathrm{X}_1=0,\qquad \mathrm{Y}_1-t\mathrm{X}_1=0,
\]
c’est-à-dire que le point
\[
t=\alpha,\qquad z=0
\]
est un point singulier de l’équation proposée.

\Stmt
\emph{Troisième hypothèse.} --- Les courbes $\mathrm{X}=0$, $\mathrm{Y}=0$ ne se coupent en aucun point. Le degré de X est plus grand que celui de Y. Dans ce cas, l’un au moins des deux polynomes X et Y est de degré pair. De plus $\mathrm{Y}_1$ est divisible par $z$, de sorte que
\[
\mathrm{Y}_1=z\mathrm{Y}_2.
\]
Or il est clair que pour
\[
z=t=0,
\]
on a
\[
z\mathrm{X}_1=z\mathrm{Y}_2-t\mathrm{X}_1=0,
\]
et que par conséquent le point
\[
z=t=0
\]
est un point singulier.

\Stmt
\emph{Quatrième hypothèse.} --- Les courbes $\mathrm{X}=0$, $\mathrm{Y}=0$ ne se coupent en aucun point. Le degré de X est inférieur à celui de Y. Dans ce cas on poserait
\[
x=\frac{t}{z},\qquad y=\frac1z,
\]
et, en raisonnant comme dans le cas précédent, on ferait voir que
\[
z=t=0
\]
est un point singulier.

\Stmt
\emph{Cinquième hypothèse.} --- Les courbes $\mathrm{X}=0$, $\mathrm{Y}=0$ ne se coupent en aucun point. Le degré de X et de Y est le même.

Si, de plus, $\mathrm{X}_2$ et $\mathrm{Y}_2$ sont les termes du degré le plus élevé de X et Y, on n’a pas identiquement
\[
x\mathrm{Y}_2-y\mathrm{X}_2=0.
\]
Dans ce cas, le degré de X et de Y étant $m$, et nécessairement pair, la fonction $x\mathrm{Y}_2-y\mathrm{X}_2$ est homogène en $x$ et $y$ et de degré $m+1$, et par conséquent de degré impair.

\Folio{22}%
Elle s’annule donc, soit pour $x=0$, soit pour une certaine valeur finie de $\dfrac yx$.

Si elle s’annule pour une certaine valeur $\alpha$ de $\dfrac yx$, on aura à la fois pour
\[
t=\alpha,\qquad z=0,
\]
\[
z\mathrm{X}_1=\mathrm{Y}_1-t\mathrm{X}_1=0
\]
quand on aura posé
\[
x=\frac1z,\qquad y=\frac{t}{z},
\]
c’est-à-dire que le point
\[
t=\alpha,\qquad z=0
\]
sera un point singulier.

Si la fonction $x\mathrm{Y}_2-y\mathrm{X}_2$ s’annule pour $x=0$, on posera
\[
x=\frac{t}{z},\qquad y=\frac1z,
\]
et l’on verra, comme précédemment, que le point
\[
t=z=0
\]
est un point singulier.

\emph{Sixième hypothèse.} --- Les courbes X et Y ne se coupent en aucun point. Le degré de X est le même que celui de Y; si, de plus, $\mathrm{X}_2$ et $\mathrm{Y}_2$ sont les termes du degré le plus élevé de X et de Y, on a identiquement
\[
x\mathrm{Y}_2-y\mathrm{X}_2=0.
\]
Cette hypothèse est inadmissible.

En effet, si l’on a identiquement
\[
x\mathrm{Y}_2=y\mathrm{X}_2,
\]
$\mathrm{X}_2$ est divisible par $x$ et égal à $x\mathrm{X}_3$, $\mathrm{Y}_2$ est divisible par $y$ et égal à $y\mathrm{Y}_3$, de sorte que l’on a identiquement
\[
xy\mathrm{Y}_3=yx\mathrm{X}_3
\]
ou
\[
\mathrm{Y}_3=\mathrm{X}_3.
\]
Maintenant $\mathrm{Y}_3=\mathrm{X}_3$ est une fonction homogène de \emph{degré impair} en $x$ et en $y$; donc elle s’annule soit pour $x=0$, soit pour une certaine valeur réelle $\alpha$ de $\dfrac yx$.

Donc, soit pour $x=0$, soit pour $\dfrac yx=\alpha$, on aurait forcément
\[
\mathrm{X}_2=\mathrm{Y}_2=0,
\]
\Folio{23}%
c’est-à-dire que les courbes $\mathrm{X}=0$, $\mathrm{Y}=0$ se couperaient en un point de l’équateur, ce qui est contraire à l’hypothèse.

En résumé, des six hypothèses que l’on peut faire, la sixième est inadmissible; si l’une des cinq autres est réalisée, l’équation différentielle admet des points singuliers, soit sur l’équateur, soit hors de l’équateur.

\emph{Cas général.} --- On peut, sans nuire à la généralité, supposer :

1\textsuperscript{o} Que les polynomes X et Y sont de même degré;

2\textsuperscript{o} Que si $\mathrm{X}_2$ et $\mathrm{Y}_2$ sont les termes du degré le plus élevé de X et de Y, on n’a pas identiquement
\[
x\mathrm{Y}_2-y\mathrm{X}_2=0;
\]

3\textsuperscript{o} Que les courbes $\mathrm{X}=\mathrm{Y}=0$ ne se coupent nulle part en plusieurs points confondus et ne se coupent pas sur l’équateur;

4\textsuperscript{o} Que l’équation
\[
x\mathrm{Y}_2-y\mathrm{X}_2=0
\]
n’a pas de racines multiples.

Dans ce cas, \emph{l’équateur est toujours une caractéristique}, et tous les points singuliers sont de première espèce. De plus, on peut, sans nuire à la généralité, supposer que tous les points singuliers sont des \emph{nœuds}, des \emph{cols} et des \emph{foyers}.

\emph{Le nombre des points singuliers est évidemment pair}, puisque tout est symétrique par rapport au centre de la sphère.

Le nombre minimum des points singuliers est donc égal à $2$, et ce cas peut se présenter de deux manières :

1\textsuperscript{o} Les courbes
\[
\mathrm{X}=0,\qquad \mathrm{Y}=0
\]
ne se coupent en aucun point; mais l’équation homogène
\[
x\mathrm{Y}_2-y\mathrm{X}_2=0
\]
admet une solution réelle et une seule.

On a alors sur l’équateur deux points singuliers diamétralement opposés. Je dis que ces points singuliers sont toujours des nœuds. Pour le démontrer, il faut étudier les propriétés générales des points singuliers situés sur l’équateur.

Supposons que pour
\[
t=\alpha,\qquad z=0,
\]
on ait
\[
z\mathrm{X}_1=\mathrm{Y}_1-t\mathrm{X}_1=0
\]
et
\[
\mathrm{X}_1\gtrless0,\qquad \mathrm{Y}_1\gtrless0.
\]
\Folio{24}%
Posons
\[
t=u+\alpha,
\]
et soit
\[
\begin{aligned}
\mathrm{X}_1&=z\xi_1+\lambda_0+\lambda_1u+\lambda_2u^2+\cdots+\lambda_mu^m,\\
\mathrm{Y}_1&=z\eta_1+\mu_0+\mu_1u+\mu_2u^2+\cdots+\mu_mu^m,
\end{aligned}
\]
où $\xi_1$ et $\eta_1$ sont des polynomes entiers en $z$ et en $u$, et où les $\lambda$ et les $\mu$ sont des constantes. Il vient, en posant
\[
\begin{aligned}
\lambda_2u^2+\cdots+\lambda_mu^m&=\xi_2u^2,\\
\mu_2u^2+\cdots+\mu_mu^m&=\eta_2u^2,\\
\mathrm{X}_1&=u^2\xi_2+z\xi_1+\lambda_0+\lambda_1u,\\
\mathrm{Y}_1&=u^2\eta_2+z\eta_1+\mu_0+\mu_1u;
\end{aligned}
\]
d’où l’on tire
\[
\mathrm{Y}_1-t\mathrm{X}_1=z\theta_1+u^2\theta_2+(\mu_0-\lambda_0\alpha)+(\mu_1-\lambda_1\alpha-\lambda_0)u.
\]
où $\theta_1$ et $\theta_2$ sont des polynomes entiers en $z$ et $u$. L’équation différentielle s’écrit alors, en remarquant que l’on doit avoir $\mu_0=\lambda_0\alpha$,
\[
\frac{dz}{-z(\lambda_0+\lambda_1u+z\xi_1+u^2\xi_2)}=
\frac{du}{(\mu_1-\lambda_1\alpha-\lambda_0)u+z\theta_1+u^2\theta_2}\Slp{h24a}.
\]
Les racines de l’équation (5) sont alors
\[
-\lambda_0\quad\text{et}\quad \mu_1-\lambda_1\alpha-\lambda_0.
\]
Ces deux racines sont réelles.

Donc \emph{tout point singulier situé sur l’équateur est un nœud ou un col}. (C’est ce qu’on devait prévoir, l’équateur étant une caractéristique.)

Pour qu’il soit un nœud, il faut et il suffit que
\[
\lambda_0^2+\lambda_0\lambda_1\alpha-\lambda_0\mu_1>0.
\]
Or le premier membre de cette inégalité est précisément la valeur que prend, pour
\[
y=\alpha x,
\]
l’expression
\[
-\frac1{x^{2m}}\frac{d}{dy}(x\mathrm{Y}_2\mathrm{X}_2-y\mathrm{X}_2^2).
\]
Nous n’en changerons pas le signe en écrivant
\[
-\frac{d}{dy}\left(\frac{\mathrm{Y}_2}{\mathrm{X}_2}-\frac yx\right),
\]
\Folio{25}%
c’est-à-dire que le point singulier
\[
\frac yx=\alpha
\]
sera un col si, quand $\dfrac yx$ passe de $\alpha-\varepsilon$ à $\alpha+\varepsilon$, l’expression $\dfrac{\mathrm{Y}_2}{\mathrm{X}_2}-\dfrac yx$ passe du négatif au positif, et qu’il sera un nœud si, quand $\dfrac yx$ passe de $\alpha-\varepsilon$ à $\alpha+\varepsilon$, l’expression $\dfrac{\mathrm{Y}_2}{\mathrm{X}_2}-\dfrac yx$ passe du positif au négatif.

Cela posé, nous allons introduire une considération nouvelle qui nous rendra les plus grands services. Soit un cycle situé tout entier dans un hémisphère. Ce cycle divise la sphère en deux régions, dont l’une, située tout entière dans l’un des hémisphères, s’appellera l’\emph{intérieur du cycle}.

Si le cycle est tout entier dans le premier hémisphère, nous dirons qu’un point mobile décrit le cycle dans le sens positif s’il a constamment l’intérieur du cycle \emph{à sa gauche}; si au contraire, le cycle était dans le second hémisphère, un point décrirait le cycle dans le sens positif s’il en avait constamment l’intérieur \emph{à sa droite}.

Supposons qu’un point mobile décrive le cycle dans le sens positif et considérons les variations de l’expression $\dfrac{\mathrm{Y}}{\mathrm{X}}$. Soit $h$ le nombre de fois que cette expression saute de $-\infty$ à $+\infty$; soit $k$ le nombre de fois que cette expression saute de $+\infty$ à $-\infty$. Soit
\[
i=\frac{h-k}{2};
\]
le nombre $i$ s’appellera l’\emph{indice du cycle}.

Si l’on joint deux points A et C d’un cycle ABCDA par un arc AMC situé
\Fig{2}
\noindent tout entier à l’intérieur du cycle, le cycle ABCDA se trouve décomposé en deux cycles ABCMA, AMCDA, et l’on a
évidemment
\[
\operatorname{ind.}\mathrm{ABCDA}=\operatorname{ind.}\mathrm{ABCMA}+\operatorname{ind.}\mathrm{AMCDA},
\]
\Folio{26}%
de sorte qu’on peut ramener le calcul de l’indice d’un cycle quelconque au calcul de l’indice des différents cycles infiniment petits qui le composent.

\Stmt
\textsc{Théorème III.} --- \emph{Un cycle infiniment petit qui ne contient à son intérieur aucun point singulier a pour indice $0$.}

\Stmt
En effet, si ce cycle n’est pas coupé par la courbe $\mathrm{X}=0$,
\[
h=0,\qquad k=0,\qquad i=\frac{h-k}{2}=0.
\]
Si le cycle est coupé par la courbe $\mathrm{X}=0$, il n’est pas coupé par la courbe $\mathrm{Y}=0$; Y est toujours de même signe et X passe une fois du positif au négatif, une fois du négatif au positif; d’où
\[
h=1,\qquad k=1,\qquad i=\frac{h-k}{2}=0.
\]
De même, si la courbe $\mathrm{X}=0$ présentait à l’intérieur du cycle un point multiple d’ordre $m$, on aurait
\[
h=m,\qquad k=m,\qquad i=\frac{h-k}{2}=0.
\]

\Stmt
\textsc{Théorème IV.} --- \emph{Si un cycle infiniment petit contient à son intérieur un point singulier, son indice est égal à $\pm1$.}

\Stmt
Il est égal à $+1$ si le point singulier est un col; à $-1$ si le point singulier est un nœud ou un foyer.

En effet, posons
\[
y-\beta=\rho\sin\omega,\qquad x-\alpha=\rho\cos\omega,
\]
et supposons que l’on considère le cycle
\[
(y-\beta)^2+(x-\alpha)^2=\rho^2,
\]
$\rho$ étant une constante \emph{infiniment petite}.

Pour décrire ce cycle dans le sens positif, il faut faire varier $\omega$ depuis $0$ jusqu’à $2\pi$.

Or on a, en négligeant les infiniment petits et reprenant les notations du Chapitre précédent,
\[
\frac{\mathrm{Y}}{\mathrm{X}}=\frac{b_1+b_2\operatorname{tang}\omega}{a_1+a_2\operatorname{tang}\omega}.
\]
X s’annule deux fois, car, quand $\omega$ varie depuis $0$ jusqu’à $2\pi$,
\[
a_1+a_2\operatorname{tang}\omega
\]
\Folio{27}%
s’annule deux fois pour deux valeurs de $\omega$ que nous appellerons $\omega_0$ et $\omega_0+\pi$.

Pour $\omega=\omega_0-\varepsilon$, où $\varepsilon$ est infiniment petit, on a
\[
\operatorname{tang}\omega=\operatorname{tang}\omega_0-\zeta,
\]
où $\zeta$ est positif et infiniment petit. On a donc
\[
\frac{\mathrm{Y}}{\mathrm{X}}=\frac{b_1+b_2\operatorname{tang}\omega_0-b_2\zeta}{a_1+a_2\operatorname{tang}\omega_0-a_2\zeta}.
\]
Remarquons que $\operatorname{tang}\omega_0=-\dfrac{a_1}{a_2}$; il viendra, en négligeant $b_2\zeta$ devant $b_1+b_2\operatorname{tang}\omega_0$,
\[
\frac{\mathrm{Y}}{\mathrm{X}}=\frac{a_1b_2-a_2b_1}{a_2^2}\,\frac1\zeta.
\]
Donc, si $a_1b_2-a_2b_1<0$, $\dfrac{\mathrm{Y}}{\mathrm{X}}$ pour $\omega=\omega_0$ et pour $\omega=\omega_0+
\pi$ saute de $-\infty$ à $+\infty$, on a
\[
h=2,\qquad k=0,\qquad i=\frac{h-k}{2}=1.
\]
Si, au contraire, $a_1b_2-a_2b_1>0$, $\dfrac{\mathrm{Y}}{\mathrm{X}}$ pour $\omega=\omega_0$ et pour $\omega=\omega_0+
\pi$ saute de $+\infty$ à $-\infty$, on a
\[
h=0,\qquad k=2,\qquad i=\frac{h-k}{2}=-1.
\]
Maintenant, quelle est la condition pour que
\[
a_1b_2-a_2b_1>0?
\]
Reprenons l’équation (5) qui s’écrit
\[
(a_1-\lambda)(b_2-\lambda)-a_2b_1=0.
\]
Il est évident qu’on aura
\[
a_1b_2-a_2b_1>0,
\]
si les deux racines de l’équation sont imaginaires ou de même signe, c’est-à-dire si le point singulier est un nœud ou un foyer. On aura au contraire
\[
a_1b_2-a_2b_1<0,
\]
si les deux racines sont réelles et de signe contraire, c’est-à-dire si le point singulier est un col.

Le théorème est donc démontré.

\Stmt
\Folio{28}%
\textsc{Problème I.} --- \emph{Calculer l’indice d’un cycle situé tout entier dans l’un des hémisphères.}

\Stmt
Soient N le nombre des nœuds, F le nombre des foyers, C le nombre des cols contenus à l’intérieur du cycle.

Si l’on décompose le cycle donné en une infinité de cycles infiniment petits $y$,
\[
\begin{array}{rcl}
\text{Un nombre infini des cycles }y\text{ auront pour indice} & 0;\\
\mathrm{N}+\mathrm{F}\text{ des cycles }y & \text{»} \quad -1;\\
\mathrm{C}\text{ des cycles }y & \text{»} \quad +1.
\end{array}
\]
L’indice du cycle donné sera donc
\[
-(\mathrm{N}+\mathrm{F}-\mathrm{C}).
\]

\Stmt
\textsc{Problème II.} --- \emph{Calculer l’indice de l’équateur.}

\Stmt
Soient $2\mathrm{N}'$ le nombre des nœuds, $2\mathrm{C}'$ le nombre des cols situés sur l’équateur.

Soit $t=\dfrac yx=\operatorname{tang}\omega$.

Faisons varier $\omega$ depuis $-\dfrac\pi2$ jusqu’à $+\dfrac\pi2$, c’est-à-dire $\operatorname{tang}\omega$ depuis $-\infty$ jusqu’à $+\infty$. Tout étant symétrique par rapport au centre de la sphère,
\[
\frac{\mathrm{Y}}{\mathrm{X}}=\frac{\mathrm{Y}_2}{\mathrm{X}_2}
\]
prend pour $\omega+\pi$ la même valeur que pour $\omega$; quand on ferait varier $\omega$ depuis $+\dfrac\pi2$ jusqu’à $+\dfrac{3\pi}{2}$, $\dfrac{\mathrm{Y}}{\mathrm{X}}$ repasserait par les mêmes valeurs que quand $\omega$ variait de $-\dfrac\pi2$ à $+\dfrac\pi2$.

Donc, $\omega$ variant de $-\dfrac\pi2$ à $+\dfrac\pi2$, $\dfrac{\mathrm{Y}}{\mathrm{X}}$ sautera $\dfrac h2$ fois de $-\infty$ à $+\infty$, et $\dfrac k2$ fois de $+\infty$ à $-\infty$.

Ceci posé, si l’on considère l’expression
\[
\mathrm{H}=\frac{\mathrm{Y}_2}{\mathrm{X}_2}-\frac yx=\frac{\mathrm{Y}}{\mathrm{X}}-\operatorname{tang}\omega,
\]
pour $\omega=-\dfrac\pi2$, on a
\[
\mathrm{H}=+\infty;
\]
pour $\omega=+\dfrac\pi2$, on a
\[
\mathrm{H}=-\infty.
\]
Soient $\lambda$ le nombre de fois que H passe du négatif au positif, $\mu$ le nombre de fois que H passe du positif au négatif; on aura évidemment
\[
\mu-\lambda=1.
\]
\Folio{29}%
Or H peut passer du négatif au positif, soit par 0, ce qui correspond à un col, soit par $\infty$, ce qui correspond à l’une des valeurs des $\dfrac h2$ valeurs\Sic{h29a} de $\omega$, pour lesquelles $\dfrac{\mathrm{Y}}{\mathrm{X}}$ saute de $-\infty$ à $+\infty$.

On a donc
\[
\lambda=\mathrm{C}'+\frac h2.
\]
De même
\[
\mu=\mathrm{N}'+\frac k2,
\]
d’où
\[
\mathrm{N}'-\mathrm{C}'=1+\frac{h-k}{2}=1+i,
\]
d’où
\[
i=\mathrm{N}'-\mathrm{C}'-1.
\]

\emph{Scolie.} --- Si le nombre des nœuds situés hors de l’équateur est $2\mathrm{N}$, celui des foyers situés hors de l’équateur $2\mathrm{F}$, celui des cols situés hors de l’équateur $2\mathrm{C}$, celui des nœuds situés sur l’équateur $2\mathrm{N}'$, celui des cols situés sur l’équateur $2\mathrm{E}'$\Sic{h29b}, on a la relation
\[
\mathrm{N}'+\mathrm{N}+\mathrm{F}=\mathrm{C}+\mathrm{C}'+1.
\]
En effet, pour obtenir ce résultat, il suffit d’égaler les deux valeurs de l’indice de l’équateur obtenues dans les deux problèmes précédents.

\Stmt
\emph{Corollaire I.} --- Le nombre total des nœuds et des foyers est égal au nombre total des cols plus $2$.

\Stmt
\emph{Corollaire II.} --- Le nombre total des points singuliers est un multiple de $4$ plus $2$.

\Stmt
\emph{Corollaire III.} --- Si le nombre des points singuliers se réduit à $2$, ces points sont des nœuds et des foyers; ils sont toujours des nœuds s’ils sont sur l’équateur.

La courbe $\mathrm{X}=0$ et la courbe $\mathrm{Y}=0$ se composent d’un certain nombre de cycles. Considérons deux quelconques de ces cycles : ils se couperont en un nombre pair de points.

Soient $\alpha_0$, $\alpha_1$, \ldots, $\alpha_{2n}$\Sic{h29c} les $2n$ points d’intersection de ces deux cycles rangés d’après l’ordre où on les rencontre en parcourant l’un des deux cycles, le cycle $\mathrm{X}=0$, par exemple, dans le sens positif.

\Stmt
\textsc{Théorème V.} --- \emph{Supposons que deux points consécutifs $\alpha_k$ et $\alpha_{k+1}$ soient
\Folio{30}%
situés dans le même hémisphère : je dis que si $\alpha_k$ est un nœud ou un foyer, $\alpha_{k+1}$ est un col, ou réciproquement.}

\Stmt
Pour cela il suffit de faire voir que tout cycle qui enveloppe $\alpha_k$ et $\alpha_{k+1}$ a pour indice $0$.

En effet, soit (\textit{fig.} 3) AB l’arc du cycle $\mathrm{X}=0$, sur lequel se trouvent les points $\alpha_k$ et $\alpha_{k+1}$; soient CD et EF les arcs du cycle $\mathrm{Y}=0$ qui viennent couper AB respectivement en $\alpha_k$ et $\alpha_{k+1}$.
\Fig{3}

Il est évident que, pour le cycle ADFBECA,
\[
h=1,\qquad k=1,\qquad i=\frac{h-k}{2}=0.
\]
Supposons, au contraire, que les points $\alpha_k$ et $\alpha_{k+1}$ soient dans deux hémisphères différents.
\Fig{4}

Je dis que si $\alpha_k$ est un col, $\alpha_{k+1}$ est un col, et que si $\alpha_k$ est un nœud ou un foyer, $\alpha_{k+1}$ est un nœud ou un foyer.

\Folio{31}%
En effet, supposons que AB vienne couper l’équateur MN en H (\textit{fig.} 4). Considérons le cycle ACHFBEHDA. Ce cycle est parcouru \emph{dans les deux hémisphères} dans le sens positif.

Supposons qu’en franchissant le point A, $\dfrac{\mathrm{Y}}{\mathrm{X}}$ saute de $-\infty$ à $+\infty$; il en sera de même quand on franchira le point H ou le point B, c’est-à-dire que si
\[
\operatorname{ind.}\mathrm{ACHD}\Sic{h31a}=1,\qquad \operatorname{ind.}\mathrm{ACHFBEHDA}=2.
\]
De même, si
\[
\operatorname{ind.}\mathrm{ACHD}\Sic{h31a}=-1,\qquad \operatorname{ind.}\mathrm{ACHFBEHDA}=-2,
\]
c’est-à-dire que, dans tous les cas,
\[
\operatorname{ind.}\mathrm{ACHDA}=\operatorname{ind.}\mathrm{HFBEH}.
\]
C. Q. F. D.

\Stmt
\emph{Deuxième cas.} --- Dans tout ce qui précède, nous avons supposé que $\mathrm{X}_2$ et $\mathrm{Y}_2$ étaient de même degré, sans que
\[
x\mathrm{Y}_2-y\mathrm{X}_2
\]
soit identiquement nul.

Nous n’avons pas examiné ce qui se passerait si nous avions identiquement
\[
x\mathrm{Y}_2-y\mathrm{X}_2=0.
\]
A un certain point de vue, le cas que nous avons étudié est plus général que celui que nous avons laissé de côté.

A un autre point de vue, c’est le contraire; car deux polynomes X et Y quelconques peuvent être considérés comme des cas particuliers des polynomes
\[
\mathrm{X}+\lambda x\mathrm{Z},
\qquad
\mathrm{Y}+\lambda y\mathrm{Z},
\]
où $\lambda$ est une constante et Z un polynome de même degré que X et Y.

Nous allons donc supposer que l’on a identiquement
\[
\mathrm{X}_2=x\mathrm{Z},
\qquad
\mathrm{Y}_2=y\mathrm{Z},
\]
où Z est une fonction homogène en $x$ et $y$.

Dans ce cas, \emph{l’équateur n’est plus une caractéristique}, et par conséquent les points singuliers de l’équateur peuvent être tout aussi bien des nœuds, des foyers et des cols.

La règle qui permettait, dans le cas précédent, de trouver l’indice de l’équateur se trouve en défaut; d’ailleurs, si l’équateur contient des points singuliers, les courbes
\[
\mathrm{X}=0,
\qquad
\mathrm{Y}=0
\]
\Folio{32}%
se
coupent sur ce grand cercle, qui n’a par conséquent plus, à proprement parler, d’indice.

Supposons donc que l’équateur ne contienne pas de point singulier, et cherchons quel est l’indice de ce grand cercle.

Nous trouverons que l’on a le long de l’équateur
\[
\frac{\mathrm{Y}}{\mathrm{X}}=\frac yx,
\]
c’est-à-dire que l’indice de l’équateur sera égal à $-1$, et si l’on remarque qu’il est déjà égal à
\[
-(\mathrm{N}+\mathrm{F}-\mathrm{C}),
\]
$2\mathrm{N}$, $2\mathrm{F}$, $2\mathrm{C}$ étant le nombre des nœuds, des foyers et des cols, on reconnaîtra que l’on a
\[
\mathrm{F}+\mathrm{N}=\mathrm{C}+1,
\]
c’est-à-dire que le théorème que l’on avait démontré dans le cas précédent est encore vrai.

Supposons maintenant que l’équation\Sic{h32a} contienne des points singuliers, à savoir $2\mathrm{N}'$ nœuds, $2\mathrm{F}'$ foyers et $2\mathrm{C}'$ cols, et voyons comment on pourra tourner la difficulté.

Soit $\alpha x+\beta y+\gamma=0$ un grand cercle qui ne passe par aucun point singulier.

Posons
\[
x'=\frac{x}{\alpha x+\beta y+\gamma},
\qquad
 y'=\frac{y}{\alpha x+\beta y+\gamma};
\]
l’équation différentielle devient
\[
\frac{dx'}{\mathrm{X}'}=\frac{dy'}{\mathrm{Y}'},
\]
où $\mathrm{X}'$ et $\mathrm{Y}'$ sont des polynomes entiers en $x'$ et $y'$.

On aura pu choisir le cercle $\alpha x+\beta y+\gamma=0$, de telle façon que :

1\textsuperscript{o} Aucune réduction ne s’opérant, $\mathrm{X}'$ et $\mathrm{Y}'$ soient de même degré;

2\textsuperscript{o} Que le grand cercle $\alpha x+\beta y+\gamma=0$ ne soit pas une caractéristique, c’est-à-dire que les termes du degré le plus élevé de $y'\mathrm{X}'-x'\mathrm{Y}'$ se réduisent.

Si $a$, $b$ est un point singulier de l’équation
\[
\frac{dx}{\mathrm{X}}=\frac{dy}{\mathrm{Y}},
\]
\[
a'=\frac{a}{\alpha a+\beta b+\gamma},
\qquad
b'=\frac{b}{\alpha a+\beta b+\gamma},
\]
\Folio{33}%
sera aussi un point singulier de l’équation
\[
\frac{dx'}{\mathrm{X}'}=\frac{dy'}{\mathrm{Y}'}.
\]
Si $a$, $b$ est un nœud, un col ou un foyer, $a'$, $b'$ sera un nœud, un col ou un foyer, de sorte que les nombres des nœuds, des cols et des foyers sont $2(\mathrm{N}+\mathrm{N}')$, $2(\mathrm{C}+\mathrm{C}')$, $2(\mathrm{F}+\mathrm{F}')$ et que, se trouvant ramené au cas où l’équateur ne contenait pas de point singulier, on peut écrire
\[
\mathrm{N}+\mathrm{N}'+\mathrm{F}+\mathrm{F}'=\mathrm{C}+\mathrm{C}'+1.
\]

\ornament

\Unit{ch4}

\ChapHead{CHAPITRE IV.}{THÉORIE DES CONTACTS.}

L’étude que nous venons de faire des points singuliers va enfin nous permettre d’aborder la question des formes géométriques que peuvent affecter les caractéristiques \emph{sur toute la surface de la sphère}.

Une première considération, d’une importance capitale, est celle du nombre des points où un arc ou un cycle donné touchent une caractéristique, c’est-à-dire du nombre des contacts de cet arc ou de ce cycle.

Le nombre des contacts d’un arc ou d’un cycle \emph{algébriques} est toujours fini.

\Stmt
\emph{Remarques préliminaires.} --- On a vu qu’une courbe algébrique sans point double se compose d’un certain nombre de cycles; de même une courbe algébrique à points doubles se compose d’un certain nombre de cycles et de polycycles. Or, ces polycycles eux-mêmes peuvent être considérés comme décomposables en un certain nombre de cycles se touchant aux points doubles et présentant en ces points des points anguleux.

Ainsi la courbe
\[
x^2-y^2=(x^2+y^2)^2
\]
se compose de deux polycycles diamétralement opposés; chacun de ces polycycles se compose de deux cycles qui se touchent au point
\[
x=y=0
\]
et y présentent un point anguleux tel que l’axe\Sic{h33a} des deux tangentes soit de $90^\circ$.

\Folio{34}%
On a
vu qu’une courbe algébrique C coupe un cycle algébrique quelconque en un nombre fini et pair de points. Ceci mérite quelques explications.

Si, en un point donné, la courbe algébrique C passe de l’intérieur du cycle à l’extérieur, ou réciproquement, nous dirons que la courbe \emph{traverse} le cycle et ce point comptera pour un seul point d’intersection ou pour un nombre \emph{impair} de points d’intersection confondus. Si, au contraire, dans le voisinage d’un point donné commun à la courbe C et au cycle, la courbe C reste tout entière extérieure ou intérieure au cycle, nous dirons que la coube\Sic{h34a} \emph{touche} le cycle, et ce point comptera pour un nombre \emph{pair} de points d’intersection confondus.

Supposons, par exemple, que le cycle donné présente un point anguleux à l’origine et que son équation s’écrive
\[
0=(y-\lambda x)(y-\mu x)+\theta_3,
\]
$\theta_3$ étant un polynome ne contenant que des termes de degré $3$ et au-dessus.

Supposons qu’un point infiniment voisin de l’origine soit à l’intérieur du cycle donné toutes les fois que\Slp{h34b}
\[
x>0,\qquad (y-\lambda x)(y-\mu x)<0,
\]
et à l’extérieur si
\[
x<0\qquad\text{ou si}\qquad x>0,\qquad (y-\lambda x)(y-\mu x)>0.
\]
Soit
\[
0=y-mx+\theta_2
\]
l’équation de la courbe C, où $\theta_2$ représente un polynome, ne contenant que des termes de degré $2$ et au-dessus.

Il est aisé de voir que la courbe C traverse le cycle toutes les fois que
\[
(m-\lambda)(m-\mu)<0
\]
et le touche dans le cas contraire.

\Stmt
\textsc{Théorème VI.} --- \emph{Le nombre des contacts d’un cycle algébrique qui n’a pas de point anguleux, qui n’a pas de contact d’ordre supérieur avec une caractéristique et qui ne passe par aucun point singulier est toujours fini et pair.}

\Stmt
En effet, soit
\[
\mathrm{F}(x,y)=0
\]
\Folio{35}%
l’équation de ce cycle, on trouvera ses contacts en cherchant son intersection avec la courbe
\[
\varphi=\mathrm{X}\frac{d\mathrm{F}}{dx}+\mathrm{Y}\frac{d\mathrm{F}}{dy}=0.
\]
Cette courbe étant algébrique, ses intersections avec le cycle donné sont en nombre pair, si l’on a soin de compter pour deux intersections les points où la courbe touche le cycle. Or, en ces points, le cycle aurait, avec une caractéristique, un contact d’ordre pair, ce que nous n’avons pas supposé. Donc, il n’y a nulle part plusieurs points d’intersection confondus des courbes
\[
\varphi=0,\qquad \mathrm{F}=0.
\]
Donc, le nombre des contacts est pair. \hfill\mbox{C. Q. F. D.}

\Stmt
\emph{Remarque I.} --- Le théorème est encore vrai quand même le cycle donné a des contacts d’ordre supérieur avec une caractéristique; à la condition toutefois que l’on ait soin de compter un contact d’ordre $n$ pour $n$ contacts.

\Stmt
\emph{Remarque II.} --- Supposons maintenant que le cycle algébrique offre un point anguleux. Supposons, pour fixer les idées, que ce point anguleux soit à l’origine, que l’équation du cycle s’écrive encore
\[
0=(y-\lambda x)(y-\mu x)+\theta_3
\]
et que l’intérieur du cycle soit défini par les conditions
\[
x>0,\qquad (y-\lambda x)(y-\mu x)<0.
\]
Le polynome $\varphi$ s’écrit alors, si $\mathrm{X}_0$ et $\mathrm{Y}_0$ sont les valeurs de X et de Y pour
\[
x=y=0,
\]
\[
\varphi=\mathrm{X}_0[2\lambda\mu x-(\lambda+\mu)y]+\mathrm{Y}_0[2y-(\lambda+\mu)x]+\theta'_2,
\]
où $\theta'_2$ est un polynome ne contenant que des termes du degré $2$ et au-dessus.

Le coefficient angulaire de la tangente à l’origine à la courbe $\varphi=0$ est alors
\[
\frac{\mathrm{Y}_0(\lambda+\mu)-2\mathrm{X}_0\lambda\mu}{2\mathrm{Y}_0-\mathrm{X}_0(\lambda+\mu)},
\]
et la condition pour que la courbe $\varphi=0$ traverse le cycle, c’est que
\[
\begin{aligned}
\alpha&=[\mathrm{Y}_0(\lambda+\mu)-2\mathrm{X}_0\lambda\mu]-\lambda[2\mathrm{Y}_0-\mathrm{X}_0(\lambda+\mu)],\\
\beta&=[\mathrm{Y}_0(\lambda+\mu)-2\mathrm{X}_0\lambda\mu]-\mu[2\mathrm{Y}_0-\mathrm{X}_0(\lambda+\mu)]
\end{aligned}
\]
soient de signe contraire.

\Folio{36}%
Or, on peut écrire, en simplifiant,
\[
\alpha=(\mathrm{Y}_0-\mathrm{X}_0\lambda)(\mu-\lambda),
\qquad
\beta=(\mathrm{Y}_0-\mathrm{X}_0\mu)(\lambda-\mu);
\]
ce qui prouve que la condition pour que $\alpha$ et $\beta$ soient de signe contraire, c’est que $\mathrm{Y}_0-\mathrm{X}_0\lambda$ et $\mathrm{Y}_0-\mathrm{X}_0\mu$ soient de même signe, ou, en d’autres termes, que la condition pour que la courbe $\varphi=0$ traverse le cycle donné est que la caractéristique qui passe par l’origine ne la traverse pas.

Donc, un point anguleux comptera pour un contact, si la caractéristique qui passe en ce point ne traverse pas le cycle, et pour deux contacts dans le cas contraire.

\Stmt
\emph{Remarque III.} --- Supposons maintenant que, le cycle passant toujours par l’origine, l’origine soit un point singulier. Soient
\[
\mathrm{X}=\alpha x+\beta y+\theta_2,
\qquad
\mathrm{Y}=\alpha'x+\beta'y+\theta'_2,
\]
$\theta_2$ et $\theta'_2$ étant des polynomes dont les termes sont de degré $2$ et au-dessus. On aura
\[
\varphi=(\alpha x+\beta y)\frac{d\mathrm{F}}{dx}+(\alpha'x+\beta'y)\frac{d\mathrm{F}}{dy}
+\theta_2\frac{d\mathrm{F}}{dx}+\theta'_2\frac{d\mathrm{F}}{dy}.
\]
La courbe $\varphi=0$ passe par l’origine.

Si elle n’est pas tangente à la courbe $\mathrm{F}=0$, le point singulier devra compter pour un contact, mais si elle a avec le cycle $\mathrm{F}=0$ un contact du $n^{\text{ième}}$ ordre, le point singulier devra compter pour $n+1$ contacts.

Or, pour qu’elle soit tangente à $\mathrm{F}=0$, il faut et il suffit que, si
\[
\frac{d\mathrm{F}}{dx}+\lambda\frac{d\mathrm{F}}{dy}=0,
\]
\[
-\lambda(\alpha+\beta\lambda)+\alpha'+\beta'\lambda=0,
\]
c’est-à-dire qu’il faut et il suffit que le cycle $\mathrm{F}=0$ soit tangent à une caractéristique, puisque le coefficient angulaire $m$ de la tangente à une des caractéristiques passant par l’origine est donné par l’équation
\[
-m(\alpha+\beta m)+\alpha'+\beta'm=0.
\]
On verrait de même que le cycle $\mathrm{F}=0$ aura, à l’origine, un contact du $n^{\text{ième}}$ ordre avec la courbe $\varphi=0$, s’il a un contact du $n^{\text{ième}}$ ordre avec une des caractéristiques passant par l’origine.

\Folio{37}%
Donc, un point singulier par où passe le cycle donné, mais qui n’est pas un point anguleux, comptera pour $n+1$ contacts si le cycle a, en ce point, un contact du $n^{\text{ième}}$ ordre avec une caractéristique.

\Stmt
\emph{Remarque IV.} --- Supposons enfin que l’origine soit un point singulier et un point anguleux du cycle donné.

Soient encore
\[
\mathrm{X}=\alpha x+\beta y+\theta_2,
\qquad
\mathrm{Y}=\alpha'x+\beta'y+\theta_2\Sic{h37a},
\]
\[
\mathrm{F}=(y-\lambda x)(y-\mu x)+\theta_3,
\]
et à l’intérieur du cycle
\[
x>0,
\qquad
(y-\lambda x)(y-\mu x)<0.
\]
On aura
\[
\begin{aligned}
\varphi={}&(\alpha x+\beta y)[2\lambda\mu x-(\lambda+\mu)y]\\
&+(\alpha'x+\beta'y)[2y-(\lambda+\mu)x]+\theta'_3,
\end{aligned}
\]
$\theta'_3$ étant un polynome ne contenant que des termes du degré $3$ et au-dessus.

La courbe $\varphi=0$ présente donc à l’origine deux branches de courbe. L’origine comptera donc pour un nombre pair de contacts si ces deux branches touchent toutes deux ou traversent toutes deux le cycle, pour un nombre impair dans le cas contraire; c’est-à-dire que, pour que l’origine doive être comptée pour un nombre impair de contacts, il faut et il suffit que les deux tangentes à l’origine à la courbe $\varphi=0$ ne soient pas comprises toutes deux dans l’un des angles formés par les tangentes à l’origine à la courbe $\mathrm{F}=0$, c’est-à-dire qu’il faut et qu’il suffit que
\[
\begin{aligned}
a={}&[(\alpha'+\beta'\lambda)(\lambda+\mu)-2\lambda\mu(\alpha+\beta\lambda)]\\
&-\lambda[2(\alpha'+\beta'\lambda)-(\alpha+\beta\lambda)(\lambda+\mu)],\\
b={}&[(\alpha'+\beta'\mu)(\lambda+\mu)-2\lambda\mu(\alpha+\beta\mu)]\\
&-\mu[2(\alpha'+\beta'\mu)-(\alpha'+\beta'\mu)\Sic{h37b}(\lambda+\mu)],
\end{aligned}
\]
soient de signe contraire.

Or, on peut écrire, en simplifiant,
\[
a=[(\alpha'+\beta'\lambda)-\lambda(\alpha+\beta\lambda)](\mu-\lambda),
\]
\[
b=[(\alpha'+\beta'\mu)-\mu(\alpha+\beta\mu)](\lambda-\mu).
\]
Si le point singulier est un foyer, l’équation
\[
(\alpha'+\mu'x)-x(\alpha+\mu x)=0\Sic{h37c}
\]
n’a que des racines imaginaires. Son premier membre est donc toujours de même signe, $a$ et $b$ sont de signe contraire et le point singulier compte pour un nombre impair de contacts.

\Folio{38}%
Si le point singulier est un col ou un nœud, il compte soit pour un nombre pair, soit pour un nombre impair de contacts, selon la position des tangentes à l’origine au cycle $\mathrm{F}=0$.

\Stmt
\emph{Résumé.} --- Le nombre des contacts d’un cycle algébrique est toujours pair à la condition :

\begin{enumerate}[label=\arabic*\textsuperscript{o}]
\item Que l’on compte un contact du $n^{\text{ième}}$ ordre pour $n$ contacts;
\item Qu’un point anguleux du cycle donné soit considéré comme un ou comme deux contacts, selon que la caractéristique qui y passe y touche ou y traverse le cycle;
\item Qu’un point singulier compte pour $n+1$ contacts si le cycle a, en ce point, un contact du $n^{\text{ième}}$ ordre avec une caractéristique;
\item Qu’un foyer qui est un point anguleux du cycle donné soit compté pour un contact;
\item Qu’un col ou un nœud qui est un point anguleux du cycle donné soit compté pour un ou pour deux contacts, selon la position des tangentes au cycle au point anguleux.
\end{enumerate}

\Stmt
\emph{Corollaire.} --- Si deux arcs algébriques ont mêmes extrémités, le nombre de leurs contacts peut être de même parité ou de parité différente si les deux extrémités ne sont pas deux foyers; il est toujours de même parité si les deux extrémités sont deux foyers.

\Stmt
\textsc{Théorème VII.} --- \emph{Si, entre deux points de la sphère, on peut mener un arc} quelconque \emph{sans contact, on peut aussi mener entre ces deux points un arc} algébrique \emph{sans contact.}

\Stmt
En effet, soient
\[
x=\varphi(t),\qquad y=\psi(t)
\]
les équations de l’arc donné, où $t$ est un paramètre convenablement choisi. On aura pu choisir le paramètre de telle sorte que les extrémités de l’arc correspondent à
\[
t=0,
\qquad
t=\pi.
\]
Si l’arc donné ne coupe pas l’équateur, $x$ et $y$ restent finis quant\Sic{h38a} $t$ varie de $0$ à $\pi$; ce sont donc des fonctions finies et continues de $t$ entre ces limites, et il en est de même de leurs dérivées.

Soient $x_1$, $y_1$ et $x_2$, $y_2$ les valeurs de $x$ et de $y$ pour $t=0$ et pour $t=n$\Sic{h38b}; les
\Folio{39}%
fonctions
\[
x-x_1\cos\frac t2-x_2\sin\frac t2,
\]
\[
y-y_1\cos\frac t2-y_2\sin\frac t2
\]
sont nulles pour $t=0$ et pour $t=\pi$.

Les fonctions $x$ et $y$ peuvent donc se développer en séries convergentes en $\sin mt$, de la manière suivante :
\[
\begin{aligned}
x&=\sum_{m=1}^{m=\infty}\mathrm{A}_m\sin mt+x_1\cos\frac t2+x_2\sin\frac t2,\\
y&=\sum_{m=1}^{m=\infty}\mathrm{B}_m\sin mt+y_1\cos\frac t2+y_2\sin\frac t2;
\end{aligned}
\]
et l’on aura de même en séries convergentes
\[
\begin{aligned}
\frac{dx}{dt}&=\sum_{m=1}^{m=\infty}m\mathrm{A}_m\cos mt-\frac{x_1}{2}\sin\frac t2+\frac{x_2}{2}\cos\frac t2,\\
\frac{dy}{dt}&=\sum_{m=1}^{m=\infty}m\mathrm{B}_m\cos mt-\frac{y_1}{2}\sin\frac t2+\frac{y_2}{2}\cos\frac t2.
\end{aligned}
\]
Si l’on substitue ces valeurs à la place de $x$, $y$, $\dfrac{dy}{dt}$, $\dfrac{dx}{dt}$ dans l’expression
\[
\mathrm{X}\frac{dy}{dt}-\mathrm{Y}\frac{dx}{dt},
\]
on aura une fonction de $t$ qui, quand $t$ variera de $0$ à $\pi$, ne s’annulera pas et dont le carré restera par conséquent toujours plus grand qu’une quantité donnée $\varepsilon^2$.

Soient
\[
\mathrm{A}_\mu=\sum_{m=1}^{m=\mu}\mathrm{A}_m\sin mt+x_1\cos\frac t2+x_2\sin\frac t2,
\]
\[
\mathrm{B}_\mu=\sum_{m=1}^{m=\mu}\mathrm{B}_m\sin mt+y_1\cos\frac t2+y_2\sin\frac t2.
\]
L’arc
\[
x=\mathrm{A}_\mu,
\qquad
 y=\mathrm{B}_\mu
\]
est algébrique et a les mêmes extrémités que l’arc donné.

De plus, on aura toujours pu prendre $\mu$ assez
grand pour que $\mathrm{A}_\mu$, $\mathrm{B}_\mu$, $\dfrac{d\mathrm{A}_\mu}{dt}$,
\Folio{40}%
$\dfrac{d\mathrm{B}_\mu}{dt}$ diffèrent aussi peu que l’on veut de $\varphi(t)$, $\psi(t)$, $\dfrac{d\varphi}{dt}$, $\dfrac{d\psi}{dt}$, ou bien pour que
\[
\mathrm{X}\frac{d\mathrm{B}_\mu}{dt}-\mathrm{Y}\frac{d\mathrm{A}_\mu}{dt},
\]
où $x$ et $y$ sont remplacés dans X et Y par $\mathrm{A}_\mu$ et $\mathrm{B}_\mu$, diffère aussi peu que l’on veut de
\[
\mathrm{X}\frac{d\psi}{dt}-\mathrm{Y}\frac{d\varphi}{dt},
\]
où $x$ et $y$ sont remplacés dans X et Y par $\varphi$ et $\psi$; par exemple, pour que cette expression diffère de $\mathrm{X}\dfrac{d\psi}{dt}-\mathrm{Y}\dfrac{d\varphi}{dt}$ de moins de $\varepsilon$, pour que l’on ait toujours
\[
\mathrm{X}\frac{d\mathrm{B}_\mu}{dt}-\mathrm{Y}\frac{d\mathrm{A}_\mu}{dt}\lessgtr 0.
\]
Dans ce cas, l’arc
\[
x=\mathrm{A}_\mu,
\qquad
 y=\mathrm{B}_\mu
\]
sera à la fois algébrique et sans contact. \hfill\mbox{C. Q. F. D.}

Si l’arc donné coupait l’équateur, mais ne coupait pas le grand cercle
\[
\alpha x+\beta y+\gamma=0,
\]
on ferait un changement de variables en posant
\[
x'=\frac{x}{\alpha x+\beta y+\gamma},
\qquad
 y'=\frac{y}{\alpha x+\beta y+\gamma},
\]
et le théorème se démontrerait de la même manière.

Si l’arc donné coupait tous les grands cercles de la sphère, on le décomposerait en un certain nombre d’arcs secondaires dont aucun ne couperait tous les grands cercles de la sphère, et le théorème démontré successivement pour chacun de ces arcs secondaires le serait également pour l’arc total.

\Stmt
\textsc{Théorème VIII.} --- \emph{Si AB est un arc algébrique sans contact, si $\mathrm{A}\mathrm{A}_1$ et $\mathrm{B}\mathrm{B}_1$ sont deux arcs de caractéristiques, on peut mener de $\mathrm{A}_1$ à $\mathrm{B}_1$ un arc sans contact.}

\Stmt
En effet, soient
\[
x=\varphi(t),
\qquad
 y=\psi(t)
\]
les équations de l’arc AB, où $\varphi$ et $\psi$ sont des fonctions continues de $t$, n’ayant qu’une valeur pour chaque valeur de $t$. Soient $\alpha$ et $\beta$ les valeurs de $t$ qui correspondent aux points A et B.

A chaque valeur de $t$ correspond une caractéristique, et une seule, de telle sorte qu’à $\alpha$ et $\beta$ correspondent les caractéristiques $\mathrm{A}\mathrm{A}_1$ et $\mathrm{B}\mathrm{B}_1$. Soient $t_0$, $t_1$, $t_2$, \dots{} les valeurs de $t$ auxquelles correspondent des caractéristiques qui vont passer par un col.

\Folio{41}%
Considérons la caractéristique qui correspond à une valeur donnée de $t$; soit $s$ l’arc de cette caractéristique compté à partir du point où elle coupe l’arc AB. Les deux valeurs de $s$ et de $t$ déterminent un point de la sphère et forment pour ainsi dire un nouveau système de coordonnées. Soient
\[
\begin{array}{lll}
t=\alpha, & s=\gamma & \text{les coordonnées de } \mathrm{A}_1,\\
t=\beta,  & s=\delta & \text{les coordonnées de } \mathrm{B}_1,\\
t=t_0,    & s=s_0    & \text{les coordonnées des cols,}\\
t=t_1,    & s=s_1,   & \\
\cdots,   & \cdots.&
\end{array}
\]
Une équation
\[
s=\mathrm{F}(t).
\]
où $\mathrm{F}$ est une fonction continue de $t$, qui ne prend qu’une valeur pour chaque valeur de $t$, représente un arc de courbe continu et sans contact, toutes les fois que $t$ n’est égal ni à $t_0$, ni à $t_1$, \dots{} et si $t=t_0$, par exemple, toutes les fois que $s<s_0$.

Or, on pourra toujours choisir $\mathrm{F}$ de telle sorte que
\[
\begin{array}{ll}
\text{pour } t=\alpha, & \mathrm{F}=\gamma,\\
\text{pour } t=\beta,  & \mathrm{F}=\delta,\\
\text{pour } t=t_0,    & \mathrm{F}<s_0,\\
\text{pour } t=t_1,    & \mathrm{F}<s_1,
\end{array}
\]
c’est-à-dire que l’on peut mener de $\mathrm{A}_1$ à $\mathrm{B}_1$ un arc sans contact et par conséquent un arc algébrique sans contact. \hfill\mbox{C. Q. F. D.}

\Stmt
\textsc{Théorème IX.} --- \emph{Si AB et $\mathrm{A}_1\mathrm{B}_1$ (fig. 5) sont deux caractéristiques, si $\mathrm{A}\mathrm{A}_1$ et $\mathrm{B}\mathrm{B}_1$ sont deux arcs algébriques qui ne coupent AB et $\mathrm{A}_1\mathrm{B}_1$ en aucun autre point que A, B, $\mathrm{A}_1$ ou $\mathrm{B}_1$, les nombres des contacts de $\mathrm{A}\mathrm{A}_1$ et de $\mathrm{B}\mathrm{B}_1$ sont de même parité.}

\Fig{5}

\Folio{42}%
Soit $\mathrm{A}'$ un point assez voisin de A pour que l’arc $\mathrm{A}\mathrm{A}'$ soit sans contact et que la caractéristique $\mathrm{A}'\mathrm{B}'$ aille couper $\mathrm{B}\mathrm{B}_1$ en un point $\mathrm{B}'$ tel que $\mathrm{B}\mathrm{B}'$ soit sans contact.

Supposons de même que $\mathrm{A}'_1\mathrm{B}'_1$ soit un arc de caractéristique et que $\mathrm{A}_1\mathrm{A}'_1$, $\mathrm{B}_1\mathrm{B}'_1$ soient sans contact.

On pourra mener, d’après le théorème précédent, des arcs algébriques $\mathrm{A}\mathrm{B}'$, $\mathrm{A}'_1\mathrm{B}_1$ sans contact.

Le nombre des contacts du cycle algébrique
\[
\mathrm{A}\mathrm{B}'\mathrm{B}_1\mathrm{A}'_1\mathrm{A}
\]
doit être pair.

Or, les caractéristiques AB, $\mathrm{A}_1\mathrm{B}_1$ touchent le cycle en A et en $\mathrm{B}_1$; les caractéristiques $\mathrm{A}'\mathrm{B}'$, et $\mathrm{A}'_1\mathrm{B}'_1$ le traversent en $\mathrm{B}'$ et en $\mathrm{A}'_1$. Donc les quatre points anguleux comptent pour un nombre pair de contacts. Donc on a
\[
\begin{aligned}
&\text{nombre des contacts } \mathrm{A}\mathrm{B}' + \text{nombre des contacts } \mathrm{B}'\mathrm{B}_1\\
&\quad + \text{nombre des contacts } \mathrm{B}_1\mathrm{A}'_1 + \text{nombre des contacts } \mathrm{A}'_1\mathrm{A} \equiv 0 \pmod 2,
\end{aligned}
\]
ou, ce qui revient au même,
\[
\text{nombre des contacts } \mathrm{A}\mathrm{A}_1 + \text{nombre des contacts } \mathrm{B}\mathrm{B}_1 \equiv 0 \pmod 2.
\]
\hfill\mbox{C. Q. F. D.}

\Stmt
\textsc{Théorème X.} --- \emph{Si un arc de caractéristique qui ne passe par aucun point singulier est sous-tendu par un arc de courbe, le nombre des contacts de cet arc de courbe est impair.}

\Stmt
En effet, soit $\mathrm{F}=0$ l’équation de l’arc sous-tendant. Considérons la fonction $\mathrm{F}$; cette fonction passe, par exemple, du positif au négatif quand le point $(x,y)$, décrivant la caractéristique, passe par l’une des extrémités de l’arc sous-tendant, et du négatif au positif quand il passe par l’autre extrémité de cet arc. C’est dire que, quand le point $(x,y)$ décrit l’arc donné de caractéristique, la fonction $\mathrm{F}$ passe par un nombre impair de maxima et de minima.

Or, ces maxima et ces minima sont donnés par l’équation
\[
\varphi=\mathrm{X}\frac{d\mathrm{F}}{dx}+\mathrm{Y}\frac{d\mathrm{F}}{dy}=0;
\]
c’est dire que l’arc de caractéristique coupe en un nombre impair de points la courbe $\varphi=0$.

\Folio{43}%
Or, cette courbe, qui est algébrique, coupe en un nombre pair de points le cycle H formé par l’arc de caractéristique et l’arc sous-tendant; donc elle coupe l’arc sous-tendant en un nombre impair de points.

Donc le nombre des contacts de cet arc est impair. \hfill\mbox{C. Q. F. D.}

\Stmt
\emph{Remarque I.} --- Si l’arc de caractéristique passe par un col, comment faudra-t-il modifier le théorème?

Le col appartient évidemment à la courbe $\varphi=0$, mais il n’est un maximum ou un minimum de $\mathrm{F}$ qu’à la condition que l’arc de caractéristique présente en ce point un point anguleux.

En effet, supposons d’abord qu’il n’y ait pas de point anguleux. Les courbes $\mathrm{F}=\mathrm{F}(x_0,y_0)$ et $\varphi=0$ traverseront toutes deux, en général, le cycle H, c’est-à-dire que le col sera un point simple d’intersection du cycle et de $\varphi=0$, sans correspondre à un maximum ou à un minimum de $\mathrm{F}$.

Si, au contraire, il y a un point anguleux, l’une des courbes $\varphi=0$, $\mathrm{F}=0$\Sic{h43a} traversera le cycle H, pendant que l’autre le touchera, de telle sorte que, ou bien le col sera un point simple d’intersection de H et de $\varphi=0$, et en même temps un maximum de $\mathrm{F}$, ou bien il sera un point double de H et de $\varphi=0$ sans être un maximum de $\mathrm{F}$.

Donc, si l’arc de caractéristique passe par un col et n’y a pas de point anguleux, le nombre des contacts de l’arc sous-tendant est pair.

Si l’arc de caractéristique passe par un col et y a un point anguleux, le nombre de ces contacts est impair.

\Stmt
\emph{Remarque II.} --- On démontrerait de même que, si un arc de caractéristique ne passe par aucun point singulier, tout arc de courbe qui le sur-tend a un nombre de contacts pair.

\emph{Contacts des systèmes topographiques.} --- Si l’on considère un système topographique algébrique, les contacts de ce système formeront une courbe algébrique.

On distinguera les contacts intérieurs et extérieurs du système topographique, selon que dans le voisinage de ces contacts la caractéristique qui y passe reste intérieure ou extérieure au cycle qu’elle touche, parmi ceux du système topographique.

La courbe des contacts sera donc divisée en un certain nombre d’arcs qui seront les arcs des contacts intérieurs et ceux des contacts extérieurs.

\Folio{44}%
Ces
arcs seront séparés :

\begin{enumerate}[label=\arabic*\textsuperscript{o}]
\item Par les points singuliers;
\item Par les points où la courbe des contacts touche un des cycles du système topographique.
\end{enumerate}

\ornament
\Unit{ch5}

\ChapHead{CHAPITRE V.}{THÉORIE DES CONSÉQUENTS.}

\emph{Convention fondamentale.} --- Considérons une \emph{demi-caractéristique} quelconque; nous la prolongerons indéfiniment, si l'on peut le faire sans rencontrer un point singulier; si, au contraire, en suivant la demi-caractéristique, nous arrivons à un nœud, nous l'arrêterons à un nœud; si nous arrivons à un col, trois chemins s'ouvriront devant nous quand nous voudrons continuer à suivre la caractéristique, le premier dans le prolongement du chemin suivi jusqu'alors, les deux autres à droite et à gauche; nous conviendrons de suivre l'un des chemins de droite ou de gauche, sans \emph{jamais} prendre celui qui est directement devant nous. Par exemple, nous considérerons OB ou OD (\textit{fig.} 6) et non pas OC, comme le prolongement de AO.

\Fig{6}

De cette façon, on peut dire que dans le voisinage d'un col il y a quatre caractéristiques collées l'une contre l'autre, et ayant deux à deux une branche commune : ce sont les caractéristiques AOB, BOC, COD, DOA.

\Stmt
\emph{Définition des conséquents.} --- Soit
\[
x=\varphi(t),\qquad y=\psi(t)
\]
\Folio{45}%
un arc algébrique sans contact; $\varphi$ et $\psi$ sont des fonctions algébriques de $t$, et n'ont qu'une seule valeur pour chaque valeur de $t$. Les extrémités de l'arc correspondront aux valeurs de $t$,
\[
t=\alpha,\qquad t=\beta.
\]

Un pareil arc, sans contact, aura deux côtés que nous appellerons sa droite et sa gauche; un point \emph{infiniment voisin de l'arc} AB pourra, en effet, être à droite ou à gauche de cet arc. Par exemple, le point $m$ sera à gauche de l'arc AB (\textit{fig.} 7), le point $m'$ à droite de l'arc AB, parce qu'on ne peut passer de l'un à l'autre sans traverser l'arc AB, ou sans s'éloigner de cet arc à une distance finie, ou sans passer par un cercle de rayon infiniment petit tracé avec A ou avec B comme centre.

\Fig{7}

Ceci posé, considérons un point quelconque $\mathrm{M}_0$ de l'arc AB (\textit{fig.} 8); de ce point partent deux \emph{demi-caractéristiques}, l'une vers la gauche, l'autre vers la droite de l'arc AB; considérons celle de gauche.

\Fig{8}

Il pourra se présenter plusieurs cas :
\begin{enumerate}[label=\arabic*\textsuperscript{o}]
\item Cette demi-caractéristique peut se prolonger indéfiniment, sans qu'on rencontre de nouveau l'arc AB.
\item Cette demi-caractéristique finit en tournant autour d'un foyer, avant d'avoir rencontré de nouveau l'arc AB.
\item
\Folio{46}%
Elle aboutit à un nœud où nous devons l'arrêter, d'après la convention fondamentale, et cela avant d'avoir rencontré de nouveau l'arc AB.
\end{enumerate}

Dans ces trois premiers cas, nous dirons que \emph{le point $\mathrm{M}_0$ n'a pas de conséquent.}

\begin{enumerate}[label=\arabic*\textsuperscript{o},start=4]
\item La demi-caractéristique vient rencontrer l'arc AB en $\mathrm{M}_1$ avant d'avoir passé par un point singulier. Nous dirons alors que \emph{le point $\mathrm{M}_1$ est le conséquent du point $\mathrm{M}_0$.}
\item La demi-caractéristique aboutit à un col avant d'être arrivée à rencontrer de nouveau l'arc AB. Dans ce cas, d'après la convention fondamentale, il faut tourner soit à droite, soit à gauche, et chacun de ces deux chemins peut nous conduire ou ne pas nous conduire à rencontrer de nouveau l'arc AB. Le point $\mathrm{M}_0$ peut alors avoir $0$, $1$ ou $2$ conséquents.
\end{enumerate}

Il peut enfin arriver que la demi-caractéristique rencontre deux cols ou plus encore, et dans ce cas le point $\mathrm{M}_0$ pourrait avoir plus de deux conséquents.

Si, en partant du point $\mathrm{M}_0$, au lieu de considérer la demi-caractéristique de gauche, on avait envisagé celle de droite, on aurait pu arriver à un point $\mathrm{M}'$ situé sur l'arc AB.

\emph{Ce point $\mathrm{M}'$ s'appellera l'antécédent du point $\mathrm{M}_0$.}

Dans ces conditions, le point $\mathrm{M}_0$ sera lui-même l'antécédent de son conséquent $\mathrm{M}_1$.

Si $t_0$ et $t_1$ sont des valeurs de $t$ qui correspondent à $\mathrm{M}_0$ et à $\mathrm{M}_1$, \emph{la loi de conséquence} sera la relation qui lie $t_0$ à $t_1$.

\Stmt
\textsc{Théorème XI.} --- \emph{Si $t_0=t_1$, la caractéristique est un cycle. Si $t_0\lessgtr t_1$, la caractéristique est une spirale.}

\Stmt
En effet, la première partie de l'énoncé est une véritable tautologie. La seconde se démontre aisément de la manière suivante :

Remarquons d'abord que l'arc $\mathrm{M}_0\mathrm{D}\mathrm{M}_1$ (\textit{fig.} 9) \emph{sur-tend} l'arc $\mathrm{M}_0\mathrm{C}\mathrm{M}_1$ de la caractéristique, car il est \emph{sans contact}.

De plus, cet arc $\mathrm{M}_0\mathrm{D}\mathrm{M}_1$ ne peut rencontrer la caractéristique en aucun autre point que $\mathrm{M}_0$ et $\mathrm{M}_1$. Car des arcs tels que $\mathrm{M}_1\mathrm{F}\mathrm{M}_2$, $\mathrm{M}_0\mathrm{H}\mathrm{M}_3$ seraient \emph{sous-tendus} par les arcs $\mathrm{M}_1\mathrm{M}_2$, $\mathrm{M}_0\mathrm{M}_3$, ce qui est impossible, puisque ces arcs sont supposés \emph{sans contact}.

\Fig{9}

\Folio{47}%
Ceci posé, par le point $\mathrm{N}_0$ infiniment voisin de $\mathrm{M}_0$ et à gauche de ce dernier, on pourra mener un arc de caractéristique $\mathrm{N}_0\mathrm{E}\mathrm{N}_1$ qui viendra rencontrer l'arc $\mathrm{M}_0\mathrm{M}_1$ en un point $\mathrm{N}_1$ infiniment voisin de $\mathrm{M}_1$ et à gauche de ce dernier, car il ne pourrait passer à droite sans couper la caractéristique $\mathrm{M}_0\mathrm{C}\mathrm{M}_1$, ce qui est impossible.

Le cycle $\mathrm{N}_1\mathrm{M}_0\mathrm{N}_0\mathrm{E}\mathrm{N}_1$ ne rencontre donc la caractéristique $\mathrm{M}_0\mathrm{C}\mathrm{M}_1$ qu'en un seul point qui est $\mathrm{M}_0$. Donc, cette caractéristique est une spirale. \hfill\mbox{C. Q. F. D.}

\Stmt
\textsc{Théorème XII.} --- \emph{Toute caractéristique qui n'aboutit pas à un nœud est un cycle ou une spirale.}

\Stmt
En effet, si cette caractéristique ne rencontre aucun cycle algébrique en une infinité de points, elle est un cycle, en vertu du théorème I.

Si, au contraire, elle rencontre un cycle algébrique en une infinité de points, comme ce cycle se compose d'un nombre fini d'arcs sans contact, elle rencontrera l'un de ces arcs, et aura contact en plus d'un point\Slp{h47a}, c'est-à-dire que l'un des points d'intersection aura un conséquent.

S'il se confond avec son conséquent, la caractéristique est un cycle; s'il ne se confond pas avec son conséquent, la caractéristique est une spirale, en vertu du théorème XI.

Le théorème est donc démontré.

\Stmt
\textsc{Théorème XIII.} --- \emph{Si $\mathrm{M}_0$ ne correspond pas à une caractéristique passant par un col, et s'il a un conséquent $\mathrm{M}_1$; si $t_1=\varphi_1(t_0)$ est la loi de
\Folio{48}%
conséquence, la fonction $\varphi_1$ est holomorphe pour les valeurs de $t_0$ voisines de celle qui correspond à $\mathrm{M}_0$.}

\Stmt
En effet, nous avons supposé au début que si
\[
x=\varphi(t),\qquad y=\psi(t)
\]
sont les équations de l'arc sans contact, $\varphi$ et $\psi$ sont des fonctions holomorphes de $t$ dans le voisinage de la valeur de $t$ qui correspond à $\mathrm{M}_0$, et aussi de celle qui correspond à $\mathrm{M}_1$.

Supposons que l'on cherche une intégrale de l'équation aux différences partielles
\[
\mathrm{X}\frac{dz}{dx}+\mathrm{Y}\frac{dz}{dy}=0,
\]
qui soit assujettie à se réduire identiquement à $t_0$, quand on y fait
\[
x=\varphi(t_0),\qquad y=\psi(t_0).
\]

Cette intégrale représente une surface qui passe par la courbe gauche,
\[
x=\varphi(z),\qquad y=\psi(z).
\]

Dans le voisinage du point $\mathrm{M}_0$, cette intégrale est holomorphe en $x$ et en $y$; car l'arc
\[
x=\varphi(t_0),\qquad y=\psi(t_0)
\]
ne touche pas une caractéristique.

Elle sera de même holomorphe en $x$ et en $y$ tout le long de la caractéristique qui passe par le point $\mathrm{M}_0$, à moins que cette caractéristique ne passe par un point singulier. Or, nous avons supposé que cette caractéristique allait passer par le point $\mathrm{M}_1$ sans avoir rencontré aucun point singulier. Dans le voisinage du point $\mathrm{M}_1$, $z$ est donc fonction holomorphe de $x$ et de $y$; et, si l'on y fait
\[
x=\varphi(t_1),\qquad y=\psi(t_1),
\]
$z$ devient fonction holomorphe de $t_1$ dans le voisinage de la valeur de $t_1$, qui correspond à $\mathrm{M}_1$.

Or, $z$ n'est autre chose que $t_0$. Donc, $t_0$ est fonction holomorphe de $t_1$. On démontrerait identiquement, de la même manière, que $t_1$ est fonction holomorphe de $t_0$ dans le voisinage de la valeur de $t_0$ qui correspond à $\mathrm{M}_0$.

\Stmt
\emph{Corollaire I.} --- La fonction $t_1=\varphi_1(t_0)$, qui exprime la loi de conséquence,
\Folio{49}%
ne peut offrir de discontinuité que pour les valeurs de $t_0$ qui correspondent à des caractéristiques passant par des cols.

\Stmt
\emph{Corollaire II.} --- Si l'on divise l'arc sans contact AB en arcs partiels, tels que tous les points de chacun de ces arcs aient un conséquent, ou qu'aucun n'en ait, les extrémités de ces arcs partiels seront des points ayant pour conséquent une extrémité de l'arc sans contact AB, ou correspondant à des caractéristiques passant par des cols.

\Stmt
\emph{Corollaire III.} --- Si les extrémités de l'arc sans contact correspondent aux valeurs
\[
t=\alpha,
\qquad
 t=\beta;
\]
si, pour aucune valeur de $t$ telle que
\[
\alpha<t<\beta,
\]
la caractéristique correspondante ne passe pas par un col\Sic{h49a};

si, pour toutes les valeurs de $t$, telles que ($\alpha_1$ et $\beta_1$ étant des constantes données), on ait
\[
\alpha<\alpha_1<t<\beta_1<\beta,
\]
la caractéristique correspondante est un cycle;

les caractéristiques qui correspondent à une valeur \emph{quelconque} de $t$ comprise entre $\alpha$ et $\beta$ sont \emph{toutes} des cycles.

\Stmt
\textsc{Théorème XIV.} --- \emph{La valeur de $\dfrac{dt_1}{dt_0}$ est toujours positive.}

\Stmt
En effet, soit AB l'arc sans contact (\textit{fig.} 11\Sic{h49b}), soit $\mathrm{M}_0\mathrm{M}_1$ une caractéristique,

\Fig{10}
\noindent soit $\mathrm{N}_0$ un point infiniment voisin de $\mathrm{M}_0$ et situé à droite de ce point. Soit $\mathrm{N}_0\mathrm{N}_1$ la caractéristique qui passe par ce point. Le point $\mathrm{N}_1$ est infiniment voisin de $\mathrm{M}_1$;
\Folio{50}%
je dis qu'il est à droite de ce point. Car, pour qu'il fût à gauche, il faudrait que la caractéristique $\mathrm{N}_0\mathrm{N}_1$ sortît du cycle $\mathrm{M}_0\mathrm{H}\mathrm{M}_1\mathrm{N}_0\mathrm{M}_0$ quand on la prolonge au delà de $\mathrm{N}_1$, c'est-à-dire que l'arc de caractéristique $\mathrm{N}_0\mathrm{N}_1$ fût sous-tendu par l'arc $\mathrm{N}_0\mathrm{N}_1$, ce qui est impossible, puisque cet arc est sans contact.

\emph{Étude de la courbe de conséquence.} --- Si l'on considère les quantités $t_0$ et $t_1$ comme les coordonnées d'un point, la loi de conséquence
\[
t_1=\varphi_1(t_0)
\]
représente une courbe. Cette courbe est comprise tout entière dans le carré
\[
\begin{array}{ll}
t_0=\alpha, & t_1=\alpha,\\
t_0=\beta, & t_1=\beta.
\end{array}
\]

\Stmt
\emph{Premier cas.} --- A aucune valeur de $t$ comprise entre $\alpha$ et $\beta$ ne correspond de caractéristique allant passer par un col.

Dans ce cas, la courbe de conséquence est continue; elle ne rencontre qu'en un point les parallèles aux axes; en suivant la courbe dans un certain sens convenable, on va constamment en s'éloignant de ces deux axes.

C'est dire que si KLCD est le carré (\textit{fig.} 11)
\[
\begin{array}{ll}
t_0=\alpha, & t_1=\alpha,\\
t_0=\beta, & t_1=\beta,
\end{array}
\]
la courbe présente des formes telles que
\[
\mathrm{AB},\quad \mathrm{CD},\quad \mathrm{EF},\quad \mathrm{GH}.
\]

\Fig{11}

Elle représentera la forme CD quand les valeurs $\alpha$ et $\beta$ de $t_0$ correspondront à des cycles, pendant qu'aucune valeur de $t_0$ comprise entre $\alpha$ et $\beta$ ne correspondra à un cycle.

\Stmt
\Folio{51}%
\emph{Deuxième cas.} --- Supposons qu'à certaines valeurs de\Sic{h51a} $\gamma_0$, $\gamma'_0$, \ldots{} de $t_0$ comprises entre $\alpha$ et $\beta$ correspondent des caractéristiques allant passer par un col;

que, de plus, aux valeurs $\alpha$ et $\beta$ correspondent des cycles; qu'à aucune valeur intermédiaire ne corresponde un cycle :

De tous les cols partent quatre branches de caractéristiques; certaines de ces branches viennent rencontrer l'arc sans contact donné; d'autres ne le font pas.

Supposons d'abord que toutes celles de ces branches qui viennent rencontrer l'arc sans contact donné partent d'un seul et même col :

1\textsuperscript{o} Il est impossible que les quatre branches issues d'un même col aillent rencontrer l'arc sans contact. Soit, en effet, AB (\textit{fig.} 12) l'arc sans contact

\Fig{12}
\noindent donné. Soit C le col donné; soient $\mathrm{C}\mathrm{M}_0$, $\mathrm{C}\mathrm{M}_1$, $\mathrm{C}\mathrm{N}_0$, $\mathrm{C}\mathrm{N}_1$ les quatre branches de caractéristiques qui partent de ce col, de telle façon que $\mathrm{M}_1\mathrm{C}\mathrm{M}_0$, $\mathrm{N}_1\mathrm{C}\mathrm{N}_0$ ne forment pas de point anguleux.

D'après le théorème X, remarque I, la portion $\mathrm{M}_0\mathrm{M}_1$ de l'arc AB sous-tend la caractéristique $\mathrm{M}_0\mathrm{C}\mathrm{M}_1$.

Les deux arcs $\mathrm{A}\mathrm{M}_0$, $\mathrm{M}_1\mathrm{B}$ sont donc d'un même côté du cycle $\mathrm{M}_0\mathrm{M}_1\mathrm{C}\mathrm{M}_0$; appelons ce côté du cycle \emph{l'extérieur du cycle}. Les deux branches de courbe $\mathrm{C}\mathrm{N}_0$, $\mathrm{C}\mathrm{N}_1$ sont l'une à l'extérieur, l'autre à l'intérieur du cycle $\mathrm{M}_0\mathrm{M}_1\mathrm{C}\mathrm{M}_0$. Soit $\mathrm{C}\mathrm{N}_1$ celle qui est à l'intérieur; elle ne pourrait rencontrer l'arc AB qu'entre $\mathrm{M}_0$ et $\mathrm{M}_1$, et du même côté que les branches de courbe $\mathrm{C}\mathrm{M}_0$, $\mathrm{C}\mathrm{M}_1$, de telle sorte que l'arc algébrique $\mathrm{M}_1\mathrm{N}_1$ sous-tendrait l'arc de caractéristique $\mathrm{M}_1\mathrm{C}\mathrm{N}_1$, ce qui est impossible d'après le théorème X.

\Stmt
\emph{Remarque I.} --- L'hypothèse que nous avons faite en commençant est donc absurde. \hfill\mbox{C. Q. F. D.}

2\textsuperscript{o} Il peut se faire que trois des branches issues d'un même col aillent
\Folio{52}%
rencontrer l'arc sans contact. Dans ce cas, ou bien il y a un point qui a deux conséquents et les points situés entre ces deux conséquents n'ont pas d'antécédent; ou bien il y a un point qui a deux antécédents, et les points situés entre ces deux antécédents n'ont pas de conséquent.

De telle façon que la courbe de conséquence affecte soit la forme CHFD, soit la forme CABD (\textit{fig.} 13).

\Fig{13}

3\textsuperscript{o} Il ne peut se faire que deux ou une seulement des branches issues d'un même col aillent rencontrer l'arc sans contact.

En effet, supposons d'abord qu'il y ait deux branches de caractéristiques $\mathrm{C}\mathrm{M}_0$ et $\mathrm{C}\mathrm{M}_1$ qui rencontrent AB, et que $\mathrm{M}_0\mathrm{C}\mathrm{M}_1$ (\textit{fig.} 14) présente un point anguleux

\Fig{14}
\noindent en C. Un point infiniment voisin de $\mathrm{M}_0$ aura un conséquent s'il est à droite de $\mathrm{M}_0$, et n'en aura pas s'il est à gauche. Donc, d'après le corollaire II du théorème XIII, les points de l'arc $\mathrm{M}_0\mathrm{A}$ n'auront donc pas de conséquent. Un point infiniment voisin de A n'aurait donc pas de conséquent, ce qui est absurde puisque A est son propre conséquent. De même, si l'on supposait que $\mathrm{M}_1\mathrm{C}\mathrm{M}_0$ ne présente pas de point anguleux, ou que $\mathrm{C}\mathrm{M}_1$ ne rencontre pas l'arc AB, on arriverait à ce résultat absurde qu'un point infiniment voisin de A n'a pas de conséquent. Les hypothèses faites au début sont donc également absurdes. \hfill\mbox{C. Q. F. D.}

\Folio{53}%
Nous n'examinerons pas en détail les cas où les branches de caractéristiques qui viennent rencontrer l'arc sans contact sont issues de plusieurs cols différents. La discussion se ferait d'après les mêmes principes, elle serait seulement plus longue. Citons seulement quelques exemples de combinaisons possibles\Slp{h53a}.

1\textsuperscript{o} \emph{Courbe} CABD (\emph{fig}. 15). --- L'arc sans contact est rencontré par deux

\Fig{15}
\noindent branches de caractéristiques issues d'un premier col $\lambda$ et par deux branches issues d'un second col $\mu$. Ces deux systèmes de deux branches de caractéristiques présentent chacun un point anguleux, l'un en $\lambda$, l'autre en $\mu$.

Si l'on fait varier $t_0$ depuis $\alpha$ jusqu'à la valeur qui correspond au point A et à la caractéristique qui passe en $\lambda$, on a un conséquent; ensuite $t_0$ variant depuis la valeur qui correspond au point A jusqu'à celle qui correspond au point B et à la caractéristique qui passe en $\mu$, on n'a plus de conséquent; et l'on en a un de nouveau quand $t_0$ varie depuis la valeur qui correspond à B jusqu'à $\beta$.

\ornament
\Unit{ch6}

\ChapHead{CHAPITRE VI.}{THÉORIE DES CYCLES LIMITES.}

D'après ce que nous avons vu plus haut, les caractéristiques peuvent se diviser en quatre catégories :
\begin{enumerate}[label=\arabic*\textsuperscript{o}]
\item Les cycles;
\item
\Folio{54}%
Les spirales que l'on peut suivre indéfiniment dans les deux sens sans aboutir à un nœud ou sans tourner autour d'un foyer, et sans revenir au point de départ;
\item Les caractéristiques que l'on peut suivre indéfiniment dans un sens sans rencontrer un nœud ou se rapprocher d'un foyer, mais qui, dans l'autre sens, aboutissent à un nœud ou se rapprochent indéfiniment d'un foyer;
\item Celles qui aboutissent de part et d'autre à un nœud ou à un foyer.
\end{enumerate}

D'après les mêmes principes, les \emph{demi-caractéristiques} se divisent en quatre catégories :
\begin{enumerate}[label=\arabic*\textsuperscript{o}]
\item Les cycles;
\item Les demi-spirales que l'on suit sur un arc infini sans arriver à un nœud ou à un foyer et sans revenir au point de départ;
\item Les demi-caractéristiques qui aboutissent à un nœud;
\item Celles qui tournent indéfiniment autour d'un foyer.
\end{enumerate}

D'après le théorème I, les demi-caractéristiques de la seconde catégorie rencontrent certains cycles algébriques, et par conséquent certains arcs algébriques sans contact en une infinité de points.

Soit AB un de ces arcs algébriques sans contact.

Soit $\mathrm{M}_0$ (\emph{fig}. 16) le point d'où est issue la demi-caractéristique considérée.

\Fig{16}

Soit $\mathrm{M}_1$ le conséquent de $\mathrm{M}_0$, et supposons que $\mathrm{M}_1$ soit à droite de $\mathrm{M}_0$.

Soient $\mathrm{M}_2$ le conséquent de $\mathrm{M}_1$, $\mathrm{M}_3$ celui de $\mathrm{M}_2$, etc.; $\mathrm{M}_2$ sera à droite de $\mathrm{M}_1$, $\mathrm{M}_3$ sera à droite de $\mathrm{M}_2$, etc.

En général, $\mathrm{M}_{n+1}$ sera à droite de $\mathrm{M}_n$, et comme, quelque grand que soit $n$, $\mathrm{M}_n$ est toujours sur l'arc AB, $\mathrm{M}_n$ tendra vers une limite quand $n$ augmentera indéfiniment. Soit H cette limite.

\Folio{55}%
Le conséquent de $\mathrm{M}_n$, quand $n$ est infiniment grand, est infiniment rapproché de $\mathrm{M}_n$. Donc H est son propre conséquent; donc la caractéristique qui passe par H est un cycle; nous l'appellerons \emph{cycle limite} de la demi-caractéristique donnée. On peut suivre sur la caractéristique qui passe par $\mathrm{M}_0$ un arc assez grand pour se rapprocher autant que l'on veut du point H.

Soit HK un arc de la caractéristique qui passe par le point H. Soit CD un arc algébrique passant par K.

On pourra prendre $n$ assez grand pour que l'arc de caractéristique issu de $\mathrm{M}_n$ aille rencontrer CD.

Supposons, par exemple, que l'arc issu de $\mathrm{M}_2$ aille rencontrer CD en $\mathrm{N}_2$. L'arc issu de $\mathrm{M}_3$ ira rencontrer CD en $\mathrm{N}_3$, ... l'arc issu de $\mathrm{M}_n$, en un point $\mathrm{N}_n$.

$\mathrm{N}_3$ sera à droite de $\mathrm{N}_2$, ..., $\mathrm{N}_{n+1}$ sera à droite de $\mathrm{N}_n$. De sorte que la demi-caractéristique donnée rencontrera CD en une infinité de points $\mathrm{N}_2$, $\mathrm{N}_3$, ..., $\mathrm{N}_n$, et que $\mathrm{N}_n$ tendra vers K quand $n$ augmentera indéfiniment.

En résumé, toute demi-caractéristique de la seconde catégorie a un cycle limite.

Tout arc algébrique, si petit qu'il soit, qui coupe ce cycle, coupe la demi-caractéristique en une infinité de points.

On peut trouver un point de la demi-caractéristique qui soit aussi rapproché qu'on voudra d'un point quelconque de son cycle limite.

Soit AB (\emph{fig}. 17) un arc algébrique sans contact. Supposons qu'à aucun

\Fig{17}
\noindent point M situé entre A et B ne corresponde une caractéristique allant passer par un col; qu'au point $\mathrm{M}_0$ corresponde un cycle limite, et qu'à aucun point M différent de $\mathrm{M}_0$, situé entre A et B, ne corresponde un cycle limite. Toute caractéristique qui rencontre AB aura pour cycle limite le cycle qui passe par $\mathrm{M}_0$.

Si l'on considère un cycle limite C (\emph{fig}. 18) qui ne passe pas par un col et qui passe par un point $\mathrm{M}_0$, on pourra mener par $\mathrm{M}_0$ un arc algébrique AB assez petit pour qu'il soit sans contact; pour qu'entre A et $\mathrm{M}_0$ ou entre $\mathrm{M}_0$ et B il n'y ait aucun point auquel corresponde une caractéristique passant par un col ou un cycle limite. Toutes les caractéristiques qui rencontrent AB ont alors C
\Folio{56}%
pour cycle limite, de sorte que C est le cycle limite de deux séries de caractéristiques situées l'une à l'intérieur du cycle, l'autre à l'extérieur.

Voyons ce qui se passe quand C va passer par un col.

\Fig{18}

Soient H le col, HA, HB, HC, HD les quatre branches de caractéristiques issues de ce col. Supposons que deux de ces branches, HA et HB par exemple, aillent aboutir à un même point M, de façon à former un cycle HAMBH; ce cycle sera toujours cycle limite de courbes telles que $\alpha\alpha$; l'inspection de la figure le démontre (\emph{fig}. 19).

\Fig{19}

Considérons, au contraire, la courbe $\beta\beta$; il est aisé de voir que, si les branches de courbe HC, HD ne vont pas aboutir en un même point N, le cycle HAMBH n'est pas cycle limite de $\beta\beta$.

Si, au contraire, HC et HD vont se réunir en N, $\beta\beta$ a pour cycle limite le polycycle
\[
\mathrm{HAMBHDNCH}.
\]

\Stmt
\Folio{57}%
\textsc{Théorème XV.} --- \emph{A l'intérieur et à l'extérieur d'un cycle limite quelconque, il y a toujours au moins un foyer ou un nœud.}

\Stmt
Pour démontrer ce théorème nous allons appeler \emph{tangences d'un cycle} les points où il touche un des grands cercles $x=\mathrm{const.}$

Les tangences seront directes si, dans le voisinage du point de contact, le grand cercle tangent reste à l'extérieur du cycle. Elles seront inverses dans le cas contraire.

Nous démontrerons ensuite les deux lemmes suivants :

\Stmt
\textsc{Lemme I.} --- \emph{Si les points d'intersection de l'équateur avec le grand cercle $x=0$, points que nous appellerons $m$, $m'$, sont tous deux à l'extérieur d'un cycle, l'excès du nombre des tangences directes de ce cycle sur le nombre de ses tangences inverses est de 2.}

\Stmt
Si les points $m$, $m'$ sont tous deux à l'intérieur du cycle, cet excès est de $-2$.

Si les points $m$, $m'$ sont l'un à l'extérieur, l'autre à l'intérieur, cet excès est de 0.

En effet, on peut passer d'un cycle quelconque A à un autre cycle également quelconque B par voie de déformation continue, c'est-à-dire en passant du cycle A à un cycle qui en diffère infiniment peu, A$'$, et ensuite par une série de cycles C infiniment peu différents les uns des autres, on arrivera à un cycle B$'$, infiniment peu différent de B.

Dans ces déformations successives, une tangence directe ne se transformera jamais en une tangence inverse, ni une tangence inverse en une tangence directe, car cela ne pourrait avoir lieu que si l'un des grands cercles $x=\mathrm{const.}$ devenait osculateur à l'un des cycles; dans ce cas, ce serait que deux tangences, l'une directe et l'autre inverse, seraient venues à se confondre, et, dans ce cas, elles disparaîtraient en général pour un des cycles infiniment voisins de C.

L'excès qu'il s'agit d'évaluer dans ce lemme ne peut se modifier dans ces déformations continues du cycle que si deux des tangences viennent à se confondre, puis à disparaître. Or cela peut arriver dans deux cas :

1\textsuperscript{o} Quand l'un des cycles C vient à passer par l'un des points $m$, $m'$; mais nous supposerons : 1\textsuperscript{o} que les points $m$, $m'$ sont tous deux à l'intérieur de A et tous deux à l'extérieur de B\Sic{h57a}; 2\textsuperscript{o} ou que les points $m$, $m'$ sont tous deux à l'extérieur
\Folio{58}%
de A et à l'extérieur de B; 3\textsuperscript{o} ou que $m$ soit à l'extérieur de A et de B pendant que $m'$ est à l'intérieur de ces deux cycles; et, par conséquent, on aura pu toujours choisir la série des cycles C qui permettent de passer du cycle A au cycle B, de telle sorte qu'aucun des cycles C ne passe ni par $m$, ni par $m'$.

2\textsuperscript{o} Cela peut arriver encore si l'un des cycles C devient osculateur à l'un des cercles $x=\mathrm{const.}$ Mais, dans ce cas, c'est une tangence directe et une tangence inverse qui se confondent et disparaissent. L'excès à évaluer n'est donc pas modifié.

Donc cet excès est le même pour A et pour B.

Mais supposons que A soit un cycle convexe quelconque, et B le cycle donné.

L'excès en question sera de 2 pour A si $m$ et $m'$ sont à l'extérieur de A; il sera de $-2$ s'ils sont tous deux à l'intérieur, et 0 s'ils sont l'un à l'intérieur et l'autre à l'extérieur.

L'excès en question sera donc, pour B, de 2, de $-2$ et de 0 dans les mêmes conditions.

Le lemme est donc démontré.

\Stmt
\textsc{Lemme II.} --- \emph{Si l'on parcourt un cycle de manière à avoir toujours l'intérieur à sa gauche et que l'on observe les variations du coefficient angulaire $\frac{dy}{dx}$, on observera qu'à chaque tangence directe, $\frac{dy}{dx}$ sautera de $+\infty$ à $-\infty$ si l'on est dans le premier hémisphère, et de $-\infty$ à $+\infty$ si l'on est dans le second hémisphère, et que c'est le contraire pour les tangences inverses.}

\emph{Démonstration du théorème.} --- Supposons d'abord que le cycle limite considéré soit tel que les deux points $m$ et $m'$ soient d'un même côté de ce cycle, côté que nous appellerons l'\emph{extérieur du cycle}.

Soient :

$\nu$ le nombre des nœuds et des foyers contenus à l'intérieur du cycle;

$\nu'$ le nombre des nœuds et des foyers situés à l'extérieur du cycle;

$\gamma$ et $\gamma'$ le nombre des cols situés à l'intérieur et à l'extérieur de ce cycle.

On a
\[
\nu+\nu'-\gamma-\gamma'=2.
\]

Le cycle coupe l'équateur en un certain nombre de points, de telle façon
\Folio{59}%
qu'on peut le partager en un certain nombre de cycles secondaires situés les uns tout entiers dans le premier hémisphère, les autres tout entiers dans le second hémisphère, et formés à l'aide d'arcs du cycle primitif et d'arcs de l'équateur.

Supposons, pour fixer les idées, que le cycle donné soit le cycle ALDKCGBHA, qui coupe l'équateur aux points A, B, C, D (\emph{fig}. 20). Le cycle se décompose

\Fig{20}
\noindent en trois cycles secondaires :
\[
\mathrm{AEBHA},\qquad \mathrm{CFDKC},\qquad \mathrm{CGBEALDFC}.
\]

Or, d'après le théorème IV, on a
\[
-(\nu-\gamma)=\operatorname{ind.}\mathrm{AEBHA}+\operatorname{ind.}\mathrm{CFDKC}+\operatorname{ind.}\mathrm{CGBEALDFC}.
\]

Soient, maintenant, $\alpha$, $\alpha'$, $\alpha''$, $\alpha'''$ le nombre des tangences directes des arcs AHB, CKD, CGB, ALD; $\beta$, $\beta'$, $\beta''$, $\beta'''$ le nombre de leurs tangences inverses; soient $\lambda$ et $\lambda'$ le nombre de fois que $\frac{\mathrm{Y}}{\mathrm{X}}$ saute de $-\infty$ à $+\infty$ quand on parcourt les arcs AEB et CFD; $\mu$ et $\mu'$ le nombre de fois que $\frac{\mathrm{Y}}{\mathrm{X}}$ saute de $+\infty$ à $-\infty$ quand on parcourt les arcs AEB et CFD; on a, en vertu du lemme II et en remarquant que tout le long du cycle donné on a
\[
\frac{dy}{dx}=\frac{\mathrm{Y}}{\mathrm{X}},
\]
\[
\begin{aligned}
2\operatorname{ind.}\mathrm{AEBHA}&=-\alpha+\lambda-\mu+\beta,\\
2\operatorname{ind.}\mathrm{CFDKC}&=-\alpha'+\lambda'-\mu'+\beta',\\
2\operatorname{ind.}\mathrm{CGBEAL}\Sic{h59a}&=-\alpha''-\alpha'''+\beta''+\beta'''-\lambda-\lambda'+\mu+\mu'.
\end{aligned}
\]
d'où
\[
-(2\nu-2\gamma)=\beta+\beta'+\beta''+\beta'''-\alpha-\alpha'-\alpha''-\alpha''',
\]
\Folio{60}%
ou, d'après le lemme I,
\[
-(2\nu-2\gamma)=-2,\qquad \nu-\gamma=1.
\]
On a donc aussi
\[
\nu'-\gamma'=1,
\]
d'où
\[
\nu>0,\qquad \nu'>0.
\]
\hfill\mbox{C. Q. F. D.}

Dans les cas où les points $m$, $m'$ sont de part et d'autre du cycle, la difficulté est facile à tourner. En effet, on trouvera toujours sur la sphère deux points diamétralement opposés qui soient d'un même côté du cycle, et il suffira d'un changement de variables pour retomber sur le cas précédent.

Si l'on ne trouve pas sur la sphère deux points diamétralement opposés qui soient d'un même côté du cycle, c'est que les points du cycle sont deux à deux diamétralement opposés, c'est-à-dire que le cycle est symétrique à lui-même par rapport au centre de la sphère, et alors le théorème est évident par lui-même.

\Stmt
\textsc{Théorème XVI.} --- \emph{Un cycle algébrique qui passe par tous les nœuds et par tous les foyers rencontre tous les cycles limites.}

\Stmt
En effet, soit un cycle limite C quelconque; il contient certains nœuds et certains foyers à son intérieur, certains nœuds et certains foyers à l'extérieur.

Il y a donc des points du cycle algébrique donné qui sont à l'extérieur de C, et d'autres qui sont à l'intérieur, c'est-à-dire que le cycle algébrique donné rencontre C. \hfill\mbox{C. Q. F. D.}

\Stmt
\emph{Corollaire.} --- Tout cycle algébrique qui passe par tous les nœuds et par tous les foyers rencontre toutes les caractéristiques.

\Stmt
\textsc{Théorème XVII.} --- \emph{Les cycles limites sont en nombre fini, pourvu qu'aucun d'eux ne passe par un col.}

\Stmt
En effet, faisons passer un cycle algébrique C par tous les nœuds et par tous les foyers. Soient
\[
x=\varphi(t),\qquad y=\psi(t)
\]
les équations de ce cycle C.

Ce cycle C, rencontrant tous les cycles limites, aurait une infinité de points d'intersection avec ces cycles limites, si ceux-ci étaient en nombre infini. Il y aurait donc un point de ce cycle C autour duquel ces points d'intersection
\Folio{61}%
seraient infiniment rapprochés, c'est-à-dire que si
\[
t_1=\varphi_1(t_0)
\]
est la loi de conséquence d'un certain arc sans contact du cycle C, il y aura une certaine valeur $\tau$ de $t_0$, telle que, $t_0$ variant de $\tau-\varepsilon$ à $\tau+\varepsilon$, $t_1$ devienne un nombre infini de fois égal à $t_0$.

Mais, si $\tau$ ne correspond pas à une caractéristique passant par un col, $\varphi(t_0)$\Sic{h61a} est holomorphe pour $t_0=\tau$, et l'on ne peut donc avoir une infinité de fois ($t_0$ variant de $\tau-\varepsilon$ à $\tau+\varepsilon$)
\[
t_0=\varphi(t_0)\Sic{h61a}.
\]

Cela ne peut arriver non plus si $\tau$ ne correspond pas à un cycle limite.

Donc on ne peut avoir une infinité de cycles limites que si l'un d'eux va passer par un col.

\emph{Théorie des anneaux limites.} --- Soit encore un cycle algébrique C passant par tous les nœuds et par tous les foyers. On peut y découper un certain nombre d'arcs sans contact contenant tous les points qui correspondent à des cycles limites et ne contenant aucun des points qui correspondent à des caractéristiques passant par des cols.

Soit $t_1=\varphi(t_0)$ la loi de conséquence de l'un de ces arcs, et supposons que l'on fasse varier $t_0$ depuis $\alpha$ jusqu'à $\beta$; que les points $t_0=\alpha$, $t_0=\beta$ aient deux

\Fig{21}
\noindent conséquents $t_1=\alpha'$, $t_1=\beta'$. Soit $\mathrm{A}_1$ le point de l'arc sans contact qui correspond à $t_0=\tau$. Supposons que l'on considère le point de la sphère qui se trouve sur la caractéristique qui passe par $\mathrm{A}_1$, et qui est séparé de $\mathrm{A}_1$ par un arc $s$ de caractéristique, et qu'on fasse correspondre à ce point un point du plan qui ait pour
coordonnées $s$ et $\tau$ (\emph{fig}. 21).

\Folio{62}%
A l'arc sans contact correspondront :

1\textsuperscript{o} Le segment de la droite $s=0$ compris entre les points
\[
\tau=\alpha,\qquad \tau=\beta,\qquad \mathrm{soit}\quad \mathrm{AB}\ (\textit{fig.}\ 21);
\]

2\textsuperscript{o} Un certain arc de courbe CD, défini par l'équation
\[
s=\lambda(\tau),
\]
$\lambda(\tau)$ étant la longueur de la caractéristique passant par $\mathrm{A}_1$ qu'il faut parcourir avant de rencontrer de nouveau l'arc sans contact.

Un point quelconque de l'arc sans contact sera représenté par un point $\mathrm{B}_i$ du segment AB et par un point $\mathrm{D}_i$ de l'arc CD. Tout arc de courbe allant de $\mathrm{D}_i$ à $\mathrm{B}_i$ représente un cycle; ce cycle sera sans contact si l'arc de courbe $\mathrm{D}_i\mathrm{B}_i$ n'est tangent à aucune des droites $\tau=\mathrm{const.}$

Or il est clair qu'on peut joindre par des droites A et C, E et D\Sic{h62a}, puis sillonner le quadrilatère mixtiligne ABCD par des arcs de courbe qui ne sont tangents à aucune des droites $\tau=\mathrm{const.}$ et qui ne se coupent en aucun point.

\Stmt
\emph{Conséquence.} --- Autour d'un cycle limite quelconque se trouve une région annulaire qui est limitée par deux cycles sans contact que nous appellerons \emph{cycles frontières}, et qui est sillonnée de cycles sans contact qui ne se coupent en aucun point.

Ces régions annulaires s'appelleront \emph{anneaux limites} et seront en nombre fini.

Autour des nœuds et des foyers, on peut également tracer une série de cycles sans contact s'enveloppant mutuellement, de sorte que les nœuds et les foyers ont aussi leurs anneaux limites.

Nous avons implicitement supposé qu'aucun cycle limite ne passait par un col, car nous avons envisagé sur le cycle algébrique C des arcs sur lesquels se trouvaient tous les points auxquels correspondent des cycles limites, et ne se trouvait aucun des points auxquels correspondent des caractéristiques passant par des cols.

Supposons maintenant qu'un cycle limite aille passer par un col; nous savons que deux cas peuvent se présenter :

1\textsuperscript{o} Une pareille caractéristique n'est cycle limite que des caractéristiques qui lui sont suffisamment voisines et qui sont situées à l'intérieur du cycle (voir \emph{fig}. 19). Dans ce cas, on découpera sur le cycle C un arc sans contact, limité
\Folio{63}%
au point qui correspond au cycle limite qui passe par un col, et ne contenant aucun autre point correspondant à une caractéristique passant par un col et, raisonnant comme dans le cas général, on fera voir que le cycle qui passe par un col a également un anneau limite, mais dont il est lui-même le cycle frontière.

2\textsuperscript{o} Les cycles HAMBH, HCNDH (\emph{fig}. 19) sont cycles limites des caractéristiques situées à l'intérieur de ces cycles pendant que le polycycle HAMBHDNCH est cycle limite des caractéristiques extérieures.

Raisonnant comme dans le premier cas particulier, on verrait que chacun de ces trois cycles a un anneau limite, dont il est lui-même le cycle frontière; de sorte que ces trois anneaux limites forment par leur juxtaposition une seule région annulaire.

\emph{Régions interannulaires.} --- Les cycles frontières divisent la sphère en deux catégories de régions : 1\textsuperscript{o} les anneaux limites que nous venons d'étudier; 2\textsuperscript{o} les régions interannulaires.

Un mobile parcourant une caractéristique d'une vitesse uniforme et partant d'un point situé dans une région interannulaire ira, après un temps fini, traverser un cycle frontière pour passer dans un anneau limite.

\Fig{22}

Car les régions interannulaires ne contiennent ni nœud, ni foyer, ni aucun point des cycles limites.

Je dis que les régions interannulaires sont, comme les anneaux limites, sillonnées par des cycles sans contact. En effet, supposons, pour fixer les idées,
\Folio{64}%
qu'une région interannulaire soit limitée par trois cycles frontières A, B, C et divisée en deux parties, sillonnées, la première par des caractéristiques allant de A en B, la seconde par des caractéristiques allant de A en C. Les deux parties de la région devront être séparées par une caractéristique allant passer par un col D (\emph{fig}. 22). Soient $\alpha \mathrm{D}$, $\alpha'\mathrm{D}$, $\beta \mathrm{D}$, $\beta'\mathrm{D}$ les quatre branches de caractéristiques issues de D.

Soit $\tau$ un paramètre quelconque définissant un point $\lambda_1$ du cycle A. Soient $(x,y)$ un point d'une caractéristique issue de $\lambda_1$, et $s$ l'arc de caractéristique qui sépare $(x,y)$ de $\lambda_1$. Représentons le point de la sphère $(x,y)$ par le point du plan dont les coordonnées sont $s$ et $\tau$. La droite $\mathrm{A}_1\mathrm{C}_1\mathrm{B}_1$ ($s=0$) (\emph{fig}. 23)

\Fig{23}
\noindent représentera le cycle A; $\mathrm{A}_1$ et $\mathrm{B}_1$ représenteront le point $\alpha$; $\mathrm{C}_1$ représentera le point $\alpha'$; les arcs $\mathrm{E}_4\mathrm{E}_3$, $\mathrm{E}_2\mathrm{E}_1$ représenteront respectivement les cycles B et C; $\mathrm{D}_1$, $\mathrm{D}_2$, $\mathrm{D}_3$ représenteront le point D; $\mathrm{E}_4$ et $\mathrm{E}_3$ représenteront $\beta$; $\mathrm{E}_2$ et $\mathrm{E}_1$ représenteront $\beta'$. D'ailleurs, on aura
\[
\mathrm{E}_4\mathrm{D}_3=\mathrm{E}_3\mathrm{D}_1,\qquad
\mathrm{E}_2\mathrm{D}_1=\mathrm{E}_1\mathrm{D}_2,\qquad
\mathrm{A}_1\mathrm{D}_3=\mathrm{B}_1\mathrm{D}_2.
\]

Les arcs de courbe $\alpha\beta\gamma$, $\delta\varepsilon$, $\zeta\theta$, où l'on a
\[
\begin{array}{lll}
\mathrm{A}_1\alpha<\mathrm{A}_1\mathrm{D}_3, & \beta\mathrm{C}_1<\mathrm{D}_1\mathrm{C}_1, & \mathrm{A}_1\alpha=\mathrm{B}_1\gamma,\\
 & \varepsilon\mathrm{C}_1>\mathrm{D}_1\mathrm{C}_1, & \varepsilon\mathrm{D}_1=\delta\mathrm{D}_3,\\
 & \zeta\mathrm{C}_1>\mathrm{D}_1\mathrm{C}_1, & \theta\mathrm{D}_2=\zeta\mathrm{D}_1,
\end{array}
\]
représentent des cycles, et ces cycles seront sans contact si les arcs $\alpha\beta\gamma$, $\delta\varepsilon$, $\zeta\theta$ n'ont pas de tangente parallèle à l'axe des $s$. Or il est clair qu'on peut sillonner le polygone mixtiligne $\mathrm{A}_1\mathrm{B}_1\mathrm{E}_1\mathrm{E}_2\mathrm{E}_3\mathrm{E}_4$ d'arcs satisfaisant à cette
\Folio{65}%
condition. Donc on peut sillonner la région interannulaire de cycles sans contact, ce qui permet d'énoncer le théorème suivant :

\Stmt
\textsc{Théorème XVIII.} --- \emph{Il existe toujours un système topographique formé de cycles sans contact, de polycycles sans contact et de cycles limites. Ce système topographique sillonne toute la surface de la sphère. Les fonds et les sommets sont les nœuds et les foyers de l'équation donnée. Les cols sont les cols de l'équation donnée.}

\Stmt
La connaissance de ce système topographique permet de discuter complètement les formes affectées par les courbes que définit l'équation différentielle donnée. On le comprendra mieux, d'ailleurs, par les exemples qui vont suivre.

\ornament

\Unit{ch7}

\ChapHead{CHAPITRE VII.}{EXEMPLES DE DISCUSSIONS COMPLÈTES.}

\emph{Premier exemple.} --- Soit (\emph{fig}. 24) l'équation
\[
\frac{dy}{xy-1}=\frac{dx}{1-x^2-y^2}.
\]

On peut remarquer d'abord que les courbes $\mathrm{X}=0$, $\mathrm{Y}=0$, qui sont l'une
\[
xy=1,
\]
l'autre
\[
x^2+y^2=1,
\]
ne se coupent en aucun point, ni en dehors de l'équateur, ni sur l'équateur.

Si, de plus, $\mathrm{X}_2$ et $\mathrm{Y}_2$ sont les termes du second degré de $\mathrm{X}$ et de $\mathrm{Y}$, on a
\[
\mathrm{X}_2=-(x^2+y^2),\qquad \mathrm{Y}_2=xy,
\]
\[
x\mathrm{Y}_2-y\mathrm{X}_2=y(2x^2+y^2).
\]

L'expression $x\mathrm{Y}_2-y\mathrm{X}_2$ ne s'annule que pour $y=0$.

Donc l'équation ne présente aucun point singulier en dehors de l'équateur, et sur l'équateur même elle en a deux qui sont à l'intersection de l'équateur avec le grand cercle $y=0$, et qui sont évidemment des nœuds.

L'équateur, passant par tous les points singuliers, rencontre tous les cycles limites; mais, comme c'est une caractéristique et qu'elle ne passe par aucun col, elle ne peut rencontrer aucune autre caractéristique en aucun autre point qu'aux deux nœuds N et N$'$; elle ne rencontre donc aucun cycle limite : donc
\Folio{66}%
il n'y a pas de cycle limite; donc toutes les caractéristiques partent de N pour aller aboutir en N$'$.

La figure 24 représente la projection stéréographique du premier hémisphère.

\Fig{24}

NBN$'$B\Sic{h66a} est l'équateur; NN$'$ sont les nœuds; NAN$'$, NA$'$N$'$ sont des caractéristiques.

\emph{Deuxième exemple.} --- Soit (\emph{fig}. 25) l'équation
\[
\frac{dy}{5xy-5}=\frac{dx}{x^2+y^2-1}.
\]

Ici encore les courbes $\mathrm{X}=0$, $\mathrm{Y}=0$ ne se coupent pas, mais l'expression $x\mathrm{Y}_2-y\mathrm{X}_2$ se réduit à
\[
y(4x^2-y^2),
\]
de sorte qu'elle s'annule pour
\[
y=0,\qquad y=2x,\qquad y=-2x.
\]
C'est dire :
\begin{enumerate}[label=\arabic*\textsuperscript{o}]
\item Qu'en dehors de l'équateur il n'y a pas de point singulier;
\item Que sur l'équateur il y a six points singuliers, dont quatre nœuds et deux cols.
\end{enumerate}

En posant
\[
x=\frac1z,\qquad y=\frac tz,
\]
\Folio{67}%
l'équation devient
\[
\frac{dz}{z(-1-t^2+z^2)}
=
\frac{dt}{t(4-t^2)-z^2(5-t)}.
\]

Faisons successivement $t=0$, $t=2$, $t=-2$; le coefficient de $z$ dans le dénominateur de $dz$ sera toujours négatif.

\Fig{25}

Considérons la différentielle du dénominateur de $dt$ par rapport à $t$; elle sera
\[
\begin{array}{ll}
\text{Négative} & \text{pour }t=-2,\\
\text{Positive} & \text{pour }t=0,\\
\text{Négative} & \text{pour }t=2.
\end{array}
\]

Donc les points $z=0$, $t=\pm2$ sont des nœuds; le point $z=t=0$ est un col.

La figure représente encore la projection stéréographique du premier hémisphère : A et B sont les deux cols; C, D, E, F, les quatre nœuds.

Le système topographique des cycles sans contact a pour fonds et pour sommets C, D, E, F; pour cols A et B.

Considérons maintenant le grand cercle
\[
x=2.
\]
En aucun point de ce grand cercle qui se projette en GH on n'a
\[
x^2+y^2=1,
\]
ni par conséquent $dx=0$. C'est donc un cycle sans contact. Donc, si C est un
\Folio{68}%
fond du système topographique des cycles sans contact, E est également un fond pendant que D et F sont des sommets.

Les lignes tracées en traits pleins sur la figure représentent alors le système topographique des cycles sans contact. D'ailleurs, on ferait voir, comme dans le premier exemple, qu'il n'y a pas de cycle limite.

Les caractéristiques issues de C iront donc aboutir soit en F, soit en D, et la région occupée par les caractéristiques allant de C en F sera séparée de celle qui est occupée par les caractéristiques allant de C en D, par une caractéristique allant de C en A.

Il y a donc une caractéristique allant de C en A, s'il y en a allant de C en D. Dans ce cas, il y en a également une allant de D en B.

Nous nous trouvons donc en présence de deux hypothèses :
\[
\begin{array}{r|c|c}
& \text{\emph{Première hypothèse.}} & \text{\emph{Deuxième hypothèse.}}\\[0.2em]
\text{Une infinité de caractéristiques allant}\ldots &
\begin{array}{c}\text{de C en F}\\\text{de C en D}\\\text{de E en D}\end{array}&
\begin{array}{c}\text{de C en F}\\\text{de E en F}\\\text{de E en D}\end{array}\\[1em]
\text{Une caractéristique allant}\ldots &
\begin{array}{c}\text{de C en A}\\\text{de D en B}\end{array}&
\begin{array}{c}\text{de E en A}\\\text{de F en B}\end{array}
\end{array}
\]

Pour décider entre ces deux hypothèses, remarquons que l'arc de grand cercle $y=0$, qui va de A en B, est un arc sans contact. La caractéristique issue du point A ne peut donc le couper. Elle est donc tout entière dans l'un des deux quarts de sphère AOBCGF, AOBDHE.

Dans le voisinage du point A, l'équation différentielle s'écrit
\[
z\frac{dt}{dz}
=\frac{4t-t^3-5z^2+tz^2}{-1-t^2+z^2}
=-4t+5z^2-5tz^2+5t^3+\varphi_4,
\]
$\varphi_4$ représentant une série commençant par les termes du quatrième degré en $z$ et en $t$; d'où nous tirons\Slp{h68a}
\[
t=-\frac52 z^2+z^3\theta\ldots,
\]
$\theta$ étant une fonction holomorphe en $z$.

\Folio{69}%
Donc, dans le voisinage du point A, la caractéristique qui passe par ce point passe par des points correspondant à $t<0$, c'est-à-dire que la caractéristique est dans le quart de sphère AFGCBO. Elle est donc tout entière dans ce quart de sphère; elle ne peut donc aboutir au nœud E; elle aboutit donc au nœud C. C'est la première hypothèse qui doit être adoptée, et les caractéristiques présentent les formes représentées en trait plein\Sic{h69a} sur la figure 25.

\emph{Troisième exemple.} --- Soit (\emph{fig}. 26) l'équation
\[
\frac{dx}{x(x^2+y^2-1)-y(x^2+y^2+1)}
=
\frac{dy}{y(x^2+y^2-1)+x(x^2+y^2+1)}.
\]

Il n'y a qu'un point singulier dans chaque hémisphère; c'est le point
\[
x=y=0
\]
qui est un foyer.

Il n'y a aucun point singulier sur l'équateur, qui est une caractéristique et qui est par conséquent un cycle limite.

\Fig{26}

Considérons le système topographique des cercles qui ont leur centre à l'origine, c'est-à-dire des cycles
\[
x^2+y^2=\mathrm{const.}
\]

La courbe des contacts de ce système topographique est
\[
(x^2+y^2)(x^2+y^2-1)\Sic{h69b},
\]
c'est-à-dire que tous ces cercles sont des cycles sans contact, excepté le cercle
\Folio{70}%
de
rayon 1 qui est un cycle limite. Il n'y a pas d'autre cycle limite. Le système des caractéristiques présente donc l'aspect de la figure 26.

\emph{Quatrième exemple.} --- Soit (\emph{fig}. 27) l'équation
\[
\begin{aligned}
&\frac{dx}{x(x^2+y^2-1)(x^2+y^2-9)-y(x^2+y^2-2x-8)}\\[0.3em]
&\qquad =\frac{dy}{y(x^2+y^2-1)(x^2+y^2-9)+x(x^2+y^2-2x-8}\Sic{h70a}.
\end{aligned}
\]

On voit qu'il y a trois points singuliers :
\begin{enumerate}[label=\arabic*\textsuperscript{o}]
\item Le point O
\[
x=y=0;
\]
\item Les points A et B d'intersection des cercles
\[
x^2+y^2-9=0,\qquad x^2+y^2-2x-8=0.
\]
\end{enumerate}

Le point O est un foyer; le point A est un nœud; le point B est un col. On verrait, comme dans l'exemple précédent, que l'équateur est un cycle limite\Slp{h70b}; que les cercles qui ont l'origine pour centre sont des cycles sans contact, excepté les cercles
\[
x^2+y^2-1=0,
\]
\[
x^2+y^2-9=0,
\]
qui sont des caractéristiques.

\Fig{27}

\Folio{71}%
Le premier, qui ne passe par aucun point singulier, est un cycle limite; le second passe par un nœud et par un col.

Il y a donc trois catégories de caractéristiques : les premières tournent autour du foyer O (\emph{fig}. 27) et ont pour cycle limite
\[
x^2+y^2-1=0;
\]
les secondes aboutissent au nœud A et ont pour cycle limite
\[
x^2+y^2-1=0;
\]
les troisièmes aboutissent au nœud A et ont pour cycle limite l'équateur.

Comme caractéristiques exceptionnelles, on a :
\begin{enumerate}[label=\arabic*\textsuperscript{o}]
\item L'équateur;
\item Le cercle $x^2+y^2=1$;
\item Le cercle $x^2+y^2=9$;
\item Une caractéristique partant du col B et ayant pour cycle limite l'équateur;
\item Une caractéristique partant du col B et ayant pour cycle limite
\[
x^2+y^2=1.
\]
\end{enumerate}

Un point mobile qui, si $t$ représente le temps, se meut d'après la loi
\[
\frac{dx}{dt}=x(x^2+y^2-1)(x^2+y^2-9)-y(x^2+y^2-2x-8),
\]
\[
\frac{dy}{dt}=y(x^2+y^2-1)(x^2+y^2-9)+x(x^2+y^2-2x-8)
\]
ne pourra sortir du cercle
\[
x^2+y^2=1
\]
s'il se trouve à l'intérieur de ce cercle.

\emph{Cinquième exemple.} --- Soit (\emph{fig}. 28) l'équation
\[
\frac{dx}{\mathrm{AC}-\mathrm{B}}=\frac{dy}{\mathrm{BC}+\mathrm{A}},
\]
où
\[
\mathrm{A}=x(2x^2+2y^2+1),
\]
\[
\mathrm{B}=y(2x^2+2y^2-1),
\]
\[
\mathrm{C}=(x^2+y^2)^2+x^2-y^2+0{,}1.
\]

Les points singuliers nous sont donnés par les équations
\[
\mathrm{AC}-\mathrm{B}=0,
\]
\[
\mathrm{BC}+\mathrm{A}=0;
\]
\Folio{72}%
d'où
\[
\mathrm{A}=\mathrm{B}=0.
\]

Ils sont donc au nombre de trois, dans chaque hémisphère, à savoir :
\begin{enumerate}[label=\arabic*\textsuperscript{o}]
\item Deux foyers
\[
x=0,\qquad y=\pm\frac1{\sqrt2};
\]
\item Un col
\[
x=y=0.
\]
\end{enumerate}

\Fig{28}

Si nous considérons les courbes
\[
\mathrm{F}=(x^2+y^2)^2+x^2-y^2=\mathrm{const.},
\]
leurs contacts nous seront donnés par l'équation
\[
\frac{d\mathrm{F}}{dx}(\mathrm{AC}-\mathrm{B})+\frac{d\mathrm{F}}{dy}(\mathrm{BC}+\mathrm{A})=0.
\]
Or
\[
\mathrm{A}=\frac12\frac{d\mathrm{F}}{dx},\qquad \mathrm{B}=\frac12\frac{d\mathrm{F}}{dy};
\]
l'équation précédente devient donc
\[
(\mathrm{A}^2+\mathrm{B}^2)\mathrm{C}=0,
\]
ou
\[
\mathrm{C}=0.
\]

\Folio{73}%
Mais la courbe $\mathrm{C}=0$ est elle-même une des courbes
\[
\mathrm{F}=\mathrm{const.}
\]

Toutes les courbes $\mathrm{F}=\mathrm{const.}$ sont donc formées de cycles sans contact, excepté la courbe $\mathrm{C}=0$, qui est formée de cycles limites.

L'équateur est aussi un cycle limite.

Il reste à construire les courbes algébriques
\[
(x^2+y^2)^2+x^2-y^2=\mathrm{K}.
\]

Pour $\mathrm{K}<-\frac14$, la courbe est entièrement imaginaire.

Pour $\mathrm{K}=-\frac14$, elle se réduit aux deux points singuliers
\[
x=0,\qquad y=\pm\frac1{\sqrt2}.
\]

Pour $0>\mathrm{K}>-\frac14$, elle se compose de deux cycles.

Il en est ainsi, en particulier, de la courbe $\mathrm{C}=0$, qui se compose de deux cycles limites.

Pour $\mathrm{K}=0$, elle se réduit à un polycycle ayant un point double à l'origine.

Pour $\mathrm{K}>0$, elle se compose d'un seul cycle.

Le système des caractéristiques présente donc la forme qui est indiquée par la figure 28.

\ornament

\Unit{ch8}

\ChapHead{CHAPITRE VIII.}{RECHERCHE DES CYCLES SANS CONTACT.}

La facilité avec laquelle se discutent complètement les exemples précédents est due à deux causes. En premier lieu, les cycles limites étant algébriques, le système topographique des cycles sans contact et des cycles limites est lui-même algébrique; en second lieu, la forme même de l’équation différentielle permet de trouver immédiatement ce système topographique; mais il est évident que cela n’aura pas lieu en général.

Quand les cycles limites ne sont pas algébriques, une discussion complète est évidemment impossible; car on ne pourra jamais trouver en termes finis l’équation des cycles limites. Mais on peut arriver à diviser la sphère : 1\textsuperscript{o} en
\Folio{74}%
régions acycliques, où l’on est certain de n’avoir aucun point d’aucun cycle limite; 2\textsuperscript{o} en régions monocycliques, où se trouvent tous les points d’un des cycles limites et où l’on n’a aucun des points d’aucun autre cycle limite.

Une pareille séparation des cycles limites sera toujours possible quand les cycles limites seront en nombre fini.

Dans ce qui va suivre, nous supposerons : 1\textsuperscript{o} qu’il n’y a que deux points singuliers situés en dehors de l’équateur et que, par conséquent, ces deux points sont des foyers ou des nœuds; 2\textsuperscript{o} que ces deux points ont pour coordonnées
\[
x=y=0.
\]
Dans les cas où il y aurait plus de deux points singuliers, la discussion serait plus longue et plus compliquée.

Dans le cas auquel nous nous restreignons, il n’y a qu’un nombre fini de cycles limites; de sorte que la séparation de ces cycles est toujours possible.

Nous ne considérerons que ce qui se passe dans le premier hémisphère. En effet, tout se passe de même de l’autre côté de l’équateur, qui est en général un cycle limite.

Nous diviserons cet hémisphère :
\begin{enumerate}[label=\arabic*\textsuperscript{o}, leftmargin=3em]
\item En régions acycliques, qui ne peuvent être traversées par aucun cycle limite;
\item En régions monocycliques, qui contiennent un cycle limite tout entier, et ne sont traversées par aucun autre;
\item En régions cycliques, qui contiennent \emph{certainement} un cycle limite tout entier, et sont \emph{peut-être} traversées par un ou plusieurs autres cycles limites;
\item En régions douteuses, qui contiennent \emph{peut-être} un cycle limite tout entier, \emph{peut-être} plusieurs, et qui \emph{peut-être} ne sont traversées par aucun cycle limite.
\end{enumerate}

On poussera la discussion en cherchant à étendre les régions acycliques de façon à resserrer les cycles limites dans des régions monocycliques de moins en moins étendues, et à faire disparaître les régions cycliques et les régions douteuses. On pourra, si l’on veut, terminer la discussion, quand il n’y aura plus que des régions acycliques et monocycliques; on pourra aussi la pousser plus loin, de façon à étendre encore les régions acycliques et à y tracer un plus grand nombre de cycles sans contact.

\Folio{75}%
\emph{Méthode générale.} --- Considérons une fonction algébrique
\[
\mathrm{F}_1(x,y):
\]
\begin{enumerate}[label=\arabic*\textsuperscript{o}, leftmargin=3em]
\item Qui reste toujours finie et déterminée, ainsi ques es\Sic{h75a} dérivées, quand $x$ et $y$ prennent des valeurs réelles et finies, et devienne infinie quand $x$ ou $y$ sont infinis;
\item Qui soit nulle pour $x=y=0$, et positive toutes les fois que $x$ ou $y$ sont différents de 0;
\item Dont les dérivées du premier ordre ne s’annulent à la fois que si
\[
x=y=0;
\]
\item Telle que, pour $x=y=0$, on ait l’inégalité
\[
\left(\frac{d^2\mathrm{F}_1}{dx\,dy}\right)^2\left(\frac{d\mathrm{X}}{dy}-\frac{d\mathrm{Y}}{dx}\right)^2
-4\frac{d\mathrm{X}}{dx}\frac{d\mathrm{Y}}{dy}\frac{d^2\mathrm{F}_1}{dx^2}\frac{d^2\mathrm{F}_1}{dy^2}<0\Slp{h75b};
\]
\item Telle que la courbe
\[
\mathrm{X}\frac{d\mathrm{F}_1}{dx}+\mathrm{Y}\frac{d\mathrm{F}_1}{dx}\Sic{h75c}=0
\]
ne coupe pas l’équateur.
\end{enumerate}

L’équation
\[
\mathrm{F}_1=\mathrm{K}_1,
\]
où $\mathrm{K}_1$ est une constante quelconque, représente un système topographique ayant pour sommet l’origine et dont l’équateur est un cycle.

La courbe des contacts dont l’équation est
\[
\mathrm{X}\frac{d\mathrm{F}_1}{dx}+\mathrm{Y}\frac{d\mathrm{F}_1}{dy}=0
\]
ne coupe pas l’équateur, en vertu de la cinquième condition, et a à l’origine un point isolé, en vertu de la quatrième condition.

Les cycles $\mathrm{F}_1=\mathrm{K}$\Sic{h75d} sont donc sans contact si $\mathrm{K}_1$ est très petit et s’il est très grand. Faisons varier $\mathrm{K}_1$ depuis 0 jusqu’à $+\infty$, et supposons, par exemple, que pour
\[
\begin{array}{ll}
0<\mathrm{K}_1<\alpha, & \text{le cycle }\mathrm{F}_1=\mathrm{K}_1\text{ soit sans contact;}\\
\alpha<\mathrm{K}_1<\beta, & \text{» ne soit pas sans contact;}\\
\beta<\mathrm{K}_1<\gamma, & \text{» soit sans contact;}\\
\gamma<\mathrm{K}_1<\delta, & \text{» ne soit pas sans contact;}\\
\delta<\mathrm{K}_1<+\infty & \text{» soit sans contact.}
\end{array}
\]

Alors les régions de la sphère, définies par les inégalités
\[
0<\mathrm{F}_1<\alpha,
\qquad
\beta<\mathrm{F}_1<\gamma,
\qquad
\delta<\mathrm{F}_1<+\infty,
\]
\Folio{76}%
seront acycliques; les régions définies par les inégalités
\[
\alpha<\mathrm{F}_1<\beta,
\qquad
\gamma<\mathrm{F}_1<\delta
\]
seront douteuses.

Premier problème. --- \emph{Reconnaître si une région douteuse est cyclique.}

Pour cela, nous allons donner un moyen de reconnaître si dans une région douteuse passe un nombre pair ou impair de cycles limites. Il est clair que, si l’on trouve que le nombre des cycles limites qui traversent une région douteuse est impair, c’est que cette région est cyclique. Pour résoudre le problème que nous nous sommes proposé, il est nécessaire d’introduire une notion nouvelle.

Soit ABC un arc d’un cycle sans contact, soit EBD un arc du grand cercle $y=0$. Soient (\emph{fig}. 29) EB la portion de cet arc qui est située à l’extérieur du cycle ABC;

\Fig{29}
\noindent BD la portion qui est située à l’intérieur; BC la portion de l’arc ABC qui serait à droite d’un observateur ayant les pieds sur la sphère en B et regardant du côté de E; BA la portion qui serait à la gauche de cet observateur. Nous dirons que le cycle ABC est positif, par rapport à l’arc de grand cercle $y=0$, quand la caractéristique qui passe en B est située dans l’angle EBC, en FB par exemple, et qu’il est négatif quand cette caractéristique est située dans l’angle EBA, en F$'$B par exemple.

Ceci posé, remarquons que, si l’on fait varier le cycle ABC, ce cycle change de signe : 1\textsuperscript{o} toutes les fois qu’il devient un cycle limite; 2\textsuperscript{o} toutes les fois que EB est tangent à FB.

Maintenant nous sommes en état de résoudre le problème proposé. A cet effet, considérons la région douteuse comprise entre les
cycles
\[
\mathrm{F}_1=\alpha,
\qquad
\mathrm{F}_1=\beta.
\]
\Folio{77}%
Soient A et B les points où l’arc de grand cercle $y=0$ rencontre ces cycles. Soit $\lambda$ le nombre des cycles limites compris dans la région douteuse; soit $\mu$ le nombre des contacts du grand cercle $y=0$ compris entre A et B; soit $\nu$ un nombre qui est pair si les cycles $\mathrm{F}_1=\alpha$, $\mathrm{F}_1=\beta$ sont de même signe, impair dans le cas contraire; soit $\theta$ le nombre de fois que les cycles sans contact du système topographique défini au théorème XVIII changent de signe quand on passe du cycle $\mathrm{F}_1=\alpha$ au cycle $\mathrm{F}_1=\beta$. On aura
\[
\theta=\lambda+\mu,
\qquad
\theta\equiv\nu\pmod 2;
\]
d’où
\[
\lambda\equiv\mu+\nu\pmod 2,
\]
ce qui permet de voir si le nombre des cycles limites est pair ou impair.

\Stmt
\textsc{Problème II.} --- \emph{Reconnaître si une région est monocyclique.}

\Stmt
Pour résoudre ce problème, appuyons-nous sur le théorème suivant.

\Stmt
\textsc{Théorème XIX.} --- \emph{Si l’on pose}
\[
x=\rho\cos\omega,
\qquad
 y=\rho\sin\omega,
\]
\emph{et que l’équation différentielle devienne}
\[
\frac{d\rho}{d\omega}=\varphi(\rho,\omega);
\]
\emph{si $\psi(\rho)$ est une fonction quelconque de $\rho$ n’ayant qu’une valeur finie pour chaque valeur finie de $\rho$; entre deux cycles limites quelconques, il y a toujours des points où}
\[
\frac{d\psi}{d\rho}=\infty
\qquad\text{ou}\qquad
\varphi(\rho)\Sic{h77a}=\infty,
\]
\emph{ou bien où}
\[
\frac{d}{d\rho}\left(\varphi\frac{d\psi}{d\rho}\right)=0.
\]

\Stmt
Soient, en effet, $\omega_0$ une certaine valeur de $\omega$, $\rho_0$ et $\rho'_0$ les valeurs de $\rho$ qui correspondent aux points d’intersection des deux cycles limites considérés et de l’arc de grand cercle
\[
\omega=\omega_0.
\]
Considérons la fonction
\[
\psi(\rho'_0)-\psi(\rho_0)=\Theta(\omega_0),
\]
et voyons comment elle varie quand $\omega_0$ varie de 0 à $2\pi$. Il est clair qu’elle varie d’une façon continue, qu’elle reste finie et qu’elle revient à la même valeur.

\Folio{78}%
Elle passe donc par un maximum, et, pour une certaine valeur $\omega_1$ de $\omega_0$ correspondant à des valeurs $\rho_1$ et $\rho'_1$ de $\rho_0$ et $\rho'_0$, on aura
\[
\frac{d\Theta}{d\omega_0}=0,
\]
ou
\[
\frac{d\psi}{d\rho'_0}\varphi(\rho'_1,\omega_1)=\frac{d\psi}{d\rho_0}\varphi(\rho_1,\omega_1).
\]
Donc, si l’on considère $\omega$ comme une constante égale à $\omega_1$, et qu’on fasse varier $\rho$ depuis $\rho_1$ jusqu’à $\rho'_1$, la fonction
\[
\frac{d\psi}{d\rho}\varphi(\rho,\omega)
\]
deviendra infinie ou passera par un maximum, c’est-à-dire que l’on aura ou bien
\[
\frac{d\psi}{d\rho}=\infty,
\]
ou bien
\[
\varphi=\infty,
\]
ou bien
\[
\frac{d}{d\rho}\left[\frac{d\psi}{d\rho}\varphi(\rho,\omega)\right]=0.
\]

\Stmt
\textsc{Théorème XIX généralisé.} --- \emph{Si} $\varphi(x,y)$ \emph{et} $\psi(x,y)$ \emph{sont deux fonctions continues de $x$ et de $y$ telles qu’à chaque système de valeurs de $x$ et de $y$ corresponde un système de valeurs de $\varphi$ et de $\psi$, et un seul, et qu’à chaque système de valeurs de $\varphi$ et de $\psi$ corresponde un système de valeurs de $x$ et de $y$, et un seul,}
\emph{si l’on pose}
\[
\varphi(x,y)=\xi,
\qquad
\psi(x,y)=\eta,
\]
\emph{si, après cette transformation, l’équation devient}
\[
\frac{d\xi}{d\eta}=\theta(\xi,\eta),
\]
\emph{dans la région comprise entre deux cycles limites, il y aura toujours des points tels que}
\[
\theta=\infty,
\]
\emph{ou bien}
\[
\frac{d\theta}{d\xi}=0.
\]

\Stmt
En effet, soient C et C$'$ les deux cycles limites donnés. Supposons qu’en aucun point de la région R comprise entre ces deux cycles on n’ait $\theta=\infty$; je
\Folio{79}%
dis qu’il y
aura dans cette région des points où l’on aura
\[
\frac{d\theta}{d\xi}=0.
\]

En effet, soit $m$ un point du cycle C, et soit $\eta_0$ la valeur correspondante de la fonction $\psi(x,y)$; l’arc de courbe
\[
\psi(x,y)=\eta_0,
\]
qui passe en $m$, va couper le cycle C$'$ en un point $m'$, car, s’il ne coupait pas le cycle C$'$, il ne pourrait sortir de la région R qu’en recoupant le cycle C; il devrait donc, dans cette région R, être tangent à une caractéristique (en vertu du théorème X). Or cela est impossible, puisqu’on a supposé que dans la région R on n’a pas
\[
\theta=\infty.
\]

Soient donc $\xi_0$ et $\xi'_0$ les valeurs de $\xi$ qui correspondent aux points $m$ et $m'$. Quand le point $m$ fera le tour du cycle C, la fonction
\[
\xi'_0-\xi_0
\]
passera par un maximum, c’est-à-dire que pour une certaine valeur $\eta_1$ de $\eta_0$, à laquelle correspondent les valeurs de $\xi_1$ et $\xi_1$\Sic{h79a} de $\xi_0$ et $\xi'_0$, on aura
\[
\theta(\xi'_1,\eta_1)=\theta(\xi_1,\eta_1),
\]
c’est-à-dire que, quand $\eta$ est égal à $\eta_1$ et que l’on fait varier $\xi$ depuis $\xi_1$ jusqu’à $\xi'_1$, la fonction $\theta$ passe par un maximum ou un minimum, ou que
\[
\frac{d\theta}{d\xi}=0.
\]
\begin{flushright}C. Q. F. D.\end{flushright}

\emph{Résolution du deuxième problème.} --- Pour démontrer qu’une région douteuse est monocyclique ou acyclique, il suffit donc de faire voir que l’on peut trouver deux fonctions $\xi$ et $\eta$ satisfaisant aux conditions de l’énoncé du théorème précédent, et telles que l’on n’ait en aucun point de la région
\[
\theta=\infty
\qquad\text{ou}\qquad
\frac{d\theta}{d\xi}=0.
\]

\emph{Suite de la discussion.} --- Si le système topographique
\[
\mathrm{F}_1=k_1
\]
ne suffit pas pour obtenir une séparation complète des cycles limites, on considérera un nombre aussi grand qu’on voudra de systèmes satisfaisant aux mêmes
\Folio{80}%
conditions
\[
\mathrm{F}_2=k_2,
\qquad
\mathrm{F}_3=k_3;
\]
\begin{enumerate}[label=\arabic*\textsuperscript{o}, leftmargin=3em]
\item Il est clair que, chacun de ces systèmes fournissant de nouveaux cycles sans contact, certaines portions des régions douteuses laissées par le système $\mathrm{F}_1=k_1$ seront sillonnées par ces cycles et deviendront acycliques;
\item Parmi les régions douteuses laissées par l’ensemble de tous ces systèmes, il y en aura dans l’intérieur desquelles il sera impossible de faire passer un cycle entourant l’origine; ces régions seront donc aussi acycliques (\emph{voir} l’exemple II au Chapitre suivant);
\item Les régions douteuses, devenant de plus en plus restreintes, finiront en général par devenir toutes acycliques ou monocycliques, de manière à achever la séparation des cycles limites; cette séparation sera même toujours possible; et quand on n’aura pas deux cycles limites confondus, on pourra toujours s’apercevoir qu’elle est terminée;
\item Les régions cycliques devenant de plus en plus restreintes, on connaîtra le cycle limite avec une approximation aussi grande que l’on voudra.
\end{enumerate}

\Stmt
\emph{Remarque.} --- La théorie de la séparation des cycles limites présente quelque analogie avec les procédés qui servent à séparer les racines d’une équation algébrique.

A ce point de vue, la manière dont se résout le premier problème rappelle la méthode des substitutions, qui permet de reconnaître si, dans un intervalle donné, une équation algébrique admet un nombre pair ou impair de racines.

Le théorème XIX est l’équivalent du théorème de Rolle.

Quant au cas des cycles limites confondus, qui correspond à celui des racines multiples, il présente certaines difficultés spéciales que je n’ai pas encore résolues.

\ornament

\Unit{ch9}

\ChapHead{CHAPITRE IX.}{EXEMPLES DE DISCUSSIONS INCOMPLÈTES.}

\Stmt
\emph{Exemple I.} --- Soit l’équation différentielle
\[
\frac{dx}{x(x^2+y^2-2x-3)-y}
=
\frac{dy}{y(x^2+y^2-2x-3)+x},
\]
\Folio{81}%
qui, en posant
\[
x=\rho\cos\omega,
\qquad
 y=\rho\sin\omega,
\]
devient
\[
d\rho=\rho(\rho^2-2\rho\cos\omega-3)\,d\omega.
\]

Prenons, pour le système topographique $\mathrm{F}_1=k_1$, le système des cercles
\[
\rho=k_1.
\]
La courbe des contacts de ces cercles se réduit à l’ellipse sphérique
\[
\rho^2-2\rho\cos\omega-3=0,
\]
qui enveloppe l’origine. Par conséquent, les régions
\[
\rho<1,
\qquad
\rho>3
\]
sont acycliques pendant que la région
\[
1<\rho<3
\]
est douteuse; mais, si l’on observe que les cycles $\rho=1$, $\rho=3$ sont de signe contraire, on verra qu’elle est cyclique.

Appuyons-nous maintenant sur le théorème XIX, en faisant
\[
\psi(\rho)=\mathrm{L}\rho,
\qquad
\varphi(\rho,\omega)=\rho(\rho^2-2\rho\cos\omega-3),
\]
d’où
\[
\frac{d}{d\rho}\left(\varphi\frac{d\psi}{d\rho}\right)=2\rho-2\cos\omega.
\]

La courbe $2\rho-2\cos\omega=0$ est une ellipse sphérique passant par l’origine et tangente au cercle $\rho=1$. Donc, en aucun point de la région $1<\rho<3$, on n’a ni
\[
\frac{d\psi}{d\rho}=\infty,
\qquad
\varphi=\infty,
\qquad
\frac{d}{d\rho}\left(\varphi\frac{d\psi}{d\rho}\right)=0.
\]
Donc cette région est monocyclique.

\Stmt
\emph{Conséquences.} --- Outre l’équateur, il y a un cycle limite dans chaque hémisphère, et un seul; ce cycle est tout entier dans la région
\[
1<\rho<3.
\]
Si un point mobile se meut suivant la loi suivante ($t$ étant le
temps) :
\[
\begin{aligned}
dx&=[x(x^2+y^2-2x-3)-y]dt,\\
dy&=[y(x^2+y^2-2x-3)+x]dt,
\end{aligned}
\]
\Folio{82}%
si pour $t=0$ on a $\rho<1$, le mobile sortira certainement du cercle $\rho=1$\Slp{h82a}, et il ne sortira certainement pas du cercle $\rho=3$.

\Stmt
\emph{Exemple II.} --- Soit l’équation
\[
\frac{dx}{-y+2x(x^2+y^2-4x+3)}
=
\frac{dy}{x+2y(x^2+y^2-4x+3)},
\]
d’où
\[
\frac{d\rho}{d\omega}=2\rho(\rho^2-4\rho\cos\omega+3).
\]

Considérons encore les cercles $\rho=k_1$, nous verrons que les régions $\rho<1$, $\rho>3$ sont acycliques pendant que la région $1<\rho<3$ est douteuse.

Seulement ici les cycles $\rho=1$, $\rho=3$ sont de même signe; de sorte que l’on ne peut affirmer que cette région soit cyclique.

Considérons le cycle
\[
\varphi(\rho,\omega)=\rho^2-3{,}5\rho\cos\omega-2=0.
\]
Pour qu’il eût un contact, il faudrait que l’on eût
\begin{equation*}
\tag{$\lambda$}
\frac1\rho\frac{d\varphi}{d\omega}=-2\frac{d\varphi}{d\rho}(\rho^2-4\rho\cos\omega+3).
\end{equation*}

Mais tout le long du cycle $\varphi=0$, on a
\[
\left|\frac{\frac1\rho\frac{d\varphi}{d\omega}}{\frac{d\varphi}{d\rho}}\right|<1{,}5
\]
et
\[
\rho^2-4\rho\cos\omega+3>1{,}25.
\]
La relation $(\lambda)$ ne peut donc être satisfaite, c’est-à-dire que le cycle $\varphi=0$ est sans contact. Il en sera de même des cycles $\varphi=k_2$, pourvu que $-\varepsilon<k_2<+\varepsilon$ et que $\varepsilon$ soit suffisamment petit.

La région $-\varepsilon<\varphi<+\varepsilon$ est donc acyclique. Il resterait donc deux régions douteuses :
\[
\begin{array}{ll}
1\textsuperscript{o} & \text{La région }1<\rho<3,\quad \varphi>+\varepsilon;\\
2\textsuperscript{o} & \text{La région }1<\rho<3,\quad \varphi<-\varepsilon.
\end{array}
\]
Mais dans aucune de ces régions on ne peut faire passer de cycle enveloppant l’origine. Elles sont donc aussi acycliques.

\Stmt
\emph{Conséquences.} --- Il n’y a pas d’autre cycle limite que l’équateur.

\Folio{83}%
Un point mobile se mouvant suivant la loi
\[
\begin{aligned}
dx&=[-y+2x(x^2+y^2-4x+3)]dt,\\
dy&=[x+2y(x^2+y^2-4x+3)]dt
\end{aligned}
\]
peut se rapprocher indéfiniment de l’équateur.

\Stmt
\emph{Exemple III.} --- Soit l’équation
\[
\frac{d\rho}{d\omega}=\rho(\rho^2-2\rho\cos\omega-3)(\rho^2-2\rho\cos\omega-8).
\]
La considération des cycles $\rho=\mathrm{const.}$ nous montre :
\begin{enumerate}[label=\arabic*\textsuperscript{o}, leftmargin=3em]
\item Que les régions $\rho<1$ et $\rho>4$ sont acycliques;
\item Que la région $1<\rho<4$ est douteuse.
\end{enumerate}

De plus, les cycles $\rho=1$ et $\rho=4$ étant de même signe, il doit y avoir dans cette région un nombre pair de cycles limites.

Considérons le cycle
\[
\theta(\rho,\omega)=\rho^2-2\rho\cos\omega-5{,}5=0.
\]
Ce cycle est tout entier dans la région douteuse; il est sans contact, ainsi que les cycles
\[
\rho^2-2\rho\cos\omega-5{,}5=k_2,
\qquad\text{où}\qquad
k_2<+\varepsilon,
\qquad
k_2>-\varepsilon,
\]
et où $\varepsilon$ est très petit. De plus, ces cycles ne sont pas de même signe que les cycles $\rho=1$ et $\rho=4$.

Nous avons donc les régions suivantes :
\[
\begin{array}{llll}
1^{\mathrm{re}}\ \text{région} & \rho<1 & & \text{Acyclique}\\
2^{\mathrm{e}}\ \text{région} & 1<\rho<4, & \theta< -\varepsilon & \text{Cyclique}\\
3^{\mathrm{e}}\ \text{région} & 1<\rho<4, & -\varepsilon<\theta<+\varepsilon & \text{Acyclique}\\
4^{\mathrm{e}}\ \text{région} & 1<\rho<4, & \theta>+\varepsilon & \text{Cyclique}\\
5^{\mathrm{e}}\ \text{région} & \rho>4 & & \text{Acyclique}
\end{array}
\]

Appliquons maintenant le théorème XIX, en faisant
\[
\psi(\rho)=\mathrm{L}\rho,
\qquad
\varphi(\rho,
\omega)=\rho(\rho^2-2\rho\cos\omega-3)(\rho^2-2\rho\cos\omega-8),
\]
où\Sic{h83a}
\[
\frac{d}{d\rho}\left(\varphi\frac{d\psi}{d\rho}\right)=4(\rho-
\cos\omega)(\rho^2-2\rho\cos\omega-5{,}5).
\]

\Folio{84}%
La courbe
\[
\frac{d}{d\rho}\left(\varphi\frac{d\psi}{d\rho}\right)=0
\]
se réduit donc aux deux cycles
\[
\rho=\cos\omega,
\qquad
\rho^2=2\rho\cos\omega+5{,}5,
\]
qui sont tout entiers l’un dans la première, l’autre dans la troisième région.

Comme d’ailleurs ni $\varphi$ ni $\dfrac{d\psi}{d\rho}$ ne deviennent infinis, la deuxième et la quatrième région sont monocycliques.

\emph{Conclusion.} --- En dehors de l’équateur, il y a dans chaque hémisphère deux cycles limites, et il n’y en a que deux.

\ornament

\Folio{85}%
\par\Needspace{15\baselineskip}
\Unit{cr81}
\begin{headc}
{\Large SUR LES COURBES DÉFINIES}\\[0.8em]
{\small PAR}\\[0.8em]
{\large LES ÉQUATIONS DIFFÉRENTIELLES}
\end{headc}
\shortline
\begin{headu}
\emph{Comptes rendus de l’Académie des Sciences}, t. 93, p. 951-952 (5 décembre 1881).
\end{headu}
\shortline

Dans une Note que j’ai eu l’honneur de présenter à l’Académie en 1880, j’ai étudié les propriétés d’une équation différentielle de la forme
\begin{equation}\tag{1}
\frac{dx}{\mathrm{X}}=\frac{dy}{\mathrm{Y}},
\end{equation}
où X et Y sont des polynomes entiers en $x$ et $y$. Considérant $x$ et $y$ comme les coordonnées d’un point dans un plan, je projetais gnomoniquement ce point sur une sphère, et j’étudiais la forme géométrique des \emph{caractéristiques}, c’est-à-dire des courbes sphériques définies par l’équation (1).

J’ai reconnu que par un point non singulier de la sphère passe une seule caractéristique, et que les points singuliers se répartissent \emph{en général} en trois catégories : les \emph{nœuds} par où passent une infinité de caractéristiques, les \emph{cols} par où passent deux caractéristiques, et les \emph{foyers} par où ne passe aucune caractéristique, mais autour desquels une infinité de caractéristiques tournent comme des spirales en s’en rapprochant indéfiniment. J’ai démontré de plus que le nombre des nœuds et des foyers surpasse de deux unités celui des cols.

Je vais envisager aujourd’hui un cas plus général : j’étudierai l’équation
\begin{equation}\tag{2}
\mathrm{F}\left(x,y,\frac{dy}{dx}\right)=0,
\end{equation}
où F est un polynome entier. Je
poserai
\[
x=\varphi_1(\xi,\eta,\zeta),\qquad
 y=\varphi_2(\xi,\eta,\zeta),\qquad
\frac{dy}{dx}=\varphi_3(\xi,\eta,\zeta),
\]
\Folio{86}%
où $\varphi_1$, $\varphi_2$, $\varphi_3$ sont des fonctions rationnelles en $\xi$, $\eta$, $\zeta$; on en tirera
\begin{equation}\tag{3}
\Phi(\xi,\eta,\zeta)=0.
\end{equation}

Si $\xi$, $\eta$, $\zeta$ sont les coordonnées d’un point dans l’espace, l’équation (3) représente une surface, et l’équation (2) définit certaines \emph{caractéristiques} ou courbes tracées sur cette surface. Par un point non singulier de la surface passera une seule caractéristique, et les points singuliers seront, comme plus haut, des nœuds, des foyers et des cols.

On aura pu choisir les fonctions rationnelles $\varphi_1$, $\varphi_2$ et $\varphi_3$ de telle sorte que la surface (3) n’ait pas de branches infinies. Cette surface se compose alors d’un certain nombre de nappes fermées.

Soit S une de ces nappes, $p$ son genre, c’est-à-dire le nombre de cycles séparés que l’on peut tracer sur cette nappe sans la séparer en deux régions différentes (ainsi une sphère, et en général une surface convexe sera de genre 0, un tore sera de genre 1, une surface primitivement convexe dans laquelle on aurait percé $p$ trous sera de genre $p$).

Soient N, F et C les nombres des nœuds, des foyers et des cols qui seront situés sur S, on aura la relation
\[
\mathrm{N}+\mathrm{F}-\mathrm{C}=2-2p.
\]

Les autres résultats, énoncés dans la Note citée plus haut, sont également susceptibles d’être étendus au cas qui nous occupe.

\ornament

\Folio{87}%
\par\Needspace{13\baselineskip}
\Unit{cr84}
\begin{headc}
{\Large SUR LES COURBES DÉFINIES}\\[0.8em]
{\small PAR}\\[0.8em]
{\large LES ÉQUATIONS DIFFÉRENTIELLES}
\end{headc}
\shortline
\begin{headu}
\emph{Comptes rendus de l’Académie des Sciences}, t. 98, p. 287-289 (4 février 1884).
\end{headu}
\shortline

Dans une Note que j’ai eu l’honneur de présenter à l’Académie le 13 février 1882\Slp{h87a}, j’ai étudié les points singuliers des courbes de l’espace définies par les équations
\begin{equation}\tag{1}
\frac{dx}{\mathrm{X}}=\frac{dy}{\mathrm{Y}}=\frac{dz}{\mathrm{Z}},
\end{equation}
où X, Y et Z sont des polynomes entiers en $x$, $y$ et $z$. Mais l’étude de ces courbes dans le voisinage d’un point singulier ne nous donnerait qu’une idée imparfaite de leur forme générale. Il est nécessaire d’introduire ici un genre nouveau de considérations.

Il faut d’abord chercher à reconnaître si, parmi les courbes qui satisfont aux équations (1) et que j’appellerai, pour abréger, les courbes C, il y a des courbes fermées; on y parviendra en appliquant des procédés analogues à ceux que j’ai employés dans ma Note du 23 juillet 1883. Supposons donc qu’on ait trouvé parmi les courbes C une courbe fermée $\mathrm{C}_0$, et étudions la forme des courbes C dans le voisinage de $\mathrm{C}_0$.

Prenons pour origine un point de $\mathrm{C}_0$; soit $(x,y)$ un point du plan des $xy$ très voisin de cette origine. Par ce point passera une courbe C qui viendra couper de nouveau le plan des $xy$ en un point $(x_1,y_1)$. En général, $x_1$ et $y_1$, qui s’annuleront en même temps que $x$ et $y$, seront des fonctions holomorphes de ces coordonnées initiales, de sorte qu’on aura
\begin{equation}\tag{2}
\left\{
\begin{aligned}
x_1&=\alpha x+\beta y+\cdots,\\
y_1&=\gamma x+\delta y+\cdots.
\end{aligned}
\right.
\end{equation}

\Stmt
\Folio{88}%
\emph{Premier cas.} --- Si $\alpha\delta-\beta\gamma<0$, les courbes C qui passent dans le voisinage de $\mathrm{C}_0$, après s’être approchées d’abord de cette courbe, finissent par s’en éloigner.

\Stmt
\emph{Deuxième cas.} --- Si $\alpha\delta-\beta\gamma>0$, $\alpha+\delta\lessgtr 0$, on peut construire une surface qui enveloppe $\mathrm{C}_0$ et qui ne touche en aucun point aucune des courbes C. C’est une \emph{surface sans contact} qu’une courbe C ne peut traverser qu’une fois. Un point qui décrira la courbe C se rapprochera indéfiniment de la courbe $\mathrm{C}_0$.

\Stmt
\emph{Troisième cas.} --- Supposons maintenant $\alpha\delta-\beta\gamma>0$, $\alpha+\delta=0$; si une infinité d’autres conditions où entrent les coefficients des termes d’ordre supérieur des développements (2) ne sont pas remplies à la fois, il y a encore une surface sans contact, et l’on retombe sur le cas précédent.

\Stmt
\emph{Quatrième cas.} --- Supposons maintenant que toutes ces conditions, dont je viens de parler, soient remplies à la fois. Il pourra se faire alors qu’il existe une surface S sur laquelle la courbe C reste constamment, et qu’elle remplisse complètement (\emph{überalldicht}).

\emph{Cinquième cas.} --- Mais il peut arriver aussi qu’il n’existe pas de pareille surface, et que les coordonnées $x$, $y$, $z$ d’un point de la courbe C puissent croître sans limite. Dans ce cas, la courbe C remplit complètement (\emph{überalldicht}) l’espace tout entier.

\emph{Sixième cas.} --- Enfin il peut se faire que la courbe C ne reste pas constamment sur une surface, mais qu’elle reste constamment à l’\emph{intérieur} d’une certaine surface, de sorte qu’elle remplisse complètement (\emph{überalldicht}) non l’espace tout entier, mais toute une région de l’espace.

Voyons maintenant comment ce qui précède peut se rattacher à la question de convergence des séries de M. Lindstedt.

Nous pourrons écrire les équations de la courbe $\mathrm{C}_0$ sous la forme
\begin{equation}\tag{3}
x=\varphi(t),\qquad y=\psi(t),\qquad z=\theta(t),
\end{equation}
$\varphi$, $\psi$ et $\theta$ étant des séries ordonnées suivant les sinus et cosinus des multiples de $t$. Posons ensuite, pour une courbe C voisine de $\mathrm{C}_0$,
\[
x=\varphi(t)+\delta x,\qquad
 y=\psi(t)+\delta y,\qquad
 z=\theta(t)+\delta z;
\]
\Folio{89}%
les équations (1) deviendront
\begin{equation}\tag{4}
\frac{d\delta x}{dt}
=\frac{d\mathrm{X}}{dx}\delta x+\frac{d\mathrm{X}}{dy}\delta y+\frac{d\mathrm{X}}{dz}\delta z+
\frac{1}{2}\frac{d^2\mathrm{X}}{dx^2}\delta x^2+\cdots,
\end{equation}
avec deux équations analogues donnant les valeurs de $\dfrac{d\delta y}{dt}$ et $\dfrac{d\delta z}{dt}$.

Dans les équations (4), on a remplacé, dans les coefficients $\dfrac{d\mathrm{X}}{dx}$, $\dfrac{d\mathrm{X}}{dy}$, \ldots, $x$, $y$ et $z$ par leurs valeurs (3). Ces coefficients sont donc des fonctions périodiques de $t$ avec la période $2\pi$, de sorte que les équations (4) sont bien de la forme étudiée par M. Lindstedt.

Appliquons donc à ces équations la méthode de ce savant. Dans les trois premiers cas, il s’introduira des termes séculaires dans les séries auxquelles on sera conduit, et la méthode ne s’appliquera pas. Dans les trois derniers cas, au contraire, et c’est ce qui arrive en général dans les équations de la Dynamique, il n’y aura jamais de pareil terme, et les séries trigonométriques existeront toujours. Mais, dans le quatrième cas, elles seront convergentes et même uniformément convergentes pour toutes les valeurs de $t$; dans le cinquième cas, elles seront encore convergentes, mais pas uniformément (\emph{gleichmässig}). Dans le sixième cas enfin, elles ne sont plus convergentes.

\ornament

\Folio{90}%
\par\Needspace{13\baselineskip}
\clearpage
\Unit{curves3}
\begin{headc}
{\Large SUR LES COURBES DÉFINIES}\\[0.8em]
{\small PAR}\\[0.8em]
{\large LES ÉQUATIONS DIFFÉRENTIELLES}
\end{headc}
\shortline
\begin{headu}
\emph{Journal de Mathématiques pures et appliquées}, 4\textsuperscript{e} série, t. 1, p. 167-244 (1885).
\end{headu}
\shortline

Les deux premières Parties de ce travail ont paru dans ce Journal, la première au mois de novembre et décembre 1881 (3\textsuperscript{e} série, t. VII) et la deuxième au mois d’août 1882 (3\textsuperscript{e} série, t. VIII)\footnote{Ces deux premières Parties sont reproduites dans ce Tome, la première, de la page 3 à la page 44, la seconde, de la page 44 à la page 84.}. Dans ce qui va suivre, je conserverai, malgré les objections auxquelles elles peuvent donner lieu, les dénominations employées dans les deux premières Parties, afin de n’avoir pas à donner de définitions nouvelles.

\ornament

\Unit{ch10}

\ChapHead{CHAPITRE X.}{STABILITÉ ET INSTABILITÉ.}

On n’a pu lire les deux premières Parties de ce Mémoire sans être frappé de la ressemblance que présentent les diverses questions qui y sont traitées avec le grand problème astronomique de la stabilité du système solaire. Ce dernier problème est, bien entendu, beaucoup plus compliqué, puisque les équations différentielles du mouvement des corps célestes sont d’ordre très élevé. Il y a même plus, on rencontrera, dans ce problème, une difficulté nouvelle, essentiellement différente de celles que nous avons eu à surmonter dans l’étude du premier ordre, et j’ai l’intention de la faire ressortir, sinon dans cette troisième Partie, du moins dans la suite de ce travail.

\Folio{91}%
Mais, quoi
qu’il en soit, si la solution exige de plus grands efforts et des procédés nouveaux, l’analogie des questions à résoudre n’en est pas moins évidente. Pour étudier l’équation différentielle
\[
\frac{dx}{\mathrm{X}}=\frac{dy}{\mathrm{Y}},
\]
on peut poser
\[
\frac{dx}{dt}=\mathrm{X},\qquad \frac{dy}{dt}=\mathrm{Y}.
\]

Regardant ensuite $x$ et $y$ comme les coordonnées d’un point mobile, $t$ comme le temps, on a à rechercher quel est le mouvement d’un point dont on donne la vitesse en fonction de ses coordonnées. C’est ce mouvement que nous avons étudié, et nous avons cherché à résoudre des questions telles que celles-ci : Le point mobile décrira-t-il une courbe fermée? Restera-t-il toujours à l’intérieur d’une certaine portion du plan? En d’autres termes, et pour parler le langage astronomique, nous avons recherché si l’orbite de ce point était stable ou instable.

Nous pourrons nous poser des questions analogues, lorsque X et Y ne seront plus des polynomes en $x$ et $y$, mais des fonctions algébriques de ces variables, ou bien encore lorsque l’équation différentielle sera d’ordre supérieur au premier.

Mais auparavant il importe de définir exactement ce qu’on doit entendre par stabilité ou instabilité. Pour cela, nous allons étudier les cinq équations qui suivent et qui nous donneront des exemples de tous les cas qui peuvent se présenter :

1\textsuperscript{o} Soient d’abord
\[
\frac{dx}{dt}=-y,
\qquad
\frac{dy}{dt}=x,
\]
il vient, pour l’équation de la trajectoire,
\[
x^2+y^2=\mathrm{const.}
\]
Les trajectoires étant des courbes fermées, la stabilité est complète.

2\textsuperscript{o} Soient maintenant, en coordonnées polaires,
\[
\frac{d\omega}{dt}=h,
\qquad
\frac{d\rho}{dt}=\sqrt{1-(\rho-2)^2},
\]
$h$ étant une constante quelconque. Il serait aisé, d’ailleurs, de passer de cette équation en coordonnées polaires à l’équation correspondante en coordonnées
\Folio{92}%
rectangulaires, et l’on verrait que, si l’on met cette équation sous la forme
\[
\frac{dx}{dt}=\mathrm{X},
\qquad
\frac{dy}{dt}=\mathrm{Y},
\]
X et Y ne seront plus des polynomes entiers en $x$ et $y$, mais des fonctions algébriques de ces variables. L’équation différentielle sera encore du premier ordre, mais sera de degré supérieur.

On trouve immédiatement l’intégrale
\[
\rho=2+\sin\left(\frac{\omega}{h}+\mathrm{C}\right),
\]
C étant une constante d’intégration.

Si $h$ est commensurable avec $2\pi$\Sic{h92a}, la trajectoire est une courbe fermée, et l’on retombe sur le cas précédent. Supposons qu’il n’en soit pas ainsi.

Il arrivera alors que la trajectoire ne sera pas une courbe fermée; mais néanmoins elle jouira d’une certaine stabilité : on peut même dire d’une certaine périodicité d’une nature particulière. En effet, soit M un point de la trajectoire, occupé un temps\Sic{h92b} $t$ par le point mobile. Décrivons autour du point M un cercle de rayon $r$ aussi petit que nous voudrons. Le point mobile partant du point M sortira évidemment de ce cercle, mais il viendra traverser de nouveau ce petit cercle une \emph{infinité de fois}, et cela, quelque petit que soit $r$. En d’autres termes, le point mobile partant du point M ne pourra jamais revenir en ce point, mais il reviendra en des points infiniment voisins de M.

En second lieu, le point M restera toujours à l’intérieur de la couronne limitée par les deux cercles
\[
\rho=1\qquad\text{et}\qquad \rho=3.
\]
Mais sa trajectoire remplira entièrement cette couronne, sans laisser de lacune. Je veux dire que, dans toute aire plane, si petite qu’elle soit, située à l’intérieur de la couronne, il y a des points de la trajectoire. Les Allemands diraient que la \emph{Punktmenge}, formée par les différents points de la trajectoire, est \emph{überalldicht} à l’intérieur de la couronne.

Ce second cas ne peut pas se présenter pour les équations différentielles du premier ordre et du premier degré. C’est pourquoi nous ne l’avons jamais rencontré jusqu’ici.

3\textsuperscript{o} Soient maintenant, en coordonnées polaires,
\[
\frac{d\rho}{dt}=1+\rho^2,
\qquad
\frac{d\omega}{dt}=\frac{1}{h},
\]
\Folio{93}%
ou, en coordonnées rectangulaires,
\[
\frac{dx}{dt}=\frac{1+x^2+y^2}{\sqrt{x^2+y^2}}x-\frac{y}{h},
\qquad
\frac{dy}{dt}=\frac{1+x^2+y^2}{\sqrt{x^2+y^2}}y+\frac{x}{h}.
\]
L’intégrale générale est
\[
\rho=\operatorname{tang}(h\omega+\mathrm{C}),
\]
C étant une constante d’intégration.

Ici encore, si $h$ est incommensurable avec $2\pi$\Sic{h93a}, le point mobile ne peut jamais revenir à son point de départ, mais il peut revenir en des points infiniment voisins.

La différence avec le cas précédent, c’est que le point mobile n’est plus assujetti à rester dans une certaine région du plan, et que c’est le plan tout entier que la trajectoire remplit sans lacune (\emph{überalldicht}).

Ce troisième cas ne peut, pas plus que le deuxième, se présenter pour les équations du premier ordre et du premier degré.

4\textsuperscript{o} Comme quatrième exemple, nous prendrons la spirale logarithmique dont l’équation différentielle s’écrit
\[
\frac{d\rho}{d\omega}=m\rho
\]
ou bien
\[
\frac{dx}{d\omega}=mx-y,
\qquad
\frac{dy}{d\omega}=my+x.
\]
L’intégrale générale est, comme on sait,
\[
\rho=\mathrm{C}e^{m\omega}.
\]

Soit M le point de départ du point mobile; si nous décrivons autour du point M un cercle de rayon suffisamment petit, nous verrons le point mobile, partant de M, sortir de ce cercle, et, après en être sorti, \emph{n’y plus jamais rentrer}. C’est le contraire de ce qui se passait dans les trois cas examinés plus haut, et où le point mobile, après être sorti d’un cercle très petit, y rentrait ensuite une infinité de fois. A ce point de vue, on peut dire que la trajectoire est instable.

On sait que les cercles $\rho=\mathrm{const.}$ sont, pour nos trajectoires, des \emph{cycles sans contact}. De plus, tout le plan est sillonné par ces cycles sans contact, sans qu’il y ait de \emph{cycles limites}. C’est à la présence de ces cycles sans contact qu’est due l’instabilité de la trajectoire.

5\textsuperscript{o} Soit enfin l’équation
\[
\frac{d\rho}{d\omega}=(\rho-1)(\rho-2).
\]
\Folio{94}%
Les cercles $\rho=\mathrm{const.}$ sont encore des cycles sans contact, excepté les cercles $\rho=1$ et $\rho=2$ qui sont des cycles limites. L’intégrale générale étant
\[
\rho=\frac{\mathrm{C}e^\omega-2}{\mathrm{C}e^\omega-1},
\]
on voit aisément que la trajectoire est instable, c’est-à-dire que, après être sortie d’un cercle suffisamment petit décrit autour du point de départ, elle ne pourra plus y rentrer.

La différence avec le cas précédent tient à l’existence des cycles limites. Il en résulte que, si le point de départ est à l’intérieur de la couronne limitée par les deux cercles $\rho=1$ et $\rho=2$, le point mobile restera toujours à l’intérieur de cette couronne.

Nous pouvons maintenant, en nous référant aux exemples précédents, donner une définition précise de la stabilité. Nous dirons que la trajectoire d’un point mobile est stable, lorsque, décrivant autour du point de départ un cercle ou une sphère de rayon $r$, le point mobile, après être sorti de ce cercle ou de cette sphère, y rentrera une infinité de fois, et cela, quelque petit que soit $r$. C’est ce qui arrive dans les trois premiers exemples.

Elle sera instable si, après être sorti de ce cercle ou de cette sphère, le point mobile n’y rentre plus. C’est ce qui arrive dans les deux derniers exemples.

La stabilité ainsi définie n’a qu’une importance théorique. Pour la pratique, il faudrait déterminer une région de l’espace où le point mobile reste constamment renfermé. Il arrive justement que la détermination d’une pareille région est beaucoup plus difficile dans le cas de la stabilité que dans le cas de l’instabilité. Il y a là une difficulté, sur laquelle je ne veux pas insister dans ce moment, mais qui fera, dans la suite de ce travail, l’objet d’assez longs développements.

Dans les cas que nous avons étudiés jusqu’ici, c’est-à-dire pour les équations du premier ordre et du premier degré, les trajectoires sont des cycles, c’est-à-dire des courbes fermées ou des spirales (\emph{voir} théorème XII, t. VIII, p. 255)\footnote{\emph{Voir} ce Tome, p. 47.}. Dans le premier cas, elles sont stables; dans le second, instables. On ne peut donc jamais rencontrer rien de semblable à ce que nous venons d’observer dans les deuxième et troisième exemples.

En général, le plan est sillonné d’une infinité de cycles sans contact et de cycles limites (théorème XVIII, t. VIII, p. 274)\footnote{\emph{Voir} ce Tome, p. 65.}. Toutes les trajectoires sont des spirales, excepté les cycles limites.

\Folio{95}%
L’instabilité est donc la règle, et la stabilité l’exception.

Il peut arriver aussi, dans des cas très exceptionnels, que le plan, au lieu d’être sillonné par une infinité de cycles sans contact, est sillonné par une infinité de courbes fermées satisfaisant à l’équation différentielle proposée et formant un de ces systèmes que nous avons appelés \emph{topographiques} (t. VII, p. 383)\footnote{\emph{Voir} ce Tome, p. 11.}. Il y a alors stabilité. C’est ce qui arrive en particulier dans le voisinage de ces points singuliers exceptionnels que j’ai appelés \emph{centres} (t. VII, p. 391)\footnote{\emph{Voir} ce Tome, p. 17.} et dont nous allons faire une étude plus approfondie.

\ornament

\Unit{ch11}

\ChapHead{CHAPITRE XI.}{THÉORIE DES CENTRES.}

Écrivons notre équation différentielle sous la forme
\[
\frac{dx}{dt}=\mathrm{X},\qquad \frac{dy}{dt}=\mathrm{Y},
\]
de manière à lui faire représenter le mouvement d’un point mobile. Supposons que X et Y sont des polynomes de degré $n$ en $x$ et en $y$. Supposons de plus que nous ayons pris pour origine le point singulier que nous voulons étudier, de telle façon que X et Y s’annulent avec $x$ et $y$. Nous pourrons écrire alors
\[
\mathrm{X}=\mathrm{X}_1+\mathrm{X}_2+\cdots+\mathrm{X}_n,
\qquad
\mathrm{Y}=\mathrm{Y}_1+\mathrm{Y}_2+\cdots+\mathrm{Y}_n,
\]
$\mathrm{X}_i$ et $\mathrm{Y}_i$ étant des polynomes homogènes de degré $i$ en $x$ et en $y$. Cherchons maintenant si l’on peut former un polynome F en $x$ et en $y$, de telle façon que, dans l’expression
\[
\Phi=\frac{d\mathrm{F}}{dx}\mathrm{X}+\frac{d\mathrm{F}}{dy}\mathrm{Y},
\]
qui est aussi un polynome entier en $x$ et en $y$, les termes de degré inférieur à $p$ en $x$ et en $y$ soient tous nuls.

Nous pourrons écrire
\[
\mathrm{F}=\mathrm{F}_2+\mathrm{F}_3+\mathrm{F}_4+\cdots
\]
($\mathrm{F}_i$ étant homogène de degré $i$ en $x$ et en $y$), en supposant, ce qui est nécessaire pour notre objet, que F ne contienne pas de terme de degré 0 ou 1.

\Folio{96}%
Posons ensuite
\[
\Phi_{ik}=\frac{d\mathrm{F}_i}{dx}\mathrm{X}_k+\frac{d\mathrm{F}_i}{dy}\mathrm{Y}_k;
\]
$
\Phi_{ik}
$ sera un polynome homogène de degré $i+k-1$.

Si nous écrivons que, dans $\Phi$, tous les termes de degré inférieur à $p$ sont nuls, il viendra
\begin{equation}\tag{1}
\left\{
\begin{aligned}
\Phi_{21}&=0,\\
\Phi_{31}&=-\Phi_{22},\\
\Phi_{41}&=-\Phi_{32}-\Phi_{23},\\
\Phi_{51}&=-\Phi_{42}-\Phi_{33}-\Phi_{24},\\
&\hspace{2em}\cdots\cdots\cdots\cdots\cdots\cdots\cdots,\\
\Phi_{p-1,1}&=-\Phi_{p-2,2}-\Phi_{p-3,3}-\cdots-\Phi_{2,p-2}.
\end{aligned}
\right.
\end{equation}

La première de ces équations nous donnera $\mathrm{F}_2$, la deuxième $\mathrm{F}_3$, $\ldots$, et enfin la $p-2^{\text{ième}}$ nous donnera $\mathrm{F}_{p-1}$, \emph{pourvu toutefois qu’il soit possible d’y satisfaire}.

Considérons d’abord la première équation.

Soient
\[
\mathrm{F}_2=ax^2+2bxy+cy^2,
\qquad
\mathrm{X}_1=\alpha x+\beta y,
\qquad
\mathrm{Y}_1=\gamma x+\delta y,
\]
il vient
\[
\frac{1}{2}\Phi_{21}=(ax+by)(\alpha x+\beta y)+(bx+cy)(\gamma x+\delta y),
\]
de sorte que la première équation (1) entraîne les trois suivantes :
\begin{equation}\tag{2}
\left\{
\begin{aligned}
a\alpha+b\gamma&=0,\\
a\beta+b(\alpha+\delta)+c\gamma&=0,\\
b\beta+c\delta&=0;
\end{aligned}
\right.
\end{equation}
ces équations ne sont compatibles que si l’on a
\begin{equation}\tag{3}
\begin{vmatrix}
\alpha&0&\gamma\Sic{h96a}\\
\beta&\alpha+\delta&\gamma\\
0&\beta&\delta
\end{vmatrix}=0.
\end{equation}

Nous supposerons de plus que les valeurs de $a$, $b$ et $c$, que l’on tire des équations (2), sont telles que la forme $\mathrm{F}_2$ soit définie positive.

Si ces deux conditions sont remplies, on retombera sur le \emph{quatrième cas subordonné} dont nous avons dit quelques mots à la page 390 du Tome VII\footnote{\emph{Voir} ce Tome, p. 17.}, mais que nous n’avons pas encore étudié à fond.

Si elles n’étaient pas remplies, au contraire, le point singulier serait un
\Folio{97}%
nœud,
un foyer ou un col, et nous n’aurions rien à ajouter à ce que nous avons déjà dit au sujet de ces points. Nous supposerons donc ces deux conditions satisfaites.

La forme $\mathrm{F}_2$ étant définie positive, nous pouvons toujours l’écrire sous la forme suivante :
\[
(\lambda x+\mu y)^2+(\lambda' x+\mu' y)^2.
\]

Si nous changeons ensuite de variables en posant
\[
x'=(\lambda x+\mu y),
\qquad
y'=(\lambda'x+\mu'y),
\]
il viendra
\[
\mathrm{F}_2=x'^2+y'^2.
\]

En conséquence, nous pouvons toujours supposer que
\[
\mathrm{F}_2=x^2+y^2;
\]
car, si cela n’était pas, il suffirait d’un changement linéaire de variables pour ramener $\mathrm{F}_2$ à cette forme. Nous ferons désormais cette hypothèse.

Quelles en sont les conséquences au sujet de $\mathrm{X}_1$ et de $\mathrm{Y}_1$?

Les équations (2) deviennent
\[
\alpha=0,
\qquad
\delta=0,
\qquad
\beta+\gamma=0;
\]
d’où
\[
\mathrm{X}_1=\beta y,
\qquad
\mathrm{Y}_1=-\beta x
\]

Les autres équations (1) s’écrivent alors
\begin{equation}\tag{4}
y\frac{d\mathrm{F}_q}{dx}-x\frac{d\mathrm{F}_q}{dy}=\mathrm{H}_q,
\end{equation}
où $\mathrm{F}_q$ est un polynome homogène de degré $q$ qu’il s’agit de déterminer, pendant que $\mathrm{H}_q$ est un polynome homogène de degré $q$ qu’on peut considérer comme donné, puisqu’il ne dépend que des polynomes X et Y et des polynomes homogènes $\mathrm{F}_2$, $\mathrm{F}_3$, $\ldots$, $\mathrm{F}_{q-1}$ que l’on a dû calculer avant $\mathrm{F}_q$.

Dans quel cas est-il possible de satisfaire à une équation de la forme (4)?

Pour résoudre cette question, nous allons passer aux coordonnées polaires, en posant
\[
x=\rho\cos\omega,
\qquad
y=\rho\sin\omega.
\]
Il viendra
\[
y\frac{d\mathrm{F}}{dx}-x\frac{d\mathrm{F}}{dy}=-\frac{d\mathrm{F}}{d\omega}
\]
et
\[
\mathrm{F}_q=\rho^q\varphi(\omega),
\qquad
\mathrm{H}_q=\rho^q\psi(\omega).
\]

\Folio{98}%
De plus, on aura
\[
\varphi(\omega)=\sum \mathrm{A}_k\cos k\omega+\sum \mathrm{B}_k\sin k\omega,
\]
\[
\psi(\omega)=\sum \mathrm{C}_k\cos k\omega+\sum \mathrm{D}_k\sin k\omega.
\]

Dans ces expressions, $k$ ne pourra prendre que des valeurs inférieures ou au plus égales à $q$, et de même parité que $q$. En particulier, si $q$ est impair, il ne pourra pas y avoir de terme tout connu (c’est-à-dire de terme où $k=0$).

L’équation (4) s’écrit alors
\[
-\frac{d\rho}{d\omega}\Sic{h98a}=\psi(\omega).
\]

Pour qu’on puisse y satisfaire, il faut et il suffit que $\psi(\omega)$ ne contienne pas de terme tout connu, c’est-à-dire que l’on ait
\[
\mathrm{C}_0=0.
\]

Cette condition est remplie d’elle-même, comme nous venons de le voir, lorsque $q$ est impair. Elle ne l’est pas, au contraire, en général, lorsque $q$ est pair.

Si $q$ est impair, il y a donc toujours une manière et une seule de satisfaire à l’équation (4); il suffit de poser
\[
\mathrm{A}_k=\frac{\mathrm{D}_k}{k},
\qquad
\mathrm{B}_k=-\frac{\mathrm{C}_k}{k}.
\]

Si $q$ est pair et si, cependant, $\mathrm{C}_0$ est nul, il y a une infinité de manières de satisfaire à notre équation; on fera encore, en effet,
\[
\mathrm{A}_k=\frac{\mathrm{D}_k}{k},
\qquad
\mathrm{B}_k=-\frac{\mathrm{C}_k}{k},
\]
si $k$ est différent de zéro, et l’on pourra choisir $\mathrm{A}_0$ arbitrairement.

Qu’arrive-t-il enfin si $q$ est pair et si $\mathrm{C}_0$ n’est pas nul? Dans ce cas, il est impossible de satisfaire à l’équation (4), mais on peut choisir $\mathrm{F}_q$ de telle façon que
\[
y\frac{d\mathrm{F}_q}{dx}-x\frac{d\mathrm{F}_q}{dy}<\mathrm{H}_q
\]
pour toutes les valeurs de $x$ et de $y$ si $\mathrm{C}_0$ est positif.

Au contraire, si $\mathrm{C}_0$ est négatif, on pourra choisir $\mathrm{F}_q$ de telle façon que l’on ait toujours
\[
y\frac{d\mathrm{F}_q}{dx}-x\frac{d\mathrm{F}_q}{dy}>\mathrm{H}_q.
\]

Il suffit, pour cela, de faire
\[
\mathrm{A}_k=\frac{\mathrm{D}_k}{k},
\qquad
\mathrm{B}_k=-\frac{\mathrm{C}_k}{k}
\]
\Folio{99}%
pour toutes les valeurs de $k$ différentes de zéro, $\mathrm{A}_0$ restant arbitraire. Il vient alors
\[
\psi(\omega)+\frac{d\varphi}{d\omega}=\mathrm{C}_0
\]
ou bien
\[
\mathrm{H}_q-y\frac{d\mathrm{F}_q}{dx}+x\frac{d\mathrm{F}_q}{dy}=\mathrm{C}_0(x^2+y^2)^{\frac q2}.
\]

Soient, par exemple,
\[
q=4,
\qquad
\mathrm{H}_q=\beta x^4-2\alpha x^2y^2+\beta y^4.
\]
Il viendra
\[
\mathrm{H}_4=\rho^4\left(\frac{3\beta-\alpha}{4}+\frac{\alpha+\beta}{4}\cos4\omega\right).
\]
Faisons alors
\[
\mathrm{F}_4=\rho^4\left(-\frac{\alpha+\beta}{16}\sin4\omega\right)
=-\frac{\alpha+\beta}{4}(x^2-y^2)xy.
\]
Il viendra
\[
\mathrm{H}_4-y\frac{d\mathrm{F}_4}{dx}+x\frac{d\mathrm{F}_4}{dy}=\frac{3\beta-\alpha}{4}(x^2+y^2)^2.
\]

Si $3\beta=\alpha$, le premier membre de cette équation est nul, et l’on a satisfait à l’équation (4). Si $3\beta>\alpha$, le premier membre est positif, quels que soient $x$ et $y$. Si $3\beta<\alpha$, le premier membre est négatif, quels que soient $x$ et $y$.

Cela posé, on voit aisément que l’on peut faire deux hypothèses :

1\textsuperscript{o} On peut supposer d’abord que l’on puisse déterminer $\mathrm{F}_2$, $\mathrm{F}_3$, $\ldots$, $\mathrm{F}_{q-1}$ de façon à satisfaire aux $q-2$ premières équations (1); mais qu’il soit impossible ensuite de déterminer $\mathrm{F}_q$ de façon à satisfaire à la $q-1^{\text{ième}}$ équation (1). Dans ce cas, $q$ est nécessairement pair, et nous déterminerons $\mathrm{F}_q$, comme il vient d’être dit, de telle façon que
\[
\mathrm{H}_q-y\frac{d\mathrm{F}_q}{dx}+x\frac{d\mathrm{F}_q}{dy}=\mathrm{C}_0(x^2+y^2)^{\frac q2}.
\]
Nous poserons ensuite
\[
\mathrm{F}=\mathrm{F}_2+\mathrm{F}_3+\cdots+\mathrm{F}_{q-1}+\mathrm{F}_q.
\]
Je dis que, si $k$ est une constante positive suffisamment petite, l’équation
\[
\mathrm{F}=k
\]
représentera une courbe fermée qui sera un cycle sans contact.

En effet, si $\rho$ est suffisamment petit (plus petit que $\rho_0$, par exemple), la fonction F va en décroissant quand $\rho$ décroît de $\rho_0$ à zéro, $\omega$ restant constant; car, si $\rho$ est très petit, c’est $\dfrac{d\mathrm{F}_2}{d\rho}=2\rho$ qui donne son signe à $\dfrac{d\mathrm{F}}{d\rho}$.

\Folio{100}%
Soit $k_0$ la plus petite valeur que puisse prendre F le long du cercle $\rho=\rho_0$, et soit $k<k_0$.

Il est clair que $\mathrm{F}=k$ sera une courbe fermée, ou plutôt que, parmi les branches dont se compose cette courbe algébrique, il y en a une qui est fermée, qui enveloppe l’origine et qui est intérieure au cercle $\rho=\rho_0$. C’est cette branche que nous envisagerons à l’exclusion de toutes les autres.

Maintenant, pour qu’il y eût contact entre ce cycle et une de nos trajectoires, il faudrait que l’on eût
\[
\Phi=\mathrm{X}\frac{d\mathrm{F}}{dx}+\mathrm{Y}\frac{d\mathrm{F}}{dy}=0.
\]

Or le polynome $\Phi$, par hypothèse, n’a pas de terme de degré inférieur à $q$, et ses termes de degré $q$ se réduisent à
\[
-\mathrm{C}_0(x^2+y^2)^{\frac q2}.
\]

Si $\rho$ est inférieur à une certaine limite (et nous pourrons toujours supposer que $\rho_0$ est inférieur à cette limite), ce sont ces termes de degré $q$ qui donnent leur signe à $\Phi$, et, comme ils sont toujours de même signe, $\Phi$ ne peut pas s’annuler.

Il ne peut donc y avoir de contact entre nos deux courbes.

Ainsi l’intérieur de la courbe $\mathrm{F}=k_0$ est sillonné par une infinité de cycles sans contact s’enveloppant mutuellement et enveloppant l’origine.

Supposons $\mathrm{C}_0$ négatif pour fixer les idées, on aura, à l’intérieur du cercle $\rho=\rho_0$,
\[
\frac{d\mathrm{F}}{dt}=\mathrm{X}\frac{d\mathrm{F}}{dx}+\mathrm{Y}\frac{d\mathrm{F}}{dy}>0.
\]

Donc, lorsque $t$ tendra vers $+\infty$, le point mobile ira en s’éloignant de l’origine jusqu’à ce qu’il soit sorti de la courbe $\mathrm{F}=k_0$, et, une fois sorti de cette courbe, il n’y pourra plus rentrer. Lorsque $t$ tendra vers $-\infty$, le point mobile se rapprochera indéfiniment et asymptotiquement de l’origine en décrivant une infinité de spires autour de ce point. La trajectoire est donc une spirale.

En d’autres termes, \emph{il y aura instabilité, et l’origine sera un foyer}.

Si $\mathrm{C}_0$ était positif, il suffirait de changer le signe de $t$, et l’on retomberait sur les mêmes résultats.

Soient, par exemple,
\[
\frac{dx}{dt}=y-\frac{\beta x^3}{2},
\qquad
\frac{dy}{dt}=-x+\frac{2\alpha x^2y-\beta y^3}{2}.
\]

\Folio{101}%
Nous ferons $\mathrm{F}_2=x^2+y^2$, $\mathrm{F}_3=0$, et la troisième équation (1) s’écrira
\[
y\frac{d\mathrm{F}_4}{dx}-x\frac{d\mathrm{F}_4}{dy}=\beta x^4-2\alpha x^2y^2+\beta y^4=\mathrm{H}_4.
\]

Nous avons vu qu’il est impossible, en général, de satisfaire à cette équation. Nous prendrons
\[
\mathrm{F}_4=\frac{\alpha+\beta}{4}(y^2-x^2)xy,
\]
et il viendra, comme nous l’avons vu,
\[
\mathrm{H}_4-y\frac{d\mathrm{F}_4}{dx}+x\frac{d\mathrm{F}_4}{dy}=\frac{3\beta-\alpha}{2}\Sic{h101a}(x^2+y^2)^2.
\]

D’après ce que nous venons de voir, si $3\beta-\alpha$ n’est pas nul, les courbes
\[
\mathrm{F}_2+\mathrm{F}_4=k
\]
seront des cycles sans contact, pourvu que $k$ soit suffisamment petit. Il y aura instabilité, et l’origine sera un foyer.

Supposons maintenant que $3\beta=\alpha$. La troisième équation (1) sera alors satisfaite. Nous prendrons $\mathrm{F}_5=0$, et la cinquième équation (1) s’écrira
\[
y\frac{d\mathrm{F}_6}{dx}-x\frac{d\mathrm{F}_6}{dy}=\mathrm{H}_6.
\]

On trouve, d’ailleurs, en faisant $\beta=1$, $\alpha=3$,
\[
\mathrm{H}_6=\frac{3}{2}x^5y-9x^3y^3+\frac{3}{2}y^5x,
\]
et l’on voit qu’il est possible de satisfaire à la cinquième équation (1) en faisant
\[
\mathrm{F}_6=\frac{5}{4}x^6+3x^4y^2+\frac{3}{4}x^2y^4\Slp{h101b}.
\]
Nous prendrons ensuite $\mathrm{F}_7=0$, et la septième équation (1) s’écrira
\[
y\frac{d\mathrm{F}_8}{dx}-x\frac{d\mathrm{F}_8}{dy}=\mathrm{H}_8,
\]
où
\[
8\mathrm{H}_8=30x^8-96x^6y^2-42x^4y^4+12x^2y^6
\]
ou
\[
\frac{4}{3}\mathrm{H}_8=5x^8-16x^6y^2-7x^4y^4+2x^2y^6.
\]

Posons $x=\rho\cos\omega$, $y=\rho\sin\omega$; développons ensuite $\mathrm{H}_8$ suivant les sinus et
\Folio{102}%
cosinus des multiples de $\omega$, et voyons si le terme tout connu
\[
\frac{4}{3}\mathrm{C}_0\rho^8
\]
est nul. On trouve
\[
\frac{\frac{4}{3}\mathrm{H}_8}{\rho^8}=12\cos^8\omega+4\cos^6\omega-13\cos^4\omega+2\cos^2\omega;
\]
d’où
\[
\frac{4}{3}\mathrm{C}_0=\frac{12\cdot35}{128}+\frac{4\cdot5}{16}-\frac{13\cdot6}{16}+\frac{2}{2}=\frac{84}{128}.
\]

Ainsi il est impossible de satisfaire à la septième équation (1); l’origine est donc encore un foyer.

On doit conclure de là que, si le mouvement d’un point mobile est défini par les équations
\[
\frac{dx}{dt}=y-\frac{\beta x^3}{2},
\qquad
\frac{dy}{dt}=-x+\frac{2\alpha x^2y-\beta y^3}{2},
\]
la trajectoire de ce point sera toujours instable, quels que soient $\alpha$ et $\beta$.

Ainsi, l’on cherchera à résoudre successivement toutes les équations (1), et, dès qu’on se trouvera arrêté, on sera certain que la trajectoire est instable.

2\textsuperscript{o} Mais il peut arriver aussi qu’on ne soit jamais arrêté, ce qui exige une infinité de conditions. Ces conditions sont évidemment nécessaires, pour que la trajectoire soit stable, ou pour que l’origine soit un centre. Sont-elles suffisantes? C’est ce que nous allons examiner.

Formons successivement, à l’aide des équations (1), les polynomes $\mathrm{F}_2$, $\mathrm{F}_3$, $\ldots$, $\mathrm{F}_q$, et considérons la série infinie
\[
\mathrm{F}=\mathrm{F}_2+\mathrm{F}_3+\cdots+\mathrm{F}_q+\cdots.
\]
Si elle est convergente, il n’y a pas de difficulté, car elle satisfera à l’équation
\[
\frac{d\mathrm{F}}{dx}\mathrm{X}+\frac{d\mathrm{F}}{dy}\mathrm{Y}=0.
\]
Les courbes $\mathrm{F}=k$ seront donc les trajectoires du point mobile, et ce seront des courbes fermées si $k$ est suffisamment petit.

Il reste à examiner si la série F converge.

Posons
\[
\mathrm{X}=\mathrm{R}\cos\omega-\rho\Omega\sin\omega,
\qquad
\mathrm{Y}=\mathrm{R}\sin\omega+\rho\Omega\cos\omega.
\]
L’équation précédente deviendra
\[
\frac{d\mathrm{F}}{d\rho}\mathrm{R}+\frac{d\mathrm{F}}{d\omega}\Omega=0.
\]

\Folio{103}%
Nous pourrons développer la fonction $-\dfrac{\mathrm{R}}{\Omega}$ suivant les puissances croissantes de $\rho$, le développement commençant par un terme en $\rho^2$; nous écrirons
\[
-\frac{\mathrm{R}}{\Omega}=\rho^2\theta_2+\rho^3\theta_3+\cdots,
\]
$\theta_2$, $\theta_3$, $\ldots$ étant des fonctions de $\omega$. L’équation précédente deviendra
\[
\frac{d\mathrm{F}}{d\omega}=\frac{d\mathrm{F}}{d\rho}(\rho^2\theta_2+\rho^3\theta_3+\cdots);
\]
et, si l’on pose
\[
\mathrm{F}_q=\rho^qz_q,
\qquad
z'_q=\frac{dz_q}{d\omega},
\]
les $z_q$ étant des fonctions de $\omega$, on déterminera successivement les $z_q$ à l’aide des équations suivantes qui remplaceront les équations (1) :
\begin{equation}\tag{1 \textit{bis}}
\left\{
\begin{aligned}
z_2&=1,\\
z'_3&=2z_2\theta_2,\\
z'_4&=3z_3\theta_2+2z_2\theta_3,\\
z'_5&=4z_4\theta_2+3z_3\theta_3+2z_2\theta_4,\\
&\hspace{2em}\cdots\cdots\cdots\cdots\cdots\cdots\cdots,\\
z'_q&=(q-1)z_{q-1}\theta_2+(q-2)z_{q-2}\theta_3+\cdots+3z_3\theta_{q-2}+2z_2\theta_{q-1},\\
&\hspace{2em}\cdots\cdots\cdots\cdots\cdots\cdots\cdots.
\end{aligned}
\right.
\end{equation}

S’il est possible de satisfaire aux équations (1) avec des polynomes entiers en $x$ et en $y$, il sera possible de satisfaire aux équations (1 \emph{bis}) avec des fonctions purement trigonométriques de $\omega$ (c’est-à-dire avec des polynomes en $\cos\omega$ et $\sin\omega$).

Si, au contraire, il n’est pas possible de satisfaire aux équations (1) (c’est-à-dire si les quantités $\mathrm{C}_0$ ne sont pas toutes nulles), on pourra néanmoins résoudre les équations (1 \emph{bis}) et calculer successivement les fonctions $z'_q$\Sic{h103a}; mais ces fonctions, au lieu de ne contenir que des termes trigonométriques, contiendront des termes où $\omega$ entrera, en dehors des signes sinus et cosinus, soit à la première puissance, soit à une puissance supérieure.

Il est impossible de n’être pas frappé de l’analogie des termes ainsi introduits avec les termes que les astronomes appellent \emph{séculaires}. Il y a, cependant, une différence essentielle qu’il importe de remarquer. Quand, dans les méthodes habituelles de la Mécanique céleste, on rencontre un terme séculaire, il n’est pas permis, pour cela, de conclure à l’instabilité de l’orbite; car il peut se faire, ou bien que la série soit divergente, ou bien que le terme ainsi obtenu ne soit
\Folio{104}%
que le premier terme d’un développement dont la somme reste toujours finie. C’est ainsi que $\alpha\omega$ peut être le premier terme du développement
\[
\sin\alpha\omega=\alpha\omega-\frac{\alpha^3\omega^3}{6}+\frac{\alpha^5\omega^5}{120}-\cdots.
\]

Il n’en est pas de même dans le cas qui nous occupe et avec la méthode que je viens d’exposer. Si, dans la suite des calculs, on rencontre un terme séculaire, on pourra conclure immédiatement à l’instabilité; il n’est pas même nécessaire, pour cela, que la série
\[
\mathrm{F}=\rho^2z_2+\rho^3z_3+\cdots
\]
soit convergente.

Nous pouvons poser la question de la convergence même dans le cas où les fonctions $z_q$ contiennent des termes séculaires; car, bien que cette question présente alors beaucoup moins d’intérêt, il est avantageux, pour arriver plus facilement à la solution, de se débarrasser des restrictions inutiles.

Commençons par dire quelques mots des trois cas simples suivants :
\[
-\frac{\mathrm{R}}{\Omega}=\rho^2\frac{d\varphi}{d\omega},
\qquad
-\frac{\mathrm{R}}{\Omega}=(\rho^2+\rho^3)\frac{d\varphi}{d\omega},
\qquad
-\frac{\mathrm{R}}{\Omega}=(\rho^2+\rho^4)\frac{d\varphi}{d\omega}.
\]
On trouve alors, pour les intégrales générales des équations du mouvement, en appelant $k$ une constante d’intégration,
\[
\frac1\rho-\varphi=k,
\qquad
\frac1\rho+\mathrm{L}\frac{\rho}{\rho+1}-\varphi=k,
\qquad
\frac1\rho+\operatorname{arc\ tang}\rho-\varphi=k.
\]

Cherchons à former F.

Dans le premier cas, on trouve aisément
\[
\mathrm{F}=\frac{\rho^2}{(1-\varphi\rho)^2}.
\]

Dans le troisième cas, si nous posons
\[
\frac{\rho}{1+\rho\operatorname{arc\ tang}\rho}=\zeta,
\]
le premier membre de cette égalité sera une fonction holomorphe de $\rho$ (pour $\rho=0$) qui s’annule avec $\rho$, mais dont la dérivée ne s’annule pas avec $\rho$. On en déduira, d’après un théorème connu,
\[
\rho=\psi(\zeta),
\]
\Folio{105}%
$\psi$ étant une fonction holomorphe de $\zeta$. On aura alors
\[
\mathrm{F}=\left[\psi\left(\frac{\rho}{1+\rho\operatorname{arc\ tang}\rho-\rho\varphi}\right)\right]^2.
\]

Cette fonction, comme dans le premier cas, est holomorphe en $\rho$ et $\varphi$, pourvu que ces variables soient suffisamment petites.

Dans le deuxième cas, on ne peut appliquer ce procédé, parce que la fonction
\[
\frac{1}{\frac1\rho+\mathrm{L}\frac{\rho}{\rho+1}}
\]
n’est pas holomorphe. Posons alors
\[
\mathrm{F}=\mathrm{H}_0+\mathrm{H}_1\varphi+\frac{\mathrm{H}_2\varphi^2}{1\cdot2}+\cdots+\frac{\mathrm{H}_n\varphi^n}{1\cdot2\cdots n}+\cdots,
\]
en développant F non plus suivant les puissances de $\rho$, mais suivant celles de $\varphi$. On déterminera ensuite les fonctions H successivement à l’aide des équations suivantes :
\begin{equation}\tag{1 \textit{ter}}
\left\{
\begin{aligned}
\mathrm{H}_0&=\rho^2,\\
\mathrm{H}_1&=(\rho^2+\rho^3)\frac{d\mathrm{H}_0}{d\rho},\\
\mathrm{H}_2&=(\rho^2+\rho^3)\frac{d\mathrm{H}_1}{d\rho},\\
&\hspace{2em}\cdots\cdots\cdots\cdots,\\
\mathrm{H}_n&=(\rho^2+\rho^3)\frac{d\mathrm{H}_{n-1}}{d\rho},\\
&\hspace{2em}\cdots\cdots\cdots\cdots.
\end{aligned}
\right.
\end{equation}

Les fonctions H ainsi définies sont des polynomes entiers en $\rho$, et il est aisé de voirque\Sic{h105a} tous les coefficients sont positifs, que le degré de $\mathrm{H}_n$ est $2(n+1)$, et que ce polynome $\mathrm{H}_n$ ne contient pas de terme de degré plus petit que $n+2$.

Soient $\mathrm{S}_n$ la somme des coefficients de $\mathrm{H}_n$, et $\mathrm{S}'_n$ celle des coefficients de sa dérivée $\dfrac{d\mathrm{H}_n}{d\rho}$; $\mathrm{H}_n$ étant de degré $2(n+1)$; on aura
\[
\mathrm{S}'_n<2\mathrm{S}_n(n+1).
\]

D’ailleurs, les formules (1 \textit{ter}) nous donnent
\[
\mathrm{S}_{n+1}=2\mathrm{S}'_n;
\]
d’où
\[
\mathrm{S}_{n+1}<4\mathrm{S}_n(n+1)
\]
et
\[
\mathrm{S}_{n+1}<4^{n+1}(n+1)!
\]

\Folio{106}%
Supposons $\rho$ positif et plus petit que 1, et envisageons le terme général de la série qui définit F; on aura
\[
\left|\frac{\mathrm{H}_n\varphi^n}{n!}\right|<(4\rho\varphi)^n.
\]

Si donc $\rho\varphi$ est positif et plus petit que $\dfrac14$, la série est convergente et, comme tous ses termes sont positifs, absolument convergente.

La conclusion, c’est que F est une fonction holomorphe de $\rho$ et de $\varphi$, pourvu que
\[
|\rho|<1,
\qquad
|\rho\varphi|<\frac14.
\]

Il était aisé de prévoir ce résultat. Posons, en effet,
\begin{equation}\tag{5}
\frac1\rho+\mathrm{L}\frac{\rho}{\rho+1}-\varphi
=\frac1\zeta+\mathrm{L}\frac{\zeta}{\zeta+1}.
\end{equation}
Je dis que $\zeta$ est une fonction holomorphe de $\rho$ et de $\varphi$ dans le voisinage du point $\rho=\varphi=0$\Slp{h106a}. Pour cela, il faut démontrer deux choses :

1\textsuperscript{o} Que $\zeta$ tend vers zéro, toutes les fois que $\rho$ et $\varphi$ tendent simultanément vers zéro.

En effet, si $\rho$ et $\varphi$ tendent vers zéro, les deux membres de l’équation (5) croîtront indéfiniment. Or, pour que
\[
\frac1\zeta+\mathrm{L}\frac{\zeta}{\zeta+1}
\]
croisse indéfiniment, il faut que $\zeta$ tende vers zéro ou vers $-1$. Mais, si la valeur initiale de $\zeta$ est suffisamment voisine de zéro, il faudra que $\zeta$ tende vers zéro et non pas vers $-1$. Il suffira de le vérifier, ce qui est facile, lorsque, $\varphi$ et l’argument de $\rho$ restant constants, le module de $\rho$ tend vers zéro. Cela sera suffisant, parce que nous allons voir un peu plus loin que $\zeta$ est une fonction \emph{uniforme} de $\rho$ et de $\varphi$.

2\textsuperscript{o} Il faut démontrer ensuite que $\zeta$ revient à la même valeur quand $\rho$ décrit dans son plan, et $\varphi$ dans le sien, un contour suffisamment petit enveloppant le point zéro. Or, dans ces conditions, le premier et, par conséquent, le second membre de l’équation (5) augmenteront d’un multiple de $2i\pi$, ce qui fera décrire au point $\zeta$ un contour fermé enveloppant le point zéro.

\Folio{107}%
Donc $\zeta$, et, par conséquent,
\[
\mathrm{F}=\zeta^2
\]
sont une fonction holomorphe de $\rho$ et de $\varphi$ si ces variables sont assez petites.

Supposons maintenant
\[
-\frac{\mathrm{R}}{\Omega}=\mathrm{P}(\rho)=\rho^2+\beta\rho^3+\gamma\rho^4+\cdots,
\]
$\mathrm{P}(\rho)$ étant une série ordonnée suivant les puissances de $\rho$ et convergente, pourvu que $\rho$ soit suffisamment petit.

L’intégrale générale des équations différentielles sera
\[
\omega+\int\frac{d\rho}{\mathrm{P}(\rho)}=\mathrm{const.}
\]
On trouvera, d’ailleurs,
\[
\int\frac{d\rho}{\mathrm{P}(\rho)}=-\frac1\rho-\beta\mathrm{L}\rho-\mathrm{Q}(\rho),
\]
$\mathrm{Q}(\rho)$ étant une fonction de $\rho$ holomorphe pour $\rho=0$.

Posons maintenant
\begin{equation}\tag{5 \textit{bis}}
\frac1\rho+\beta\mathrm{L}\rho+\mathrm{Q}(\rho)-\omega
=\frac1\zeta+\beta\mathrm{L}\zeta+\mathrm{Q}(\zeta).
\end{equation}

Nous considérerons, parmi les fonctions $\zeta$ qui satisfont à cette équation, celle qui se réduit à $\rho$ pour $\omega=0$. Je dis que ce sera une fonction holomorphe de $\rho$ et de $\omega$, si ces variables sont suffisamment petites.

Pour cela, il faut faire voir que, si $\rho$ et $\omega$ sont assez petits, $\zeta$ est une fonction uniforme de $\rho$ et de $\omega$ qui tend vers zéro quand ces variables tendent simultanément vers zéro. Le raisonnement serait absolument le même que dans le cas précédent. Il en résulte que
\[
\mathrm{F}=\zeta^2
\]
est une fonction holomorphe de $\rho$ et de $\omega$.

Il est, d’ailleurs, aisé de trouver les coefficients du développement de F suivant les puissances de $\rho$ et de $\omega$. Écrivons, en effet,
\[
\mathrm{F}=\mathrm{H}_0+\mathrm{H}_1\omega+\frac{\mathrm{H}_2\omega^2}{2}+\cdots+\frac{\mathrm{H}_n\omega^n}{n!}\Sic{h107a}\cdots,
\]
\[
\mathrm{P}(\rho)=\sum a_p\rho^p,
\qquad
\mathrm{H}_n=\sum h_{np}\rho^p.
\]
Nous supposerons, ce qui est utile pour notre objet, que tous les $a_p$ sont positifs, et nous pourrons trouver deux nombres $\mu$ et $a$, tels
que
\[
a_p<\mu a^p.
\]

\Folio{108}%
Les H nous seront donnés par les équations
\[
\mathrm{H}_0=\rho^2,
\qquad
\mathrm{H}_1=\mathrm{P}(\rho)\frac{d\mathrm{H}_0}{d\rho},
\qquad
\cdots\cdots\cdots,
\qquad
\mathrm{H}_{n+1}=\mathrm{P}(\rho)\frac{d\mathrm{H}_n}{d\rho}.
\]

Nous adopterons la notation suivante : l’inégalité
\[
f(\rho)\ll\varphi(\rho),
\]
avec un double signe d’inégalité, signifiera (lorsque les coefficients des fonctions $f$ et $\varphi$ développées suivant les puissances de $\rho$ sont positifs, ce que nous supposerons) que chaque coefficient de $f$ est plus petit que le coefficient correspondant de $\varphi$. Nous pourrons écrire alors
\[
\mathrm{P}(\rho)\ll\frac{\mu}{1-a\rho}.
\]

Je dis qu’on pourra toujours trouver un nombre $\mathrm{M}_n$, tel que
\[
\mathrm{H}_n(\rho)\ll\frac{\mathrm{M}_n n!}{(1-a\rho)^{2n+1}}.
\]

Supposons, en effet, que cela soit vrai pour $\mathrm{H}_n$, je dis que cela sera vrai pour $\mathrm{H}_{n+1}$. Il viendra, dans cette hypothèse,
\[
\frac{d\mathrm{H}_n}{d\rho}\ll
\frac{\mathrm{M}_n a n!(2n+1)}{(1-a\rho)^{2n+2}}
\ll
\frac{2a\mathrm{M}_n(n+1)!}{(1-a\rho)^{2n+2}};
\]
d’où
\[
\mathrm{H}_{n+1}=\mathrm{P}\frac{d\mathrm{H}_n}{d\rho}
\ll
\frac{2a\mu \mathrm{M}_n(n+1)!}{(1-a\rho)^{2n+3}};
\]
d’où
\[
\mathrm{M}_{n+1}=2a\mu \mathrm{M}_n,
\qquad
\mathrm{M}_n=\mathrm{M}_0(2a\mu)^n.
\]
Il vient alors
\[
\mathrm{F}=\sum\frac{\mathrm{H}_n\omega^n}{n!}
\ll
\sum\frac{\mathrm{M}_0(2a\mu\omega)^n}{(1-a\rho)^{2n+1}}
=\frac{\mathrm{M}_0}{1-a\rho}\frac{1}{1-\dfrac{2a\mu\omega}{(1-a\rho)^2}}.
\]

On conclut de cette inégalité que la série F converge, pourvu que, par exemple,
\[
|\rho|<\frac{1}{2a},
\qquad
|\omega|<\frac{1}{8a\mu}.
\]

Mais il est aisé de voir que le développement de $\mathrm{H}_0$ commence par un terme
\Folio{109}%
en $\rho^2$, celui de $\mathrm{H}_1$, par un terme en $\rho^3$, $\ldots$, celui de $\mathrm{H}_n$ par un terme en $\rho^{n+2}$. Donc la fonction F est une fonction holomorphe, non seulement de $\rho$ et de $\omega$, mais de $\rho$ et $\rho\omega$. La série F convergera donc, pourvu que
\[
|\rho|<\frac{1}{2a},
\qquad
|\rho\omega|<\frac{1}{16a^2\mu}.
\]
Donc cette série sera convergente pour toutes les valeurs de $\omega$ comprises entre zéro et $2\pi$, pourvu que
\[
|\rho|<\frac{1}{2a},
\qquad
|\rho|<\frac{1}{32a^2\mu\pi}.
\]

Voici comment ce qui précède se rattache aux principes exposés par MM. Briot et Bouquet dans le XXXVI\textsuperscript{e} Cahier du \emph{Journal de l’École Polytechnique}.

Considérons $\omega$ comme une constante; nous aurons, entre $\zeta$ et $\rho$, l’équation différentielle
\[
\frac{d\zeta}{\mathrm{P}(\zeta)}=\frac{d\rho}{\mathrm{P}(\rho)}
\]
ou
\[
\frac{d\zeta}{d\rho}
=\frac{\zeta^2}{\rho^2}\frac{1+\beta\zeta+\cdots}{1+\beta\rho+\cdots}
=\frac{\zeta^2}{\rho^2}[1+\beta(\zeta-\rho)+\psi],
\]
$\psi$ représentant un ensemble de termes de degré au moins égal à 2 en $\zeta$ et en $\rho$.

Posons
\[
\zeta=\rho(1+\upsilon).
\]
Il viendra
\[
\rho\frac{d\upsilon}{d\rho}=\upsilon+\upsilon^2+\beta(1+\upsilon)^2\rho\upsilon+(1+\upsilon)^2\psi,
\]
la fonction $\psi$ contenant $\rho^2$ en facteur.

C’est là un type d’équations qui, d’après un théorème de MM. Briot et Bouquet, admet une infinité d’intégrales holomorphes, s’annulant avec $\rho$.

Donc $\zeta$ est fonction holomorphe de $\rho$. \hfill c. q. f. d.

Passons maintenant au cas général.

Il importe d’abord de rappeler et de préciser le sens de la notation $\ll$ déjà employée plus haut. Quand j’écrirai dans ce qui va suivre :
\[
f(\rho,\omega)\ll\varphi(\rho,\omega),
\]
je regarderai les deux fonctions $f$ et $\varphi$ comme développées suivant les puissances croissantes de $\rho$. Les coefficients des deux développements seront des fonctions de $\omega$ que je regarderai momentanément comme une constante et que je supposerai réelle et comprise entre zéro et $2\pi$.

\Folio{110}%
L’inégalité signifiera alors que, pour toutes les valeurs réelles de $\omega$ comprises entre zéro et $2\pi$, tous les coefficients du développement de $\varphi$ sont positifs et plus grands en valeur absolue que les coefficients correspondants du développement de $f$.

Soient
\[
\mathrm{R}=\rho^2\Sic{h110a}+\mathrm{R}_3\rho^3+\cdots+\mathrm{R}_p\rho^p,
\]
\[
\Omega=1+\Omega_1\rho+\Omega_2\rho^2+\cdots+\Omega_q\rho^q.
\]
Les coefficients $\mathrm{R}_i$ et $\Omega_i$ des deux polynomes R et $\Omega$ seront des fonctions trigonométriques de $\omega$. Supposons que toutes ces fonctions trigonométriques restent constamment inférieures en valeur abolue\Sic{h110b} à une certaine quantité positive L. Il viendra
\begin{equation}\tag{6}
-\frac{\mathrm{R}}{\Omega}
\ll
\frac{(\rho^2+\rho^3+\cdots+\rho^p)\mathrm{L}}{1-(\rho+\rho^2+\cdots+\rho^q)\mathrm{L}}
\ll
\frac{\rho^2\mathrm{L}}{1-\rho(\mathrm{L}+1)}.
\end{equation}

La fonction $\dfrac{\rho^2\mathrm{L}}{1-\rho(\mathrm{L}+1)}$ qui ne dépend que de $\rho$ est développable suivant les puissances de $\rho$, pourvu que $\rho$ soit suffisamment petit.

Il en résulte qu’il existe une série $\mathrm{F}_1$, ordonnée suivant les puissances croissantes de $\rho$ et de $\omega$, convergente pour toutes les valeurs réelles de $\omega$ comprises entre zéro et $2\pi$, pourvu que $\rho$ soit suffisamment petit, et satisfaisant à l’égalité
\[
\frac{d\mathrm{F}_1}{d\omega}=\frac{d\mathrm{F}_1}{d\rho}\frac{\rho^2\mathrm{L}}{1-\rho(\mathrm{L}+1)}.
\]

De plus, $\mathrm{F}_1$ se réduit à $\rho^2$ pour $\omega=0$. Posons, comme plus haut,
\[
\mathrm{F}=z_2\rho^2+z_3\rho^3+\cdots+z_q\rho^q+\cdots,
\]
\[
\mathrm{F}_1=u_2\rho^2+u_3\rho^3+\cdots+u_q\rho^q+\cdots.
\]
Les fonctions $z_q$ seront définies par les équations (1 \textit{bis}) et les fonctions $u_q$ par les équations analogues
\begin{equation}\tag{7}
\begin{aligned}
u_2&=1,\\
u'_q&=(q-1)u_{q-1}\theta'_2+(q-2)u_{q-2}\theta'_3+\cdots+2u_2\theta'_{q-1},
\end{aligned}
\end{equation}
où
\[
\theta'_{q+2}=(\mathrm{L}+1)^q\mathrm{L}.
\]

Cela posé, je dis qu’on aura constamment, $\omega$ étant réel et plus petit que $2\pi$,
\begin{equation}\tag{8}
|z_q|<u_q.
\end{equation}
Pour cela, je vais supposer que l’inégalité (8) a lieu pour $z_2$, $z_3$, $\ldots$, $z_{q-1}$, et démontrer qu’elle a encore lieu pour $z_q$.

\Folio{111}%
En effet, s’il en est ainsi, on a, en comparant les relations (1 \textit{bis}), (6) et (7),
\begin{equation}\tag{9}
|z'_q|<u'_q.
\end{equation}

La fonction $z_q$ n’est pas entièrement déterminée par les équations (1 \textit{bis}); ces équations ne nous donnent en effet que la dérivée de $z_q$ en fonction de $z_2$, $z_3$, $\ldots$, $z_{q-1}$. Il en résulte que $z_q$ n’est connue qu’à une constante d’intégration près. Nous disposerons de cette constante de telle façon que $z_q$ s’annule avec $\omega$.

Dans ces conditions, l’inégalité (9) entraîne l’inégalité
\begin{equation}\tag{8}
|z_q|<u_q.
\end{equation}
\hfill\mbox{C. Q. F. D.}

Donc on a
\[
\mathrm{F}\ll \mathrm{F}_1,
\]
et, comme pour les petites valeurs de $\rho$, $\mathrm{F}_1$ est convergent quand $\omega$ varie de zéro à $2\pi$, il en sera de même de F.

Mais, d’après la façon dont nous avons déterminé les $z_q$, ce sont des fonctions trigonométriques de $\omega$ (dans le cas où tous les $\mathrm{C}_0$ sont nuls). Si donc F converge pour les valeurs de $\omega$ comprises entre zéro et $2\pi$, cette série devra converger pour toutes les valeurs réelles de $\omega$.

Il est à remarquer que, si, partant de la série F telle que nous venons de la définir, on repasse des coordonnées polaires $\rho$ et $\omega$ aux coordonnées rectilignes $x$ et $y$, F ne sera plus une série ordonnée suivant les puissances croissantes de $x$ et de $y$. Cela tient à la façon dont nous avons disposé des constantes d’intégration, de façon que $z_q$ s’annule avec $\omega$.

Il pourra se faire alors, par exemple, que l’on ait
\[
\mathrm{F}=\rho^2+\rho^3(1-\cos\omega)+\cdots,
\]
ce qui donne
\[
\mathrm{F}=x^2+y^2+(x^2+y^2)^{\frac32}-x(x^2+y^2)+\cdots.
\]

En effet, si l’on tient à ce que F soit une fonction holomorphe de $x$ et de $y$, on peut disposer de la constante d’intégration (que nous avons appelée plus haut $\mathrm{A}_0$) lorsque $q$ est pair, mais on n’en peut plus disposer quand $q$ est impair. Il ne sera donc pas possible en général de s’arranger pour que $z_q$ s’annule avec $\omega$.

Cela n’a d’ailleurs que peu d’importance au point de vue qui nous occupe; mais il est aisé de tourner la difficulté.
On a
\[
\frac{d\mathrm{F}}{d\omega}=-\frac{\mathrm{R}}{\Omega}\frac{d\mathrm{F}}{d\rho}.
\]
\Folio{112}%
Soit $\mathrm{F}_2$ ce que devient F quand on y change $\rho$ en $-\rho$, et $\omega$ en $\omega+\pi$. On aura encore, comme il est aisé de le vérifier,
\[
\frac{d\mathrm{F}_2}{d\omega}=-\frac{\mathrm{R}}{\Omega}\frac{d\mathrm{F}_2}{d\rho},
\]
car $-\dfrac{\mathrm{R}}{\Omega}$ change de signe quand on y change $\rho$ en $-\rho$, et $\omega$ en $\omega+\pi$. On aura donc encore
\[
\frac{d(\mathrm{F}+\mathrm{F}_2)}{d\omega}=-\frac{\mathrm{R}}{\Omega}\frac{d(\mathrm{F}+\mathrm{F}_2)}{d\rho},
\]
et la série $\mathrm{F}+\mathrm{F}_2$ sera convergente pour toutes les valeurs réelles de $\omega$, pourvu que $\rho$ soit suffisamment petit. Si d’ailleurs on repasse aux coordonnées rectilignes $x$ et $y$, $\mathrm{F}+\mathrm{F}_2$ sera une fonction holomorphe de $x$ et de $y$. On voit donc qu’il existe toujours, si tous les $\mathrm{C}_0$ sont nuls, une série F convergente, ordonnée suivant les puissances de $x$ et de $y$ et satisfaisant à l’équation
\[
\mathrm{X}\frac{d\mathrm{F}}{dx}+\mathrm{Y}\frac{d\mathrm{F}}{dy}=0.
\]

En résumé, \emph{pour que l’origine soit un centre, c’est-à-dire pour que la trajectoire du point mobile soit stable, il faut et il suffit que toutes les quantités que nous avons appelées $\mathrm{C}_0$ soient nulles à la fois}.

Toutefois, il sera souvent difficile de reconnaître si ces conditions, en nombre infini, sont remplies à la fois. Il y a donc intérêt à signaler des cas où l’on est certain d’avance que tous les $\mathrm{C}_0$ sont nuls.

Je ne signalerai que le plus simple d’entre eux.

Supposons que, quand on change $y$ en $-y$, sans changer $x$, X se change en $-\mathrm{X}$ et que Y ne change pas. Je dis que les trajectoires du point mobile seront des courbes fermées symétriques par rapport à l’axe des $x$.

En effet, partons, pour $t=0$, d’un point initial situé sur l’axe des $x$. La vitesse initiale du point mobile sera, d’après les hypothèses faites, perpendiculaire à cet axe. Si l’on change $t$ en $-t$, $y$ en $-y$, $x$ en $-x$\Sic{h112a}, les équations du mouvement et ses conditions initiales ne changent pas. Donc le point mobile occupera aux temps $t$ et $-t$ deux points du plan symétriques par rapport à l’axe des $x$. D’après la forme des équations, si le point de départ de notre mobile est suffisamment voisin de l’origine, il arrivera à une époque $t_0$ où sa trajectoire viendra recouper l’axe des $x$. Ainsi, aux deux époques $t_0$ et $-t_0$, le point mobile occupera un même point de l’axe des $x$. Sa trajectoire sera donc
\Folio{113}%
une courbe fermée, et il résulte de ce qui précède qu’elle doit être symétrique par rapport à l’axe des $x$. Donc on est certain d’avance que tous les $\mathrm{C}_0$ sont nuls.

On rencontre un exemple du cas que nous venons de signaler dans un problème astronomique sur lequel M. Tisserand a bien voulu appeler mon attention. Delaunay a rencontré dans sa théorie de la Lune les équations suivantes :
\[
\frac{de}{dt}=\mathrm{M}(1+\mathrm{M}_1e^2+\mathrm{M}_2e^4)\sin\theta,
\]
\[
\frac{d\theta}{dt}=\mathrm{N}(1+\mathrm{N}_1e^2+\mathrm{N}_2e^4+\mathrm{N}_3e^6)+\frac{\mathrm{M}}{e}(1+\mathrm{P}_1e^2+\mathrm{P}_2e^4)\cos\theta.
\]

On suppose que, pour $t=0$, $e$ est très petit et que, le coefficient M étant de l’ordre du carré de cette petite quantité, les autres coefficients sont finis (\emph{Mémoires de l’Académie des Sciences}, t. XXVIII, p. 107).

Delaunay donne les expressions suivantes :
\[
e\cos\theta=\sum \mathrm{A}_i\cos i(\alpha t+c),
\]
\[
e\sin\theta=\sum \mathrm{B}_i\sin i(\alpha t+c);
\]
mais il ne traite pas la question de la convergence et de la possibilité du développement.

Les équations sont de même forme que celles que nous étudions. Posons, en effet,
\[
e\cos\theta=x,
\qquad
e\sin\theta=y,
\]
il viendra
\[
\frac{dx}{dt}=\mathrm{M}xy(\mathrm{M}_1-\mathrm{P}_1+\mathrm{M}_2e^2-\mathrm{P}_2e^2)-\mathrm{N}y(1+\mathrm{N}_1e^2+\mathrm{N}_2e^4+\mathrm{N}_3e^6)=\mathrm{X},
\]
\[
\frac{dy}{dt}=\mathrm{M}+\mathrm{M}y^2(\mathrm{M}_1+\mathrm{M}_2e^2)+\mathrm{M}x^2(\mathrm{P}_1+\mathrm{P}_2e^2)+\mathrm{N}x(1+\mathrm{N}_1e^2+\mathrm{N}_2e^4+\mathrm{N}_3e^6)=\mathrm{Y},
\]
où
\[
e^2=x^2+y^2;
\]
X et Y s’annulent, pour $y=0$,
\begin{equation}\tag{10}
\mathrm{M}(1+\mathrm{P}_1x^2+\mathrm{P}_2x^4)+\mathrm{N}x(1+\mathrm{N}_1x^2+\mathrm{N}_2x^4+\mathrm{N}_3x^6)=0.
\end{equation}

En vertu des hypothèses faites sur les coefficients, l’équation (10) est satisfaite pour $x=x_1$, $x_1$ étant une quantité très petite de l’ordre de M.

Le point $x=x_1$, $y=0$ est un centre; car X change de signe et Y ne change
\Folio{114}%
pas
quand on change $y$ en $-y$. On est donc certain d’avance que toutes les quantités que nous avons appelées $\mathrm{C}_0$ sont nulles à la fois.

Il en résulte que $x$ et $y$ sont des fonctions périodiques du temps $t$, qui peuvent être représentées par des séries de la forme obtenue par Delaunay.

Si l’on a reconnu d’une manière ou d’une autre que toutes les quantités $\mathrm{C}_0$ sont nulles, on est certain qu’il y a autour du centre une certaine région du plan R qui est sillonnée par des courbes fermées ou cycles enveloppant le centre et qui sont les trajectoires du point mobile dans la région considérée. Au delà de la région R, les trajectoires seront en général des spirales. Cette région sera limitée par un certain cycle frontière qui sera la dernière trajectoire fermée. Je dis que ce cycle frontière doit passer par un point singulier.

En effet, nous pourrons toujours tracer un arc sans contact venant couper ce cycle frontière, ainsi que les trajectoires fermées qui en sont très voisines et se prolongeant au delà de ce cycle frontière en dehors de la région R. Nous définirons la position d’un point sur cet arc à l’aide d’un paramètre $t$ qui sera, par exemple, nul sur le cycle frontière, négatif à l’intérieur de la région R et positif à l’extérieur de cette région.

Reportons-nous maintenant au Chapitre V (II\textsuperscript{e} Partie)\footnote{\emph{Voir} ce Tome, p. 44.} et à ce que nous avons appelé la loi de conséquence
\[
t_1=\varphi_1(t_0).
\]

Pour les valeurs négatives de $t_0$, on est à l’intérieur de R; les trajectoires sont fermées, et l’on a
\[
\varphi_1(t_0)=t_0.
\]

Au contraire, pour les valeurs positives de $t_0$, on est hors de R; les trajectoires ne sont plus fermées, et l’on a
\[
\varphi_1(t_0)\gtrless t_0.
\]

Il est donc impossible que la fonction $\varphi_1$ soit holomorphe pour $t_0=0$. Donc, en vertu du théorème XIII (t. VIII, p. 255)\footnote{\emph{Voir} ce Tome, p. 47.}, le cycle frontière doit aller passer par un point singulier.

\ornament

\Folio{115}%
\Unit{ch12}

\ChapHead{CHAPITRE XII.}{ÉQUATIONS DE DEGRÉ SUPÉRIEUR.}

Nous allons étudier maintenant les équations différentielles du premier ordre et de degré supérieur, c’est-à-dire les équations de la forme
\begin{equation}\tag{1}
\mathrm{F}\left(x,y,\frac{dy}{dx}\right)=0,
\end{equation}
F étant un polynome entier en $x$, $y$ et $\frac{dy}{dx}$.

Voici le mode de représentation géométrique que nous adopterons. Nous pourrions d’abord envisager la surface
\begin{equation}\tag{2}
\mathrm{F}(x,y,z)=0,
\end{equation}
et exprimer les équations du mouvement du point mobile sur cette surface, de la façon suivante :
\begin{equation}\tag{2 \textit{bis}}
\frac{dx}{dt}=-\frac{d\mathrm{F}}{dz},\qquad
\frac{dy}{dt}=-z\frac{d\mathrm{F}}{dz},\qquad
\frac{dz}{dt}=\frac{d\mathrm{F}}{dx}+z\frac{d\mathrm{F}}{dy},
\end{equation}
de telle sorte que $\frac{dx}{dt}$, $\frac{dy}{dt}$, $\frac{dz}{dt}$ sont égaux à des polynomes entiers en $x$, $y$, $z$.

C’est là le mode de représentation le plus simple, toutes les fois que la surface $\mathrm{F}(x,y,z)$ n’a pas de nappes infinies ou de singularités gênantes. Mais il peut être avantageux, dans certains cas, d’employer un mode de représentation plus général.

Posons
\begin{equation}\tag{3}
\xi=\varphi_1(x,y,z),\qquad
\eta=\varphi_2(x,y,z),\qquad
\zeta=\varphi_3(x,y,z),
\end{equation}
les fonctions $\varphi_1$, $\varphi_2$ et $\varphi_3$ étant rationnelles en $x$, $y$, $z$.

Sauf des cas exceptionnels que nous laisserons de côté, on déduira des équations (2) et (3) les équations
\begin{equation}\tag{4}
\mathrm{F}_1(\xi,\eta,\zeta)=0
\end{equation}
et
\begin{equation}\tag{5}
x=\theta_1(\xi,\eta,\zeta),\qquad
y=\theta_2(\xi,\eta,\zeta),\qquad
z=\theta_3(\xi,\eta,\zeta),
\end{equation}
$\mathrm{F}_1$ étant un polynome entier et $\theta_1$, $\theta_2$, $\theta_3$ des fonctions rationnelles. Les deux surfaces (2) et (4) se correspondront alors point par point par une
\Folio{116}%
transformation
birationnelle, et l’on aura
\[
\frac{d\xi}{\psi_1(\xi,\eta,\zeta)}
=
\frac{d\eta}{\psi_2(\xi,\eta,\zeta)}
=
\frac{d\zeta}{\psi_3(\xi,\eta,\zeta)},
\]
les fonctions $\psi_1$, $\psi_2$ et $\psi_3$ étant rationnelles.

On pourra disposer de ce qu’il y a d’indéterminé dans la transformation birationnelle (3) pour que la surface (4) n’ait pas de nappes infinies et aussi pour atteindre différents autres buts, par exemple pour faire disparaître des singularités gênantes. Voici donc comment nous nous poserons le problème des équations différentielles de degré supérieur.

On donne une surface S ayant pour équation
\[
\mathrm{F}(x,y,z)=0
\]
et n’ayant pas de nappes infinies; et l’on demande d’étudier le mouvement d’un point mobile sur cette surface, les équations du mouvement étant
\[
\frac{dx}{dt}=\mathrm{X},
\qquad
\frac{dy}{dt}=\mathrm{Y},
\qquad
\frac{dz}{dt}=\mathrm{Z},
\]
où X, Y et Z sont des polynomes entiers en $x$, $y$ et $z$ avec la condition
\[
\frac{d\mathrm{F}}{dx}\mathrm{X}+\frac{d\mathrm{F}}{dy}\mathrm{Y}+\frac{d\mathrm{F}}{dz}\mathrm{Z}=\mathrm{MF}.
\]

Étudions d’abord les trajectoires du point mobile dans le voisinage d’un point M de la surface. Nous distinguerons le cas où le point M est un point ordinaire de la surface S (tout en pouvant être un point singulier pour les équations différentielles) et le cas où le point M est un point singulier de la surface S.

Dans le premier cas, on pourra exprimer, dans le voisinage du point M, $x$, $y$ et $z$ par des fonctions holomorphes de deux paramètres $u$ et $v$ et de telle façon que les trois déterminants fonctionnels
\[
\frac{\partial(x,y)}{\partial(u,v)},
\qquad
\frac{\partial(y,z)}{\partial(u,v)}
\quad\text{et}\quad
\frac{\partial(x,z)}{\partial(u,v)}
\]
ne soient pas nuls à la fois.

On pourra écrire alors
\[
\frac{du}{dt}=\mathrm{U},
\qquad
\frac{dv}{dt}=\mathrm{V},
\]
U et V étant des fonctions holomorphes en $u$ et en $v$. On est alors ramené à l’étude des courbes planes définies par une équation différentielle du premier
\Folio{117}%
ordre et du premier degré; car, dans le voisinage du point considéré, les fonctions U et V ont tous les caractères des polynomes entiers.

Si le point considéré est un point ordinaire, il passe par ce point une trajectoire et une seule.

Si c’est un point singulier de l’équation différentielle, c’est-à-dire si
\[
\mathrm{U}=\mathrm{V}=0,
\]
ce peut être un \emph{col}, un \emph{foyer}, un \emph{nœud} ou un \emph{centre}, présentant les mêmes propriétés que les points de même nom définis dans la première Partie\footnote{\emph{Voir} ce Tome, p. 14-17.}.

Dans le cas des équations (2) et (2 \emph{bis}), les points singuliers sont donnés par les équations
\[
\mathrm{F}=0,
\qquad
\frac{d\mathrm{F}}{dz}=\frac{d\mathrm{F}}{dx}+z\frac{d\mathrm{F}}{dy}=0.
\]

Supposons maintenant que le point envisagé soit un point singulier pour la surface S elle-même, c’est-à-dire que l’on ait
\[
\frac{d\mathrm{F}}{dx}=\frac{d\mathrm{F}}{dy}=\frac{d\mathrm{F}}{dz}=0.
\]

Ce cas se ramène au précédent. Supposons d’abord, par exemple, que la surface S présente une courbe double, que le point considéré soit un point de cette courbe double, et que les deux plans tangents en ce point soient distincts. Alors on pourra exprimer, dans le voisinage du point envisagé, $x$, $y$ et $z$ en fonctions holomorphes de deux paramètres $u$ et $v$, et cela de deux manières, l’une des manières se rapportant à l’une des nappes de la surface qui passent par la courbe double, et la seconde manière à l’autre nappe. On retombe donc sur le cas précédent.

De même, supposons que le point considéré, que nous pourrons prendre pour origine des coordonnées, soit un point conique du second ordre. Soit, par exemple,
\[
\mathrm{F}=\mathrm{F}_2+\mathrm{F}_3+\cdots+\mathrm{F}_n,
\]
$\mathrm{F}_i$ étant un polynome homogène de degré $i$ en $x$, $y$, $z$. Considérons la portion de cette surface qui est voisine de l’origine, c’est-à-dire du point conique. Je dis que nous pourrons, par une transformation birationnelle, transformer cette portion de surface en une autre qui n’aura pas de point singulier. Il suffit pour cela
de poser
\[
\xi=\frac{x}{z}(1-z),
\qquad
\eta=\frac{y}{z}(1-z),
\qquad
\zeta=1-z;
\]
\Folio{118}%
d’où
\[
x=\frac{\xi}{\zeta}(1-\zeta),
\qquad
y=\frac{\eta}{\zeta}(1-\zeta),
\qquad
z=1-\zeta.
\]

Cette transformation birationnelle est donc réciproque et elle a pour effet de transformer la surface F dans la suivante :
\[
z^{n-2}\mathrm{F}_2+z^{n-3}(1-z)\mathrm{F}_3+z^{n-4}(1-z)^2\mathrm{F}_4+\cdots+(1-z)^n\mathrm{F}_n\Sic{h118a}=0.
\]

Cette surface transformée est coupée par le plan $z=1$ suivant la conique
\[
\mathrm{F}_2(x,y,1)=0,
\]
et elle ne présente pas de point singulier le long de cette conique. D’ailleurs, la portion de la surface S, voisine du point conique, devient, après la transformation, la portion de la surface transformée voisine de cette conique, c’est-à-dire une portion de surface dépourvue de point singulier.

On est donc encore ramené au cas précédent. D’ailleurs, nous supposerons, dans ce qui va suivre, que la surface S ne présente pas de pareils points singuliers.

D’après les hypothèses faites, la surface S qui est algébrique n’a pas de nappes infinies; elle se compose donc d’un certain nombre de nappes fermées $\mathrm{S}_1$, $\mathrm{S}_2$, $\ldots$, $\mathrm{S}_p$ séparées les unes des autres. Au point de vue qui nous occupe, il nous suffira d’étudier séparément la forme des trajectoires sur une de ces nappes, sur la nappe $\mathrm{S}_1$ par exemple.

Il est une notion qui va jouer un rôle fondamental dans ce qui va suivre, c’est le genre de la nappe $\mathrm{S}_1$ au point de vue de la géométrie de situation.

Voici la définition de ce genre. Si l’on peut tracer, sur la surface fermée $\mathrm{S}_1$, $p$ cycles fermés n’ayant aucun point commun, sans partager la surface en deux régions séparées, et si l’on n’en peut tracer davantage, on dira que la surface $\mathrm{S}_1$ est de genre $p$ (ou ce qui revient au même qu’elle est $2p+1$ fois connexe). Ainsi la sphère est de genre 0, parce qu’on ne peut y tracer de cycle fermé sans partager sa surface en deux régions. Le tore est de genre 1, parce qu’un cercle méridien ou un cercle parallèle ne le divise pas en deux régions; et, si l’on a tracé sur la surface un cercle méridien, par exemple, on ne peut plus y tracer un nouveau cycle fermé, \emph{ne rencontrant pas le premier}, sans partager le tore en deux régions.

Terminons ce Chapitre en étendant au cas qui nous occupe un théorème important de la première Partie\footnote{\emph{Voir} ce Tome, p. 8.}.

\Folio{119}%
Nous conserverons la convention faite au commencement de la deuxième Partie\footnote{\emph{Voir} ce Tome, p. 44.}, c’est-à-dire que nous supposerons que toute trajectoire qui va passer par un nœud est arrêtée à ce nœud, et que toute trajectoire qui va passer par un col est continuée soit à droite, soit à gauche, par l’une des branches de courbe qui vont passer par ce col.

Cela posé, il est clair que les trajectoires peuvent se partager en quatre catégories :

1\textsuperscript{o} Les cycles ou courbes fermées;

2\textsuperscript{o} Les trajectoires qui sont arrêtées à un nœud;

3\textsuperscript{o} Les trajectoires qui se terminent en tournant indéfiniment autour d’un foyer dont elles se rapprochent asymptotiquement;

4\textsuperscript{o} Les trajectoires que l’on peut prolonger indéfiniment sans jamais revenir au point de départ, sans jamais rencontrer un nœud ou se rapprocher asymptotiquement d’un foyer.

Il est clair que la longueur de ces dernières est infinie, soit qu’on compte cette longueur d’arc sur la surface $\mathrm{S}_1$ elle-même, soit qu’on la compte sur la projection de la courbe sur un plan quelconque.

Considérons maintenant une trajectoire qui ne rencontre aucun cycle algébrique qu’en un nombre fini de points. Il est évident qu’elle ne pourra appartenir à la troisième catégorie, car tout arc algébrique passant par un foyer rencontre en une infinité de points toute trajectoire qui tourne indéfiniment autour de ce foyer. Je dis qu’elle ne pourra pas non plus appartenir à la quatrième catégorie. Pour cela, je vais faire voir que, en supposant qu’une trajectoire de cette catégorie ne rencontre aucun cycle algébrique qu’en un nombre fini de points, on trouverait que la projection de cette trajectoire sur un certain plan devrait avoir une longueur finie, ce qui est contraire à ce que nous venons de voir.

En effet, considérons la portion de la trajectoire décrite par le point mobile depuis une certaine époque $t=t_0$ que nous déterminerons davantage plus loin, jusqu’à $t=+\infty$.

Nous partagerons la surface $\mathrm{S}_1$ par un certain nombre de cycles algébriques en un certain nombre de régions, telles que chacun d’eux ne puisse être rencontré\Sic{h119a} qu’en un seul point par une parallèle à l’axe des $z$. Ces cycles algébriques ne seront rencontrés par la trajectoire qu’en un nombre fini de points. Donc nous pourrons prendre $t_0$ assez grand pour que, à partir de l’époque $t_0$, le
\Folio{120}%
point mobile ne rencontre plus aucun de ces cycles et reste, par conséquent, à l’intérieur d’une des régions que nous venons de définir.

Il arrivera alors que, à partir de l’époque $t_0$, la projection du point mobile sur le plan des $xy$ restera constamment à l’intérieur d’une certaine région finie R de ce plan.

Considérons sur la surface $\mathrm{S}_1$ le lieu des points, tels que la projection sur le plan des $xy$ de la trajectoire qui passe par ce point présente un point d’inflexion. Ce lieu sera algébrique et, par conséquent, ne pourra être rencontré qu’en un nombre fini de points par la trajectoire que nous considérons. Nous pouvons donc prendre $t_0$ assez grand pour que, à partir de cette époque $t_0$, la projection de cette trajectoire sur le plan des $xy$ ne présente plus de point d’inflexion et soit, par conséquent, une courbe convexe.

Le lieu des points de la surface $\mathrm{S}_1$ où l’on a $\frac{dx}{dt}=0$, et celui des points où l’on a $\frac{dy}{dt}=0$, sont encore algébriques. On peut en conclure, en raisonnant comme nous venons de le faire, que l’on peut prendre $t_0$ assez grand pour que, à partir de cette époque, $\frac{dx}{dt}$ et $\frac{dy}{dt}$ restent toujours de même signe, positifs par exemple.

Soient maintenant $\mathrm{M}_0$ la projection du point mobile au temps $t_0$, $\mathrm{M}_1$ la projection de ce point au temps $t_1$ ($t_1>t_0$). Par le point $\mathrm{M}_0$, je mène une parallèle à l’axe des $x$; par le point $\mathrm{M}_1$ je mène une parallèle à l’axe des $y$ rencontrant la première en P.

Soit R$'$ un rectangle dont les côtés soient parallèles aux deux axes et qui soit tel que la région R définie plus haut y soit située tout entière. Le triangle curviligne $\mathrm{M}_0\mathrm{M}_1\mathrm{P}$ formé par l’arc de trajectoire $\mathrm{M}_0\mathrm{M}_1$ et les deux droites $\mathrm{M}_0\mathrm{P}$, $\mathrm{M}_1\mathrm{P}$ sera \emph{convexe} et situé tout entier à l’intérieur de R$'$. Son périmètre sera donc plus petit que celui de R$'$.

Donc l’arc $\mathrm{M}_0\mathrm{M}_1$ est toujours plus petit que le périmètre de R$'$, et cela quel que soit le point $\mathrm{M}_1$. Donc la longueur de la projection de notre trajectoire serait finie, ce qui est absurde et nous oblige à rejeter l’hypothèse que la trajectoire soit de la quatrième catégorie.

D’où la conclusion suivante :

Toute trajectoire qui ne rencontre aucun cycle algébrique qu’en un nombre fini de points est un cycle fermé ou va aboutir à un nœud, où l’on doit l’arrêter.

\ornament

\Folio{121}%
\Unit{ch13}

\ChapHead{CHAPITRE XIII.}{DISTRIBUTION DES POINTS SINGULIERS.}

Reprenons la nappe $\mathrm{S}_1$, de genre $p$, et supposons que cette nappe ne présente ni point conique, ni courbe multiple.

Soient C le nombre des cols situés sur cette nappe, N le nombre des nœuds, F celui des foyers; je dis qu’on aura la relation
\[
\mathrm{N}+\mathrm{F}-\mathrm{C}=2-2p.
\]

Traçons sur la surface $\mathrm{S}_1$ un cycle quelconque. Ce cycle sera touché en certains de ses points par diverses trajectoires, mais les unes le toucheront extérieurement, les autres intérieurement. Soient E le nombre des contacts extérieurs, I celui des contacts intérieurs; le nombre
\[
\mathrm{J}=\frac{\mathrm{E}-\mathrm{I}-2}{2}
\]
s’appellera l’\emph{indice} du cycle. Si le cycle présente un point anguleux, il pourra arriver que la trajectoire qui passe par ce point traverse ce cycle en passant de l’extérieur à l’intérieur, auquel cas ce point ne doit pas compter pour un contact. Il pourra arriver aussi que cette trajectoire ne passe pas de l’extérieur du cycle à l’intérieur, mais reste constamment à l’extérieur si le point anguleux est saillant, ou constamment à l’intérieur si le point anguleux est rentrant. Alors le point anguleux devra compter pour un contact extérieur ou intérieur (\emph{voir} la première Partie, p. 35). Nous supposerons que le cycle a été choisi, de façon à partager la nappe $\mathrm{S}_1$ en deux régions dont une au moins simplement connexe.

Si la nappe $\mathrm{S}_1$ est de genre 0, les deux régions sont toutes deux simplement connexes, et il faudra une convention spéciale pour décider laquelle des deux doit être regardée comme l’intérieur du cycle.

Si la nappe $\mathrm{S}_1$ est de genre $>0$, l’une des régions sera simplement connexe, et l’autre multiplement connexe, et ce sera la première que l’on considérera comme l’intérieur du cycle.

Cela posé, joignons deux points A et B par trois arcs de courbe AMB, ANB,
\Folio{122}%
APB (\emph{fig}. 30). Nous déterminerons ainsi trois cycles
\[
\begin{gathered}
\mathrm{C}_1=\mathrm{ANBMA},\\
\mathrm{C}_2=\mathrm{APBNA},\\
\mathrm{C}_3=\mathrm{APBMA}.
\end{gathered}
\]
Le troisième pourra être regardé comme la somme des deux autres
\[
\mathrm{C}_3=\mathrm{C}_1+\mathrm{C}_2,
\]
je dis que l’on aura
\[
\operatorname{ind}.\,\mathrm{C}_3=\operatorname{ind}.\,\mathrm{C}_1+\operatorname{ind}.\,\mathrm{C}_2
\]
ou, ce qui revient au même,
\begin{equation}\tag{1}
\mathrm{E}_3-\mathrm{I}_3-\mathrm{E}_1+\mathrm{I}_1-\mathrm{E}_2+\mathrm{I}_2=-2,
\end{equation}
$\mathrm{E}_1$, $\mathrm{E}_2$, $\mathrm{E}_3$ étant le nombre des contacts extérieurs, $\mathrm{I}_1$, $\mathrm{I}_2$, $\mathrm{I}_3$ celui des contacts intérieurs des trajectoires avec les trois cycles.

\Fig{30}

Ces contacts se diviseront en cinq catégories :

1\textsuperscript{o} Ceux qui ont lieu le long de AMB.

2\textsuperscript{o} Ceux qui ont lieu le long de APB.

Les premiers n’appartiennent qu’aux cycles $\mathrm{C}_1$ et $\mathrm{C}_3$, les seconds n’appartiennent qu’aux cycles $\mathrm{C}_2$ et $\mathrm{C}_3$. Un contact d’une de ces deux catégories entrera donc deux fois dans le premier membre de l’égalité (1), une fois avec le signe $+$, une fois avec le signe $-$; les termes correspondants se détruiront.

3\textsuperscript{o} Ceux qui ont lieu le long de ANB.

Un contact de cette catégorie est extérieur pour $\mathrm{C}_1$ et intérieur pour $\mathrm{C}_2$, ou inversement. Il entrera donc deux fois dans le premier membre de l’égalité (1), une fois avec le signe $+$ et une fois avec le signe $-$. Les termes correspondants se détruiront.

\Folio{123}%
4\textsuperscript{o}
Ceux qui peuvent avoir lieu en A.

Suivant la position de la trajectoire qui passe en A, on pourra avoir :

Ou bien un contact extérieur pour les trois cycles;

Ou bien un contact extérieur pour le cycle $\mathrm{C}_1$ seulement ou pour le cycle $\mathrm{C}_2$ seulement;

Ou bien (dans le cas seulement où le point A serait un angle rentrant du cycle $\mathrm{C}_3$) un contact intérieur pour le cycle $\mathrm{C}_3$;

Ou bien encore (dans le cas seulement où le point A serait un angle rentrant des deux cycles $\mathrm{C}_1$ et $\mathrm{C}_3$) un contact intérieur pour les cycles $\mathrm{C}_1$ et $\mathrm{C}_3$ et un contact extérieur pour $\mathrm{C}_2$.

Dans tous les cas, la somme des termes correspondants du premier membre de (1) se réduira à $-1$.

5\textsuperscript{o} Les contacts qui ont lieu en B.

Pour la même raison, la somme des termes correspondants se réduira à $-1$.

Le premier membre de (1) se réduit donc à $-2$, de telle façon que cette égalité est vérifiée.

Donc l’indice d’un cycle total est égal à la somme des indices des cycles partiels qui le composent.

Cherchons maintenant à déterminer l’indice d’un cycle infiniment petit.

Si le cycle infiniment petit n’enveloppe aucun point singulier, nous pourrons toujours supposer qu’il est convexe, car, s’il ne l’était pas, on pourrait le décomposer en plusieurs cycles plus petits encore et convexes. Alors la figure 31 indique que le cycle a seulement deux contacts extérieurs avec les trajectoires MP et M$''$P$''$.

\FigPair{31}{32}

L’indice est donc égal à 0.

Si le cycle enveloppe un col, nous le supposerons encore convexe, et la figure 32 montrera qu’il a quatre contacts extérieurs, et que son indice est égal à 1.

\Folio{124}%
Si le cycle enveloppe un nœud ou un foyer, je dis que son indice est $-1$. En effet, dans le voisinage d’un nœud ou d’un foyer, on pourra toujours mener un cycle sans contact que nous supposerons tout entier intérieur au cycle considéré. Ce cycle considéré pourra alors être décomposé en plusieurs autres, à savoir : le cycle sans contact dont il vient d’être question et d’autres cycles convexes n’enveloppant pas le point singulier. L’indice du cycle sans contact sera égal à $-1$; celui des autres cycles, à 0.

L’indice du cycle total sera donc $-1$.

Il résulte de tout ce qui précède que l’indice d’un cycle quelconque est égal au nombre des cols qu’il contient diminué du nombre des nœuds et de celui des foyers.

Les centres qui sont des points singuliers exceptionnels rentreront, à ce point de vue, dans les foyers; en effet, autour d’un centre, on peut mener un cycle fermé avec deux contacts intérieurs et deux contacts extérieurs; ce cycle aura alors pour indice $-1$.

Nous allons maintenant partager la surface de la nappe $\mathrm{S}_1$ en un certain nombre de régions \emph{simplement connexes} en y traçant un certain nombre de cycles.

La somme des indices de tous ces cycles sera évidemment
\[
\mathrm{C}-\mathrm{F}-\mathrm{N}.
\]

Pour évaluer, d’une autre manière, cette somme d’indices, nous assimilerons à un polyèdre la figure formée par la nappe $\mathrm{S}_1$ divisée en régions simplement connexes.

Tout le monde connaît le théorème d’Euler, d’après lequel, si $\alpha$, $\beta$, $\gamma$ sont le nombre des faces, des arêtes et des sommets d’un polyèdre \emph{convexe}, on doit avoir
\[
\alpha-\beta+\gamma=2.
\]

Ce théorème s’étend aisément au cas où le polyèdre, au lieu d’être convexe, forme une surface de genre $p$; on trouve alors
\[
\alpha-\beta+\gamma=2-2p.
\]

Mais, en géométrie de situation, on n’a pas à s’inquiéter de la forme des faces et des arêtes; nous n’avons donc pas besoin de supposer que les faces du polyèdre sont planes, et ses arêtes rectilignes. Il en résulte que la figure, formée par la nappe $\mathrm{S}_1$, divisée en régions simplement connexes, est un véritable
\Folio{125}%
polyèdre curviligne auquel s’applique le théorème d’Euler. Les faces sont alors les régions simplement connexes elles-mêmes; une arête sera la portion du périmètre d’une de ces régions qui lui sert de frontière commune avec une région limitrophe; un sommet sera l’extrémité d’une arête, c’est-à-dire un point commun au périmètre de trois ou de plusieurs régions.

Supposons qu’un sommet soit commun au périmètre de $\nu$ régions; il sera assimilable à un angle solide à $\nu$ faces d’un polyèdre rectiligne. On aura, d’ailleurs,
\[
\sum \nu=2\beta.
\]

Nous pourrons, d’ailleurs, supposer que les angles, formés par les diverses arêtes qui aboutissent à un sommet, sont tous saillants.

Nous cherchons à évaluer, pour l’ensemble de nos cycles, l’excès du nombre $\sum\mathrm{E}$ des contacts extérieurs sur le nombre $\sum\mathrm{I}$ des contacts intérieurs.

D’abord nous n’aurons pas à nous préoccuper des contacts qui ont lieu en un point d’une arête; car, si un pareil contact est extérieur par rapport au cycle qui forme le périmètre d’une des deux régions auxquelles l’arête sert de frontière commune, il sera un contact intérieur pour le périmètre de la seconde de ces régions, et réciproquement.

Nous n’avons donc à considérer que les contacts qui peuvent avoir lieu aux sommets. Soit donc un sommet commun à $\nu$ cycles. La trajectoire qui passe en ce point traversera deux de ces cycles et aura un contact extérieur avec les $\nu-2$ autres. On a donc
\[
\sum\mathrm{E}-\sum\mathrm{I}=\sum(\nu-2)=\sum\nu-2\gamma=2\beta-2\gamma.
\]

La somme cherchée des indices est, d’ailleurs, égale à
\[
\sum \frac{\mathrm{E}-\mathrm{I}-2}{2}
=\frac12\left(\sum\mathrm{E}-\sum\mathrm{I}\right)-\alpha,
\]
ou à
\[
\beta-\alpha-\gamma=2p-2.
\]
Il vient donc
\[
\mathrm{C}-\mathrm{F}-\mathrm{N}=2p-2.
\]
\begin{flushright}c. q. f. d.\end{flushright}

Il résulte immédiatement de cette formule que les surfaces de genre 1 sont les seules qui puissent ne présenter aucun point singulier.

\ornament

\Folio{126}%
\Unit{ch14}

\ChapHead{CHAPITRE XIV.}{GÉNÉRALISATION DES DEUX PREMIÈRES PARTIES.}

Nous allons reprendre maintenant chacun des théorèmes des Chapitres IV à VI pour voir s’ils s’étendent au cas qui nous occupe et dans quelle mesure ils doivent être modifiés.

Le théorème VI, d’après lequel tout cycle algébrique a un nombre de contacts pair, est encore vrai, mais seulement des cycles qui divisent la nappe $\mathrm{S}_1$ en deux régions dont une au moins simplement connexe.

En effet, l’indice d’un pareil cycle, qui dépend du nombre des points singuliers qui y sont contenus, est essentiellement entier. Donc $\Sigma\mathrm{E}-\Sigma\mathrm{I}$ et, par conséquent, $\Sigma\mathrm{E}+\Sigma\mathrm{I}$, c’est-à-dire le nombre des contacts, sont toujours pairs.

Le théorème VII, d’après lequel, si l’on peut mener entre deux points un arc \emph{quelconque} sans contact, on peut aussi mener entre ces deux points un arc \emph{algébrique} sans contact, est encore vrai pour les équations de degré supérieur. On n’a pour s’en assurer qu’à se reporter à la démonstration de la page 38, première Partie. Nous aurons toutefois une modification à y introduire; nous représenterons l’arc sans contact par les équations
\[
x=\varphi(t),\qquad y=\psi(t),\qquad \mathrm{F}(x,y,z)=0,
\]
les extrémités de cet arc correspondant à $t=0$, $t=\pi$. La démonstration continuerait de la même façon que dans la première Partie.

Il importe de remarquer que les séries
\[
\begin{aligned}
\frac{dx}{dt}&=\sum m\mathrm{A}_m\cos mt-\frac{x_1}{2}\sin\frac{t}{2}+\frac{x_2}{2}\cos\frac{t}{2},\\
\frac{dy}{dt}&=\sum m\mathrm{B}_m\cos mt-\frac{y_1}{2}\sin\frac{t}{2}+\frac{y_2}{2}\cos\frac{t}{2}
\end{aligned}
\]
sont non seulement convergentes, mais uniformément convergentes, ce qui est nécessaire pour la suite de la démonstration; car la somme de la série
\[
\sum m\mathrm{A}_m\cos mt,
\]
reprenant la même valeur pour $t$ et pour $2\pi-t$, est une fonction continue de $t$ quand cette variable croît de $-\infty$ à $+\infty$.

\Folio{127}%
Le théorème VIII et sa démonstration subsistent aussi sans modification. Si donc on peut joindre deux points A et B par un arc sans contact, et si $\mathrm{A}_1$ et $\mathrm{B}_1$ sont deux points des trajectoires qui passent par A et B, on pourra également joindre $\mathrm{A}_1$ et $\mathrm{B}_1$ par un arc sans contact.

Le théorème IX s’énonce ainsi :

\emph{Si $\mathrm{AB}$ et $\mathrm{A}_1\mathrm{B}_1$ sont deux arcs de trajectoires et si $\mathrm{AA}_1$, $\mathrm{BB}_1$ sont des arcs algébriques ne coupant $\mathrm{AB}$ et $\mathrm{A}_1\mathrm{B}_1$ en aucun autre point que $\mathrm{A}$, $\mathrm{B}$, $\mathrm{A}_1$ et $\mathrm{B}_1$, les nombres des contacts de $\mathrm{AA}_1$ et de $\mathrm{BB}_1$ seront de même parité.}

Ce théorème subsistera encore dans le cas qui nous occupe, pourvu que le cycle $\mathrm{ABA}_1\mathrm{B}_1$\Sic{h127a} partage la nappe $\mathrm{S}_1$ en deux régions, dont une simplement connexe.

\Stmt
\textsc{Théorème X.} --- \emph{Si un arc de trajectoire qui ne passe par aucun point singulier est sous-tendu par un arc de courbe, le nombre des contacts de cet arc de courbe est impair.}

\Stmt
Ce théorème sera encore vrai, si le cycle formé par les deux arcs divise la nappe $\mathrm{S}_1$ en deux régions, dont une simplement connexe.

Ainsi les théorèmes du Chapitre IV, qui constituent ce que j’ai appelé la théorie des contacts, s’étendent avec quelques modifications au cas qui nous occupe. Je passe maintenant à la théorie des conséquents.

Soient
\[
x=\varphi(t),\qquad y=\psi(t)
\]
un arc algébrique sans contact, et $\mathrm{M}_0$, $\mathrm{M}_1$ deux points consécutifs d’intersection de cet arc avec une même trajectoire. $\mathrm{M}_1$ est le conséquent de $\mathrm{M}_0$, $\mathrm{M}_0$ l’antécédent de $\mathrm{M}_1$, et si $t_0$ et $t_1$ sont les valeurs de $t$ qui correspondent à ces deux points $\mathrm{M}_0$ et $\mathrm{M}_1$, la relation qui lie $t_1$ et $t_0$ est la loi de conséquence.

Les théorèmes XI et XII ne subsistent qu’avec d’importantes modifications sur lesquelles nous reviendrons plus loin.

Le théorème XIII, au contraire, reste vrai pour les équations de degré supérieur.

Si $t_1=\varphi_1(t_0)$ est la loi de conséquence, la fonction $\varphi_1$ est holomorphe. Il n’y a d’exception que pour les valeurs de $t_0$ qui correspondent à une trajectoire allant aboutir à un point singulier avant d’avoir rencontré de nouveau l’arc sans contact, et pour les valeurs de $t_0$ ou de $t_1$ qui correspondent aux extrémités de cet arc sans contact.

\Folio{128}%
Le théorème XIV reste vrai également, mais la démonstration doit être modifiée, car le cycle $\mathrm{M}_0\mathrm{H}\mathrm{M}_1\mathrm{N}_0\mathrm{M}_0$ dont il est question dans la démonstration donnée dans le Chapitre V pourrait ne pas partager la nappe $\mathrm{S}_1$ en deux régions. Mais soit $\mathrm{P}_0$ un point situé sur l’arc sans contact entre $\mathrm{N}_0$ et $\mathrm{M}_1$ (voir \emph{fig}. 10, p. 49, II\textsuperscript{e} Partie) et à une distance finie de $\mathrm{N}_0$. Soit $\mathrm{P}_1$ un point situé sur l’arc sans contact à droite de $\mathrm{M}_1$ et à une distance finie de ce point. Joignons $\mathrm{P}_0\mathrm{P}_1$ par un arc de courbe tel que le cycle fermé $\mathrm{M}_0\mathrm{M}_1\mathrm{P}_1\mathrm{P}_0\mathrm{M}_0$ enferme une région simplement connexe. La trajectoire $\mathrm{N}_0\mathrm{N}_1$ ne pourrait sortir de cette région sans s’éloigner de la trajectoire $\mathrm{M}_0\mathrm{M}_1$ à une distance finie ou sans la traverser, ce qui est impossible. Donc le point $\mathrm{N}_1$ doit être à droite du point $\mathrm{M}_1$.
\begin{flushright}C. Q. F. D.\end{flushright}

Je dis qu’on peut toujours mener sur la nappe $\mathrm{S}_1$ des cycles sans contact. En effet :

1\textsuperscript{o} Dans le voisinage des nœuds et des foyers, on peut tracer des cycles sans contact enveloppant des points singuliers.

2\textsuperscript{o} Si $\mathrm{M}_0$ et $\mathrm{M}_1$ sont deux points d’intersection consécutifs d’une trajectoire $\mathrm{M}_0\mathrm{P}\mathrm{M}_1$ et d’un arc sans contact $\mathrm{M}_0\mathrm{Q}\mathrm{M}_1$, le cycle $\mathrm{M}_0\mathrm{Q}\mathrm{M}_1\mathrm{P}\mathrm{M}_0$ pourra être regardé comme sans contact. Soient en effet $\mathrm{N}_0$ un point infiniment voisin de $\mathrm{M}_0$ et à droite de ce point comme dans la figure 10 que nous venons de citer, $\mathrm{N}_1$ le conséquent du point $\mathrm{N}_0$. Nous pourrons tracer dans la région infiniment mince comprise entre les deux trajectoires $\mathrm{M}_0\mathrm{M}_1$ et $\mathrm{N}_0\mathrm{N}_1$ un arc $\mathrm{N}_0\mathrm{R}\mathrm{M}_1$ ne coupant chaque trajectoire qu’une fois. Le cycle $\mathrm{N}_0\mathrm{R}\mathrm{M}_1\mathrm{Q}\mathrm{N}_0$, qui diffère infiniment peu de $\mathrm{M}_0\mathrm{P}\mathrm{M}_1\mathrm{Q}\mathrm{M}_0$, sera alors sans contact.

Ainsi donc, si la nappe $\mathrm{S}_1$ contient un nœud ou un foyer, on sera certain de pouvoir tracer un cycle sans contact; si elle n’en contient pas, toute trajectoire devra couper au moins un cycle algébrique en une infinité de points (à moins de se réduire à un cycle fermé, comme nous l’avons vu dans le Chapitre XII). Ce cycle algébrique pourra être partagé en un nombre fini d’arcs sans contact. Donc au moins un de ces arcs sans contact sera coupé par la trajectoire en une infinité de points. Parmi ces points, nous retiendrons deux points consécutifs $\mathrm{M}_0$ et $\mathrm{M}_1$ et ils nous donneront un cycle sans contact, ainsi qu’on vient de le voir. \emph{Il y a donc toujours des cycles sans contact à moins que toutes les trajectoires ne se réduisent à des cycles fermés.}

Si un cycle sans contact divise la nappe $\mathrm{S}_1$ en deux régions dont une simplement connexe, cette dernière contient au moins un nœud ou un foyer.

\Folio{129}%
En effet, l’indice du cycle sans contact est égal à $-1$. Si donc N, F et C désignent le nombre des nœuds, des foyers et des cols contenus à l’intérieur de notre région simplement connexe, on aura
\[
\mathrm{N}+\mathrm{F}-\mathrm{C}=1,
\]
ce qui démontre le théorème énoncé.

Supposons maintenant que le cycle sans contact divise la nappe $\mathrm{S}_1$ en deux régions pouvant toutes deux être multiplement connexes. Je dis qu’il y aura des points singuliers dans chacune de ces deux régions.

Soit R l’une de ces régions que je supposerai $q$ fois connexe. Il s’agit de trouver l’indice du cycle sans contact C en considérant la région R comme l’intérieur de ce cycle. Nous pourrons construire une calotte $\mathrm{R}_1$ simplement connexe et admettant pour frontière le cycle C. L’ensemble des deux régions R et $\mathrm{R}_1$ formera alors une surface fermée de genre $\frac{q-1}{2}$, ce qui prouve en passant que $q$ doit être impair (\emph{cf.} Riemann, \emph{Gesammelte Mathematische Werke}, 1\textsuperscript{re} éd., p. 12; Leipzig, Teubner, 1876). Posons donc
\[
q=2h+1.
\]

Si nous décomposons la région R en un certain nombre de régions simplement connexes, la surface fermée $\mathrm{R}+\mathrm{R}_1$ pourra être assimilée à un polyèdre. En appliquant à ce polyèdre le théorème d’Euler et en raisonnant comme dans le Chapitre précédent, on trouvera
\[
\text{indice de }\mathrm{C}=\Sigma i-2h,
\]
$\Sigma i$ désignant la somme des indices des cycles à l’aide desquels la région R a été partagée en régions simplement connexes. Or, si N, F et C sont les nombres des nœuds, des foyers et des cols de la région R, on a
\[
\Sigma i=\mathrm{C}-\mathrm{N}-\mathrm{F}.
\]
De plus, le cycle C étant sans contact, il vient
\[
\text{indice de }\mathrm{C}=-1;
\]
d’où
\[
\mathrm{C}-\mathrm{N}-\mathrm{F}=2h-1
\]
ou
\[
\mathrm{N}+\mathrm{F}+\mathrm{C}\equiv 1,\qquad (\mathrm{mod}.\ 2),
\]
ce qui prouve que N, F et C ne peuvent pas être nuls à la fois.

Au point de vue qui nous occupe en ce moment, toute trajectoire fermée et ne passant par aucun point singulier pourra être assimilée à un cycle sans
\Folio{130}%
contact, je veux dire que son indice sera égal à $-1$. Une trajectoire fermée n’a pas d’indice à proprement parler, mais les cycles qui en diffèrent infiniment peu en auront un, et je dis que cet indice sera $-1$.

En effet, il peut se présenter deux cas :

Soit $\mathrm{M}_0\mathrm{P}\mathrm{M}_0$ une trajectoire fermée, soit $\mathrm{A}\mathrm{M}_0\mathrm{B}$ un arc sans contact, soit $t$ le paramètre qui définit la position d’un point sur cet arc; soit 0 la valeur de $t$ qui correspond à $\mathrm{M}_0$. Soit
\[
t_1=\varphi_1(t_0)
\]
la loi de conséquence sur notre arc. On aura
\[
\varphi_1(0)=0.
\]

Il pourra se faire d’abord que la fonction $\varphi_1-t_0$ ne soit pas identiquement nulle. Dans ce cas, soient $t_0$ une valeur infiniment petite de $t$, $\mathrm{N}_0$ le point correspondant, $\mathrm{N}_1$ son conséquent et $t_1$ la valeur infiniment petite correspondante de $t$. Soit $\mathrm{N}_0\mathrm{Q}\mathrm{N}_1$ l’arc de trajectoire qui joint $\mathrm{N}_0$ à $\mathrm{N}_1$. Le cycle $\mathrm{N}_0\mathrm{Q}\mathrm{N}_1\mathrm{N}_0$ qui différera infiniment peu de $\mathrm{M}_0\mathrm{P}\mathrm{M}_0$ pourra être assimilé, d’après ce qu’on a vu plus haut, à un cycle sans contact. Dans ce cas, la trajectoire fermée $\mathrm{M}_0\mathrm{P}\mathrm{M}_0$ est un \emph{cycle limite} et jouit des propriétés de ces cycles démontrées dans la deuxième Partie\footnote{\emph{Voir} ce Tome, p. 53.}.

Il peut arriver aussi que la fonction $\varphi_1-t_0$ soit identiquement nulle. Dans ce cas, les trajectoires voisines de $\mathrm{M}_0\mathrm{P}\mathrm{M}_0$ sont des cycles fermés s’enveloppant mutuellement.

Si alors on mène un cycle infiniment peu différent de $\mathrm{M}_0\mathrm{P}\mathrm{M}_0$, le nombre de ses contacts extérieurs sera le même que celui de ses contacts intérieurs et son indice sera encore $-1$.
\begin{flushright}C. Q. F. D.\end{flushright}

Si donc une trajectoire fermée partage la nappe $\mathrm{S}_1$ en deux régions, il y aura des points singuliers dans chacune d’elles.

Donc \emph{tout cycle algébrique qui passe par tous les points singuliers rencontre tous ceux des cycles sans contact et toutes celles des trajectoires fermées qui partagent la nappe $\mathrm{S}_1$ en deux régions.}

C’est la généralisation du théorème XVI de la deuxième Partie\footnote{\emph{Voir} ce Tome, p. 60.}.

Passons maintenant à la généralisation du théorème XVIII qui est l’objet principal de ce Chapitre. Ce théorème généralisé s’énonce ainsi :

\Folio{131}%
\emph{On
peut sillonner la nappe $\mathrm{S}_1$ par une série de cycles et de polycycles (courbes fermées à point double), de telle façon que par chaque point de cette nappe passe un de ces cycles et un seul, excepté par les foyers et les nœuds qui seront regardés comme des cycles infiniment petits. Parmi ces cycles, les uns seront des cycles sans contact, les autres des trajectoires fermées.}

Si le genre $p$ de la nappe $\mathrm{S}_1$ est égal à 0, la généralisation est immédiate. En effet, pour démontrer sur la sphère les théorèmes X à XVIII des deux premières Parties\footnote{\emph{Voir} ce Tome, p. 42-65.}, nous nous sommes appuyés seulement sur une propriété de la sphère, celle d’être simplement connexe ou de genre 0.

Il est encore un autre cas où cette généralisation peut se faire immédiatement. Supposons qu’on ait découpé sur la nappe $\mathrm{S}_1$ une région R doublement connexe et limitée par deux cycles sans contact C et C$'$. Supposons de plus que cette région R ne renferme aucun point singulier. Je dis que le théorème XVIII s’appliquera à cette région, c’est-à-dire qu’on pourra sillonner cette région par une infinité de cycles K qui seront tous des cycles sans contact ou des trajectoires fermées.

Il est clair d’ailleurs que ces cycles K devront être disposés de façon à partager la région R en deux autres, la première, limitée par les cycles K et C, la seconde par les cycles K et C$'$. En d’autres termes, il n’est pas possible que le cycle K forme à lui seul la frontière d’une région R$'$ contenue tout entière dans R. En effet, l’indice de ce cycle est égal à $-1$, tandis que R, et par conséquent R$'$, ne renfermerait pas de point singulier.

Divisons maintenant, à l’aide d’un point M quelconque, toute trajectoire en demi-trajectoires analogues aux demi-caractéristiques des deux premières Parties\footnote{\emph{Voir} ce Tome, p. 8 et 44.}. L’une de ces demi-trajectoires comprendra les points où le point mobile passera après être passé au point M et l’autre les points où le point mobile était passé avant d’arriver au point M.

Les demi-trajectoires se diviseront alors en trois catégories :

1\textsuperscript{o} Les trajectoires fermées qui resteront tout entières à l’intérieur de R;

2\textsuperscript{o} Les demi-trajectoires qui s’étendront indéfiniment sans jamais se fermer, et sans jamais sortir de R;

\Folio{132}%
3\textsuperscript{o} Les demi-trajectoires qui sortent de R par l’un des cycles C et C$'$.

Nous commencerons par entourer les trajectoires fermées dans des \emph{anneaux limites} ainsi que nous l’avons fait dans la deuxième Partie (p. 61). A cet effet, joignons un point de C à un point de C$'$ par un arc algébrique quelconque. Cet arc algébrique pourra être décomposé en un nombre fini d’arcs sans contact. Par chacune des extrémités de ces divers arcs je fais passer un petit arc sans contact. J’ai ainsi tracé à l’intérieur de R un certain nombre d’arcs sans contact et je suis certain que toute demi-trajectoire de la première catégorie rencontrera au moins un d’entre eux.

Considérons un quelconque de ces arcs sans contact et cherchons quels sont ceux des points de cet arc qui ont un conséquent. Nous convenons pour cela que, si la trajectoire qui passe par un point $\mathrm{M}_0$ de l’arc sans contact sort de la région R ou si elle ne vient plus couper de nouveau l’arc sans contact, le point $\mathrm{M}_0$ sera regardé comme sans conséquent. Si, au contraire, la trajectoire qui passe en $\mathrm{M}_0$ vient couper de nouveau l’arc sans contact en un point $\mathrm{M}_1$, sans être sortie de R, le point $\mathrm{M}_1$ sera le conséquent de $\mathrm{M}_0$.

Parmi les arcs sans contact, en nombre fini, que j’ai tracés dans la région R, les uns ne seront rencontrés par aucune trajectoire fermée de la première catégorie et devront être rejetés, les autres seront rencontrés par au moins une trajectoire fermée; je les appellerai \emph{arcs auxiliaires}.

Considérons un arc auxiliaire quelconque; sur cet arc on pourra toujours trouver des points admettant un conséquent; car le point où il est coupé par une trajectoire fermée est son propre conséquent. De plus, aucune trajectoire issue d’un point de l’arc auxiliaire n’ira passer par un col, puisque la région R n’en renferme pas. La courbe de conséquence affectera donc l’une des formes indiquées sur la figure 11 (II\textsuperscript{e} Partie, p. 50).

Nous avons vu que, si l’on joint un point $\mathrm{M}_0$ d’un arc sans contact à son conséquent $\mathrm{M}_1$ par un arc de trajectoire $\mathrm{M}_0\mathrm{P}\mathrm{M}_1$, le cycle $\mathrm{M}_0\mathrm{P}\mathrm{M}_1\mathrm{M}_0$ peut être regardé comme un cycle sans contact. Il y aurait exception, bien entendu, si les deux points $\mathrm{M}_0$ et $\mathrm{M}_1$ se confondaient, auquel cas le cycle sans contact se réduirait à une trajectoire fermée. Nous traçons les cycles sans contact ainsi obtenus pour tous les points de l’arc auxiliaire qui admettent un conséquent. L’ensemble de ces cycles formera alors un anneau limite comme ceux que nous avons envisagés dans la deuxième Partie.

Cet anneau limite sera sillonné par une série de cycles sans contact dont
\Folio{133}%
quelques-uns se réduiront à des trajectoires fermées. De plus, cet anneau limite partagera la région R en deux autres régions analogues R$'$ et R$''$, ne renfermant plus qu’un nombre moindre d’arcs auxiliaires.

En continuant de la sorte sur les deux régions R$'$ et R$''$, on arrivera à partager la région R en un certain nombre d’anneaux limites et en un certain nombre de régions interannulaires à l’intérieur desquelles on ne pourra plus tracer aucune trajectoire fermée (\emph{cf.} II\textsuperscript{e} Partie, p. 63).

Considérons une de ces régions interannulaires; elle sera tout à fait analogue à la région R; seulement on n’y pourra pas tracer de demi-trajectoires de la première catégorie. Je dis qu’on n’en pourra pas non plus tracer de la deuxième.

En effet, toute demi-trajectoire de la deuxième catégorie admet un cycle limite qui ne pourrait être qu’une demi-trajectoire de la première; car, dans l’intérieur de la région R, les théorèmes du Chapitre V s’appliquent sans restriction; donc une demi-trajectoire ne peut rester constamment à l’intérieur de la région interannulaire qui n’est traversée par aucune trajectoire de la première catégorie.

Ainsi une région interannulaire ne peut renfermer que des demi-trajectoires de la troisième catégorie; d’où il suit que toute trajectoire qui traverse cette région va aboutir de part et d’autre à deux extrémités situées sur les deux cycles $\gamma$ et $\gamma'$ qui limitent la région. Il n’est pas possible que les deux extrémités soient sur un même cycle $\gamma$; car un arc sans contact ne peut sous-tendre un arc de trajectoire.

Donc toute trajectoire tracée dans la région interannulaire va d’un point du cycle $\gamma$ à un point du cycle $\gamma'$; ce qui démontre la possibilité de sillonner cette région de cycles sans contact.

Le théorème XVIII est donc démontré pour la région R.

Un cas particulier digne d’intérêt est celui où la loi de conséquence sur un des arcs auxiliaires s’écrit $t_1=t_0$. On reconnaîtrait alors par un raisonnement analogue à celui que nous avons employé à la fin du Chapitre XI, en remarquant que la région R ne renferme aucun point singulier, que toutes les trajectoires qui traversent cette région sont fermées.

Si on laisse de côté ce cas particulier, toutes les trajectoires fermées sont des cycles limites; et le théorème XVII, d’après lequel ces cycles limites sont en nombre fini, se généralise aisément. (Il ne s’agit jusqu’ici, bien entendu, que des cycles limites et trajectoires fermées situés tout entiers à l’intérieur de R.)

\Folio{134}%
Les théorèmes XVII et XVIII sont encore vrais quand un des cycles C et C$'$ qui limitent la région R, au lieu d’être un cycle sans contact, devient une trajectoire fermée. Il y aurait exception toutefois pour le théorème XVII si le cycle C se réduisait à une trajectoire fermée allant passer par un col.

Il me reste, pour démontrer les théorèmes XVII et XVIII dans toute leur généralité, à faire voir la possibilité de décomposer la nappe $\mathrm{S}_1$ en un certain nombre de régions telles que R.

Pour cela, nous allons d’abord faire quelques remarques préliminaires.

Nous avons vu que si l’on joint deux points $\mathrm{M}_0$ et $\mathrm{M}_1$ d’un arc sans contact par un arc de trajectoire $\mathrm{M}_0\mathrm{P}\mathrm{M}_1$, le cycle $\mathrm{M}_0\mathrm{M}_1\mathrm{P}\mathrm{M}_0$ peut être regardé comme sans contact, c’est-à-dire que par chacun de ses points on peut mener un cycle sans contact qui diffère infiniment peu du cycle $\mathrm{M}_0\mathrm{M}_1\mathrm{P}\mathrm{M}_0$.

De même, supposons qu’un arc de trajectoire $\mathrm{M}_0\mathrm{Q}\mathrm{M}_1$ vienne aboutir en $\mathrm{M}_1$ à un cycle sans contact $\mathrm{M}_1\mathrm{P}\mathrm{M}_1$. Je dis que le cycle $\mathrm{M}_1\mathrm{P}\mathrm{M}_1\mathrm{Q}\mathrm{M}_0\mathrm{Q}\mathrm{M}_1$ pourra être regardé comme sans contact.

En effet, soient $\mathrm{M}_0'\mathrm{Q}'\mathrm{M}_1'$, $\mathrm{M}_0''\mathrm{Q}''\mathrm{M}_1''$, $\ldots$, $\mathrm{M}_0^k\mathrm{Q}^k\mathrm{M}_1^k$ des arcs de trajectoire infiniment peu différents de $\mathrm{M}_0\mathrm{Q}\mathrm{M}_1$. Nous pourrons toujours tracer un arc de courbe, quittant le cycle sans contact $\mathrm{M}_1\mathrm{P}\mathrm{M}_1$ en $\mathrm{M}_1'$, coupant chacun de ces arcs de trajectoire en un seul point, allant passer par le point $\mathrm{M}_0$ et venant rejoindre le cycle sans contact en $\mathrm{M}_1^k$. Le cycle fermé $\mathrm{M}_1^k\mathrm{P}\mathrm{M}_1'\mathrm{Q}''\mathrm{M}_0\mathrm{M}_1^k$, qui diffère infiniment peu de $\mathrm{M}_1\mathrm{P}\mathrm{M}_1\mathrm{Q}\mathrm{M}_0\mathrm{Q}\mathrm{M}_1$, sera alors sans contact.

Imaginons maintenant qu’on ait tracé sur la nappe $\mathrm{S}_1$ un certain nombre de cycles sans contact (ou de trajectoires fermées), et qu’on ait déterminé ainsi sur cette nappe une certaine région P limitée par ces divers cycles sans contact. (Il peut se faire que la région P contienne la nappe $\mathrm{S}_1$ tout entière; ainsi supposons que $\mathrm{S}_1$ soit un tore, et qu’on ait tracé sur ce tore un cercle méridien C qui soit un cycle sans contact. La nappe $\mathrm{S}_1$ forme alors tout entière une région P limitée par \emph{deux} cycles, car on devra distinguer les deux lèvres de la coupure que l’on a faite sur le tore.)

Cela posé, je dis que par tout point $\mathrm{M}_0$ de la région P on peut tracer \emph{à l’intérieur de cette région} un cycle sans contact. Considérons, en effet, la demi-trajectoire qui passe par $\mathrm{M}_0$. Voici les cas qui pourront se présenter :

1\textsuperscript{o} Il pourra arriver que la demi-trajectoire se ferme sans être sortie de la région P. C’est le seul cas d’exception; on ne pourra pas faire passer par le point $\mathrm{M}_0$ de cycle sans contact, mais seulement une trajectoire
fermée.

\Folio{135}%
2\textsuperscript{o} Ou bien que la demi-trajectoire $\mathrm{M}_0\mathrm{Q}\mathrm{M}_1$ sorte de la région P en $\mathrm{M}_1$ par un des cycles sans contact qui la limitent, par exemple par le cycle $\mathrm{M}_1\mathrm{H}\mathrm{M}_1$. Dans ce cas, le cycle $\mathrm{M}_1\mathrm{H}\mathrm{M}_1\mathrm{Q}\mathrm{M}_0\mathrm{Q}\mathrm{M}_1$ peut être regardé comme sans contact, ainsi qu’on vient de le voir.

3\textsuperscript{o} Ou bien que la demi-trajectoire aboutisse à un nœud ou à un foyer. Ce cas se ramène au précédent, car on peut entourer le nœud ou le foyer d’un petit cycle sans contact, que la trajectoire est obligée de traverser pour aboutir au nœud ou au foyer.

4\textsuperscript{o} Ou bien que la demi-trajectoire s’étende indéfiniment, sans se fermer, sans aboutir à un nœud ou à un foyer, et sans sortir de la région P. On pourra alors trouver, dans la région P, un arc sans contact qui coupe la demi-trajectoire en deux points $\mathrm{N}_0$ et $\mathrm{N}_1$. Il s’ensuit, d’après le théorème VIII, qu’on pourra joindre $\mathrm{M}_0$ à un autre point $\mathrm{M}_1$ de la demi-trajectoire par un arc sans contact. Dans ce cas, le cycle formé par l’arc sans contact $\mathrm{M}_0\mathrm{M}_1$ et par l’arc de trajectoire $\mathrm{M}_0\mathrm{M}_1$ pourra être regardé comme sans contact.

Ainsi l’on pourra toujours mener, par le point $\mathrm{M}_0$ et dans la région P, un cycle sans contact qui pourra, dans certains cas, se réduire à une trajectoire fermée.

Si le point $\mathrm{M}_0$ est un col, il aboutit à ce col, non pas deux, mais quatre demi-trajectoires. On peut alors mener par le point $\mathrm{M}_0$ \emph{deux} cycles sans contact formant, par leur ensemble, une courbe fermée à point double.

Cela posé, voici comment nous opérerons pour partager la nappe $\mathrm{S}_1$ en régions analogues à R. Nous commencerons par envelopper tous les nœuds et tous les foyers par des cycles infiniment petits sans contact. Soit dans la région P ainsi déterminée un col quelconque; par ce col, je pourrai faire passer deux cycles sans contact; j’aurai alors divisé la nappe $\mathrm{S}_1$ en régions P plus petites; j’opérerai de même sur chacun des cols, et j’aurai finalement partagé la nappe $\mathrm{S}_1$ en un certain nombre de régions R limitées par des cycles sans contact et ne contenant aucun point singulier.

Je dis que chacune de ces régions est doublement connexe et limitée par deux cycles seulement.

Supposons, en effet, que la région R soit $q$ fois connexe et limitée par $n$ cycles.

Nous aurons d’abord (\emph{voir} Riemann, \emph{loc. cit.}, p. 12)
\[
q>n>0,\qquad q\equiv n\pmod{2}.
\]

\Folio{136}%
De plus, chacun des cycles a pour indice $-1$, et il n’y a pas de point singulier dans la région. Si nous fermons la région R en construisant, sur chacun des cycles C qui la limitent, une calotte simplement connexe, puis que nous divisions la région elle-même en domaines simplement connexes par des cycles C$'$, nous obtiendrons une sorte de polyèdre curviligne qui sera de genre $\frac{q-n}{2}$. Le théorème d’Euler nous donnera donc
\[
\Sigma i+\Sigma i'=q-n-2,
\]
si l’on désigne par $\Sigma i$ la somme des indices des cycles C et par $\Sigma i'$ la somme des indices des cycles C$'$. Or on a
\[
\Sigma i=-n,
\qquad
\Sigma i'=0,
\]
d’où
\[
q=2,\qquad n=2.
\]
\begin{flushright}C. Q. F. D.\end{flushright}

Ainsi toutes nos régions sont doublement connexes et limitées par deux cycles : nous pouvons donc sillonner chacune d’elles de cycles sans contact, ce qui démontre le théorème XVIII dans toute sa généralité.

Quand on aura construit sur la nappe $\mathrm{S}_1$ une série de cycles sans contact et de cycles limites s’enveloppant mutuellement, on pourra s’en servir pour construire les trajectoires elles-mêmes.

Si un cycle sans contact divise $\mathrm{S}_1$ en deux régions, il ne pourra être coupé en plus d’un point par une même trajectoire.

Cela ne sera plus vrai, au contraire, si le cycle sans contact ne partage pas $\mathrm{S}_1$ en deux régions; mais, même dans ce cas, la considération des cycles sans contact n’en conserve pas moins une importance capitale. C’est ce que l’on comprendra mieux par les exemples que je vais donner dans le Chapitre suivant.

\ornament

\par\Needspace{13\baselineskip}
\clearpage
\Unit{xv}
\Folio{137}%

\ChapHead{CHAPITRE XV.}{ÉTUDE PARTICULIÈRE DU TORE.}

Les surfaces de genre 1 sont, comme on l’a vu, les seules sur lesquelles il puisse n’exister aucun point singulier. Après le cas des surfaces de genre zéro, qui ne diffère pas en réalité de ceux qui ont été traités dans les deux premières Parties, le cas le plus simple qui puisse se présenter est celui des surfaces de genre 1 sans point singulier. C’est donc celui que nous allons étudier en détail.

Pour fixer davantage encore les idées, je supposerai que la surface $\mathrm{S}_1$ se réduit au tore
\[
z^2+\bigl(\mathrm{R}-\sqrt{x^2+y^2}\bigr)^2=r^2.
\]

Mais tout ce que nous dirons du tore s’appliquera à une surface quelconque du genre 1, qui n’en diffère pas au point de vue de la géométrie de situation.

Nous poserons
\[
\begin{aligned}x&=(\mathrm{R}+r\cos\omega)\cos\varphi,\\
y&=(\mathrm{R}+r\cos\omega)\sin\varphi,\\
z&=r\sin\omega.\end{aligned}
\]

Nous mettrons les équations différentielles sous la forme
\[
\frac{d\omega}{dt}=\Omega,\qquad \frac{d\varphi}{dt}=\Phi.
\]
$\Omega$ et $\Phi$ devront être des polynomes entiers en $\cos\omega$, $\sin\omega$, $\cos\varphi$ et $\sin\varphi$.

On trouve, d’ailleurs,
\[
\begin{gathered}\cos\varphi=\frac{x(x^2+y^2+z^2+\mathrm{R}^2-r^2)}{2\mathrm{R}(x^2+y^2)},\qquad \sin\varphi=\cos\varphi\frac{y}{x},\\
\sin\omega=\frac{z}{r},\qquad \cos\omega=\frac{x\cos\varphi+y\sin\varphi-\mathrm{R}}{r},\end{gathered}
\]
ce qui montre que si $\Omega$ et $\Phi$ sont des polynomes entiers en $\cos\omega$, $\sin\omega$, $\cos\varphi$ et $\sin\varphi$, $\dfrac{dx}{dt}$, $\dfrac{dy}{dt}$ et $\dfrac{dz}{dt}$ seront des fonctions rationnelles en $x$, $y$ et $z$.

Pour bien saisir la suite de la discussion, il faut se reporter aux Chapitres VIII et IX (II\textsuperscript{e} Partie). Nous allons, en effet, appliquer les mêmes méthodes et partager le tore en régions acycliques (sillonnées par des cycles
\Folio{138}%
sans contact, parmi lesquels il n’y a aucun cycle limite), en régions cycliques (sillonnées par des cycles sans contact, parmi lesquels il y a certainement des cycles limites), en régions monocycliques (où il y a un cycle limite \emph{et un seul}), et en régions douteuses (où l’on ne saurait affirmer qu’il y ait ni qu’il n’y ait pas de cycle limite). La discussion sera terminée lorsqu’il ne restera plus que des régions acycliques et monocycliques.

Le problème revient donc à savoir si une région est cyclique, et si elle est monocyclique. Voici les règles que nous appliquerons pour le reconnaître, et qui ne seront autre chose que celles que nous avons exposées dans le Chapitre VIII.

1\textsuperscript{o} Soit une région $\mathrm{R}$ doublement connexe limitée par deux cycles sans contact $\mathrm{C}$ et $\mathrm{C}'$, et soit $\mathrm{AMB}$ un arc algébrique quelconque coupant ces deux cycles en $\mathrm{A}$ et en $\mathrm{B}$. Considérons un observateur suivant cet arc et pénétrant dans la région $\mathrm{R}$ par le point $\mathrm{A}$. S’il a à sa droite la demi-trajectoire qui s’étend dans la région $\mathrm{R}$ à partir du point $\mathrm{A}$, nous dirons que le cycle $\mathrm{C}$ est positif, il sera négatif dans le cas contraire. Supposons maintenant que l’observateur, en suivant cet arc, sorte de la région $\mathrm{R}$ par le point $\mathrm{B}$. De ce point $\mathrm{B}$ partiront deux demi-trajectoires, l’une s’étendant à l’intérieur de $\mathrm{R}$, l’autre à l’extérieur de cette région. C’est cette dernière que nous considérerons. Si elle est à la droite de l’observateur, le cycle $\mathrm{C}'$ sera positif (\emph{cf.} Chap. VIII, p.~76).

Si les deux cycles sont de même signe, le nombre des cycles limites contenus dans la région $\mathrm{R}$ est de même parité que le nombre des contacts de l’arc $\mathrm{AMB}$; il est de parité différente dans le cas contraire.

En particulier, supposons que les deux cycles $\mathrm{C}$ et $\mathrm{C}'$ soient deux cercles méridiens $\varphi=\varphi_0$ et $\varphi=\varphi_1$. Supposons que, dans la région $\mathrm{R}$ et sur sa frontière, $\Omega$ soit constamment de même signe; supposons que le long du cycle $\mathrm{C}$ on ait
\[
\frac{d\varphi}{dt}>0
\]
et que le long du cycle $\mathrm{C}'$ on ait
\[
\frac{d\varphi}{dt}<0.
\]

Prenons pour l’arc $\mathrm{AMB}$ l’arc de parallèle $\omega=0$, qui est sans contact. Les deux cycles seront de signe contraire. Le nombre des cycles limites contenus dans $\mathrm{R}$ sera donc impair. Donc cette région est certainement cyclique.

2\textsuperscript{o} Soient $\rho$ et $\theta$ les coordonnées polaires d’un point dans un plan; supposons
\Folio{139}%
qu’on établisse entre $\omega$ et $\varphi$ d’une part, $\rho$ et $\theta$ d’autre part, une relation telle que la région $\mathrm{R}$ du tore et une certaine région $\mathrm{R}_1$ doublement connexe du plan se correspondent point par point et d’une façon uniforme. Supposons que, toutes transformations faites, l’équation différentielle proposée s’écrive
\[
\frac{d\rho}{d\theta}=\varphi(\rho,\theta).
\]

Si dans la région $\mathrm{R}$ il y a plus de deux cycles limites\Slp{h139a}, il y aura forcément dans la région des points où
\[
\frac{d\varphi}{d\rho}=0\qquad \text{ou bien}\qquad \varphi=\infty
\]
(\emph{cf.} Chap. XIII, théorème XIX).

Soient, en particulier,
\[
\theta=\omega,\qquad \rho=\varphi+\mathrm{K},
\]
$\mathrm{K}$ étant une constante quelconque.

Si dans la région $\mathrm{R}$ la fonction $\Omega$ ne s’annule pas, ni non plus la fonction $\dfrac{d\Phi}{d\varphi}$, la région $\mathrm{R}$ est certainement acyclique ou monocyclique.

Nous étudierons d’abord l’exemple suivant :
\[
\frac{d\varphi}{dt}=a+b\cos\omega-\cos\varphi,\qquad \frac{d\omega}{dt}=c,
\]
$a$, $b$, $c$ étant des constantes telles que
\[
a>b>0,\qquad a+b<1,\qquad c>0
\]

Nous poserons
\[
a+b=\cos\varphi_0,\qquad a-b=\cos\varphi_1,
\]
les angles $\varphi_0$ et $\varphi_1$ étant compris entre 0 et $\dfrac{\pi}{2}$.

La valeur de $\dfrac{d\omega}{dt}$ ne s’annulant jamais, tous les parallèles $\omega=\mathrm{const.}$ sont des cycles sans contact. Voilà donc un premier système de cycles sans contact parmi lesquels il n’y a aucun cycle limite.

Maintenant, on voit aisément que, si $\varphi$ est compris entre $\varphi_1$ et $2\pi-\varphi_1$, $\dfrac{d\varphi}{dt}$ est positif, et que, si $\varphi$ est compris entre $-\varphi_0$ et $+\varphi_0$, $\dfrac{d\varphi}{dt}$ est négatif. Le tore se trouve ainsi partagé en quatre régions, les régions
\[
\varphi_1<\varphi<2\pi-\varphi_1,\qquad -\varphi_0<\varphi<\varphi_0,
\]
\Folio{140}%
où tous les méridiens sont des cycles sans contact (ce sont des régions acycliques), et les régions $\mathrm{R}$ ($\varphi_0<\varphi<\varphi_1$) et $\mathrm{R}'$ ($-\varphi_1<\varphi<-\varphi_0$) qui sont douteuses.

Considérons, en particulier, la région $\mathrm{R}$. Je dis d’abord qu’elle est cyclique, car on a
\[
\begin{aligned}\frac{d\varphi}{dt}>0&\qquad\text{pour le cycle}\ \varphi=\varphi_1,\\
\frac{d\varphi}{dt}<0&\qquad\text{pour le cycle}\ \varphi=\varphi_0,\end{aligned}
\]
et, de plus,
\[
\frac{d\omega}{dt}>0.
\]

Les deux cycles sans contact $\varphi=\varphi_1$ et $\varphi=\varphi_0$ qui limitent la région $\mathrm{R}$ sont donc de signe contraire, si l’on prend pour l’arc $\mathrm{AMB}$, dont il a été question plus haut, l’arc sans contact $\omega=0$. Donc la région $\mathrm{R}$ contient au moins un cycle limite.

De plus, elle n’en peut contenir plus d’un; car, si elle en contenait deux, on devrait avoir à l’intérieur de $\mathrm{R}$ soit $\Omega=0$, soit $\dfrac{d\Phi}{d\varphi}=0$.

Or $\Omega$ ne s’annule jamais, et $\dfrac{d\Phi}{d\varphi}=\sin\varphi$ ne peut s’annuler que pour $\varphi=m\pi$, c’est-à-dire en dehors de $\mathrm{R}$.

Donc dans la région $\mathrm{R}$ on peut tracer un cycle limite et un seul, que j’appelle $\mathrm{C}$.

Pour la même raison, dans la région $\mathrm{R}'$, on peut tracer un cycle limite et un seul que j’appelle $\mathrm{C}'$.

Nous sommes donc conduits à un second système de cycles sans contact parmi lesquels il y a deux cycles limites $\mathrm{C}$ et $\mathrm{C}'$ et une infinité de méridiens.

Les deux cycles $\mathrm{C}$ et $\mathrm{C}'$ partagent le tore en deux régions $\mathrm{P}$ et $\mathrm{P}'$, toutes deux sillonnées de cycles sans contact. Considérons le point mobile dont le mouvement est défini par nos équations différentielles. Si, à l’origine du temps, ce point mobile est dans une des deux régions $\mathrm{P}$ ou $\mathrm{P}'$, il n’en pourra jamais sortir. Si donc sa coordonnée $\varphi$ est à l’origine du temps comprise entre $\varphi_1$ et $2\pi-\varphi_1$, elle restera toujours comprise entre $\varphi_0$ et $2\pi-\varphi_0$.

De plus, dès que le point mobile aura franchi un des cycles sans contact du second système, il ne pourra plus le franchir de nouveau. Quand le temps croîtra indéfiniment, le point mobile se rapprochera asymptotiquement de l’un des deux cycles $\mathrm{C}$ et $\mathrm{C}'$.

\Folio{141}%
En d’autres termes, et pour reprendre le langage du Chapitre X, l’orbite du point mobile sera instable.

Le second exemple que nous traiterons sera encore plus simple que le précédent.

J’écrirai simplement
\[
\frac{d\omega}{dt}=a,\qquad \frac{d\varphi}{dt}=b,
\]
$a$ et $b$ étant deux constantes positives. On voit immédiatement que tous les parallèles et tous les méridiens sont des cycles sans contact, et que l’intégrale générale s’écrit
\[
\frac{\omega}{a}=\frac{\varphi}{b}=\mathrm{const.}
\]

Si le rapport $\dfrac{a}{b}$ est commensurable, toutes les trajectoires sont fermées; il y a donc stabilité.

Supposons maintenant que le rapport $\dfrac{a}{b}$ soit incommensurable; il y aura encore stabilité en ce sens, que si l’on considère une portion $p$ du tore, si petite qu’elle soit, cette portion sera traversée une infinité de fois par une quelconque des trajectoires. Si le point mobile occupe à l’origine des temps un certain point $\mathrm{A}$, il ne viendra pas repasser en ce point, mais il viendra une infinité de fois passer en des points infiniment voisins.

Considérons la courbe
\[
\omega=c\varphi+d,
\]
$c$ étant une constante commensurable et $d$ une constante quelconque. Cette courbe sera un cycle fermé, et il est aisé de voir que ce sera toujours un cycle sans contact.

On peut donc tracer sur le tore une infinité de systèmes de cycles sans contact, parmi lesquels il n’y aura aucun cycle limite.

Les deux exemples qui précèdent suffisent déjà pour faire comprendre que la présence d’un cycle limite est un signe d’instabilité, et l’absence d’un pareil cycle, un signe de stabilité. Mais, pour mieux se rendre compte de ce fait important, il est indispensable de pénétrer plus avant dans la question.

Nous supposerons, dans ce qui va suivre, que $\omega$ et $\varphi$ vont constamment en croissant avec le temps, c’est-à-dire que $\Omega$ et $\Phi$ sont toujours positifs, et de plus qu’il n’y a sur le tore aucun point singulier.

Considérons le méridien $\varphi=0$, qui sera un cycle sans contact. Soit $\mathrm{M}(0)$
\Folio{142}%
un point de ce méridien où se trouve le point mobile à l’origine des temps. Ce point aura pour coordonnées
\[
(\varphi=0,\ \omega=\omega_0).
\]
Si l’on fait croître le temps, $\omega$ et $\varphi$ croîtront également, de sorte que $\varphi$ finira par devenir égal à $2\pi$; le point mobile sera venu alors en un point $\mathrm{M}(1)$ qui sera situé sur le cycle sans contact $\varphi=0$ d’où nous sommes partis, qui sera le conséquent du point $\mathrm{M}(0)$ et qui aura pour coordonnées
\[
(\varphi=2\pi,\ \omega=\omega_1).
\]

Les deux quantités $\omega_0$ et $\omega_1$ seront liées par une certaine relation qui n’est autre chose que la loi de conséquence du Chapitre V. J’écrirai cette loi sous la double forme
\[
\omega_1=\psi(\omega_0),\qquad \omega_0=\theta(\omega_1).
\]

Les hypothèses faites permettent d’énoncer au sujet de cette loi de conséquence les principes suivants :

\emph{Premier principe.} --- La fonction $\psi$ est continue.

\emph{Deuxième principe.} --- La fonction $\psi$ croît constamment avec $\omega_0$, de telle sorte que
\[
\frac{d\omega_1}{d\omega_0}>0,
\]
et, de plus, on a
\[
\psi(\omega_0+2\pi)=\psi(\omega_0)+2\pi.
\]

\emph{Troisième principe.} --- La fonction $\psi$ est holomorphe pour toutes les valeurs réelles de $\omega_0$.

D’ailleurs, il est clair que la fonction $\theta$ jouit des mêmes propriétés que la fonction $\psi$.

Soient maintenant $\mathrm{M}(1)$, $\mathrm{M}(2)$, \ldots, $\mathrm{M}(i)$ les conséquents successifs et $\mathrm{M}(-1)$, $\mathrm{M}(-2)$, \ldots, $\mathrm{M}(-i)$ les antécédents successifs de $\mathrm{M}(0)$. Leurs coordonnées $\omega_1$, $\omega_2$, \ldots, $\omega_{-1}$, $\omega_{-2}$, \ldots{} nous seront données par les équations
\[
\begin{alignedat}{4}\omega_1&=\psi(\omega_0),&\qquad \omega_2&=\psi\psi(\omega_0),&\qquad \omega_3&=\psi\psi\psi(\omega_0),&\qquad &\ldots,\\
\omega_{-1}&=\theta(\omega_0),&\qquad \omega_{-2}&=\theta\theta(\omega_0),&\qquad \omega_{-3}&=\theta\theta\theta(\omega_0),&\qquad &\ldots.\end{alignedat}
\]

Les points $\mathrm{M}$ forment un ensemble de points que j’appellerai $\mathrm{P}$, d’après la notation adoptée par M. Cantor. J’appellerai $\mathrm{P}'$ l’ensemble dérivé de $\mathrm{P}$, c’est-à-dire l’ensemble des points dans le voisinage desquels il y a une infinité de
\Folio{143}%
points appartenant à l’ensemble $\mathrm{P}$. Enfin je désignerai par
\[
\mathrm{D}(\mathrm{P},\mathrm{Q})
\]
l’ensemble des points communs à deux ensembles $\mathrm{P}$ et $\mathrm{Q}$. Je renverrai, pour plus de détails sur les ensembles de points et l’emploi des notations qui précèdent, à divers Mémoires de M. Cantor, parus en allemand dans les \emph{Mathematische Annalen} (t.~15, 17, 20, 21) et en français dans les \emph{Acta mathematica} (t.~2, p.~349-408).

Je puis alors me poser les questions suivantes :

1\textsuperscript{o} Quelles sont les propriétés de l’ensemble $\mathrm{P}$ des points $\mathrm{M}$ et de ses dérivés ?

2\textsuperscript{o} Dans quel ordre circulaire sont distribués les points $\mathrm{M}$ sur le cercle méridien $\varphi=0$ ?

Je vais démontrer d’abord que l’on a
\[
\mathrm{D}(\mathrm{P},\mathrm{P}')=0
\]
ou bien
\[
\mathrm{D}(\mathrm{P},\mathrm{P}')=\mathrm{P}.
\]
En d’autres termes, si l’ensemble $\mathrm{P}$ a un point commun avec son dérivé $\mathrm{P}'$, tous ses points feront partie de cet ensemble dérivé.

En effet, soit $\mathrm{M}(i)$ un point de $\mathrm{P}$ appartenant à $\mathrm{P}'$; d’après la définition de $\mathrm{P}'$, il y aura, dans le voisinage de $\mathrm{M}(i)$, une infinité de points appartenant à $\mathrm{P}$. Nous pourrons donc trouver une série de points
\[
\mathrm{M}(k_1),\quad \mathrm{M}(k_2),\quad \ldots,\quad \mathrm{M}(k_p),\quad \ldots
\]
appartenant à $\mathrm{P}$, et tels que
\[
\lim\mathrm{M}(k_p)=\mathrm{M}(i)\qquad \text{pour}\qquad p=\infty.
\]
Cela posé, soit $\mathrm{M}(\nu)$ un point quelconque de $\mathrm{P}$. Considérons les points
\[
\mathrm{M}(k_1-i+\nu),\quad \mathrm{M}(k_2-i+\nu),\quad \ldots,\quad \mathrm{M}(k_p-i+\nu),\quad \ldots.
\]
En vertu de la continuité de la fonction $\psi$, on aura
\[
\lim\mathrm{M}(k_p-i+\nu)=\mathrm{M}(\nu)\qquad \text{pour}\qquad p=\infty.
\]
Donc $\mathrm{M}(\nu)$, et, par conséquent, tout point de $\mathrm{P}$ appartient à $\mathrm{P}'$.
\begin{flushright}C. Q. F. D.\end{flushright}

La condition $\mathrm{D}(\mathrm{P},\mathrm{P}')=0$, traduite dans le langage du Chapitre X, signifie
\Folio{144}%
que la trajectoire est instable. En effet, le point $\mathrm{M}(0)$ n’appartenant pas à $\mathrm{P}'$, le point mobile ne reviendra jamais dans le voisinage de son point de départ. Il y a exception toutefois lorsque la trajectoire est fermée.

\Stmt
\hypertarget{poincare-xv-fr-theorem-xx}{}\textsc{Théorème XX.} — \emph{Si l’on a pour toutes les trajectoires $\mathrm{D}(\mathrm{P},\mathrm{P}')=0$, il y a certainement un cycle limite, à moins que toutes les trajectoires ne soient fermées.}

\Stmt
Soit, en effet, $\mathrm{N}(0)$ un point de $\mathrm{P}'$, dans le voisinage duquel se trouve par définition une infinité de points de $\mathrm{P}$. Soit $\mathrm{Q}$ l’ensemble des points $\mathrm{N}(i)$, c’est-à-dire des antécédents et des conséquents successifs de $\mathrm{N}(0)$.

Il n’est pas possible que, dans tout intervalle compris entre deux points quelconques de $\mathrm{P}$, il y ait un point de $\mathrm{Q}$; car, dans le voisinage de $\mathrm{N}(0)$, il y a une infinité de pareils intervalles : il y aurait donc une infinité de points de $\mathrm{Q}$, ce qui est impossible en vertu de l’hypothèse
\[
\mathrm{D}(\mathrm{Q},\mathrm{Q}')=0.
\]
Soient donc $\mathrm{M}(0)$ et $\mathrm{M}(i)$ deux points de $\mathrm{P}$ entre lesquels il n’y ait aucun point de $\mathrm{Q}$. Il n’y en aura pas non plus entre $\mathrm{M}(i)$ et $\mathrm{M}(2i)$; car, si le point $\mathrm{N}(k)$ se trouvait entre $\mathrm{M}(i)$ et $\mathrm{M}(2i)$, le point $\mathrm{N}(k-i)$ serait entre $\mathrm{M}(0)$ et $\mathrm{M}(i)$, puisque la fonction $\psi$ est constamment croissante. Il n’y en aura pas non plus dans l’intervalle compris entre $\mathrm{M}(pi)$ et $\mathrm{M}(pi+i)$. De plus, si le point $\mathrm{M}(i)$ est à droite du point $\mathrm{M}(0)$, par exemple, le point $\mathrm{M}(pi+i)$ sera à droite de $\mathrm{M}(pi)$. Lorsque $p$ croîtra, la seconde coordonnée $\omega$ du point $\mathrm{M}(pi)$ variera donc toujours dans le même sens; elle ira, par exemple, toujours en croissant, mais elle ne pourra croître indéfiniment, sans quoi $\mathrm{N}(0)$ se trouverait dans un des intervalles. Cette coordonnée $\omega$ tendra donc vers une certaine limite qui correspondra à un point $\mathrm{P}(0)$ du cercle méridien; on aura donc
\[
\lim\mathrm{M}(pi)=\mathrm{P}(0)\qquad \text{pour}\qquad p=\infty.
\]
On en déduit
\[
\begin{aligned}\lim\mathrm{M}(pi+k)&=\mathrm{P}(k),\\
\lim\mathrm{M}(pi+i)&=\mathrm{P}(i),\\
\mathrm{P}(0)&=\mathrm{P}(i).\end{aligned}
\]

Ainsi le $i$\textsuperscript{ième}, conséquent du point $\mathrm{P}(0)$, est ce point lui-même. Donc la trajectoire qui passe par ce point est fermée, et il est aisé de voir que c’est un cycle limite.

La condition $\mathrm{D}(\mathrm{P},\mathrm{P}')=\mathrm{P}$ signifie que la trajectoire est stable. En effet, dire
\Folio{145}%
que le point de départ $\mathrm{M}(0)$ appartient à $\mathrm{P}'$, c’est dire que le point mobile reviendra une infinité de fois dans le voisinage de ce point.

Si donc on a, pour toutes les trajectoires $\mathrm{D}(\mathrm{P},\mathrm{P}')=\mathrm{P}$, la stabilité est certaine. C’est ce qui arrive, par exemple, dans le second des exemples cités plus haut.

Mais on peut se demander s’il n’arrive pas aussi que l’on ait $\mathrm{D}(\mathrm{P},\mathrm{P}')=0$ pour certaines trajectoires et $\mathrm{D}(\mathrm{P},\mathrm{P}')=\mathrm{P}$ pour d’autres; ce sera là l’origine de toutes les difficultés que nous rencontrerons dans la suite.

Avant d’aller plus loin, je vais établir le lemme suivant :

\hypertarget{poincare-xv-fr-lemma}{}\emph{Soient $\mathrm{M}(0)$ et $\mathrm{N}(0)$ deux points quelconques, $\mathrm{M}(i)$ et $\mathrm{N}(i)$ leurs $i$\textsuperscript{ièmes} conséquents. Si ces deux derniers sont contenus tous deux dans l’intervalle $\mathrm{M}(0)$, $\mathrm{N}(0)$, je dis qu’il y aura un cycle limite.}

En effet, s’il en est ainsi, les deux points $\mathrm{M}(2i)$ et $\mathrm{N}(2i)$ seront compris tous deux dans l’intervalle $\mathrm{M}(i)\,\mathrm{N}(i)$, les deux points $\mathrm{M}(3i)$ et $\mathrm{N}(3i)$, dans l’intervalle $\mathrm{M}(2i)\,\mathrm{N}(2i)$, \ldots. Donc, lorsque $p$ croîtra, la seconde coordonnée $\omega$ du point $\mathrm{M}(pi)$ variera toujours dans le même sens, sans pouvoir pourtant dépasser une certaine limite. On en conclut, comme plus haut, l’existence d’un point $\mathrm{P}(0)$, tel que
\[
\lim\mathrm{M}(pi)=\mathrm{P}(0)\qquad \text{pour}\qquad p=\infty,
\]
et, par conséquent, celle d’un cycle limite.

Occupons-nous maintenant de déterminer l’ordre circulaire dans lequel sont disposés les points $\mathrm{M}(i)$, en laissant de côté le cas où il y a un cycle limite et où cet ordre se détermine aisément.

Soient $\alpha_0$ la longueur de l’arc $\mathrm{M}(0)\,\mathrm{M}(1)$, $\alpha_1$ celle de l’arc $\mathrm{M}(1)\,\mathrm{M}(2)$, \ldots{} et, en général, $\alpha_i$ celle de l’arc $\mathrm{M}(i)\,\mathrm{M}(i+1)$. Je dis que le rapport
\[
\frac{\alpha_i+\alpha_{i+1}+\cdots+\alpha_{i+n}}{n}
\]
tendra, quand on fera croître $n$ indéfiniment, vers une limite finie, déterminée, indépendante de $i$, mais incommensurable avec $2\pi r$.

Prenons, à partir du point $\mathrm{M}(0)$, un arc $\mathrm{L}$ du cercle méridien, égal à $k$ circonférences entières, c’est-à-dire à $2k\pi r$, et supposons
\begin{equation}
\alpha_0+\alpha_1+\cdots+\alpha_\nu<2k\pi r<\alpha_0+\alpha_1+\alpha_2+\cdots+\alpha_{\nu+1}.
\tag{1}\label{poincare-xv-fr-f145-eq1}
\end{equation}
D’après cette inégalité, il y a, sur l’arc $\mathrm{L}$, $\nu+2$ points de $\mathrm{P}$, à savoir : $\mathrm{M}(0)$, $\mathrm{M}(1)$, \ldots, $\mathrm{M}(\nu+1)$, et il n’y en a pas davantage.

\Folio{146}%
Pour bien entendre cette proposition et pour éviter toute confusion, il importe de faire la remarque suivante :

La seconde coordonnée $\omega$ d’un point $\mathrm{M}$ du cercle méridien $\varphi=0$ n’est pas entièrement déterminée; car on retrouve le même point en augmentant $\omega$ d’un multiple de $2\pi$. Si toutefois on se donne $\omega_0$, la coordonnée $\omega_i$ des conséquents successifs $\mathrm{M}(i)$ sera \emph{entièrement} déterminée par les équations
\[
\omega_1=\psi(\omega_0),\qquad \omega_i=\psi(\omega_{i-1}).
\]
Nous supposerons donc que nous nous sommes donné $\omega_0$, et nous pourrons regarder $\omega_i$ comme complètement déterminé.

Il pourra être avantageux, dans certains cas, d’envisager non pas la coordonnée $\omega_i$ elle-même, mais une quantité congrue à $\omega_i$ suivant le module $2\pi$ et comprise entre $\alpha$ et $\alpha+2\pi$ ($\alpha$ étant la seconde coordonnée d’un certain point $\mathrm{N}$ du cercle méridien). Nous désignerons cette quantité par la notation $(\omega_i,\alpha)$, et nous l’appellerons coordonnée du point $\mathrm{M}(i)$ réduite par rapport au point $\mathrm{N}$.

Ainsi, dans la démonstration du \hyperlink{poincare-xv-fr-theorem-xx}{théorème XX}, nous avons dit que, quand on faisait croître $p$, la seconde coordonnée $\omega_{pi}$ du point $\mathrm{M}(pi)$ variait toujours dans le même sens, sans jamais dépasser une certaine limite. Il s’agissait, non de la quantité $\omega_{pi}$ elle-même, telle que nous venons de la définir, mais de cette coordonnée réduite par rapport au point $\mathrm{N}(0)$.

Au contraire, dans tout ce qui va suivre, il s’agira toujours, sauf avis contraire, de la coordonnée $\omega_i$ elle-même.

Ainsi, quand je dis que l’arc $\mathrm{L}$ contient les $\nu+2$ conséquents successifs $\mathrm{M}(0)$, $\mathrm{M}(1)$, \ldots, $\mathrm{M}(\nu+1)$, je veux dire que les coordonnées $\omega_0$, $\omega_1$, \ldots, $\omega_{\nu+1}$ sont comprises entre $\omega_0$ et $\omega_0+2k\pi$.

En écrivant les inégalités \eqref{poincare-xv-fr-f145-eq1}, j’ai supposé que tous les arcs $\alpha_0$, $\alpha_1$, \ldots, $\alpha_i$ étaient positifs. C’est, en effet, ce qui arrive. Je puis toujours supposer que
\[
\omega_1>\omega_0,
\]
car nous ne pouvons avoir $\omega_1=\omega_0$, sans quoi nous aurions affaire à une trajectoire fermée, ce que nous ne supposons pas, et, si nous avions $\omega_1<\omega_0$, nous compterions les arcs $\omega$ en sens contraire.

Le deuxième principe donne alors
\[
\omega_{i+1}>\omega_i
\]
ou
\[
\alpha_i>0.
\]
\begin{flushright}C. Q. F. D.\end{flushright}

\Folio{147}%
Soient maintenant $\mathrm{N}(0)$ un point quelconque contenu entre $\mathrm{M}(0)$ et $\mathrm{M}(1)$, $\omega'_0$ sa coordonnée, de telle sorte que
\[
\omega_0<\omega'_0<\omega_1.
\]
Soit $\omega'_i$ la coordonnée de son $i$\textsuperscript{ième} conséquent $\mathrm{N}(i)$. Je dis que
\[
\omega_i<\omega'_i<\omega_{i+1};
\]
car, si l’on avait
\[
\omega'_i<\omega_i,
\]
les deux points $\mathrm{N}(0)$ et $\mathrm{N}(i)$ seraient compris entre les points $\mathrm{M}(0)$ et $\mathrm{M}(i)$, et si l’on avait
\[
\omega'_i>\omega_{i+1},
\]
les deux points $\mathrm{M}(1)$ et $\mathrm{M}(i+1)$ seraient compris entre les points $\mathrm{N}(0)$ et $\mathrm{N}(i)$. Dans les deux cas, en vertu d’un \hyperlink{poincare-xv-fr-lemma}{lemme} démontré plus haut, il y aurait un cycle limite, ce que nous ne supposons pas.

De même, si nous avions
\[
\omega_k<\omega'_0<\omega_{k+1},
\]
nous en déduirions
\[
\omega_{i+k}<\omega'_i<\omega_{i+k+1}.
\]
D’ailleurs, nous avons, par l’inégalité \eqref{poincare-xv-fr-f145-eq1},
\[
\omega_{\nu+1}<\omega_0+2k\pi<\omega_{\nu+2},
\]
et puisque
\[
\omega_1+2k\pi=\psi(\omega_0+2k\pi),
\]
\[
\omega_{\nu+2}<\omega_1+2k\pi<\omega_{\nu+3}.
\]
Si donc nous prenons, à partir du point $\mathrm{M}(1)$, un arc égal à $2k\pi r$, c’est-à-dire à $\mathrm{L}$, il y aura sur cet arc $\nu+2$ points de $\mathrm{P}$, à savoir : $\mathrm{M}(1)$, $\mathrm{M}(2)$, \ldots, $\mathrm{M}(\nu+2)$.

En raisonnant de même, on verrait que, si l’on prend, à partir d’un point de $\mathrm{P}$, un arc égal à $\mathrm{L}$, il y aura sur cet arc $\nu+2$ points de $\mathrm{P}$.

Si maintenant on prend un point $\mathrm{N}$ sur l’arc $\alpha_0$, puis, à partir de ce point $\mathrm{N}$, un arc égal à $\mathrm{L}$, cet arc contiendra certainement les points $\mathrm{M}(1)$, $\mathrm{M}(2)$, \ldots, $\mathrm{M}(\nu+1)$, il contiendra ou ne contiendra pas le point $\mathrm{M}(\nu+2)$, et il ne contiendra certainement pas $\mathrm{M}(\nu+3)$.

On raisonnerait de même si le point $\mathrm{N}$ était sur un arc quelconque $\alpha_i$, d’où la conclusion suivante :

Le nombre des points de $\mathrm{P}$ situés sur un arc quelconque égal à $2k\pi r$ est égal à $\nu+1$ ou à $\nu+2$.

\Folio{148}%
Si l’on donne à $k$ une valeur différente $k'$, il en résultera pour $\nu$ une valeur différente $\nu'$. Je considère les deux intervalles compris, d’une part, entre $\dfrac{\nu+1}{k}$ et $\dfrac{\nu+2}{k}$ et, d’autre part, entre $\dfrac{\nu'+1}{k'}$ et $\dfrac{\nu'+2}{k'}$. Je dis que ces deux intervalles auront une partie commune. Considérons, en effet, un arc égal à $2kk'\pi r$ et sur lequel il y ait $\mathrm{M}$ points de $\mathrm{P}$. Il viendra
\[
\begin{aligned}(\nu+1)k'&<\mathrm{M}<(\nu+2)k',\\
(\nu'+1)k&<\mathrm{M}<(\nu'+2)k,\end{aligned}
\]
ce qui démontre la proposition énoncée. Il en serait encore de même si, au lieu de considérer seulement deux valeurs de $k$ et deux intervalles, nous en avions considéré trois ou plusieurs.

Ainsi, si l’on donne à $k$ toutes les valeurs entières positives, tous les intervalles $\dfrac{\nu+1}{k}$, $\dfrac{\nu+2}{k}$ auront une partie commune, et, de plus, l’étendue de l’intervalle tendra vers zéro.

Donc $\dfrac{\nu+1}{k}$ et $\dfrac{\nu+2}{k}$ tendront vers une limite commune, finie et déterminée que j’appelle $\mu$\Slp{h148a}.

Le nombre $\mu$ ne peut pas être commensurable.

En effet, s’il était égal à 2 par exemple, il faudrait que nous eussions
\[
\nu+1=2k\qquad \text{ou}\qquad \nu+2=2k.
\]
Soient, pour $k=1$, $\nu+1=2$, $\nu+2=3$.

On aura, pour $k>1$,
\[
\nu+2\geqq 2k+1;
\]
d’où
\[
\nu+2=2k+1.
\]
On en déduit aisément que l’ordre circulaire des points $\mathrm{M}(i)$, où l’indice $i$ est positif, est l’inverse du suivant :
\[
[\mathrm{M}(0),\ \mathrm{M}(2),\ \mathrm{M}(4),\ \ldots,\ \text{ad inf.};\ \mathrm{M}(1),\ \mathrm{M}(3),\ \ldots,\ \text{ad inf.}],
\]
ce qui impliquerait l’existence d’un cycle limite.

Si l’on avait, au contraire, pour $k=1$, $\nu+2=2$, il viendrait, pour $k>1$,
\[
\nu+2\leqq 2k;
\]
\Folio{149}%
d’où
\[
\nu+2=2k.
\]

L’ordre circulaire serait alors l’ordre inverse du précédent, et il y aurait encore un cycle limite.

Donc $\mu$ est incommensurable.

On aura évidemment
\[
\lim\frac{\alpha_i+\alpha_{i+1}+\cdots+\alpha_{i+n}}{n}=\frac{2\pi r}{\mu}\qquad \text{pour}\qquad n=\infty,
\]
ce que nous avions annoncé.

Nous pouvons donc dire que l’ordre circulaire des points de $\mathrm{P}$ est caractérisé par un certain nombre incommensurable $\mu$, et c’est ce résultat que nous allons chercher maintenant à énoncer d’une façon plus précise.

Pour mettre en évidence ce fait que $\nu$ est fonction de $k$, j’écrirai $\nu(k)$, au lieu de $\nu$. J’envisagerai ensuite les $\nu(k)+2$ points :
\begin{equation}
\mathrm{M}(0),\quad \mathrm{M}(1),\quad \mathrm{M}(2),\quad \ldots,\quad \mathrm{M}[\nu(k)+1],
\tag{2}\label{poincare-xv-fr-f149-eq2}
\end{equation}
et cherchons dans quel ordre circulaire ils sont placés.

Il faudra d’abord placer $\mathrm{M}(0)$, $\mathrm{M}(1)$, \ldots, $\mathrm{M}[\nu(1)+1]$ sur le cercle méridien dans l’ordre de leurs indices. Ensuite $\mathrm{M}[\nu(1)+2]$ viendra se placer entre $\mathrm{M}(0)$ et $\mathrm{M}(1)$, $\mathrm{M}[\nu(1)+3]$ entre $\mathrm{M}(1)$ et $\mathrm{M}(2)$, et ainsi de suite jusqu’à $\mathrm{M}[\nu(2)+1]$ qui viendra se placer entre $\mathrm{M}[\nu(1)+1]$ et $\mathrm{M}(0)$. Le point suivant $\mathrm{M}[\nu(2)+2]$ sera placé entre $\mathrm{M}(0)$ et $\mathrm{M}(1)$; il reste à savoir s’il sera avant $\mathrm{M}[\nu(1)+2]$ ou après ce point. Il sera avant si
\[
\nu(2)+2=2\nu(1)+3
\]
et après si
\[
\nu(2)+2=2\nu(1)+4,
\]
ce qui sont les deux seuls cas possibles.

On continuera de la sorte, et l’on ne sera jamais embarrassé pour placer un nouveau point si l’on connaît les $k$ nombres
\[
\nu(1),\quad \nu(2),\quad \ldots,\quad \nu(k).
\]
Ainsi l’ordre circulaire des points \eqref{poincare-xv-fr-f149-eq2} ne dépend que de ces $k$ nombres, c’est-à-dire de $\mu$, et il est le même que celui des quantités $\mu i-\mathrm{E}(\mu i)$. Mais $h$\Sic{h149a} peut être pris aussi grand que l’on veut.

Donc \emph{l’ordre circulaire des points $\mathrm{M}(i)$ ne dépend que du nombre incommensurable $\mu$, et il est le même que celui des quantités $\mu i-\mathrm{E}(\mu i)$} [$\mathrm{E}(x)$ désignant, suivant la coutume, le plus grand entier contenu dans $x$].

\Folio{150}%
Il résulte immédiatement de ce théorème qu’entre deux points quelconques de $\mathrm{P}$ il y en a une infinité d’autres; donc, entre deux points quelconques de $\mathrm{P}$, il y aura toujours des points de $\mathrm{P}'$.

Soit $\mathrm{N}$ un point quelconque de $\mathrm{P}'$. Dans le voisinage de ce point, il y aura, par définition, une infinité de points de $\mathrm{P}$; entre deux quelconques de ceux-ci, il y aura toujours un point de $\mathrm{P}'$. Donc, dans le voisinage de $\mathrm{N}$, il y a une infinité de points de $\mathrm{P}'$, c’est-à-dire que $\mathrm{N}$ appartient à $\mathrm{P}''$, ensemble dérivé de $\mathrm{P}'$. On peut donc écrire
\[
\mathrm{D}(\mathrm{P}',\mathrm{P}'')=\mathrm{P}'.
\]

D’autre part, un théorème de la théorie générale des ensembles donne
\[
\mathrm{D}(\mathrm{P}',\mathrm{P}'')=\mathrm{P}'';
\]
d’où
\[
\mathrm{P}'=\mathrm{P}''.
\]
Ainsi $\mathrm{P}'$ se confond avec son dérivé; c’est donc un de ces ensembles que M. Cantor appelle parfaits.

Mais on sait que M. Cantor distingue les ensembles parfaits linéaires en deux classes : ceux qui ne sont condensés dans aucun intervalle et ceux qui sont condensés dans certains intervalles.

Nous pouvons donc faire trois hypothèses dans l’énoncé desquelles nous reprendrons le langage ordinaire :

1\textsuperscript{o} Nous pouvons supposer que tous les points de la circonférence méridienne $\varphi=0$ appartiennent à $\mathrm{P}'$.

2\textsuperscript{o} Nous pouvons supposer ensuite qu’il y a sur cette circonférence certains arcs dont tous les points appartiennent à $\mathrm{P}'$, sans que, cependant, il en soit de même de tous les points de cette circonférence.

3\textsuperscript{o} Nous pouvons supposer enfin qu’il n’y a sur cette circonférence aucun arc dont tous les points appartiennent à $\mathrm{P}'$.

Je vais commencer par faire voir que la deuxième hypothèse doit être rejetée. Si on l’adoptait, en effet, on pourrait trouver sur la circonférence un arc $\mathrm{AB}$ dont tous les points appartiennent à $\mathrm{P}'$; mais tel que, si on le prolonge au delà de $\mathrm{A}$ ou au delà de $\mathrm{B}$, tous les points du prolongement n’appartiennent pas à $\mathrm{P}'$.

Soient $\mathrm{A}_i$ et $\mathrm{B}_i$ les $i$\textsuperscript{ièmes} conséquents de $\mathrm{A}$ et $\mathrm{B}$; les $i$\textsuperscript{ièmes} conséquents des différents points de l’arc $\mathrm{AB}$ seront les différents points de l’arc $\mathrm{A}_i\mathrm{B}_i$, et ils devront évidemment faire tous partie de $\mathrm{P}'$.

Je dis que les deux arcs $\mathrm{AB}$ et $\mathrm{A}_i\mathrm{B}_i$ ne peuvent avoir aucune partie commune;
\Folio{151}%
car, si $\mathrm{A}$ et $\mathrm{B}$ étaient situés sur l’arc $\mathrm{A}_i\mathrm{B}_i$ ou si $\mathrm{A}_i$ et $\mathrm{B}_i$ étaient situés sur l’arc $\mathrm{AB}$, il y aurait un cycle limite, ce que nous ne supposons pas. Si maintenant le point $\mathrm{A}_i$ était situé sur l’arc $\mathrm{AB}$ et $\mathrm{B}_i$ en dehors de cet arc (ou si $\mathrm{B}_i$ était situé sur l’arc $\mathrm{AB}$ et $\mathrm{A}_i$ en dehors de cet arc), tous les points de l’arc $\mathrm{B}\mathrm{B}_i$ (ou tous ceux de l’arc $\mathrm{A}\mathrm{A}_i$) qui forme un prolongement de l’arc $\mathrm{AB}$ au delà du point $\mathrm{B}$ (ou du point $\mathrm{A}$) appartiendraient à $\mathrm{P}'$, ce qui est contraire à l’hypothèse faite plus haut.

Soit $\mathrm{M}(0)$ un point de $\mathrm{P}$ situé sur l’arc $\mathrm{AB}$, le point $\mathrm{M}(i)$ sera sur l’arc $\mathrm{A}_i\mathrm{B}_i$ et par conséquent en dehors de $\mathrm{AB}$. Mais, comme le nombre $i$ est quelconque, il n’y aurait sur l’arc $\mathrm{AB}$ aucun conséquent ou antécédent de $\mathrm{M}(0)$, c’est-à-dire aucun point de $\mathrm{P}$ à l’exception de $\mathrm{M}(0)$. Mais, pour que tous les points de l’arc $\mathrm{AB}$ appartiennent à $\mathrm{P}'$, il faut qu’il y ait sur cet arc une infinité de points de $\mathrm{P}$.

La seconde hypothèse doit donc être rejetée et il nous reste à examiner la première et la troisième.

La première hypothèse peut certainement être réalisée; car nous avons reconnu qu’elle l’est en effet par les équations
\[
\frac{d\omega}{dt}=a,\qquad \frac{d\varphi}{dt}=b,
\]
lorsque le rapport $\dfrac{a}{b}$ est incommensurable.

Je dis d’abord que, si tous les points de la circonférence appartiennent à $\mathrm{P}'$, cela sera vrai, quelle que soit la trajectoire à l’aide de laquelle on ait formé les ensembles $\mathrm{P}$ et $\mathrm{P}'$. Considérons en effet une autre trajectoire coupant le cercle méridien en un certain nombre de points formant un ensemble $\mathrm{Q}$.

Je dis que le dérivé $\mathrm{Q}'$ de $\mathrm{Q}$ se composera comme $\mathrm{P}'$ de tous les points de la circonférence. En effet, soient en $\mathrm{N}(0)$ un point quelconque de cette circonférence, $\mathrm{N}(i)$ son $i$\textsuperscript{ième} conséquent, $\mathrm{Q}$ l’ensemble des points $\mathrm{N}(i)$. Dans le voisinage de $\mathrm{N}(0)$ il y a par hypothèse une infinité de points de $\mathrm{P}$, $\mathrm{M}(k_1)$, $\mathrm{M}(k_2)$, \ldots, $\mathrm{M}(k_n)$.

Lorsque $n$ croît indéfiniment, l’expression $\mu k_n-\mathrm{E}(\mu k_n)$ tend vers une certaine limite $h$. Cette limite caractérise la position du point $\mathrm{N}(0)$ sur la circonférence.

Je veux dire que les trois points $\mathrm{M}(j)$, $\mathrm{M}(k)$ et $\mathrm{N}(0)$ se présenteront dans le même ordre circulaire que les trois nombres, $\mu j-\mathrm{E}(\mu j)$, $\mu k-\mathrm{E}(\mu k)$ et $h$, quels que soient les indices $j$ et $k$.

\Folio{152}%
On verrait aisément que la position de $\mathrm{N}(i)$ est caractérisée de la même façon par le nombre $h+\mu i-\mathrm{E}(h+\mu i)$, et l’on en conclurait que sur tout arc de la circonférence il y a une infinité de points de $\mathrm{Q}$, ce qui revient à dire que tous les points de la circonférence appartiennent à $\mathrm{Q}'$.

Un point quelconque de la circonférence est caractérisé, comme on vient de le voir, par un certain nombre $h$. Ce nombre $h$ se réduit à $\mu i-\mathrm{E}(\mu i)$, lorsqu’il s’agit d’un point $\mathrm{M}(i)$ appartenant à $\mathrm{P}$ et ayant pour coordonnée $\omega_i$. Il se réduit à zéro pour le point $\mathrm{M}(0)$ dont la coordonnée est $\omega_0$. De plus, lorsque $\omega_i$ varie de $\omega_0$ à $\omega_0+2\pi$, $h$ va constamment en croissant depuis zéro jusqu’à 1. Cela résulte de ce que les points de la circonférence se succèdent dans le même ordre circulaire que leurs nombres caractéristiques.

Donc $h$ est une fonction croissante de $\omega$, entre les limites $\omega_0$ et $\omega_0+2\pi$; on peut donc écrire, en série trigonométrique convergente,
\[
2\pi h=\Sigma\mathrm{A}_m\cos m\omega+\Sigma\mathrm{B}_m\sin m\omega
\]
ou bien
\begin{equation}
2\pi h-\omega=\Sigma\mathrm{A}'_m\cos m\omega+\Sigma\mathrm{B}'_m\sin m\omega=\theta(\omega).
\tag{2}\label{poincare-xv-fr-f152-eq2}
\end{equation}

La fonction $\theta(\omega)$ représentée par la série \eqref{poincare-xv-fr-f152-eq2} sera une fonction continue et périodique de $\omega$. La loi de conséquence pourra alors s’écrire
\[
\omega_1+\theta(\omega_1)=\omega_0+\theta(\omega_0)+2\pi\mu.
\]

Soit un point $\mathrm{N}(0)$ du cercle méridien ayant pour nombre caractéristique $h$; construisons la trajectoire qui passe par $\mathrm{N}(0)$ et prolongeons-la jusqu’à ce qu’elle rencontre de nouveau en $\mathrm{N}(1)$ le cercle méridien. Si nous attachons à chacun des points de cet arc de trajectoire $\mathrm{N}(0)$, $\mathrm{N}(1)$ [à l’exception du point $\mathrm{N}(1)$], le nombre caractéristique $h$, tous les points du tore auront un nombre caractéristique et un seul. L’expression
\[
2\pi h-\omega+\mu\varphi
\]
sera une fonction continue et périodique de $\omega$ et de $\varphi$, exprimable par une série trigonométrique de la forme suivante :
\begin{equation}
\mathrm{H}(\omega,\varphi)=\Sigma\mathrm{A}_{mn}\cos(m\omega+n\varphi+\lambda_{mn}).
\tag{3}\label{poincare-xv-fr-f152-eq3}
\end{equation}

L’intégrale générale des équations proposées s’écrira alors
\[
\omega=\mu\varphi+\mathrm{H}(\omega,\varphi)+\mathrm{const.}
\]

On est donc certain d’avance que cette intégrale générale peut s’exprimer à
\Folio{153}%
l’aide d’une série trigonométrique, mais nous n’avons aucune méthode pour calculer les coefficients de cette série.

Dans le cas qui nous occupe
\[
\mathrm{D}(\mathrm{P},\mathrm{P}')=\mathrm{P}
\]
pour toutes les trajectoires et l’on ne peut tracer sur le tore de région si petite qu’elle ne soit traversée une infinité de fois par toutes les trajectoires.

Venons maintenant à la troisième hypothèse, ce qui revient à supposer, comme on le verra, que $\mathrm{D}(\mathrm{P},\mathrm{P}')=\mathrm{P}$ pour certaines trajectoires, et que $\mathrm{D}(\mathrm{P},\mathrm{P}')=0$ pour d’autres.

Imaginons donc que $\mathrm{P}'$ forme un ensemble parfait qui n’est condensé dans aucun intervalle ou, pour parler le langage ordinaire, que l’on ne puisse trouver sur la circonférence aucun arc dont tous les points appartiennent à $\mathrm{P}'$. Comme $\mathrm{P}'$ est un ensemble parfait, on pourra certainement trouver sur la circonférence un arc $\mathrm{A}(0)\,\mathrm{B}(0)$ dont les extrémités appartiennent à $\mathrm{P}'$, et dont aucun autre point n’appartient à $\mathrm{P}'$ (\emph{cf.} \textsc{Cantor}, \emph{Acta mathematica}, t.~IV, fasc.~4).

Il arrivera alors que tous les arcs $\mathrm{A}(i)\,\mathrm{B}(i)$ jouiront de la même propriété; d’où il résultera que deux arcs $\mathrm{A}(i)\,\mathrm{B}(i)$ et $\mathrm{A}(k)\,\mathrm{B}(k)$ n’auront aucune partie commune.

Cantor a démontré que, si l’on a sur une circonférence, par exemple, un ensemble parfait de points qui n’est condensé dans aucun intervalle (\emph{loc. cit.}), les points de la circonférence se partageront en trois catégories :

1\textsuperscript{o} Les points de certains arcs dont aucun point n’appartient à l’ensemble;

2\textsuperscript{o} Les extrémités de ces arcs qui appartiennent évidemment à l’ensemble;

3\textsuperscript{o} Enfin les points de l’ensemble qui ne sont pas les extrémités de pareils arcs.

Dans le cas qui nous occupe, les arcs dont les points sont en dehors de l’ensemble sont les arcs $\mathrm{A}(i)\,\mathrm{B}(i)$, les extrémités de ces arcs seront les points $\mathrm{A}(i)$ et $\mathrm{B}(i)$ eux-mêmes; enfin les autres points de l’ensemble $\mathrm{P}'$ s’obtiendront en cherchant les points dans le voisinage desquels il y a une infinité de points $\mathrm{A}(i)$ et $\mathrm{B}(i)$.

Il y aura donc aussi trois espèces de trajectoires :

1\textsuperscript{o} Je citerai en premier lieu les deux trajectoires qui passent, l’une par le point $\mathrm{A}(0)$, l’autre par $\mathrm{B}(0)$ et que j’appellerai les deux trajectoires $\mathrm{A}$ et $\mathrm{B}$. Pour ces deux trajectoires, on a évidemment
\[
\mathrm{D}(\mathrm{P},\mathrm{P}')=\mathrm{P}.
\]

\Folio{154}%
2\textsuperscript{o} Viennent ensuite les trajectoires qui rencontrent un des arcs $\mathrm{A}(i)\,\mathrm{B}(i)$ et qui par conséquent les rencontrent tous. Si le point $\mathrm{C}(0)$ d’une de ces trajectoires est sur l’arc $\mathrm{A}(0)\,\mathrm{B}(0)$, son $i$\textsuperscript{ième} conséquent $\mathrm{C}(i)$ sera sur l’arc $\mathrm{A}(i)\,\mathrm{B}(i)$. Dans le voisinage d’un point quelconque de $\mathrm{P}'$, il y a une infinité de points $\mathrm{A}(i)$ et $\mathrm{B}(i)$, il y aura donc aussi une infinité de points $\mathrm{C}(i)$. Si donc $\mathrm{Q}$ désigne l’ensemble des points $\mathrm{C}(i)$ et $\mathrm{Q}'$ son dérivé, on aura
\[
\mathrm{Q}'=\mathrm{P}'.
\]

Il est clair d’ailleurs que
\[
\mathrm{D}(\mathrm{Q},\mathrm{Q}')=0.
\]

3\textsuperscript{o} Il y a enfin des trajectoires qui passent par les points de la troisième catégorie et qui, par conséquent, ne rencontrent aucun des arcs $\mathrm{A}(i)\,\mathrm{B}(i)$. Pour ces trajectoires, l’ensemble $\mathrm{P}'$ est encore le même et l’on a d’ailleurs
\[
\mathrm{D}(\mathrm{P},\mathrm{P}')=\mathrm{P}.
\]

Ainsi l’ensemble $\mathrm{P}'$ est le même pour toutes les trajectoires, et l’on a
\[
\mathrm{D}(\mathrm{P},\mathrm{P}')=\mathrm{P}\qquad \text{ou}\qquad 0,
\]
suivant la trajectoire considérée.

Les arcs $\mathrm{A}(i)\,\mathrm{B}(i)$ se succèdent dans le même ordre circulaire que les nombres $\mu i-\mathrm{E}(\mu i)$.

Les formules
\[
\begin{gathered}\omega_1+\theta(\omega_1)=\omega_0+\theta(\omega_0)+2\pi\mu,\\
\omega=\mu\varphi+\mathrm{H}(\omega,\varphi)+\mathrm{const.},\end{gathered}
\]
où $\theta(\omega)$ et $\mathrm{H}(\omega,\varphi)$ désignent des séries trigonométriques représentant des fonctions continues et périodiques, subsistent encore ici, mais elles n’ont plus la même portée. En effet, la fonction $\omega+\theta(\omega)$ reste constante tout le long de l’arc $\mathrm{A}(i)\,\mathrm{B}(i)$, et l’on trouverait de même sur le tore des régions où la fonction $\mathrm{H}(\omega,\varphi)+\mu\varphi-\omega$ conserve une valeur constante.

Il resterait à voir si cette troisième hypothèse, dont nous venons de développer quelques conséquences, peut se réaliser, ou, en d’autres termes, si elle est compatible avec les trois principes que nous avons énoncés plus haut au sujet de la loi de conséquence,
\[
\omega_1=\psi(\omega_0)
\]
et avec la forme particulière des équations différentielles considérées.

Je puis affirmer qu’elle est compatible avec les deux premiers principes, en vertu desquels la fonction $\psi$ est continue et croissante.

\Folio{155}%
Est-elle également compatible avec le troisième principe, en vertu duquel la fonction $\psi$ est holomorphe ? C’est ce qui resterait à examiner.

Il faudrait, ou bien trouver un exemple où la troisième hypothèse soit réalisée, ce que je n’ai pu faire jusqu’ici, ou bien en démontrer l’impossibilité dans tous les cas.

Je n’ai pu non plus arriver à ce résultat, et je crois, d’ailleurs, que l’hypothèse est effectivement réalisable, mais il y a des cas particuliers où l’on peut démontrer qu’il n’en est pas ainsi et qu’on doit s’en tenir à la première hypothèse.

Soient $\mathrm{C}(0)$ un point de la circonférence méridienne, $\mathrm{C}(1)$, $\mathrm{C}(2)$, \ldots, $\mathrm{C}(i)$ ses $i$\textsuperscript{ièmes} premiers conséquents; on s’arrêtera lorsqu’on arrivera à un $(i+1)$\textsuperscript{ième} conséquent situé sur l’arc $\mathrm{A}(0)\,\mathrm{A}(1)$\Sic{h155a}. Soient maintenant $\mathrm{M}_0$ et $m_0$, $\mathrm{M}_1$ et $m_1$, \ldots, $\mathrm{M}_{i-1}$ et $m_{i-1}$, $\mathrm{M}_i$ et $m_i$ la plus grande et la plus petite valeur que peut prendre la dérivée $\dfrac{d\omega_1}{d\omega_0}$, respectivement sur l’arc $\mathrm{C}(0)\,\mathrm{C}(1)$, sur l’arc $\mathrm{C}(1)\,\mathrm{C}(2)$, \ldots, sur l’arc $\mathrm{C}(i-1)\,\mathrm{C}(i)$ et enfin sur l’arc $\mathrm{C}(i)\,\mathrm{C}(0)$. Si
\[
\mathrm{M}_0\mathrm{M}_1\mathrm{M}_2\ldots\mathrm{M}_{i-1}\mathrm{M}_i<1\qquad \text{et}\qquad \mathrm{M}_0\mathrm{M}_1\mathrm{M}_2\ldots\mathrm{M}_{i-1}<1
\]
ou bien encore si
\[
m_0m_1m_2\ldots m_{i-1}m_i>1\qquad \text{et}\qquad m_0m_1m_2\ldots m_{i-1}>1,
\]
on est certain que la troisième hypothèse doit être rejetée.

Par le même procédé on peut trouver, dans tous les cas, la limite supérieure de l’un quelconque des arcs $\mathrm{A}(i)\,\mathrm{B}(i)$, définis plus haut. Si $\mathrm{M}$ est le maximum et $m$ le minimum de la dérivée $\dfrac{d\omega_1}{d\omega_0}$, tous les arcs $\mathrm{A}(i)\,\mathrm{B}(i)$ sont plus petits que
\[
\frac{2\pi}{\dfrac{1}{1-\dfrac{1}{\mathrm{M}}}+\dfrac{1}{1-m}}.
\]
On peut faire encore une remarque; prenons le point $\mathrm{A}(0)$ et la trajectoire $\mathrm{A}$ qui passe par ce point. Soient $\mathrm{C}(0)$ et $\mathrm{D}(0)$ deux points très voisins de $\mathrm{A}(0)$, mais situés l’un à droite et l’autre à gauche de ce point; soient $\mathrm{C}$ et $\mathrm{D}$ les trajectoires qui passent par ces points. Nous pouvons imaginer trois points mobiles $a$, $c$, $d$ décrivant ces trois trajectoires simultanément, de façon à se trouver toujours tous les trois sur le même cercle méridien. Lorsque le temps croîtra, il arrivera alors que la distance $ac$ tendra vers zéro, et que la distance
\Folio{156}%
$ad$ ne tendra pas vers zéro, et cela, quelque voisins que soient de $\mathrm{A}(0)$ les points $\mathrm{C}(0)$ et $\mathrm{D}(0)$. Dans la première hypothèse, au contraire, il est impossible que la distance de deux points mobiles $a$ et $c$ décrivant deux trajectoires différentes tende vers zéro. Je ne doute pas qu’on ne puisse se servir utilement de cette remarque, bien que je n’en aie pu moi-même tirer aucun parti.

Toutes ces considérations n’ont pu encore me conduire à la solution de la question principale et ne m’ont pas permis de démontrer rigoureusement que la troisième hypothèse peut effectivement être réalisée.

Bien d’autres questions se posent d’ailleurs, qui sont intimement liées avec la précédente. C’est ainsi qu’on peut se demander comment varie le nombre caractéristique $\mu$, défini plus haut, quand on fait varier les coefficients des équations différentielles. On peut démontrer que cette variation est continue. Mais nous pouvons supposer que, pour certaines valeurs de ces coefficients, il y ait un cycle limite; le nombre $\mu$ peut être alors regardé comme commensurable. Si, pour d’autres valeurs des coefficients, le nombre $\mu$ est incommensurable (ou commensurable sans qu’il y ait de cycle limite) et si l’on fait varier ces coefficients d’une manière continue et de façon à passer par les valeurs qui donnent un cycle limite, le nombre $\mu$ présentera toujours, pour ces valeurs, soit un maximum, soit un minimum. Il y a là certainement le point de départ d’une série d’études qui seront sans doute fécondes, et que je crois devoir signaler aux travailleurs.

J’espère, d’ailleurs, pouvoir, dans un Chapitre ultérieur de ce Mémoire, donner sur ces questions des résultats plus complets. J’y reviendrai, en effet, après avoir posé, dans la suite de ce travail, une série de problèmes, fort analogues au précédent, mais plus délicats encore, et qui sont liés intimement avec l’importante question de la convergence des séries trigonométriques et, en particulier, des séries employées en Mécanique céleste.

Avant de terminer, je voudrais montrer, en quelques mots, en quoi consiste le lien que je viens de signaler entre le problème qui vient de nous occuper et les méthodes de la Mécanique céleste.

Nous avons vu que l’intégrale générale des équations proposées pouvait se mettre sous la forme
\[
\omega-\mu\varphi-\mathrm{H}(\omega,\varphi)=\mathrm{const.},
\]
$\mathrm{H}$ étant une série trigonométrique. Supposons que notre équation différentielle
\Folio{157}%
s’écrive
\[
\frac{d\omega}{d\varphi}=\mu_0+\alpha\mathrm{F},
\]
$\mu_0$ est une constante, $\alpha$ un coefficient très petit et $\mathrm{F}$ un polynome en $\cos\omega$, $\sin\omega$, $\cos\varphi$, $\sin\varphi$, ou plutôt encore une série trigonométrique
\[
\mathrm{F}=\Sigma\mathrm{A}_{mn}\cos(m\omega+n\varphi+\lambda_{mn}).
\]
Il viendra
\[
(\mu_0+\alpha\mathrm{F})\left(1-\frac{d\mathrm{H}}{d\omega}\right)=\mu+\frac{d\mathrm{H}}{d\varphi},
\]
Supposons que $\mu$ et $\mathrm{H}$ puissent se développer suivant les puissances de $\alpha$, de telle sorte que
\[
\begin{aligned}\mu&=\mu_0+\mu_1\alpha+\mu_2\alpha^2+\ldots,\\
\mathrm{H}&=\mathrm{H}_1\alpha+\mathrm{H}_2\alpha^2+\mathrm{H}_3\alpha^3+\ldots.\end{aligned}
\]
Il viendra
\[
\begin{gathered}\begin{aligned}\mu_0\frac{d\mathrm{H}_1}{d\omega}+\frac{d\mathrm{H}_1}{d\varphi}&=\mathrm{F}-\mu_1,\\
\mu_0\frac{d\mathrm{H}_2}{d\omega}+\frac{d\mathrm{H}_2}{d\varphi}&=\frac{d\mathrm{H}_1}{d\omega}\mathrm{F}-\mu_2,\\
\mu_0\frac{d\mathrm{H}_3}{d\omega}+\frac{d\mathrm{H}_3}{d\varphi}&=\frac{d\mathrm{H}_2}{d\omega}\mathrm{F}-\mu_3,\end{aligned}\\
\makebox[12em]{\dotfill}\end{gathered}
\]
On choisira les constantes $\mu_1$, $\mu_2$, $\mu_3$, \ldots{} de façon que les seconds membres des égalités précédentes soient des séries trigonométriques débarrassées de leur terme tout connu. Il sera alors possible (si $\mu_0$ est incommensurable) de trouver des séries trigonométriques $\mathrm{H}_1$, $\mathrm{H}_2$, \ldots{} satisfaisant \emph{formellement} aux équations précédentes.

Il est impossible de n’être pas frappé de l’analogie de ce procédé d’approximation avec la méthode de M. Lindstedt en Mécanique céleste, et de ne pas comprendre que la question de la convergence du procédé que je viens d’exposer est intimement liée à celle de la convergence des séries employées par le savant astronome de Dorpat. Mais le problème que nous traitons ici est évidemment beaucoup plus simple que les questions analogues de la Mécanique céleste, et, si les difficultés sont de même nature, elles sont moins nombreuses et sans doute plus aisées à surmonter. C’est cette considération qui m’a engagé à insister sur la question qui a fait l’objet de ce Chapitre, et qui m’y fera sans doute revenir à mesure que je trouverai des résultats nouveaux.

\Folio{158}%
Dans la quatrième Partie de ce travail, j’aborderai l’étude des équations différentielles du second ordre. J’abandonne donc momentanément les équations du premier ordre, en me réservant de revenir dans la suite sur les problèmes relatifs à ces équations et restés encore sans solution, en les rapprochant des problèmes analogues qui se poseront au sujet des équations d’ordre supérieur.

\begin{quote}Paris, 15 janvier 1885.\end{quote}
\ornament

\par\Needspace{15\baselineskip}
\clearpage
\Unit{sing}
\Folio{159}%
\begin{headc}
{\Large\bfseries SUR LES POINTS SINGULIERS}\\[0.8em]
{\small DES}\\[0.8em]
{\large\bfseries ÉQUATIONS DIFFÉRENTIELLES}
\end{headc}

\shortline

\begin{headu}
\emph{Comptes rendus de l’Académie des Sciences}, t. 94, p. 416--418 (13 février 1882).
\end{headu}

\shortline

J’envisage deux équations différentielles simultanées
\begin{equation*}
\frac{dx}{\mathrm{X}}=\frac{dy}{\mathrm{Y}}=\frac{dz}{\mathrm{Z}},
\tag{1}
\end{equation*}
où $\mathrm{X}$, $\mathrm{Y}$, $\mathrm{Z}$ sont des polynômes entiers en $x$, $y$, $z$. Si je regarde $x$, $y$, $z$ comme les coordonnées d’un point dans l’espace, ces deux équations définissent une infinité de courbes gauches que j’appelle \emph{caractéristiques}.

Par chaque point de l’espace passe une caractéristique et une seule. Les seuls points qui ne satisfont pas à cette règle sont les \emph{points singuliers}, c’est-à-dire les points d’intersection des trois surfaces
\begin{equation*}
\mathrm{X}=0,\qquad \mathrm{Y}=0,\qquad \mathrm{Z}=0.
\tag{2}
\end{equation*}

En général, ces trois surfaces ne se couperont pas suivant une courbe, et les points singuliers seront isolés. Pour les classer, on envisagera l’équation en $\mathrm{S}$
\begin{equation*}
\begin{vmatrix}
\dfrac{d\mathrm{X}}{dx}-\mathrm{S} & \dfrac{d\mathrm{X}}{dy} & \dfrac{d\mathrm{X}}{dz}\\\noalign{\vskip 5pt}
\dfrac{d\mathrm{Y}}{dx} & \dfrac{d\mathrm{Y}}{dy}-\mathrm{S} & \dfrac{d\mathrm{Y}}{dz}\\\noalign{\vskip 5pt}
\dfrac{d\mathrm{Z}}{dx} & \dfrac{d\mathrm{Z}}{dy} & \dfrac{d\mathrm{Z}}{dz}-\mathrm{S}
\end{vmatrix}
=0.
\tag{3}
\end{equation*}

Nous supposerons que cette équation n’a pas de racine multiple ni de racine nulle, ce qui arrivera en général. Il y aura alors quatre sortes de points singuliers :

\Folio{160}%
% SUR LES POINTS SINGULIERS DES ÉQUATIONS DIFFÉRENTIELLES.
1\textsuperscript{o} Les \emph{nœuds}. L’équation (3) a toutes ses racines réelles et de même signe. Toutes les caractéristiques qui pénètrent dans une petite sphère décrite autour du point singulier viennent converger en ce point : exemple, l’équation
\[
\frac{dx}{x}=\frac{dy}{y}=\frac{dz}{z},
\]
dont l’intégrale générale s’écrit
\[
\frac{x}{a}=\frac{y}{b}=\frac{z}{c},
\]
$a$, $b$, $c$ étant les constantes d’intégration.

2\textsuperscript{o} Les \emph{cols}. L’équation (3) a toutes ses racines réelles, mais non de même signe. Une infinité de caractéristiques, dont l’ensemble forme une surface, viennent converger au point singulier; en dehors de cette surface, il existe encore une autre caractéristique qui vient passer par le point singulier; les autres restent constamment à une distance finie de ce point : exemple, l’équation
\[
\frac{dx}{x}=\frac{dy}{y}=\frac{dz}{-z},
\]
dont l’intégrale générale s’écrit
\[
\frac{x}{a}=\frac{y}{b}=\frac{1}{cz}.
\]
Une infinité de caractéristiques,
\[
\frac{x}{a}=\frac{y}{b},\qquad z=0,
\]
situées toutes sur la surface $z=0$, viennent passer par l’origine. Il en est de même de la caractéristique
\[
x=y=0.
\]
Les autres restent à une distance finie de l’origine.

3\textsuperscript{o} Les \emph{foyers}. L’équation (3) a une racine réelle et deux racines imaginaires conjuguées, dont la somme est de même signe que la racine réelle. Une caractéristique, et une seule, passe par le foyer; les autres tournent autour de ce foyer, en s’en rapprochant asymptotiquement, en forme de spirales et de tire-bouchons.

4\textsuperscript{o} Les \emph{cols-foyers}. L’équation (3) a une racine réelle et deux racines imaginaires conjuguées, dont la somme n’est pas de même signe que la racine réelle. Une caractéristique, et une seule, passe par le point singulier; une infinité
\Folio{161}%
% SUR LES POINTS SINGULIERS DES ÉQUATIONS DIFFÉRENTIELLES.
d’autres, dont l’ensemble forme une surface, tournent autour de ce point en s’en rapprochant asymptotiquement; les autres restent à une distance finie de ce point.

Un cas particulier intéressant est celui où les trois surfaces (2) se coupent suivant une même courbe, qui est alors une \emph{ligne singulière}.

Considérons un point de cette ligne singulière. En ce point, l’équation (3) a une racine nulle. Il y a toujours une caractéristique qui passe par le point singulier, et c’est la ligne singulière elle-même.

Les points d’une ligne singulière sont d’ailleurs de trois sortes :

1\textsuperscript{o} Les \emph{nœuds}. L’équation (3) a une racine nulle et deux racines réelles et de même signe. Dans le voisinage de ces points, une infinité de caractéristiques, dont l’ensemble forme une surface, viennent converger en chaque point de la ligne singulière.

2\textsuperscript{o} Les \emph{cols}. L’équation (3) a une racine nulle et deux racines réelles et de signe contraire. Par chaque point de la ligne singulière passent deux caractéristiques (outre la ligne singulière elle-même); les autres restent à distance finie de cette ligne.

3\textsuperscript{e}\Sic{h161a} Les \emph{foyers}. L’équation (3) a une racine nulle et les deux autres imaginaires conjuguées. Toutes les caractéristiques se rapprochent alors asymptotiquement de la ligne singulière.

On trouverait des singularités d’ordre plus élevé aux points qui séparent les arcs de la ligne singulière, dont tous les points sont des nœuds, des arcs dont tous les points sont des cols et de ceux dont tous les points sont des foyers.

\ornament
% H. P. — I.                                              21

\par\Needspace{13\baselineskip}
\Unit{byseries}
\Folio{162}%
\begin{headc}
{\large\bfseries SUR L’INTÉGRATION}\\[0.8em]
{\small DES}\\[0.8em]
{\Large\bfseries ÉQUATIONS DIFFÉRENTIELLES}\\[0.8em]
{\large PAR LES SÉRIES}
\end{headc}

\shortline

\begin{headu}
\emph{Comptes rendus de l’Académie des Sciences}, t. 94, p. 577--578 (27 février 1882).
\end{headu}

\shortline

Cauchy a démontré depuis longtemps que, si l’on a un ensemble d’équations différentielles simultanées telles que
\[
\frac{dy}{dx}=f_1(x,y,z,t),\qquad \frac{dz}{dx}=f_2(x,y,z,t),\qquad \frac{dt}{dx}=f_3(x,y,z,t),
\]
les intégrales peuvent se développer en séries convergentes ordonnées suivant les puissances de $x-x_0$, $x_0$ étant la valeur initiale de la variable $x$. Malheureusement ces séries ne restent convergentes que pour les petites valeurs de $x-x_0$; aussi, dans la plupart des applications, dans le calcul des perturbations, par exemple, leur a-t-on préféré d’autres séries et en particulier des séries trigonométriques.

J’ai pensé qu’il y aurait quelque intérêt à rechercher si l’on ne peut pas intégrer les équations différentielles par des séries qui restent convergentes pour toutes les valeurs \emph{réelles} de la variable. Voici comment on peut procéder. On peut ramener un système quelconque de relations algébriques entre un nombre égal de fonctions d’une seule variable indépendante et les dérivées de ces fonctions à la forme suivante :
\begin{equation*}
\frac{dx_1}{\mathrm{X}_1}=\frac{dx_2}{\mathrm{X}_2}=\ldots=\frac{dx_n}{\mathrm{X}_n},
\tag{1}
\end{equation*}
où $\mathrm{X}_1$, $\mathrm{X}_2$, $\ldots$, $\mathrm{X}_n$ sont des polynômes entiers en $x_1$, $x_2$, $\ldots$, $x_n$. J’introduis
\Folio{163}%
% SUR L’INTÉGRATION DES ÉQUATIONS DIFFÉRENTIELLES PAR LES SÉRIES.
une variable auxiliaire $s$ définie par l’équation différentielle
\begin{equation*}
\frac{dx_1}{\mathrm{X}_1}=\frac{dx_2}{\mathrm{X}_2}=\ldots=\frac{dx_n}{\mathrm{X}_n}=\frac{ds}{\mathrm{X}_1^2+\mathrm{X}_2^2+\ldots+\mathrm{X}_n^2+1}.
\tag{2}
\end{equation*}

Je démontre qu’on peut toujours trouver un nombre $\alpha$ tel que $x_1$, $x_2$, $\ldots$, $x_n$ puissent s’exprimer par des séries ordonnées suivant les puissances de
\[
\frac{e^{\alpha s}-1}{e^{\alpha s}+1}
\]
et convergentes pour toutes les valeurs réelles de $s$. Les coefficients sont des fonctions rationnelles de $\alpha$, des coefficients des polynômes $\mathrm{X}$ et des valeurs initiales des variables.

Cette formule permet de calculer $x_1$, $x_2$, $\ldots$, $x_n$, tant que ces quantités restent réelles et ne prennent pas des valeurs qui annulent à la fois $\mathrm{X}_1$, $\mathrm{X}_2$, $\ldots$, $\mathrm{X}_n$. Si, par exemple, on voulait l’appliquer aux équations de la Mécanique céleste, les séries resteraient convergentes pour toutes les valeurs réelles du temps.

Je n’ai voulu donner qu’un exemple, montrant qu’il était possible d’intégrer une équation différentielle quelconque par des séries toujours convergentes pour des valeurs réelles de la variable; mais ce problème comporte une infinité de solutions, et dans chaque cas particulier il y aurait lieu de rechercher quelle serait la plus avantageuse.

\ornament

\par\Needspace{13\baselineskip}
\Unit{trig}
\Folio{164}%
\begin{headc}
{\large SUR}\\[0.8em]
{\Large\bfseries LES SÉRIES TRIGONOMÉTRIQUES}
\end{headc}

\shortline

\begin{headu}
\emph{Comptes rendus de l’Académie des Sciences}, t. 101, p. 1131--1134 (7 décembre 1885).
\end{headu}

\shortline

Les séries de la forme suivante
\[
\Sigma \mathrm{A}\sin\alpha t
\]
qui sont convergentes sans l’être uniformément présentent un certain intérêt, parce qu’on en rencontre d’analogues dans la Mécanique céleste. Dans une Communication que j’ai eu l’honneur de faire à l’Académie le 30 octobre 1882, j’ai montré qu’une fonction définie par une pareille série peut devenir plus grande que toute quantité donnée. Mais on peut se demander si elle « tend vers l’infini » (c’est-à-dire si, après être devenue plus grande qu’une quantité donnée, elle reste plus grande que cette quantité), ou bien si sa valeur subit des oscillations d’amplitude indéfiniment croissante. Dans ce dernier cas, quelque grand que soit $t_0$, on peut toujours trouver une valeur de $t>t_0$ et telle que la fonction ait la valeur que l’on veut.

Je vais montrer par deux exemples que les deux cas peuvent se présenter. Soit
\[
\mathrm{F}(t)=\sin t+\mathrm{A}\sin\frac{t}{2}+\mathrm{A}^2\sin\frac{t}{4}+\ldots+\mathrm{A}^n\sin\frac{t}{2^n}+\ldots.
\]
Cette série sera absolument convergente si $\mathrm{A}<2$; mais la convergence ne sera pas uniforme si $\mathrm{A}>1$. On a alors
\[
\mathrm{F}(2t)=\mathrm{AF}(t)+\sin 2t,
\]
d’où
\begin{equation*}
\mathrm{F}(2t)>\mathrm{AF}(t)-1.
\tag{1}
\end{equation*}

\Folio{165}%
% SUR LES SÉRIES TRIGONOMÉTRIQUES.
Observons maintenant que, si l’on suppose $t>0$,
\[
\sin t>t-\frac{t^3}{6},\qquad
\sin\frac{t}{2^n}>\frac{t}{2^n}\left(1-\frac{t^2}{6}\right),
\]
d’où
\begin{equation*}
\mathrm{F}(t)>\left(t-\frac{t^3}{6}\right)\frac{1}{1-\dfrac{\mathrm{A}}{2}}.
\tag{2}
\end{equation*}
Prenons ensuite
\[
t_0<\frac{\sqrt{3}}{2},\qquad \text{d’où}\qquad t_0-\frac{8t_0^3}{6}=\mathrm{B}>0;
\]
si $t_0<t<2t_0$, on aura, en vertu de l’inégalité (2),
\[
\mathrm{F}(t)>\frac{\mathrm{B}}{1-\dfrac{\mathrm{A}}{2}}.
\]
Soit $\theta$ une quantité positive plus grande que 1. Faisons
\[
\mathrm{A}=\frac{2+\dfrac{2\theta}{\mathrm{B}}}{2+\dfrac{\theta}{\mathrm{B}}},\qquad
\frac{\theta}{\mathrm{A}-1}=\frac{1}{\mathrm{A}-1}+h\qquad(h>0
\]
$\mathrm{A}$ satisfera bien aux conditions
\[
1<\mathrm{A}<2.
\]

L’inégalité (2) donne alors
\[
\mathrm{F}(t)>\frac{1}{\mathrm{A}-1}+h\qquad(t_0<t<2t_0);
\]
puis l’inégalité (1) donnera
\[
\begin{array}{@{}l@{\qquad}l@{}}
\mathrm{F}(t)>\dfrac{1}{\mathrm{A}-1}+\mathrm{A}h & (2t_0<t<4t_0),\\\noalign{\vskip 5pt}
\mathrm{F}(t)>\dfrac{1}{\mathrm{A}-1}+\mathrm{A}^2h & (4t_0<t<8t_0),\\\noalign{\vskip 5pt}
\multicolumn{2}{@{}l@{}}{\ldots\ldots\ldots\ldots\ldots\ldots\ldots\ldots\ldots\ldots\ldots\ldots,}\\\noalign{\vskip 5pt}
\mathrm{F}(t)>\dfrac{1}{\mathrm{A}-1}+\mathrm{A}^nh & (2^nt_0<t<2^{n+1}t_0).
\end{array}
\]
On voit ainsi que la fonction $\mathrm{F}(t)$ reste toujours positive et « tend vers l’infini ».

Prenons maintenant
\[
\mathrm{F}(t)=\sin t-\mathrm{A}\sin\frac{t}{2}+\mathrm{A}^2\sin\frac{t}{4}-\ldots+(-\mathrm{A})^n\sin\frac{t}{2^n}\pm\ldots,
\]
\Folio{166}%
% SUR LES SÉRIES TRIGONOMÉTRIQUES.
de sorte que
\[
\mathrm{F}(2t)=-\mathrm{AF}(t)+\sin 2t,
\]
d’où
\[
-\mathrm{AF}(t)-1<\mathrm{F}(2t)<-\mathrm{AF}(t)+1.
\]

Si $\mathrm{A}$ est compris entre 1 et 2, la série sera convergente sans l’être uniformément. On pourra donc trouver une valeur de $t$, telle que $\mathrm{F}(t)$ soit aussi grand que l’on veut, en valeur absolue. On est donc certain que $\mathrm{F}(t)$ peut devenir ou bien positif et très grand, ou bien négatif et très grand.

Dans le premier cas, on pourra écrire
\[
\mathrm{F}(t)>\frac{1}{\mathrm{A}-1}+h,
\]
$h$ étant positif et aussi grand qu’on le veut. On aura alors
\[
\mathrm{F}(2t)<-\frac{1}{\mathrm{A}-1}-\mathrm{A}h,
\]
et $\mathrm{F}(2t)$ sera négatif et très grand.

Dans le second cas, on pourra écrire
\[
\mathrm{F}(t)<-\frac{1}{\mathrm{A}-1}-h,
\]
$h$ étant positif et très grand, et il viendra
\[
\mathrm{F}(2t)>\frac{1}{\mathrm{A}-1}+\mathrm{A}h,
\]
de sorte que $\mathrm{F}(2t)$ sera positif et très grand.

On est donc certain que $\mathrm{F}(t)$ peut devenir successivement positif et très grand, et négatif et très grand; par conséquent, la valeur de cette fonction ira constamment en oscillant, et l’amplitude des oscillations croîtra au delà de toute limite. En d’autres termes, $\mathrm{F}(t)$ prend une infinité de fois toutes les valeurs possibles.

\ornament

\par\Needspace{13\baselineskip}
\clearpage
\Unit{curves4}
\Folio{167}%
\begin{headc}
{\Large SUR LES COURBES DÉFINIES}\\[0.8em]
{\small PAR}\\[0.8em]
{\large LES ÉQUATIONS DIFFÉRENTIELLES}
\end{headc}
\shortline

\begin{headu}
\emph{Journal de Mathématiques}, 4\textsuperscript{e} série, t.~2, p.~151-217 (1886).
\end{headu}
\shortline

\Joined\Unit{ch16}

\ChapHead{CHAPITRE XVI.}{ÉQUATIONS DU SECOND ORDRE; POINTS SINGULIERS.}

Nous allons aborder maintenant l’étude des équations différentielles d’ordre supérieur. Voici sous quelle forme nous les écrirons : soient $x$, $y$ et $z$ les coordonnées d’un point mobile dans l’espace, et $t$ une variable auxiliaire que nous regarderons comme représentant le temps; nous écrirons
\begin{equation}\tag{1}
\frac{dx}{dt}=\mathrm{X},\qquad \frac{dy}{dt}=\mathrm{Y},\qquad \frac{dz}{dt}=\mathrm{Z}.
\end{equation}
$\mathrm{X}$, $\mathrm{Y}$ et $\mathrm{Z}$ seront des polynomes entiers en $x$, $y$ et $z$. Il est clair, en effet, que toute équation du second ordre et du premier degré peut être ramenée facilement à cette forme.

De même, toute équation du $(n-1)$\textsuperscript{ième} ordre et du premier degré pourra être mise sous la forme
\begin{equation}\tag{2}
\frac{dx_1}{dt}=\mathrm{X}_1,\qquad \frac{dx_2}{dt}=\mathrm{X}_2,\qquad \ldots,\qquad \frac{dx_n}{dt}=\mathrm{X}_n,
\end{equation}
$\mathrm{X}_1$, $\mathrm{X}_2$, $\ldots$, $\mathrm{X}_n$ étant des polynomes entiers en $x_1$, $x_2$, $\ldots$, $x_n$. Si l’on a affaire à une équation du $(n-1)$\textsuperscript{ième} ordre et de degré supérieur, on pourra écrire
\[
\frac{dx_1}{dt}=\mathrm{X}_1,\qquad \frac{dx_2}{dt}=\mathrm{X}_2,\qquad \ldots,\qquad \frac{dx_n}{dt}=\mathrm{X}_n,
\]
\Folio{168}%
$\mathrm{X}_1$, $\mathrm{X}_2$, $\ldots$, $\mathrm{X}_n$ étant des polynomes entiers en $x_1$, $x_2$, $\ldots$, $x_n$ et $z$; et $z$ étant une fonction de $x_1$, $x_2$, $\ldots$, $x_n$ liée à ces variables par une relation algébrique
\[
\mathrm{F}(x_1,x_2,\ldots,x_n,z)=0,
\]
dont le premier membre est un polynome entier.

Introduisons une nouvelle variable $\tau$, nous pourrons écrire
\[
\begin{gathered}
\frac{dx_1}{d\tau}=\mathrm{X}_1\frac{d\mathrm{F}}{dz},\qquad \frac{dx_2}{d\tau}=\mathrm{X}_2\frac{d\mathrm{F}}{dz},\qquad \ldots,\qquad \frac{dx_n}{d\tau}=\mathrm{X}_n\frac{d\mathrm{F}}{dz}, \\
\frac{dz}{d\tau}=-\mathrm{X}_1\frac{d\mathrm{F}}{dx_1}-\mathrm{X}_2\frac{d\mathrm{F}}{dx_2}-\ldots-\mathrm{X}_n\frac{d\mathrm{F}}{dx_n}.
\end{gathered}
\]

Les seconds membres de ces nouvelles équations étant des polynomes entiers par rapport aux $x$ et à $z$, les équations sont ramenées à la forme (2); seulement l’ordre en est élevé d’une unité.

Si l’on veut, dans le cas des équations (2), employer le mode de représentation géométrique dont nous avons fait usage jusqu’ici, il faut regarder $x_1$, $x_2$, $\ldots$, $x_n$ comme les coordonnées d’un point dans l’espace à $n$ dimensions.

La Géométrie n’est plus alors qu’un langage qui peut être plus ou moins avantageux, ce n’est plus une représentation parlant aux sens. Nous pourrons néanmoins être conduits à employer quelquefois ce langage.

Au contraire, dans le cas des équations du second ordre de la forme (1), qui est celui que nous étudierons plus particulièrement, la représentation géométrique conserve tous ses avantages, et nous continuerons à l’employer constamment.

Il arrivera aussi quelquefois qu’au lieu de considérer les trajectoires du point mobile $(x,y,z)$ dans l’espace tout entier, nous aurons à considérer seulement les portions de ces trajectoires qui sont comprises dans une certaine région de l’espace; nous n’aurons plus besoin alors de supposer que les fonctions $\mathrm{X}$, $\mathrm{Y}$ et $\mathrm{Z}$ sont des polynomes entiers, mais seulement qu’elles se comportent comme des polynomes entiers à l’intérieur de la région considérée.

Il est aisé de voir que par tout point de l’espace passe une trajectoire et une seule. Il ne peut y avoir d’exception que pour les points où les trois fonctions $\mathrm{X}$, $\mathrm{Y}$ et $\mathrm{Z}$ s’annulent et que l’on appelle \emph{points singuliers}.

Les trois équations
\[
\mathrm{X}=0,\qquad \mathrm{Y}=0,\qquad \mathrm{Z}=0
\]
représentent trois surfaces algébriques. Il peut se faire que ces trois surfaces aillent passer par une même courbe. Tous les points de cette courbe sont alors
\Folio{169}%
singuliers et l’on a alors une \emph{courbe singulière}. Nous reviendrons plus loin sur ce cas important.

Ne considérons pour le moment que les points singuliers isolés. Deux cas peuvent se présenter :

1\textsuperscript{o} Ou bien toutes les dérivées $\dfrac{d\mathrm{X}}{dx}$, $\dfrac{d\mathrm{X}}{dy}$, $\dfrac{d\mathrm{X}}{dz}$; $\dfrac{d\mathrm{Y}}{dx}$, $\dfrac{d\mathrm{Y}}{dy}$, $\dfrac{d\mathrm{Y}}{dz}$; $\dfrac{d\mathrm{Z}}{dx}$, $\dfrac{d\mathrm{Z}}{dy}$, $\dfrac{d\mathrm{Z}}{dz}$ ne sont pas nulles à la fois : c’est le cas que nous allons étudier en détail;

2\textsuperscript{o} Ou bien ces neuf dérivées sont nulles à la fois. Ce cas se ramène au précédent par les procédés de Briot et Bouquet (\emph{Journal de l’École Polytechnique}, XXXVI\textsuperscript{e} Cahier).

Supposons donc que les neuf dérivées ne soient pas nulles à la fois et formons l’équation en $\mathrm{S}$ :
\begin{equation}\tag{3}
\begin{vmatrix}
\dfrac{d\mathrm{X}}{dx}-\mathrm{S} & \dfrac{d\mathrm{X}}{dy} & \dfrac{d\mathrm{X}}{dz} \\\noalign{\vskip 5pt}
\dfrac{d\mathrm{Y}}{dx} & \dfrac{d\mathrm{Y}}{dy}-\mathrm{S} & \dfrac{d\mathrm{Y}}{dz} \\\noalign{\vskip 5pt}
\dfrac{d\mathrm{Z}}{dx} & \dfrac{d\mathrm{Z}}{dy} & \dfrac{d\mathrm{Z}}{dz}-\mathrm{S}
\end{vmatrix}=0.
\end{equation}

Cette équation n’aura pas de racine nulle, ni de racine multiple si les polynomes $\mathrm{X}$, $\mathrm{Y}$ et $\mathrm{Z}$ sont les plus généraux de leurs degrés. Je ne dirai rien du cas particulier où l’équation en $\mathrm{S}$ aurait des racines nulles ou multiples; je me bornerai à renvoyer à ce que j’ai dit de cas analogues dans la première Partie de ce travail (3\textsuperscript{e} série, t.~VII, p.~391)\footnote{\emph{Voir} ce Tome, p.~18.}.

Ce cas exceptionnel étant exclu, nous avons à examiner les cinq hypothèses suivantes :

\Stmt
\emph{Première hypothèse.} --- Les trois racines de l’équation en $\mathrm{S}$ sont réelles et de même signe. [On peut les supposer positives.]

Dans ce cas, les intégrales générales des équations (1) peuvent se mettre sous la forme suivante :
\begin{equation}\tag{4}
\frac{\mathrm{H}_1^{\mathrm{S}_1}}{\mathrm{A}_1}=\frac{\mathrm{H}_2^{\mathrm{S}_2}}{\mathrm{A}_2}=\frac{\mathrm{H}_3^{\mathrm{S}_3}}{\mathrm{A}_3}.
\end{equation}

Dans ces relations, $\mathrm{H}_1$, $\mathrm{H}_2$ et $\mathrm{H}_3$ sont des fonctions de $x$, $y$ et $z$, holomorphes dans le voisinage du point singulier et s’annulant en ce point singulier; $\mathrm{S}_1$, $\mathrm{S}_2$ et $\mathrm{S}_3$ sont les racines de l’équation (3); $\mathrm{A}_1$, $\mathrm{A}_2$ et $\mathrm{A}_3$ sont des constantes d’intégration.
% H. P. — I. / 22
\Folio{170}%
Ce théorème a été démontré dans ma Thèse inaugurale (Paris, Gauthier-Villars, 1879, p.~70).

Il est aisé de voir que les équations (4) représentent une infinité de courbes qui vont toutes passer par le point singulier.

Donc, dans le cas qui nous occupe, toutes les trajectoires qui passent dans le voisinage du point singulier vont converger en ce point. On dit alors que le point singulier est un \emph{nœud}.

\Stmt
\emph{Deuxième hypothèse.} --- Les trois racines de l’équation en $\mathrm{S}$ sont réelles, mais non de même signe.

Supposons, par exemple, que $\mathrm{S}_1$ et $\mathrm{S}_2$ soient positifs et $\mathrm{S}_3$ négatif.

On ne pourra pas alors, en général, mettre les intégrales des équations (1) sous la forme (4).

Mais le théorème de Briot et Bouquet, dans le Mémoire cité plus haut, nous apprend qu’il existe trois intégrales particulières des équations (1), qui ont la forme suivante :
\[
x=\varphi_1(u),\qquad y=\varphi_2(u),\qquad z=\varphi_3(u),
\]
$\varphi_1$, $\varphi_2$ et $\varphi_3$ étant des fonctions holomorphes d’une même variable $u$, qui s’annulent avec cette variable si le point singulier est pris pour origine.

Le théorème n’est pas tout à fait présenté sous cette forme par Briot et Bouquet; mais il est aisé de passer de l’énoncé de ces deux géomètres à celui qui précède.

Dans le cas qui nous occupe, ces trois intégrales sont réelles; nous sommes donc certains déjà que trois trajectoires, que j’appellerai $\mathrm{T}_1$, $\mathrm{T}_2$ et $\mathrm{T}_3$, vont passer par le point singulier.

Pour pousser plus loin cette analyse, faisons un changement linéaire de variables, ou un changement de coordonnées, en prenant pour origine le point singulier et pour axes les tangentes aux trois trajectoires $\mathrm{T}_1$, $\mathrm{T}_2$ et $\mathrm{T}_3$. Après ce changement de coordonnées, les équations (1) conserveront la même forme, et les racines de l’équation en $\mathrm{S}$ ne changeront pas. Seulement les termes du premier degré de $\mathrm{X}$, $\mathrm{Y}$ et $\mathrm{Z}$ se réduiront respectivement à
\[
\mathrm{S}_1x,\qquad \mathrm{S}_2y,\qquad \mathrm{S}_3z.
\]

Cela posé, je dis que l’équation aux dérivées partielles
\[
\mathrm{X}\frac{dz}{dx}+\mathrm{Y}\frac{dz}{dy}=\mathrm{Z}
\]
admettra une intégrale holomorphe s’annulant avec $x$ et $y$.

\Folio{171}%
Il existe en effet une série ordonnée suivant les puissances croissantes de $x$ et de $y$ et qui satisfait formellement à cette équation. Pour former les coefficients de cette série, posons
\[
\mathrm{X}=\mathrm{S}_1x-\mathrm{X}',\qquad \mathrm{Y}=\mathrm{S}_2y-\mathrm{Y}',\qquad \mathrm{Z}=\mathrm{S}_3z+\mathrm{Z}',
\]
et nous chercherons s’il existe une série
\[
z=\Sigma\alpha_{mn}x^my^n
\]
qui satisfasse à l’équation proposée, que nous écrirons
\begin{equation}\tag{5}
\mathrm{S}_1x\frac{dz}{dx}+\mathrm{S}_2y\frac{dz}{dy}-\mathrm{S}_3z=\mathrm{X}'\frac{dz}{dx}+\mathrm{Y}'\frac{dz}{dy}+\mathrm{Z}'.
\end{equation}

Le coefficient $\alpha_{mn}$ de $x^my^n$, dans la série cherchée, nous sera donné par l’équation
\[
(m\mathrm{S}_1+n\mathrm{S}_2-\mathrm{S}_3)\alpha_{mn}=\beta,
\]
$\beta$ étant un ensemble de termes dépendant des coefficients de $\mathrm{X}'$, $\mathrm{Y}'$, $\mathrm{Z}'$ ainsi que des coefficients $\alpha_{pq}$ où $p$ et $q$ sont inférieurs à $m$ et à $n$. (L’un des indices $p$ ou $q$ peut toutefois être égal à l’indice correspondant $m$ ou $n$; mais on ne peut pas avoir à la fois $p=m$, $q=n$.)

Il reste à démontrer que la série ainsi obtenue est convergente. Il n’y aurait pas de difficulté si $\mathrm{S}_3$ était positif comme $\mathrm{S}_1$ et $\mathrm{S}_2$. Dans ce cas en effet, on n’aurait qu’à renvoyer au théorème de ma Thèse inaugurale, que j’ai déjà cité plus haut.

Mais ici $\mathrm{S}_3$ est négatif, et il faut se servir d’une équation auxiliaire
\begin{equation}\tag{5 \emph{bis}}
\mathrm{S}_1x\frac{dz}{dx}+\mathrm{S}_2y\frac{dz}{dy}-\Sigma_3z=\mathrm{X}''\frac{dz}{dx}+\mathrm{Y}''\frac{dz}{dy}+\mathrm{Z}''.
\end{equation}

Dans cette équation, $\Sigma_3$ est une quantité positive plus petite que $\mathrm{S}_1$ et que $\mathrm{S}_2$; $\mathrm{X}''$, $\mathrm{Y}''$, $\mathrm{Z}''$ sont des polynomes que l’on obtient en remplaçant dans $\mathrm{X}'$, $\mathrm{Y}'$ et $\mathrm{Z}'$ chaque terme par sa valeur absolue.

Il existera alors une série
\[
\Sigma\alpha'_{mn}x^my^n,
\]
qui satisfera formellement à l’équation (5 \emph{bis}), et cette série sera convergente, puisque $\Sigma_3$ est positif.

Le coefficient $\alpha'_{mn}$ se déduira de l’équation
\[
(m\mathrm{S}_1+n\mathrm{S}_2-\Sigma_3)\alpha'_{mn}=\beta',
\]
$\beta'$ étant formé avec les coefficients de $\mathrm{X}''$, $\mathrm{Y}''$, $\mathrm{Z}''$ et avec les $\alpha'_{pq}$ comme $\beta$ est
\Folio{172}%
formé avec les coefficients de $\mathrm{X}'$, $\mathrm{Y}'$, $\mathrm{Z}'$ et avec les $\alpha_{pq}$. Tous les $\alpha'_{mn}$ sont positifs. En effet, si cela est vrai de tous les $\alpha'_{pq}$, $\beta'$ sera positif, puisque les coefficients de $\mathrm{X}''$, $\mathrm{Y}''$, $\mathrm{Z}''$ sont positifs.

D’ailleurs $m\mathrm{S}_1+n\mathrm{S}_2-\Sigma_3$ est toujours positif.

Je dis maintenant que
\[
|\alpha_{mn}|<\alpha'_{mn}.
\]

En effet, si cela est vrai pour les indices inférieurs à $m$ et à $n$, on aura
\[
|\beta|<\beta'.
\]

On a d’ailleurs
\[
m\mathrm{S}_1+n\mathrm{S}_2-\mathrm{S}_3>m\mathrm{S}_1+n\mathrm{S}_2-\Sigma_3,
\]
puisque $\Sigma_3$ est positif et $\mathrm{S}_3$ négatif. Il vient donc
\[
|\alpha_{mn}|<\alpha'_{mn},
\]
ce qui prouve que la série
\[
\Sigma\alpha_{mn}x^my^n
\]
est convergente.

Ainsi l’équation (5) admet bien une intégrale holomorphe comme je l’avais annoncé. Dans le langage géométrique, cela veut dire que par le point singulier passe une surface $\mathrm{U}$ sur laquelle sont situées une infinité de trajectoires. Les trajectoires $\mathrm{T}_1$ et $\mathrm{T}_2$ sont situées sur cette surface, mais il n’en est pas de même de $\mathrm{T}_3$.

Si l’on remplace, dans les équations (1), $z$ par la série $\Sigma\alpha_{mn}x^my^n$, ces équations prennent la forme
\begin{equation}\tag{6}
\frac{dx}{dt}=\mathrm{X},\qquad \frac{dy}{dt}=\mathrm{Y},
\end{equation}
$\mathrm{X}$ et $\mathrm{Y}$ étant des fonctions holomorphes de $x$ et de $y$ s’annulant avec ces variables. Les termes du premier degré se réduisent respectivement à $\mathrm{S}_1x$ et à $\mathrm{S}_1y$\Sic{h172a}.

On est donc ramené au cas des équations du premier ordre, où l’on n’avait que deux variables, $x$ et $y$, représentant les coordonnées d’un point dans un plan. Les courbes définies par les équations (6) seront les projections des trajectoires situées sur la surface $\mathrm{U}$; il est aisé de vérifier que, pour ces courbes planes, le point singulier est un nœud, d’où la conclusion suivante :

\emph{Toutes les trajectoires situées sur la surface $\mathrm{U}$ vont se croiser au point singulier.}

On peut d’ailleurs vérifier aisément que les autres trajectoires ne vont pas
\Folio{173}%
passer par le point singulier; mais qu’après s’être approchées plus ou moins de ce point, elles s’en éloignent et sortent de son domaine.

Ainsi une infinité de trajectoires dont l’ensemble forme une surface, ainsi qu’une autre trajectoire isolée, viennent passer par le point singulier; toutes les autres restent à une distance finie de ce point.

Le point singulier s’appellera alors un \emph{col}.

\Stmt
\emph{Troisième hypothèse.} --- L’équation (3) a une racine réelle et deux racines imaginaires conjuguées dont la somme est de même signe que la racine réelle.

Soient
\[
\mathrm{S}_1=\alpha+\beta i,\qquad \mathrm{S}_2=\alpha-\beta i\qquad \text{et}\qquad \mathrm{S}_3
\]
ces trois racines. L’intégrale générale des équations (1) pourra s’écrire, comme dans la première hypothèse,
\[
\frac{\mathrm{H}_1^{\mathrm{S}_1}}{\mathrm{A}_1}=\frac{\mathrm{H}_2^{\mathrm{S}_2}}{\mathrm{A}_2}=\frac{\mathrm{H}_3^{\mathrm{S}_3}}{\mathrm{A}_3}.
\]

Nous pourrons poser d’ailleurs
\[
\mathrm{H}_1=\mathrm{K}+i\mathrm{K}',\qquad \mathrm{H}_2=\mathrm{K}-i\mathrm{K}',
\]
$\mathrm{K}$ et $\mathrm{K}'$ étant des fonctions holomorphes \emph{réelles} de $x$, $y$ et $z$.

Considérons l’équation générale
\begin{equation}\tag{7}
\mathrm{K}^2+\mathrm{K}'^{2}+\mathrm{H}_3^2=\mathrm{const.}
\end{equation}

Cette équation représente une infinité de surfaces s’enveloppant mutuellement et enveloppant le point singulier.

Il est aisé de vérifier qu’aucune des trajectoires ne peut couper aucune de ces surfaces qu’en un seul point, si la constante du second membre est suffisamment petite. En effet, les équations d’une trajectoire quelconque peuvent s’écrire
\[
\begin{aligned}
\mathrm{K}+i\mathrm{K}'&=(\mathrm{C}+i\mathrm{D})\mathrm{H}_3^{\gamma+i\delta}, \\
\mathrm{K}-i\mathrm{K}'&=(\mathrm{C}-i\mathrm{D})\mathrm{H}_3^{\gamma-i\delta},
\end{aligned}
\]
$\mathrm{C}$, $\mathrm{D}$, $\gamma$ et $\delta$ étant quatre constantes réelles. (Remarquons que, pour une même trajectoire, $\mathrm{H}_3$ devra toujours conserver le même signe.) Les surfaces (7) sont donc des surfaces \emph{sans contact}, analogues aux cycles sans contact étudiés dans les Parties précédentes.

Une trajectoire, une fois qu’elle aura pénétré à l’intérieur d’une des surfaces (7), ira toujours en se rapprochant du point singulier; mais elle ne
\Folio{174}%
pourra s’en rapprocher qu’asymptotiquement (comme dans le cas des \emph{foyers} de la première Partie de ce travail); car il est aisé de voir qu’elle ne saurait aller passer par le point singulier avec une tangente déterminée.

Il y a toutefois une exception. Nous avons vu que, d’après Briot et Bouquet, il y a trois trajectoires $\mathrm{T}_1$, $\mathrm{T}_2$ et $\mathrm{T}_3$, dont les équations s’écrivent
\[
x=\varphi_1(u),\qquad y=\varphi_2(u),\qquad z=\varphi_3(u),
\]
$\varphi_1$, $\varphi_2$ et $\varphi_3$ étant des fonctions holomorphes d’une même variable $u$.

Ici deux de ces trajectoires sont imaginaires; mais une autre est réelle et a pour équation
\[
\mathrm{K}=\mathrm{K}'=0.
\]
Cette trajectoire va passer par le point singulier avec une tangente déterminée.

Maintenant, il y a une infinité de trajectoires situées sur la surface
\[
\mathrm{H}_3=0;
\]
celles-là sont des spirales analogues à celles que nous avons rencontrées dans la première Partie. Les autres seront aussi des spirales tracées sur les surfaces dont l’équation générale est
\[
\frac{\mathrm{K}^2+\mathrm{K}'^{2}}{\mathrm{H}_3^{\frac{\mathrm{S}_1+\mathrm{S}_2}{\mathrm{S}_3}}}=\mathrm{const};
\]

Suivant la valeur de $\mathrm{S}_3$ ces surfaces seront des surfaces ordinaires à plan tangent unique, ou des surfaces comparables à celle qu’engendrerait la révolution d’une parabole autour de la tangente au sommet.

Dans le second cas, les trajectoires pourraient plutôt être comparées à des tire-bouchons qu’à des spirales.

Les points singuliers de cette sorte pourront s’appeler \emph{foyers}.

\Stmt
\emph{Quatrième hypothèse.} --- L’équation (3) a une racine réelle et deux racines imaginaires conjuguées dont la somme est de signe contraire à la racine réelle.

Les intégrales des équations (1) ne peuvent plus alors se mettre sous la forme (4). Les trois trajectoires $\mathrm{T}_1$, $\mathrm{T}_2$, $\mathrm{T}_3$ définies plus haut existent toujours, mais une seule d’entre elles, $\mathrm{T}_1$, est réelle.

Nous pourrons faire un changement de coordonnées, tel que l’origine soit transportée au point singulier, et que les termes du premier degré de $\mathrm{X}$, $\mathrm{Y}$ et $\mathrm{Z}$ se réduisent respectivement à
\[
\alpha x+\beta y,\qquad \gamma x+\delta y\quad \text{et}\quad \mathrm{S}_3z.
\]

\Folio{175}%
Il arrivera alors (et on le démontrerait comme dans le deuxième cas) que l’équation
\[
\mathrm{X}\frac{dz}{dx}+\mathrm{Y}\frac{dz}{dy}=\mathrm{Z}
\]
admettra une intégrale holomorphe en $x$ et $y$ et s’annulant avec ces variables.

Il y a donc une surface qui passe par l’origine et sur laquelle sont tracées une infinité de trajectoires. Soit
\[
z=\varphi(x,y)
\]
l’équation de cette surface. Si l’on remplace $z$ par $\varphi(x,y)$ dans $\mathrm{X}$ et $\mathrm{Y}$, les équations (1) sont ramenées au premier ordre et représentent des courbes planes, projection sur le plan des $xy$ des trajectoires tracées sur la surface en question. Il est aisé de voir que pour ces courbes planes l’origine est un foyer.

Il existe donc une surface sur laquelle sont tracées une infinité de trajectoires qui, tournant comme des spirales autour du point singulier, s’en rapprochent asymptotiquement.

Il y a en outre une trajectoire $\mathrm{T}_1$ qui va passer par ce point singulier. Toutes les autres en restent à une distance finie.

Un pareil point peut s’appeler \emph{col-foyer}.

\Stmt
\emph{Cinquième hypothèse.} --- L’équation (3) a une racine réelle et deux imaginaires conjuguées, dont la somme est nulle.

Ce cinquième cas doit être regardé comme un cas limite et exceptionnel, car il ne se présentera pas si les polynomes $\mathrm{X}$, $\mathrm{Y}$ et $\mathrm{Z}$ sont les plus généraux de leurs degrés.

Dans ce cinquième cas, il n’arrivera pas en général que les intégrales des équations (1) puissent se mettre sous la forme (4).

Si cependant cela arrivait, et que nous posions
\[
\begin{aligned}
\mathrm{H}_1&=\mathrm{K}+i\mathrm{K}', & \mathrm{H}_2&=\mathrm{K}-i\mathrm{K}', \\
\mathrm{S}_1&=i\alpha, & \mathrm{S}_2&=-i\alpha,
\end{aligned}
\]
on verrait aisément que toutes les trajectoires sont situées sur des surfaces, telles que
\[
\mathrm{K}^2+\mathrm{K}'^{2}=\mathrm{const.}
\]
Nous aurions alors une trajectoire réelle $\mathrm{T}_1$ passant par le point singulier et ayant pour équation
\[
\mathrm{K}=\mathrm{K}'=0.
\]

Nous aurons également une surface $\mathrm{H}_3=0$ passant par le point singulier,
\Folio{176}%
et sur laquelle seront tracées une infinité de trajectoires. Les trajectoires tracées sur cette surface seront des courbes fermées enveloppant le point singulier.

Les surfaces $\mathrm{K}^2+\mathrm{K}'^{2}=\mathrm{const.}$ sont des espèces de gaines enveloppant la trajectoire $\mathrm{T}_1$, de sorte qu’on pourrait les comparer à des cylindres ayant pour axe $\mathrm{T}_1$, et qui auraient été ployés et déformés en même temps que cette trajectoire.

Les trajectoires tracées sur cette surface sont alors des espèces d’hélices dont le pas irait constamment en décroissant, de telle façon que la courbe, au lieu de s’étendre à l’infini, se rapproche asymptotiquement de la surface $\mathrm{H}_3=0$.

Un pareil point singulier s’appellera un \emph{centre}.

Si, au contraire, les intégrales ne peuvent pas se mettre sous la forme (4), le point singulier jouira des mêmes propriétés qu’un foyer ou qu’un col-foyer.

Je ne m’étendrai pas plus longtemps sur ce cas exceptionnel, en me réservant d’y revenir plus tard, si j’en avais besoin, pour quelque application. Je me bornerai, pour le moment, à renvoyer au Chapitre XI, où j’ai étudié en détail les points singuliers analogues des équations du premier ordre.

Si donc on laisse de côté le cas limite qui vient de nous occuper, les équations du second ordre ont quatre espèces de points singuliers : les cols, les nœuds, les foyers et les cols-foyers.

Il serait facile d’étendre cette théorie à des équations d’ordre $n$.

Remarquons seulement que, quand on fait croître $n$, le nombre des espèces de points singuliers croît très rapidement. Nous avons vu, en effet, qu’il était de 3 pour $n=1$, de 4 pour $n=2$; on verrait sans peine qu’il est de 8 pour $n=3$ et de 10 pour $n=4$.

Examinons maintenant le cas particulier où les trois surfaces
\[
\mathrm{X}=0,\qquad \mathrm{Y}=0,\qquad \mathrm{Z}=0
\]
se coupent suivant une même courbe, qui est alors une courbe singulière.

Nous changerons de variables en posant
\begin{equation}\tag{7}
x=\varphi_1(x',y',z'),\qquad y=\varphi_2(x',y',z'),\qquad z=\varphi_3(x',y',z'),
\end{equation}
$\varphi_1$, $\varphi_2$ et $\varphi_3$ étant des fonctions holomorphes dans le domaine envisagé.

On pourra toujours choisir ces fonctions holomorphes de telle façon que la courbe singulière ait pour nouvelles équations
\[
x'=y'=0,
\]

Soient, en effet,
\[
f(x,y,z)=0,\qquad f_1(x,y,z)=0
\]
\Folio{177}%
les équations de la courbe singulière, et soient
\[
x=\alpha,\qquad y=\beta,\qquad z=\gamma
\]
les coordonnées d’un point de cette courbe; soit $f_2(x,y,z)$ une fonction holomorphe quelconque s’annulant au point $\mathrm{M}$. Nous poserons
\begin{equation}\tag{8}
\begin{cases}
x'=f(x,y,z), \\
y'=f_1(x,y,z), \\
z'=f_2(x,y,z).
\end{cases}
\end{equation}

Nous pourrons toujours choisir la fonction $f_2$ de telle sorte que le déterminant fonctionnel de $f$, $f_1$ et $f_2$ ne soit pas nul au point $\mathrm{M}$, et par conséquent que les équations (8) puissent être résolues sous la forme (7).

Il n’y aurait d’exception que si la courbe singulière présentait un point double ou une autre singularité quelconque au point $\mathrm{M}$, ce que nous ne supposerons pas.

Il résulte de là que nous pouvons toujours supposer que la courbe singulière est l’axe des $z$, et que le point de cette courbe qu’on envisage est l’origine.

Il faudra alors que $\mathrm{X}$, $\mathrm{Y}$ et $\mathrm{Z}$ s’annulent quand $x$ et $y$ sont nuls à la fois.

Nous allons maintenant faire un nouveau changement de variables qui sera cette fois linéaire, et sera par conséquent un simple changement d’axes.

Il est clair, d’après ce qui précède, que les termes du premier degré de $\mathrm{X}$, $\mathrm{Y}$ et $\mathrm{Z}$ doivent être de la forme
\[
\alpha x+\alpha'y,\qquad \beta x+\beta'y,\qquad \gamma x+\gamma'y.
\]

Je vais conserver pour axe des $z$ la ligne singulière, mais je changerai le plan des $xy$, et je choisirai le nouveau plan des $xy$ de telle façon que $\gamma$ et $\gamma'$ s’annulent.

Nous formerons alors l’équation suivante, analogue à l’équation (3), mais qui n’est plus ici que du second degré :
\begin{equation}\tag{9}
\begin{vmatrix}
\alpha-\mathrm{S} & \alpha' \\
\beta & \beta'-\mathrm{S}
\end{vmatrix}=0.
\end{equation}

Si cette équation a deux racines réelles et de même signe, ou deux racines imaginaires conjuguées dont la somme n’est pas nulle, l’équation aux dérivées partielles
\[
\mathrm{X}\frac{dz}{dx}+\mathrm{Y}\frac{dz}{dy}=\mathrm{Z}
\]
admettra une intégrale holomorphe s’annulant avec $x$ et $y$. On n’a pour s’en
% H. P. — I. / 23
\Folio{178}%
convaincre qu’à reprendre le raisonnement que nous avons fait dans la seconde hypothèse.

Il y a donc une surface passant par le point singulier, et sur laquelle sont tracées une infinité de trajectoires. L’étude des trajectoires situées sur cette surface se ramène au cas des équations du premier ordre; il suffit, pour cela, de remplacer dans les équations (1), $z$ par sa valeur tirée de l’équation de la surface. On voit alors que, pour les trajectoires tracées sur cette surface, le point singulier est un nœud si les racines de l’équation (9) sont réelles et de même signe, et un foyer si ces racines sont imaginaires conjuguées.

En un nœud, ainsi qu’en tous les points de la ligne singulière qui en sont assez voisins, viennent donc se croiser une infinité de trajectoires.

Autour d’un foyer ainsi qu’autour de tous les points voisins de la ligne singulière, viennent s’enrouler une infinité de trajectoires qui s’en rapprochent asymptotiquement.

Il reste à examiner le cas où l’équation (9) a ses deux racines réelles et de signe contraire. Dans ce cas, le théorème de Briot et Bouquet, cité plus haut, nous apprend qu’il existe encore deux trajectoires qui vont passer par le point singulier avec une tangente déterminée. Ce sont les deux trajectoires que nous avions appelées $\mathrm{T}_1$ et $\mathrm{T}_2$; quant à la trajectoire $\mathrm{T}_3$, elle se réduit à la ligne singulière elle-même. Toutes les autres trajectoires restent à une distance finie du point singulier. Un pareil point singulier s’appellera un \emph{col}.

Ainsi par un col et par tous les points assez voisins de la ligne singulière, passent deux trajectoires; toutes les autres trajectoires restent à une distance finie de la ligne singulière.

Il y aura donc sur une ligne singulière des arcs dont tous les points seront des nœuds, d’autres dont tous les points seront des foyers, d’autres dont tous les points seront des cols. Les points qui sépareront ces arcs les uns des autres, ainsi que les points multiples de la ligne singulière, présenteront des singularités spéciales dont je ne parlerai pas ici.

Je terminerai ce Chapitre en donnant un exemple très simple de chacun des cas traités plus haut.

\medskip
\textsc{Points singuliers isolés} : 1\textsuperscript{o} \emph{Nœuds.} --- Soit
\[
\frac{dx}{x}=\frac{dy}{y}=\frac{dz}{z}=dt.
\]

Les trajectoires sont des droites passant par l’origine.

\Folio{179}%
2\textsuperscript{o} \emph{Cols.} --- Soit
\[
\frac{dx}{x}=\frac{dy}{y}=\frac{dz}{-z}=dt.
\]

Sur la surface $z=0$ qui passe par l’origine sont tracées une infinité de trajectoires qui sont des droites passant par l’origine. En outre, l’axe des $z$ est aussi une trajectoire qui passe par l’origine.

Les autres trajectoires qui ont pour équations
\[
xz=\mathrm{const.},\qquad yz=\mathrm{const.}
\]
sont des hyperboles qui restent à une distance finie de l’origine.

3\textsuperscript{o} \emph{Foyers.}
\[
\frac{dx}{x+y}=\frac{dy}{-x+y}=\frac{dz}{z}=dt.
\]

L’axe des $z$ est ici la trajectoire $\mathrm{T}_1$ qui passe par l’origine.

La surface $\mathrm{H}_3=0$ n’est autre chose que le plan des $xy$ : les autres trajectoires sont tracées sur des cônes de révolution; elles se projettent toutes sur le plan des $xy$ suivant des spirales logarithmiques; elles vont donc toutes en se rapprochant asymptotiquement de l’origine.

Remarquons qu’ici les surfaces dont nous avions écrit l’équation générale sous la forme
\[
\frac{\mathrm{K}^2+\mathrm{K}'^{2}}{\mathrm{H}_3^{\frac{\mathrm{S}_1+\mathrm{S}_2}{\mathrm{S}_3}}}=\mathrm{const.}
\]
se réduisent à des cônes de révolution. Elles ne présentent donc aucune des deux formes que j’avais attribuées à ces surfaces. En effet, nous avons affaire à un cas d’exception.

Si nous avions eu pour équations différentielles
\[
\frac{dx}{x+y}=\frac{dy}{-x+y}=\frac{dz}{\alpha z},
\]
ces surfaces auraient eu un plan tangent unique pour $\alpha<1$, et, pour $\alpha>1$, elles auraient présenté la forme de la surface engendrée par la révolution d’une parabole autour de la tangente au sommet. Il n’y a donc d’exception que pour le cas de $\alpha=1$.

4\textsuperscript{o} \emph{Cols-foyers.} --- Soit
\[
\frac{dx}{x+y}=\frac{dy}{-x+y}=\frac{dz}{-z}=dt.
\]

Une trajectoire, l’axe des $z$, va passer par l’origine; une infinité d’autres
\Folio{180}%
sont tracées sur le plan des $xy$ et sont des spirales logarithmiques se rapprochant asymptotiquement de l’origine.

Les autres trajectoires sont situées sur les surfaces
\[
(x^2+y^2)z^2=\mathrm{const.},
\]
et restent par conséquent à une distance finie de l’origine.

5\textsuperscript{o} \emph{Centres.} --- Soit
\[
\frac{dx}{y}=\frac{dy}{-x}=\frac{dz}{z}=dt.
\]

Les trajectoires ont pour équation générale
\[
x^2+y^2=r^2,\qquad \operatorname{arc\,tang}\frac{y}{x}=\log z+\mathrm{A},
\]
$\mathrm{A}$ et $r^2$ étant deux constantes d’intégration. Les trajectoires sont tracées sur des cylindres de révolution. Une seule d’entre elles, l’axe des $z$, va passer par l’origine. Une infinité se réduisent à des cercles situés dans le plan des $xy$. Les autres sont des courbes qui tournent indéfiniment sur les cylindres en se rapprochant asymptotiquement du plan des $xy$.

\medskip
\textsc{Points d’une ligne singulière} : 6\textsuperscript{o} \emph{Nœuds.}
\[
\frac{dx}{x}=\frac{dy}{y}=\frac{dz}{0}.
\]

Les trajectoires sont les droites parallèles au plan des $xy$ et rencontrant l’axe des $z$, qui est la ligne singulière.

7\textsuperscript{o} \emph{Cols.}
\[
\frac{dx}{x}=\frac{dy}{-y}=\frac{dz}{0}.
\]

Les droites $z=\mathrm{const.}$, $x=0$, et les droites $z=\mathrm{const.}$, $y=0$, sont des trajectoires qui rencontrent l’axe des $z$, c’est-à-dire la ligne singulière. Les autres sont situées sur les cylindres hyperboliques
\[
xy=\mathrm{const.}
\]
et restent à une distance finie de l’origine.

8\textsuperscript{o} \emph{Foyers.}
\[
\frac{dx}{x+y}=\frac{dy}{-x+y}=\frac{dz}{0}.
\]

\Folio{181}%
Les trajectoires sont des spirales logarithmiques situées dans des plans parallèles au plan des $xy$; elles enveloppent la ligne singulière en s’en rapprochant asymptotiquement.
\shortline

\par\Needspace{11\baselineskip}
\Unit{xvii}

\ChapHead{CHAPITRE XVII.}{INTÉGRATION PAR LES SÉRIES.}

Nous avons vu qu’une équation différentielle quelconque peut toujours se mettre sous la forme
\begin{equation}
\frac{dx_1}{dt}=\mathrm{X}_1,\qquad \frac{dx_2}{dt}=\mathrm{X}_2,\qquad \ldots,\qquad \frac{dx_n}{dt}=\mathrm{X}_n,
\tag{1}
\end{equation}
où les $\mathrm{X}$ sont des polynomes entiers.

Si l’on regarde $t$ comme représentant le temps, ces équations définiront le mouvement d’un point mobile dans l’espace à $n$ dimensions.

Il arrivera alors, quand le temps croîtra indéfiniment :

1\textsuperscript{o} Ou bien que le point mobile restera toujours à distance finie et ne se rapprochera pas indéfiniment d’un point singulier;

2\textsuperscript{o} Ou bien que le point mobile s’éloignera à l’infini;

3\textsuperscript{o} Ou bien que le point mobile ira, au bout d’un temps fini, passer par un point singulier;

4\textsuperscript{o} Ou bien que le point mobile ira en se rapprochant indéfiniment d’un foyer;

5\textsuperscript{o} Ou bien que le point mobile viendra repasser, à des intervalles de temps finis et une infinité de fois dans le voisinage d’un point singulier, de telle sorte que sa distance à ce point singulier puisse devenir plus petite que toute quantité donnée, mais pour redevenir toujours finie dans les intervalles des différents passages.

En d’autres termes, la distance du point mobile à un point singulier quelconque peut, ou bien rester finie (premier cas et deuxième cas), ou bien tendre vers zéro (troisième et quatrième cas), ou bien osciller de façon à devenir plus petite que toute quantité donnée $\varepsilon$, mais sans \emph{rester} plus petite que cette quantité $\varepsilon$ et par conséquent sans tendre vers 0 (cinquième cas).

\Folio{182}%
Il y a donc cinq espèces de trajectoires, et il est aisé de construire des exemples de ces cinq espèces.

Il y aurait évidemment un grand intérêt à exprimer $x_1,x_2,\ldots,x_n$ à l’aide de séries ordonnées suivant diverses fonctions du temps, et convergentes pour toutes les valeurs \emph{réelles} du temps depuis $t=-\infty$ jusqu’à $t=+\infty$.

Il est toujours possible de résoudre ce problème, et je vais en effet en donner une solution. Mais, d’après sa nature même, ce problème peut être résolu d’une infinité de manières. Rien ne prouve donc que la solution que je vais donner soit toujours la plus avantageuse; bien au contraire, il est extrêmement peu probable qu’une même solution convienne également bien à tous les cas particuliers possibles. Il faudra donc, pour chaque équation qu’on aura à intégrer, chercher une solution analogue, mais non identique à celle que je vais développer, et s’efforcer de la choisir convenablement en s’inspirant des conditions spéciales du problème.

Introduisons une nouvelle variable $s$ en écrivant
\begin{equation}
\frac{dx_1}{ds}=\mathrm{Y}_1,\qquad \frac{dx_2}{ds}=\mathrm{Y}_2,\qquad \ldots,\qquad \frac{dx_n}{ds}=\mathrm{Y}_n,
\tag{2}
\end{equation}
de telle sorte que
\[
\frac{ds}{dt}=\frac{\mathrm{X}_1}{\mathrm{Y}_1}=\frac{\mathrm{X}_2}{\mathrm{Y}_2}=\cdots=\frac{\mathrm{X}_n}{\mathrm{Y}_n}.
\]

Les $\mathrm{Y}$ seront des fonctions de $x_1,x_2,\ldots,x_n$ satisfaisant aux conditions suivantes.

Pour toutes les valeurs réelles des $x$ et pour toutes les valeurs des $x$ dont la partie imaginaire est comprise entre $-\beta$ et $+\beta$, les fonctions $\mathrm{Y}$ sont holomorphes et leur module est plus petit que $\mathrm{M}$.

Si donc on a à la fois :
\[
|\text{Partie imaginaire de }x_1|<\beta,
\quad |\text{Partie imaginaire de }x_2|<\beta,
\quad \ldots,
\quad |\text{Partie imaginaire de }x_n|<\beta,
\]
on aura ainsi à la fois
\[
|\mathrm{Y}_1|<\mathrm{M},
\quad |\mathrm{Y}_2|<\mathrm{M},
\quad \ldots,
\quad |\mathrm{Y}_n|<\mathrm{M}
\]

Soient alors
\[
x_1^0,x_2^0,\ldots,x_n^0
\]
un système de valeurs réelles de
\[
x_1,x_2,\ldots,x_n.
\]
\Folio{183}%
Toutes les fois que
\[
|x_1-x_1^0|<\beta,
\quad |x_2-x_2^0|<\beta,
\quad \ldots,
\quad |x_n-x_n^0|<\beta,
\]
les fonctions $\mathrm{Y}$ seront holomorphes, et leur module sera plus petit que $\mathrm{M}$.

Si donc nous développons $\mathrm{Y}$ selon les puissances croissantes de
\[
x_1-x_1^0,\quad x_2-x_2^0,\quad \ldots,
\quad x_n-x_n^0,
\]
les coefficients seront plus petits que eeux\Sic{h183a} de
\[
\frac{\mathrm{M}\beta}{\beta-x_1-x_2-\cdots-x_n+x_1^0+x_2^0+\cdots+x_n^0}=\mathrm{Z}.
\]

Nous écrirons, en employant les notations du Chapitre XI,
\[
\mathrm{Y}\ll \mathrm{Z},
\]
les $\mathrm{Y}$ et $\mathrm{Z}$ étant supposés développés suivant les puissances des $x_i-x_i^0$.

Soit $s_0$ la valeur réelle de $s$ qui correspond aux valeurs $x_i^0$ des $x_i$. En partant des équations (2), on pourra développer les $x$ suivant les puissances de $s-s_0$,
\[
x_1=\varphi_1(s),\qquad x_2=\varphi_2(s),\qquad \ldots,\qquad x_n=\varphi_n(s).
\]

Si l’on suppose maintenant un autre point mobile dont les coordonnées $x$ satisfont aux équations
\begin{equation}
\frac{dx_1}{ds}=\frac{dx_2}{ds}=\cdots=\frac{dx_n}{ds}=\mathrm{Z},
\tag{2 \textit{bis}}
\end{equation}
on pourra aussi développer les coordonnées de ce nouveau point mobile suivant les puissances de $s-s_0$,
\[
x_1=\psi_1(s),\qquad x_2=\psi_2(s),\qquad \ldots,
\qquad x_n=\psi_n(s).
\]

Les coefficients des séries $\psi$ seront tous positifs et respectivement plus grands que les coefficients correspondants des séries $\varphi$.

Cherchons les valeurs des $\psi$, c’est-à-dire intégrons les équations (2 \textit{bis}). Il viendra d’abord
\[
x_1-x_1^0=x_2-x_2^0=\cdots=x_n-x_n^0.
\]

Appelons $u$ la valeur commune de ces quantités. Les équations (2 \textit{bis})
se réduiront à
\[
\frac{du}{ds}=\frac{\mathrm{M}}{1-\frac{nu}{\beta}},
\]
d’où
\[
u-\frac{n u^2}{2\beta}=\mathrm{M}(s-s_0)
\]
\Folio{184}%
et enfin
\[
nu=\beta-\sqrt{\beta^2-2\beta n\mathrm{M}(s-s_0)}.
\]

Le radical s’annule pour
\[
s-s_0=\frac{\beta}{2\mathrm{M}n}.
\]

Donc les séries $\psi$ sont convergentes toutes les fois que
\[
|s-s_0|<\frac{\beta}{2\mathrm{M}n}.
\]

Il en est donc de même des séries $\varphi$.

Ainsi les fonctions $\varphi(s)$ sont holomorphes à l’intérieur d’un cercle de rayon $\dfrac{\beta}{2\mathrm{M}n}$ ayant son centre en un point quelconque $s_0$ de l’axe X des quantités réelles.

Si nous menons de part et d’autre de X deux parallèles à une distance de X égale à $\dfrac{\beta}{2\mathrm{M}n}$, ces deux parallèles, dont l’équation sera
\[
\operatorname{Partie\ imaginaire\ de}\ s=\pm\frac{\beta}{2\mathrm{M}n},
\]
limiteront une bande B du plan à l’intérieur de laquelle les fonctions $\varphi$ seront holomorphes.

Nous allons chercher la représentation conforme (\emph{ähnliche Abbildung}) de cette bande sur un cercle. Soit
\[
\nu=\frac{e^{\alpha s}-1}{e^{\alpha s}+1},\qquad \text{avec}\qquad s=s_1+is_2.
\]
Cherchons la condition pour que
\[
\operatorname{mod}\nu<1,
\]
Il vient
\[
\nu=\frac{e^{\alpha s_1}(\cos \alpha s_2+i\sin \alpha s_2)-1}{e^{\alpha s_1}(\cos \alpha s_2+i\sin \alpha s_2)+1},
\]
\[
\operatorname{mod}^2\nu=\frac{(e^{\alpha s_1}\cos\alpha s_2-1)^2+e^{2\alpha s_1}\sin^2\alpha s_2}{(e^{\alpha s_1}\cos\alpha s_2+1)^2+e^{2\alpha s_1}\sin^2\alpha s_2},
\]
ou
\[
\operatorname{mod}^2\nu=\frac{e^{2\alpha s_1}+1-2e^{\alpha s_1}\cos\alpha s_2}{e^{2\alpha s_1}+1+2e^{\alpha s_1}\cos\alpha s_2}.
\]

Pour que cette quantité soit plus petite que 1, il faut et il suffit que $\cos\alpha s_2$ soit positif, ou que
\[
|\alpha s_2|<\frac{\pi}{2}.
\]

\Folio{185}%
En d’autres termes, le point $s$ devra être à l’intérieur d’une bande comprise entre les deux droites
\[
s_2=\pm\frac{\pi}{2\alpha}.
\]

Si nous prenons
\[
\alpha=\frac{n\mathrm{M}\pi}{\beta},
\]
cette bande sera la bande B, et la relation entre $\nu$ et $s$ définira la représentation conforme de B sur le cercle de centre 0 et de rayon 1.

Si nous considérons maintenant $x_1,x_2,\ldots,x_n$ comme fonctions non plus de $s$, mais de $\nu$, ce seront alors des fonctions holomorphes à l’intérieur de ce cercle; ces quantités pourront donc être développées en séries ordonnées, suivant les puissances croissantes de $\nu$, et convergentes toutes les fois que le module de $\nu$ est plus petit que 1.

Les coefficients de ces séries peuvent se calculer par récurrence.

Il n’existe, en effet, qu’un système de séries développées suivant les puissances croissantes de
\[
\frac{e^{\alpha s}-1}{e^{\alpha s}+1},
\]
et qui satisfassent formellement aux équations (2).

Ces séries sont convergentes pour toutes les valeurs réelles de $s$; car, quand $s$ est réel, le module de $\nu$ est plus petit que 1.

Je vais maintenant montrer que l’on peut toujours choisir une variable $s$ satisfaisant aux conditions précédentes. Il suffit pour cela de prendre
\[
\frac{ds}{dt}=\frac{\mathrm{X}_i}{\mathrm{Y}_i}=1+\mathrm{X}_1^2+\mathrm{X}_2^2+\cdots+\mathrm{X}_n^2.
\]

Je dis, en premier lieu, que
\[
\mathrm{Y}_i=\frac{\mathrm{X}_i}{1+\Sigma \mathrm{X}^2}
\]
sera holomorphe pour toutes les valeurs réelles des $x$. En effet, cette fonction ne pourrait cesser d’être holomorphe que si l’on avait
\[
1+\Sigma \mathrm{X}^2=0,
\]
ce qui n’est pas possible quand les $x$ sont réels.

En second lieu, si les $\mathrm{X}$ sont réels, $\mathrm{Y}_i$ sera toujours plus petit que $\frac12$ en valeur absolue.

Soient $x_1^0,x_2^0,\ldots,x_n^0$ un système de valeurs réelles des $x$; et soit $\Delta$ un
\Folio{186}%
domaine formé de tous les systèmes de valeurs des $x$, tels que
\[
|x_1-x_1^0|<\rho,
\quad |x_2-x_2^0|<\rho,
\quad \ldots,
\quad |x_n-x_n^0|<\rho.
\]

La quantité $\rho$ pourra s’appeler le \emph{rayon}, et le système de valeurs $x_1^0,x_2^0,\ldots,x_n^0$ pourra s’appeler le \emph{centre du domaine} $\Delta$.

On pourra toujours prendre le rayon de $\Delta$ assez petit pour qu’à l’intérieur de ce domaine les $\mathrm{Y}$ restent holomorphes et plus petites que 1 en valeur absolue; mais nous choisirons pour $\rho$ la plus grande valeur qui satisfasse à cette condition.

Je dis maintenant que $\rho$ restera toujours supérieur à une quantité constante $\rho_0$, quel que soit le centre du domaine $\Delta$. En effet, lorsque ce centre se déplacera d’une manière continue, $\rho$ variera aussi d’une manière continue; $\rho$ ne pourra jamais s’annuler pour un système de valeurs finies de $x_1^0,x_2^0,\ldots,x_n^0$, sans quoi les fonctions $\mathrm{Y}$ cesseraient d’être holomorphes en ce point.

Il reste à faire voir que, quand le centre du domaine $\Delta$ s’éloignera indéfiniment, $\rho$ ne tendra pas vers 0.

Supposons, par exemple, que $x_1^0$ croisse indéfiniment pendant que les autres quantités $x_i^0$ pourront croître aussi indéfiniment ou rester finies.

Changeons de variables en posant
\[
x_1=\frac1{y_1},\qquad x_2=\frac{y_2}{y_1},\qquad \ldots,
\qquad x_n=\frac{y_n}{y_1},
\]
\[
x_1^0=\frac1{y_1^0},\qquad x_2^0=\frac{y_2^0}{y_1^0},\qquad \ldots.
\]

Nous pouvons supposer qu’en même temps que $x_1^0$ croît indéfiniment les quantités $y_2^0,\ldots,y_n^0$ tendent vers des limites finies; en effet, si cela n’était pas on n’aurait qu’à faire entre les $x$ un changement linéaire de variables.

Nous pouvons toujours supposer : 1\textsuperscript{o} que les polynomes $\mathrm{X}_1,\mathrm{X}_2,\ldots,\mathrm{X}_n$ sont tous d’un même degré $m$; 2\textsuperscript{o} que les termes de degré $m$ de ces $n$ polynomes ne peuvent s’annuler à la fois sans que toutes les variables $x_1,x_2,\ldots,x_n$ s’annulent aussi. Si, en effet, il n’en était pas ainsi, on ferait un changement linéaire de variables (je veux parler ici d’une substitution linéaire fractionnaire).

Toutes ces hypothèses étant faites, nous poserons
\[
\mathrm{X}_i=\frac{1}{y_1^m}\mathrm{X}_i',
\]
\Folio{187}%
et il viendra
\[
\mathrm{Y}_i=\frac{y_1^m \mathrm{X}_i'}{y_1^{2m}+\mathrm{X}_1'^2+\mathrm{X}_2'^2+\cdots+\mathrm{X}_n'^2}.
\]

Cette fonction ne pourrait cesser d’être holomorphe par rapport aux $y$ (si les $y$ sont réels) que si l’on a à la fois
\[
y_1=\mathrm{X}_1'=\mathrm{X}_2'=\cdots=\mathrm{X}_n'=0.
\]
Or cela est impossible, d’après les hypothèses faites plus haut.

Donc, si
\[
y_1^0=0,
\quad y_2^0,\ldots,y_n^0
\]
sont un système de valeurs réelles des $y$, on pourra trouver une quantité $\rho'$, telle que les fonctions $\mathrm{Y}$ soient holomorphes et de module plus petit que 1, toutes les fois que
\[
|y_1|<\rho',\quad |y_2-y_2^0|<\rho',\quad \ldots,
\quad |y_n-y_n^0|<\rho'.
\]

Cela suffit pour montrer que $\rho$ ne tend pas vers 0.

Il en résulte qu’il existe une quantité $\rho_0$ qui est toujours plus petite que $\rho$ et qui est telle, par conséquent, que les $\mathrm{Y}$ soient holomorphes et de module inférieur à 1, toutes les fois que les parties imaginaires de tous les $x$ seront plus petites que $\rho_0$ en valeur absolue. \begin{flushright}C. Q. F. D.\end{flushright}

Ainsi, la variable $s$ étant définie comme nous l’avons fait plus haut, les $x$ peuvent se développer suivant les puissances de
\[
\frac{e^{\alpha s}-1}{e^{\alpha s}+1},
\]
et le développement est valable pour toutes les valeurs réelles de $s$ ou de $t$.

Nous avons vu, toutefois, qu’il y aurait une difficulté si les termes de degré le plus élevé des polynomes $\mathrm{X}$ pouvaient s’annuler à la fois; il suffirait alors, comme nous l’avons dit, de faire un changement de variables. Mais il est plus simple d’opérer de la façon suivante : nous pouvons toujours trouver un polynome $\mathrm{Z}$ de degré $m$, tel que les termes de degré $m$ des $n+1$ polynomes $\mathrm{X}_1,\mathrm{X}_2,\ldots,\mathrm{X}_n$ et $\mathrm{Z}$ ne puissent s’annuler à la fois sans que tous les $x$ s’annulent. On poserait alors
\[
\mathrm{Y}_i=\frac{\mathrm{X}_i}{1+\mathrm{X}_1^2+\mathrm{X}_2^2+\cdots+\mathrm{X}_n^2+\mathrm{Z}^2},
\]
et l’on démontrerait, comme précédemment, que les $\mathrm{Y}$ restent holomorphes et
\Folio{188}%
de module plus petit que 1, toutes les fois que les parties imaginaires des $x$ sont inférieures en valeur absolue à une quantité donnée $\rho_0$.

Les séries que nous venons de définir, et qui sont ordonnées suivant les puissances de
\[
\frac{e^{\alpha s}-1}{e^{\alpha s}+1},
\]
représenteront toutes une trajectoire; il convient, toutefois, d’observer que si cette trajectoire va passer par un point singulier, elle devra être regardée comme coupée en ce point singulier qu’on considérera comme un point d’arrêt. En effet, le point mobile ne peut (d’après la forme même des équations) atteindre un point singulier que pour des valeurs infinies de $s$ et de $t$.

Parmi les équations auxquelles on pourrait être tenté d’appliquer la méthode précédente, on peut citer les équations du problème des trois corps, auxquelles elle est effectivement applicable.

Les développements ordonnés suivant les puissances croissantes de
\[
\frac{e^{\alpha s}-1}{e^{\alpha s}+1}
\]
seront alors valables pour toutes les valeurs du temps.

Il y aurait exception seulement si les données initiales étaient telles que deux des trois corps vinssent à se choquer au bout d’un temps fini; il arriverait alors en effet que $s$ deviendrait infini à l’époque du choc. Les formules ne seraient donc valables que jusqu’à l’époque du choc; mais il est évident que, pour des époques postérieures au choc, le problème est illusoire.

Soit maintenant $t$ le temps [il s’agit ici du temps véritable et non du temps auxiliaire que j’avais introduit un peu arbitrairement dans les équations (1)]. Si l’on était sûr à l’avance que la distance de deux quelconques des trois corps restera toujours supérieure à une limite donnée (elle peut d’ailleurs croître indéfiniment), on pourrait affirmer que les coordonnées des trois corps peuvent être développées suivant les puissances de
\[
\frac{e^{\alpha t}-1}{e^{\alpha t}+1}
\]
en séries toujours convergentes.

Je ne crois pas toutefois qu’on puisse tirer grand’parti des applications de cette méthode à la Mécanique céleste. Je n’ai voulu, je le répète, que donner un exemple, et non exposer une méthode qu’il convient d’appliquer dans tous
\Folio{189}%
les cas. On peut choisir la variable $s$ d’une infinité de manières; le choix que j’ai fait était tout à fait arbitraire, et rien n’empêche de multiplier à l’infini les méthodes analogues à celle que je viens d’exposer.

\ornament

\par\Needspace{11\baselineskip}
\Unit{xviii}

\ChapHead{CHAPITRE XVIII.}{DISTRIBUTION DES POINTS SINGULIERS.}

Ce Chapitre sera tout entier une application d’un théorème de M. Kronecker. Ce théorème est l’objet de deux Mémoires intitulés : \emph{Ueber Systeme von Functionen mehrerer Variabeln}, et ont été insérés dans les \emph{Monatsberichte} de l’Académie de Berlin (mars 1869, août 1869).

Soit
\[
\mathrm{F}(x,y,z)=0
\]
une surface quelconque que je supposerai fermée.

Soit $d\omega$ un élément quelconque de cette surface. Soient
\[
\mathrm{S}=+\sqrt{\mathrm{X}^2+\mathrm{Y}^2+\mathrm{Z}^2},
\qquad
\Sigma=+\sqrt{\frac{d\mathrm{F}^2}{dx^2}+\frac{d\mathrm{F}^2}{dy^2}+\frac{d\mathrm{F}^2}{dz^2}},
\]
\[
\mathrm{R}=\frac1{\Sigma}
\begin{vmatrix}
0 & \dfrac{d\mathrm{F}}{dx} & \dfrac{d\mathrm{F}}{dy} & \dfrac{d\mathrm{F}}{dz}\\\noalign{\vskip 5pt}
\mathrm{X} & \dfrac{d\mathrm{X}}{dx} & \dfrac{d\mathrm{X}}{dy} & \dfrac{d\mathrm{X}}{dz}\\\noalign{\vskip 5pt}
\mathrm{Y} & \dfrac{d\mathrm{Y}}{dx} & \dfrac{d\mathrm{Y}}{dy} & \dfrac{d\mathrm{Y}}{dz}\\\noalign{\vskip 5pt}
\mathrm{Z} & \dfrac{d\mathrm{Z}}{dx} & \dfrac{d\mathrm{Z}}{dy} & \dfrac{d\mathrm{Z}}{dz}
\end{vmatrix}.
\]

L’intégrale
\[
-\frac1{4\pi}\int\frac{\mathrm{R}\,d\omega}{\mathrm{S}^3},
\]
étendue à tous les éléments de la surface considérée ou d’une nappe fermée quelconque de cette surface, s’appellera l’\emph{indice} de cette surface ou de cette nappe.

Soit, par exemple,
\[
\mathrm{X}=x,\qquad \mathrm{Y}=y,\qquad \mathrm{Z}=z,
\]
\[
\mathrm{F}=x^2+y^2+z^2-a^2.
\]
\Folio{190}%
Notre surface est alors une sphère qui enveloppe l’origine, laquelle est un nœud.

Il vient
\[
\mathrm{S}=\sqrt{x^2+y^2+z^2}=a,
\qquad
\Sigma=\sqrt{4x^2+4y^2+4z^2}=2a,
\]
\[
\mathrm{R}=\frac1{2a}
\begin{vmatrix}
0&2x&2y&2z\\
x&1&0&0\\
y&0&1&0\\
z&0&0&1
\end{vmatrix}
=-\frac{x^2+y^2+z^2}{a}=-a.
\]

L’indice est alors égal à
\[
-\frac1{4\pi}\int\frac{-a\,d\omega}{a^3}
=\frac1{4\pi a^2}\int d\omega.
\]

Mais $\int d\omega$ est la surface de notre sphère, $\mathrm{F}=0$, c’est-à-dire $4\pi a^2$. L’indice est donc égal à 1.

Si $\mathrm{X}=x$, $\mathrm{Y}=y$, $\mathrm{Z}=-z$, l’origine est un col et l’indice est égal à $-1$.

Si $\mathrm{X}=x$, $\mathrm{Y}=-y$, $\mathrm{Z}=-z$, l’origine est encore un col, mais l’indice est égal à $+1$.

Si $\mathrm{X}=-x$, $\mathrm{Y}=-y$, $\mathrm{Z}=-z$, l’origine est un nœud et l’indice est égal à $-1$.

Voici maintenant le théorème général qu’on peut déduire aisément de celui de M. Kronecker.

Nous distinguerons deux sortes de points singuliers : les points singuliers positifs, pour lesquels le déterminant
\begin{equation}
\begin{vmatrix}
\dfrac{d\mathrm{X}}{dx}&\dfrac{d\mathrm{X}}{dy}&\dfrac{d\mathrm{X}}{dz}\\\noalign{\vskip 5pt}
\dfrac{d\mathrm{Y}}{dx}&\dfrac{d\mathrm{Y}}{dy}&\dfrac{d\mathrm{Y}}{dz}\\\noalign{\vskip 5pt}
\dfrac{d\mathrm{Z}}{dx}&\dfrac{d\mathrm{Z}}{dy}&\dfrac{d\mathrm{Z}}{dz}
\end{vmatrix}
\tag{1}
\end{equation}
est positif, et les points singuliers négatifs pour lesquels ce déterminant est négatif.

Il est aisé de voir qu’il y a des nœuds, des foyers, des cols et des cols-foyers positifs, et d’autre part des nœuds, des foyers, des cols et des cols-foyers négatifs.

C’est le contraire de ce qui arriverait dans le cas des équations du premier ordre
\[
\frac{dx}{dt}=\mathrm{X},
\qquad
\frac{dy}{dt}=\mathrm{Y}.
\]
\Folio{191}%
Dans ce cas, en effet, tous les nœuds et tous les foyers sont positifs et tous les cols sont négatifs.

D’après le théorème de M. Kronecker, l’indice d’une surface fermée quelconque est égal au nombre des points singuliers positifs situés à l’intérieur de cette surface, diminué du nombre des points singuliers négatifs.

Supposons maintenant que la surface considérée soit une \emph{surface sans contact}, c’est-à-dire qu’on n’ait en aucun point réel de cette surface
\[
\frac{d\mathrm{F}}{dx}\mathrm{X}+\frac{d\mathrm{F}}{dy}\mathrm{Y}+\frac{d\mathrm{F}}{dz}\mathrm{Z}=0.
\]

Je distinguerai d’abord, parmi les surfaces sans contact, deux espèces différentes : l’espèce positive, pour laquelle
\[
\frac{d\mathrm{F}}{dt}=\frac{d\mathrm{F}}{dx}\mathrm{X}+\frac{d\mathrm{F}}{dy}\mathrm{Y}+\frac{d\mathrm{F}}{dz}\mathrm{Z}>0,
\]
et l’espèce négative, pour laquelle
\[
\frac{d\mathrm{F}}{dt}=\frac{d\mathrm{F}}{dx}\mathrm{X}+\frac{d\mathrm{F}}{dy}\mathrm{Y}+\frac{d\mathrm{F}}{dz}\mathrm{Z}<0.
\]

Pour distinguer ces espèces, il convient de choisir $\mathrm{F}$ de telle sorte que $\mathrm{F}$ soit plus grand à l’extérieur de la surface fermée qu’à l’intérieur de cette même surface.

Cela posé, je vais montrer que l’indice d’une surface sans contact ne dépend que de son espèce et de son genre (au point de vue de l’\emph{Analysis Situs}, cf. III\textsuperscript{e} Partie, Chap. XII).

Je vais faire voir que l’indice d’une surface d’espèce positive ne change pas quand on remplace $\mathrm{X},\mathrm{Y}$ et $\mathrm{Z}$ par $\dfrac{d\mathrm{F}}{dx},\dfrac{d\mathrm{F}}{dy}$ et $\dfrac{d\mathrm{F}}{dz}$, et que celui d’une surface d’espèce négative ne change pas quand on remplace $\mathrm{X},\mathrm{Y}$ et $\mathrm{Z}$ par $-\dfrac{d\mathrm{F}}{dx},-\dfrac{d\mathrm{F}}{dy},-\dfrac{d\mathrm{F}}{dz}$.

Représentons, en effet, la vitesse du point mobile par une flèche dont les projections sur les trois axes seront $\mathrm{X},\mathrm{Y}$ et $\mathrm{Z}$. Par chacun des points de notre surface passera donc une flèche; toutes ces flèches seront dirigées vers l’extérieur, si la surface est positive, et toutes vers l’intérieur si la surface est négative.

Nous allons maintenant faire varier d’une manière continue $\mathrm{X},\mathrm{Y},\mathrm{Z}$ et $\mathrm{F}$, de façon à déformer la surface et à faire varier les flèches. L’indice ne changera
\Folio{192}%
pas, pourvu qu’à aucun moment de la déformation la vitesse d’aucun point de la surface ne devienne nulle.

C’est ce qui arrivera si la surface reste constamment sans contact, et si elle conserve son genre et son espèce.

Ainsi l’indice d’une surface sans contact ne dépend que du genre et de l’espèce, et en particulier on peut remplacer $\mathrm{X},\mathrm{Y}$ et $\mathrm{Z}$ par $\pm\dfrac{d\mathrm{F}}{dx}$, $\pm\dfrac{d\mathrm{F}}{dy}$, $\pm\dfrac{d\mathrm{F}}{dz}$ en prenant le signe $+$ ou le signe $-$, suivant que la surface est positive ou négative.

En particulier, considérons une sphère sans contact; nous avons vu par l’exemple traité plus haut,
\[
\mathrm{X}=x,\qquad \mathrm{Y}=y,\qquad \mathrm{Z}=z,
\qquad \mathrm{F}=x^2+y^2+z^2-a^2,
\]
qu’une pareille sphère a pour indice $+1$ si elle est positive; elle a d’ailleurs pour indice $-1$ si elle est négative, comme on le voit en faisant
\[
\mathrm{X}=-x,
\qquad \mathrm{Y}=-y,
\qquad \mathrm{Z}=-z,
\qquad \mathrm{F}=x^2+y^2+z^2-a^2.
\]

Ainsi une surface sans contact de genre 0 a pour indice $\pm1$, selon qu’elle est positive ou négative. Dans le cas des équations du premier ordre
\[
\frac{dx}{dt}=\mathrm{X},
\qquad \frac{dy}{dt}=\mathrm{Y},
\]
un cycle sans contact avait toujours pour indice $+1$, qu’il fût positif ou négatif.

Il résulte de là les conséquences suivantes :

A l’intérieur d’une surface sans contact de genre 0 et positive, le nombre des points singuliers positifs est supérieur d’une unité à celui des points singuliers négatifs; il lui est inférieur d’une unité si la surface est négative.

A l’intérieur d’une surface sans contact de genre 0, il y a toujours au moins un point singulier.

Ce sont des considérations analogues qui, dans le cas du premier ordre, nous avaient conduits à une relation entre le nombre des cols, des foyers et des nœuds. Nous n’avons ici rien à attendre de semblable. C’était en effet une relation entre le nombre des points singuliers positifs (à savoir les nœuds et les foyers) et le nombre des points singuliers négatifs (à savoir les cols). Mais, dans le cas qui nous occupe maintenant, un nœud, un col, un foyer ou un col-foyer
\Folio{193}%
peut aussi bien être positif que négatif. C’est ce qui empêche la relation dont je viens de parler de se généraliser.

Soit maintenant une surface sans contact de genre 0 et positive; et une seconde surface sans contact de genre 0 et négative, intérieure à la première. Soit E l’espace compris entre les deux surfaces. La différence des indices est égale à 2. Donc le nombre des points singuliers positifs situés dans l’espace E est supérieur de deux unités à celui des points singuliers négatifs. (Il lui serait inférieur de deux unités si la surface positive était intérieure à la surface négative.)

Donc, entre deux surfaces sans contact de genre 0 et d’espèce différente, il y a toujours au moins deux points singuliers.

Cherchons maintenant l’indice d’une surface sans contact de genre 1. Soit
\[
\mathrm{F}=(x^2+y^2+z^2+a^2)^2-4a^2(x^2+y^2)=c^4
\]
l’équation générale d’une famille de surfaces, $c^4$ étant un paramètre arbitraire (surfaces engendrées par la révolution d’un système d’ovales de Cassini).

Les surfaces $\mathrm{F}=c^4$ sont de genre 0 si $c>a$, et de genre 1 si $c<a$. Si $c=a$ la surface $\mathrm{F}=a^4$ admet un point conique.

Les équations différentielles des trajectoires orthogonales de ces surfaces seront
\[
\frac{dx}{dt}=\frac{d\mathrm{F}}{dx},
\qquad
\frac{dy}{dt}=\frac{d\mathrm{F}}{dy},
\qquad
\frac{dz}{dt}=\frac{d\mathrm{F}}{dz}.
\]

Pour ces trajectoires, il n’y a qu’un point singulier qui est l’origine, et ce point singulier est positif, comme il est aisé de s’en assurer.

De plus, pour ces mêmes trajectoires, les surfaces $\mathrm{F}=c^4$ seront des surfaces sans contact positives.

Soient donc deux surfaces $\mathrm{F}=b^4$, $\mathrm{F}=d^4$, $(b^4<a^4<d^4)$ : la première sera de genre 1, la seconde de genre 0; l’indice de la seconde est $+1$; soit $\mathrm{I}$ l’indice de la première. La différence des indices devra être égale au nombre des points singuliers positifs compris entre les deux surfaces, moins le nombre des points singuliers négatifs. Or il y a entre les deux surfaces un point singulier positif et pas de point singulier négatif. On a donc
\[
1-\mathrm{I}=+1,
\]
d’où
\[
\mathrm{I}=0.
\]

Ainsi l’indice d’une surface sans contact de genre 1 et positive est nul, et il en serait de même de l’indice d’une surface sans contact de genre 1 et négative.

\Folio{194}%
En raisonnant de la même manière, on verrait que l’indice d’une surface sans contact de genre $p$ est $-(p-1)$ si elle est positive, et $+(p-1)$ si elle est négative.

La conséquence immédiate de ce résultat est qu’à l’intérieur d’une surface sans contact quelconque, il y a toujours des points singuliers, à moins que cette surface ne soit de genre 1, auquel cas on ne sait rien.

Soient deux surfaces sans contact, l’une extérieure à l’autre; et soit E l’espace compris entre ces deux surfaces.

Si ces surfaces sont toutes deux positives ou toutes deux négatives, l’espace E contiendra toujours des points singuliers, à moins que les deux surfaces ne soient de même genre.

Si ces deux surfaces sont l’une positive et l’autre négative, l’espace E contiendra toujours des points singuliers, à moins que les deux surfaces ne soient l’une de genre 0 et l’autre de genre 2 ou toutes deux de genre 1.

Il est aisé d’étendre les résultats qui précèdent au cas général des équations
\[
\frac{dx_1}{\mathrm{X}_1}=\frac{dx_2}{\mathrm{X}_2}=\cdots=\frac{dx_n}{\mathrm{X}_n}=dt.
\]

Soit, en effet,
\[
\mathrm{F}(x_1,x_2,\ldots,x_n)=0
\]
l’équation d’une multiplicité $(n-1)$\textsuperscript{ième} (\emph{Mannigfaltigkeit}) qui jouera dans l’espace à $n$ dimensions le même rôle qu’une surface dans l’espace ordinaire.

Soit $d\omega$ un élément quelconque de cette multiplicité. Soient
\[
\mathrm{S}=+\sqrt{\mathrm{X}_1^2+\mathrm{X}_2^2+\cdots+\mathrm{X}_n^2},
\]
\[
\Sigma=+\sqrt{\left(\frac{d\mathrm{F}}{dx_1}\right)^2+\left(\frac{d\mathrm{F}}{dx_2}\right)^2+\cdots+\left(\frac{d\mathrm{F}}{dx_n}\right)^2}.
\]

Soit $\Delta$ un déterminant où le premier élément de la première colonne est 0; où le $(i+1)$\textsuperscript{ième} élément de la première colonne est $\mathrm{X}_i$; où le $(i+1)$\textsuperscript{ième} élément de la première ligne est $\dfrac{d\mathrm{F}}{dx_i}$; ou\Sic{h194a} enfin le $(k+1)$\textsuperscript{ième} élément de la $(i+1)$\textsuperscript{ième} colonne est $\dfrac{d\mathrm{X}_k}{dx_i}$.

Soit $\varpi$ l’intégrale
\[
\int d\omega,
\]
étendue à tous les éléments de la multiplicité
\[
x_1^2+x_2^2+\cdots+x_n^2=1.
\]

\Folio{195}%
L’intégrale
\[
-\frac1{\varpi}\int\frac{\Delta\,d\omega}{\Sigma \mathrm{S}^n},
\]
étendue à tous les éléments de la multiplicité $\mathrm{F}=0$, sera l’\emph{indice} de cette multiplicité.

La distinction des points singuliers positifs et négatifs se fera comme dans le cas particulier déjà étudié, et l’on verra que l’indice d’une multiplicité est égal au nombre des points singuliers positifs situés à l’intérieur de cette multiplicité, diminué du nombre des points singuliers négatifs.

Mais il y a lieu ici de faire une remarque importante. Pour classer les points singuliers, on forme l’équation en $\mathrm{S}$,
\[
\begin{vmatrix}
\dfrac{d\mathrm{X}_1}{dx_1}-\mathrm{S} & \dfrac{d\mathrm{X}_1}{dx_2} & \cdots & \dfrac{d\mathrm{X}_1}{dx_n}\\\noalign{\vskip 5pt}
\dfrac{d\mathrm{X}_2}{dx_1} & \dfrac{d\mathrm{X}_2}{dx_2}-\mathrm{S} & \cdots & \dfrac{d\mathrm{X}_2}{dx_n}\\\noalign{\vskip 5pt}
\cdots & \cdots & \cdots & \cdots\\\noalign{\vskip 5pt}
\dfrac{d\mathrm{X}_n}{dx_1} & \dfrac{d\mathrm{X}_n}{dx_2} & \cdots & \dfrac{d\mathrm{X}_n}{dx_n}-\mathrm{S}
\end{vmatrix}=0.
\]

Supposons que cette équation de degré $n$ ait $p$ racines réelles positives, $q$ racines réelles négatives; $2r$ racines imaginaires à partie réelle positive; $2s$ racines imaginaires à partie réelle négative. On a
\[
p+q+2r+2s=n.
\]

Les quatre nombres $p,q,r,s$ caractériseront le point singulier et feront connaître la forme des trajectoires dans le voisinage de ce point. Toutefois, les points $(p,q,r,s)$ et les points $(q,p,s,r)$ devront être regardés comme de même espèce, c’est-à-dire que la forme des trajectoires est la même dans les deux cas.

Ainsi, si nous faisons $n=3$, on voit que pour les équations
\[
\frac{dx}{dt}=x,
\qquad
\frac{dy}{dt}=y,
\qquad
\frac{dz}{dt}=z,
\]
l’origine, qui est un point singulier caractérisé par les quatre nombres $(3,0,0,0)$, est un nœud de même que pour les équations
\[
\frac{dx}{dt}=-x,
\qquad
\frac{dy}{dt}=-y,
\qquad
\frac{dz}{dt}=-z,
\]
où elle est caractérisée par les quatre nombres $(0,3,0,0)$.

\Folio{196}%
Maintenant un point singulier est positif si $q$ est pair, et négatif si $q$ est impair.

Il est aisé de voir que si $n$ est pair,
\[
p\equiv q\pmod 2,
\]
et que si $n$ est impair,
\[
p\equiv q+1\pmod 2.
\]

D’où il suit que, si $n$ est pair, les deux points singuliers $(p,q,r,s)$ et $(q,p,r,s)$\Sic{h196a} sont tous deux positifs ou tous deux négatifs. Si, au contraire, $n$ est impair, ces deux points singuliers sont de signe contraire.

Il résulte de là que, si $n$ est pair, deux points singuliers de même espèce sont toujours de même signe, et qu’il n’en est plus de même si $n$ est impair.

C’est ainsi que, pour $n=2$, les foyers et les nœuds sont toujours positifs et les cols toujours négatifs, et que, pour $n=3$, les nœuds (de même que les foyers, les cols et les cols-foyers) peuvent être positifs ou négatifs.

On définira, comme on l’a fait plus haut pour les surfaces, les multiplicités $(n-1)$\textsuperscript{ième} sans contact, qui pourront se répartir en deux espèces, l’espèce positive et l’espèce négative.

Une multiplicité $(n-1)$\textsuperscript{ième} sera caractérisée au point de vue de l’\emph{Analysis Situs} par ses $n-2$ ordres de connexions tels qu’ils sont définis par Riemann (\emph{Gesammelte Werke}; Leipzig, Teubner, 1876, p. 448), et par Brioschi (\emph{Annali di Matematica}, t. V).

L’indice d’une multiplicité sans contact ne dépendra que de ses ordres de connexion et de son espèce.

Considérons maintenant deux multiplicités sans contact, ayant mêmes ordres de connexion et étant l’une positive, l’autre négative; leurs indices seront égaux et de même signe si $n$ est pair, égaux et de signe contraire si $n$ est impair.

Une multiplicité sans contact, simplement connexe et positive, aura pour indice $+1$. Le nombre des points singuliers positifs situés à l’intérieur surpassera d’une unité le nombre des points singuliers négatifs.

Si $n$ est pair, les points singuliers de même espèce seront toujours de même signe, et nous aurons ainsi une relation entre le nombre des points singuliers des différentes espèces. Nous n’en aurons pas si $n$ est impair. C’est ainsi que nous avons obtenu une pareille relation pour $n=2$, et que nous n’en avons pas obtenu pour $n=3$.

Soient $\mathrm{M}$ et $\mathrm{M}'$ deux multiplicités sans contact ayant mêmes ordres de
\Folio{197}%
connexion, la première positive, la seconde négative, la première extérieure à la seconde. Soit E l’espace compris entre M et M$'$.

Lorsque $n$ sera impair, l’espace E contiendra toujours des points singuliers si l’indice de M n’est pas nul, et en particulier si M est simplement connexe. Nous ne pourrons, au contraire, rien affirmer si $n$ est pair.

\ornament

\par\Needspace{11\baselineskip}
\Unit{xix}

\ChapHead{CHAPITRE XIX.}{ÉTUDE DES COURBES FERMÉES.}

Parmi les trajectoires d’un point mobile, définies par les équations
\[
\frac{dx}{\mathrm{X}}=\frac{dy}{\mathrm{Y}}=\frac{dz}{\mathrm{Z}}=dt,
\]
il peut y en avoir qui soient des courbes fermées. Nous allons voir qu’on peut faire, au sujet des trajectoires qui s’approchent assez près d’une trajectoire fermée, une théorie tout à fait analogue à celle que nous avons faite au Chapitre XVI pour les trajectoires qui s’approchent assez près d’un point singulier; de sorte que ces courbes fermées jouent dans une certaine mesure le même rôle que les points singuliers.

Il faudrait d’abord savoir reconnaître s’il existe des trajectoires fermées; mais je ne puis, pour le moment, donner à ce sujet beaucoup de développements. Je me bornerai, en me réservant de revenir plus tard sur ce point, à donner ici un exemple simple.

Soit un tore sans contact à l’intérieur duquel il n’y ait aucun point singulier. Coupons-le par des plans méridiens, et supposons que ces plans n’aient non plus aucun contact avec les trajectoires à l’intérieur du tore.

Prenons un système particulier de coordonnées. Supposons d’abord qu’on ait choisi pour axe des $z$ l’axe du tore, et pour plan des $x,y$ son plan de symétrie, de telle sorte que son équation s’écrive
\[
\left(x^2+y^2+z^2+\mathrm{R}^2-r^2\right)^2=4\mathrm{R}^2(x^2+y^2).
\]
Posons ensuite
\[
z=\eta,
\qquad x=(\xi+\mathrm{R})\cos\omega,
\qquad y=(\xi+\mathrm{R})\sin\omega,
\]
\Folio{198}%
de telle sorte que l’équation du tore devienne
\[
\xi^2+\eta^2=r^2.
\]
Les plans méridiens $\omega=\mathrm{const.}$ étant sans contact, $\dfrac{d\omega}{dt}$ sera constamment de même signe, constamment positif, par exemple. Quant au tore, je supposerai, pour fixer les idées, que c’est une surface sans contact négative, de telle sorte que le point mobile, une fois entré à l’intérieur du tore, ne puisse plus en sortir. Par le point $\mathrm{M}_0$ intérieur au tore et ayant pour coordonnées
\[
\xi=\xi_0,
\qquad \eta=\eta_0,
\qquad \omega=0,
\]
je fais passer une trajectoire; au bout d’un certain temps $t$, le point mobile parti de sa position initiale $\mathrm{M}_0$ se trouvera en un point $\mathrm{M}_1$ intérieur au tore, et dont les coordonnées seront
\[
\xi=\xi_1,
\qquad \eta=\eta_1,
\qquad \omega=2\pi.
\]
Posons
\[
\Xi=\xi_1-\xi_0,
\qquad \mathrm{H}=\eta_1-\eta_0;
\]
$\Xi$ et $\mathrm{H}$ seront des fonctions holomorphes de $\xi_0$ et de $\eta_0$. Si l’on a
\[
\Xi=\mathrm{H}=0,
\]
la trajectoire qui passe par le point $\mathrm{M}_0$ sera fermée.

Dans le plan méridien $\omega=0$, appelons \emph{indice} d’une courbe quelconque,
\[
\mathrm{F}(\xi_0,\eta_0)=0,
\]
l’intégrale suivante
\[
-\frac1{2\pi}\int \frac{\mathrm{R}\,ds}{\mathrm{S}^2},
\]
étendue à tous les éléments $ds$ de cette courbe. Dans cette expression on pose, comme dans l’intégrale de M. Kronecker,
\[
\mathrm{S}=\sqrt{\Xi^2+\mathrm{H}^2},
\qquad
\Sigma=\sqrt{\frac{d\mathrm{F}^2}{d\xi_0^2}+\frac{d\mathrm{F}^2}{d\eta_0^2}},
\]
et
\[
\mathrm{R}=\frac1{\Sigma}
\begin{vmatrix}
0&\dfrac{d\mathrm{F}}{d\xi_0}&\dfrac{d\mathrm{F}}{d\eta_0}\\\noalign{\vskip 5pt}
\Xi&\dfrac{d\Xi}{d\xi_0}&\dfrac{d\Xi}{d\eta_0}\\\noalign{\vskip 5pt}
\mathrm{H}&\dfrac{d\mathrm{H}}{d\xi_0}&\dfrac{d\mathrm{H}}{d\eta_0}
\end{vmatrix}.
\]
Considérons, en particulier, la courbe
\[
\xi_0^2+\eta_0^2=r^2,
\]
\Folio{199}%
c’est-à-dire le cercle méridien du tore. Si l’on observe que l’on a constamment, le long de cette courbe,
\[
\xi_0\Xi+\eta_0\mathrm{H}<0,
\]
et, par conséquent,
\[
\Xi\frac{d\mathrm{F}}{d\xi_0}+\mathrm{H}\frac{d\mathrm{F}}{d\eta_0}>0\Sic{h199a},
\]
on verra sans peine que l’indice de notre cercle méridien est égal à $+1$.

Donc il y a à l’intérieur de ce cercle au moins un point $\xi_0,\eta_0$ pour lequel $\Xi$ et $\mathrm{H}$ s’annulent; donc il y a à l’intérieur du tore une trajectoire fermée.
\begin{flushright}C. Q. F. D.\end{flushright}

Je rappellerai en outre que, dans une Note insérée au Tome I du \emph{Bulletin astronomique}, et intitulée \emph{Sur certaines solutions particulières du problème des trois corps}, j’ai montré que les équations de la Mécanique céleste admettent certaines intégrales particulières qui peuvent, à un certain point de vue, être regardées comme représentant des trajectoires fermées.

Supposons donc que, d’une façon ou d’une autre, on ait démontré l’existence d’une trajectoire fermée. Appelons $s$ l’arc de cette trajectoire, compté à partir d’une certaine origine, et $l$ la longueur totale de la courbe. Nous ferons usage d’un système particulier de coordonnées.

Soient O l’origine des arcs, M un point quelconque de la trajectoire fermée. Soit $s$ l’arc OM. Au point M, je mène un plan normal à la trajectoire, dans ce plan, et par le point M deux axes rectangulaires. Soient $x$ et $y$ les coordonnées d’un point de ce plan normal, par rapport à ces deux axes.

Un point quelconque de l’espace sera alors déterminé par ces trois coordonnées $x,y$ et $s$. Ce système de coordonnées convient pour représenter un point très voisin de la trajectoire fermée.

Soit $\mathrm{P}_0$ un point du plan normal $s=0$ de coordonnées $x_0,y_0$ et $0$. Si $x_0$ et $y_0$ sont suffisamment petits, la trajectoire qui passe par le point $\mathrm{P}_0$ ira couper successivement tous les plans normaux, de telle façon que $s$ ira constamment en croissant. Elle finira par couper en un point $\mathrm{P}_1$ de coordonnées $x_1,y_1$ et $l$ le plan normal $s=l$, qui n’est d’ailleurs autre chose que le plan $s=0$ lui-même. Si $x_0$ et $y_0$ sont assez petits, $x_1$ et $y_1$ sont des fonctions holomorphes de $x_0$ et $y_0$ s’annulant avec ces variables.
Soient
\[
x_1=\alpha x_0+\beta y_0+\mathrm{R},
\qquad
y_1=\gamma x_0+\delta y_0+\mathrm{R}',
\]
\Folio{200}%
$\mathrm{R}$ et $\mathrm{R}'$ désignant un ensemble de termes de degré supérieur au premier en $x_0$ et $y_0$.

Posons
\[
s=\frac{lt}{2\pi},
\]
les équations différentielles pourront s’écrire
\[
\frac{dx}{dt}=\mathrm{X},
\qquad
\frac{dy}{dt}=\mathrm{Y}.
\]
Les fonctions $\mathrm{X}$ et $\mathrm{Y}$ seront des séries développées suivant les puissances croissantes de $x$ et $y$, et convergentes si $x$ et $y$ sont assez petits. Les coefficients de ces séries seront eux-mêmes des séries trigonométriques ordonnées suivant les sinus et les cosinus des multiples de $t$. Enfin $\mathrm{X}$ et $\mathrm{Y}$ s’annuleront avec $x$ et $y$. Soient
\[
hx+ky,
\qquad
h'x+k'y
\]
les termes du premier degré de $\mathrm{X}$ et de $\mathrm{Y}$. Les coefficients $h,k,h'$ et $k'$ seront, comme nous l’avons dit, des séries trigonométriques. Considérons les équations
\[
\frac{dx}{dt}=hx+ky,
\qquad
\frac{dy}{dt}=h'x+k'y.
\]
Leurs intégrales seront de la forme suivante :
\begin{equation}
\left\{
\begin{aligned}
x&=\mathrm{A}_1e^{\lambda_1t}\varphi_1(t)+\mathrm{A}_2e^{\lambda_2t}\varphi_2(t),\\
y&=\mathrm{A}_1e^{\lambda_1t}\psi_1(t)+\mathrm{A}_2e^{\lambda_2t}\psi_2(t).
\end{aligned}
\right.
\tag{1}
\end{equation}
Dans ces expressions $\mathrm{A}_1$ et $\mathrm{A}_2$ sont des constantes d’intégration\Sic{h200a} $\varphi_1,\varphi_2,\psi_1$ et $\psi_2$ seront des séries trigonométriques. Quant à $\lambda_1$ et $\lambda_2$, ce sont des constantes qui nous sont données par l’équation
\[
\begin{vmatrix}
\alpha-e^{2\lambda\pi}&\beta\\
\gamma&\delta-e^{2\lambda\pi}
\end{vmatrix}=0
\]
ou
\begin{equation}
\mathrm{S}^2-(\alpha+\delta)\mathrm{S}+(\alpha\delta-\beta\gamma)=0,
\qquad
\mathrm{S}=e^{2\lambda\pi}.
\tag{2}
\end{equation}

Étudions maintenant les divers cas qui peuvent se présenter.

\Stmt
\emph{Premier cas.} --- Il peut arriver que les deux racines de l’équation en $\mathrm{S}$ soient imaginaires conjuguées, et que leur module ne soit pas égal à 1.

On trouve alors
\[
\lambda_1=\lambda+i\lambda',
\qquad
\lambda_2=\lambda-i\lambda',
\qquad
\mathrm{A}_1=\mathrm{A}e^{i\theta},
\qquad
\mathrm{A}_2=\mathrm{A}e^{-i\theta},
\]
\[
\varphi_1=\varphi+i\varphi',
\qquad
\varphi_2=\varphi-i\varphi',
\qquad
\psi_1=\psi+i\psi',
\qquad
\psi_2=\psi-i\psi',
\]
\Folio{201}%
$\lambda,\lambda',\mathrm{A},\mathrm{A}'\Sic{h201a},\varphi,\varphi',\psi$ et $\psi'$ étant réels. De plus, $\lambda$ n’est pas nul. Nous supposerons, pour fixer les idées,
\[
\lambda>0.
\]
Les équations (1) deviennent
\begin{equation}
\left\{
\begin{aligned}
x&=\mathrm{A}e^{\lambda t}\left[\cos(\lambda't+\theta)\varphi(t)-\sin(\lambda't+\theta)\varphi'(t)\right],\\
y&=\mathrm{A}e^{\lambda t}\left[\cos(\lambda't+\theta)\psi(t)-\sin(\lambda't+\theta)\psi'(t)\right].
\end{aligned}
\right.
\tag{1 \textit{bis}}
\end{equation}
Posons
\[
\mathrm{F}(x,y,t)=\frac{(x\psi'-y\varphi')^2+(x\psi-y\varphi)^2}{(\varphi\psi'-\psi\varphi')^2}.
\]
Les surfaces
\[
\mathrm{F}(x,y,t)=\mathrm{C}
\]
seront (si $x,y$, et par conséquent $\mathrm{C}$, sont assez petits) des surfaces de genre 1 à l’intérieur desquelles la trajectoire fermée se trouvera contenue.

Si dans $\mathrm{F}$ on remplace $x$ et $y$ par leurs valeurs (1 \textit{bis}), il vient
\[
\mathrm{F}=\mathrm{A}^2e^{2\lambda t},
\]
d’où
\[
\frac{\partial \mathrm{F}}{\partial t}=2\lambda \mathrm{A}^2e^{2\lambda t}>0.
\]
Mais si l’on observe que les équations (1 \textit{bis}) sont les intégrales des équations différentielles
\[
\frac{dx}{dt}=hx+ky,
\qquad
\frac{dy}{dt}=h'x+k'y,
\]
on verra que l’on a
\[
\frac{\partial \mathrm{F}}{\partial t}=\frac{d\mathrm{F}}{dt}+\frac{d\mathrm{F}}{dx}(hx+ky)+\frac{d\mathrm{F}}{dy}(h'x+k'y).
\]
On a donc
\[
\frac{d\mathrm{F}}{dt}+\frac{d\mathrm{F}}{dx}(hx+ky)+\frac{d\mathrm{F}}{dy}(h'x+k'y)>0.
\]
Mais, si $x$ et $y$ sont assez petits, $hx+ky$ et $h'x+k'y$ différeront assez peu de $\mathrm{X}$ et $\mathrm{Y}$, de sorte qu’on aura
\[
\frac{d\mathrm{F}}{dt}+\mathrm{X}\frac{d\mathrm{F}}{dx}+\mathrm{Y}\frac{d\mathrm{F}}{dy}>0.
\]
Ainsi donc les surfaces $\mathrm{F}=\mathrm{C}$ sont des surfaces sans contact, si $\mathrm{C}$ est assez petit.

Si $\lambda>0$, ces surfaces sont positives, et le point mobile va constamment en s’éloignant de la trajectoire fermée. Si, au contraire, $\lambda<0$, nos surfaces sont négatives, et le point mobile se rapproche asymptotiquement de la trajectoire fermée.

\Folio{202}%
\emph{Second cas.} --- Il peut arriver ensuite que l’équation en $\mathrm{S}$ ait ses deux racines réelles positives, et toutes deux plus grandes que 1. Alors $\lambda_1$ et $\lambda_2$ sont réels et positifs.

Posons
\[
\xi=\frac{x\psi_2-y\varphi_2}{\varphi_1\psi_2-\varphi_2\psi_1},
\qquad
\eta=\frac{x\psi_1-y\varphi_1}{\varphi_1\psi_2-\varphi_2\psi_1},
\qquad
\mathrm{F}=\xi^2+\eta^2.
\]
On verrait, comme précédemment, que, si $\mathrm{C}$ est assez petit, les surfaces $\mathrm{F}=\mathrm{C}$ sont des surfaces de genre 1 contenant la trajectoire fermée, et que de plus on a
\[
\frac{d\mathrm{F}}{dt}+\mathrm{X}\frac{d\mathrm{F}}{dx}+\mathrm{Y}\frac{d\mathrm{F}}{dy}>0,
\]
ce qui montre que les surfaces $\mathrm{F}=\mathrm{C}$ sont sans contact et positives. Cela prouve que le point mobile, infiniment voisin de la trajectoire fermée pour $t=-\infty$, va constamment en s’en éloignant.

Si, au contraire, les deux racines de l’équation en $\mathrm{S}$ étaient réelles, positives et toutes deux plus petites que 1, la même analyse montrerait que les surfaces $\mathrm{F}=\mathrm{C}$ sont sans contact et négatives. Par conséquent, le point mobile se rapprocherait asymptotiquement de la trajectoire fermée.

\Stmt
\emph{Troisième cas.} --- Les deux racines de l’équation en $\mathrm{S}$ sont toutes deux réelles positives, mais l’une plus grande et l’autre plus petite que 1. Alors les deux $\lambda$ sont réels et de signe contraire.

Je dis que dans ce cas on peut, dans le plan normal $s=0$, faire passer deux courbes K et K$'$ qui rencontrent la trajectoire fermée aux points\Sic{h202a} $x=0,y=0,s=0$ et qui, de plus, jouissent des deux propriétés suivantes :

1\textsuperscript{o} On peut mettre leur équation sous la forme
\[
x=\varphi(u),
\qquad
y=\psi(u),
\]
$\varphi$ et $\psi$ étant des fonctions holomorphes d’une même variable $u$, s’annulant avec cette variable;

2\textsuperscript{o} Si le point $x_0,y_0$ est sur l’une des courbes K ou K$'$, il en sera de même du point $x_1,y_1$.

En effet, nous pouvons toujours, par un changement linéaire de variables, amener les relations qui lient $x_1,y_1$ à $x_0,y_0$ à la forme suivante :
\begin{equation}
\left\{
\begin{aligned}
y_1&=\mathrm{S}_1y_0+\Phi_1(x_0,y_0),\\
x_1&=\mathrm{S}_2x_0+\Phi_2(x_0,y_0),
\end{aligned}
\right.
\tag{3}
\end{equation}
\Folio{203}%
$\Phi_1$
et $\Phi_2$ étant des séries ordonnées suivant les puissances croissantes de $x_0$ et $y_0$, et commençant par des termes du second degré.

Soit
\[
y=\alpha_2x^2+\alpha_3x^3+\cdots+\alpha_nx^n+\cdots=\psi(x)
\]
l’équation de la courbe K. Nous devrons avoir identiquement
\[
\mathrm{S}_1\psi(x_0)+\Phi_1[x_0,\psi(x_0)]
=\psi\{\mathrm{S}_2x_0+\Phi_2[x_0,\psi(x_0)]\}.
\]
En identifiant les deux membres de cette égalité, on trouve une série de relations qui donneront successivement
\[
\alpha_2,
\quad \alpha_3,
\quad \ldots,
\quad \alpha_n,
\quad \ldots.
\]
Nous supposerons $\mathrm{S}_1>1>\mathrm{S}_2$. Nous pourrons toujours trouver deux quantités positives $\mathrm{M}$ et $\beta$ telles que l’on ait, en employant la notation du Chapitre XI,
\[
-\Phi_1(x_0,y_0)\ll\frac{\mathrm{M}\beta^2(x_0+y_0)^2}{1-\beta(x_0+y_0)},
\qquad
\Phi_2(x_0,y_0)\ll\frac{\mathrm{M}\beta^2(x_0+y_0)^2}{1-\beta(x_0+y_0)}.
\]
\leavevmode\hypertarget{poincare-curves-fr-3bis}{}Cela posé, considérons, à côté des équations (3), les équations auxiliaires
\begin{equation}
\left\{
\begin{aligned}
y_1&=\mathrm{S}_1y_0-\frac{\mathrm{M}\beta^2(x_0+y_0)^2}{1-\beta(x_0+y_0)},\\
x_1&=\mathrm{S}_2x_0\Slp{h203a}+\frac{\mathrm{M}\beta^2(x_0+y_0)^2}{1-\beta(x_0+y_0)}.
\end{aligned}
\right.
\tag{3 \textit{bis}}
\end{equation}
Si nous raisonnons sur ces équations (3 \textit{bis}) comme nous l’avons fait sur les équations (3), nous verrons qu’il existe une série
\[
y=\alpha'_2x^2+\alpha'_3x^3+\cdots+\alpha'_nx^n+\cdots=\psi'(x)
\]
qui satisfait à la condition
\[
\mathrm{S}_1\psi'(x_0)-\frac{\mathrm{M}\beta^2[x_0+\psi'(x_0)]^2}{1-\beta[x_0+\psi'(x_0)]}
=\psi'\left\{\mathrm{S}_2x_0+\frac{\mathrm{M}\beta^2[x_0+\psi'(x_0)]^2}{1-\beta[x_0+\psi'(x_0)]}\right\}.
\]
On a, d’ailleurs,
\[
\psi(x)\ll\psi'(x).
\]
Or la série $\psi'(x)$ est convergente; car on l’obtient en résolvant l’équation\footnote{\emph{Voir} aux Notes (J. D.).}
\[
\psi'=\frac{\mathrm{M}\beta^2}{\mathrm{S}_1-\mathrm{S}_2^2}(x+\psi')^2
+\frac{\mathrm{M}\beta^3}{\mathrm{S}_1-\mathrm{S}_2^3}(x+\psi')^3+\\[-0.2em]
\cdots+
\frac{\mathrm{M}\beta^n}{\mathrm{S}_1-\mathrm{S}_2^n}(x+\psi')^n+\cdots.
\]
La série $\psi$ est donc également convergente.
\begin{flushright}C. Q. F. D.\end{flushright}

On démontrerait de même l’existence de la courbe K$'$, qui aurait pour
équation
\[
x=\beta_2y^2+\beta_3y^3+\cdots+\beta_ny^n+\cdots.
\]
\Folio{204}%
L’existence des courbes K et K$'$ étant établie, on reconnaîtrait sans peine que les trajectoires se répartissent en trois espèces :

1\textsuperscript{o} Celles qui rencontrent la courbe K\Sic{h204a}; les points qui décrivent ces trajectoires, infiniment voisins de la trajectoire fermée pour $t=-\infty$, vont constamment en s’en éloignant;

2\textsuperscript{o} Celles qui rencontrent la courbe K$'$\Sic{h204a}, et qui vont en se rapprochant asymptotiquement de la trajectoire fermée;

3\textsuperscript{o} Enfin les autres trajectoires, qui restent à une distance finie de la trajectoire fermée.

Il resterait à examiner le cas où une ou deux des racines de l’équation en $\mathrm{S}$ seraient négatives; mais il ne peut pas arriver qu’une seule des racines soit négative, et si elles le sont toutes deux, on retombe sur les formules du premier cas en y faisant
\[
\lambda'=\frac12.
\]
Il est impossible de n’être pas frappé de l’analogie que présente l’analyse qui précède avec la théorie des points singuliers. Le premier cas (les deux $\lambda$ imaginaires) correspond au cas des foyers; le second cas (les deux $\lambda$ réels et de même signe) correspond au cas des nœuds, et le troisième (les deux $\lambda$ réels et de signe contraire) correspond au cas des cols. Il nous restera à examiner un cas exceptionnel, celui où les deux $\mathrm{S}$ sont imaginaires conjugués, et ont pour module 1. Ce cas correspond à celui que nous avons étudié en détail au Chapitre XI. Nous allons voir l’analogie se poursuivre pendant un certain temps, et nous trouverons des résultats tout à fait semblables à ceux de ce Chapitre. Mais, en approfondissant notre analyse, nous verrons surgir des différences essentielles, et nous rencontrerons des difficultés tout à fait nouvelles.

Mettons les équations différentielles sous la forme
\[
\frac{dx}{dt}=\mathrm{X}_1+\mathrm{X}_2+\cdots+\mathrm{X}_n+\cdots=\mathrm{X},
\]
\[
\frac{dy}{dt}=\mathrm{Y}_1+\mathrm{Y}_2+\cdots+\mathrm{Y}_n+\cdots=\mathrm{Y};
\]
$\mathrm{X}_i$ et $\mathrm{Y}_i$ seront des polynomes homogènes de degré $i$ en $x$ et en $y$, dont les coefficients seront des séries trigonométriques ordonnées suivant les sinus et cosinus des multiples de $t$.

Posons maintenant
\[
\mathrm{F}=\mathrm{F}_2+\mathrm{F}_3+\cdots+\mathrm{F}_i+\cdots+\mathrm{F}_n,
\]
\Folio{205}%
$\mathrm{F}$
sera un polynome entier en $x$ et en $y$, dont les coefficients seront des séries trigonométriques de $t$; et $\mathrm{F}_i$ représentera l’ensemble des termes de degré $i$ en $x$ et en $y$.

Le polynome $\mathrm{F}$ ne contient donc ni terme de degré 0, ni terme de degré 1. Nous allons chercher à déterminer $\mathrm{F}_2,\mathrm{F}_3,\ldots,\mathrm{F}_{p-1}$ de telle façon que, dans l’expression
\[
\Phi=\frac{d\mathrm{F}}{dx}\mathrm{X}+\frac{d\mathrm{F}}{dy}\mathrm{Y}+\frac{d\mathrm{F}}{dt},
\]
tous les termes de degré inférieur à $p$ en $x$ et $y$ soient nuls.

Si nous posons
\[
\Phi_{ik}=\frac{d\mathrm{F}_i}{dx}\mathrm{X}_k+\frac{d\mathrm{F}_i}{dy}\mathrm{Y}_k,
\]
il viendra
\begin{equation}
\left\{
\begin{aligned}
\frac{d\mathrm{F}_2}{dt}+\Phi_{21}&=0,\\
\frac{d\mathrm{F}_3}{dt}+\Phi_{31}&=-\Phi_{22},\\
\frac{d\mathrm{F}_4}{dt}+\Phi_{41}&=-\Phi_{32}-\Phi_{23},\\
&\hspace{1em}\cdots\cdots\cdots\cdots\cdots,\\
\frac{d\mathrm{F}_{p-1}}{dt}+\Phi_{p-1,1}&=-\Phi_{p-2,2}-\Phi_{p-3,3}-\cdots-\Phi_{2,p-2}.
\end{aligned}
\right.
\tag{4}
\end{equation}
La première de ces équations nous donnera $\mathrm{F}_2$, la seconde $\mathrm{F}_3$, \ldots, et la $(p-1)$\Sic{h205a}\textsuperscript{ième} nous donnera $\mathrm{F}_{p-1}$, pourvu toutefois qu’il soit possible d’y satisfaire.

D’après les hypothèses que nous avons faites au sujet des racines de l’équation en $\mathrm{S}$, il est toujours possible de satisfaire à la première des équations (4). En effet, les intégrales des équations linéaires
\begin{equation}
\frac{dx}{dt}=\mathrm{X}_1,
\qquad
\frac{dy}{dt}=\mathrm{Y}_1
\tag{5}
\end{equation}
pourront, comme dans le premier cas, se mettre sous la forme (1 \textit{bis}), avec cette différence que $\lambda$ sera nul; on aura donc, pour les intégrales de ces équations (5),
\[
x=\mathrm{A}\left[\cos(\lambda't+\theta)\varphi(t)-\sin(\lambda't+\theta)\varphi'(t)\right],
\]
\[
y=\mathrm{A}\left[\cos(\lambda't+\theta)\psi(t)-\sin(\lambda't+\theta)\psi'(t)\right].
\]
Si nous posons
\[
\xi=\frac{x\psi'-y\varphi'}{\varphi\psi'-\psi\varphi'},
\qquad
\eta=\frac{x\psi-y\varphi\Sic{h205b}}{\varphi\psi'-\psi\varphi'},
\]
et que nous prenions $\xi$ et $\eta$ pour nouvelles variables à la place de $x$ et de $y$ (ce qui est un changement de variables linéaires en ce qui concerne $x$ et $y$, mais
\Folio{206}%
non linéaire en ce qui concerne $t$), les équations (5) deviendront
\[
\frac{d\xi}{dt}=\lambda'\eta,
\qquad
\frac{d\eta}{dt}=-\lambda'\xi.
\]
Nous pourrons toujours supposer que ce changement de variables ait été fait, et par conséquent que
\[
\mathrm{X}_1=\lambda'y,
\qquad
\mathrm{Y}_1=-\lambda'x.
\]
Nous prendrons donc
\[
\mathrm{F}_2=x^2+y^2.
\]
Les autres équations (1)\Sic{h206a} s’écriront alors
\begin{equation}
\frac{d\mathrm{F}_q}{dt}+\lambda'\left(y\frac{d\mathrm{F}_q}{dx}-x\frac{d\mathrm{F}_q}{dy}\right)=\mathrm{H}_q,
\tag{6}
\end{equation}
où $\mathrm{F}_q$ est un polynome homogène de degré $q$ qu’il s’agit de déterminer, et où $\mathrm{H}_q$ est un polynome de même degré que l’on peut regarder comme donné, car il ne dépend que de $\mathrm{F}_2,\mathrm{F}_3,\ldots,\mathrm{F}_{q-1}$, que l’on a dû calculer avant $\mathrm{F}_q$. Les coefficients de $\mathrm{H}_q$, comme ceux de $\mathrm{F}_q$, sont d’ailleurs des séries trigonométriques en $t$.

Si l’on pose
\[
x=\rho\cos\omega,
\qquad
 y=\rho\sin\omega,
\]
il viendra
\[
\mathrm{F}_q=\rho^q\varphi(\omega,t),
\qquad
\mathrm{H}_q=\rho^q\psi(\omega,t),
\]
$\varphi(\omega,t)$ et $\psi(\omega,t)$ étant des séries trigonométriques dépendant des deux arguments $\omega$ et $t$.

L’équation (6) devient alors
\begin{equation}
\frac{d\varphi}{dt}-\lambda'\frac{d\varphi}{d\omega}=\psi(\omega,t).
\tag{6 \textit{bis}}
\end{equation}
On peut toujours trouver une série trigonométrique $\varphi$ en $\omega$ et en $t$ satisfaisant à cette équation, pourvu que la série trigonométrique $\psi(\omega,t)$ ne contienne pas de terme $\mathrm{C}_0$ indépendant de $\omega$ et de $t$ (et que, d’ailleurs, $\lambda'$ soit incommensurable, ce que nous supposerons).

Si $\mathrm{C}_0$ n’est pas nul, il est impossible de satisfaire à l’équation (6); mais on peut choisir $\mathrm{F}_q$ de telle façon que l’on ait toujours
\[
\frac{d\mathrm{F}_q}{dt}+\lambda'\left(y\frac{d\mathrm{F}_q}{dx}-x\frac{d\mathrm{F}_q}{dy}\right)<\mathrm{H}_q
\]
si $\mathrm{C}_0$ est positif (l’inégalité changeant de sens, si $\mathrm{C}_0$ est négatif).

\Folio{207}%
Nous prendrons pour cela
\[
\mathrm{F}_q=\rho^q\varphi,
\qquad
\frac{d\varphi}{dt}-\lambda'\frac{d\varphi}{d\omega}=\psi-\mathrm{C}_0.
\]
Si nous envisageons alors le polynome de degré $q$,
\[
\mathrm{F}=\mathrm{F}_2+\mathrm{F}_3+\cdots+\mathrm{F}_q,
\]
l’expression
\[
\Phi=\mathrm{X}\frac{d\mathrm{F}}{dx}+\mathrm{Y}\frac{d\mathrm{F}}{dy}+\frac{d\mathrm{F}}{dt}
\]
sera une série ordonnée suivant les puissances de $x$ et de $y$, et dont les coefficients seront des séries trigonométriques de $t$. Les termes du degré le moins élevé de $\Phi$ se réduiront d’ailleurs à
\[
-\mathrm{C}_0(x^2+y^2)^{q/2}.
\]
Si donc on envisage les surfaces $\mathrm{F}=\mathrm{K}$, où K est une constante, ce seront, si K est assez petit, des surfaces de genre 1 enveloppant la trajectoire fermée, et qui seront sans contact et positives si $\mathrm{C}_0$ est négatif, sans contact et négatives si $\mathrm{C}_0$ est positif.

Ainsi, si tous les $\mathrm{C}_0$ ne sont pas nuls, on retombe sur le premier cas et il y a instabilité.

Le cas où tous les $\mathrm{C}_0$ sont nuls semble d’abord très exceptionnel, puisque, pour le rencontrer, il faut remplir une infinité de conditions; il n’en est pas moins très important, non seulement à cause des difficultés spéciales qu’il présente, mais encore parce que c’est celui sur lequel on tombe en étudiant les équations générales de la Dynamique.

Nous avons à résoudre d’abord le problème suivant : comment pourra-t-on reconnaître \emph{a priori} que tous les $\mathrm{C}_0$ s’annulent à la fois, car on ne saurait se contenter de le vérifier, puisqu’il faudrait une infinité de vérifications. Voici, à cet égard, une règle simple.

S’il existe une fonction M qui soit holomorphe en $x,y$ et $t$, et de plus réelle, positive et bien déterminée en tous les points de la trajectoire fermée; si, de plus, on a
\begin{equation}
\frac{d(\mathrm{M}\mathrm{X})}{dx}+\frac{d(\mathrm{M}\mathrm{Y})}{dy}+\frac{d\mathrm{M}}{dt}=0,
\tag{7}
\end{equation}
on est certain d’avance que tous les $\mathrm{C}_0$ seront nuls.

\Folio{208}%
Je vais démontrer en effet que, s’il en est ainsi, il ne peut y avoir de surface
\[
\mathrm{F}=\mathrm{K}
\]
de genre 1, enveloppant la trajectoire fermée, et de plus sans contact.

Considérons en effet un instant $x,y$ et $t$ comme représentant les trois coordonnées rectangulaires d’un point dans l’espace. Les points qui satisferont aux conditions
\[
\mathrm{F}<\mathrm{K},
\qquad 0<t<2\pi
\]
rempliront un certain volume V, limité d’une part par une sorte de surface cylindrique $\mathrm{F}=\mathrm{K}$, et d’autre part par deux plans $t=0$, $t=2\pi$. Soit $d\omega$ un élément quelconque de la surface $\mathrm{F}=\mathrm{K}$.

Soit
\[
\Sigma=\sqrt{\frac{d\mathrm{F}^2}{dx^2}+\frac{d\mathrm{F}^2}{dy^2}+\frac{d\mathrm{F}^2}{dt^2}}.
\]
Le théorème de Green nous donnera
\[
\iint \frac{\mathrm{M}}{\Sigma}\left(\frac{d\mathrm{F}}{dx}\mathrm{X}+\frac{d\mathrm{F}}{dy}\mathrm{Y}+\frac{d\mathrm{F}}{dt}\right)d\omega
+\iint \mathrm{M}\,dx\,dy-\iint \mathrm{M}\,dx\,dy
\]
\[
=\iiint\left[\frac{d(\mathrm{M}\mathrm{X})}{dx}+\frac{d(\mathrm{M}\mathrm{Y})}{dy}+\frac{d\mathrm{M}}{dt}\right]dx\,dy\,dt.
\]
Dans le premier membre, la première intégrale est étendue à tous les éléments de la surface $\mathrm{F}=\mathrm{K}$, la deuxième à tous les éléments du plan $t=0$, la troisième à tous les éléments du plan $t=2\pi$\Sic{h208a}; enfin l’intégrale du second membre est étendue à tous les éléments du volume V.

L’intégrale du second membre est nulle en vertu de la relation (7); les deuxième et troisième intégrales du premier membre se détruisent, puisque la fonction M reprend la même valeur quand $t$ augmente de $2\pi$.

La première intégrale devrait donc être nulle. Mais cela est impossible, puisque $\dfrac{\mathrm{M}}{\Sigma}$ est toujours positif, et que $\dfrac{d\mathrm{F}}{dx}\mathrm{X}+\dfrac{d\mathrm{F}}{dy}\mathrm{Y}+\dfrac{d\mathrm{F}}{dt}$ est toujours de même signe.

Donc il ne peut pas y avoir de surface sans contact $\mathrm{F}=\mathrm{K}$. Donc tous les $\mathrm{C}_0$ sont nuls.
\begin{flushright}C. Q. F. D.\end{flushright}

Envisageons, en particulier, l’équation
\[
\frac{d^2x}{dt^2}=\varphi_1x+\varphi_2x^2+\cdots,
\]
où les $\varphi$ sont des séries trigonométriques ordonnées suivant les sinus et cosinus
\Folio{209}%
des multiples de $t$ (nous ne supposons, pour le moment, qu’un seul argument), et qui a été étudiée par MM. Gyldén, Lindstedt et Callandreau. Nous pouvons écrire cette équation sous la forme
\[
\frac{dx}{dt}=y=\mathrm{X},
\qquad
\frac{dy}{dt}=\varphi_1x+\varphi_2x^2+\cdots=\mathrm{Y},
\]
qui est précisément la forme que nous étudions. On voit aisément que
\[
\frac{d\mathrm{X}}{dx}+\frac{d\mathrm{Y}}{dy}=0,
\]
et par conséquent que tous les $\mathrm{C}_0$ sont nuls.

Il résulte de là que, si l’on cherche à intégrer l’équation
\[
\mathrm{X}\frac{d\mathrm{F}}{dx}+\mathrm{Y}\frac{d\mathrm{F}}{dy}+\frac{d\mathrm{F}}{dt}=0
\]
par approximations successives, en négligeant d’abord les puissances troisièmes de $x$ et de $y$, puis les puissances quatrièmes, et ainsi de suite, il ne s’introduira jamais de terme séculaire. C’est là l’explication du succès de la méthode de M. Lindstedt; nous sommes maintenant en mesure de démontrer que cette méthode doit toujours réussir; M. Lindstedt n’avait pu établir cette proposition qu’en imposant des restrictions inutiles dont nous pouvons désormais nous affranchir.

Si tous les $\mathrm{C}_0$ sont nuls, il existe une série
\[
\mathrm{F}=\mathrm{F}_2+\mathrm{F}_3+\cdots,
\]
ordonnée suivant les puissances croissantes de $x$ et de $y$ et suivant les sinus et cosinus des multiples de $t$, et satisfaisant formellement à l’équation
\[
\mathrm{X}\frac{d\mathrm{F}}{dx}+\mathrm{Y}\frac{d\mathrm{F}}{dy}+\frac{d\mathrm{F}}{dt}=0.
\]
Si donc cette série est convergente, il existera une série de surfaces $\mathrm{F}=\mathrm{K}$ qui seront des surfaces fermées de genre 1, et sur lesquelles seront tracées les trajectoires.

Jusqu’ici, l’analogie avait été parfaite avec l’analyse du Chapitre XI, mais elle va maintenant cesser. Dans le Chapitre XI, la série $\mathrm{F}$ était toujours convergente; il n’en sera plus de même ici; cela tient à ce que l’intégrale de l’équation
\begin{equation}
\frac{d\varphi}{dt}-\lambda'\frac{d\varphi}{d\omega}=\psi=\sum \mathrm{A}\cos(mt+n\omega+\theta)
\tag{6 \textit{bis}}
\end{equation}
\Folio{210}%
s’écrit
\[
\varphi=\sum \frac{\mathrm{A}\sin(mt+n\omega+\theta)}{m-n\lambda'},
\]
et que le diviseur $m-n\lambda'$ peut être très petit.

Il en résulte qu’il n’arrivera pas toujours que les trajectoires soient tracées sur une série de surfaces $\mathrm{F}=\mathrm{K}$. Pour mieux nous en rendre compte, nous allons prendre un exemple particulier.

Nous allons faire usage d’un système particulier de coordonnées. Posons, en effet,
\[
x=r\cos\omega,
\qquad
y=r\sin\omega.
\]
Posons ensuite
\[
\rho=\log\frac{(r-1)^2+z^2}{r},
\qquad
\varphi=\operatorname{arc\,tang}\frac{z}{r-1}
-\operatorname{arc\,tang}\frac{z}{r+1}.
\]
A chaque système de valeurs de $\rho,\omega$ et $\varphi$ correspondra un point M de l’espace, et un seul; ce point restera le même quand $\omega$ ou $\varphi$ croîtra de $2\pi$.

Les surfaces $\rho=\mathrm{const.}$ sont des tores qui s’enveloppent mutuellement. La surface $\rho=-\infty$ se réduit au cercle $r=1,z=0$; et si $\rho=-\infty$, la position du point M est indépendante de $\varphi$. La surface $\rho=+\infty$ se réduit à l’axe des $z$, et si $\rho=+\infty$, la position du point M est indépendante de $\omega$. Les surfaces $\omega=\mathrm{const.}$ sont des plans passant par l’axe des $z$. Les surfaces $\varphi=\mathrm{const.}$ sont des sphères ayant leurs centres sur l’axe des $z$.

Cela posé, envisageons les équations différentielles
\[
\frac{d\omega}{dt}=\alpha,
\qquad
\frac{d\varphi}{dt}=\beta,
\qquad
\frac{d\rho}{dt}=\sum \mathrm{A}_{mn}\cos(m\omega+n\varphi+\theta_{mn})=\Theta.
\]
Je supposerai que la série $\Theta$ est uniformément et absolument convergente pour toutes les valeurs de $\omega$ et de $\varphi$. D’ailleurs, $m$ et $n$ peuvent prendre toutes les valeurs entières positives et négatives.

L’intégrale générale de ces équations est
\[
\omega=\alpha t+\omega_0,
\qquad
\varphi=\beta t+\varphi_0,
\]
\[
\rho=\rho_0+\sum \frac{\mathrm{A}_{mn}}{m\alpha+n\beta}\left[\sin(m\omega+n\varphi+\theta_{mn})-\sin(m\omega_0+n\varphi_0+\theta_{mn})\right],
\]
$\omega_0,\varphi_0$ et $\rho_0$ étant des constantes d’intégration. Dans la dernière formule, nous supposerons implicitement compris le terme
\[
\mathrm{A}_{00}t.
\]
\Folio{211}%
Nous pourrons toujours supposer que l’origine du temps, celle des $\omega$, et l’unité de longueur aient été choisies de telle sorte que
\[
\omega_0=\varphi_0=\rho_0=0.
\]
Pour simplifier les formules, je supposerai en outre que tous les $\theta_{mn}$ sont nuls, quitte à revenir plus tard sur le cas général. Il reste alors
\[
\omega=\alpha t,
\qquad
\varphi=\beta t,
\]
\[
\rho=\mathrm{A}_{00}t+\sum \frac{\mathrm{A}_{m,n}}{m\alpha+n\beta}\sin(m\omega+n\varphi).
\]
Plusieurs cas peuvent se présenter.

\Stmt
\emph{Premier cas.} --- Le rapport $\dfrac{\alpha}{\beta}$ est incommensurable, et $\mathrm{A}_{00}$ n’est pas nul.

Je dis qu’alors on pourra trouver une fonction $\mathrm{F}(\omega,\varphi)$ développable en série trigonométrique et telle que la surface
\[
\rho=\mathrm{F}(\omega,\varphi)
\]
soit une surface sans contact, c’est-à-dire que l’on ait
\begin{equation}
\Theta>\alpha\frac{d\mathrm{F}}{d\omega}+\beta\frac{d\mathrm{F}}{d\varphi}
\tag{8}
\end{equation}
pour toutes les valeurs de $\omega$ et de $\varphi$, ou bien l’inégalité de sens contraire.

Je pourrai écrire
\[
\Theta=\Theta_1+\Theta_2+\mathrm{A}_{00},
\]
$\Theta_1$ ne comprenant qu’un nombre fini de termes de $\Theta$, et $\Theta_2$ étant aussi petit que l’on veut (cela est toujours possible, puisque la série $\Theta$ est absolument et uniformément convergente).

Je prendrai
\[
|\Theta_2|<|\mathrm{A}_{00}|.
\]
Soit alors
\[
\Theta_1=\sum \mathrm{A}_{pq}\cos(m\omega+n\varphi)\Sic{h211a}
\]
et
\[
\mathrm{F}=\sum \frac{\mathrm{A}_{pq}}{p\alpha+q\beta}\sin(m\omega+n\varphi\Sic{h211a}
\]
de sorte que
\[
\alpha\frac{d\mathrm{F}}{d\omega}+\beta\frac{d\mathrm{F}}{d\varphi}=\Theta_1
\]
L’inégalité (8) devient alors
\[
\mathrm{A}_{00}+\Theta_2+\Theta_1>\Theta_1
\]
ou
\[
\mathrm{A}_{00}>-\Theta_2,
\]
ou bien l’inégalité contraire et l’une des deux
\Folio{212}%
est évidente, puisque la valeur absolue du premier membre est supérieure à celle du second.

Nous nous trouvons donc dans le cas déjà étudié des surfaces sans contact enveloppant la trajectoire fermée, il y a instabilité.

\Stmt
\emph{Deuxième cas.} --- Le rapport $\dfrac{\alpha}{\beta}$ est commensurable et $\mathrm{A}_{00}$ est nul.

Supposons, pour fixer les idées, que $\beta=1$ et que $\alpha$ soit un nombre entier positif. Il n’est plus avantageux dans ce cas-ci de supposer que les valeurs initiales $\omega_0,\varphi_0$ et $\rho_0$ de $\omega,\varphi$ et $\rho$ sont nulles. Posons, pour abréger,
\[
\mu=m\alpha+n\beta=m\alpha+n;
\]
$\mu$ sera un nombre entier, et l’on retrouvera le même nombre $\mu$ pour une infinité de systèmes de valeurs de $m$ et de $n$. On aura $\mu=0$ si $n=-\alpha m$.

On trouve alors
\[
\omega=\alpha t+\omega_0,
\qquad
\varphi=t+\varphi_0,
\]
\[
\rho=\rho_0+t\sum \mathrm{A}'_m\cos m(\omega_0-\alpha\varphi_0)
+\sum \frac{\mathrm{A}_{mn}}{\mu}\left[\sin(\mu t+m\omega_0+n\varphi_0)-\sin(m\omega_0+n\varphi_0)\right],
\]
où
\[
\mathrm{A}'_m=\mathrm{A}_{mn}
\qquad \text{pour}\qquad n=-\alpha m,
\qquad \text{ou}\qquad \mu=0.
\]
Ici, comme le nombre $\mu$ est toujours entier, la série trigonométrique qui donne $\rho$ est uniformément convergente.

Quant au coefficient de $t$,
\[
\sum \mathrm{A}'_m\cos m(\omega_0-\alpha\varphi_0),
\]
il peut être positif ou négatif selon les valeurs de $\omega_0$ et de $\varphi_0$. Il en résulte que, selon la trajectoire choisie, $\rho$ tend vers $+\infty$ ou $-\infty$ quand le temps $t$ croît indéfiniment.

Il y a donc encore instabilité, puisque $\rho$ ne reste pas fini, mais c’est une instabilité d’une nature toute différente de celle du premier cas; il est impossible, en effet, de construire une surface sans contact.

Le point mobile se rapproche asymptotiquement, soit de l’axe des $z$, soit du cercle $z=0,r=1$, suivant la région où se trouve sa position initiale. Il y a même des trajectoires fermées qui correspondent au cas où
\[
\sum \mathrm{A}'_m\cos m(\omega_0-\alpha\varphi_0)=0.
\]

\Stmt
\emph{Troisième cas.} --- Le rapport $\dfrac{\alpha}{\beta}$ est
incommensurable et $\mathrm{A}_{00}$ est nul.

\Folio{213}%
Nous supposerons de nouveau
\[
\omega_0=\varphi_0=\rho_0=0,
\]
de sorte qu’on aura
\[
\omega=\alpha t,
\qquad
\varphi=\beta t,
\qquad
\rho=\sum \frac{\mathrm{A}_{mn}}{\mu}\sin\mu t.
\]
Il peut arriver alors que la série qui donne $\rho$ soit uniformément convergente pour toutes les valeurs de $t$, c’est-à-dire que la série à termes positifs
\begin{equation}
\sum \left|\frac{\mathrm{A}_{mn}}{\mu}\right|
\tag{9}
\end{equation}
soit convergente. Alors la trajectoire se trouvera tout entière sur la surface
\[
\rho=\sum \frac{\mathrm{A}_{mn}}{\mu}\sin(m\omega+n\varphi),
\]
qui est de genre 1 et analogue à un tore. La forme des trajectoires sur cette surface est tout à fait semblable à celle qui a été étudiée au Chapitre XV.

\Stmt
\emph{Quatrième cas.} --- Nous ferons les mêmes hypothèses que dans le cas précédent, avec cette différence que la série
\[
\sum \frac{\mathrm{A}_{mn}}{\mu}\sin\mu t
\]
convergera, mais non uniformément, de telle sorte que la série (9) soit divergente.

Cette hypothèse peut se réaliser. Supposons, par exemple,
\[
\beta=1,
\qquad
\alpha>1,
\qquad
\mathrm{A}_{mn}=\left(\frac12\right)^{|m|+|n|}.
\]
Nous serons certains alors que la série
\[
\sum \mathrm{A}_{mn}\cos(m\omega+n\varphi)
\]
converge absolument et uniformément.

Réduisons maintenant $\alpha$ en fraction continue
\[
\alpha=a_1+\frac1{a_2+\dfrac1{a_3+\cdots}}.
\]
Soit $\dfrac{\mathrm{P}_n}{\mathrm{Q}_n}$ la $n$\textsuperscript{ième} réduite de $\alpha$; nous supposerons
\[
\frac{\mathrm{P}_n}{\mathrm{Q}_n}>\alpha>\frac{\mathrm{P}_{n+1}}{\mathrm{Q}_{n+1}}.
\]
\Folio{214}%
Considérons la série
\begin{equation}
\sum \frac{\mathrm{A}_{mn}}{\mu}\sin\mu t
\tag{10}
\end{equation}
le coefficient de $\sin(\mathrm{P}_n-\mathrm{Q}_n\alpha)t$ dans cette série sera
\[
\frac1{2^{\mathrm{P}_n+\mathrm{Q}_n}}\frac1{\mathrm{P}_n-\mathrm{Q}_n\alpha}.
\]
On aura
\[
\mathrm{P}_n-\mathrm{Q}_n\alpha<\frac1{\mathrm{Q}_{n+1}}
\]
et
\[
\mathrm{Q}_{n+1}=\mathrm{Q}_{n-1}+a_{n+1}\mathrm{Q}_n>a_{n+1}.
\]
Or je peux prendre arbitrairement les nombres $a_n$; je supposerai donc, par exemple,
\[
a_{n+1}=\mathrm{H}^{\mathrm{Q}_n},
\]
H étant un entier.

Le coefficient de $\sin(\mathrm{P}_n-\mathrm{Q}_n\alpha)t$ sera alors plus grand que
\[
\frac{\mathrm{H}^{\mathrm{Q}_n}}{2^{\mathrm{P}_n+\mathrm{Q}_n}}=\left(\frac{\mathrm{H}}{2^{\alpha+1}}\right)^{\mathrm{Q}_n}\frac1{2^{\mathrm{P}_n-\mathrm{Q}_n\alpha}}.
\]
Il est aisé de voir que si H est plus grand que $2^{\alpha+1}$, cette expression croît indéfiniment avec $n$. Les coefficients de la série (10) peuvent donc croître au delà de toute limite, et par conséquent cette série ne peut être uniformément convergente.

Plaçons-nous donc dans l’hypothèse où la convergence de cette série n’est pas uniforme.

J’appellerai \emph{surface de genre 1 régulière} une surface continue qui satisfera à des conditions analogues à celles dites de Dirichlet (dans l’étude de la série de Fourier) et dont, par conséquent, l’équation pourra s’écrire
\[
\rho=\sum \mathrm{B}_{mn}\cos(m\omega+n\varphi)+\sum \mathrm{C}_{mn}\sin(m\omega+n\varphi).
\]
Il est impossible qu’une surface régulière soit sans contact.

Si, en effet, elle était par exemple positive, on devrait avoir en
tous ses points
\[
\frac{d\rho}{dt}+\frac{d\rho}{d\omega}\frac{d\omega}{dt}+\frac{d\rho}{d\varphi}\frac{d\varphi}{dt}\Sic{h214a}>0
\]
ou
\[
\mathrm{K}=\sum \mathrm{A}_{mn}\cos(m\omega+n\varphi)+\sum \mathrm{B}_{mn}(\alpha m+\beta n)\sin(m\omega+n\varphi)
\]
\[
\hspace{4em}+\sum \mathrm{C}_{mn}(\alpha m+\beta n)\cos(m\omega+n\varphi)\Sic{h214a}>0
\]
\Folio{215}%
et, par conséquent,
\[
\int_0^{2\pi}d\omega\int_0^{2\pi}\mathrm{K}\,d\varphi>0.
\]
Or cette intégrale est nulle, car $\mathrm{A}_{00}$ est supposé nul.

Il ne peut pas arriver non plus qu’une trajectoire soit tout entière sur une surface régulière. Car sur cette surface on devrait avoir
\[
\mathrm{K}=0
\]
et, par conséquent,
\[
\mathrm{B}_{mn}=0,
\qquad
\mathrm{C}_{mn}=\frac{\mathrm{A}_{mn}}{\alpha m+\beta n}.
\]
La série
\[
\sum \mathrm{C}_{mn}\sin(m\omega+n\varphi)
\]
ne serait pas alors convergente.

Mais il y a plus, nous avons
\[
\rho=\sum \frac{\mathrm{A}_{mn}}{m\alpha+n\beta}\sin(m\alpha+n\beta)t.
\]
La série du second membre, qui n’est pas uniformément convergente, peut devenir plus grande que toute quantité donnée, ainsi que je l’ai établi dans une Note insérée au \emph{Bulletin astronomique}, t. I, p. 319.

Ainsi donc $\rho$ peut croître indéfiniment, sans qu’il y ait de surface sans contact. Mais on peut se demander si $\rho$ tend vers l’infini, c’est-à-dire si l’on peut prendre $t$ assez grand pour qu’à partir de l’époque $t$, $\rho$ reste plus grand que toute quantité donnée, ou bien si la valeur de $\rho$ va constamment en oscillant de façon que l’amplitude des oscillations aille indéfiniment en croissant, et que les limites supérieure et inférieure atteintes dans ces oscillations tendent respectivement vers $+\infty$ et $-\infty$. Dans ce dernier cas, $\rho$ repassera une infinité de fois par une valeur quelconque.

Il est aisé de voir que les deux cas peuvent se présenter. Soit, en effet, D un entier positif non carré parfait; soient $u$ et $v$ deux entiers positifs tels que
\[
u^2-\mathrm{D}v^2=1.
\]
Soit
\[
(u-v\sqrt{\mathrm{D}})^n=u_n-v_n\sqrt{\mathrm{D}}=\lambda^n,
\]
$u_n$ et $v_n$ étant entiers. Nous prendrons alors
\[
\frac{d\rho}{dt}=\Theta=\sum(\mathrm{A}\lambda)^n\cos(u_n\omega-v_n\varphi)
\qquad (n=0,1,2,\ldots\ \mathrm{ad\ inf.})
\]
\Folio{216}%
et
\[
\frac{d\omega}{dt}=\alpha=1,
\qquad
\frac{d\varphi}{dt}=\beta=\sqrt{\mathrm{D}},
\]
de sorte que
\[
\rho=\sum \mathrm{A}^n\sin\lambda^nt.
\]
Si $|\mathrm{A}|>1$, $|\mathrm{A}\lambda|<1$, cette série est convergente sans l’être uniformément.

Si A est positif et suffisamment grand, tout en restant inférieur à $\dfrac1\lambda$, la valeur de $\rho$ tend vers l’infini; si, au contraire, A est négatif et compris entre $-1$ et $-\dfrac1\lambda$, la valeur de $\rho$ subit des oscillations indéfiniment croissantes.

Pour la démonstration, il faut se reporter à une Note que j’ai communiquée à l’Académie des Sciences (\emph{Comptes rendus des séances de l’Académie des Sciences}, séance du 7 décembre 1885)\footnote{Ce Tome, p. 164.}.

Ainsi deux cas peuvent se présenter : ou bien $\rho$ varie depuis $-\infty$ jusqu’à $+\infty$, et tout se passe alors comme si $\mathrm{A}_{00}$ n’était pas nul; ou bien $\rho$ prend une infinité de fois toutes les valeurs possibles.

Nous aurons évidemment
\[
|\Theta|<\mathrm{M},
\]
M étant une quantité positive convenablement choisie. Nous aurons donc
\[
\left|\frac{d\rho}{dt}\right|<\mathrm{M},
\qquad
|\rho|<|\mathrm{M}t|.
\]
Cela posé, nous ferons $\alpha=1$, de sorte que, à des intervalles de temps périodiques et égaux à $2\pi$, $\omega$ prenne les valeurs $0,2\pi,4\pi,\ldots,2n\pi,\ldots$, et que le point mobile se retrouve dans le plan $\omega=0$; on aura d’ailleurs, à ces époques,
\[
\varphi=2\beta n\pi.
\]
Nous poserons
\[
\mathrm{R}(\varphi)=\varphi-2m\pi,
\]
$m$ étant un entier choisi de telle sorte que $\mathrm{R}(\varphi)$ soit compris entre 0 et $2\pi$.

Si nous considérons le cercle C, qui a pour équations
\[
\rho=0,
\qquad
\omega=0,
\]
la position d’un point sur ce cercle sera déterminée par la valeur de $\mathrm{R}(\varphi)$, puisque
\[
\mathrm{R}(\varphi+2\pi)=\mathrm{R}(\varphi).
\]
Les équations de notre trajectoire nous donneront
\[
\rho=\sum \frac{\mathrm{A}_{mn}}{\mu}\sin\mu t=\Phi(t).
\]
\Folio{217}%
Pour $t=2n\pi$, $\omega\equiv0\ (\mathrm{mod.}\,2\pi)$, $\varphi=2\beta n\pi$,
\[
\rho=\Phi(2n\pi).
\]
A chaque point du cercle C, pour lequel
\[
\mathrm{R}(\varphi)=(2\beta n-2m)\pi
\qquad (n\ \text{et}\ m\ \text{entiers}),
\]
correspondra donc une valeur de $\rho$ qui sera $\Phi(2n\pi)$. Considérons cette valeur de $\rho$ comme une fonction du point considéré du cercle C, c’est-à-dire comme une fonction de $\mathrm{R}(\varphi)$, et appelons-la
\[
\mathrm{F}[\mathrm{R}(\varphi)].
\]
Cette fonction sera discontinue et ne sera bien définie que pour les points
\[
\mathrm{R}(\varphi)=(2\beta n-2m)\pi.
\]
Je vais montrer d’abord que, sur un arc de cercle C, \emph{si petit que soit cet arc}, il y a toujours des points pour lesquels notre fonction F est définie et a des valeurs aussi grandes qu’on le veut.

En effet, je vais envisager le point suivant, que j’appelle P,
\[
\rho=0,
\qquad
\omega=t,
\qquad
\varphi=\beta t.
\]
Les valeurs de $\omega$ et de $\varphi$ sont les mêmes pour notre point mobile et pour le point P. D’ailleurs, ce point reste constamment sur le tore $\rho=0$.

Soit AB l’arc du cercle C que je considère. On voit sans peine que, si petit que soit cet arc, on peut trouver une quantité $h$ assez grande pour jouir de la propriété suivante :

Soit $t_0$ une valeur quelconque de $t$, choisie arbitrairement; pour une valeur de $t$ comprise entre $t_0$ et $t_0+h$, le point P viendra sur l’arc AB. En d’autres termes, l’intervalle de temps qui s’écoule entre deux passages consécutifs du point P à travers l’arc AB est toujours plus petit que $h$.

Soit donc une valeur de $t$, pour laquelle
\[
\rho=\Phi(t)
\]
soit positif et très grand; appelons $t_0$ cette valeur de $t$. Nous avons vu plus haut qu’il en existe de telles.

Il existera une quantité $k$ plus petite que $h$ telle que le point P,
\[
\rho=0,
\qquad
\omega=t_0+k,
\qquad
\varphi=\beta(t_0+k),
\]
\Folio{218}%
soit situé sur l’arc AB. On aura alors
\[
\Phi(t_0+k)>\Phi(t_0)-\mathrm{M}k>\Phi(t_0)-\mathrm{M}h.
\]
Comme $\mathrm{F}(t_0)$\Sic{h218a} est positif et très grand, tandis que M et $h$ sont finis, $\mathrm{F}(t_0+k)$\Sic{h218a} sera aussi positif et très grand. Au point du cercle C,
\[
\mathrm{R}(\varphi)=\mathrm{R}(\beta t_0+\beta k),
\]
qui appartient à l’arc AB, la valeur de $\mathrm{F}[\mathrm{R}(\varphi)]$ est donc positive et très grande.
\begin{flushright}C. Q. F. D.\end{flushright}

On établirait de même que $\mathrm{F}[\mathrm{R}(\varphi)]$ peut devenir, sur l’arc AB, négatif et très grand; car $\Phi(t)$ peut devenir négatif et très grand, soit pour des valeurs positives, soit pour des valeurs négatives de $t$.

Soit maintenant
\[
\varphi_1,
\quad \varphi_2,
\quad \ldots,
\quad \varphi_n,
\quad \ldots
\]
une suite indéfinie de valeurs de $\varphi$, telles que
\[
\lim \mathrm{R}(\varphi_n)=\mathrm{A},
\qquad
\lim \mathrm{F}[\mathrm{R}(\varphi_n)]=\mathrm{F}_1.
\]
Nous disons que $\mathrm{F}_1$ est une des valeurs limites de la fonction F pour le point
\[
\mathrm{R}(\varphi)=\mathrm{A}.
\]
Supposons qu’aux deux points
\[
\mathrm{R}(\varphi)=\mathrm{A}_0,
\qquad
\mathrm{R}(\varphi)=\mathrm{A}'_0
\]
la fonction F soit bien définie et ait respectivement pour valeurs F et $\mathrm{F}_0$\Sic{h218b}. Je suppose, de plus, qu’au point $\mathrm{R}(\varphi)=\mathrm{A}_0$ elle admette la valeur limite $\mathrm{F}_1$. Je dis qu’elle admettra au point $\mathrm{R}(\varphi)=\mathrm{A}'_0$ une valeur limite $\mathrm{F}'_1$, et que cette valeur sera
\[
\mathrm{F}_1-\mathrm{F}_0+\mathrm{F}'_0.
\]
En effet, d’après les hypothèses faites, il existera deux entiers $\lambda$ et $\lambda'$, tels que
\[
\mathrm{R}(2\beta\lambda\pi)=\mathrm{A}_0,
\qquad
\mathrm{R}(2\beta\lambda'\pi)=\mathrm{A}'_0,
\]
\[
\Phi(2\lambda\pi)=\mathrm{F}_0,
\qquad
\Phi(2\lambda'\pi)=\mathrm{F}'_0,
\]
et il existera en outre une série d’entiers
\[
\mu_1,
\quad \mu_2,
\quad \ldots,
\quad \mu_n,
\quad \ldots
\]
tels que
\[
\lim \mathrm{R}(2\beta\mu_n\pi)=\mathrm{A}_0,
\qquad
\lim \Phi(2\mu_n\pi)=\mathrm{F}_1.
\]
\Folio{219}%
Considérons la suite infinie d’entiers
\[
\mu_1+\lambda'-\lambda,
\quad
\mu_2+\lambda'-\lambda,
\quad \ldots,
\quad
\mu_n+\lambda'-\lambda,
\quad \ldots,
\]
et l’on aura évidemment
\[
\lim \mathrm{R}[2\pi(\mu_n+\lambda'-\lambda)\beta]=\mathrm{A}'_0.
\]
Je dis que
\[
\lim\Phi[2\pi(\mu_n+\lambda'-\lambda)]=\mathrm{F}'_1=\mathrm{F}_1+\mathrm{F}'_0-\mathrm{F}_0.
\]
En effet, il vient
\begin{equation}
\Phi[2\pi(\mu_n+\lambda'-\lambda)]-\Phi(2\pi\mu_n)
=\int_{2\mu\pi_n}^{2\pi(\mu_n+\lambda'-\lambda)}\Sic{h219a}\frac{d\Phi}{dt}\,dt.
\tag{11}
\end{equation}
Or, si l’on tient compte de la double condition
\[
\lim \mathrm{R}(2\beta\mu_n\pi)=\mathrm{R}(2\beta\lambda\pi),
\]
\[
\lim \mathrm{R}[2\beta(\mu_n+\lambda'-\lambda)\pi]=\mathrm{R}(2\beta\lambda'\pi),
\]
il viendra, pour la limite du second membre de (11),
\[
\int_{2\pi\lambda}^{2\pi'}\Sic{h219b}\frac{d\Phi}{dt}\,dt=\mathrm{F}'_0-\mathrm{F}_0
\]
et, pour celle du premier,
\[
\mathrm{F}'_1-\mathrm{F}_1.
\]
Il reste donc
\[
\mathrm{F}'_1=\mathrm{F}_1+\mathrm{F}'_0-\mathrm{F}_0.
\]
\begin{flushright}C. Q. F. D.\end{flushright}

La fonction $\mathrm{F}[(\varphi)]$\Sic{h219c} était uniforme, mais n’était définie qu’en des points particuliers du cercle C. La fonction $\mathrm{F}_1[\mathrm{R}(\varphi)]$, qui représentera désormais une quelconque des valeurs limites de la fonction F dans le voisinage du point $\mathrm{R}(\varphi)$, sera au contraire définie pour tous les points du cercle C, mais elle ne sera plus uniforme.

Soit maintenant
\[
\mathrm{A}_1,
\quad \mathrm{A}_2,
\quad \ldots,
\quad \mathrm{A}_n,
\quad \ldots
\]
une suite indéfinie de points du cercle C, ayant pour limites\Sic{h219d} le point B.

Soit
\[
\mathrm{F}_1,
\quad \mathrm{F}_2,
\quad \ldots,
\quad \mathrm{F}_n,
\quad \ldots
\]
une suite de valeurs limites de la fonction F correspondant respectivement aux points $\mathrm{A}_1,\mathrm{A}_2,\ldots,\mathrm{A}_n,\ldots$. Soit
\[
\lim \mathrm{F}_n=\mathrm{G}.
\]
Je dis que G sera une des valeurs limites de la fonction F au point B.

En effet, il résulte des hypothèses faites que l’on peut trouver une infinité de
\Folio{220}%
points $\mathrm{A}_n$ tels que leur distance au point B et la différence $\mathrm{G}-\mathrm{F}_n$ soient aussi petites qu’on le veut; et de plus que dans le voisinage de chacun de ces points $\mathrm{A}_n$ on peut trouver une infinité de points M, tels que leur distance au point $\mathrm{A}_n$ et la différence $\mathrm{F}_n-\mathrm{F}(\mathrm{M})$ soient aussi petites qu’on le veut. Il résulte de là que la limite du point M est le point B et que G est la limite de $\mathrm{F}(\mathrm{M})$, si bien que G est une des valeurs de la fonction $\mathrm{F}_1(\mathrm{B})$ définie plus haut.
\begin{flushright}C. Q. F. D.\end{flushright}

Je dis maintenant que si en un point M la fonction $\mathrm{F}[\mathrm{B}(\varphi)]$\Sic{h220a} prend la valeur $\mathrm{F}_0$ et si, en même temps, $\mathrm{F}_1$ est une valeur limite de cette fonction F au même point M, $2\mathrm{F}_1-\mathrm{F}_0$ sera également une valeur limite.

En effet, nous avons une suite infinie de points
\[
\mathrm{A}_1,
\quad \mathrm{A}_2,
\quad \ldots,
\quad \mathrm{A}_n,
\quad \ldots
\]
où la fonction F a respectivement les valeurs
\[
\mathrm{F}(\mathrm{A}_1),
\quad \mathrm{F}(\mathrm{A}_2),
\quad \ldots,
\quad \mathrm{F}(\mathrm{A}_n),
\quad \ldots,
\]
et d’après les hypothèses faites, la distance $\mathrm{A}_n\mathrm{M}$ tend vers 0 et $\mathrm{F}(\mathrm{A}_n)$ vers $\mathrm{F}_1$ quand $n$ croît indéfiniment. D’après un résultat démontré plus haut, une des valeurs limites de la fonction F au point $\mathrm{A}_n$ sera
\[
\mathrm{F}_1+\mathrm{F}(\mathrm{A}_n)-\mathrm{F}(\mathrm{M})=\mathrm{F}_1-\mathrm{F}_0+\mathrm{F}(\mathrm{A}_n);
\]
quand $n$ croîtra au delà de toute limite, le point $\mathrm{A}_n$ viendra en M et $\mathrm{F}(\mathrm{A}_n)$ se réduira à $\mathrm{F}_1$; donc $2\mathrm{F}_1-\mathrm{F}_0$ sera une valeur limite de la fonction F au point M.

Ainsi, si nous considérons la fonction $\mathrm{F}_1[\mathrm{R}(\varphi)]$ définie plus haut, il pourra se présenter les cas suivants :

1\textsuperscript{o} Ou bien la fonction $\mathrm{F}_1$ ne pourra prendre que les valeurs $\pm\infty$;

2\textsuperscript{o} Ou bien la fonction $\mathrm{F}_1$ prendra seulement au point M les valeurs $\pm\infty$ et $\mathrm{F}(\mathrm{M})$;

3\textsuperscript{o} Ou bien la fonction $\mathrm{F}_1$ prendra en chaque point M toutes les valeurs possibles et sera non seulement non uniforme, mais complètement indéterminée;

4\textsuperscript{o} Ou bien la fonction $\mathrm{F}_1$ prendra au point M une infinité de valeurs différant les unes des autres par une période constante. Ce sera, en d’autres termes, une fonction périodique analogue à l’arc sinus.

La première de ces hypothèses peut certainement se réaliser [car nous avons vu plus haut qu’il peut arriver que la fonction $\Phi(t)$, tendant vers l’infini, ne reprenne une valeur donnée qu’un nombre fini de fois].

\Folio{221}%
J’ai tout lieu de croire qu’il en est de même de la troisième; mais qu’au contraire la quatrième ne se réalisera jamais. Mais ce qui précède suffit pour donner une idée de la grande variété des cas qui peuvent se présenter.

1\textsuperscript{o} Il peut arriver que $\rho$ ne puisse prendre une valeur donnée qu’un nombre fini de fois et tende vers $\pm\infty$ quand le temps croît indéfiniment [si $\mathrm{A}_{00}$ n’est pas nul, ou bien encore si $\mathrm{A}_{00}$ est nul, mais que $\dfrac{\alpha}{\beta}$ soit commensurable; ou bien encore, quoique $\mathrm{A}_{00}$ soit nul et que $\dfrac{\alpha}{\beta}$ soit incommensurable, si la série $\Phi(t)$ n’est pas uniformément convergente et si elle tend vers l’infini].

2\textsuperscript{o} Mais il peut arriver encore que $\rho$ oscille constamment entre certaines limites, de façon à reprendre une infinité de fois toutes les valeurs comprises entre ces limites [si $\mathrm{A}_{00}$ est nul, $\dfrac{\alpha}{\beta}$ incommensurable et la série $\Phi(t)$ uniformément convergente].

3\textsuperscript{o} Enfin il peut arriver que $\rho$ reprenne une infinité de fois toutes les valeurs possibles [si $\mathrm{A}_{00}$ est nul, $\dfrac{\alpha}{\beta}$ incommensurable et si la série $\Phi(t)$ ne converge pas uniformément et ne tend pas vers l’infini].

Dans le premier cas, le point mobile, ou bien va constamment en s’éloignant de la trajectoire fermée $\rho=-\infty$ (si $\rho$ tend vers $+\infty$), ou bien s’en rapproche asymptotiquement (si $\rho$ tend vers $-\infty$). Il peut même arriver que certaines trajectoires s’éloignent constamment de la trajectoire fermée pendant que d’autres s’en rapprochent asymptotiquement (si $\mathrm{A}_{00}$ est nul, et $\dfrac{\alpha}{\beta}$ commensurable).

Dans tous ces cas, il y a instabilité, c’est-à-dire que, si le point mobile à l’époque $t=0$ se trouve très voisin de la trajectoire fermée, ou bien il n’en sera plus très voisin pour des valeurs très grandes et positives de $t$; ou bien il n’en était pas très voisin pour des valeurs très grandes et négatives de $t$.

Dans le second cas, au contraire, il y a stabilité, c’est-à-dire que si le point mobile est à l’époque $t=0$ très voisin de la trajectoire fermée, il en reste constamment très voisin pour toutes les valeurs positives ou négatives de $t$.

Enfin, dans le troisième cas, il y a instabilité en ce sens que si le point mobile est, à l’origine des temps, très voisin de la trajectoire fermée, il pourra, à certaines époques, s’en éloigner beaucoup. Mais il y a stabilité, au contraire, en
\Folio{222}%
ce sens que le point mobile, après s’être éloigné beaucoup de la trajectoire fermée, s’en rapprochera de nouveau beaucoup et en redeviendra, à certaines époques, extrêmement voisin.

L’exemple simple que nous venons de longuement étudier nous permet maintenant de revenir sur le cas général et de dire :

De ce que tous les $\mathrm{C}_0$ sont nuls, il n’est pas permis de conclure que la série
\[
\mathrm{F}=\mathrm{F}_2+\mathrm{F}_3+\cdots,
\]
définie plus haut, soit convergente ni qu’un point très voisin de la trajectoire fermée en restera toujours très voisin, ni même qu’après s’être éloigné de cette trajectoire il s’en rapprochera de nouveau.

Il peut arriver, ou bien qu’un point très voisin de la trajectoire fermée en reste très voisin, ou bien qu’il s’en éloigne une infinité de fois pour en redevenir une infinité de fois très voisin, ou bien enfin qu’après s’en être éloigné il en demeure très éloigné. Ces trois cas, logiquement possibles, peuvent effectivement se rencontrer.

D’après ce qui précède, on comprendra sans peine à quel point les difficultés que l’on rencontre en Mécanique céleste, par suite des petits diviseurs et de la quasi-commensurabilité des moyens mouvements, tiennent à la nature même des choses et ne peuvent être tournées. Il est extrêmement probable qu’on les retrouvera, quelle que soit la méthode que l’on emploie.

\begin{flushleft}
Paris, 13 décembre 1885.
\end{flushleft}

\ornament

\Folio{223}%
\par\Needspace{13\baselineskip}
\clearpage
\Unit{poly}
\begin{headc}
{\Large SUR LES SÉRIES DE POLYNOMES}
\end{headc}
\shortline
\begin{headu}
\emph{Comptes rendus de l'Académie des Sciences}, t.~96, p.~637--639 (5 mars 1883).
\end{headu}
\shortline

On sait quel parti l'Analyse a tiré des fonctions définies par des séries dont le $n^{\text{ième}}$ terme est un polynome entier d'ordre $n$. On connaît en particulier les travaux de MM. Tchebychef, Darboux, Fröbenius\Sic{h223a}, Halphen et Appell. Je suis arrivé, au sujet de ces séries, à un résultat incomplet, mais qui peut présenter quelque intérêt à cause de sa généralité.

Considérons une série de polynomes $\mathrm{P}_0$, $\mathrm{P}_1$, $\mathrm{P}_2$, $\ldots$, tels que $\mathrm{P}_n$ soit un polynome entier de degré $n$ en $x$, et soit lié aux $k$ polynomes précédents par une relation de récurrence
\[
\tag{1}
\mathrm{Q}_0\mathrm{P}_n+\mathrm{Q}_1\mathrm{P}_{n-1}+\mathrm{Q}_2\mathrm{P}_{n-2}+\mathrm{Q}_3\mathrm{P}_{n-3}+\cdots+\mathrm{Q}_k\mathrm{P}_{n-k}=0.
\]
Dans cette relation je suppose que $\mathrm{Q}_i$ est un polynome entier donné en $x$ et en $n$, de degré $i$ en $x$. Je considère les séries de la forme
\[
\tag{2}
\alpha_0\mathrm{P}_0+\alpha_1\mathrm{P}_1+\cdots+\alpha_n\mathrm{P}_n+\cdots,
\]
où les $\alpha$ sont des coefficients constants, et j'en recherche les conditions de convergence. Le plan des $x$ sera divisé en deux régions par une certaine courbe limite; dans l'une des régions la série (2) sera convergente, dans l'autre divergente. Quand on fera varier les coefficients $\alpha$, il est aisé de voir que la courbe limite variera, mais les diverses courbes limites formeront une seule série de courbes s'enveloppant mutuellement, de telle facon\Sic{h223b} que par un point du plan passe une courbe limite, et une seule. C'est ainsi que, si $\mathrm{P}_n$ se réduit à $x^n$, les courbes limites sont des cercles ayant pour centre l'origine, et, si $\mathrm{P}_n$ se réduit au polynome de Legendre $\mathrm{X}_n$, elles sont des ellipses ayant pour foyers $-1$ et $+1$. Cherchons à déterminer ces courbes limites. Pour cela
\Folio{224}%
envisageons la série
\[
\tag{3}
\mathrm{P}_0+z\mathrm{P}_1+\cdots+z^n\mathrm{P}_n+\cdots.
\]
Si, dans cette série, on regarde un instant $x$ comme une constante et $z$ comme la variable indépendante, on voit qu'elle satisfait à une équation différentielle linéaire dont les coefficients sont des polynomes entiers en $x$ et en $z$. Pour trouver les limites de convergence de la série (3), il faut chercher les points singuliers de cette équation; on les obtient en égalant à zéro le premier coefficient de cette équation, qui est un polynome entier en $x$ et en $z$. Voici comment on formera ce coefficient: soit $\lambda$ la plus haute puissance de $n$ dans le premier membre de (1); formons l'expression
\[
\mathrm{Q}_0+\mathrm{Q}_1z+\cdots+\mathrm{Q}_kz^k.
\]
Cette expression, si on l'ordonne suivant les puissances de $n$, s'écrira
\[
\mathrm{H}n^\lambda+\mathrm{K}n^{\lambda-1}+\cdots,
\]
$\mathrm{H}$, $\mathrm{K}$, $\ldots$ étant des polynomes en $x$ et $z$. $\mathrm{H}$ sera le coefficient cherché. L'équation
\[
\mathrm{H}=0
\]
nous donne alors les points singuliers. On en tirera $k$ valeurs de $z$, que j'appelle $z_1$, $z_2$, $\ldots$, $z_k$, en fonction de $x$. Le plus petit module de ces $k$ quantités sera aussi une fonction de $x$, que j'appelle $\varphi(x)$. L'équation générale des courbes limites sera alors
\[
\varphi(x)=\text{const.}
\]
Si, par exemple, on a
\[
\mathrm{H}=z^2+2zx+1,
\]
les courbes limites seront des ellipses ayant $-1$ et $+1$ pour foyers.

Si l'on a
\[
\mathrm{H}=(z-x+a)(z-x+b),
\]
les courbes limites seront formées de deux arcs de cercle ayant pour centres l'un le point $a$, l'autre le point $b$.

Cette méthode est en défaut quand le polynome $\mathrm{H}$, ordonné suivant les puissances de $z$, se réduit à un seul terme; mais la difficulté peut être tournée. Posons, en effet,
\[
\mathrm{P}_n=\frac{\mathrm{R}_n}{(n!)^p},
\]
$p$ étant un nombre donné, positif ou négatif, entier ou fractionnaire. On aura
\Folio{225}%
entre les $\mathrm{R}_n$ une relation de récurrence de la forme
\[
\mathrm{S}_0\mathrm{R}_n+\mathrm{S}_1\mathrm{R}_{n-1}+\cdots+\mathrm{S}_k\mathrm{R}_{n-k}=0,
\]
les $\mathrm{S}$ étant des polynomes entiers en $x$ et des fonctions de $n$; on pourra choisir $\mu$ de telle façon que
\[
\lim \frac{\mathrm{S}_0+\mathrm{S}_1z+\cdots+\mathrm{S}_kz^k}{n^\mu}=\mathrm{H}_1 \qquad (\text{pour } n=\infty),
\]
$\mathrm{H}_1$ étant un polynome entier en $x$ et en $z$, et l'on aura pu choisir $p$ de telle façon que ce polynome, ordonné suivant les puissances de $z$, contienne plus d'un terme. Le polynome $\mathrm{H}_1$ remplacera alors le polynome $\mathrm{H}$.

Il resterait à trouver les conditions pour qu'une fonction donnée $\mathrm{F}(x)$ puisse être développée en série de la forme (2) à l'intérieur d'une certaine courbe limite. Il \emph{faut} qu'elle soit holomorphe à l'intérieur de cette courbe limite. Mais je n'ai pu encore démontrer rigoureusement que cette condition soit suffisante.

\ornament

\Folio{226}%
\par\Needspace{13\baselineskip}
\clearpage
\Unit{linear}
\begin{headc}
{\Large SUR LES ÉQUATIONS LINÉAIRES}\\[0.45em]
{\large AUX DIFFÉRENTIELLES ORDINAIRES ET AUX DIFFÉRENCES FINIES}
\end{headc}
\shortline
\begin{headu}
\emph{American Journal of Mathematics}, vol.~VII, p.~1--56\Sic{h226a}, (1885).
\end{headu}
\shortline

\Joined\Unit{lin1}
\begin{headc}
I. --- Étude sommaire des intégrales irrégulières.
\end{headc}

Les résultats que je vais chercher à démontrer dans le présent Mémoire et qui se rapportent tant à certaines équations différentielles linéaires qu'à des équations analognes\Sic{h226b}, mais à différences finies, ont déjà été énoncés les uns dans un Mémoire que j'ai présenté à l'Académie des Sciences pour le concours du Grand Prix des Sciences mathématiques le $1^{\mathrm{er}}$ juin 1880 et qui est resté inédit, les autres dans une communication verbale faite à la Société mathématique de France en novembre 1882 et dans une note insérée aux \emph{Comptes rendus de l'Académie des Sciences} le 5 mars 1883.

Soit
\[
\tag{1}
\mathrm{P}_n\frac{d^ny}{dx^n}+\mathrm{P}_{n-1}\frac{d^{n-1}y}{dx^{n-1}}+\cdots+\mathrm{P}_1\frac{dy}{dx}+\mathrm{P}_0y=0
\]
une équation différentielle linéaire où les coefficients $\mathrm{P}$ seront des polynomes en $x$ que je supposerai tous de même degré, à savoir de degré $p$. J'appellerai $\mathrm{A}_i$ le coefficient de $x^p$ dans le polynome $\mathrm{P}_i$.

Nous allons étudier la façon dont se comportent les intégrales de l'équation (1) quand $x$ croît indéfiniment d'une certaine manière, par exemple par valeurs réelles positives. Il reste donc convenu jusqu'à nouvel ordre que $x$ est réel et positif, tandis que les intégrales $y$ et les coefficients des polynomes $\mathrm{P}$ peuvent être imaginaires.

Nous allons avoir à considérer l'équation algébrique
\[
\tag{2}
\mathrm{A}_nz^n+\mathrm{A}_{n-1}z^{n-1}+\cdots+\mathrm{A}_1z+\mathrm{A}_0=0.
\]
\Folio{227}%
Nous supposerons d'abord que cette équation n'a pas de racines multiples, et même qu'elle n'a pas deux racines ayant même partie réelle.

Les méthodes de M. Fuchs ne sont pas applicables au problème qui nous occupe, parce que les intégrales de l'équation (1) sont \emph{irrégulières} dans le voisinage du point $x=\infty$. Il faut donc employer des procédés particuliers.

Nous poserons
\[
\frac{\mathrm{P}_i}{\mathrm{P}_n}=\mathrm{Q}_i,
\qquad
\frac{\mathrm{A}_i}{\mathrm{A}_n}=\mathrm{B}_i
\]
et, supposant d'abord l'équation (1) du deuxième ordre, nous l'écrirons
\[
\frac{d^2y}{dx^2}+\mathrm{Q}_1\frac{dy}{dx}+\mathrm{Q}_0y=0.
\]
Posons
\[
y=e^{\int u\,dx},
\]
l'équation différentielle deviendra
\[
\frac{du}{dx}+u^2+\mathrm{Q}_1u+\mathrm{Q}_0=0.
\]
Je dis que quand $x$ croîtra indéfiniment, $u$ tendra vers une des racines de l'équation (2). Soient en effet $\alpha$ et $\beta$ les deux racines de cette équation, de telle sorte que
\[
(z-\alpha)(z-\beta)=z^2+\mathrm{B}_1z+\mathrm{B}_0
\]
et que la partie réelle de $\alpha$ soit plus grande que celle de $\beta$.

Soit
\[
\mathrm{V}=v+iv'=\log(u-\alpha)-\log(u-\beta).
\]
Il viendra
\[
\frac{d\mathrm{V}}{dx}=(\beta-\alpha)\frac{u^2+\mathrm{Q}_1u+\mathrm{Q}_0}{u^2+\mathrm{B}_1u+\mathrm{B}_0}.
\]
Nous allons étudier le signe de la partie réelle de $\dfrac{d\mathrm{V}}{dx}$, c'est-à-dire de $\dfrac{dv}{dx}$.

Si l'on donne à $x$ une valeur très grande, les différences $\mathrm{Q}_1-\mathrm{B}_1$ et $\mathrm{Q}_0-\mathrm{B}_0$ sont très petites de l'ordre de $\dfrac1x$. Cela posé, on peut démontrer successivement les résultats suivants.

Supposons que $\mathrm{Q}_1-\mathrm{B}_1$ et $\mathrm{Q}_0-\mathrm{B}_0$ aient des valeurs \emph{données} suffisamment petites, et soit K un nombre donné positif. On peut trouver deux nombres $\varepsilon$ et $\varepsilon_1$ tels que toutes les fois que
\[
|u-\alpha|>\varepsilon,
\qquad
|u-\beta|>\varepsilon_1
\]
\Folio{228}%
on ait également
\[
\tag{3}
\left|\frac{u(\mathrm{Q}_1-\mathrm{B}_1)+(\mathrm{Q}_0-\mathrm{B}_0)}{u^2+\mathrm{B}_1u+\mathrm{B}_0}\right|<\mathrm{K}.
\]
De plus lorsque $\mathrm{Q}_1-\mathrm{B}_1$ et $\mathrm{Q}_0-\mathrm{B}_0$ tendront simultanément vers zéro, K ne variant pas, $\varepsilon$ et $\varepsilon_1$ tendront aussi simultanément vers zéro.

En second lieu, on peut toujours trouver un nombre K assez petit pour que $\dfrac{dv}{dx}$ soit négatif comme la partie réelle de $(\beta-\alpha)$, lorsque l'inégalité (3) a lieu. Il suffit pour cela que l'on ait
\[
\mathrm{K}<\cos[\arg(\alpha-\beta)].
\]
Enfin on peut trouver deux nombres $k$ et $k_1$ tels que les inégalités
\[
|u-\alpha|<\varepsilon,
\qquad
|u-\beta|<\varepsilon_1\Sic{h228a}
\]
aient lieu toutes les fois que $v$ est compris entre $k$ et $-k_1$.

On conclut de tout cela que si $x$ est suffisamment grand, il existe deux nombres $k$ et $k_1$ tels que $\dfrac{dv}{dx}$ soit négatif toutes les fois que $v$ est compris entre $k$ et $-k_1$; de plus lorsque $x$ croît constamment et indéfiniment, $k$ et $k_1$ croissent aussi constamment et indéfiniment.

Supposons que pour une valeur donnée de $x$, $v$ ait une certaine valeur initiale comprise entre $k$ et $-k_1$, on est certain que $v$ va décroître tant qu'il sera supérieur à $-k_1$, et que, si après avoir décru, il arrive qu'il croisse de nouveau, il ne pourra jamais en tout cas redevenir supérieur à $-k_1$.

Soit $\mathrm{M}(h)$ la plus grande valeur que puisse prendre $v$ quand $x$ varie de $h$ à $+\infty$. Lorsque $h$ croîtra, $\mathrm{M}(h)$ décroîtra ou du moins ne pourra jamais croître. Donc quand $h$ grandira indéfiniment, $\mathrm{M}(h)$ tendra vers une limite, \emph{finie ou infinie}, que j'appellerai $\mathrm{M}$. Si $\mathrm{M}=-\infty$, on est certain que $v$ tend vers $-\infty$; tandis que si $\mathrm{M}$ était fini, il pourrait arriver ou bien que $v$ tendît vers la limite $\mathrm{M}$, ou que $v$ ne tendît vers aucune limite. Dans le cas qui nous occupe on vient de voir qu'on peut prendre $h$ assez grand pour que l'on ait
\[
\mathrm{M}(h)<-k_1,
\]
d'où
\[
\mathrm{M}<-k_1.
\]
Mais nous pouvons prendre $x$ assez grand pour que $k_1$ soit aussi grand que l'on veut. On a donc
\[
\mathrm{M}=-\infty
\]
ou
\[
\lim v=-\infty,
\qquad
\lim u=\alpha.
\]
\begin{flushright}C. Q. F. D.\end{flushright}

\Folio{229}%
Le raisonnement précédent n'est en défaut que si la valeur initiale de $v$ n'est pas comprise entre $k$ et $-k_1$. Mais nous avons choisi arbitrairement la valeur initiale de $x$, nous aurions pu prendre tout aussi bien une valeur quelconque de cette variable. Pour que le raisonnement soit en défaut, il faut donc que, quel que soit $x$, $v$ soit plus grand que $k$ ou plus petit que $-k_1$. Or quand $x$ tend vers l'infini, il en est de même de $k$ et de $k_1$. Donc $v$ tend aussi vers $\pm\infty$. Donc $u$ tend vers $\beta$ ou vers $\alpha$. En résumé, la limite de $u$ est en général $\alpha$, mais pour une intégrale particulière, elle peut être égale à $\beta$.

Faisons encore le raisonnement pour les équations du troisième ordre. L'équation
\[
\frac{d^3y}{dx^3}+\mathrm{Q}_2\frac{d^2y}{dx^2}+\mathrm{Q}_1\frac{dy}{dx}+\mathrm{Q}_0y=0
\]
peut s'écrire
\[
\tag{4}
\frac{d^2u}{dx^2}+\frac{du}{dx}(3u+\mathrm{Q}_2)+u^3+\mathrm{Q}_2u^2+\mathrm{Q}_1u+\mathrm{Q}_0=0.
\]
Soient $\alpha$, $\beta$, $\gamma$ les trois racines de l'équation (2) rangées par ordre de parties réelles décroissantes. Nous considérerons à côté de l'équation (4) l'équation
\[
\tag{4\,\textit{bis}}
\frac{d^2v}{dx^2}+\frac{dv}{dx}(3v+\mathrm{B}_2)+v^3+\mathrm{B}_2v^2+\mathrm{B}_1v+\mathrm{B}_0=0,
\]
dont l'intégrale générale est
\[
v=\frac{\lambda\alpha e^{\alpha x}+\mu\beta e^{\beta x}+\nu\gamma e^{\gamma x}}{\lambda e^{\alpha x}+\mu e^{\beta x}+\nu e^{\gamma x}},
\]
$\lambda$, $\mu$, $\nu$ étant les constantes introduites par l'intégration. Nous allons chercher une fonction réelle des parties réelles et imaginaires de $v$ et de $\dfrac{dv}{dx}$ choisie de telle sorte que sa dérivée soit toujours négative. Nous considérerons ensuite une fonction formée de la même manière avec les parties réelles et imaginaires de $u$ et de $\dfrac{du}{dx}$, et nous reconnaîtrons que la dérivée de cette nouvelle fonction sera aussi toujours négative pourvu que la fonction elle-même soit comprise entre deux limites données, lesquelles limites tendent respectivement vers $\pm\infty$, quand $x$ tend vers $+\infty$. La méthode que nous suivrons sera donc de tout point semblable à celle que nous avons employée pour le cas du deuxième ordre.

La fonction que nous cherchons à former dépend de $u$ et de $\dfrac{du}{dx}$ et par conséquent de $y$, de $\dfrac{dy}{dx}$ et de $\dfrac{d^2y}{dx^2}$. Il y a avantage à introduire directement ces éléments.

Employons, pour abréger, la notation de Lagrange de façon que $y'$ désigne
\Folio{230}%
$\dfrac{dy}{dx}$ et que $y''$ désigne $\dfrac{d^2y}{dx^2}$, et posons
\[
\begin{aligned}
y&=\mathrm{X}+\mathrm{Y}+\mathrm{Z},\\
y'&=\alpha \mathrm{X}+\beta \mathrm{Y}+\gamma \mathrm{Z},\\
y''&=\alpha^2\mathrm{X}+\beta^2\mathrm{Y}+\gamma^2\mathrm{Z}.
\end{aligned}
\]
La différenciation nous donnera
\[
\begin{aligned}
y'&=\mathrm{X}'+\mathrm{Y}'+\mathrm{Z}',\\
y''&=\alpha \mathrm{X}'+\beta \mathrm{Y}'+\gamma \mathrm{Z}',\\
-\mathrm{Q}_2y''-\mathrm{Q}_1y'-\mathrm{Q}_0y&=\alpha^2\mathrm{X}'+\beta^2\mathrm{Y}'+\gamma^2\mathrm{Z}'.
\end{aligned}
\]
Posons encore
\[
\begin{aligned}
\alpha^3+\mathrm{Q}_2\alpha^2+\mathrm{Q}_1\alpha+\mathrm{Q}_0&=\mathrm{A}(\alpha-\beta)(\alpha-\gamma),\\
\beta^3+\mathrm{Q}_2\beta^2+\mathrm{Q}_1\beta+\mathrm{Q}_0&=\mathrm{B}(\beta-\alpha)(\beta-\gamma),\\
\gamma^3+\mathrm{Q}_2\gamma^2+\mathrm{Q}_1\gamma+\mathrm{Q}_0&=\mathrm{C}(\gamma-\alpha)(\gamma-\beta),
\end{aligned}
\]
il viendra
\[
\begin{aligned}
\mathrm{X}'&=\alpha \mathrm{X}-(\mathrm{AX}+\mathrm{BY}+\mathrm{CZ}),\\
\mathrm{Y}'&=\beta \mathrm{Y}-(\mathrm{AX}+\mathrm{BY}+\mathrm{CZ}),\\
\mathrm{Z}'&=\gamma \mathrm{Z}-(\mathrm{AX}+\mathrm{BY}+\mathrm{CZ}).
\end{aligned}
\]
On a alors
\[
\frac{d}{dx}\log\frac{\mathrm{Y}}{\mathrm{X}}
=\beta-\alpha+\mathrm{A}-\mathrm{B}-\mathrm{A}\frac{\mathrm{X}}{\mathrm{Y}}+\mathrm{B}\frac{\mathrm{Y}}{\mathrm{X}}+\mathrm{C}\left(\frac{\mathrm{Z}}{\mathrm{X}}-\frac{\mathrm{Z}}{\mathrm{Y}}\right)
=\beta-\alpha+\Delta,
\]
avec des expressions analogues pour les dérivées logarithmiques de $\dfrac{\mathrm{Z}}{\mathrm{X}}$ et de $\dfrac{\mathrm{Z}}{\mathrm{Y}}$.

Lorsque $x$ croît indéfiniment, A, B et C et par conséquent le terme complémentaire $\Delta$ tendent vers zéro. La variable $x$ ayant une valeur donnée suffisamment grande, on peut trouver un nombre positif $\varepsilon$ tel que l'expression
\[
(|\mathrm{A}|+|\mathrm{B}|+|\mathrm{C}|)\left(1+\frac2\varepsilon\right)
\]
soit plus petite que la partie réelle de $\alpha-\beta$ et que celle de $\beta-\gamma$. Si alors les valeurs absolues
\[
\left|\frac{\mathrm{X}}{\mathrm{Y}}\right|,
\left|\frac{\mathrm{Y}}{\mathrm{X}}\right|,
\left|\frac{\mathrm{X}}{\mathrm{Z}}\right|,
\left|\frac{\mathrm{Z}}{\mathrm{X}}\right|,
\left|\frac{\mathrm{Y}}{\mathrm{Z}}\right|,
\left|\frac{\mathrm{Z}}{\mathrm{Y}}\right|
\]
sont simultanément plus grandes que $\varepsilon$, on aura
\[
|\Delta|<(|\mathrm{A}|+|\mathrm{B}|+|\mathrm{C}|)\left(1+\frac2\varepsilon\right),
\]
et par conséquent, les dérivées logarithmiques de $\dfrac{\mathrm{Y}}{\mathrm{X}}$, de $\dfrac{\mathrm{Z}}{\mathrm{Y}}$ et de $\dfrac{\mathrm{Z}}{\mathrm{X}}$ auront leurs parties réelles négatives, de sorte que
\[
\frac{d}{dx}\log\left|\frac{\mathrm{Y}}{\mathrm{X}}\right|<0,
\qquad
\frac{d}{dx}\log\left|\frac{\mathrm{Z}}{\mathrm{X}}\right|<0,
\qquad
\frac{d}{dx}\log\left|\frac{\mathrm{Z}}{\mathrm{Y}}\right|<0.
\]
\Folio{231}%
De plus lorsque $x$ croîtra indéfiniment, $\varepsilon$ tendra vers zéro. Ajoutons d'ailleurs que la dérivée logarithmique de $\left|\dfrac{\mathrm{Y}}{\mathrm{X}}\right|$ reste négative quand même $\left|\dfrac{\mathrm{Z}}{\mathrm{X}}\right|$ ou $\left|\dfrac{\mathrm{Z}}{\mathrm{Y}}\right|$ seraient plus petits que $\varepsilon$. De même on aura
\[
\frac{d}{dx}\log\left|\frac{\mathrm{Z}}{\mathrm{X}}\right|<0,
\qquad\text{même si }\left|\frac{\mathrm{Y}}{\mathrm{Z}}\right|\text{ ou }\left|\frac{\mathrm{Y}}{\mathrm{X}}\right|<\varepsilon,
\]
\[
\frac{d}{dx}\log\left|\frac{\mathrm{Z}}{\mathrm{Y}}\right|<0,
\qquad\text{même si }\left|\frac{\mathrm{X}}{\mathrm{Z}}\right|\text{ ou }\left|\frac{\mathrm{X}}{\mathrm{Y}}\right|<\varepsilon.
\]

Soit maintenant H la plus grande des deux quantités $\left|\dfrac{\mathrm{Y}}{\mathrm{X}}\right|$ et $\left|\dfrac{\mathrm{Z}}{\mathrm{X}}\right|$. Quelle est la condition pour que H soit une fonction décroissante de $x$? Je dis qu'il suffit que H soit compris entre $\varepsilon$ et $\dfrac1\varepsilon$, $\varepsilon$ étant bien entendu supposé plus petit que 1.

En effet nous pouvons faire deux hypothèses:
\[
\begin{array}{rl}
1^\circ& \mathrm{H}=\left|\dfrac{\mathrm{Y}}{\mathrm{X}}\right|>\left|\dfrac{\mathrm{Z}}{\mathrm{X}}\right|;
\end{array}
\]
on a alors
\[
\left|\frac{\mathrm{Y}}{\mathrm{X}}\right|>\varepsilon,
\qquad
\left|\frac{\mathrm{X}}{\mathrm{Z}}\right|>\left|\frac{\mathrm{X}}{\mathrm{Y}}\right|>\varepsilon,
\qquad
\left|\frac{\mathrm{Y}}{\mathrm{Z}}\right|>1>\varepsilon,
\]
et par conséquent
\[
\frac{d\mathrm{H}}{dx}=\frac{d}{dx}\left|\frac{\mathrm{Y}}{\mathrm{X}}\right|<0.
\]
\begin{flushright}C. Q. F. D.\end{flushright}
\[
\begin{array}{rl}
2^\circ& \mathrm{H}=\left|\dfrac{\mathrm{Z}}{\mathrm{X}}\right|>\left|\dfrac{\mathrm{Y}}{\mathrm{X}}\right|;
\end{array}
\]
on a
\[
\left|\frac{\mathrm{Z}}{\mathrm{X}}\right|>\varepsilon,
\qquad
\left|\frac{\mathrm{Z}}{\mathrm{Y}}\right|>1>\varepsilon,
\qquad
\left|\frac{\mathrm{X}}{\mathrm{Y}}\right|>\left|\frac{\mathrm{X}}{\mathrm{Z}}\right|>\varepsilon,
\]
et par conséquent
\[
\frac{d\mathrm{H}}{dx}=\frac{d}{dx}\left|\frac{\mathrm{Z}}{\mathrm{X}}\right|<0.
\]
\begin{flushright}C. Q. F. D.\end{flushright}
Ainsi H décroît toutes les fois qu'il est compris entre $\varepsilon$ et $\dfrac1\varepsilon$. Or pour $x=\infty$ on a
\[
\lim\varepsilon=0.
\]
Donc on a aussi
\[
\lim \mathrm{H}=0,
\qquad
\lim\frac{\mathrm{Y}}{\mathrm{X}}=0,
\qquad
\lim\frac{\mathrm{Z}}{\mathrm{X}}=0,
\]
d'où l'on déduit aisément
\[
\lim u=\lim\frac{y'}{y}=\alpha.
\]
\begin{flushright}C. Q. F. D.\end{flushright}

Il n'y aurait d'exception que si H restait constamment supérieur à $\dfrac1\varepsilon$, auquel
\Folio{232}%
cas sa
limite serait infinie. Dans ce cas, on a toujours
\[
\left|\frac{\mathrm{Z}}{\mathrm{X}}\right|>\varepsilon,
\qquad
\left|\frac{\mathrm{Y}}{\mathrm{X}}\right|>\varepsilon,
\]
toutes les fois que $\left|\dfrac{\mathrm{Z}}{\mathrm{Y}}\right|$ est compris entre $\varepsilon$ et $\dfrac1\varepsilon$. En effet il vient, ou bien
\[
\mathrm{H}=\left|\frac{\mathrm{Y}}{\mathrm{X}}\right|>\frac1\varepsilon>\varepsilon,
\qquad
\left|\frac{\mathrm{Z}}{\mathrm{Y}}\right|>\varepsilon,
\qquad
\left|\frac{\mathrm{Y}}{\mathrm{Z}}\right|>\varepsilon,
\]
d'où
\[
\left|\frac{\mathrm{Z}}{\mathrm{X}}\right|=\left|\frac{\mathrm{Z}}{\mathrm{Y}}\right|\left|\frac{\mathrm{Y}}{\mathrm{X}}\right|>1>\varepsilon,
\]
ou bien
\[
\mathrm{H}=\left|\frac{\mathrm{Z}}{\mathrm{X}}\right|>\frac1\varepsilon>\varepsilon,
\qquad
\left|\frac{\mathrm{Z}}{\mathrm{Y}}\right|>\varepsilon,
\qquad
\left|\frac{\mathrm{Y}}{\mathrm{Z}}\right|>\varepsilon,
\]
d'où
\[
\left|\frac{\mathrm{Y}}{\mathrm{X}}\right|=\left|\frac{\mathrm{Y}}{\mathrm{Z}}\right|\left|\frac{\mathrm{Z}}{\mathrm{X}}\right|>1>\varepsilon.
\]
D'où l'on doit conclure que la fonction $\left|\dfrac{\mathrm{Z}}{\mathrm{Y}}\right|$ est décroissante toutes les fois qu'elle est comprise entre $\varepsilon$ et $\dfrac1\varepsilon$; il en résulte, comme nous l'avons fait voir plusieurs fois, que cette fonction tend \emph{en général} vers zéro, et qu'elle peut aussi, \emph{mais exceptionnellement}, tendre vers l'infini. Dans le premier cas on a
\[
\lim u=\beta,
\]
dans le second
\[
\lim u=\gamma.
\]
\begin{flushright}C. Q. F. D.\end{flushright}

Il n'est pas besoin d'insister pour faire comprendre que ce raisonnement est applicable à une équation d'ordre quelconque. Dans tous les cas la limite de la dérivée logarithmique de $y$ est une des racines de l'équation (2).

De ce que la limite de $\dfrac{y'}{y}$ est égale à un nombre fini et déterminé $\alpha$, il ne s'ensuit pas forcément que $\dfrac{y}{e^{ax}}$\Sic{h232a} tende vers une limite finie et déterminée; car si l'on avait par exemple $y=xe^{ax}$\Sic{h232a} il viendrait
\[
\lim\frac{y'}{y}=\alpha,
\qquad
\lim\frac{y}{e^{\alpha x}}=\infty.
\]
Ce n'est que dans un paragraphe ultérieur que nous démontrerons que la limite $\dfrac{y}{x^m e^{\alpha x}}$ est en général finie et déterminée.

Pour le moment supposons que $x$ tende vers l'infini de façon que l'on ait
\[
x=\rho\lambda,
\qquad
\lambda=e^{i\omega},
\]
$\rho$
\Folio{233}%
croissant indéfiniment par valeurs réelles positives et $\lambda$ étant une quantité constante d'argument $\omega$, et de module 1. Il est facile de ramener ce cas au précédent.

En effet l'équation (1) devient
\[
\tag{1\,\textit{bis}}
\frac{\mathrm{P}_n}{\lambda^n}\frac{d^ny}{d\rho^n}+\frac{\mathrm{P}_{n-1}}{\lambda^{n-1}}\frac{d^{n-1}y}{d\rho^{n-1}}+\cdots+\frac{\mathrm{P}_1}{\lambda}\frac{dy}{d\rho}+\mathrm{P}_0y=0,
\]
où la nouvelle variable $\rho$ croît indéfiniment par valeurs réelles positives.

L'équation (2) relative à la nouvelle variable et à la nouvelle équation (1\,\textit{bis}) s'écrit
\[
\tag{2\,\textit{bis}}
\mathrm{A}_nz^n+\mathrm{A}_{n-1}\lambda z^{n-1}+\cdots+\mathrm{A}_1\lambda^{n-1}z+\mathrm{A}_0\lambda^n=0,
\]
et si les racines de l'équation (2) étaient
\[
\tag{5}
\alpha_1,\ \alpha_2,\ \ldots,\ \alpha_n,
\]
celles de l'équation (2\,\textit{bis}) sont
\[
\alpha_1\lambda,\ \alpha_2\lambda,\ \ldots,\ \alpha_n\lambda.
\]
Lorsque $x$ croissait par valeurs positives, nous avions
\[
\tag{6}
\frac{dy}{y\,dx}=\alpha_i,
\]
$\alpha_i$ étant l'une des racines de (5). De même ici nous aurons
\[
\frac{dy}{y\,d\rho}=\alpha_k\lambda,
\]
$\alpha_k$ étant encore une des racines (5); d'où
\[
\tag{6\,\textit{bis}}
\frac{dy}{y\,dx}=\alpha_k.
\]
Mais il y a toutefois une différence entre le cas de l'équation (6) et celui de l'équation (6\,\textit{bis}). Lorsque $x$ varie par valeurs positives, la limite $\alpha_i$ de $\dfrac{dy}{y\,dx}$ est, \emph{en général}, et en laissant de côté les cas exceptionnels dont il a été question plus haut, celle des racines de l'équation (5) dont la partie réelle est la plus grande. Si au contraire $x=\rho\lambda$ la limite $\alpha_k$ de $\dfrac{dy}{y\,dx}$ sera, en \emph{général}, celle des racines de l'équation (5) qui est telle que la partie réelle de $\alpha_k\lambda$ soit aussi grande que possible.

Nous avons supposé au début de ce paragraphe que l'équation (2) n'a pas
de
\Folio{234}%
racines multiples et qu'elle n'a pas non plus deux racines ayant même partie réelle. Voyons cependant ce qui arriverait si cette équation avait deux racines ayant même partie réelle.

En premier lieu supposons que ces deux racines ne soient pas celles dont la partie réelle est la plus grande. En particulier, dans le cas du troisième ordre, où nous avons appelé les trois racines en question $\alpha$, $\beta$, et $\gamma$, supposons que la partie réelle de $\alpha$ soit plus grande que celle de $\beta$ et $\gamma$, la partie réelle de $\beta$ étant égale à celle de $\gamma$. En se reportant au raisonnement qui précède, on verrait que $y$ étant l'intégrale \emph{générale} de l'équation (1), le rapport
\[
u=\frac{dy}{y\,dx}
\]
a encore pour limite $\alpha$ et que le raisonnement ne se trouve en défaut que dans les cas exceptionnels dont il a été question plus haut (quand la valeur initiale de H est plus grande que $\dfrac1\varepsilon$) et par conséquent pour certaines intégrales particulières de l'équation (1).

En second lieu, si l'équation (2) n'a pas de racines multiples, l'équation (2\textsuperscript{\emph{bis}}) n'aura deux racines ayant même partie réelle que pour certaines valeurs particulières de $\lambda$ et par conséquent la difficulté dont nous parlons ici ne se présentera que pour certaines valeurs \emph{exceptionnelles} de l'argument $\omega$ de $x$.

Reste le cas où l'équation (2) a des racines multiples. Reprenons le cas du troisième ordre où les racines sont $\alpha$, $\beta$ et $\gamma$, et supposons $\alpha=\beta$. Si l'on voulait répéter le raisonnement que nous avons fait en supposant les trois racines distinctes, on poserait
\[
\begin{aligned}
y&=\mathrm{X}+\mathrm{Y}+\mathrm{Z},\\
y'&=\alpha \mathrm{X}+\mathrm{Y}\left(\alpha+\frac1x\right)+\gamma \mathrm{Z},\\
y''&=\alpha^2\mathrm{X}+\mathrm{Y}\left(\alpha^2+\frac{2\alpha}{x}\right)+\gamma^2\mathrm{Z},
\end{aligned}
\]
et l'on reconnaîtrait que la limite de $\dfrac{y'}{y}$ est égale à $\alpha$ en général, et, pour une certaine intégrale particulière, à $\gamma$.

Nous pouvons d'ailleurs embrasser tous ces cas particuliers dans le résultat suivant qui ne comporte aucune exception et dont nous ferons usage plus tard.

Supposons que $x$ tende vers l'infini par valeurs réelles positives. Soit $a$ un nombre dont la partie réelle soit supérieure à celles de toutes les
racines de
\Folio{235}%
l'équation (2). On aura
\[
\lim ye^{-ax}=0.
\]
$y$ étant une quelconque des intégrales de l'équation (1).

On peut alors trouver deux nombres $b$ et $c$ tels que la partie réelle de $b$ soit plus petite que celle de $a$ et plus grande que celle de $c$, et que la partie réelle de $c$ soit supérieure à celles de toutes les racines de l'équation (2).

Cela posé, considérons l'équation différentielle d'ordre $n+1$
\[
\tag{1\textsuperscript{\emph{ter}}}
\sum c\mathrm{P}_k\frac{d^ky}{dx^k}-\sum \mathrm{P}_k\frac{d^{k+1}y}{dx^{k+1}}=0.
\]
Cette équation admet toutes les intégrales de l'équation (1) et en outre l'intégrale $e^{cx}$ de sorte que son intégrale générale s'écrit
\[
\lambda e^{cx}+y_1,
\]
$\lambda$ étant une constante arbitraire et $y_1$ l'intégrale générale de l'équation (1).

L'équation (2) relative à l'équation (1\textsuperscript{\emph{ter}}) s'écrit
\[
\tag{2\textsuperscript{\emph{ter}}}
(z-c)\sum \mathrm{A}_kz^k=0,
\]
et admet les même\Sic{h235a} racines que l'équation (2), plus la racine $c$ dont la partie réelle est plus grande que celle de toutes les autres.

Il en résulte que l'expression $\dfrac{y'}{y}$ a pour limite $c$, lorsque $y$ est l'intégrale générale de l'équation (1\textsuperscript{\emph{ter}}).

Il y a exception toutefois pour certaines intégrales particulières de cette équation. Ces intégrales exceptionnelles ne sont autres d'ailleurs que les intégrales de l'équation (1) elle-même.

De là on peut conclure qu'à partir d'une certaine valeur $x_0$ de $x$ on a
\[
\text{partie réelle de }\frac{y'}{y}<b,
\]
on déduit de là
\[
|y|<|y_0e^{b(x-x_0)}|,
\]
$y_0$ étant la valeur de $y$ pour $x=x_0$, ou bien
\[
|ye^{-ax}|<|y_0e^{-bx_0}|\,|e^{(b-a)x}|,
\]
la partie réelle de $(b-a)$ étant négative, la limite du second membre est nulle, on a donc
\[
\lim ye^{-ax}=0.
\]
Ce résultat ne paraît d'abord s'appliquer qu'aux intégrales qui sont telles que $\dfrac{y'}{y}$ tend vers $c$, et ne pas subsister pour les intégrales exceptionnelles de l'équation (1\textsuperscript{\emph{ter}}), à savoir les intégrales de l'équation (1). Mais une pareille intégrale peut toujours être regardée comme la différence de deux intégrales non exceptionnelles. Le résultat subsiste donc pour une intégrale quelconque de l'équation (1).
\begin{flushright}C. Q. F. D.\end{flushright}

Si
\[
x=\rho\lambda
\]
et que $\rho$ tende vers l'infini par valeurs réelles positives; si $a$ est un nombre tel que la partie réelle de $a\lambda$ soit plus grande que la partie réelle d'une racine quelconque de l'équation (2) multipliée par $\lambda$, on a encore
\[
\lim ye^{-ax}=0.
\]

Il est à remarquer que dans tout ce qui précède nous ne nous sommes nullement appuyés sur ce que les coefficients P de l'équation (1) sont des polynomes en $x$. Les résultats énoncés plus haut subsistent donc pourvu que les rapports
\[
\frac{\mathrm{P}_{n-1}}{\mathrm{P}_n},\quad
\frac{\mathrm{P}_{n-2}}{\mathrm{P}_n},\quad
\ldots,\quad
\frac{\mathrm{P}_1}{\mathrm{P}_n},\quad
\frac{\mathrm{P}_0}{\mathrm{P}_n}
\]
tendent vers des valeurs finies et déterminées quand $x$ croît indéfiniment.

Nous avons supposé d'autre part que les polynomes P étaient tous de même degré. Les résultats subsisteraient encore si un ou plusieurs des polynomes
\[
\mathrm{P}_{n-1},\quad \mathrm{P}_{n-2},\quad \ldots,\quad \mathrm{P}_1,\quad \mathrm{P}_0
\]
étaient de degré inférieur à $p$, $\mathrm{P}_n$ restant de degré $p$. Mais il n'en serait plus de même si le degré de $\mathrm{P}_n$ était inférieur à celui d'un quelconque des autres polynomes. Dans ce cas, l'équation (1) rentrerait dans un autre type d'équations linéaires que nous étudierons plus loin.

\par\Needspace{9\baselineskip}
\Unit{finite}
\Folio{236}%
\begin{headc}
II. --- Équations aux différences finies.
\end{headc}

Avant de poursuivre les conséquences des résultats précédents, nous allons étendre ces résultats aux équations à différences finies de la forme suivante :
\[
\tag{1}
\mathrm{P}_ku_{n+k}+\mathrm{P}_{k-1}u_{n+k-1}+\cdots+\mathrm{P}_1u_{n+1}+\mathrm{P}_0u_n=0,
\]
les coefficients $\mathrm{P}$ étant des polynomes d'ordre $p$ par rapport au rang $n$ de la
\Folio{237}%
fonction $u_n$. Il est aisé de voir l'analogie de cette équation avec les équations linéaires que nous avons envisagées dans le paragraphe précédent ; car si l'on pose
\[
\Delta u_n=u_{n+1}-u_n,\qquad
\Delta^2u_n=\Delta u_{n+1}-\Delta u_n,\qquad \ldots,
\]
l'équation (1) s'écrira
\[
\mathrm{R}_k\Delta^ku_n+\mathrm{R}_{k-1}\Delta^{k-1}u_n+\cdots+\mathrm{R}_1\Delta u_n+\mathrm{R}_0u_n=0,
\]
les coefficients $\mathrm{R}$ étant des polynomes entiers en $n$.

Nous appellerons $\mathrm{A}_i$ le coefficient de $n^p$ dans le polynome $\mathrm{P}_i$ et nous envisagerons l'équation
\[
\tag{2}
\mathrm{A}_kz^k+\mathrm{A}_{k-1}z^{k-1}+\cdots+\mathrm{A}_1z+\mathrm{A}_0=0.
\]
Posons de plus
\[
\frac{\mathrm{P}_i}{\mathrm{P}_k}=\mathrm{Q}_i,\qquad \frac{\mathrm{A}_i}{\mathrm{A}_k}=\mathrm{B}_i.
\]

Laissant d'abord de côté le cas exceptionnel où l'équation (2) aurait deux racines égales ou deux racines de même module, je vais démontrer le résultat suivant :

Lorsque $n$ tend vers l'infini, le rapport $\dfrac{u_{n+1}}{u_n}$ tend vers une des racines de l'équation (2) et en général vers celle dont le module est le plus grand.

Supposons l'équation du troisième ordre pour fixer les idées, elle s'écrira
\[
u_{n+3}+\mathrm{Q}_2u_{n+2}+\mathrm{Q}_1u_{n+1}+\mathrm{Q}_0u_n=0.
\]
Soient $\alpha$, $\beta$, $\gamma$ les trois racines de l'équation (2) rangées par ordre de module décroissant. Posons
\[
\begin{aligned}
u_n&=\mathrm{X}_n+\mathrm{Y}_n+\mathrm{Z}_n,\\
u_{n+1}&=\alpha \mathrm{X}_n+\beta \mathrm{Y}_n+\gamma \mathrm{Z}_n,\\
u_{n+2}&=\alpha^2\mathrm{X}_n+\beta^2\mathrm{Y}_n+\gamma^2\mathrm{Z}_n,
\end{aligned}
\]
on en conclut
\[
\begin{aligned}
u_{n+1}&=\mathrm{X}_{n+1}+\mathrm{Y}_{n+1}+\mathrm{Z}_{n+1},\\
u_{n+2}&=\alpha \mathrm{X}_{n+1}+\beta \mathrm{Y}_{n+1}+\gamma \mathrm{Z}_{n+1},\\
u_{n+3}&=\alpha^2\mathrm{X}_{n+1}+\beta^2\mathrm{Y}_{n+1}+\gamma^2\mathrm{Z}_{n+1}.
\end{aligned}
\]
Posons encore
\[
\begin{aligned}
\alpha^3+\mathrm{Q}_2\alpha^2+\mathrm{Q}_1\alpha+\mathrm{Q}_0&=\mathrm{A}(\alpha-\beta)(\alpha-\gamma),\\
\beta^3+\mathrm{Q}_2\beta^2+\mathrm{Q}_1\beta+\mathrm{Q}_0&=\mathrm{B}(\beta-\alpha)(\beta-\gamma),\\
\gamma^3+\mathrm{Q}_2\gamma^2+\mathrm{Q}_1\gamma+\mathrm{Q}_0&=\mathrm{C}(\gamma-\alpha)(\gamma-\beta).
\end{aligned}
\]
\Folio{238}%
Il viendra
\[
\begin{aligned}
\mathrm{X}_{n+1}&=\alpha \mathrm{X}_n-(\mathrm{A}\mathrm{X}_n+\mathrm{B}\mathrm{Y}_n+\mathrm{C}\mathrm{Z}_n),\\
\mathrm{Y}_{n+1}&=\beta \mathrm{Y}_n-(\mathrm{A}\mathrm{X}_n+\mathrm{B}\mathrm{Y}_n+\mathrm{C}\mathrm{Z}_n),\\
\mathrm{Z}_{n+1}&=\gamma \mathrm{Z}_n-(\mathrm{A}\mathrm{X}_n+\mathrm{B}\mathrm{Y}_n+\mathrm{C}\mathrm{Z}_n).
\end{aligned}
\]
On tire de là
\[
\frac{\mathrm{Y}_{n+1}}{\mathrm{X}_{n+1}}\frac{\mathrm{X}_n}{\mathrm{Y}_n}
=\frac{\beta-\left(\mathrm{A}\frac{\mathrm{X}_n}{\mathrm{Y}_n}+\mathrm{B}+\mathrm{C}\frac{\mathrm{Z}_n}{\mathrm{Y}_n}\right)}
       {\alpha-\left(\mathrm{A}+\mathrm{B}\frac{\mathrm{Y}_n}{\mathrm{X}_n}+\mathrm{C}\frac{\mathrm{Z}_n}{\mathrm{X}_n}\right)}
\]
avec des formules analogues pour
\[
\frac{\mathrm{Z}_{n+1}}{\mathrm{X}_{n+1}}\frac{\mathrm{X}_n}{\mathrm{Z}_n}
\quad \text{et} \quad
\frac{\mathrm{Z}_{n+1}}{\mathrm{Y}_{n+1}}\frac{\mathrm{Y}_n}{\mathrm{Z}_n}.
\]

Il résulte de là que l'on peut trouver un nombre $\varepsilon$ tel que
\[
\begin{aligned}
&\text{si}\quad
\left|\frac{\mathrm{X}_n}{\mathrm{Y}_n}\right|,\quad
\left|\frac{\mathrm{Y}_n}{\mathrm{X}_n}\right|,\quad
\left|\frac{\mathrm{X}_n}{\mathrm{Z}_n}\right|
\quad\text{et}\quad
\left|\frac{\mathrm{Y}_n}{\mathrm{Z}_n}\right|>\varepsilon,
&&\text{on ait}\quad
\left|\frac{\mathrm{Y}_{n+1}}{\mathrm{X}_{n+1}}\frac{\mathrm{X}_n}{\mathrm{Y}_n}\right|<1\\
&\text{si}\quad
\left|\frac{\mathrm{X}_n}{\mathrm{Z}_n}\right|,\quad
\left|\frac{\mathrm{Z}_n}{\mathrm{X}_n}\right|,\quad
\left|\frac{\mathrm{X}_n}{\mathrm{Y}_n}\right|
\quad\text{et}\quad
\left|\frac{\mathrm{Z}_n}{\mathrm{Y}_n}\right|>\varepsilon,
&&\text{on ait}\quad
\left|\frac{\mathrm{Z}_{n+1}}{\mathrm{X}_{n+1}}\frac{\mathrm{X}_n}{\mathrm{Z}_n}\right|<1;\\
&\text{si}\quad
\left|\frac{\mathrm{Y}_n}{\mathrm{Z}_n}\right|,\quad
\left|\frac{\mathrm{Z}_n}{\mathrm{Y}_n}\right|,\quad
\left|\frac{\mathrm{Y}_n}{\mathrm{X}_n}\right|
\quad\text{et}\quad
\left|\frac{\mathrm{Z}_n}{\mathrm{X}_n}\right|>\varepsilon,
&&\text{on ait}\quad
\left|\frac{\mathrm{Z}_{n+1}}{\mathrm{Y}_{n+1}}\frac{\mathrm{Y}_n}{\mathrm{Z}_n}\right|<1.
\end{aligned}
\]

D'ailleurs quand $n$ croît indéfiniment, $\mathrm{A}$, $\mathrm{B}$ et $\mathrm{C}$ tendent vers zéro ; il en est de même de $\varepsilon$.

Soit $\mathrm{H}$ la plus grande des deux quantités $\left|\dfrac{\mathrm{Y}_n}{\mathrm{X}_n}\right|$ et $\left|\dfrac{\mathrm{Z}_n}{\mathrm{X}_n}\right|$. Je dis que $\mathrm{H}$ sera une fonction de $n$ qui sera décroissante toutes les fois qu'elle sera comprise entre $\varepsilon$ et $\dfrac{1}{\varepsilon}$.

En effet deux cas peuvent se présenter :
\[
\begin{gathered}
1^\circ\qquad \mathrm{H}=\left|\frac{\mathrm{Y}_n}{\mathrm{X}_n}\right|>\left|\frac{\mathrm{Z}_n}{\mathrm{X}_n}\right|,\\
\left|\frac{\mathrm{X}_n}{\mathrm{Y}_n}\right|=\frac{1}{\mathrm{H}}>\varepsilon,\quad
\left|\frac{\mathrm{Y}_n}{\mathrm{X}_n}\right|>\varepsilon,\quad
\left|\frac{\mathrm{X}_n}{\mathrm{Z}_n}\right|>\left|\frac{\mathrm{X}_n}{\mathrm{Y}_n}\right|>\varepsilon,\quad
\left|\frac{\mathrm{Y}_n}{\mathrm{Z}_n}\right|>1>.
\end{gathered}
\]
Donc $\left|\dfrac{\mathrm{Y}_n}{\mathrm{X}_n}\right|$ et par conséquent $\mathrm{H}$ est décroissant.
\[
\begin{gathered}
2^\circ\qquad \mathrm{H}=\left|\frac{\mathrm{Z}_n}{\mathrm{X}_n}\right|>\left|\frac{\mathrm{Y}_n}{\mathrm{X}_n}\right|,\\
\left|\frac{\mathrm{X}_n}{\mathrm{Y}_n}\right|>\left|\frac{\mathrm{X}_n}{\mathrm{Z}_n}\right|>\varepsilon,\quad
\left|\frac{\mathrm{Z}_n}{\mathrm{X}_n}\right|>\varepsilon,\quad
\left|\frac{\mathrm{Z}_n}{\mathrm{Y}_n}\right|>1>\varepsilon.
\end{gathered}
\]
Donc $\left|\dfrac{\mathrm{Z}_n}{\mathrm{X}_n}\right|$ et par conséquent $\mathrm{H}$ est décroissant.

\Folio{239}%
Il résulte de là que $\mathrm{H}$ tend vers zéro comme nous l'avons fait voir dans le paragraphe précédent, à moins qu'il ne reste constamment supérieur à $\dfrac{1}{\varepsilon}$.

Si $\mathrm{H}$ est constamment supérieur à $\dfrac{1}{\varepsilon}$, je dis que $\left|\dfrac{\mathrm{Z}_n}{\mathrm{Y}_n}\right|$ est une fonction constamment décroissante si elle est comprise entre $\varepsilon$ et $\dfrac{1}{\varepsilon}$. On a alors, en effet :
\par
1\textsuperscript{o} ou bien
\[
\mathrm{H}=\left|\frac{\mathrm{Y}_n}{\mathrm{X}_n}\right|>\frac{1}{\varepsilon}>\varepsilon,\qquad
\left|\frac{\mathrm{Z}_n}{\mathrm{Y}_n}\right|>\varepsilon,\qquad
\left|\frac{\mathrm{Y}_n}{\mathrm{Z}_n}\right|>\varepsilon,
\]
et par conséquent,
\[
\left|\frac{\mathrm{Z}_n}{\mathrm{X}_n}\right|=\left|\frac{\mathrm{Z}_n}{\mathrm{Y}_n}\right|\left|\frac{\mathrm{Y}_n}{\mathrm{X}_n}\right|>1>\varepsilon.
\]
2\textsuperscript{o} ou bien
\[
\mathrm{H}=\left|\frac{\mathrm{Z}_n}{\mathrm{X}_n}\right|>\frac{1}{\varepsilon}>\varepsilon,\qquad
\left|\frac{\mathrm{Z}_n}{\mathrm{Y}_n}\right|>\varepsilon,\qquad
\left|\frac{\mathrm{Y}_n}{\mathrm{Z}_n}\right|>\varepsilon,
\]
et par conséquent,
\[
\left|\frac{\mathrm{Y}_n}{\mathrm{X}_n}\right|=\left|\frac{\mathrm{Y}_n}{\mathrm{Z}_n}\right|\left|\frac{\mathrm{Z}_n}{\mathrm{X}_n}\right|>1>\varepsilon.
\]

Dans l'un et l'autre cas la fonction $\left|\dfrac{\mathrm{Z}_n}{\mathrm{Y}_n}\right|$ est décroissante. On en conclut, en répétant le raisonnement que nous avons déjà fait bien des fois, que $\left|\dfrac{\mathrm{Z}_n}{\mathrm{Y}_n}\right|$ tend vers zéro en général et exceptionnellement vers l'infini.

Il y a donc trois cas possibles :

Premier cas, \emph{général} :
\[
\lim \mathrm{H}=0,\qquad
\lim\left|\frac{\mathrm{Z}_n}{\mathrm{X}_n}\right|=\lim\left|\frac{\mathrm{Y}_n}{\mathrm{X}_n}\right|=0,\qquad
\lim\frac{u_{n+1}}{u_n}=\alpha.
\]

Deuxième cas, \emph{exceptionnel} :
\[
\lim \mathrm{H}=\infty,\qquad
\lim\left|\frac{\mathrm{X}_n}{\mathrm{Y}_n}\right|=\lim\left|\frac{\mathrm{Z}_n}{\mathrm{Y}_n}\right|=0,\qquad
\lim\frac{u_{n+1}}{u_n}=\beta.
\]
Troisième cas, plus exceptionnel encore :
\[
\lim \mathrm{H}=\lim\left|\frac{\mathrm{Z}_n}{\mathrm{Y}_n}\right|=\infty,\qquad
\lim\left|\frac{\mathrm{X}_n}{\mathrm{Z}_n}\right|=\lim\left|\frac{\mathrm{Y}_n}{\mathrm{Z}_n}\right|=0,\qquad
\lim\frac{u_{n+1}}{u_n}=\gamma.
\]

Le même raisonnement s'applique sans difficulté au cas des équations d'ordre supérieur au troisième. Je me bornerai à indiquer ici la marche du raisonnement dans le cas du quatrième ordre.

Soient $\alpha$, $\beta$, $\gamma$, $\delta$ les racines de l'équation (2) rangées par ordre de module décroissant. Nous poserons
\[
u_{n+i}=\alpha^i\mathrm{X}_n+\beta^i\mathrm{Y}_n+\gamma^i\mathrm{Z}_n+\delta^i\mathrm{T}_n
\qquad (i=0,1,2,3).
\]

\Folio{240}%
Nous démontrerons ensuite qu'il existe un nombre $\varepsilon$ tendant vers zéro avec $\dfrac{1}{x}$\Sic{h240a} et jouissant des propriétés suivantes :

1\textsuperscript{o} La fonction $\left|\dfrac{\mathrm{Y}_n}{\mathrm{X}_n}\right|$ ou $\left|\dfrac{\mathrm{Y}}{\mathrm{X}}\right|$, en supprimant l'indice $n$ pour abréger, est décroissante toutes les fois que $\left|\dfrac{\mathrm{Y}}{\mathrm{X}}\right|$, $\left|\dfrac{\mathrm{X}}{\mathrm{Y}}\right|$, $\left|\dfrac{\mathrm{X}}{\mathrm{Z}}\right|$, $\left|\dfrac{\mathrm{X}}{\mathrm{T}}\right|$, $\left|\dfrac{\mathrm{Y}}{\mathrm{Z}}\right|$, $\left|\dfrac{\mathrm{Y}}{\mathrm{T}}\right|$ sont plus grands que $\varepsilon$.

2\textsuperscript{o} Il en est de même de $\left|\dfrac{\mathrm{Z}}{\mathrm{X}}\right|$ toutes les fois que $\left|\dfrac{\mathrm{Z}}{\mathrm{X}}\right|$, $\left|\dfrac{\mathrm{X}}{\mathrm{Z}}\right|$, $\left|\dfrac{\mathrm{X}}{\mathrm{Y}}\right|$, $\left|\dfrac{\mathrm{X}}{\mathrm{T}}\right|$, $\left|\dfrac{\mathrm{Z}}{\mathrm{Y}}\right|$, $\left|\dfrac{\mathrm{Z}}{\mathrm{T}}\right|$ sont plus grands que $\varepsilon$, et ainsi de suite en considérant successivement les fonctions $\left|\dfrac{\mathrm{T}}{\mathrm{X}}\right|$, $\left|\dfrac{\mathrm{Z}}{\mathrm{Y}}\right|$, $\left|\dfrac{\mathrm{T}}{\mathrm{Y}}\right|$, $\left|\dfrac{\mathrm{T}}{\mathrm{Z}}\right|$, qui sont décroissantes à des conditions analogues, faciles à former par des permutations des lettres.

Cela posé, soient $\mathrm{H}$ la plus grande des quantités
\[
\left|\frac{\mathrm{Y}}{\mathrm{X}}\right|,\qquad
\left|\frac{\mathrm{Z}}{\mathrm{X}}\right|,\qquad
\left|\frac{\mathrm{T}}{\mathrm{X}}\right|
\]
et $\mathrm{H}_1$ la plus grande des quantités
\[
\left|\frac{\mathrm{Z}}{\mathrm{Y}}\right|,\qquad
\left|\frac{\mathrm{T}}{\mathrm{Y}}\right|.
\]
On démontre que $\mathrm{H}$ est décroissant quand il est compris entre $\varepsilon$ et $\dfrac{1}{\varepsilon}$. On en conclut qu'en général $\mathrm{H}$ tend vers zéro, et par conséquent, $\dfrac{u_{n+1}}{u_n}$ vers $\alpha$.

Il y a exception quand $\mathrm{H}$ est toujours plus grand que $\dfrac{1}{\varepsilon}$, mais alors on démontre que $\mathrm{H}_1$ est toujours décroissant s'il est compris entre $\varepsilon$ et $\dfrac{1}{\varepsilon}$. On en conclut qu'en général $\mathrm{H}_1$ tend vers zéro et $\dfrac{u_{n+1}}{u_n}$ vers $\beta$.

Il y a encore exception quand $\mathrm{H}_1$ est toujours plus grand que $\dfrac{1}{\varepsilon}$, mais alors on démontre que $\left|\dfrac{\mathrm{T}}{\mathrm{Z}}\right|$ est toujours décroissant s'il est compris entre $\varepsilon$ et $\dfrac{1}{\varepsilon}$. On en conclut qu'en général $\left|\dfrac{\mathrm{T}}{\mathrm{Z}}\right|$ tend vers zéro, et $\dfrac{u_{n+1}}{u_n}$ vers $\gamma$.

Enfin, il reste un dernier cas plus exceptionnel encore que les deux précédents, et où $\left|\dfrac{\mathrm{T}}{\mathrm{Z}}\right|$ reste toujours plus grand que $\dfrac{1}{\varepsilon}$. Alors $\dfrac{u_{n+1}}{u_n}$ tend vers $\delta$.

Il me reste à examiner les cas où l'équation (2) a deux racines égales, ou deux racines de même module.

Supposons d'abord trois racines $\alpha$, $\beta$, $\gamma$ dont deux égales, par exemple,
\[
\alpha=\beta,\qquad |\alpha|=|\beta|>|\gamma|.
\]

\Folio{241}%
Nous poserons
\[
\begin{aligned}
u\Sic{h241a}&=\mathrm{X}_n+\mathrm{Y}_n+\mathrm{Z}_n,\\
u_{n+1}&=\alpha\left(1+\frac{1}{n}\right)\mathrm{X}_n+\alpha \mathrm{Y}_n+\gamma \mathrm{Z}_n,\\
u_{n+2}&=\alpha^2\left(1+\frac{2}{n}\right)\mathrm{X}_n+\alpha^2\mathrm{Y}_n+\gamma^2\mathrm{Z}_n,
\end{aligned}
\]
d'où
\[
\begin{aligned}
u_{n+1}&=\mathrm{X}_{n+1}+\mathrm{Y}_{n+1}+\mathrm{Z}_{n+1},\\
u_{n+2}&=\alpha\left(1+\frac{1}{n+1}\right)\mathrm{X}_{n+1}+\alpha \mathrm{Y}_{n+1}+\gamma \mathrm{Z}_{n+1},\\
u_{n+3}&=\alpha^2\left(1+\frac{2}{n+1}\right)\mathrm{X}_{n+1}+\alpha^2\mathrm{Y}_{n+1}+\gamma^2\mathrm{Z}_{n+1}.
\end{aligned}
\]

Posons maintenant
\[
\begin{aligned}
\alpha^3+\mathrm{Q}_2\alpha^2+\mathrm{Q}_1\alpha+\mathrm{Q}_0&=\mathrm{A},\\
3\alpha^2+2\mathrm{Q}_2\alpha+\mathrm{Q}_1&=\mathrm{B},\\
\gamma^3+\mathrm{Q}_2\gamma^2+\mathrm{Q}_1\gamma+\mathrm{Q}_0&=\mathrm{C},
\end{aligned}
\]
il vient
\[
\begin{aligned}
\mathrm{X}_{n+1}&=\left(1+\frac{1}{n}\right)\alpha \mathrm{X}_n+\mathrm{A}',\\
\mathrm{Y}_{n+1}&=\alpha \mathrm{Y}_n+\mathrm{B}',\\
\mathrm{Z}_{n+1}&=\gamma \mathrm{Z}_n+\mathrm{C}',
\end{aligned}
\]
$\mathrm{A}'$, $\mathrm{B}'$ et $\mathrm{C}'$ étant des fonctions linéaires en $\mathrm{A}$, $\mathrm{B}$ et $\mathrm{C}$, ayant des coefficients dépendant de $\mathrm{X}_n$, $\mathrm{Y}_n$, $\mathrm{Z}_n$. $\mathrm{A}$, $\mathrm{B}$ et $\mathrm{C}$ tendent vers zéro quand $n$ croît indéfiniment, et l'on verrait comme précédemment qu'il en est de même, en général, de $\mathrm{A}'$, $\mathrm{B}'$ et $\mathrm{C}'$. Il en résulte que, \emph{en général},
\[
\lim\frac{\mathrm{Y}_n}{\mathrm{X}_n}=\lim\frac{\mathrm{Z}_n}{\mathrm{Y}_n}=0,\qquad
\lim\frac{u_{n+1}}{u_n}=\alpha.
\]

Voici maintenant une propriété qui subsiste alors même que l'équation (2) admet des racines de même module et qui, par conséquent, ne souffre aucune exception.

Soit $a$ une quantité de module plus grand que toutes les racines de l'équation (2) ; l'expression $\dfrac{u_n}{a^n}$ tend vers zéro, quand $n$ croît indéfiniment.

La démonstration serait la même que pour la propriété correspondante des équations différentielles démontrée à la fin du paragraphe précédent.

\Unit{lin3}
\begin{headc}
III. --- Transformation de Laplace.
\end{headc}

Revenons maintenant aux équations différentielles. Nous avons vu dans le paragraphe I que si l'on envisage l'intégrale générale $y$ de l'équation
\[
\tag{1}
\sum \mathrm{P}_k\frac{d^ky}{dx^k}=0,
\]
\Folio{242}%
étudiée dans ce paragraphe, la dérivée logarithmique
\[
\frac{1}{y}\frac{dy}{dx}
\]
tend vers une certaine limite $\alpha$, mais qu'on n'en pouvait pas conclure \emph{immédiatement} que $ye^{-\alpha x}$ tend vers une limite finie et déterminée. C'est pourtant ce qui a lieu \emph{en général} ; mais pour le démontrer, nous serons forcés d'employer la transformation de Laplace.

Voici en quoi consiste cette transformation. On pose
\[
y=\int v e^{zx}\,dz,
\]
$v$ étant une fonction de $z$ qu'il reste à déterminer, et l'intégrale étant prise le long d'un chemin imaginaire convenablement choisi. L'intégration par parties donne
\[
xy=\int vx e^{zx}\,dz=[v e^{zx}]-\int\frac{dv}{dz} e^{zx}\,dz.
\]
Le chemin d'intégration devra être choisi de telle façon que le terme tout connu de cette intégration par parties soit nul, sans cependant que l'intégrale $y$ le soit elle-même.

On aura ensuite
\[
x^2y=-\int\frac{dv}{dz}x e^{zx}\,dz
=-\left[\frac{dv}{dz}e^{zx}\right]+\int\frac{d^2v}{dz^2}e^{zx}\,dz,
\]
ou, si le terme tout connu est supposé nul,
\[
x^2y=\int\frac{d^2v}{dz^2}e^{zx}\,dz.
\]
Et ainsi de suite ; on aura
\[
x^iy=(-1)^i\int\frac{d^iv}{dz^i}e^{zx}\,dz
\qquad (i=0,1,2,\ldots,p),
\]
pourvu que le chemin d'intégration ait été choisi de telle sorte que les termes tout connus des intégrations successives par parties s'annulent, c'est-à-dire que :
\[
\left[\frac{d^iv}{dz^i}e^{zx}\right]=0
\qquad (i=0,1,2,\ldots,p-1).
\]
De même, on aura
\[
x^i\frac{d^ky}{dx^k}=(-1)^i\int\frac{d^i(vz^k)}{dz^i}e^{zx}\,dz,
\]
\Folio{243}%
pourvu que les termes tout connus
\[
\left[\frac{d^iv}{dz^i}z^ke^{zx}\right]
\]
soient nuls aux deux limites d'intégration.

Si nous écrivons l'équation (1) sous la forme
\[
\sum \mathrm{C}_{ik}x^i\frac{d^ky}{dx^k}=0
\qquad
\left(\begin{array}{l}
i=0,1,2,\ldots,p\\
k=0,1,2,\ldots,n
\end{array}\right),
\]
l'équation transformée s'écrira
\[
\tag{3}
\sum \mathrm{C}_{ik}(-1)^i\frac{d^i(vz^k)}{dz^i}=0.
\]

Pour trouver les points singuliers de cette équation (3), il suffit d'égaler à zéro le coefficient de $\dfrac{d^pv}{dz^p}$. On trouve ainsi l'équation
\[
\sum \mathrm{C}_{pk}z^k=0,
\]
ou, en reprenant les notations du paragraphe I,
\[
\tag{2}
\sum \mathrm{A}_kz^k=0,
\]
ce qui est l'équation (2) du dit paragraphe.

Il faudrait ajouter à ces points singuliers le point $\infty$ où les intégrales sont \emph{irrégulières} pour l'équation (3) comme pour l'équation (1). Si l'équation (2) n'a pas de racine multiple, ce que nous supposerons d'abord, le coefficient de $\dfrac{d^pv}{dz^p}$ ne s'annule que du premier ordre en chacun des points singuliers, d'où il résulte que pour chacun de ces points l'équation déterminante a $(p-1)$ racines respectivement égales à $0$, $1$, $2$, $\ldots$, $p-2$, la $p$\textsuperscript{ième} étant quelconque. Ce sont donc des points singuliers \emph{réguliers}.

Il faut maintenant choisir le chemin d'intégration de façon à satisfaire aux conditions que nous nous sommes imposées. Nous devons choisir les deux limites de ce chemin de façon qu'en chacune d'elles on ait
\[
\frac{d^iv}{dz^i}z^ke^{zx}=0
\qquad
\left(\begin{array}{l}
i=0,1,2,\ldots,p-1\\
k=0,1,2,\ldots,n
\end{array}\right).
\]
Si l'une de ces limites est à distance finie, on devra avoir
\[
\frac{d^iv}{dz^i}=0
\qquad (i=0,1,2,\ldots,p-1),
\]
\Folio{244}%
sans que l'intégrale $v$ soit identiquement nulle. \emph{Cette limite devra donc être un point singulier.} Cette condition n'est d'ailleurs pas suffisante. Il faut encore qu'en ce point singulier, où comme nous l'avons vu, $(p-1)$ des racines de l'équation déterminante ont pour valeurs $0$, $1$, $2$, $\ldots$, $p-2$, la $p$\textsuperscript{ième} racine de cette équation soit plus grande que $(p-1)$ et de plus que l'intégrale $v$ soit convenablement choisie.

Supposons maintenant une limite à distance infinie. On devra avoir
\[
\lim\frac{d^iv}{dz^i}e^{zx}=0,
\]
et d'abord
\[
\lim ve^{zx}=0.
\]
C'est le moment de recourir à la proposition établie à la fin du paragraphe I. Formons l'équation qui joue par rapport à l'équation (3) le même rôle que l'équation (2) par rapport à l'équation (1). Elle s'écrira
\[
\tag{4}
\sum \mathrm{C}_{in}(-1)^ix^i=0,
\]
en appelant $x$ l'indéterminée qui entre dans cette équation.

L'équation qui donne les points singuliers de l'équation (1) s'écrit, d'autre part,
\[
\sum \mathrm{C}_{in}x^i=0.
\]
Si donc $\alpha_1$, $\alpha_2$, $\ldots$, $\alpha_q$ sont les points singuliers distincts de l'équation (1), les $q$ racines distinctes de l'équation (4) sont $-\alpha_1$, $-\alpha_2$, $\ldots$, $-\alpha_q$. D'où, en appliquant les principes du paragraphe I, on verra que
\[
\lim ve^{zx}=0,
\]
si $z$ est réel positif, et si en désignant par $\mathrm{R}(u)$ la partie réelle d'une quantité imaginaire $u$, on a
\[
\mathrm{R}(x)<\mathrm{R}(\alpha_1),\qquad
\mathrm{R}(x)<\mathrm{R}(\alpha_2),\qquad
\ldots,\qquad
\mathrm{R}(x)<\mathrm{R}(\alpha_q).
\]
Si maintenant $z$ est imaginaire, et si l'on a
\[
\begin{gathered}
\arg z=\lambda,\\
\mathrm{R}(xe^{-i\lambda})<\mathrm{R}(\alpha_1e^{-i\lambda}),\quad
\mathrm{R}(xe^{-i\lambda})<\mathrm{R}(\alpha_2e^{-i\lambda}),\quad
\ldots,\quad
\mathrm{R}(xe^{-i\lambda})<\mathrm{R}(\alpha_qe^{-i\lambda}),
\end{gathered}
\]
le produit $ve^{zx}$ tendra vers zéro quand $z$ croîtra indéfiniment avec l'argument $\lambda$. Il est clair d'ailleurs qu'il en sera de même des diverses expressions
\[
\frac{d^iv}{dz^i}z^ke^{zx}.
\]

\Folio{245}%
Les hypothèses (5) sont donc suffisantes pour que le chemin d'intégration satisfasse aux conditions que nous nous sommes imposées.

On peut d'ailleurs remarquer que, si le point $x$ est extérieur au polygone convexe qui, ayant pour sommets certains des points $\alpha$, laisse tous les autres à son intérieur, on pourra toujours trouver une valeur de $\lambda$ satisfaisant aux inégalités (5).

Supposons donc le point $x$ extérieur à ce polygone que j'appellerai $\mathrm{P}$. Voici quel chemin d'intégration nous ferons suivre au point $z$. Nous partirons de l'infini avec un argument satisfaisant aux inégalités (5), et après avoir décrit un certain chemin, nous reviendrons à l'infini, soit avec le même argument, soit avec un autre argument satisfaisant également à ces mêmes inégalités. Il faudra naturellement que le chemin ainsi décrit enveloppe un certain nombre de points singuliers [c'est-à-dire de racines de l'équation (2)] ; car sans cela, l'intégrale
\[
y=\int v e^{zx}\,dz
\]
serait identiquement nulle.

Nous pourrons supposer que ce chemin enveloppe \emph{un seul} point singulier. En effet, un contour enveloppant, par exemple, les points singuliers $a_1$ et $a_2$ peut toujours se décomposer en deux autres, enveloppant, le premier seulement le point $a_1$, et le second seulement le point $a_2$. Donc les intégrales qu'on obtiendrait par la considération des contours enveloppant plusieurs points singuliers ne seraient que des combinaisons linéaires de celles que nous allons considérer et qui sont engendrées par des contours enveloppant un seul point singulier.

Soit $a$ le point singulier enveloppé que nous supposerons d'abord être une racine \emph{simple} de l'équation (2). Son équation déterminante, qui est de degré $p$, a, comme nous l'avons vu, $(p-1)$ racines égales à $0$, $1$, $2$, $\ldots$, $p-2$, la $p$\textsuperscript{ième} étant égale à $\mu$ et différente de $(p-1)$.

Il résulte de là que le point $a$ \emph{n'est pas un point singulier} pour $p-1$ intégrales de l'équation (3) \emph{linéairement indépendantes} et que la $p$\textsuperscript{ième} intégrale s'écrit
\[
v_p=(z-a)^\mu\Phi(z),
\]
$\Phi(z)$ étant holomorphe dans le domaine du point $a$, l'intégrale générale s'écrit donc
\[
v=\mathrm{A}(z-a)^\mu\Phi(z)+\psi(z)=\mathrm{A}v_p+\psi(z),
\]
\Folio{246}%
$\psi(z)$ étant holomorphe dans le domaine du point $a$. On a alors
\[
\int\psi(z)e^{zx}\,dz=0,
\]
d'où
\[
y=\int v e^{zx}\,dz=\mathrm{A}\int v_p e^{zx}\,dz.
\]

Ainsi, si l'on fait abstraction du facteur constant $\mathrm{A}$, l'intégrale $y$ ne dépend pas du choix de l'intégrale $v$.

Qu'arrive-t-il maintenant si $a$ est une racine double de l'équation (2) ?

Alors l'intégrale générale s'écrira
\[
v=\mathrm{A}v_p+\mathrm{B}v_{p-1}+\psi(z),
\]
$\mathrm{A}$ et $\mathrm{B}$ étant deux constantes arbitraires, $\Phi(z)$ étant holomorphe dans le domaine du point $a$, et $v_p$ et $v_{p-1}$ étant deux intégrales particulières. Il vient alors
\[
y=\int v e^{zx}\,dz=\mathrm{A}\int v_p e^{zx}\,dz+\mathrm{B}\int v_{p-1}e^{zx}\,dz.
\]

Ainsi, quelle que soit l'intégrale $v$ choisie, on ne pourra jamais obtenir pour $y$ plus de deux intégrales linéairement indépendantes.

De même si $a$ est une racine multiple d'ordre plus élevé.

Ainsi, à chaque racine simple de l'équation (2), correspond une intégrale de l'équation (1), à chaque racine multiple d'ordre $m$, correspondent $m$ intégrales de cette même équation. On obtient donc en tout de la sorte $n$ intégrales de l'équation (1), et comme cette équation est d'ordre $n$, on en a l'intégrale générale. Il resterait, il est vrai, à démontrer que ces $n$ intégrales sont linéairement indépendantes, mais c'est ce qui ressortira de diverses propositions que nous établirons plus loin.

Nous n'avons examiné jusqu'ici que le cas où les deux limites d'intégration sont infinies ; il est aisé de prévoir, d'après ce qui précède, que les intégrales obtenues, en supposant qu'une ou deux des limites soient finies, ne seront que des combinaisons linéaires de celles que nous connaissons déjà.

Considérons de nouveau un point $a$ qui soit une racine simple de (2) et soient
\[
0,\quad 1,\quad 2,\quad \ldots,\quad p-2,\quad \mu,
\]
les racines de l'équation déterminante correspondante. Soit
\[
v_p=(z-a)^\mu\Phi(z),
\]
\Folio{247}%
une intégrale de (3), où $\Phi(z)$ est holomorphe dans le domaine du point $a$. Soit
\[
y_1=\int v_p e^{zx}\,dz
\]
l'intégrale correspondante de (1), la quadrature s'effectuant le long du contour défini plus haut, qui enveloppe le point singulier $z=a$.

Envisageons maintenant l'intégrale
\[
y_2=\int_a^\infty v_p e^{zx}\,dz.
\]

Nous supposerons, ce qui est toujours possible, que le chemin d'intégration reste constamment intérieur au contour le long duquel a été prise l'intégrale $y$. Si
\[
\mu>p-1,
\]
l'intégrale $y_2$ sera finie et sera une des intégrales de l'équation (1), d'après ce qu'on a vu plus haut. Mais on voit aisément qu'on aura
\[
y_1=y_2(1-e^{2i\pi\mu}).
\]

Les deux intégrales $y_1$ et $y_2$ ne diffèrent donc que par un facteur constant. Il résulte en même temps de là que l'intégrale $y_2$ est une intégrale de l'équation (1) toutes les fois qu'elle est finie, c'est-à-dire toutes les fois que
\[
\mu>-1.
\]

Soient $a_1$, $a_2$, $\ldots$, $a_n$ les racines de l'équation (2) que nous supposerons toutes simples. Soient
\[
0,\quad 1,\quad 2,\quad \ldots,\quad p-2,\quad \mu_i
\]
les racines de l'équation déterminante relative au point singulier $a_i$. Il existera toujours une intégrale de la forme
\[
\mathrm{V}_i=(z-a_i)^{\mu_i}\Phi_i(z),
\]
$\Phi_i(z)$ étant holomorphe dans le domaine du point $a_i$, et l'on en conclura l'existence d'une intégrale de l'équation (1),
\[
\mathrm{Y}_i=\int_{a_i}^\infty \mathrm{V}_i e^{zx}\,dz,
\]
pourvu que
\[
\mu_i>-1.
\]

Supposons donc d'abord que tous les $\mu$ sont plus grands que $-1$, de façon
\Folio{248}%
que les $p$\Sic{h248a} intégrales $\mathrm{Y}_i$ existent, ou mieux encore, supposons d'abord que tous les $\mu$ sont plus grands que $(p-1)$.

Joignons un point quelconque $b$ à chacun des points singuliers $a_1$, $a_2$, $\ldots$, $a_n$ par des chemins $l_1$, $l_2$, $\ldots$, $l_n$. Soit $c_{ik}$ la valeur que prend au point $b$ la dérivée $k$\textsuperscript{ième} de $\mathrm{V}_i$ quand la variable va du point $a_i$ au point $b$ par le chemin $l_i$.

Posons maintenant
\[
\mathrm{T}_i=\int_{a_i}^b \mathrm{V}_i e^{zx}\,dz,
\]
l'intégrale étant prise bien entendu le long de $l_i$.

Il viendra, en appliquant à l'intégrale $\mathrm{T}_i$ la méthode d'intégration par parties,
\[
\tag{6}
\begin{aligned}
x^m\mathrm{T}_i&=x^{m-1}e^{bx}c_{i0}-x^{m-2}e^{bx}c_{i1}+x^{m-3}e^{bx}c_{i2}\\
&\qquad \pm\ldots\pm e^{bx}c_{i,m-1}\mp\int\frac{d^m\mathrm{V}_i}{dz^m}e^{zx}\,dz.
\end{aligned}
\]

Soit maintenant $d_{i.k.q}$ la valeur que prend au point $b$ la dérivée $k$\textsuperscript{ième} de $\mathrm{V}_i z_q$\Sic{h248b} ; il viendra de même
\[
\tag{7}
x^m\frac{d^q\mathrm{T}_i}{dz^q}\Sic{h248c}
=x^{m-1}e^{bx}d_{i.0.q}-x^{m-2}e^{bx}d_{i.1.q}+\cdots
\mp\int\frac{d^m(\mathrm{V}_i z^q)}{dz^m}e^{zx}\,dz.
\]

D'ailleurs, il est clair que les $d_{i.k.q}$ s'expriment très simplement à l'aide de $b$ et des $c_{i.k}$.

Il résulte de ce qui précède que, si l'on substitue $\mathrm{T}_i$ à la place de $y$ dans l'équation (1), le résultat de cette substitution s'écrira
\[
\tag{8}
\Delta(\mathrm{T}_i)=g_{i.p-1}x^{p-1}e^{bx}+g_{i.p-2}x^{p-2}e^{bx}
+\cdots+g_{i.0}e^{bx},
\]
les coefficients $g_{i.k}$ étant faciles à calculer en fonction des $c_{i.k}$. Si $n$ est plus grand que $p$, on pourra trouver $n$ nombres
\[
h_1,\quad h_2,\quad \ldots,\quad h_n
\]
satisfaisant aux conditions suivantes :
\[
\tag{9}
\sideset{}{_i}\sum_{1}^{n}h_i g_{i.k}=0
\qquad (k=0,1,2,\ldots,p-1).
\]
Le nombre des solutions linéairement indépendantes des équations (9) sera donc de $(n-p)$.

On aura alors
\[
\Delta(\sum h_i \mathrm{T}_i)=0,
\]
ce qui veut dire que $\sum h_i \mathrm{T}_i$ est une intégrale de l'équation (1). C'est une
\Folio{249}%
intégrale prise le long d'un chemin complexe, mais restant toujours à distance finie.

Il existe toujours $(n-p)$ pareilles intégrales linéairement indépendantes. Ces intégrales diffèrent essentiellement de celles dont une limite est infinie. Ces dernières ne sont valables que si le point $x$ est extérieur au polygone $\mathrm{P}$, d'après ce que nous avons vu plus haut ; au contraire, les intégrales telles que $\sum h_i \mathrm{T}_i$, c'est-à-dire les intégrales prises le long d'un contour à distance finie, sont valables \emph{quel que soit $x$}. De plus, elles sont holomorphes dans toute l'étendue du plan.

Posons
\[
\mathrm{U}_i=\int_b^\infty \mathrm{V}_i e^{zx}\,dz,
\]
d'où
\[
\mathrm{Y}_i=\mathrm{T}_i+\mathrm{U}_i.
\]

Les équations (9) peuvent d'ailleurs se remplacer par les équations plus simples qui suivent
\[
\sum h_i c_{ik}=0.
\]

Il suffit pour s'en convaincre de rechercher quelle est l'expression des coefficients $g_{ik}$ en fonctions des $c_{ik}$. Mais des équations ainsi transformées, on déduit aisément l'identité suivante :
\[
\sum h_i \mathrm{V}_i=0,
\]
qui subsiste quel que soit $z$. On a, par conséquent,
\[
\sum h_i \mathrm{U}_i=0,\qquad \sum h_i \mathrm{T}_i=\sum h_i \mathrm{Y}_i.
\]

Ces relations montrent d'abord que la nouvelle intégrale $\sum h_i \mathrm{T}_i$ n'est pas linéairement indépendante des intégrales déjà connues $\mathrm{Y}_i$ ; elles font voir ensuite que, lors même que tous les $\mu$ ne sont pas plus grands que $(p-1)$, l'expression $\sum h_i \mathrm{T}_i$ reste une intégrale de l'équation (1) pourvu que les $\mathrm{T}_i$ et les $\mathrm{Y}_i$ soient finis, c'est-à-dire pourvu que tous les $\mu$ soient plus grands que $-1$.

Qu'arrive-t-il enfin si tous les $\mu$ ne sont pas plus grands que $-1$ ? La difficulté est aisée à tourner. Décrivons du point $b$, comme point initial, un contour fermé revenant au point $b$ après avoir enveloppé le point singulier $a_i$. Opérons de même pour chacun des points singuliers. Nous aurons ainsi $n$ contours fermés $l_1$ $l_2$, $\ldots$, $l_n$. Appelons $\mathrm{T}_i$ l'intégrale
\[
\int \mathrm{V}_i e^{zx}\,dz,
\]
\Folio{250}%
prise le long du contour $l_i$, ou ce qui revient au même, l'intégrale
\[
\int v e^{zx}\,dz
\]
le long du même contour, $v$ désignant une intégrale \emph{quelconque} de l'équation (3). Appelons $c_{ik}$ la valeur dont s'accroît la dérivée $k$\textsuperscript{ième} de $\mathrm{V}_i$ quand on décrit le contour $l_i$, en parlant\Sic{h250a} du point $b$ comme valeur initiale et revenant au point $b$ comme valeur finale ; appelons de même $d_{i.k.q}$ la valeur dont s'accroît la dérivée $k$\textsuperscript{ième} de $\mathrm{V}_i z^q$ dans les mêmes circonstances.

Si l'on emploie ces notations, les équations (6), (7) et (8) subsisteront. Par conséquent, si l'on a $n$ nombres $h_i$ satisfaisant aux équations
\[
\tag{10}
\sum h_i c_{i,k}=0,
\]
l'expression $\sum h_i \mathrm{T}_i$ sera une intégrale de l'équation (1). Cette expression jouit d'ailleurs de la propriété remarquable d'être holomorphe dans tout le plan.

Or, les équations (10) admettent $(n-p)$ solutions linéairement indépendantes.

Donc, \emph{si $n>p$, l'équation (1) aura $(n-p)$ intégrales holomorphes dans tout le plan.}

Ce théorème peut d'ailleurs se démontrer directement.

Je n'insisterai pas davantage sur cette transformation de Laplace qui permet, comme on le sait, d'intégrer l'équation (1) lorsque $p=1$.

\Unit{lin4}
\begin{headc}
IV. --- Étude approfondie des intégrales irrégulières.
\end{headc}

Nous allons maintenant nous servir des expressions précédentes des intégrales de l'équation (1) pour étudier la façon dont elles se comportent quand $x$ croît indéfiniment, d'une manière plus précise et plus approfondie que nous n'avons pu le faire dans le paragraphe I.

Démontrons d'abord le résultat suivant. L'intégrale
\[
\mathrm{J}=\int ve^{zx}\,dz
\]
(si $x$ est positif et très grand, si $|v|$ reste constamment inférieur à une certaine quantité $\mathrm{M}$, et si le chemin d'intégration reste constamment à gauche de l'axe des parties imaginaires) tendra vers zéro quand $x$ croîtra indéfiniment.

Soient, en effet, $\mathrm{L}$ la longueur totale du chemin d'intégration, et $-\xi$ la plus
\Folio{251}%
grande valeur de la partie réelle de $z$, de telle façon que le long du chemin d'intégration on ait
\[
\mathrm{R}(z)\leqq-\xi.
\]

Il vient alors
\[
\int |dz|=\mathrm{L},\qquad |e^{zx}|\leqq e^{-\xi x},
\]
d'où enfin
\[
|\mathrm{J}|\leqq \mathrm{ML} e^{-\xi x},
\]
et
\[
\lim \mathrm{J}=0\qquad \text{pour }x=\infty.
\]
\begin{flushright}C. Q. F. D.\end{flushright}

Passons maintenant au cas où le chemin d'intégration restant toujours à gauche de la droite
\[
\mathrm{R}(z)=-\xi
\]
s'étend à l'infini par l'une de ses extrémités. Nous supposerons de plus que, quand $z$ croît indéfiniment en suivant le chemin d'intégration, on peut trouver un nombre $\lambda$ tel que
\[
\lim ve^{\lambda z}=0.
\]

Cela est toujours possible comme le prouve le paragraphe I, avec les fonctions $v$ que nous avons à considérer.

Faisons encore une hypothèse sur le chemin d'intégration. Nous supposerons qu'il se compose d'un certain arc de courbe situé à distance finie, suivi d'une portion de ligne droite s'étendant à l'infini ; pour tous les cas que nous avons déjà considérés ou que nous aurons à considérer dans la suite, rien ne s'oppose à cette hypothèse. Dans ces conditions, on peut trouver un nombre $\mu$ tel que l'intégrale
\[
\int |e^{\mu z}\,dz|
\]
soit égale à une quantité finie $\mathrm{L}$. On pourra également trouver un nombre $\mathrm{M}$, tel que l'on ait constamment
\[
|ve^{\lambda z}|<\mathrm{M}.
\]
Nous pourrons toujours supposer $\lambda$ et $\mu$ réels. On aura alors
\[
\mathrm{J}=\int ve^{\lambda z}\cdot e^{z(x-\lambda-\mu)}\cdot e^{\mu z}\,dz,
\]
d'où
\[
|\mathrm{J}|<\mathrm{LM} e^{-\xi(x-\lambda-\mu)},
\]
quand $x$ croît indéfiniment ; on a donc
\[
\lim \mathrm{J}=0.
\]
\begin{flushright}C. Q. F. D.\end{flushright}

\Folio{252}%
De même on verrait aisément que $x^m\mathrm{J}$ tend encore vers zéro, quelque grand que soit l'exposant $m$.

Nous allons maintenant étudier l'intégrale suivante :
\[
\mathrm{J}=\int_0^a ve^{zx}\,dz.
\]
La limite supérieure d'intégration peut être une quantité finie $a$, ou bien être infinie, mais le chemin d'intégration restera toujours à gauche de l'axe des parties imaginaires. La fonction $v$ sera assujettie aux mêmes conditions que plus haut ; je supposerai de plus que dans le domaine du point zéro, la fonction $v$ peut se développer en série de la forme suivante :
\[
\tag{1}
\mathrm{A}_0z^\alpha+\mathrm{A}_1z^{\alpha+1}+\mathrm{A}_2z^{\alpha+2}+\cdots,
\]
$\alpha$ étant quelconque.

Je dis que dans ces conditions,
\[
x^{\alpha+1}\mathrm{J}\quad\text{tend vers }\quad -\Gamma(\alpha+1)\mathrm{A}_0
\]
quand $x$ croît indéfiniment.

En effet, nous pouvons toujours supposer
\[
|\mathrm{A}_n|<\mu\rho^n,
\]
$\mu$ et $\rho$ étant deux quantités convenablement choisies de telle façon que le rayon du cercle de convergence de la série (1) soit égal à $\frac{1}{\rho}$.

Nous pourrons décomposer le chemin d'intégration en deux parties : la première, intérieure à un cercle décrit du point zéro comme centre avec $r$ pour rayon ($r\rho<1$) ; la deuxième, extérieure à ce cercle. Nous aurons alors
\[
\mathrm{J}=\mathrm{K}+\mathrm{H},
\]
$\mathrm{K}$ et $\mathrm{H}$ étant les deux parties de l'intégrale correspondant à ces deux parties du chemin d'intégration. D'après ce qui précède, il vient
\[
\lim x^{\alpha+1}\mathrm{H}=0.
\]
Il reste à chercher la limite de $x^{\alpha+1}\mathrm{K}$.

Nous pouvons écrire
\[
v=\mathrm{A}_0z^\alpha+\mathrm{A}_1z^{\alpha+1}+\cdots+\mathrm{A}_mz^{\alpha+m}+\mathrm{R}_m,
\]
$\mathrm{R}_m$ étant le reste de la série (1). Il vient alors
\[
\tag{2}
\begin{aligned}
\mathrm{K}={}&\mathrm{A}_0\int z^\alpha e^{zx}\,dz+\mathrm{A}_1\int z^{\alpha+1}e^{zx}\,dz+\cdots\\
&+\mathrm{A}_m\int z^{\alpha+m}e^{zx}\,dz+\int \mathrm{R}_m e^{zx}\,dz,
\end{aligned}
\]
\Folio{253}%
les intégrales étant prises le long de la première partie du chemin d'intégration. On aura
\[
|\mathrm{R}_m|<\frac{\mu(r\rho)^{m+1}r^\alpha}{1-r\rho},\qquad |e^{zx}|<1.
\]
Si donc $l$ est la longueur de la première partie du chemin d'intégration, il viendra
\[
\left|\int \mathrm{R}_m e^{zx}\,dz\right|<\frac{l\mu(r\rho)^{m+1}r^\alpha}{1-r\rho}.
\]

On peut toujours prendre $m$ assez grand pour que le second membre de cette inégalité soit aussi petit qu'on voudra. Mais on peut aller plus loin encore. Supposons, ce qui est toujours possible, que la première partie du chemin d'intégration soit rectiligne, et pour fixer les idées davantage encore, qu'elle se réduit au segment de droite $0$, $-r$. Il viendra alors
\[
\left|x^{\alpha+1}\int_0^{-r} z^\alpha e^{zx}\,dz\right|
<\left|x^{\alpha+1}\int_0^{-\infty} z^\alpha e^{zx}\,dz\right|
=\Gamma(\alpha+1),
\]
ou
\[
x^{\alpha+1}\int_0^{-r}|z^\alpha e^{zx}\,dz|<\Gamma(\alpha+1),
\]
ou enfin
\[
\left|x^{\alpha+1}\int \mathrm{R}_m e^{zx}\,dz\right|
<\frac{\Gamma(\alpha+1)\mu(r\rho)^{m+1}}{1-r\rho}.
\]
Comme $r\rho$ est plus petit que $1$, on pourra prendre $m$ assez grand, quel que soit $x$, pour que le second membre de cette inégalité soit plus petit que $\frac{\varepsilon}{r}$, $r$ étant indépendant de $x$.

Le nombre $m$ est désormais déterminé, et nous allons faire varier $x$. Le $q$\textsuperscript{ième} terme du second membre de l'expression (2) s'écrit
\[
\mathrm{T}_q=\mathrm{A}_q\int_0^{-r}z^{\alpha+q}e^{zx}\,dz.
\]
Cherchons la limite de $\mathrm{T}_qx^{a+1}$ ; pour cela posons
\[
\mathrm{U}_q=\mathrm{A}_q\int_{-r}^{+\infty}\Sic{h253a}z^{\alpha+q}e^{zx}\,dz;
\]
on aura
\[
\lim x^{\alpha+1}\mathrm{U}_q=0,
\]
d'où
\[
\begin{aligned}
\lim x^{\alpha+1}\mathrm{T}_q&=\lim x^{\alpha+1}\mathrm{A}_1\Sic{h253b}\int_0^{-\infty}z^{\alpha+q}e^{zx}\,dz\\
&=\lim\frac{-\Gamma(\alpha+q+1)\mathrm{A}_q}{x^q}.
\end{aligned}
\]
Cette limite est égale à zéro si $q$ est positif et à $-\Gamma(\alpha+1)\mathrm{A}_0$ si $q$ est nul. Donc
\Folio{254}%
si l'on multiplie par $x^{\alpha+1}$ chacun des $m$ premiers termes du second membre de (2), le premier des produits ainsi obtenus aura pour limite $-\mathrm{A}_0\Gamma(\alpha+1)$, et les autres zéro. Or, nous pourrons toujours prendre $x$ assez grand pour que chacun de ces produits diffère de sa limite d'une quantité moindre que
\[
\frac{\varepsilon}{2m}.
\]
On aura alors
\[
|x^{\alpha+1}\mathrm{K}+\mathrm{A}_0\Gamma(\alpha+1)|<\varepsilon,
\]
d'où
\[
\lim x^{\alpha+1}\mathrm{J}=\lim x^{a+1}\mathrm{K}=-\mathrm{A}_0\Gamma(\alpha+1).
\]
\begin{flushright}C. Q. F. D.\end{flushright}

Nous allons enfin considérer l'intégrale suivante :
\[
\mathrm{J}=\int ve^{zx}\,dz,
\]
prise le long d'un contour enveloppant le point zéro.

Je supposerai qu'à l'intérieur de ce contour la fonction $v$ soit partout holomorphe excepté au point zéro, et que dans le voisinage de ce point cette même fonction puisse se mettre sous la forme (1). On peut remarquer que, dans cette expression (1), il n'est plus nécessaire de supposer $\alpha>-1$, comme nous avions dû le faire dans l'exemple précédent.

Nous allons faire croître $x$ indéfiniment par valeurs réelles positives. Nous pouvons donc supposer que le contour d'intégration est formé comme il suit :

1\textsuperscript{o} Une portion de ligne droite $\mathrm{AB}$ venant de l'infini et se terminant à un certain point $\mathrm{B}$.

2\textsuperscript{o} Un arc de courbe quelconque $\mathrm{BC}$ allant du point $\mathrm{B}$ au point $\mathrm{C}=-r$, $r$ étant une quantité positive très petite. Ces deux premières portions du contour seront tout entières à gauche de l'axe des parties imaginaires.

3\textsuperscript{o} Un cercle décrit du point zéro comme centre avec $r$ pour rayon, commençant au point $\mathrm{C}$ pour finir au point $\mathrm{C}$.

4\textsuperscript{o} et 5\textsuperscript{o} L'arc $\mathrm{CB}$ et la droite $\mathrm{BA}$ parcourus en sens inverse.

Nous poserons alors
\[
\mathrm{J}=\mathrm{H}+\mathrm{K}+\mathrm{H}',
\]
$\mathrm{H}$ se rapportant à la portion $\mathrm{ABC}$ du contour, $\mathrm{H}'$ à la portion $\mathrm{CBA}$, et $\mathrm{K}$ au petit cercle de rayon $r$.

Il vient alors, d'après ce qui précède,
\[
\lim x^{\alpha+1}\mathrm{J}=\lim x^{\alpha+1}\mathrm{K}.
\]

\Folio{255}%
On a, d'autre part,
\[
\begin{aligned}
x^{\alpha+1}\mathrm{K}={}&\mathrm{A}_0x^{\alpha+1}\int z^\alpha e^{zx}\,dz+\cdots
+\mathrm{A}_mx^{\alpha+1}\int z^{\alpha+m}e^{zx}\,dz\\
&+\int \mathrm{R}_m x^{\alpha+1}e^{zx}\,dz.
\end{aligned}
\]
On peut toujours supposer que $m$ est assez grand pour que $\alpha+m$ soit positif. Dans ce cas l'intégrale
\[
\int \mathrm{R}_m x^{\alpha+1}e^{zx}\,dz,
\]
prise le long du cercle de rayon $r$, est égale à
\[
(1-e^{2i\pi\alpha})\int_0^{-r}\mathrm{R}_m x^{\alpha+1}e^{zx}\,dz.
\]
Elle est donc plus petite en valeur absolue que
\[
|1-e^{2i\pi\alpha}|\frac{\Gamma(\alpha+1)\mu(r\rho)^{m+1}}{1-r\rho},
\]
et elle tend uniformément vers zéro quand $m$ croît indéfiniment, et cela quel que soit $x$.

De même on a
\[
\begin{gathered}
\lim x^{\alpha+1}\int z^{\alpha+q}e^{zx}\,dz=0\qquad (q>0),\\
\lim x^{\alpha+1}\int z^\alpha e^{zx}\,dz=-(1-e^{2i\pi\alpha})\Gamma(\alpha+1).
\end{gathered}
\]
On déduit de là, par le même raisonnement que plus haut,
\[
\lim x^{\alpha+1}\mathrm{J}=\lim x^{\alpha+1}\mathrm{K}=(e^{2i\pi\alpha}-1)\mathrm{A}_0\Gamma(\alpha+1).
\]
\begin{flushright}C. Q. F. D.\end{flushright}

Le second membre prend la forme illusoire $0\times\infty$ lorsque $\alpha$ est entier négatif. Mais dans ce cas il est aisé de voir que la fonction sous le signe $\int$ est méromorphe à l'intérieur du contour d'intégration. On a donc
\[
\mathrm{J}=2i\pi\left[\mathrm{A}_0\frac{x^{-\alpha-1}}{(-\alpha-1)!}
+\mathrm{A}_1\frac{x^{-\alpha-2}}{(-\alpha-2)!}+\cdots+\mathrm{A}_{-\alpha-2}x+\mathrm{A}_{-\alpha-1}\right].
\]

Pour passer au cas où le point singulier enveloppé par le contour d'intégration n'est pas zéro, mais un point quelconque $a$, il suffit de changer $z$ en $z+a$. Pour passer au cas où $x$ croît indéfiniment, non plus par valeurs réelles positives, mais avec l'argument $\lambda$, il suffit de changer $x$ en $xe^{i\lambda}$ en même temps que $z$ en $ze^{-i\lambda}$. Les résultats se déduisent immédiatement de ceux qui ont été énoncés plus haut.

\Folio{256}%
Il est aisé de voir comment ce qui précède peut s'appliquer aux intégrales de l'équation (1). Soient
\[
a_1,\quad a_2,\quad \ldots,\quad a_n
\]
les $n$ racines de l'équation déterminante relative au point singulier $a_i$\Slp{h256a} et $v_i$ l'intégrale qui peut se mettre sous la forme
\[
(z-a_i)^{\mu_i}\Phi_i(z),
\]
$\Phi_i$ étant holomorphe dans le voisinage du point $a_i$.

Nous allons faire tendre $x$ vers $\infty$ avec l'argument $\lambda$. Soit maintenant $l_i$ un chemin d'intégration dont les deux limites sont rejetées à l'infini et enveloppant le point singulier $a_i$. Nous supposerons que quand $z$ tend vers l'infini le long de ce contour, son argument tend vers une limite $\lambda'$ telle que
\[
\frac{\pi}{2}<\lambda+\lambda'<\frac{3\pi}{2},
\]
par exemple vers $\pi-\lambda$.

Soit enfin
\[
y_i=\int v_i e^{zx}\,dz,
\]
l'intégrale étant prise le long du chemin $l_i$.

Pour achever de préciser le contour $l_i$, nous le formerons : 1\textsuperscript{o} de la droite $a_i+\mathrm{R}e^{i(\pi-\lambda)}$, $a_i+\varepsilon e^{i(\pi-\lambda)}$, $\mathrm{R}$ et $\varepsilon$ étant des quantités, la première infiniment grande, la seconde infiniment petite ; 2\textsuperscript{o} d'un cercle complet décrit du point $a_i$ comme centre avec $\varepsilon$ pour rayon ; 3\textsuperscript{o} de la droite $a_i+\varepsilon e^{i(\pi-\lambda)}$, $a_i+\mathrm{R}e^{i(\pi-\alpha)}$\Sic{h256b} parcourue en sens contraire. Ce contour pourra d'ailleurs être remplacé par tout autre contour équivalent.

Dans ces conditions, lorsque $x$ croîtra indéfiniment avec l'argument $\lambda$, l'intégrale $y_i$ se comportera comme
\[
e^{a_i x}x^{-\mu_i-1},
\]
c'est-à-dire que le rapport
\[
y_i e^{-a_i x}x^{\mu_i+1}
\]
tendra vers une limite finie et déterminée.

Tel est le résultat, plus complet que celui que nous avions obtenu au paragraphe I, que nous permet d'atteindre la transformation de Laplace.

On remarquera d'abord le rôle important que joue dans ce résultat l'argument $\lambda$ avec lequel $x$ croît indéfiniment. On en conclura que les intégrales de l'équation (1) ne se comportent pas de la même manière quelle que soit la façon dont $x$ tend vers l'infini.

\Folio{257}%
Une autre conséquence importante, c'est que les $n$ intégrales
\[
y_1,\quad y_2,\quad \ldots,\quad y_n
\]
sont linéairement indépendantes.

Faisons croître, en effet, $x$ par valeurs réelles positives, et supposons que les $n$ quantités
\[
a_1,\quad a_2,\quad \ldots,\quad a_n
\]
soient rangées par ordre de parties réelles croissantes. (On peut toujours supposer qu'il n'y a pas deux de ces quantités qui aient même partie réelle, sans quoi on ferait croître $x$ indéfiniment avec un argument différent de zéro.)

Soit
\[
\mathrm{A}_i=\lim e^{-a_i x}x^{\mu_i+1}y_i
\qquad (\mathrm{A}_i\ \text{différent de zéro }).
\]
Supposons qu'il existe une identité linéaire entre nos $n$ intégrales
\[
\tag{3}
\mathrm{C}_1y_1+\mathrm{C}_2y_2+\cdots+\mathrm{C}_ny_n=0.
\]
Multiplions l'identité par
\[
e^{-a_n x}x^{\mu_n+1},
\]
et faisons croître $x$ indéfiniment. L'identité devient à la limite
\[
\mathrm{C}_n\mathrm{A}_n=0,\qquad \text{d'où }\qquad \mathrm{C}_n=0.
\]

Effaçons le dernier terme de l'identité (3), multiplions-la par
\[
e^{-a_{n-1}x}x^{\mu_{n-1}+1},
\]
et faisons $x=\infty$. Il vient encore
\[
\mathrm{C}_{n-1}\mathrm{A}_{n-1}=0,\qquad \text{d'où }\qquad \mathrm{C}_{n-1}=0.
\]

En continuant de la sorte, on démontrerait successivement que tous les coefficients $\mathrm{C}$ sont nuls, ce qui montre que nos $n$ intégrales sont linéairement indépendantes. La transformation de Laplace conduit donc à l'intégrale générale de l'équation (1).

Il est aisé d'étendre ce raisonnement au cas où l'équation (2) a des racines multiples.

Dans le paragraphe I, nous avons vu que si
\[
\mathrm{R}(a_n)>\mathrm{R}(a_{n-1})>\mathrm{R}(a_{n-2})>\cdots>\mathrm{R}(a_1),
\]
il \emph{peut} y avoir certaines intégrales particulières dont la dérivée logarithmique tend non pas vers $a_n$, comme cela a lieu pour l'intégrale générale, mais vers $a_{n-1}$, vers $a_{n-2}$, \ldots{} ou vers $a_1$. Toutefois les principes de ce premier paragraphe
\Folio{258}%
ne nous permettaient pas d'affirmer que ces intégrales particulières existaient réellement. Ce que nous venons de dire démontre l'existence de ces intégrales particulières.

Comme application de ce qui précède, posons-nous le problème suivant :

\emph{Reconnaître si l'équation} (1) \emph{admet comme intégrale un polynome entier.}

Pour cela il faut d'abord que l'une des racines de l'équation (2) soit nulle. Supposons qu'elle soit simple ; soit par exemple :
\[
a_i=0.
\]
Il faudra ensuite que la quantité que nous avons appelée $\mu_i$ soit entière négative. Quand $\mu_i$ est entier, il n'existe pas en général d'intégrale de l'équation (3) de la forme
\[
v_i=(z-a_i)^{\mu_i}\Phi_i(z),
\]
car le point singulier $a_i$ est en général un point singulier \emph{logarithmique}. Si l'intégrale $v$ contient des logarithmes, l'intégrale
\[
y_i=\int ve^{zx}\,dz,
\]
prise le long d'un contour $l_i$ enveloppant le point zéro, ne peut se réduire à un polynome entier.

Mais dans certains cas particuliers, le point sngulier\Sic{h258a} zéro n'est pas logarithmique, il existe une intégrale de la forme
\[
v_i=z^{\mu_i}\Phi_i(z),
\]
$\Phi_i$ étant holomorphe dans le voisinage du point zéro. La fonction $ve^{zx}$ est alors méromorphe à l'intérieur du contour $l_i$, d'où il résulte que l'intégrale $y_i$ se réduit à un polynome entier.

Ainsi pour que l'équation (1) admette pour intégrale un polynome entier, il faut et il suffit :

1\textsuperscript{o} que l'équation (2) ait une racine nulle ;

2\textsuperscript{o} que l'une des racines de l'équation déterminante relative au point singulier correspondant de l'équation (3) soit entière négative ;

3\textsuperscript{o} que ce point singulier ne soit pas logarithmique.

Cela peut d'ailleurs se vérifier directement.

\Folio{259}%
\Unit{lin5}
\begin{headc}
V. --- Étude du groupe de l'équation (1).
\end{headc}

Chacun sait ce qu'on entend par \emph{groupe d'une équation linéaire}. Lorsque la variable indépendante décrit un contour fermé autour d'un point singulier, les intégrales de l'équation subissent une substitution linéaire et c'est la combinaison de ces substitutions qui engendre le groupe de l'équation.

On sait également qu'une substitution linéaire est caractérisée principalement par ses multiplicateurs et que les multiplicateurs de la substitution relative à un point singulier s'obtiennent immédiatement, lorsque les intégrales sont régulières dans le voisinage de ce point. En effet on les déduit aisément de l'équation déterminante relative à ce point.

Il n'en est plus de même quand le point singulier est irrégulier, c'est-à-dire quand les intégrales ne sont pas régulières dans le voisinage de ce point. On n'a alors pour le calcul des multiplicateurs que des méthodes d'approximation plus ou moins rapides.

C'est ce qui arrive pour l'un des points singuliers de l'équation (1), à savoir pour le point $x=\infty$. Ce point sera en effet \emph{irrégulier} en général. Pour qu'il fût régulier, il faudrait que, le polynome $\mathrm{P}_n$ étant de degré $p$, le polynome $\mathrm{P}_{n-1}$ fût de degré $(p-1)$ au plus, le polynome $\mathrm{P}_{n-2}$ de degré $(p-2)$ au plus, etc. Dans ce cas l'équation (2) aurait toutes ses racines nulles. Si on laisse de côté ce cas très particulier, on n'a pas de méthode rapide pour trouver les multiplicateurs de la substitution $\mathrm{S}$ que subissent les intégrales de l'équation (1) quand le point $x$ décrit un cercle de rayon très grand.

Le groupe de l'équation (3) est dérivé de $n$ substitutions fondamentales correspondant aux différents points singuliers de cette équation, c'est-à-dire aux différentes racines de l'équation (2). Si ces racines sont simples, les points singuliers correspondants sont réguliers. On peut donc trouver aisément les multiplicateurs de ces substitutions fondamentales, mais pour calculer les coefficients du groupe lui-même, il faut employer des méthodes d'approximation.

Il y a toutefois entre le groupe de l'équation (3) et la substitution $\mathrm{S}$, un lien que je désirerais faire ressortir. Si nous supposons connu le groupe de l'équation (3), je dis que nous connaîtrons aussi la substitution $\mathrm{S}$.

Voici sous quelle forme nous nous donnerons les coefficients du groupe de l'équation (3). Considérons un point singulier quelconque $a_i$ de cette équation ; soient
\[
0,\quad 1,\quad 2,\quad \ldots,\quad p-2,\quad \mu_i
\]
\Folio{260}%
les racines de son équation déterminante et
\[
v_{i,1},\quad v_{i,2},\quad \ldots,\quad v_{i,p}
\]
les intégrales correspondantes de telle façon que
\[
\begin{aligned}
v_{ik}&=(z-a_i)^{k-1}\Phi(z)\qquad (k=1,2,\ldots,p-1),\\
v_{ip}&=(z-a_i)^{\mu_i}\Phi(z),
\end{aligned}
\]
$\Phi(z)$ étant holomorphe dans le voisinage du point $a_i$. Soit $b_i$ un point très voisin du point $a_i$. Opérons de même pour chacun des points singuliers ; joignons $b_ib_j$ ; quand la variable $z$ ira de $b_i$ en $b_j$ en suivant la droite $b_ib_j$, les intégrales $v_{ik}$ prendront certaines valeurs qui pourront s'exprimer linéairement à l'aide des intégrales $v_{j.k}$.

En d'autres termes, il y aura une substitution linéaire $\mathrm{S}_{ij}$ qui changera les intégrales $v_{ik}$ dans les intégrales $v_{jk}$, de telle façon qu'on puisse écrire avec la notation symbolique ordinairement employée :
\[
v_{jk}=v_{ik}\cdot \mathrm{S}_{ij}.
\]
La connaissance des substitutions $\mathrm{S}_{ij}$ suffit pour déterminer le groupe de l'équation (3). Ce sont en effet les substitutions que j'ai appelées \emph{auxiliaires} dans mon Mémoire sur les groupes des équations linéaires (\emph{Acta mathematica}, t.~4, p.~207 ; 1884)\footnote{\emph{Œuvres}, t.~II, p.~300.}. Il est à remarquer que ces substitutions ne sont pas indépendantes les unes des autres.

On voit aisément que si l'on connaît $(n-1)$ des substitutions $\mathrm{S}_{ij}$ (convenablement choisies) on connaîtra toutes les autres (\emph{loc. cit.}, p.~207). Nous conserverons néanmoins, pour plus de symétrie dans les notations, les $n(n-1)$ substitutions $\mathrm{S}_{ij}$ et $\mathrm{S}_{ji}$.

Nous achèverons de définir les intégrales $v_{ik}$ grâce à la convention suivante :

1\textsuperscript{o} si $k=p$, $\Phi(z)$ se réduit à $1$ pour $z=a_i$ ;

2\textsuperscript{o} si $k<p$, $\Phi(z)$ se réduit à $1$ et ses $(p-1-k)$ premières dérivées s'annulent pour $z=a_i$.

Cela posé, supposons d'abord $x$ réel positif et très grand. Supposons que les droites $a_ib_i$ qui sont très petites soient parallèles à l'axe des parties réelles et de telle façon que :
\[
\mathrm{R}(b_i)<\mathrm{R}(a_i).
\]

Soit $\mathrm{D}_i$ une demi-droite parallèle à cet axe, partant du point $b_i$ et s'étendant à l'infini du côté des parties réelles négatives. Soit $\mathrm{C}_i$ un cercle décrit du
\Folio{261}%
point $a_i$ comme centre, avec $a_ib_i$ pour rayon. Soit $l_i$ un contour formé de la droite $\mathrm{D}_i$, du cercle $\mathrm{C}_i$ et de la droite $\mathrm{D}_i$ prise en sens contraire. Soit :
\[
y_i=\int v_{ip}e^{zx}\,dz,
\]
prise le long du contour $l_i$.

Supposons maintenant un chemin quelconque $\mathrm{E}_i$ partant du point $b_i$ et s'étendant à l'infini de telle façon que l'argument de $z$ tende vers la limite $\pi$. Soit $\mathrm{L}_i$ un contour formé du chemin $\mathrm{E}_i$, du cercle $\mathrm{C}_i$ et du chemin $\mathrm{E}_i$ pris en sens contraire. Cherchons à évaluer l'intégrale
\[
\mathrm{J}=\int v_{ip}e^{zx}\,dz,
\]
le long du contour $\mathrm{L}_i$.

Je puis toujours supposer que le chemin $\mathrm{E}_i$ ait été remplacé par un contour $\mathrm{E}'_i$ équivalent, c'est-à-dire tel que l'on puisse transformer, par une déformation continue, $\mathrm{E}_i$ en $\mathrm{E}'_i$ sans franchir aucun point singulier. La valeur de l'intégrale $\mathrm{J}$ n'en sera pas changée.

Or on pourra toujours trouver un chemin $\mathrm{E}'_i$ équivalent à $\mathrm{E}_i$ et formé de la façon suivante : ce chemin se réduira à une ligne brisée dont les sommets seront des points $c_j$, infiniment voisins de divers points singuliers $a_j$. Le premier de ces sommets sera $b_i=c_i$. Le sommet suivant sera $c_j$, infiniment voisin d'un point singulier $a_j$, mais pouvant être différent de $b_j$. Puis viendra $c_k$ infiniment voisin d'un point singulier $a_k$, et ainsi de suite. Enfin la ligne brisée $\mathrm{E}'_i$ se terminera par une demi-droite partant du dernier sommet, parallèle à l'axe des parties réelles et dirigée du côté des parties réelles négatives.

Nous pourrons supposer que le contour formé de la ligne brisée $\mathrm{E}'_i$ et de la demi-droite $\mathrm{D}_i$ ne contient pas à son intérieur d'autre point singulier que ceux qui sont infiniment voisins d'un des sommets de $\mathrm{E}'_i$. Il est évidemment possible de déformer d'une manière continue ce contour, jusqu'à ce qu'il aille passer infiniment près de chacun des points singuliers qu'il contient à son intérieur (et cela sans lui faire franchir aucun point singulier).

Supposons maintenant que l'on étudie ce que devient l'intégrale $v_{ip}$ lorsque la variable $z$ partant du point $b_i$ décrit la ligne brisée $\mathrm{E}'_i$. Au moment où nous arriverons en un sommet $c_j$ de cette ligne brisée, infiniment voisin d'un point singulier $a_j$, et que nous serons par conséquent dans le domaine de ce point singulier, l'intégrale $v_{ip}$ pourra s'exprimer linéairement à l'aide des $p$ intégrales
\[
v_{j.1},\quad v_{j.2},\quad \ldots,\quad v_{j.p},
\]
\Folio{262}%
de telle façon qu'on aura
\[
\tag{4}
v_{i.p}=\mathrm{A}^i_{j.1}v_{j.1}+\mathrm{A}^i_{j.2}v_{j.2}+\cdots+\mathrm{A}^i_{j.p}v_{j.p}.
\]
Les coefficients $\mathrm{A}^i_{j.k}$ peuvent être regardés comme connus, car leur valeur découle immédiatement de la connaissance des substitutions $\mathrm{S}_{ij}$, c'est-à-dire de la connaissance du groupe de l'équation (3).

Cela posé, nous pouvons décomposer le contour $\mathrm{L}_i$ de la manière suivante : soit $\lambda_i$ le contour formé de la ligne brisée $\mathrm{E}'_i$ et de la demi-droite $\mathrm{D}_i$. Nous remplacerons $\mathrm{L}_i$ par le contour $\lambda_i$, par le contour $l_i$ et par le contour $\mathrm{C}_i$ pris en sens contraire. Le contour total ainsi obtenu est évidemment équivalent à $\mathrm{L}_i$.

L'intégrale
\[
\int v_{ip}e^{zx}\,dz,
\]
prise le long de $l_i$, n'est autre que $y_i$.

Si l'on appelle $\mathrm{K}$ la même intégrale prise le long de $\lambda_i$, on aura
\[
\mathrm{J}=\mathrm{K}(1-e^{2i\pi\mu_i})+y_i.
\]
Maintenant si le contour $\lambda_i$ contient un certain nombre de points singuliers
\[
a_j,\quad a_{j'},\quad a_{j''},\quad \ldots,
\]
on pourra le remplacer par les contours correspondants
\[
l_j,\quad l_{j'},\quad l_{j''},\quad \ldots.
\]
L'intégrale
\[
\int v_{ip}e^{zx}\,dz,
\]
prise le long de $l_j$, se réduit, en vertu de la relation (4), à
\[
y_i\Sic{h262a} \mathrm{A}^i_{jp},
\]
il vient donc enfin
\[
\tag{5}
\mathrm{J}=(1-e^{2i\pi\mu_i})\Sigma_j \mathrm{A}^i_{jp}y_j+y_i.
\]
On voit que si $\mu_i$ est entier négatif et si le point $a_i$ n'est pas logarithmique, il reste
\[
\mathrm{J}=y_i,
\]
quel que soit le chemin $\mathrm{L}_i$.

Cela posé, voyons ce que deviendra l'intégrale $y_i$ lorsque $x$, partant d'une valeur réelle positive très grande, reviendra à cette valeur après avoir décrit un cercle de rayon très grand. Pendant que $x$ variera de la sorte, nous serons obligés de déformer le contour $l_i$ le long duquel est prise l'intégrale $y_i$ ; car si
\Folio{263}%
l'on ne changeait pas ce contour, quand l'argument de $x$ serait devenu plus grand que $\frac{\pi}{2}$, l'intégrale aurait cessé d'être finie car la valeur absolue de $e^{xz}$ aurait pu devenir plus grande que toute quantité donnée.

Voici maintenant comment il faut déformer le contour $l_i$ ; nous conserverons le cercle $\mathrm{C}_i$ mais nous remplacerons la demi-droite $\mathrm{D}_i$ parcourue deux fois en sens inverse, par une ligne quelconque $\mathrm{E}_i$ qui partira du point $l_i$\Sic{h263a} et s'étendra à l'infini et qui devra être également parcourue deux fois en sens contraire.

\begin{center}
\hypertarget{poincare-linear-fr-fig-1}{{\small Fig. 1.}}\par\nobreak\vskip 3pt 
\begin{tikzpicture}[x=1cm,y=1cm]
  \coordinate (PoincareLinearJoin) at (3.85,2.7);
  \coordinate (PoincareLinearA) at (4.12,2.7);
  \draw (0.10,2.7) -- (PoincareLinearJoin);
  \draw (PoincareLinearA) circle[radius=0.27cm];
  \draw (PoincareLinearJoin) -- (2.59,3.49) -- (5.00,4.46)
    -- (6.51,1.05) -- (3.82,0.07) -- (0,0.07);
  \fill (PoincareLinearA) circle[radius=0.75pt] node[right,inner sep=0.8pt] {\small $a$};
  \fill (2.88,3.47) circle[radius=0.75pt] node[right,inner sep=1pt] {$b$};
  \fill (4.90,4.22) circle[radius=0.75pt] node[below,inner sep=1pt] {$c$};
  \fill (6.26,1.21) circle[radius=0.75pt] node[left,inner sep=1pt] {$d$};
  \fill (3.78,0.26) circle[radius=0.75pt] node[above,inner sep=1pt] {$e$};
  \node[below left,inner sep=1pt] at (PoincareLinearJoin) {$b_i$};
  \node[right,inner sep=2pt] at (4.39,2.7) {$\mathrm{C}_i$};
  \node[below right,inner sep=1pt] at (0.07,2.7) {$\mathrm{D}_i$};
  \node[below right,inner sep=1pt] at (0,0.07) {$\mathrm{F}_i$};
\end{tikzpicture}
\end{center}

Nous nous arrangerons toujours pour que l'argument de $x$ soit à chaque instant égal à $\pi$ moins l'argument que prend $z$ en s'éloignant indéfiniment sur la ligne $\mathrm{E}_i$. De plus il faudra que la ligne $\mathrm{E}_i$ dérive de la demi-droite $\mathrm{D}_i$ par déformation continue et cela sans jamais franchir aucun point singulier.

Quand l'argument de $x$ sera revenu à la valeur zéro, après un cercle complet, la ligne $\mathrm{E}_i$ (que d'ailleurs on peut toujours, comme nous l'avons vu, supposer réduite à une ligne brisée $\mathrm{E}'_i$) prendra une forme définitive $\mathrm{F}_i$ et l'argument de $z$ à l'infini sur $\mathrm{F}_i$ sera égal à $\pi$.

Ainsi dans la \hyperlink{poincare-linear-fr-fig-1}{figure 1}, on a supposé $5$ points singuliers $a$, $b$, $c$, $d$, $e$ et l'on a figuré le cercle $\mathrm{C}_i$, la droite $\mathrm{D}_i$ et la ligne $\mathrm{F}_i$.

L'intégrale prise le long du contour formé de la ligne $\mathrm{F}_i$, du cercle $\mathrm{C}_i$ et de la ligne $\mathrm{F}_i$ prise en sens inverse, peut se calculer par le procédé que nous avons exposé un peu plus haut ; elle aura pour valeur
\[
(1-e^{2i\pi\mu_i})\Sigma \mathrm{A}^i_{j.p}y_j+y_i,
\]
en conservant les mêmes notations qu'au commencement de ce paragraphe.

\Folio{264}%
Mais cette intégrale n'est autre chose que ce que devient $y_i$ quand $x$ a décrit un cercle très grand.

Nous avons donc la valeur finale de $y_i$ exprimée linéairement à l'aide des valeurs initiales des $n$ intégrales $y_1$, $y_2$, \ldots, $y_n$. En d'autres termes, quand nous connaissons le groupe de l'équation (3), nous connaissons aussi la substitution linéaire que subissent les intégrales de l'équation (1), lorsque la variable $x$ décrit un cercle de rayon très grand. \hfill\mbox{C. Q. F. D.}

On peut d'ailleurs faire la remarque suivante. Si $\mu_i$ est entier négatif et que le point $a_i$ ne soit pas logarithmique, la valeur finale de $y_i$ ne diffère pas de la valeur initiale ; cette intégrale n'est pas altérée par la substitution linéaire que nous envisageons. On devait le prévoir puisque nous avons vu que cette intégrale se réduit alors à un polynome entier.

\Unit{lin6}
\begin{headc}
VI. --- Généralisation des paragraphes I et II.
\end{headc}

Dans le paragraphe II nous avons considéré l'équation aux différences finies
\[
\tag{1}
\mathrm{P}_k u_{n+k}+\mathrm{P}_{k-1}u_{n+k-1}+\cdots+\mathrm{P}_1u_{n+1}+\mathrm{P}_0u_n=0,
\]
où les coefficients sont des polynomes d'ordre $p$ en $n$. Nous avons vu que la limite du rapport
\[
\frac{u_{n+1}}{u_n}
\]
était en général celle des racines de l'équation
\[
\tag{2}
\mathrm{A}_k z^k+\mathrm{A}_{k-1}z^{k-1}+\cdots+\mathrm{A}_1z+\mathrm{A}_0=0,
\]
dont le module est le plus grand ; $\mathrm{A}_i$ désignant le coefficient de $n^p$ dans $\mathrm{P}_i$.

Nous avons posé ensuite
\[
\frac{\mathrm{P}_i}{\mathrm{P}_k}=\mathrm{Q}_i,\qquad \frac{\mathrm{A}_i}{\mathrm{A}_k}=\mathrm{B}_i,
\]
d'où
\[
\mathrm{B}_i=\lim \mathrm{Q}_i\qquad (n=\infty)
\]
et nous avons vu qu'on peut remplacer les équations (1) et (2) par les suivantes
\[
\tag{1\textsuperscript{\emph{bis}}}
u_{n+k}+\mathrm{Q}_{k-1}u_{n+k-1}+\cdots+\mathrm{Q}_0u_n=0,
\]
\[
\tag{2\textsuperscript{\emph{bis}}}
z^k+\mathrm{B}_{k-1}z^{k-1}+\cdots+\mathrm{B}_0=0.
\]

Nous avons vu également que le résultat subsiste encore, lorsque $\mathrm{Q}_i$ au lieu d'être le quotient de deux polynomes entiers de degré $p$ en $n$, est une fonction \emph{quelconque} de $n$, tendant vers la limite $\mathrm{B}_i$ quand $n$ croît indéfiniment.

\Folio{265}%
Si l'une des quantités $\mathrm{B}_i$ est infinie, on en conclut que le rapport $\dfrac{u_{n+1}}{u_n}$ croît indéfiniment avec $n$. C'est ce qui arrive en particulier quand le polynome $\mathrm{P}_k$ est de degré inférieur à celui des polynomes suivants $\mathrm{P}_i$.

Il est nécessaire alors d'employer l'artifice suivant :

Posons
\[
u_n=(n!)^\mu v_n,
\]
$\mu$ étant une constante réelle positive qu'il s'agit de déterminer de telle façon que $\dfrac{v_{n+1}}{v_n}$ tende vers une limite finie.

L'équation (1~\emph{bis}) devient
\[
\begin{aligned}
v_{n+k}&+\frac{\mathrm{Q}_{k-1}}{(n+k)^\mu}v_{n+k-1}\\
&+\frac{\mathrm{Q}_{k-2}}{[(n+k)(n+k-1)]^\mu}v_{n+k-2}+\cdots=0,
\end{aligned}
\]
et il s'agit de déterminer $\mu$ de telle façon que, pour $n=\infty$, les expressions
\[
\tag{3}
\frac{[(n+i)!]^\mu \mathrm{Q}_i}{[(n+k)!]^\mu}
\]
soient toutes finies sans être toutes nulles. Pour cela, il suffit d'envisager le degré en $n$ de chacune de ces expressions, c'est-à-dire l'exposant de la puissance de $n$ par laquelle il faut la diviser pour que le quotient tende vers une limite finie quand $n$ croît indéfiniment. Supposons que le coefficient $\mathrm{P}_i$ de l'équation (1) soit un polynome entier de degré $p_i$ en $n$ ; $\mathrm{Q}_i$ sera alors de degré $(p_i-p_k)$. Or
\[
\frac{(n+k)!}{(n+i)!}
\]
est un polynome d'ordre $k-i$ en $n$. Donc le degré en $n$ de l'expression (3) est
\[
p_i-p_k-\mu(k-i).
\]
Il faut donc donner à $\mu$ la plus petite valeur qui satisfasse aux inégalités
\[
\tag{4}
p_k+\mu k\geqq p_i+\mu i.
\]
Si l'on choisit justement pour $\mu$ cette plus petite valeur, toutes ces inégalités seront satisfaites, de telle sorte que toutes les expressions (3) tendront vers une limite finie et une d'elles au moins se réduira à une égalité, de telle sorte que toutes les expressions (3) ne tendront pas vers zéro.

On peut trouver graphiquement cette plus petite valeur de $\mu$ de la manière suivante ; on marquera tous les points qui ont pour abscisse $i$ et pour ordonnée $p_i$ ; on construira le polygone convexe qui enveloppe tous ces points, et
\Folio{266}%
celui des côtés de ce polygone qui aboutira au point $(k,p_k)$ nous donnera $\mu$ par son coefficient angulaire. On trouvera dans la \hyperlink{poincare-linear-fr-fig-2}{figure 2} un exemple de cette détermination de $\mu$, en supposant
\[
k=5,\qquad p_5=p_4=p_2=2,\qquad p_3=p_1=3,\qquad p_0=4.
\]

\begin{center}
\hypertarget{poincare-linear-fr-fig-2}{{\small Fig. 2.}}\Slp{h266a}\par\nobreak\vskip 3pt 
\begin{tikzpicture}[x=0.78cm,y=0.88cm]
  \draw (0,0) -- (7.2,0);
  \draw (0,0) -- (0,3.8) node[above,inner sep=2pt] {$\mathrm{F}$}
    -- (2.9,3.0) node[above,inner sep=2pt] {$\mathrm{C}$}
    -- (5.0,1.9) node[right,inner sep=2pt] {$\mathrm{A}$} -- (5.0,0);
  \draw (2.9,3.0) -- (2.9,0);
  \draw[dashed] (1.05,0) -- (1.05,2.77);
  \draw[dashed] (2.0,0) -- (2.0,1.38);
  \draw[dashed] (3.92,0) -- (3.92,1.77);
  \fill (1.05,2.77) circle[radius=0.85pt] node[left,inner sep=2pt] {$\mathrm{E}$};
  \fill (2.0,1.38) circle[radius=0.85pt] node[left,inner sep=2pt] {$\mathrm{D}$};
  \fill (3.92,1.77) circle[radius=0.85pt] node[left,inner sep=2pt] {$\mathrm{B}$};
\end{tikzpicture}
\end{center}

Les points $\mathrm{A}$, $\mathrm{B}$, $\mathrm{C}$, $\mathrm{D}$, $\mathrm{E}$, $\mathrm{F}$ correspondent respectivement aux polynomes $\mathrm{P}_5$, $\mathrm{P}_4$, $\mathrm{P}_3$, $\mathrm{P}_2$, $\mathrm{P}_1$, $\mathrm{P}_0$ et c'est le côté $\mathrm{AC}$ du polygone $\mathrm{ACFD}$ dont le coefficient angulaire donne la valeur de $\mu$.

Soit alors $\mathrm{C}_i$ la limite de l'expression (3) pour $n=\infty$, on formera l'équation
\[
\tag{2\textsuperscript{\emph{ter}}}
z^k+\mathrm{C}_{k-1}z^{k-1}+\cdots+\mathrm{C}_1z+\mathrm{C}_0=0.
\]

Soit $\alpha$ celle des racines de cette équation qui a le module le plus grand, nous aurons
\[
\lim\frac{u_{n+1}}{u_n}(n+1)^{-\mu}=\alpha\qquad (\text{pour }n=\infty).
\]

Supposons maintenant que tous les $\mathrm{B}_i$ soient nuls, le rapport $\dfrac{u_{n+1}}{u_n}$ tendra vers zéro. Pour se rendre compte de la façon dont ce rapport tend vers zéro, on cherchera encore la plus petite valeur de $\mu$ qui satisfasse aux inégalités (4) ; cette valeur sera cette fois négative. On posera encore
\[
u_n=(n!)^\mu v_n,
\]
et l'équation (1\textsuperscript{\emph{bis}}) deviendra
\[
\tag{1\textsuperscript{\emph{ter}}}
v_{n+k}+\sum\left[\frac{(n+i)!}{(n+k)!}\right]^\mu \mathrm{Q}_i v_{n+i}=0;
\]
on formera l'équation\Slp{h266b}
\[
\tag{2\textsuperscript{\emph{ter}}}
y^k\Sic{h266c}+\Sigma \mathrm{C}_i z^i=0,
\]
en appelant $\mathrm{C}_i$ la limite pour $n$ infini, du coefficient de $v_{n+i}$ dans l'équation (1\textsuperscript{\emph{ter}}).

Si l'on désigne ensuite par $\alpha$ celle des racines de (2\textsuperscript{\emph{ter}}) dont le module est
\Folio{267}%
le plus grand on aura
\[
\lim\frac{u_{n+1}}{u_n}(n+1)^{-\mu}=\alpha\qquad (\text{pour }n=\infty).
\]
La même méthode peut s'appliquer aux équations
\[
\tag{1}
\mathrm{P}_n\frac{d^ny}{dx^n}+\mathrm{P}_{n-1}\frac{d^{n-1}y}{dx^{n-1}}+\cdots+\mathrm{P}_1\frac{dy}{dx}+\mathrm{P}_0y=0,
\]
\[
\tag{2}
\mathrm{A}_n z^n+\mathrm{A}_{n-1}z^{n-1}+\cdots+\mathrm{A}_1z+\mathrm{A}_0=0,
\]
\[
\tag{1\textsuperscript{\emph{bis}}}
\frac{d^ny}{dx^n}+\mathrm{Q}_{n-1}\frac{d^{n-1}y}{dx^{n-1}}+\cdots+\mathrm{Q}_1\frac{dy}{dx}+\mathrm{Q}_0y=0,
\]
\[
\tag{2\textsuperscript{\emph{bis}}}
z^n+\mathrm{B}_{n-1}z^{n-1}+\cdots+\mathrm{B}_1z+\mathrm{B}_0=0,
\]
envisagées dans le paragraphe II.

Supposons que quelques-uns des $\mathrm{B}$ deviennent infinis ou que tous les $\mathrm{B}$ deviennent nuls. Dans le premier cas la dérivée logarithmique de $y$ tendra vers l'infini, dans le second cas vers zéro.

On pourra toujours trouver deux nombres $\mathrm{C}_i$ et $\mu_i$ tels que
\[
\lim\frac{\mathrm{Q}_i}{\mathrm{C}_i x^{\mu_i}}=1\qquad (\text{pour }x=\infty).
\]
\[
\text{Si }\mu_i=0,\enspace \mathrm{B}_i=\mathrm{C}_i;
\qquad \text{si }\mu_i>0,\enspace \mathrm{B}_i=\infty;
\qquad \text{si }\mu_i<0,\enspace \mathrm{B}_i=0.
\]

On considérera alors l'équation
\[
\tag{2\textsuperscript{\emph{ter}}}
z^n+\mathrm{C}_{n-1}x^{\mu_{n-1}}z^{n-1}+\cdots+\mathrm{C}_1x^{\mu_1}z+\mathrm{C}_0x^{\mu_0}=0.
\]

Si dans cette équation on pose $z=tx^\lambda$, elle devient
\[
t^n+\Sigma \mathrm{C}_i x^{\mu_i-\lambda(n-i)}t^i=0.
\]

On donnera à $\lambda$ une valeur telle que tous les exposants $\lambda_i-\lambda(n-i)$\Sic{h267a} soient tous nuls ou négatifs, sans être tous négatifs ; et faisant $x=\infty$ dans l'équation précédente, il viendra
\[
\tag{2\textsuperscript{\emph{quater}}}
t^n+\Sigma \mathrm{C}'_i t^i=0,
\]
où
\[
\begin{aligned}
\mathrm{C}'_i&=\mathrm{C}_i\qquad \text{si }\mu_i=\lambda(n-i),\\
\mathrm{C}'_i&=0\phantom{{}_i}\qquad \text{si }\mu_i<\lambda(n-i).
\end{aligned}
\]

L'équation (2\textsuperscript{\emph{quater}}) en $t$ aura alors toutes ses racines finies, sans qu'elles soient toutes nulles. J'appellerai $\alpha$ celle de ces racines dont la partie réelle est la plus grande. Je dis qu'on aura en général
\[
\lim x^{-\lambda}\frac{dy}{y\,dx}=\alpha.
\]

\Folio{268}%
Pour le démontrer, changeons de variable en posant
\[
\xi=x^\rho,
\]
$\rho$ étant un exposant qu'il reste à déterminer ; il viendra
\[
\frac{d^ky}{dx^k}=\Sigma_i \mathrm{D}_{ik}x^{i\rho-k}\frac{d^iy}{d\xi^i}
\qquad (i=1,2,\ldots,k),
\]
les $\mathrm{D}$ étant des coefficients numériques.

L'équation (1\textsuperscript{\emph{bis}}) devient alors
\[
\tag{$1^a$}
\Sigma \mathrm{Q}_k\mathrm{D}_{ik}x^{i\rho-k}\frac{d^iy}{d\xi^i}=0.
\]

Dans cette équation le coefficient de $\dfrac{d^ny}{d\xi^n}$ s'écrit
\[
\mathrm{D}_{nn}x^{n\rho-n}.
\]

Posons
\[
\mathrm{R}_n=1,\qquad
\mathrm{R}_i=\frac{\Sigma \mathrm{Q}_k \mathrm{D}_{ik}x^{i\rho-k}}{\mathrm{D}_{nn}x^{n\rho-n}}.
\]

Remplaçons dans $\mathrm{R}_i$ la lettre $x$ par sa valeur $\xi^{\frac{1}{\rho}}$, et l'équation ($1^a$) deviendra
\[
\tag{$1^b$}
\Sigma \mathrm{R}_i\frac{d^iy}{d\xi^i}=0.
\]

Quel est le degré du coefficient $\mathrm{R}_i$ en $\xi$ ? Le degré de $\mathrm{Q}_k$ est égal à $\dfrac{\mu_k}{\rho}$ ; posons
\[
\nu_k=\frac{\mu_k}{\rho}+\frac{n-k}{\rho}.
\]

Le degré de $\mathrm{R}_i$ en $\xi$ sera la plus grande des $(n-i+1)$ quantités
\[
\nu_k+i-n\qquad (k=i,i+1,i+2,\ldots,n).
\]

Nous voulons que les degrés de tous les $\mathrm{R}_i$ soient tous nuls ou négatifs sans être tous négatifs. Nous choisirons donc $\rho$ de manière à satisfaire aux inégalités
\[
\frac{\mu_k+n-k}{\rho}+i-n\leqq 0\qquad (i=1,2,\ldots,k).
\]
Le degré de $\mathrm{R}_0$ est d'ailleurs égal à $\dfrac{\mu_0+n}{\rho}-n$. Donc les inégalités précédentes peuvent se ramener aux suivantes :
\[
\frac{\mu_k+n-k}{\rho}+k-n\leqq 0\qquad (k=0,1,2,\ldots,n-1)
\]
ou bien
\[
\rho\geqq\frac{\mu_k+n-k}{n-k}.
\]

\Folio{269}%
On prendra pour $\rho$ la plus petite valeur qui satisfasse à ces inégalités. Comparons $\rho$ à la quantité que nous avons appelée plus haut $\lambda$. Celle-ci était définie par les inégalités
\[
\mu_k-\lambda(n-k)\leqq 0
\]
ou
\[
\lambda\geqq\frac{\mu_k}{n-k}.
\]
On a donc
\[
\rho=\lambda+1.
\]

Si l'on donne à $\rho$ cette valeur, les coefficients $\mathrm{R}_i$ tendent vers des limites finies, quand $x$ croît indéfiniment. Les conclusions du paragraphe II sont donc applicables à l'équation (1\textsuperscript{\emph{bis}}). Formons donc l'équation (2\textsuperscript{\emph{bis}}) qui joue par rapport à (1\textsuperscript{\emph{bis}}) le même rôle que (2) par rapport à (1). Si nous posons
\[
\lim \mathrm{R}_i=\mathrm{E}_i\qquad (x=\infty),
\]
cette équation s'écrira
\[
\tag{$2^b$}
\Sigma \mathrm{E}_i z^i=0,
\]
et si $\beta$ est celle des racines de cette équation dont la partie réelle est la plus grande, on aura en général
\[
\lim\frac{dy}{y\,d\xi}=\lim\frac{x^{-\lambda}}{\rho}\frac{dy}{y\,dx}=\beta.
\]
Il reste à déterminer $\mathrm{E}_i$.

Pour cela reprenons l'expression
\[
\mathrm{R}_i=\Sigma \mathrm{Q}_k\frac{\mathrm{D}_{ik}}{\mathrm{D}_{nn}}x^{(i-n)\rho-k+n}.
\]

Parmi les termes du second membre, il pourra y en avoir dont le degré en $x$ est négatif et d'autres dont le degré en $x$ est nul. Nous n'avons pas à tenir compte des premiers dont la limite est évidemment nulle pour $x$ infini.

Or si $k>i$, les inégalités (5) montrent que le degré en $x$ de
\[
\mathrm{Q}_k x^{(i-n)\rho-k+n}
\]
est toujours négatif. Il reste donc
\[
\mathrm{E}_i=\lim \mathrm{Q}_i\frac{\mathrm{D}_{ii}}{\mathrm{D}_{nn}}x^{(i-n)(\rho-1)}.
\]
Or il est aisé de voir que
\[
\mathrm{D}_{ii}=\rho^i,
\]
il reste donc
\[
\mathrm{E}_i=\mathrm{C}_i\rho^{i-n},\qquad \text{si }\mu_i=\lambda(n-i),
\]
et
\[
\mathrm{E}_i=0,\qquad \text{si }\mu_i<\lambda(n-i).
\]

\Folio{270}%
Donc pour passer de l'équation (2\textsuperscript{\emph{bis}}) à l'équation (2\textsuperscript{\emph{quater}}), il suffit de poser
\[
z=\frac{t}{\rho},
\]
il vient donc
\[
\beta=\frac{\alpha}{\rho}
\]
et
\[
\lim x^{-\lambda}\frac{dy}{y\,dx}=\alpha.
\]
\begin{flushright}C. Q. F. D.\end{flushright}

On peut tirer de là une conclusion importante. Soit $\gamma$ un nombre réel positif plus grand que la partie réelle de $\dfrac{\alpha}{\rho}$. Je dis que
\[
v=ye^{-\gamma x^\rho}
\]
tendra vers zéro quand $x$ croîtra indéfiniment par valeurs réelles positives. Il viendra en effet
\[
\frac{dv}{v\,dx}=\frac{dy}{y\,dx}-\gamma\rho x^\lambda,
\]
d'où
\[
\lim x^{-\lambda}\frac{dv}{v\,dx}=\alpha-\gamma\rho,
\]
ou
\[
\lim\mathrm{R}\left(x^{-\lambda}\frac{dv}{v\,dx}\right)=\mathrm{R}(\alpha-\gamma\rho)<0,
\]
$\mathrm{R}(u)$ désignant toujours la partie réelle de $u$. Soit maintenant $\delta$ un nombre positif tel que
\[
\mathrm{R}(\alpha-\gamma\rho)<-\delta<0.
\]
Donc, à partir d'une certaine valeur $x_0$ de $x$, on aura
\[
\mathrm{R}\left(\frac{dv}{v\,dx}\right)<-\delta x^\lambda,
\]
d'où
\[
|v|<|v_0|e^{-\frac{\delta x^\rho}{\rho}},
\]
$v_0$ désignant la valeur de $v$ pour $x=x_0$,
\[
\text{et par suite }\qquad \lim v=0.
\]
\begin{flushright}C. Q. F. D.\end{flushright}

Cette proposition, comme le résultat analogue démontré à la fin du paragraphe I ne souffre aucune exception.

Une dernière remarque : comme $\rho$ est essentiellement réel positif, la méthode précédente se trouve en défaut quand on a pour tous les $\mu_k$
\[
\frac{\mu_k}{n-k}+1\leqq 0
\]
\Folio{271}%
ou
\[
\mu_k\leqq -(n-k).
\]

Mais on n'a pas à s'inquiéter de ce cas d'exception, car les intégrales de l'équation (1) sont alors \emph{régulières} pour $x$ très grand.

% Printed running head: SUR LES ÉQUATIONS LINÉAIRES AUX DIFFÉRENTIELLES ORDINAIRES, ETC.
\Unit{lin7}
\begin{headc} \textbf{VII. --- Des séries de polynomes.} \end{headc}

Les conclusions des paragraphes II et VI sont susceptibles d'une application importante. Elles permettent en effet de résoudre le problème suivant.

Soient
\[
\mathrm{P}_0(x),\quad \mathrm{P}_1(x),\quad \mathrm{P}_2(x),\quad\ldots,\quad \mathrm{P}_n(x),\quad\ldots
\]
une infinité de polynomes entiers en $x$, liés entre eux par une relation de récurrence de la forme suivante :
\[
\tag{1} \mathrm{Q}_k\mathrm{P}_{n+k}+\mathrm{Q}_{k-1}\mathrm{P}_{n+k-1}+\cdots+\mathrm{Q}_1\mathrm{P}_{n+1}+\mathrm{Q}_0\mathrm{P}_n=0,
\]
où les $\mathrm{Q}$ sont des polynomes entiers en $n$ et en $x$. Formons maintenant la série
\[
\tag{2} \alpha_0\mathrm{P}_0+\alpha_1\mathrm{P}_1+\cdots+\alpha_n\mathrm{P}_n+\cdots,
\]
où les $\alpha$ sont des coefficients constants quelconques. Cette série sera convergente tant que le point $x$ restera intérieur à une certaine région du plan, et divergera quand le point $x$ sortira de cette région. On demande quelle est la courbe qui limite cette région de convergence.

J'avais donné une solution de ce problème dans une communication que j'ai faite à la Société mathématique de France en novembre 1882 et dans une Note que j'ai présentée à l'Académie des Sciences de Paris le 5 mars 1883\footnote{Ce Tome, p.~223.}.

Voici quelle est la méthode que j'employais. J'envisageais la série suivante :
\[
\tag{3} y=\mathrm{P}_0+z\mathrm{P}_1+\cdots+z^n\mathrm{P}_n+\cdots
\]
qui représente une fonction de $z$ et de $x$. On voit aisément que cette fonction satisfait à une équation différentielle de la forme suivante :
\[
\tag{4} \mathrm{R}_p\frac{d^py}{dz^p}+\mathrm{R}_{p-1}\frac{d^{p-1}y}{dz^{p-1}}+\cdots+\mathrm{R}_1\frac{dy}{dz}+\mathrm{R}_0y=\mathrm{S},
\]
où les coefficients $\mathrm{R}$ et le terme tout connu $\mathrm{S}$ sont des polynomes entiers en $x$
\Folio{272}%
et en $z$\footnote{L'entier $p$ est le degré le plus élevé des $\mathrm{Q}_i$ en $n$, le coefficient $\mathrm{R}_{p-i}$ est le produit de $z^{p-i}$ par un polynome en $z$ de degré $k$; la démonstration en sera donnée plus loin.\par\hfill (J. D.)}. On obtiendra les points singuliers des intégrales de cette équation (en regardant un instant $x$ comme une constante et $z$ comme la seule variable) en égalant à zéro le coefficient $\mathrm{R}_p$. Soit
\[
z=\alpha
\]
celle des racines de l'équation $\mathrm{R}_p=0$ (qui est une équation algébrique en $z$) dont le module est le plus petit. La condition nécessaire et suffisante pour que la série (3) converge (en laissant de côté certains cas exceptionnels) c'est que
\[
\operatorname{mod} z<\operatorname{mod}\alpha.
\]
Or $\alpha$ est évidemment une fonction de $x$. Donc pour une valeur quelconque supposée donnée de $z$, la courbe qui limitera la région de convergence de la série (3) dans le plan des $x$ aura pour équation
\[
\operatorname{mod}\alpha=\operatorname{mod} z.
\]
On en conclut aisément que, si les coefficients de la série (2) sont tels que $\sqrt[n]{\alpha_n}$ tende vers une limite finie et déterminée quand $n$ croît indéfiniment, la courbe qui limitera la région de convergence de la série (2) aura pour équation
\[
\operatorname{mod}\alpha=\mathrm{const.}
\]
Cette méthode a, on le voit, l'inconvénient d'être sujette à objection lorsque $\sqrt[n]{\alpha_n}$ ne tend pas vers une limite déterminée.

Depuis M. Pincherle a publié dans les \emph{Annali di Matematica} un Mémoire où il traite par la même méthode des questions analogues. (\emph{Sui sistemi di functioni\Sic{h272a} analitiche \ldots}, 2\textsuperscript{e} série, t.~12.)

M. Pincherle envisage une fonction quelconque $\Phi(x,z)$, la développe en série selon les puissances croissantes de $x$ et de $z$; il ordonne ensuite cette série suivant les puissances de $z$ de telle façon que l'on ait
\[
\tag{5} \Phi(x,z)=\Phi_0+\Phi_1z+\Phi_2z^2+\cdots+\Phi_nz^n+\cdots,
\]
$\Phi_0$, $\Phi_1$, $\Phi_2$, \ldots\ étant des fonctions de $x$. Si l'on connaît les points singuliers de $\Phi(x,z)$ considérée comme fonction de $z$, on trouvera aisément, comme nous venons de le voir, les conditions de convergence de la série (5). Considérant ensuite la série plus générale
\[
\tag{$5^{\mathit{bis}}$} \alpha_0\Phi_0+\alpha_1\Phi_1+\cdots+\alpha_n\Phi_n+\cdots,
\]
\Folio{273}%
où les $\alpha$ sont des coefficients quelconques, M. Pincherle en détermine les conditions de convergence en recherchant un nombre tel que
\[
\lim\alpha_n(\mathrm{R}+\varepsilon)^{-n}=0,\qquad \lim\alpha_n(\mathrm{R}-\varepsilon)^{-n}=\infty\qquad(\text{pour } n=\infty).
\]
quelque petite que soit la quantité positive $\varepsilon$. Il est clair alors que la série ($5^{\mathit{bis}}$) sera convergente ou divergente en même temps que
\[
\Phi_0+\Phi_1\mathrm{R}+\Phi_2\mathrm{R}^2+\cdots+\Phi_n\mathrm{R}^n+\cdots.
\]

Cette méthode, employée presque simultanément par M. Pincherle et par moi, est sujette à l'inconvénient que j'ai signalé plus haut. C'est ce qui m'a décidé à l'abandonner et à employer de préférence les résultats des paragraphes II et VI du présent Mémoire.

La relation de récurrence (1) est tout à fait analogue à l'équation (1) du paragraphe II. Les polynomes $\mathrm{P}_n$ y jouent le même rôle que jouaient dans ce paragraphe les quantités inconnues $u_n$ et les coefficients $\mathrm{Q}$ sont des polynomes entiers en $n$, pourvu qne\Sic{h273a} nous regardions un instant $x$ comme une constante.

La règle du paragraphe cité nous permettra donc de déterminer la limite du rapport
\[
\frac{\mathrm{P}_{n+1}}{\mathrm{P}_n}\qquad(\text{pour } n=\infty).
\]

Supposons en effet que les polynomes $\mathrm{Q}$ soient d'ordre $p$ en $n$, et soit $\mathrm{A}_i$ le coefficient de $n^p$ dans $\mathrm{Q}_i$. Formons l'équation
\[
\tag{6} \mathrm{A}_kz^k+\mathrm{A}_{k-1}z^{k-1}+\cdots+\mathrm{A}_1z+\mathrm{A}_0=0.
\]
Elle sera analogue à l'équation (2) du paragraphe II.

Il est à remarquer qne\Sic{h273b} les coefficients $\mathrm{A}$ sont des fonctions de $x$.

Imaginons que $\alpha$ soit celle des racines de l'équation (6) dont le module est le plus grand, $\alpha$ sera aussi une fonction de $x$ et l'on aura, en général,
\[
\tag{7} \lim\frac{\mathrm{P}_{n+1}}{\mathrm{P}_n}=\alpha
\]
et, par conséquent,
\[
\tag{8} \lim\left|\frac{\mathrm{P}_{n+1}}{\mathrm{P}_n}\right|=|\alpha|.
\]

Cela posé, quelles sont les conditions de convergence de la série (2)?

Formons la série de puissances
\[
\tag{9} \alpha_0+\alpha_1t+\alpha_2t^2+\cdots+\alpha_nt^n+\cdots.
\]

% p. 273 printer signature H. P. --- I., 35
\Folio{274}%
Elle aura un certain rayon de convergence $\rho$, c'est-à-dire qu'elle convergera pourvu que
\[
|t|<\rho.
\]

Je dis que, si nous laissons de côté certains cas exceptionnels, sur lesquels nous reviendrons plus loin, la condition nécessaire et suffisante pour que la série (2) converge s'écrira
\[
|\alpha|<\rho.
\]

En effet considérons une valeur de $x$ pour laquelle cette condition soit remplie. On trouvera toujours un nombre $t$ tel que
\[
|\alpha|<|t|<\rho.
\]

Pour cette valeur de $t$ la série (9) convergera; de plus on aura, à partir d'un certain rang,
\[
\begin{aligned} |\mathrm{P}_n|&<t^n,\\ |\alpha_n\mathrm{P}_n|&<|\alpha_nt^n|. \end{aligned}
\]

Donc tous les termes de la série (2) seront plus petits en valeur adsolue\Sic{h274a} que les termes correspondants d'une série convergente. Donc la série (2) convergera.\hfill C. Q. F. D.

Supposons au contraire
\[
|\alpha|>\rho.
\]

Nous choisirons $t$ de telle façon que
\[
|\alpha|>|t|>\rho.
\]
Il en résultera que la série (9) sera divergente et que la série (2), dont chaque terme est plus grand en valeur absolue que le terme correspondant de la série (9), divergera également.\hfill C. Q. F. D.

Il résulte de là que les \emph{courbes de convergence} des séries de la forme (2), c'est-à-dire les courbes qui limitent les régions du plan où les séries de cette forme convergent, ont pour équation générale
\[
|\alpha|=\mathrm{const.}
\]

Voici quelques exemples : Soit d'abord
\[
(n^2+1)\mathrm{P}_{n+2}-2n^2x\mathrm{P}_{n+1}+(n^2+x^2)\mathrm{P}_n=0
\]
la relation de récurrence qui lie trois polynomes $\mathrm{P}$ consécutifs.

Formons l'équation (6), elle s'écrira
\[
z^2-2zx+1=0,
\]
\Folio{275}%
et aura pour solutions
\[
z=x\pm\sqrt{x^2-1},
\]
on en conclura que les courbes de convergence ont pour équations
\[
\left|x\pm\sqrt{x^2-1}\right|=\mathrm{const.}
\]
si l'on a soin de choisir le signe $+$ ou le signe $-$ de telle façon que le premier membre soit aussi grand que possible.

Posons
\[
x=\frac12\left(\xi+\frac1\xi\right),
\]
il viendra
\[
x^2-1=\frac14\left(\xi-\frac1\xi\right)^2,
\]
d'où
\[
x\pm\sqrt{x^2-1}=\xi\quad\text{ou}\quad\frac1\xi.
\]

A chaque valeur de $x$ correspondent deux valeurs de $\xi$ dont le produit est égal à $1$. L'une d'elles aura donc son module plus grand que $1$, l'autre son module plus petit que $1$. Nous choisirons celle dont le module est plus grand que $1$. On aura alors
\[
\xi|\Sic{h275a}>\left|\frac1\xi\right|
\]
et par conséquent les courbes de convergence auront pour équation
\[
|\xi|=\mathrm{const.}
\]

Soit
\[
|\xi|=t,\qquad \xi=te^{i\Phi},
\]
il viendra
\[
x=\frac12\left(t+\frac1t\right)\cos\Phi+\frac i2\left(t-\frac1t\right)\sin\Phi.
\]
Les coordonnées du point $x$ auront pour expression
\[
\frac12\left(t+\frac1t\right)\cos\Phi\quad\text{et}\quad\frac12\left(t-\frac1t\right)\sin\Phi.
\]

Pour avoir les courbes de convergence, il faudra donner à $t$ une valeur constante et faire varier $\Phi$ de $0$ à $2\pi$. On obtiendra ainsi une ellipse ayant pour foyers les points $\pm1$. Ce sont donc ces ellipses qui sont les courbes de convergence des séries de la forme
\[
\alpha_0\mathrm{P}_0+\alpha_1\mathrm{P}_1+\alpha_2\mathrm{P}_2+\cdots+\alpha_n\mathrm{P}_n+\cdots.
\]

\Folio{276}%
Comme deuxième exemple, supposons que la relation de récurrence (1) s'écrive
\[
(n^2+1)\mathrm{P}_{n+2}-2n^2x\mathrm{P}_{n+1}+(n^2x^2-n^2)\mathrm{P}_n=0.
\]

L'équation (6) s'écrira
\[
z^2-2zx+x^2-1=0,
\]
et aura pour racines
\[
z=x\pm1.
\]

Si donc $\rho$ est le rayon de convergence de la série $\sum\alpha_nt^n$, les conditions de convergence de la série $\sum\alpha_n\mathrm{P}_n$ s'écriront
\[
|x+1[\Sic{h276a}<\rho,\qquad |x-1|<\rho.
\]

La région de convergence se composera donc de la partie commune à deux cercles décrits avec $\rho$ pour rayon, des points $+1$ et $-1$ comme centres. Les courbes de convergence seront donc formées de deux arcs de cercle de même rayon, ayant pour centres ces deux points et limités en leurs points d'intersection sur l'axe des parties imaginaires.

Il est à remarquer que ces deux cercles ne se coupent que si leur rayon est plus grand que $1$. La série $\sum\alpha_n\mathrm{P}_n$ ne converge donc pour aucune valeur de $x$ si la série $\sum\alpha_n$ n'est point convergente.

Passons maintenant aux cas d'exception dont j'ai parlé plus haut et que nous avions provisoirement laissés de côté. Le premier de ces cas se présente quand l'équation (6) a deux racines qui, sans être égales, ont même module et un module plus grand que celui de toutes les autres. Ce cas ne se présentera en général que pour des valeurs particulières de $x$, à moins que l'équation (6) ne soit de la forme
\[
[z-\varphi(x)][z-e^{i\alpha}\varphi(x)]\Phi(z,x)=0,
\]
$\alpha$ désignant une constante, $\varphi(x)$ une fonction de $x$ et $\Phi$ un polynome entier en $z$. Il arrive alors que le cas exceptionnel dont nous parlons se présentera pour toutes les valeurs de $x$ ou pour toute une région du plan. Mais on pourrait voir que les résultats qui ont été exposés dans ce paragraphe n'en subsistent pas moins. Nous n'avons donc pas à nous inquiéter de ce premier cas exceptionnel.

Le second cas est plus important. Nous avons vu dans le paragraphe II que si $u_n$ est l'intégrale générale de l'équation (1) de ce paragraphe, et si $\alpha$, $\beta$, \ldots, $\lambda$ sont les racines de l'équation (2) rangées par ordre de module décroissant, on a \emph{en général}
\[
\lim\frac{u_{n+1}}{u_n}=\alpha,
\]
\Folio{277}%
mais que pour \emph{certaines intégrales particulières} ou\Sic{h277a} peut avoir
\[
\lim\frac{u_{n+1}}{u_n}=\beta,\ \gamma,\ \ldots\quad\text{ou}\quad\lambda.
\]
Appliquons cela au cas qui nous occupe. Nous pouvons choisir arbitrairement nos $k$ premiers polynomes $\mathrm{P}_0$, $\mathrm{P}_1$, \ldots, $\mathrm{P}_{k-1}$, les polynomes suivants $\mathrm{P}_k$, $\mathrm{P}_{k+1}$, \ldots\ étant déterminés successivement par la relation de récurrence (1).

Soient $\alpha$, $\beta$, \ldots, $\lambda$ les racines de l'équation (6) rangées par ordre de module décroissant. On aura \emph{en général}
\[
\lim\frac{\mathrm{P}_{n+1}}{\mathrm{P}_n}=\alpha.
\]
c'est-à-dire que si l'on choisit d'une manière quelconque les $k$ premiers polynomes $\mathrm{P}_i$ ce n'est que pour certains choix particuliers que cette relation pourra cesser d'être vraie et qu'on pourra avoir
\[
\lim\frac{\mathrm{P}_{n+1}}{\mathrm{P}_n}=\beta,\ \gamma,\ \ldots\quad\text{ou}\quad\lambda.
\]
Ainsi pour certains choix particuliers des premiers polynomes, il pourra y avoir exception. A quelle condition un pareil cas exceptionnel pourra-t-il se présenter?

Pour nous en rendre compte cherchons à former l'équation (4). Écrivons le coefficient $\mathrm{Q}_i$ de la relation (1) sous la forme suivante :
\[
\begin{aligned} \mathrm{Q}_i={}&\mathrm{A}_{i.p}(n+i)_p+\mathrm{A}_{i.p-1}(n+i)_{p-1}+\cdots\\ &+\mathrm{A}_{1.2}\Sic{h277b}(n+i)_2+\mathrm{A}_{i.1}(n+i)_1+\mathrm{A}_{1.0}\Sic{h277b}(n+i)_0, \end{aligned}
\]
où les $\mathrm{A}$ sont des polynomes entiers en $x$ et où
\[
n_q=n(n-1)\cdots(n-q+1),\qquad n_1=n,\qquad n_0=1.
\]

Il est aisé maintenant d'écrire l'équation (4). Soit en effet, avec
\[
\mathrm{R}_q=\sum_{m=0}^k \mathrm{C}_{qm}z^m\cdot z^q,\qquad \sum \mathrm{C}_{qm}z^m\cdot z^q\frac{d^qy}{dz^q},
\]
le premier membre d'une équation de la forme (4). Substituons à la place de $y$ la série $\sum \mathrm{P}_nz^n$ et observons que $z^q\frac{d^qy}{dz^q}=\sum n_qz^n\mathrm{P}_n$, ce premier membre deviendra
\[
\begin{aligned} \sum_n z^{n+k}\sum_{q=0}^{q=p}\bigl[&n_q\mathrm{C}_{qk}\mathrm{P}_n+(n+1)_q\mathrm{C}_{q,k-1}\mathrm{P}_{n+1}\\ &+\cdots+(n+k)_0\Sic{h277c}\mathrm{C}_{q,0}\mathrm{P}_{n+k}\bigr]. \end{aligned}
\]

Nous devons nous arranger de telle sorte que tous les termes où l'exposant de $z$
\Folio{278}%
dépasse une certaine limite disparaissent. On remarquera que le coefficient de $z^{n+k}$ ne dépend que de $\mathrm{P}_n$, \ldots, $\mathrm{P}_{n+k}$ et peut s'écrire :
\[
\sum_{i=0}^{i=k}\mathrm{P}_{n+i}\bigl[(n+i)_p\mathrm{C}_{p,k-i}+(n+i)_{p-1}\mathrm{C}_{p-1,k-i}+\cdots+(n+i)_0\mathrm{C}_{0,k-i}\bigr].
\]

Pour qu'il soit nul en vertu de la relation (1), et de l'expression des $\mathrm{Q}_i$, il suffira de prendre $\mathrm{C}_{q.k-i}=\mathrm{A}_{i,q}$, $q$ variant de $0$ à $p$ et $i$ de $0$ à $k$\footnote{On a modifié légèrement ici l'exposition de H. Poincaré, qui avait introduit sans nécessité le développement des $\mathrm{A}_{iq}$ suivant les puissances de $x$ : $\mathrm{A}_{iq}=\sum \mathrm{B}_{iqh}x^h$. Le résultat est donc valable dans le cas où les $\mathrm{A}_{iq}$ ne sont plus des polynomes en $x$ [et par suite les $\mathrm{P}_n$ non plus].\par\hfill (J. D.)}.

Le premier membre de l'équation (4) s'écrit donc
\[
\sum_{q=0}^{q=p}\left(\sum_{m=0}^{m=k}\mathrm{A}_{k-m,q}z^m\right)\cdot z^q\frac{d^qy}{dz^q}
\]
ou encore, en remplaçant l'indice $m$ par l'indice $i=k-m$, qui varie aussi entre $0$ et $k$,
\[
\sum \mathrm{A}_{iq}z^{q+k-i}\frac{d^qy}{dz^q};
\]
quant au second membre, on le trouvera aussi aisément : Le polynome $\mathrm{P}_n$ n'est défini que pour les valeurs positives de $n$; convenons, par définition, d'écrire
\[
\mathrm{P}_{-1}=\mathrm{P}_{-2}=\cdots=\mathrm{P}_{-n}={.}=0.
\]

Quand, dans le premier membre de la relation (4), on calculera le coefficient de $z^{n+k}$ pour $n=-1$, $-2$, \ldots, $-k$, le résultat de ce calcul ne sera pas nul; appelons $\Pi_1$, $\Pi_2$, \ldots, $\Pi_k$ ces résultats.

On verra alors que le résultat de la substitution de $y=\sum \mathrm{P}_nz^n$ dans le premier membre de l'équation (4) s'écrit
\[
\Pi_1z^{k-1}+\Pi_2z^{k-2}+\cdots+\Pi_k.
\]

L'équation (4) s'écrira donc
\[
\tag{4} \sum \mathrm{A}_{i,k}\Sic{h278a}z^{k-i+q}\frac{d^qy}{dz^q}=\sum\Pi_mz^{k-m}.
\]

Ainsi dans le premier des exemples cités plus haut, le premier membre (4) s'écrira
\[
\frac{d^2y}{dz^2}(z^4-2xz^3+z^2)+\frac{dy}{dz}(z^3+2xz^2-3z)+y(x^2z^2-2xz+5).
\]

\Folio{279}%
En général une équation de la forme
\[
\sum \mathrm{R}_i\frac{d^iy}{dx^i}\Sic{h279a}=\mathrm{S}
\]
(les $\mathrm{R}$ et $\mathrm{S}$ étant des polynomes entiers en $z$) présentera dans le voisinage du point $z=0$ (et par conséquent dans le voisinage d'un point $z$ quelconque) au moins une intégrale particulière holomorphe.

Il n'y aurait d'exception que si tous les polynomes $\mathrm{R}$ s'annulaient à la fois pour $z=0$, ou si le point $z=0$ était un point singulier logarithmique, ou plus généralement un point singulier dont l'équation déterminante admet des racines entières.

Il résulte de là que si l'équation privée de second membre
\[
\sum \mathrm{R}_i\frac{d^iy}{dz^i}=0
\]
admet $p$ intégrales holomorphes linéairement indépendantes, l'équation à second membre en admettra $(p+1)$ (ou n'en admettra aucune, dans les cas exceptionnels dont il vient d'être question).

Ainsi, si nous revenons à l'équation (4) qui nous occupe ici, le point $z=0$ est pour l'équation sans second membre un point singulier ordinaire dont l'équation déterminante n'a pas en général de racines entières. Donc en général, l'équation à second membre admettra une intégrale holomorphe et une seule, c'est l'intégrale
\[
\sum \mathrm{P}_nz^n.
\]

Égalons maintenant à zéro le coefficient de $\frac{d^py}{dz^p}$, ce qui donne
\[
\tag{9} z^p\sum \mathrm{A}_{k-m,p}z^m=0
\]
et, considérant dans cette équation $x$ comme une constante, envisageons les diverses valeurs de $z$ qui annulent le premier membre\footnote{Cette équation (9) se réduit à (6) quand on remplace $z$ par $\frac1z$.\par\hfill (J. D.)}. Soit $\alpha$ celle de ces valeurs dont le module est le plus petit (à part $z=0$, bien entendu). Dans le voisinage du point $z=\alpha$ [si $\alpha$ est une racine simple de l'équation (9)], l'équation à second membre (4) admettra en général $p$ intégrales holomorphes linéairement indépendantes $j_1$, $j_2$, \ldots, $j_p$ et une $(p+1)$\textsuperscript{ième} non holomorphe $j_{p+1}$ dont il sera aisé de trouver le développement.

Ces développements seront valables à l'intérieur d'un certain cercle ayant le
\Folio{280}%
point $\alpha$ pour centre, et c'est ce cercle que l'on peut appeler le \emph{domaine} du point $\alpha$, de même que le cercle qui a le point zéro comme centre et $|\alpha|$ comme rayon, et à l'intérieur duquel la série $\sum \mathrm{P}_nz^n$ est certainement convergente, s'appellera le domaine du point zéro.

Ces deux domaines ont une partie commune. Si dans cette partie commune, $\sum \mathrm{P}_nz^n$ s'exprime linéairement à l'aide de $j_1$, $j_2$, \ldots, $j_p$, la série $\sum \mathrm{P}_nz^n$ sera convergente pour des modules de $z$ supérieurs à $|\alpha|$ et l'on aura
\[
\lim\left|\frac{\mathrm{P}_{n+1}}{\mathrm{P}_n}\right|>\left|\frac1\alpha\right|\Sic{h280a}.
\]
Mais cela n'arrivera pas en général.

Je n'en dirai pas plus long sur ce second cas exceptionnel, qui demanderait une étude plus approfondie, et je passerai à un troisième cas exceptionnel non moins important que les deux premiers.

Reprenons la relation de récurrence (1) et supposons que dans cette relation les coefficients $\mathrm{Q}_i$, regardés comme des polynomes entiers en $n$, soient tous de degré inférieur au premier d'entre eux $\mathrm{Q}_k$, ou bien que l'un des coefficients $\mathrm{Q}_i$ soit de degré supérieur à $\mathrm{Q}_k$. Il arrivera alors que l'équation (6) aura toutes ses racines nulles, ou bien aura une racine infinie. Nous avons appelé $\alpha$ celle des racines de cette équation (6) dont le module est le plus grand. Nous aurons ici
\[
|\alpha|=0\quad\text{ou bien}\quad\infty
\]
et, par conséquent,
\[
\lim\left|\frac{\mathrm{P}_{n+1}}{\mathrm{P}_n}\right|=0\quad\text{ou bien}\quad\infty.
\]

La méthode exposée plus haut pour trouver les courbes de convergence des séries $\sum\alpha_n\mathrm{P}_n$ se trouve donc en défaut, et c'est le cas d'appliquer les principes du paragraphe VI. Posons
\[
\mathrm{P}_n=\mathrm{P}'_n(n!)^\mu.
\]
Les séries $\sum\alpha_n\mathrm{P}_n$ deviennent
\[
\sum\alpha_n(n!)^\mu \mathrm{P}'_n
\]
et sont ordonnées suivant les polynomes $\mathrm{P}'_n$ au lieu de l'être suivant les polynomes $\mathrm{P}_n$. Les courbes de convergence des séries de la forme $\sum\alpha_n\mathrm{P}'_n$ seront donc les mêmes que celles des séries de la forme $\sum\alpha_n\mathrm{P}_n$.

La relation de récurrence
\[
\tag{1} \sum \mathrm{Q}_i\mathrm{P}_{n+i}=0
\]
devient
\[
\sum \mathrm{Q}'_i\mathrm{P}'_{n+i}=0,
\]
\Folio{281}%
où
\[
\mathrm{Q}'_i=\mathrm{Q}_i\left[\frac{(n+i)!}{n!}\right]^\mu.
\]

Nous avons vu dans le paragraphe VI qu'on peut toujours trouver une valeur de $\mu$ positive ou négative, telle qu'aucune des fonctions $\mathrm{Q}'_i$ (considérées comme fonctions de $n$) ne soit d'ordre supérieur à $\mathrm{Q}'_k$ et qu'une d'elles au moins ne soit pas d'ordre inférieur.

Soit alors $q$ le degré de $\mathrm{Q}'_k$ de telle sorte que
\[
\lim\frac{\mathrm{Q}'_k}{n^q}=\mathrm{A}'_k\qquad(n=\infty)
\]
et soit
\[
\lim\frac{\mathrm{Q}'_i}{n^q}=\mathrm{A}'_i\qquad(n=\infty).
\]

Nous formerons l'équation
\[
\tag{$6^{\mathit{bis}}$} \sum \mathrm{A}'_iz^i=0
\]
dont les racines seront toutes finies sans être toutes nulles. \hypertarget{poincare-linear-fr-281}{}Nous appellerons $\alpha$\Sic{h281a} celle d'entre elles dont le module est le plus grand; $|\alpha'|$ sera en général une fonction de $x$, et les courbes de convergence cherchées auront pour équation générale
\[
|\alpha'|=\mathrm{const.}
\]

Je prendrai pour exemple les polynomes de Legendre\footnote{H. Poincaré adopte ici la définition : $\mathrm{P}_n=\frac{d^n}{dx^n}(x^2-1)^n$, c'est-à-dire $\mathrm{P}_n=2^nn!\mathrm{X}_n$ où $\mathrm{X}_n$ est la désignation courante.\par\hfill (J. D.)} qui sont liés entre eux par la relation de récurrence bien connue,
\[
\tag{1} \mathrm{P}_{n+2}-2x(2n+3)\mathrm{P}_{n+1}+4(n+1)^2\mathrm{P}_n=0.
\]

Dans ce cas l'équation (6) s'écrit
\[
4=0,
\]
et l'on voit aisément alors qu'elle a deux racines infinies et que, par conséquent, la méthode générale est en défaut. Posons alors
\[
\mathrm{P}_n=\mathrm{P}'_n(n!)^\mu.
\]

La relation (1) deviendra
\[
\mathrm{P}'_{n+2}(n+2)^\mu(n+1)^\mu-2x(2n+3)(n+1)^\mu \mathrm{P}'_{n+1}+4(n+1)^2\mathrm{P}'_n=0
\]
et si l'on prend $\mu=1$, elle s'écrira
\[
\tag{$1^{\mathit{bis}}$} (n^2+3n+2)\mathrm{P}'_{n+2}-2x(2n+3)(n+1)\mathrm{P}'_{n+1}+4(n+1)^2\mathrm{P}'_n=0,
\]
% p. 281 printer signature H. P. --- I., 36
\Folio{282}%
d'où l'on déduit l'équation
\[
\tag{$6^{\mathit{bis}}$} z^2-4xz+4=0.
\]

Cette équation ayant pour racines
\[
\frac12z=x\pm\sqrt{x^2-1},
\]
on en déduit comme plus haut que les courbes de convergence sont des ellipses ayant les points $\pm1$ pour foyers, ce qui est un résultat bien connu.

Un autre cas exceptionnel, que M. Gourier a bien voulu me signaler, est celui où les racines de l'équation (6) ou de l'équation (6 \emph{bis}) sont indépendantes de $x$.

Prenons pour exemple les polynomes $\mathrm{P}_n$ définis par la relation
\[
\frac{d^n}{dx^n}(e^{-x^2})=\mathrm{P}_ne^{-x^2},
\]
et liés entre eux par la loi de récurrence
\[
\tag{1} \mathrm{P}_{n+2}+2x\mathrm{P}_{n+1}+2(n+1)\mathrm{P}_n=0.
\]
L'équation
\[
\tag{6} 2=0
\]
ayant ses racines infinies, nous poserons
\[
\mathrm{P}_n=\mathrm{P}'_n(n!)^{\frac12},
\]
d'où résulteront les équations
\[
\tag{$1^{\mathit{bis}}$} \sqrt{(n+1)(n+2)}\,\mathrm{P}'_{n+2}+2x\sqrt{n+1}\,\mathrm{P}'_{n+1}+2(n+1)\mathrm{P}'_n=0,
\]
\[
\tag{$6^{\mathit{bis}}$} z^2+2=0.
\]

Les racines de l'équation ($6^{\mathit{bis}}$) sont $\pm\sqrt{-2}$ et sont par conséquent indépendantes de $x$, de sorte que les règles précédentes se trouvent encore en défaut.

Pour traiter ce cas exceptionnel, imaginons d'abord une relation de récurrence
\[
\tag{1} \sum \mathrm{Q}_i\mathrm{P}_{n+i}=0,
\]
où les coefficients $\mathrm{Q}_i$ sont des polynomes entiers en $n$ et en $x$ [ce qui, comme on le voit, n'est pas le cas de la relation ($1^{\mathit{bis}}$)] et formons les équations (4)
\Folio{283}%
et (6) correspondantes
\[
\tag{4} \sum \mathrm{R}_q\frac{d^qy}{dz^q}=\mathrm{S},
\]
\[
\tag{6} \sum \mathrm{A}_iz^i=0.
\]

Soit $\alpha$ celle des racines de (6) dont le module est le plus grand; supposons que cette racine soit indépendante de $x$.

Que dire alors de la série $\sum\alpha_n\mathrm{P}_n$? Si le rayon de convergence de la série $\sum\alpha_nt^n$ est plus grand que $|\alpha|$, la série $\sum\alpha_n\mathrm{P}_n$ est \emph{toujours} convergente; si ce rayon est plus petit que $|\alpha|$, la série $\sum\alpha_n\mathrm{P}_n$ n'est jamais convergente; enfin si ce rayon est égal à $|\alpha|$, nous ne pouvons rien dire, ou plutôt le critérium fondé sur la limite du rapport $\frac{u_{n+1}}{u_n}$ se trouve en défaut. On doit donc recourir à d'autres critères de convergence des séries; par exemple à celui-ci.

On pose
\[
\frac{u_{n+1}}{u_n}=1-\frac{\beta_n}{n},
\]
et l'on cherche la limite de $\beta_n$ pour $n=\infty$. Si cette limite a sa partie réelle plus grande que $1$, la série est convergente; si elle a sa partie réelle plus petite que $1$, la série est divergente.

Appliquons ce principe au problème qui nous occupe.

Écrivons la relation (1) sous la forme suivante, en ordonnant selon les puissances décroissantes de $n$ :
\[
n^p\sum \mathrm{A}_i\mathrm{P}_{n+i}+n^{p-1}\sum \mathrm{B}_i\mathrm{P}_{n+i}+\cdots=0,
\]
les $\mathrm{A}_i$ et les $\mathrm{B}_i$ étant des polynomes en $x$ indépendants de $n$. Nous savons que l'équation
\[
\tag{6} \sum \mathrm{A}_iz^i=0
\]
a une racine indépendante de $x$. Nous pouvons supposer que cette racine est égale à $1$, car si elle était égale à $\alpha$, nous poserions
\[
\mathrm{P}_n=\alpha^n\mathrm{P}'_n,
\]
et nous remplacerions les polynomes $\mathrm{P}_n$ par les polynomes $\mathrm{P}'_n$, ce qui ne changerait pas les courbes de convergence.

On aura donc
\[
\sum \mathrm{A}_i=0.
\]

J'appelle $\mathrm{F}(z)$ le premier membre de l'équation (6), on aura
\[
\mathrm{F}(1)=0.
\]

\Folio{284}%
Soit donc
\[
\mathrm{P}_{n+1}=\mathrm{P}_n\left(1-\frac{\beta_n}{n}\right),\qquad \mathrm{P}_{n+2}=\mathrm{P}_n\left(1-\frac{\beta_n}{n}\right)\left(1-\frac{\beta_{n+1}}{n+1}\right)\cdots.
\]

Écrivons maintenant la relation de récurrence (1) en remplaçant les $\mathrm{P}$ par ces valeurs et en ordonnant suivant les puissances décroissantes de $n$. Nous aurons en divisant par $\mathrm{P}_n$
\[
n^p\sum \mathrm{A}_i-n^{p-1}\sum \mathrm{A}_i\gamma_{n.i}+n^{p-1}\sum \mathrm{B}_i+\text{des termes en }n^{p-2},\ n^{p-3},\ \ldots=0.
\]

Dans cette formule, on a posé
\[
\gamma_{n.i}=\beta_n+\beta_{n+1}+\mathinner{.\mkern3mu.}+\beta_{n+i-1}.
\]
Si $\lim\beta_n=\beta$, on aura
\[
\lim\gamma_{n.i}=i\beta.
\]

Si l'on remarque que $\sum \mathrm{A}_i=0$, on verra que le terme en $n^{p-1}$ qui est le premier terme s'écrit
\[
n^{p-1}\left(\sum \mathrm{B}_i-\sum \mathrm{A}_i\gamma_{ni}\right).
\]

A la limite ce terme doit s'annuler, ce qui donne
\[
\beta\sum i\mathrm{A}_i=\sum \mathrm{B}_i
\]
ou
\[
\beta=\frac{\sum \mathrm{B}_i}{\sum i\mathrm{A}_i}=\frac{\sum \mathrm{B}_i}{\mathrm{F}'(1)}.
\]

Considérons alors une série
\[
\sum\alpha_n\mathrm{P}_n,
\]
où
\[
\frac{\alpha_{n+1}}{\alpha_n}=1-\frac{\gamma_n}{n},\qquad\lim\gamma_n=\gamma.
\]
La condition de convergence s'écrira
\[
\mathrm{R}(\beta+\gamma)>1.
\]

Il résulte de là que les courbes de convergence ont pour équation générale
\[
\mathrm{R}(\beta)=\mathrm{const.}
\]
ou
\[
\mathrm{R}\left[\frac{\sum \mathrm{B}_i}{\mathrm{F}'(1)}\right]=\mathrm{const.}
\]

Ce résultat peut se rattacher à l'étude de l'équation (4) de la manière suivante. Pour cette équation le point $z=\frac1\alpha$ est un point singulier, mais nous avons montré plus haut comment on peut toujours supposer $\alpha=1$. Le point singulier que nous avons à considérer est donc $z=1$. On a alors
\[
\lim\frac{\mathrm{P}_{n+1}}{\mathrm{P}_n}=1,
\]
\Folio{285}%
et la série $\sum \mathrm{P}_nz^n$ qui est une intégrale de l'équation (4) est convergente dans le cercle de rayon $1$. Nous supposerons que le point $z=1$ est une racine simple de l'équation (6), alors les racines de l'équation déterminante correspondante seront
\[
0,\quad 1,\quad 2.\quad\ldots,\quad p-2,\quad \mu.
\]

Cherchons la valeur de $\mu$. Le premier membre de l'équation (4) s'écrit, en reprenant des notations employées un peu plus haut,
\[
\sum \mathrm{A}_{iq}\frac{d^qy}{dx^q}z^{k+q-i}.
\]
Or si l'on remarque que ces notations donnent
\[
\begin{aligned} \mathrm{A}_i&=\mathrm{A}_{ip},\\ \mathrm{B}_i&=\mathrm{A}_{i,p-1}+\mathrm{A}_{ip}\left[pi-\frac{(p-1)(p-2)}2\right], \end{aligned}
\]
on verra que les deux premiers termes du premier membre de l'équation (4) seront
\[
\begin{aligned} &\sum \mathrm{A}_iz^{k+p-i}\frac{d^py}{dz^p}-p\sum i\mathrm{A}_iz^{k+p-i-1}\frac{d^{p-1}y}{dz^{p-1}}\\ &\qquad+\frac{(p-1)(p-2)}2\sum \mathrm{A}_iz^{k+p-i-1}\frac{d^{p-1}y}{dz^{p-1}}+\sum \mathrm{B}_iz^{k+p-i-1}\frac{d^{p-1}y}{dz^{p-1}}, \end{aligned}
\]
pour $z=1$, le coefficient de $\frac{d^py}{dz^p}$ s'annule et si l'on divise par $z-1$, le quotient se réduit à $-\mathrm{F}'(1)$; quant au coefficient de $\frac{d^{p-1}y}{dz^{p-1}}$ il se réduit à
\[
\sum \mathrm{B}_i-p\mathrm{F}'(1).
\]
L'équation déterminante s'écrit alors
\[
\begin{aligned} &-\mathrm{F}'(1)\rho(\rho-1)\cdots(\rho-p+1)\\ &\qquad+\left[\sum \mathrm{B}_i-p\mathrm{F}'(1)\right]\rho(\rho-1)\cdots(\rho-p+2)=0. \end{aligned}
\]

On tire de là
\[
\mu=\frac{\sum \mathrm{B}_i}{\mathrm{F}'(1)}-1
\]
ou
\[
\mu=\beta-1.
\]

Il est aisé d'apercevoir le défaut de ce raisonnement. Il \emph{suppose} l'existence de la limite $\beta$; je crois qu'il n'y aurait pas de difficulté à \emph{démontrer} cette existence mais cela m'entraînerait trop loin.

Parlons maintenant des cas où la méthode précédente ne s'applique pas, et d'abord revenons sur l'exemple dont nous avons parlé plus haut et considérons
\Folio{286}%
les polynomes
\[
\mathrm{P}_n=e^{x^2}\frac{d^n}{dx^n}(e^{-x^2}).
\]

L'équation ($1^{\mathit{bis}}$) ordonnée suivant les puissances décroissantes de $n$ s'écrira
\[
n(\mathrm{P}'_{n+2}+2\mathrm{P}'_n)+\sqrt n\cdot 2x\mathrm{P}'_{n+1}+\left(\frac32\mathrm{P}'_{n+2}+\mathrm{P}'_{n+1}\right)\Sic{h286a}+\cdots=0.
\]
La présence du terme en $\sqrt n$ empêche que la méthode précédente puisse s'appliquer. De plus une autre difficulté, spéciale également au cas qui nous occupe, vient encore s'ajouter à la première. En effet, l'équation
\[
\tag{$6^{\mathit{bis}}$} z^2+2=0
\]
a deux racines de même module. On en conclut que l'on peut poser
\[
\mathrm{P}'_n=\mathrm{Q}_n+\mathrm{R}_n,
\]
$\mathrm{Q}_n$ et $\mathrm{R}_n$ étant des fonctions de $x$ telles que
\[
\lim\frac{\mathrm{Q}_{n+1}}{\mathrm{Q}_n}=+i\sqrt 2,\qquad \lim\frac{\mathrm{R}_{n+1}}{\mathrm{R}_n}=-i\sqrt 2,
\]
tandis qu'en général $\frac{\mathrm{P}'_{n+1}}{\mathrm{P}'_n}$ ne tend vers aucune limite.

De plus $\mathrm{Q}_n$ et $\mathrm{R}_n$ satisfont à la même relation de récurrence que $\mathrm{P}'_n$. Posons alors
\[
\mathrm{Q}_n=\mathrm{Q}'_ni^n2^{\frac n2},\qquad \mathrm{R}_n=\mathrm{R}'_n(-i)^n\cdot 2^{\frac n2},
\]
il viendra
\[
\tag{$1^{\mathit{ter}}$} n(-\mathrm{Q}'_{n+2}+\mathrm{Q}'_n)+\sqrt{2n}\,2ix\mathrm{Q}'_{n+1}+\cdots=0,
\]
\[
\tag{$1^{\mathit{quater}}$} n(-\mathrm{R}'_{n+2}+\mathrm{R}'_n)-\sqrt{2n}\cdot 2ix\mathrm{R}'_{n+1}+\cdots=0.
\]

Posons ensuite
\[
\mathrm{Q}'_{n+1}=\mathrm{Q}'_n\left(1-\frac{\beta_n}{\sqrt n}\right);\qquad \mathrm{Q}_{n+2}\Sic{h286b}=\mathrm{Q}'_{n+1}\left(1-\frac{\beta_{n+1}}{\sqrt{n+1}}\right).
\]

La relation ($1^{\mathit{ter}}$) ordonnée suivant les puissances décroissantes de $n$ s'écrira
\[
\sqrt n(\beta_n+\beta_{n+1})+\sqrt{2n}\,2ix\mathrm{Q}'_{n+1}+\cdots=0,
\]
d'où
\[
\lim\beta_n=-ix\sqrt 2,\qquad\text{pour}\qquad(n=\infty).
\]
Si de même on pose
\[
\mathrm{R}'_{n+1}=\mathrm{R}'_n\left(1-\frac{\beta'_n}{\sqrt n}\right),
\]
on trouvera
\[
\lim\beta'_n=2ix\sqrt 2\Slp{h286c}.
\]

\Folio{287}%
Soit maintenant la série
\[
\sum\alpha_n\mathrm{Q}'_n
\]
et
\[
\frac{\alpha_{n+1}}{\alpha_n}=1-\frac{\gamma_n}{\sqrt n},\qquad \lim\gamma_n=\gamma=\gamma_0+i\gamma_1.
\]

La condition de convergence sera
\[
\text{partie réelle de }(\gamma+2ix\sqrt 2)>0.
\]

En conséquence les conditions de convergence de la série
\[
\sum\alpha_n\mathrm{P}'_n
\]
s'écriront
\[
(\text{partie imaginaire de }x)^2<\frac18\gamma_0^2.
\]

Les régions de convergence sont donc limitées par deux droites parallèles à l'axe des quantités réelles et situées, de part et d'autre, à égale distance de cet axe. L'ensemble de deux de ces droites forme une courbe de convergence.

De même, en supposant que les coefficients de la relation (1) soient des polynomes entiers en $n$, auquel cas la difficulté précédente serait écartée, la méthode exposée plus haut serait encore en défaut, si $\mathrm{F}'(1)$ était nul. Voici comment il faudrait opérer dans ce cas :

1\textsuperscript{o} Supposons que $\mathrm{F}'(1)$ soit nul sans que $\sum \mathrm{B}_i$ le soit. On posera
\[
\mathrm{P}_{n+1}=\mathrm{P}_n\left(1-\frac{\beta}{\sqrt n}-\frac{\gamma_n}{n}\right).
\]

Supposons, pour fixer les idées, $k=2$; la relation (1) s'écrira
\[
\begin{aligned} &\mathrm{Q}_2\left(1-\frac{\beta}{\sqrt{n+1}}-\frac{\gamma_{n+1}}{n+1}\right)\left(1-\frac{\beta}{\sqrt n}-\frac{\gamma_n}{n}\right)\\ &\qquad+\mathrm{Q}_1\left(1-\frac{\beta}{\sqrt n}-\frac{\gamma_n}{n}\right)+\mathrm{Q}_0=0. \end{aligned}
\]

Il vient en ordonnant suivant les puissances décroissantes de $n$ et en posant
\[
\mathrm{Q}_i=\mathrm{A}_in^p+\mathrm{B}_in^{p-1}+\cdots,
\]
\[
\begin{aligned} &n^p(\mathrm{A}_2+\mathrm{A}_1+\mathrm{A}_0)-\beta n^{p-\frac12}(2\mathrm{A}_2+\mathrm{A}_1)+n^{p-1}(\mathrm{B}_2+\mathrm{B}_1+\mathrm{B}_0)\\ &\qquad+\mathrm{A}_2n^{p-1}\beta^2+n^{p-1}(\gamma_{n+1}\mathrm{A}_2+\gamma_n\mathrm{A}_2+\gamma_n\mathrm{A}_1)+\cdots=0. \end{aligned}
\]
Soit
\[
\lim\gamma_n=\gamma,
\]
d'où
\[
\lim(\gamma_{n+1}\mathrm{A}_2+\gamma_n\mathrm{A}_2+\gamma_n\mathrm{A}_1)=\gamma \mathrm{F}'(1);
\]
\Folio{288}%
il viendra, en tenant compte de
\[
\begin{aligned} \mathrm{F}(1)&=\mathrm{A}_2+\mathrm{A}_1+\mathrm{A}_0&&=0,\\ \mathrm{F}'(1)&=2\mathrm{A}_2+\mathrm{A}_1&&=0, \end{aligned}
\]
et en divisant par $n^{p-1}$
\[
\mathrm{A}_2\beta^2+\mathrm{B}_2+\mathrm{B}_1+\mathrm{B}_0+\mathrm{H}=0,
\]
$\mathrm{H}$ représentant des termes qui s'annulent avec $\frac1n$. On tire donc de là
\[
\beta^2=\frac{-\sum \mathrm{B}_i}{\mathrm{A}_2}.
\]

Les courbes de convergence ont pour équation générale
\[
\text{partie réelle de }\beta=\mathrm{const.}
\]

2\textsuperscript{o} Supposons maintenant que $\mathrm{F}'(1)$ et $\sum \mathrm{B}_i$ soient nuls à la fois; dans ce cas le point $z=1$ est un point singulier pour l'équation (4) dans le voisinage duquel les intégrales sont régulières. (Elles sont irrégulières lorsque $\mathrm{F}'(1)$ est nul sans que $\sum \mathrm{B}_i$ le soit). Les racines de l'équation déterminante seront
\[
0,\quad 1,\quad 2,\quad 3,\quad\ldots,\quad p-3,\quad \mu'\quad\text{et}\quad\mu''.
\]
Si l'on pose
\[
\mathrm{P}_{n+1}=\mathrm{P}_n\left(1-\frac{\beta_n}{n}\right),
\]
on aura
\[
\lim\beta_n=\mu+1,
\]
$\mu$ étant celle des racines $\mu'$ et $\mu''$ dont la partie réelle est la plus petite.

\Unit{lin8}
\begin{headc} \textbf{VIII. --- Résumé.} \end{headc}

Dans ce travail je me suis proposé plusieurs buts, mais le premier et le plus important d'entre eux était de contribuer à l'étude des intégrales des équations linéaires dans le voisinage d'un point donné. Si en effet nos connaissances sont assez complètes à ce sujet lorsque le point donné est un point singulier à intégrales régulières, nous ne savons presque rien sur les intégrales irrégulières. J'ai cru qu'il ne serait pas inutile de montrer comment on peut trouver une fonction simple dont le rapport à l'intégrale étudiée tende vers l'unité quand on se rapproche du point singulier. C'était un premier pas dans l'étude de ces intégrales irrégulières.

\Folio{289}%
Pour atteindre ce but, j'ai dû employer comme auxiliaire la transformation de Laplace, et j'ai été amené en passant, à compléter la théorie de cette transformation, comme nous le permettent les progrès récents de nos connaissances sur les variables imaginaires. J'ai rencontré ainsi deux théorèmes qui peuvent d'ailleurs se démontrer aisément sans l'aide de la transformation de Laplace.

En premier lieu, si une équation linéaire d'ordre $n$ a pour coefficients des polynomes de degré $p$ en $x$, elle admettra $(n-p)$ intégrales indépendantes holomorphes dans tout le plan.

Le second théorème peut faciliter la recherche des cas où une équation linéaire admet comme intégrale un polynome entier.

Les équations différentielles linéaires présentent la plus étroite analogie avec les équations aux différences finies de forme linéaire, ou en d'autres termes, avec les relations linéaires de récurrence entre $(k+1)$ quantités consécutives
\[
u_{n+k},\quad u_{n+k-1},\quad\ldots,\quad u_{n+1},\quad u_n.
\]

Cette analogie se poursuit dans les résultats, et la même méthode qui permet d'étudier les intégrales irrégulières des équations différentielles, nous donne, dans le cas des relations de récurrence, la limite du rapport $\frac{u_{n+1}}{u_n}$ pour $n$ infini.

Ce résultat a une application immédiate dans la recherche des courbes de convergence des séries ordonnées suivant des polynomes [récurrents], c'est-à-dire des séries de la forme
\[
\alpha_0\mathrm{P}_0+\alpha_1\mathrm{P}_1+\cdots+\alpha_n\mathrm{P}_n+\cdots,
\]
lorsque les $\mathrm{P}$ sont des polynomes entiers en $x$ et qu'il y a une relation de récurrence entre $k+1$ polynomes consécutifs.

Ces considérations font comprendre comment j'ai été conduit à réunir dans un même travail des recherches en apparence très différentes et expliquent un défaut d'unité que je prie le lecteur de vouloir bien excuser.

\begin{flushleft} Paris, 10 novembre 1884. \end{flushleft}

\ornament
% p. 289 printer signature H. P. --- I., 37

\par\Needspace{16\baselineskip}
\clearpage
\Unit{irreg}
\Folio{290}%
\begin{headc}
{\small SUR}\\[0.45em]
{\Large LES INTÉGRALES IRRÉGULIÈRES}\\[0.45em]
{\small DES}\\[0.45em]
{\large ÉQUATIONS LINÉAIRES}
\end{headc}

\shortline
\begin{headu}
\emph{Acta mathematica}, t.~8, p.~295--344 (1886).
\end{headu}
\shortline

\Joined\Unit{irr1}
\begin{headc}
\textbf{I. --- Séries asymptotiques.}
\end{headc}

Tous les géomètres connaissent les curieuses propriétés de la série de Stirling. Cette série :
\[
\log\Gamma(x+1)=\frac{1}{2}\log(2\pi)+\left(x+\frac{1}{2}\right)\log x-x+\frac{\mathrm{B}_1}{1\cdot 2}\frac{1}{x}-\frac{\mathrm{B}_2}{3\cdot 4}\frac{1}{x^2}+\frac{\mathrm{B}_3}{5\cdot 6}\frac{1}{x^3}\Slp{h290a}-\ldots,
\]
est toujours divergente. Cependant, on peut en faire légitimement usage pour les valeurs très grandes de $x$. En effet, les termes après avoir décru avec une très grande rapidité, croissent ensuite au delà de toute limite. Mais si l'on s'arrête au plus petit terme, l'erreur commise sur la valeur de $\log\Gamma(x+1)$ est très petite.

En d'autres termes, la série de Stirling représente asymptotiquement la fonction $\log\Gamma(x+1)$ ; c'est-à-dire que si $\mathrm{S}_n$ est la somme des premiers termes de cette série jusques et y compris le terme
\[
\pm\frac{\mathrm{B}_n}{2n(2n-1)}\frac{1}{x^n},
\]
l'expression
\[
x^{n+1}[\log\Gamma(x+1)-\mathrm{S}_n]
\]
tendra vers zéro quand $x$ croîtra indéfiniment.

Il existe évidemment une infinité de séries dont les termes après avoir décru
\Folio{291}%
très rapidement croissent au delà de toute limite. Si, par exemple,
\[
\mathrm{A}_1,\quad \mathrm{A}_2,\quad \ldots,\quad \mathrm{A}_n,\quad \ldots
\]
sont une série de nombres tous plus petits que $1$, mais ne tendant pas vers zéro, la série
\[
\frac{\mathrm{A}_1}{x}\cdot 1+\frac{\mathrm{A}_2}{x^2}\cdot 1\cdot 2+\ldots+\frac{\mathrm{A}_n}{x^n}\cdot 1\cdot 2\cdot 3\ldots n+\ldots
\]
sera divergente, et l'on y trouvera des termes aussi grands qu'on voudra. Mais cependant si $x$ est très grand, les premiers termes décroissent très rapidement. Ainsi, si $x=n$ et que $n$ soit très grand, le $n$\textsuperscript{ième} terme
\[
\frac{\mathrm{A}_n}{n^n}1\cdot 2\ldots n<1\left(1-\frac{1}{n}\right)\left(1-\frac{2}{n}\right)\ldots\left(1-\frac{n-1}{n}\right)<ne^{-n}
\]
est extrêmement petit.

Je dirai qu'une série divergente
\[
\tag{1}
\mathrm{A}_0+\frac{\mathrm{A}_1}{x}+\frac{\mathrm{A}_2}{x^2}+\ldots+\frac{\mathrm{A}_n}{x^n}+\ldots,
\]
où la somme des $(n+1)$ premiers termes est $\mathrm{S}_n$, représente \emph{asymptotiquement} une fonction $\mathrm{J}(x)$ si l'expression
\[
x^n(\mathrm{J}-\mathrm{S}_n)
\]
tend vers zéro quand $x$ croît indéfiniment. En effet, si $x$ est suffisamment grand, on aura
\[
x^n(\mathrm{J}-\mathrm{S}_n)<\varepsilon,
\]
$\varepsilon$ étant très petit ; l'erreur
\[
\mathrm{J}-\mathrm{S}_n=\frac{\varepsilon}{x^n}
\]
commise sur la fonction $\mathrm{J}$, en prenant les $n+1$ premiers termes de la série, est alors extrêmement petite. De plus, elle est beaucoup plus petite que l'erreur commise en prenant seulement $n$ termes, et qui est égale à
\[
\mathrm{J}-\mathrm{S}_{n-1}=\frac{\mathrm{A}_n+\varepsilon}{x^n},
\]
$\varepsilon$ étant très petit et $\mathrm{A}_n$ fini.

Il résulte donc de là que la série (1) se comportera tout à fait comme la série de Stirling ; que, si $x$ est très grand, ses termes décroîtront d'abord rapidement pour croître ensuite au delà de toute limite, et que malgré sa divergence, il sera légitime de s'en servir dans le calcul de $\mathrm{J}$. Je dirai aussi quelquefois pour abréger que la série (1) est une \emph{série asymptotique}.

\Folio{292}%
On peut multiplier l'une par l'autre deux séries asymptotiques d'après les mêmes règles que les séries ordinaires. Soit en effet, asymptotiquement,
\[
\tag{2}
\left\{
\begin{aligned}
\mathrm{J}(x)&=\mathrm{A}_0+\frac{\mathrm{A}_1}{x}+\frac{\mathrm{A}_2}{x^2}+\ldots+\frac{\mathrm{A}_n}{x^n}+\ldots,\\
\mathrm{J}'(x)&=\mathrm{A}'_0+\frac{\mathrm{A}'_1}{x}+\frac{\mathrm{A}'_2}{x^2}+\ldots+\frac{\mathrm{A}'_n}{x^n}+\ldots,
\end{aligned}
\right.
\]
en définissant $\mathrm{S}_n$ et $\mathrm{S}'_n$ comme plus haut,
\[
\begin{aligned}
\mathrm{S}_n&=\mathrm{A}_0+\frac{\mathrm{A}_1}{x}+\ldots+\frac{\mathrm{A}_n}{x^n},\\
\mathrm{S}'_n&=\mathrm{A}'_0+\frac{\mathrm{A}'_1}{x}+\ldots+\frac{\mathrm{A}'_n}{x^n}.
\end{aligned}
\]
Les deux équations (2) signifient que
\[
\tag{3}
\lim_{x=\infty}x^n(\mathrm{J}-\mathrm{S}_n)=\lim_{x=\infty}x^n(\mathrm{J}'-\mathrm{S}'_n)=0.
\]

Faisons le produit de nos deux séries d'après la même règle que si elles étaient convergentes ; soient
\[
\Sigma=\mathrm{B}_0+\frac{\mathrm{B}_1}{x}+\frac{\mathrm{B}_2}{x^2}+\ldots+\frac{\mathrm{B}_n}{x^n}+\ldots
\]
et $\Sigma_n$ la somme de ses $n$\Sic{h292a} premiers termes.

Comme $\mathrm{S}_n$, $\mathrm{S}'_n$ et $\Sigma_n$ sont simplement des polynomes en $\dfrac{1}{x}$, on aura évidemment
\[
\lim x^n(\mathrm{S}_n\mathrm{S}'_n-\Sigma_n)=0.
\]
On a, de plus,
\[
\lim\frac{\mathrm{J}}{\mathrm{S}_n}=\lim\frac{\mathrm{J}'}{\mathrm{S}'_n}=1,\qquad
\lim\frac{\mathrm{J}}{\mathrm{A}_0}=\lim\frac{\mathrm{J}'}{\mathrm{A}'_0}=1.
\]
C'est une conséquence immédiate des équations (3).

Il vient alors
\[
\begin{gathered}
\mathrm{J}=\mathrm{S}_n+\frac{\varepsilon}{x^n},\qquad \mathrm{J}'=\mathrm{S}'_n+\frac{\varepsilon'}{x^n},\\
\lim\varepsilon=\lim\varepsilon'=0,
\end{gathered}
\]
d'où
\[
\mathrm{J}\mathrm{J}'=\mathrm{S}_n\mathrm{S}'_n+\frac{\mathrm{S}'_n\varepsilon+\mathrm{S}_n\varepsilon'+\dfrac{\varepsilon\varepsilon'}{x^n}}{x^n}\,;
\]
$\mathrm{S}'_n$ tend vers $\mathrm{A}'_0$ et $\varepsilon$ vers zéro ; donc $\mathrm{S}'_n\varepsilon$ tend vers zéro. De même $\mathrm{S}_n\varepsilon'$ et $\dfrac{\varepsilon\varepsilon'}{x^n}$ tendent vers zéro. Donc
\[
\lim x^n(\mathrm{J}\mathrm{J}'-\mathrm{S}_n\mathrm{S}'_n)=0
\]
et, par conséquent,
\[
\lim x^n(\mathrm{J}\mathrm{J}'-\Sigma_n)=0,
\]
\Folio{293}%
ce qui veut dire que l'on a, asymptotiquement,
\[
\tag*{\text{C. Q. F. D.}}
\mathrm{J}\mathrm{J}'=\mathrm{B}_0+\frac{\mathrm{B}_1}{x}+\frac{\mathrm{B}_2}{x^2}+\ldots.
\]

En particulier, il est permis d'élever une série asymptotique au carré ou à une puissance quelconque. Soit maintenant
\[
\tag{4}
\mathrm{F}(z)=\mathrm{B}_0+\mathrm{B}_1z+\ldots+\mathrm{B}_nz^n+\ldots
\]
une fonction holomorphe de $z$ dans le voisinage de $z=0$ ; la série du second membre sera cette fois convergente. Soit
\[
\mathrm{S}=\mathrm{A}_0+\frac{\mathrm{A}_1}{x}+\ldots
\]
une série divergente représentant asymptotiquement une fonction $\mathrm{J}$. Si l'on élève la série $\mathrm{S}-\mathrm{A}_0$ à la puissance $n$ d'après la même règle que si elle était convergente, on obtiendra une série $(\mathrm{S}-\mathrm{A}_0)^n$ ordonnée suivant les puissances de $\dfrac{1}{x}$ et représentant asymptotiquement $(\mathrm{J}-\mathrm{A}_0)^n$.

Formons ensuite la série divergente
\[
\mathrm{B}_0+\mathrm{B}_1(\mathrm{S}-\mathrm{A}_0)+\ldots+\mathrm{B}_n(\mathrm{S}-\mathrm{A}_0)^n+\ldots
\]
et ordonnons-la suivant les puissances croissantes de $\dfrac{1}{x}$. Nous obtiendrons une série divergente
\[
\Sigma=\mathrm{C}_0+\frac{\mathrm{C}_1}{x}+\frac{\mathrm{C}_2}{x^2}+\ldots+\frac{\mathrm{C}_n}{x^n}+\ldots,
\]
dont la somme des $(n+1)$ premiers termes sera $\Sigma_n$. Je dis qu'elle représentera asymptotiquement la fonction $\mathrm{F}(\mathrm{J}-\mathrm{A}_0)$.

En effet $\Sigma_n$ et
\[
\Sigma'_n=\mathrm{B}_0+\mathrm{B}_1(\mathrm{S}_n-\mathrm{A}_0)+\mathrm{B}_2(\mathrm{S}_n-\mathrm{A}_0)^2+\ldots+\mathrm{B}_n(\mathrm{S}_n-\mathrm{A}_0)^n
\]
sont deux polynomes entiers en $\dfrac{1}{x}$ dont les termes de degré inférieur à $(n+1)$ ne diffèrent pas. On aura donc
\[
\lim_{x=\infty}x^n(\Sigma_n-\Sigma'_n)=0.
\]

Je dis maintenant que
\[
\lim x^n[\mathrm{F}(\mathrm{J}-\mathrm{A}_0)-\Sigma'_n]=0.
\]
En effet, on aura évidemment
\[
\lim x^n[\mathrm{B}_k(\mathrm{J}-\mathrm{A}_0)^k-\mathrm{B}_k(\mathrm{S}_n-\mathrm{A}_0)^k]=0,
\]
\Folio{294}%
puisque $(\mathrm{S}-\mathrm{A}_0)^k$ représente asymptotiquement $(\mathrm{J}-\mathrm{A}_0)^k$. Posons
\[
\mathrm{T}_n=\mathrm{B}_0+\mathrm{B}_1(\mathrm{J}-\mathrm{A}_0)+\ldots+\mathrm{B}_n(\mathrm{J}-\mathrm{A}_0)^n,
\]
il viendra
\[
\lim x^n(\mathrm{T}_n-\Sigma'_n)=0.
\]
Il reste à démontrer que
\[
\lim x^n(\mathrm{F}-\mathrm{T}_n)=0.
\]
Or, il vient
\[
\mathrm{F}-\mathrm{T}_n=\mathrm{B}_{n+1}(\mathrm{J}-\mathrm{A}_0)^{n+1}+\mathrm{B}_{n+2}(\mathrm{J}-\mathrm{A}_0)^{n+2}+\ldots
\]
ou, puisque la série (4) est convergente,
\[
|\mathrm{F}-\mathrm{T}_n|<\mathrm{M}|\mathrm{J}-\mathrm{A}_0|^{n+1}<\mathrm{M}|x(\mathrm{J}-\mathrm{A}_0)|^{n+1}\frac{1}{x^{n+1}},
\]
$\mathrm{M}$ étant une constante positive assignable. Or, on a
\[
\lim x(\mathrm{J}-\mathrm{A}_0)=\mathrm{A}_1,\qquad \lim x^n\frac{1}{x^{n+1}}=0,
\]
d'où
\[
\tag*{\text{C. Q. F. D.}}
\lim x^n|\mathrm{F}-\mathrm{T}_n|=0.
\]

Ainsi, il est permis de substituer une série asymptotique dans le développement d'une fonction holomorphe comme s'il s'agissait d'une série convergente.

Soit, par exemple,
\[
\mathrm{S}=\frac{\mathrm{A}_1}{x}+\frac{\mathrm{A}_2}{x^2}+\ldots
\]
une série représentant asymptotiquement une fonction $\mathrm{J}$. Élevons-la au carré, au cube, etc., et appelons $\mathrm{S}^2$, $\mathrm{S}^3$, \ldots\ les séries divergentes ainsi obtenues.

Formons la série
\[
1+\mathrm{S}+\mathrm{S}^2+\mathrm{S}^3+\ldots+\mathrm{S}^n+\ldots,
\]
et ordonnons-la suivant les puissances croissantes de $\dfrac{1}{x}$. Nous obtiendrons ainsi une série $\Sigma$ qui représentera asymptotiquement la fonction
\[
\frac{1}{1-\mathrm{J}}.
\]
Cela montre que l'on peut diviser l'une par l'autre deux séries asymptotiques pourvu que le premier terme $\mathrm{A}_0$ de la série diviseur ne soit pas nul.

En effet, si l'on a par exemple
\[
\begin{aligned}
\mathrm{S}&=\mathrm{A}_0+\frac{\mathrm{A}_1}{x}+\ldots=\mathrm{J},\\
\mathrm{S}'&=\mathrm{A}'_0+\frac{\mathrm{A}'_1}{x}+\ldots=\mathrm{J}',
\end{aligned}
\]
\Folio{295}%
la série $\dfrac{\mathrm{J}'}{\mathrm{J}}$ sera représentée asymptotiquement par la série divergente
\[
\frac{\mathrm{S}'}{\mathrm{A}_0}+\frac{\mathrm{S}'}{\mathrm{A}_0^2}(\mathrm{A}_0-\mathrm{S})+\frac{\mathrm{S}'}{\mathrm{A}_0^3}(\mathrm{A}_0-\mathrm{S})^2+\ldots
\]
qui est facile à former.

Il est permis d'intégrer [terme à terme] une série asymptotique. Ainsi, si l'on a asymptotiquement
\[
\mathrm{J}=\frac{\mathrm{A}_2}{x^2}+\frac{\mathrm{A}_3}{x^3}+\ldots+\frac{\mathrm{A}_n}{x^n}+\ldots=\mathrm{S},
\]
je dis qu'on aura asymptotiquement
\[
\int_x^\infty \mathrm{J}\,dx=\frac{\mathrm{A}_2}{x}+\frac{\mathrm{A}_3}{2x^2}+\ldots+\frac{\mathrm{A}_n}{(n-1)x^{n-1}}+\ldots=\mathrm{S}\Sic{h295a}.
\]

En effet, la première équation signifie que l'on peut prendre $x$ assez grand pour que
\[
|\mathrm{J}-\mathrm{S}_n|<\frac{\varepsilon}{x^n}
\]
quelque petit que soit $\varepsilon$.

On en déduit
\[
\left|\int_x^\infty \mathrm{J}\,dx-\int_x^\infty \mathrm{S}_n\,dx\right|<\frac{\varepsilon}{(n-1)x^{n-1}},
\]
ce qui veut dire que $\mathrm{S}'$ représente asymptotiquement $\int \mathrm{J}\,dx$.
\begin{flushright}C. Q. F. D.\end{flushright}

Il ne serait pas permis, au contraire, de différentier [terme à terme] une série asymptotique.

Nous dirons aussi quelquefois, si $\mathrm{F}$, $\Phi$ et $\mathrm{J}$ sont trois fonctions de $x$, que $\mathrm{J}$ est représenté asymptotiquement par la série
\[
\Phi+\mathrm{F}\mathrm{A}_0+\frac{\mathrm{F}\mathrm{A}_1}{x}+\frac{\mathrm{F}\mathrm{A}_2}{x^2}+\ldots
\]
quand la série
\[
\mathrm{A}_0+\frac{\mathrm{A}_1}{x}+\frac{\mathrm{A}_2}{x^2}+\ldots
\]
représentera asymptotiquement la fonction $\dfrac{\mathrm{J}-\Phi}{\mathrm{F}}$.

Il résulte, par exemple, de l'analyse qui précède, que si l'on pose
\[
\mathrm{F}=e^{-x}x^x\sqrt{2\pi x},
\]
\Folio{296}%
on aura asymptotiquement
\[
\Gamma(x+1)=\mathrm{F}+\frac{\mathrm{C}_1\mathrm{F}}{x}+\frac{\mathrm{C}_2\mathrm{F}}{x^2}+\ldots,
\]
les $\mathrm{C}$ étant des coefficients faciles à calculer ; les premiers ont pour valeur
\[
\mathrm{C}_1=\frac{\mathrm{B}_1}{1\cdot 2},\qquad \mathrm{C}_2=-\frac{\mathrm{B}_2}{3\cdot 4}+\frac{\mathrm{B}_1^2}{8},\qquad \ldots.
\]

Nous avons dit jusqu'ici que $x$ croissait indéfiniment, sans dire de quelle manière ; mais il a été sous-entendu que cette variable croissait par valeurs réelles positives. Il est toutefois évident que la théorie n'est pas changée quand on suppose que $x$ tend vers l'infini avec un argument déterminé différent de zéro.

Voici maintenant une remarque très importante pour ce qui va suivre : Une série divergente ne peut pas représenter une même fonction $\mathrm{J}$ quel que soit l'argument avec lequel $x$ tend vers l'infini.

Je dis, en effet, que
\[
x^2\left(\mathrm{J}-\mathrm{A}_0-\frac{\mathrm{A}_1}{x}-\frac{\mathrm{A}_2}{x^2}\right)
\]
ne peut pas tendre vers zéro pour tous les arguments de $x$ (ou du moins ne peut pas tendre uniformément vers zéro), sans quoi $\mathrm{J}$ serait une fonction holomorphe de $\dfrac{1}{x}$, et la série serait convergente.

On peut se demander si, pour un même argument de $x$, une même série peut représenter asymptotiquement plusieurs fonctions différentes. La réponse doit être affirmative.

Il suffit, pour s'en assurer, de vérifier qu'il y a des fonctions $\mathrm{J}$ qui sont représentées asymptotiquement par une série dont tous les termes sont nuls, c'est-à-dire des fonctions telles que
\[
\lim \mathrm{J}x^n=0
\]
quel que soit $n$, quand $x$ croît indéfiniment par valeurs positives.

Tel est, en effet, le cas de la fonction
\[
\mathrm{J}=e^{-x}.
\]

En revanche, pour un même argument de $x$, une même fonction ne peut être représentée asymptotiquement que par une seule série.

\Folio{297}%
\Unit{irr2}
\begin{headc}
\textbf{II. --- Séries normales.}
\end{headc}

Je vais maintenant rappeler succinctement les principaux résultats obtenus par MM. Fuchs et Thomé au sujet des équations linéaires.

Soit
\[
\tag{1}
\mathrm{P}_n\frac{d^ny}{dx^n}+\mathrm{P}_{n-1}\frac{d^{n-1}y}{dx^{n-1}}+\ldots+\mathrm{P}_1\frac{dy}{dx}+\mathrm{P}_0y=0
\]
une équation où les coefficients $\mathrm{P}$ sont des polynomes entiers en $x$. Je me propose d'étudier les intégrales pour les valeurs très grandes de $|x|$.

Si le degré des polynomes $\mathrm{P}_n$, $\mathrm{P}_{n-1}$, \ldots, $\mathrm{P}_0$ va constamment en décroissant, il y a $n$ séries de la forme suivante :
\[
\tag{2}
x^\alpha\left(\mathrm{A}_0+\frac{\mathrm{A}_1}{x}+\frac{\mathrm{A}_2}{x^2}+\ldots\right),
\]
qui satisfont formellement à l'équation et qui, de plus, convergent si $|x|$ est assez grand. En d'autres termes, il y a $n$ intégrales régulières.

Les valeurs de $\alpha$ sont données par une certaine équation déterminante ; il y a exception dans le cas où la différence de deux racines de cette équation devient un entier ; le $\log x$ peut alors s'introduire dans les séries.

Si le degré des polynomes $\mathrm{P}$ ne va jamais en croissant, mais ne va pas toujours en décroissant, et si le degré de $\mathrm{P}_0$ est plus petit que celui de $\mathrm{P}_n$, il y a dans certains cas $m$ séries de la forme (2) $(m<n)$ qui satisfont formellement à l'équation, mais elles ne convergent pas toujours.

Enfin, si on laisse de côté certains cas limités et exceptionnels dont je parlerai plus loin, on démontre qu'il y a $n$ séries de la forme suivante :
\[
\tag{3}
e^{\mathrm{Q}}x^\alpha\left(\mathrm{A}_0+\frac{\mathrm{A}_1}{x}+\frac{\mathrm{A}_2}{x^2}+\ldots\right)
\]
qui satisfont formellement à l'équation ; $\mathrm{Q}$ est un polynome entier en $x$. Une pareille série s'appellera une série \emph{normale}, et elle sera d'\emph{ordre} $p$ si le polynome $\mathrm{Q}$ est d'ordre $p$.

Malheureusement ces séries normales ne sont pas toujours convergentes. Si l'une d'elles converge, on dira que l'équation admet une \emph{intégrale normale}. Mais cela n'arrivera qu'exceptionnellement.

Passons maintenant à l'examen de divers cas exceptionnels.

Le polynome $\mathrm{Q}$ étant supposé connu, $\alpha$ nous sera donné par une équation
\Folio{298}%
déterminante. Dans le cas où cette équation a deux ou plusieurs racines différant entre elles d'un entier, il peut y avoir exception, et l'on peut trouver au lieu d'une série normale proprement dite une série de la forme suivante :
\[
e^{\mathrm{Q}} x^\alpha[\psi_0+\log x\cdot\psi_1+\log^2 x\cdot\psi_2+\ldots+\log^q x\cdot\psi_q],
\]
les $\psi$ étant des séries ordonnées suivant les puissances croissantes de $\dfrac{1}{x}$.

Nous appellerons une pareille série, \emph{série normale logarithmique} d'ordre $p$.

Soit $a$ le coefficient de $x^p$ dans $\mathrm{Q}$, et supposons qu'aucune des séries normales qui satisfont à l'équation (1) ne soit d'ordre supérieur à $p$. Il arrivera alors que $a$ nous sera donné par une certaine équation facile à former.

Dans le cas où cette équation a des racines multiples, il peut arriver que le procédé qui permet de former les séries normales devienne illusoire. M. Fabry, dans une thèse récemment soutenue devant la Faculté des Sciences de Paris, a fait voir que l'on peut former alors des séries de la forme suivante :
\[
e^{\mathrm{Q}}x^\alpha\psi,
\]
où $\mathrm{Q}$ est un polynome entier de degré $>(p-1)n$ et $\leqq pn$ en $x^{\frac{1}{n}}$ et où $\psi$ est ordonné suivant les puissances croissantes de $x^{-\frac{1}{n}}$. Ces séries, généralement divergentes, satisfont formellement à l'équation (1).

J'appellerai une pareille série, \emph{série anormale} d'ordre $p$.

Voyons comment l'ordre des séries normales se rattache au degré des polynomes $\mathrm{P}$. Soit $\mathrm{M}_i$ le degré de $\mathrm{P}_i$. Soit
\[
\mathrm{N}_i=\frac{\mathrm{M}_i-\mathrm{M}_n}{n-i}.
\]
Soit $h$ la plus grande des $n$ quantités $\mathrm{N}_i$. Soit $p$ l'entier qui est égal ou immédiatement supérieur à $h$. On trouve que toutes les séries normales ou anormales qui satisfont formellement à l'équation (1) sont d'ordre $p$ au plus.

Je vais démontrer la réciproque.

J'appellerai le nombre $h$ le \emph{rang} de l'équation (1). Je vais faire voir que si $n$ séries normales d'ordre égal ou inférieur à $p$ satisfont formellement à une équation linéaire de la forme (1), cette équation est au plus de rang $p$.

En effet, l'équation peut s'écrire, en la divisant par $\mathrm{P}_n$,
\[
\frac{d^ny}{dx^n}+\mathrm{F}_{n-1}\frac{d^{n-1}y}{dx^{n-1}}+\mathrm{F}_{n-2}\frac{d^{n-2}y}{dx^{n-2}}+\ldots+\mathrm{F}_1\frac{dy}{dx}+\mathrm{F}_0y=0,
\]
les $\mathrm{F}$ étant des séries convergentes ordonnées suivant les puissances
\Folio{299}%
décroissantes de $x$. La série $\mathrm{F}_i$ commencera par un terme $x^{\mathrm{M}_i-\mathrm{M}_n}$ et l'une au moins des séries $\mathrm{F}_i$ commencera par un terme $x^{h(n-i)}$.

Cela posé, soient
\[
\mathrm{S}_1,\quad \mathrm{S}_2,\quad \ldots,\quad \mathrm{S}_n
\]
$n$ séries normales d'ordre $p$ satisfaisant formellement à l'équation. Appelons $\mathrm{S}_i^k$ la dérivée $k$\textsuperscript{ième} de $\mathrm{S}_i$ formée d'après les règles ordinaires du calcul, en différentiant chaque terme comme si la série était convergente, puis en ordonnant. Formons un tableau de $n$ lignes et de $(n+1)$ colonnes où le $i$\textsuperscript{ième} terme de la première colonne est $\mathrm{S}_i$, et où le $i$\textsuperscript{ième} terme de la $(k+1)$\textsuperscript{ième} colonne est $\mathrm{S}_i^k$. Soit $\Delta_k$ le déterminant formé en supprimant dans le tableau la $k$\textsuperscript{ième} colonne. On calculera ce déterminant par les règles ordinaires du calcul, et l'on obtiendra une série divergente que l'on ordonnera de la même manière que les séries $\mathrm{S}$.

Quant au quotient
\[
\frac{\Delta_{i+1}}{\Delta_{n+1}},
\]
si on l'effectue, d'après la règle ordinaire de la division des séries, on obtient une série ordonnée suivant les puissances décroissantes de $x$ qui doit être identique à $\pm \mathrm{F}_i$, et qui, par conséquent, est convergente.

Mais on voit sans peine, d'après la loi même de sa formation, qu'elle ne peut commencer que par un terme d'ordre $p(n-i)$ en $x$ au plus.

On a donc
\[
\tag*{\text{C. Q. F. D.}}
h\leqq p.
\]

D'ailleurs, supposons que l'on ait une équation de rang $(p+1)$, et que l'on forme l'équation qui donne le coefficient de $x^{p+1}$ dans les polynomes $\mathrm{Q}$. Si toutes les séries normales étaient d'ordre $p$ ou au-dessous, toutes les racines de cette équation devraient être nulles, et il est aisé de voir alors que le rang de l'équation différentielle s'abaisserait.

\Unit{irr3}
\begin{headc}
\textbf{III. --- Cas du premier ordre.}
\end{headc}

Nous commencerons par nous restreindre au cas où toutes les séries normales sont de premier ordre, c'est-à-dire où dans l'équation
\[
\tag{1}
\mathrm{P}_n\frac{d^ny}{dx^n}+\mathrm{P}_{n-1}\frac{d^{n-1}y}{dx^{n-1}}+\ldots+\mathrm{P}_1\frac{dy}{dx}+\mathrm{P}_0y=0,
\]
le degré d'aucun des polynomes $\mathrm{P}$ ne surpasse le degré $m$ de $\mathrm{P}_n$. Soit alors $\mathrm{A}_t$\Sic{h299a}
\Folio{300}%
le coefficient de $x^m$ dans $\mathrm{P}_i$ ; nous formerons l'équation
\[
\mathrm{A}_na^n+\mathrm{A}_{n-1}a^{n-1}+\ldots+\mathrm{A}_1a+\mathrm{A}_0=0.
\]

Soient $a_1$, $a_2$, \ldots, $a_n$ les racines de cette équation que je supposerai d'abord toutes distinctes. L'équation (1) sera satisfaite alors par $n$ séries normales du premier ordre de la forme suivante
\[
e^{a_1x}x^{\alpha_1}\varphi_1,\quad e^{a_2x}x^{\alpha_2}\varphi_2,\quad \ldots,\quad e^{a_nx}x^{\alpha_n}\varphi_n\,;
\]
où $\alpha_1$, $\alpha_2$, \ldots, $\alpha_n$ sont des constantes convenablement choisies, et où $\varphi_1$, $\varphi_2$, \ldots, $\varphi_n$ sont des séries ordonnées suivant les puissances croissantes de $\dfrac{1}{x}$.

Considérons la transformée de Laplace de notre équation (1) pour laquelle je renverrai à mon Mémoire \emph{sur les équations linéaires aux différentielles ordinaires et aux différences finies}, inséré au Tome 7 de l'\emph{American Journal of Mathematics}\footnote{Ce Tome, p.~226.}. Cette transformée pourra s'écrire
\[
\tag{3}
\mathrm{Q}_m\frac{d^mv}{dx^m}\Sic{h300a}+\mathrm{Q}_{m-1}\frac{d^{m-1}v}{dz^{m-1}}+\ldots+\mathrm{Q}_1\frac{dv}{dz}+\mathrm{Q}_0v=0.
\]
Les $\mathrm{Q}$ sont des polynomes de degré $n$ au plus en $z$, et l'on a
\[
\mathrm{Q}_m=(z-a_1)(z-a_2)\ldots(z-a_n).
\]
L'équation (3) admet alors $n$ points singuliers simples,
\[
z=a_1,\quad z=a_2,\quad \ldots,\quad z=a_n.
\]

Formons l'équation déterminante relative au point singulier $z=a_i$. Les racines de cette équation seront
\[
0,\quad 1,\quad 2,\quad \ldots,\quad m-2,\quad \beta_i.
\]
Je supposerai d'abord que $\beta_i$ n'est pas entier positif ou négatif. Il existera alors $(m-1)$ intégrales de l'équation (3) qui seront holomorphes dans le voisinage du point $z=a_i$ et une $m$\textsuperscript{ième} que j'appellerai $v_i$ et qui sera de la forme suivante :
\[
\tag{4}
v_i=(z-a_i)^{\beta_i}+\mathrm{C}_1(z-a_i)^{\beta_i+1}+\mathrm{C}_2(z-a_i)^{\beta_i+2}+\ldots.
\]

Construisons maintenant un contour fermé $k_i$ de la façon suivante. Du point $a_i$ comme centre avec un rayon très petit, décrivons un cercle. Par le point $a_i$
\Folio{301}%
menons une droite parallèle à l'axe des quantités réelles, et prolongeons-la indéfiniment dans la direction des quantités réelles négatives ; elle coupera notre petit cercle en un certain point $b_i$. Cela posé, le contour $k_i$ sera formé comme il suit ; on suivra d'abord la droite que je viens de définir depuis l'infini jusqu'au point $b_i$, puis on fera le tour du petit cercle pour revenir au point $b_i$, et enfin on retournera du point $b_i$ à l'infini en suivant la droite.

Si l'on se reporte au Mémoire cité (\emph{American Journal of Mathematics}, t.~7), on verra que l'intégrale suivante
\[
\mathrm{J}_i=\int v_i e^{zx}\,dz
\]
prise le long du contour $k_i$ est une intégrale de l'équation (1) pourvu que la partie réelle de $x$ soit suffisamment grande, et en particulier si $x$ est positif et très grand.

Nous décomposerons cette intégrale $\mathrm{J}_i$ en trois autres
\[
\mathrm{J}_i=\mathrm{J}'_i+\mathrm{J}''_i+\mathrm{J}'''_i,
\]
la première $\mathrm{J}'_i$ étant prise le long de notre droite de l'infini à $b_i$ ; la seconde $\mathrm{J}''_i$ étant prise le long du petit cercle qui a pour centre le point $a_i$ et qui passe par le point $b_i$ ; et la troisième $\mathrm{J}'''_i$ étant prise le long de la droite suivie en retour depuis $b_i$ jusqu'à l'infini.

J'ai montré dans le Mémoire cité qu'on peut trouver deux quantités $\mathrm{D}$ et $\mathrm{D}'$ telles que
\[
\lim\frac{\mathrm{J}'_i}{x^{-1}e^{b_ix}}=\mathrm{D},\qquad \lim\frac{\mathrm{J}'''_i}{x^{-1}e^{b_ix}}=\mathrm{D}',
\]
lorsque $x$ tend vers l'infini par valeurs réelles positives.

Comme, par construction, la partie réelle de $b_i$ est plus petite que celle de $a_i$, on peut en conclure qu'on aura
\[
\lim x^qe^{-a_ix}(\mathrm{J}'_i+\mathrm{J}'''_i)=0,
\]
quel que soit $q$.

Écrivons
\[
v_i=(z-a_i)^{\beta_i}+\mathrm{C}_1(z-\alpha_i)^{\beta_i+1}\Sic{h301a}+\ldots+\mathrm{C}_k(z-a_i)^{\beta_i+k}+\mathrm{R}_k,
\]
$\mathrm{R}_k$ étant le reste de la série (4). Je puis prendre le rayon de notre petit cercle assez petit pour que cette série soit convergente.

On a alors
\[
\mathrm{J}''_i=\int(z-a_i)^{\beta_i}e^{zx}\,dz+\ldots+\mathrm{C}_k\int(z-a_i)^{\beta_i+k}e^{zx}\,dz+\int \mathrm{R}_ke^{zx}\,dz,
\]
les intégrales étant prises le long du petit cercle.

\Folio{302}%
J'ai montré dans le Mémoire cité que l'expression suivante
\[
x^qe^{-a_ix}\int \mathrm{R}_ke^{zx}\,dz
\]
tend \emph{uniformément} vers zéro pour toutes les valeurs de $x$ quand $k$ croît indéfiniment.

Cela est vrai d'ailleurs, quel que soit $q$.

D'autre part, l'expression suivante
\[
\int(z-a_i)^h e^{zx}\,dz
\]
est représentée asymptotiquement par l'expression
\[
(e^{2i\pi h}-1)\Gamma(h+1)x^{-h-1}e^{a_ix}.
\]

Je veux dire que la différence de ces deux expressions multipliée par $x^qe^{-a_ix}$ tend vers zéro quand $x$ grandit indéfiniment.

Il résulte de là que $\mathrm{J}''_i$, et par conséquent $\mathrm{J}_i$, est représenté asymptotiquement par la série suivante :
\[
\begin{aligned}
&\frac{e^{2i\pi\beta_i}-1}{x^{\beta_i+1}}e^{a_ix}\Gamma(\beta_i+1)+\mathrm{C}_1\frac{e^{2i\pi\beta_i}-1}{x^{\beta_i+2}}e^{a_ix}\Gamma(\beta_i+2)\\
&\qquad {}+\mathrm{C}_2\frac{e^{2i\pi\beta_i}-1}{x^{\beta_i+3}}e^{a_ix}\Gamma(\beta_i+3)+\ldots
\end{aligned}
\]
Or, il est aisé de vérifier que cette série n'est autre chose que la série normale
\[
e^{a_ix}x^{\alpha_i}\varphi_i
\]
que nous avons définie plus haut. (On a $\alpha_i=-\beta_i-1$.)

Ainsi, \emph{une série normale du premier ordre, alors même qu'elle est divergente, représente asymptotiquement une des intégrales de l'équation à laquelle elle satisfait formellement.}

Cette série normale pourra s'écrire, à un facteur constant près,
\[
\frac{e^{a_ix}}{x^{\beta_i+1}}+\mathrm{C}_1(\beta_i+1)\frac{e^{a_ix}}{x^{\beta_i+2}}+\mathrm{C}_2(\beta_i+1)(\beta_i+2)\frac{e^{a_ix}}{x^{\beta_i+3}}+\ldots.
\]

Ainsi, à chaque point singulier simple de l'équation (3) correspondra une intégrale de l'équation (1) et une série normale qui la représente asymptotiquement. J'ai supposé jusqu'ici que $x$ tendait vers l'infini par valeurs réelles positives ; mais cela reste vrai quand $x$ tend vers l'infini avec un argument donné, différent de zéro.

\Folio{303}%
Il faut toutefois faire attention à une chose. A chaque point singulier $a_i$ correspond une intégrale de (1), quel que soit l'argument de $x$ ; mais quand cet argument varie, cette intégrale ne reste pas la même ; pour certaines valeurs de cet argument, cette intégrale se change brusquement en une autre qui n'en est pas la continuation analytique. C'est ce que j'ai exposé en détail dans le paragraphe V du Mémoire cité.

Comme à un point singulier correspond toujours la même série normale, il en résulte que la même série normale ne représentera pas asymptotiquement la même intégrale quand l'argument $x$ variera, si ce n'est dans des cas exceptionnels.

Passons maintenant aux cas particuliers.

Nous supposerons d'abord que $\beta_i$ étant entier, l'intégrale $v_i$ contienne un logarithme. Soit
\[
v_i=\varphi+\log(z-a_i)\psi,
\]
$\varphi$ et $\psi$ étant holomorphes dans le voisinage de $z=a_i$. On aura alors
\[
\mathrm{J}_i=\int e^{zx}[\varphi+\psi\log(z-a_i)]\,dz=\int e^{zx}\psi\,dz\log(z-a_i),
\]
les intégrales étant prises le long de $k_i$. Ici encore nous aurons
\[
\mathrm{J}_i=\mathrm{J}'_i+\mathrm{J}''_i+\mathrm{J}'''_i,
\]
en divisant le contour $k_i$ en trois parties comme il a été dit plus haut, et de plus,
\[
\lim x^qe^{-a_ix}(\mathrm{J}'_i+\mathrm{J}'''_i)=0.
\]

Soit
\[
\psi=\mathrm{C}_0(z-a_i)^{\beta_i}+\mathrm{C}_1(z-a_i)^{\beta_i+1}+\ldots
\]
une série que nous supposerons convergente tout le long du petit cercle.

Nous aurons alors
\[
x^qe^{-a_ix}\mathrm{J}''_i=\sum \mathrm{C}_k\int(z-a_i)^{\beta_i+k}e^{zx}\log(z-a_i)e^{-a_ix}x^q\,dz,
\]
l'intégrale étant prise le long du petit cercle. La série du second membre sera uniformément convergente quel que soit $x$, ainsi qu'il a été dit plus haut. Il reste donc à trouver la valeur asymptotique de l'intégrale
\[
j_{i,k}=\int(z-a_i)^{\beta_i+k}e^{zx}\log(z-a_i)\,dz
\]
prise le long du petit cercle. D'autre part, appelons $j_{ik}$ la même intégrale prise le long du contour $k_i$ tout entier et décomposons-là en trois parties :
\[
j_{ik}=j'_{ik}+j''_{ik}+j'''_{ik}
\]
\Folio{304}%
comme l'intégrale $\mathrm{J}_i$ elle-même. Nous aurons encore
\[
\lim x^qe^{-a_ix}(j'_{ik}+j'''_{ik})=0,
\]
et, par conséquent, la valeur asymptotique de $j''_{ik}$ sera la même que celle de $j_{ik}$.

Calculons donc $j_{ik}$. Il vient
\[
\int(z-a_i)^h e^{zx}\,dz=(e^{2i\pi h}-1)\Gamma(h+1)x^{-h-1}e^{a_ix},
\]
lorsque l'intégrale est prise le long du contour $k_i$. En différentiant par rapport à $h$, il vient
\[
\begin{aligned}
\int(z-a_i)^h e^{zx}\log(z-a_i)\,dz={}&2i\pi e^{2i\pi h}\Gamma(h+1)x^{-h-1}e^{a_ix}\\
&{}+(e^{2i\pi h}-1)\mathrm{D},
\end{aligned}
\]
$\mathrm{D}$ désignant la dérivée de $\Gamma(h+1)x^{-h-1}e^{a_ix}$ par rapport à $h$. Si l'on fait $h=\beta_i+k$, et si l'on tient compte de ce fait que $\beta_i$ est entier, il viendra
\[
j_{ik}=2i\pi\Gamma(\beta_i+k+1)x^{-\beta_i-k-1}e^{a_ix}.
\]
Il résulte de là que $\mathrm{J}_i$ est représenté asymptotiquement par la série
\[
\sum \mathrm{C}_kj_{ik}=2i\pi\sum \mathrm{C}_k\Gamma(\beta_i+k+1)x^{-\beta_i-k-1}e^{a_ix},
\]
qui est précisément la série normale
\[
e^{a_ix}x^{\alpha_i}\varphi_i.
\]

Le théorème démontré plus haut subsiste donc encore dans ce cas.

La formule qui donne $\mathrm{J}_i$ quand on connaît $v_i$ devient illusoire quand $\beta_i$ est entier positif et qu'il n'y a pas de logarithme dans l'intégrale $v_i$ ; car alors l'intégrale
\[
\int v_i e^{zx}\,dz
\]
prise le long du contour $k_i$ est nulle. Il convient alors de remplacer le contour $k_i$ par un chemin d'intégration différent. On prendra pour ce chemin une droite menée à partir de $a_i$ parallèlement à l'axe des quantités réelles et prolongée indéfiniment dans la direction des quantités réelles négatives. On verra ainsi que le théorème subsiste encore. Je dois ajouter que si $\beta_i$ est entier positif sans que $v_i$ contienne le logarithme, $\beta_i$ devra être supérieur à $(m-1)$.

Considérons, par exemple, l'équation suivante :
\[
x^2\frac{d^2y}{dx^2}=(\alpha^2 x^2+2)y
\]
\Folio{305}%
qui admet pour intégrales
\[
e^{\alpha x}\left(\frac{1}{x}-\alpha\right)\quad\text{et}\quad e^{-\alpha x}\left(\frac{1}{x}+\alpha\right)
\]
et dont la transformée de Laplace est
\[
(z^2-\alpha^2)\frac{d^2v}{dz^2}+4z\frac{dv}{dz}=0,
\]
qui admet pour intégrales
\[
v_0=1\quad\text{et}\quad v_1=\int\frac{dz}{(z^2-\alpha^2)^2}=\mathrm{F}+\mathrm{C}\log\frac{z-\alpha}{z+\alpha},
\]
$\mathrm{C}$ étant une constante et $\mathrm{F}$ une fonction rationnelle.

Nous considérerons deux contours fermés $k$ et $k'$, formés comme le contour $k_1$ défini plus haut, et enveloppant, le premier le point $\alpha$, le second le point $-\alpha$. Nous prendrons alors les intégrales
\[
\int_k v_1 e^{zx}\,dz\quad\text{et}\quad \int_{k'} v_1 e^{zx}\,dz,
\]
et nous obtiendrons ainsi deux intégrales de l'équation en $y$. Or, nous avons, à un facteur constant près, $-4\alpha^3$,
\[
v_1=\log(z-\alpha)+\frac{\alpha}{z-\alpha}+\Phi,
\]
$\Phi$ étant holomorphe dans le voisinage du point $z=\alpha$. On aura donc
\[
\int_k v_1 e^{zx}\,dz=\int_k e^{zx}\,dz\left[\log(z-\alpha)+\frac{\alpha}{z-\alpha}\right]=2i\pi e^{ax}\Sic{h305a}\left(\frac{1}{x}-\alpha\right).
\]
La seconde intégrale nous donnerait de même
\[
2i\pi e^{-\alpha x}\left(\frac{1}{x}+\alpha\right).
\]

Nous avons ainsi intégré l'équation en $y$, en nous servant seulement de l'intégrale $v_1$ et sans employer l'intégrale $v_0$. Il importe cependant pour notre objet de montrer que l'on pourrait tirer quelque chose de cette dernière intégrale.

Traçons à partir du point $\alpha$ une droite et prolongeons-la indéfiniment dans un sens. Si $v_0$ s'annulait ainsi que sa dérivée au point $\alpha$, l'intégrale
\[
\int v_0 e^{zx}\,dz
\]
\Folio{306}%
prise le long de cette droite serait une intégrale de l'équation en $y$ et il n'y aurait rien à ajouter. Mais $v_0$ ne s'annule pas.

Voici donc ce que nous ferons ; posons
\[
y'=e^{\alpha x}\frac{d^2}{dx^2}(ye^{-\alpha x})\,;
\]
$y'$ satisfera comme $y$ à une équation du deuxième ordre facile à former. Pour obtenir la transformée de Laplace de cette équation, il suffira de poser dans la transformée de l'équation en $y$
\[
v'=v(z-\alpha)^2.
\]
L'une des intégrales sera donc
\[
v'_0=v_0(z-\alpha)^2=(z-\alpha)^2.
\]
Comme cette intégrale s'annule au point $\alpha$ ainsi que sa dérivée, l'intégrale
\[
\int v'_0 e^{zx}\,dz=\int(z-\alpha)^2e^{zx}\,dz
\]
prise le long de la droite qui aboutit au point $\alpha$ satisfera à l'équation en $y'$ ; on aura donc
\[
y'=\int(z-\alpha)^2e^{zx}\,dz=\mathrm{C}\frac{e^{\alpha x}}{x^3},
\]
$\mathrm{C}$ étant un facteur constant. On en tire
\[
y=\mathrm{C}e^{\alpha x}\left(\frac{1}{x}+\beta+\gamma x\right),
\]
$\beta$ et $\gamma$ étant deux constantes d'intégration. On voit qu'il faut prendre
\[
\beta=-\alpha,\qquad \gamma=0.
\]

Si maintenant $\beta_i$ est entier négatif sans qu'il y ait de logarithme dans $v_i$, l'intégrale $\mathrm{J}_i$ se réduit d'elle-même à $e^{a_ix}$ multiplié par un polynome entier en $x$.

Il reste à examiner le cas où deux des racines de l'équation (2) deviennent égales entre elles. L'équation (3) admet alors un point singulier double que j'appellerai $a_i$. Il peut arriver alors que dans le voisinage de ce point les intégrales de (3) soient irrégulières. C'était impossible, au contraire, dans le cas des points singuliers simples.

Je reviendrai plus tard sur ce cas, en me bornant pour le moment à faire remarquer que c'est celui où l'équation (1) n'admet pas de séries normales, mais seulement de ces séries anormales dont il a été question plus haut.

Mais, à certaines conditions, les intégrales de l'équation (3) pourront être
\Folio{307}%
régulières dans le voisinage du point $z=a_i$. Il y aura alors une équation déterminante dont les racines seront
\[
0,\quad 1,\quad 2,\quad \ldots,\quad m-3,\quad \beta_i,\quad \beta'_i.
\]
Il existera alors deux intégrales $v_i$ et $v'_i$ qui seront de la forme
\[
\begin{aligned}
v_i&=(z-a_i)^{\beta_i}\varphi_i,\\
v'_i&=(z-a_i)^{\beta'_i}\varphi'_i,
\end{aligned}
\]
$\varphi_i$ et $\varphi'_i$ étant holomorphes dans le voisinage de $z=a_i$. Alors les intégrales
\[
\mathrm{J}_i=\int v_i e^{zx}\,dz,\qquad \mathrm{J}'_i=\int v'_i e^{zx}\,dz
\]
prises le long du contour $k_i$ seront deux intégrales de l'équation (1), qui seront représentées asymptotiquement par deux séries normales faciles à former.

Dans le cas particulier où $\beta_i$ et $\beta'_i$ diffèrent d'un entier, l'une des deux intégrales $v_i$ et $v'_i$ contient un logarithme et par conséquent l'une des deux séries normales qui représentent asymptotiquement $\mathrm{J}_i$ et $\mathrm{J}'_i$ devient logarithmique.

En résumé lorsque toutes les séries normales sont du premier ordre, une quelconque d'entre elles représente asymptotiquement l'une des intégrales de l'équation (1). Mais l'intégrale ainsi représentée par une même série normale ne restera pas la même, en général, quel que soit l'argument avec lequel $x$ croit indéfiniment.

\Unit{irr4}
\begin{headc}\textbf{IV. --- Intégrales normales.}\end{headc}

Quand une série normale est convergente, elle représente une intégrale de l’équation (1) et on
l’appelle intégrale normale.

Nous nous restreindrons, comme dans le paragraphe précédent, au cas où toutes les séries
normales sont du premier ordre. Soit alors
\[
\tag{2}
v_i=(z-a_i)^{\beta_i}+\mathrm{C}_1(z-a_i)^{\beta_i+1}+\mathrm{C}_2(z-a_i)^{\beta_i+2}+\ldots
\]
une intégrale de l’équation (3), transformée de Laplace de l’équation (1). A cette intégrale
correspondra une intégrale $\mathrm{J}_i$ de l’équation (1)
\[
\mathrm{J}_i=\mathrm{A}\int v_i e^{zx}\,dz
\]
($\mathrm{A}$ étant un facteur constant) qui sera représentée asymptotiquement comme nous l’avons vu par
la série normale
\[
\tag{4}
\frac{e^{a_i x}}{x^{\beta_i+1}}+\mathrm{C}_1(\beta_i+1)\frac{e^{a_i x}}{x^{\beta_i+2}}+\mathrm{C}_2(\beta_i+1)(\beta_i+2)\frac{e^{a_i x}}{x^{\beta_i+3}}+\ldots.
\]

\Folio{308}%
Pour que cette série normale converge pour les valeurs suffisamment grandes de $x$, il faut et
il suffit que l’expression
\[
\sqrt[n]{\mathrm{C}_n(\beta_i+1)(\beta_i+2)\ldots(\beta_i+n)}
\]
tende vers une limite finie pour $n$ infini. Mais d’autre part on a
\[
\lim\sqrt[n]{(\beta_i+1)(\beta_i+2)\ldots(\beta_i+n)}=\infty\qquad \text{pour }x=\infty\Sic{h308a}.
\]
Donc pour que la série (4) converge, il faut que
\[
\lim\sqrt[n]{\mathrm{C}_n}=0,
\]
et que par conséquent la série (2) converge dans toute l’étendue du plan.

Il faut donc que $v_i$ soit de la forme suivante
\[
(z-a_i)^{\beta_i}\varphi(z),
\]
$\varphi(z)$ étant holomorphe dans toute l’étendue du plan.

Je dis que cette condition est suffisante.

Si elle est remplie et si l’on se reporte au Mémoire cité, on verra que l’on peut toujours
trouver trois nombres positifs $b$, $c$ et $h$ tels que
\[
|v_i|<b e^{c|z-a_i|}
\]
si
\[
|z-a_i|>h.
\]

Envisageons ensuite l’intégrale suivante
\[
\mathrm{J}_i=\int v_i e^{zx}\,dz,
\]
cette intégrale étant prise le long d’une droite menée à partir du point $a_i$ et prolongée
indéfiniment avec un argument $\omega+\pi$, $\omega$ étant l’argument de $x$. Cette intégrale
sera toujours finie et ce sera une fonction de $x$ qui sera holomorphe pour toutes les valeurs
très grandes de $x$. De plus $\mathrm{J}_i x^{\beta_i}$ sera uniforme et se reproduira quand on fera
décrire à $x$ un contour fermé infiniment grand,

Je décomposerai cette intégrale en deux parties : $\mathrm{J}_i'$ prise le long d’une partie de la droite
définie plus haut depuis le point $z=a_i$ jusqu’au point
\[
z=a_i-h e^{i\omega}
\]
et $\mathrm{J}_i''$ prise le long de la seconde partie de cette droite depuis ce dernier point jusqu’à
l’infini.

Il vient alors, en posant $z=a_i+t$,
\[
|\mathrm{J}_i'' e^{-a_i x}|<\int^\infty b e^{[c-|x|]t}\,dt
\]
\Folio{309}%
d’où l’on déduit aisément que, \emph{quel que soit l’argument de $x$}, l’expression
\[
x^{\beta_i+2}\mathrm{J}_i''e^{-a_i x}
\]
tend uniformément vers zéro.

Quant à $\mathrm{J}_i'$, il est aisé de l’évaluer; soit
\[
v_i=(z-a_i)^{\beta_i}+\mathrm{C}_1(z-a_i)^{\beta_i+1}+w_i,
\]
$w_i$ désignant une suite de termes dont le premier est $\mathrm{C}_2(z-a_i)^{\beta_i+2}$.

On a
\[
\mathrm{J}_i'=\int[(z-a_i)^{\beta_i}+\mathrm{C}_1(z-a_i)^{\beta_i+1}]e^{zx}\,dz+\int w_i e^{zx}\,dz
\]
On démontre que
\[
x^{\beta_i+2}\mathrm{J}_i'e^{-a_i x}
\]
tend uniformément vers zéro. De même en posant
\[
\mathrm{J}_1'''\Sic{h309a}=\int[(z-a_i)^{\beta_i}+\mathrm{C}_1(z-a_i)^{\beta_i+1}]e^{zx}\,dz
\]
et si les deux premiers termes de la série normale qui représente asymptotiquement $\mathrm{J}_i$ sont
\[
\mathrm{A} e^{a_i x}x^{-\beta_i-1}+\mathrm{B} e^{a_i x}x^{-\beta_i-2}=\mathrm{H},
\]
on verrait que
\[
x^{\beta_i+3}e^{-a_i x}(\mathrm{J}_i'''-\mathrm{H})
\]
tend uniformément vers zéro.

Posons donc
\[
x=\frac{1}{t};\qquad \mathrm{L}_i=\mathrm{J}_i e^{-a_i x}x^{\beta_i+1},
\]
on trouvera, en regardant $\mathrm{L}_i$ comme une fonction de $t$,
\[
\mathrm{L}_i=\mathrm{A}+(\mathrm{B}+\varepsilon)t,
\]
où $\varepsilon$ tend vers zéro quand $t$ tend vers zéro et cela uniformément quel que soit
l’argument de $t$. De plus, ce sera une fonction uniforme de $t$. Ce sera donc une fonction
holomorphe de $t$ dans le voisinage de $t=0$. Donc $\mathrm{L}_i$ pourra se développer en série
convergente suivant les puissances de $t$. \hfill\textsc{C. Q. F. D.}

Ce raisonnement suppose implicitement que $\beta_i$ est positif et plus grand que $n$\Sic{h309b}, puisque
ce n’est que dans ce cas que l’intégrale $\mathrm{J}_i$ est finie et appartient à l’équation (1) quand on
la prend le long de la droite dont nous nous sommes servis et qui aboutit au point $a_i$. Si
cela n’avait pas lieu, on remplacerait cette droite par un contour fermé, analogue au contour
$k_i$ du paragraphe précédent et formé d’un petit cercle et d’une droite parcourue deux fois en
sens contraire.
\Folio{310}%
Cette droite devra avoir l’argument $\omega+\pi$, $\omega$ étant celui de $x$. Le raisonnement
serait du reste absolument le même.

Il faut observer encore que dans le raisonnement qui précède nous n’avons pas été obligés de
nous appuyer sur ce fait que $v_i$ était une intégrale d’une équation linéaire, ou plutôt nous
ne nous en sommes servis que pour établir l’existence des trois nombres positifs $b$, $c$ et $h$
tels que
\[
|v_i|<b e^{c|z-a_i|}\qquad \text{si}\qquad |z-a_i|>h.
\]
En d’autres termes nous avons eu seulement à supposer que la dérivée logarithmique de $v_i$ tend
uniformément vers une limite finie quand $z$ croît indéfiniment avec un argument donné.

Soit donc une fonction entière quelconque $\varphi(z)$ jouissant de cette propriété. Soit
\[
\varphi(z)=\mathrm{C}_0+\mathrm{C}_1 z+\mathrm{C}_2 z^2+\ldots.
\]
Nous supposons que quand $z$ croît indéfiniment avec un argument donné, la dérivée logarithmique
de $\varphi$ tend vers une limite finie et déterminée, qui peut d’ailleurs varier quand
l’argument de $z$ varie.

Formons l’intégrale
\[
\mathrm{J}=\int\varphi(z)e^{zx}\,dz,
\]
prise le long d’une droite partant du point zéro et s’étendant indéfiniment avec l’argument
$\omega+\pi$, $\omega$ étant l’argument de $x$.

$\mathrm{J}$ sera représenté asymptotiquement par la série
\[
\frac{\mathrm{C}_0}{x}+\frac{\mathrm{C}_1}{x^2}+\frac{2\mathrm{C}_2}{x^3}+\ldots+\frac{\mathrm{C}_n\underline{\vert n}}{x^n}\Sic{h310a}+\ldots.
\]
D’après le raisonnement précédent, cette série devra converger pour les grandes valeurs de $x$.
Donc
\[
\sqrt[n]{\underline{\vert n} \mathrm{C}_n}
\]
tend vers une limite finie quand $n$ croît indéfiniment. Cette propriété appartient à toutes les
fonctions entières $\varphi(z)$ qui satisfont à la condition énoncée plus haut.

Ce résultat doit être rapproché de celui que j’ai obtenu dans une Note intitulée : \emph{Sur les
fonctions entières} (\emph{Bulletin de la Société mathématique de France}, t.~11, 1883,
n\textsuperscript{o}~4, p.~136--144).

De cette analyse, il suit que pour qu’une série normale converge, il faut et il
\Folio{311}%
suffit que l’intégrale $v_i$ qui lui correspond dans la transformée de Laplace, soit égale à une
fonction holomorphe multipliée par une puissance de $(z-a_i)$.

Mais il convient d’ajouter que nous avons laissé de côté le cas où $v_i$ contient des
logarithmes et où $\beta_i$ est entier.

Soit donc
\[
v_i=v_i'+w_i'\log(z-a_i);
\]
$v_i'$ sera holomorphe ou méromorphe dans le voisinage du point $z=a_i$. S’il est méromorphe,
nous écrirons
\[
v_i'=v_i''+w_i''=v_i''+\frac{\mathrm{G}_1}{z-a_i}+\frac{\mathrm{G}_2}{(z-a_i)^2}+\ldots+\frac{\mathrm{G}_r}{(z-a_i)^r}.
\]

Quant à $w_i'$ nous l’écrirons
\[
w_i'=\mathrm{C}_0+\mathrm{C}_1(z-a_i)+\mathrm{C}_2(z-a_i)^2+\ldots.
\]

Nous aurons alors
\[
\mathrm{J}_i=\int v_i''e^{zx}\,dz+\int w_i''e^{zx}\,dz+\int w_i'\log(z-a_i)e^{zx}\,dz.
\]
La première intégrale est nulle; la seconde est égale à $e^{a_i x}$ multiplié par un polynome
entier de degré $(r-1)$ en $x$; quant à la troisième elle est représentée asymptotiquement par
la série
\[
e^{a_i x}2i\pi[\mathrm{C}_0\Gamma(1)x^{-1}+\mathrm{C}_1\Gamma(2)x^{-2}+\mathrm{C}_2\Gamma(3)x^{-3}+\ldots].
\]
Pour que cette série soit convergente, il faut évidemment que
\[
\lim\sqrt[n]{\mathrm{C}_n}=0
\]
et par conséquent que $w_i'$ soit une fonction holomorphe dans tout le plan, $v_i'$ pouvant
d’ailleurs être quelconque.

Cette condition est d’ailleurs suffisante; on a en effet, quel que soit l’argument de $x$,
\[
\mathrm{J}_i=\int v_i''e^{zx}\,dz+\int w_i'\log(z-a_i)e^{zx}\,dz.
\]
La première intégrale étant égale à $e^{a_i x}$ multiplié par un polynome entier en $x$, nous
n’avons pas à nous en occuper. Quant à la seconde, si $w_i'$ est holomorphe dans tout le plan,
elle sera toujours représentée asymptotiquement par la même série normale, et si l’on fait
varier l’argument de $x$, elle représentera une même fonction de $x$, uniforme et continue. En
raisonnant encore comme plus haut, on verrait donc que la série normale correspondante doit être
convergente. \begin{flushright}\textsc{C. Q. F. D.}\end{flushright}

\Folio{312}%
Si $\beta_i$ est entier positif sans qu’il y ait de logarithme dans $v_i$, ce qui exige que
\[
\beta_i>m-1,
\]
alors la condition nécessaire et suffisante pour que la série normale correspondante converge,
c’est que $v_i$ soit holomorphe dans tout le plan.

Si enfin $\beta_i$ est entier négatif sans qu’il y ait de logarithme dans $v_i$, la série
normale correspondante convergera toujours, car elle se réduira à un polynome entier multiplié
par une exponentielle.

J’ai peu de chose à ajouter sur le cas où deux points singuliers simples $a_i$ et $a_j$ se
confondent en un seul point singulier double $a_i$. Si les intégrales sont irrégulières, il n’y
a pas de série normale et nous devons laisser ce cas de côté. Si les intégrales sont régulières,
il y a une équation déterminante qui aura pour racines
\[
0,\quad 1,\quad 2,\quad \ldots,\quad m-3,\quad \beta_i,\quad \beta_i'.
\]
Si $\beta_i$ et $\beta_i'$ ne diffèrent pas d’un entier, il n’y a rien à changer à ce qui
précède; si $\beta_i$ et $\beta_i'$ diffèrent d’un entier, il arrivera en général qu’une
intégrale $v_i$ sera de la forme suivante
\[
(z-a_i)^{\beta_i}[\varphi+\varphi'\log(z-a_i)],
\]
$\varphi$ et $\varphi'$ étant holomorphes dans le voisinage du point $z=a_i$. Pour que la série
normale correspondante converge, il faut et il suffit que $\varphi$ et $\varphi'$ soient
holomorphes dans tout le plan.

Considérons maintenant une équation (1) et sa transformée (3); supposons que cette dernière
n’ait que des points singuliers simples et qu’aucun des $\beta_i$ ne soit entier. Alors nous
aurons $n$ séries normales à chacune desquelles correspondra une fonction
\[
v_i=(z-a_i)^{\beta_i}\varphi_i,
\]
$\varphi_i$ holomorphe pour $z=a_i$.

Une série normale sera convergente si la fonction $\varphi_i$ correspondante est une fonction
entière; l’équation (1) aura précisément autant d’intégrales normales que l’équation (3) aura
d’intégrales égales à une fonction entière multipliée par une puissance de $(z-a)$.

A une même intégrale de (3) ne pourront pas correspondre plusieurs intégrales normales de (1).
Il n’en sera plus de même si plusieurs des $\beta_i$ sont entiers et s’il y a des logarithmes.
Supposons par exemple que l’on ait pour une intégrale de (3)
\[
v_i=\varphi+\psi\log(z-a)+\theta\log(z-b),
\]
\Folio{313}%
$\varphi$ et $\theta$\Sic{h313a} étant holomorphes dans tout le plan et $\varphi$ étant holomorphe dans le
voisinage des points $a$ et $b$, mais d’ailleurs quelconques.

Les deux intégrales
\[
\int_k v_i e^{zx}\,dz\qquad \text{et}\qquad \int_{k'} v_i e^{zx}\,dz
\]
($k$ et $k'$ étant deux contours analogues à $k_i$ et enveloppant le premier le point $a$ le
second le point $b$) seront deux intégrales normales de l’équation (1).

Envisageons par exemple l’équation suivante
\[
\tag{$1'$}
x^2\frac{d^2y}{dx^2}=(\alpha^2x^2+\beta)y,
\]
dont la transformée de Laplace sera
\[
\tag{$3'$}
(z^2-\alpha^2)\frac{d^2v}{dx^2}\Sic{h313b}+4z\frac{dv}{dz}+(2-\beta)v=0.
\]
C’est une équation hypergéométrique, dont les points singuliers sont
\[
\alpha,\quad -\alpha,\quad \infty
\]
avec des équations déterminantes, dont les racines sont respectivement
\[
0,\quad -1;\quad 0,\quad -1;\quad -\frac{3}{4}\Sic{h313c}\pm\sqrt{\frac{1}{4}+\beta}.
\]

Pour que dans le voisinage du point singulier $\alpha$ par exemple, une intégrale prenne la
forme
\[
\psi+\varphi\log(z-\alpha),
\]
$\varphi$ étant holomorphe dans tout le plan, il faut que l’une des racines de l’équation
déterminante relative au point $z=\infty$ soit entière. Cela n’arrive que si
\[
\beta=n(n+1),
\]
$n$ étant entier. Supposons donc $\beta=n(n+1)$. Alors l’équation (3') admet pour intégrale un
polynome entier $\mathrm{P}$ en $z$. Une seconde intégrale sera de la forme
\[
v=\mathrm{P}\log\frac{z-a}{z+a}\Sic{h313d}+\mathrm{Q},
\]
$\mathrm{Q}$ étant méromorphe dans le voisinage des points $z=\alpha$, $z=-\alpha$. Donc l’intégrale
\[
\int v e^{zx}\,dz
\]
prise successivement le long de deux contours analogues à $k_i$ et enveloppant
\Folio{314}%
respectivement le point $z=\alpha$ et le point $z=-\alpha$, nous donnera deux intégrales
normales de l’équation (1). Nous retrouvons ainsi un résultat donné autrefois par Liouville et
qui, depuis les travaux de M. Halphen, n’est plus qu’un cas particulier d’une théorie plus
générale.

Comme second exemple, nous choisirons l’équation suivante considérée par M. Halphen (\emph{Sur
la réduction des équations linéaires aux formes intégrables}, p.~180)
\[
\tag{$1''$}
x^3\frac{d^3y}{dx^3}+(1-n^2)x\frac{dy}{dx}-\left(1-n^2+\frac{1}{2}mx^3\right)y=0.
\]

Formons la transformée de Laplace, il viendra
\[
\tag{$3''$}
\left(z^3-\frac{1}{2}m\right)\frac{d^3v}{dz^3}+9z^2\frac{d^2v}{dz^2}+(19-n^2)z\frac{dv}{dz}+v(8-2n^2)=0.
\]

Posons
\[
\frac{1}{2}m=+\alpha^3
\]
et soit $j$ une racine cubique de l’unité.

Les points singuliers seront
\[
\alpha,\quad \alpha j,\quad \alpha j^2\quad \text{et}\quad \infty.
\]
Les racines de l’équation déterminante seront pour les points singuliers à distance finie
\[
1,\quad 0\quad \text{et}\quad -1.
\]
Pour le point singulier $\infty$ elles seront données par
\[
\rho(\rho-1)(\rho-2)+9\rho(\rho-1)+(19-n^2)\rho+8-2n^2=0
\]
ou
\[
\rho^3+6\rho^2+(12-n^2)\rho+8-2n^2=0.
\]
Cette équation admet la racine $-2$; en la faisant disparaître, il reste
\[
\rho^2+4\rho+4-n^2=0
\]
dont les racines sont $-2\pm n$.

Dans le voisinage du point $z=\alpha$, l’intégrale logarithmique $v$ peut se mettre sous la
forme
\[
\varphi+\psi\log(z-\alpha),
\]
$\varphi$ étant méromorphe et $\psi$ holomorphe dans le domaine de ce point.

Pour que la série normale correspondante converge, il faut et il suffit que $\psi$ soit
holomorphe dans tout le plan. Alors $\psi$ doit correspondre à la racine $(-2+n)$
\Folio{315}%
de la troisième équation déterminante et être un polynome entier de degré $(n-2)$. Il faut alors
que $n$ soit entier. De plus $\psi$ doit être une intégrale de l’équation (3).

D’ailleurs tout se passe de même dans le voisinage des points $z=\alpha j$, $z=\alpha j^2$, de
sorte que, pour que l’équation (1) admette une intégrale normale, il faut que l’équation (3)
admette comme intégrale un polynome entier.

Posons donc
\[
\psi=\sum \mathrm{A}_i z^i,
\]
il viendra
\[
(i+2)(i+n+2)(i-n+2)\mathrm{A}_i=\alpha^3(i+3)(i+2)(i+1)\mathrm{A}_{i+3}.
\]

Nous prendrons le polynome de degré $(n-2)$; nous prendrons
\[
i\equiv n-2\qquad(\bmod 3),
\]
et cette équation nous permettra de calculer par récurrence tous les coefficients du polynome
$\psi$, à moins que l’un des facteurs
\[
i+2,\quad i+n+2,\quad i-n+2
\]
ne s’annule, ce qui ne pourra avoir lieu puisque
\[
i>0,\qquad i<n-4.
\]
Donc il existera toujours, si $n$ est entier et plus grand que $4$, un polynome entier
satisfaisant à l’équation (3).

Pour aller plus loin, posons $z^3=t$; l’équation (3) deviendra
\[
\begin{aligned} &27(t-\alpha^3)t^2\frac{d^3v}{dt^3}+54t(t-\alpha^3)\frac{d^2v}{dt^2}+6(t-\alpha^3)\frac{dv}{dt}\\
&\quad+81t^2\frac{d^2v}{dt^2}+54t\frac{dv}{dt}+3t(19-n^2)\frac{dv}{dt}+(8-2n^2)v=0.\end{aligned}
\]

Il n’y a plus que trois points singuliers
\[
0,\quad 1\quad \text{et}\quad \infty
\]
et les racines des équations déterminantes sont respectivement
\[
\begin{array}{ccc}0,&\dfrac{1}{3},&\dfrac{2}{3};\\\noalign{\vskip 5pt}
0,&1,&-1;\\\noalign{\vskip 5pt}
-\dfrac{2}{3},&-\dfrac{2}{3}+\dfrac{n}{3},&-\dfrac{2}{3}-\dfrac{n}{3}.\end{array}
\]
Supposons que $n$ ne soit pas divisible par $3$ et pour fixer davantage les idées soit
\[
n\equiv 1\qquad(\bmod 3).
\]

\Folio{316}%
Soient $\mathrm{X}$, $\mathrm{Y}$, $\mathrm{Z}$ trois intégrales de l’équation en $t$, la seconde se réduisant à $\psi$. Je
choisirai ces trois intégrales de telle façon que, quand le point $t$ tournera autour du point
$0$, elles subissent la substitution linéaire
\[
\begin{vmatrix}1&0&0\\
0&j&0\\
0&0&j^2\end{vmatrix}.
\]

Quand on tournera autour du point $1$, nos intégrales subiront la substitution linéaire
\[
\begin{vmatrix}a&b&c\\
0&1&0\\
a'&b'&c'\end{vmatrix}.
\]
Les racines de l’équation déterminante étant $0$, $1$ et $-1$, on devra avoir identiquement par
rapport à $\mathrm{S}$
\[
\begin{vmatrix}a-\mathrm{S}&b&c\\
0&1-\mathrm{S}&0\\
a'&b'&c'-\mathrm{S}\end{vmatrix}=(1-\mathrm{S})^3.
\]
De plus, comme une seule intégrale est logarithmique, il faut que
\[
ab'-ba'=b';\qquad cb'-c'b=-b.
\]
Quand le point $t$ décrira un contour de rayon très grand, les trois intégrales subiront la
substitution linéaire
\[
\begin{vmatrix}a&bj&cj\Sic{h316a}\\
0&j&0\\
a'&b'j&c'j^2\end{vmatrix}.
\]
Mais en ce qui concerne le point $t=\infty$, les racines de l’équation déterminante sont
$-\dfrac{2}{3}$, $\dfrac{n-2}{3}$, $\dfrac{-n-2}{3}$ et par conséquent sont égales, \emph{à des
entiers près}, à $0$, $\dfrac{1}{3}$ et $\dfrac{2}{3}$. Il en résulte que l’on a identiquement
\[
\begin{vmatrix}a-\mathrm{S}&bj&cj^2\\
0&j-\mathrm{S}&0\\
a'&b'j&c'j^2-\mathrm{S}\end{vmatrix}=1-\mathrm{S}^3.
\]
Ces conditions suffisant pour montrer que
\[
a=c=1\Sic{h316b},\qquad a'c=0,
\]
\Folio{317}%
ceci nous conduirait aux hypothèses suivantes :
\[
\begin{array}{r@{\qquad}ccc}1^{\circ}&&a'=c=0;&\\
2^{\circ}&a'=1,&c=0,&b=0;\\
2^{\circ}\Sic{h317a}&c=1,&a'=0,&b'=0.\end{array}
\]
Les deux dernières hypothèses sont inacceptables, car elles conduiraient à admettre que
l’équation (3'') a une seconde intégrale holomorphe dans tout le plan et qui ne pourrait être
qu’un polynome entier. Or cela est manifestement impossible.

Nous devons donc adopter la première hypothèse, et nous pouvons conclure que l’équation (3'') a
une intégrale de la forme
\[
v=\psi\log(z^3-\alpha^3)+\mathrm{M},
\]
$\psi$ étant le polynome défini plus haut et $\mathrm{M}$ étant méromorphe dans tout le plan.

On arriverait au même résultat si l’on avait
\[
n\equiv 2\qquad(\bmod 3).
\]
On conclut de là que l’intégrale
\[
\int v e^{zx}\,dz
\]
prise successivement le long de trois contours analogues à $k_i$ et enveloppant respectivement
le point $\alpha$, le point $\alpha j$ et le point $\alpha j^2$, nous fournira trois intégrales
normales de l’équation (1).

Si $\beta_i$ est entier négatif et si l’intégrale $v_i$ correspondante n’est pas logarithmique,
l’intégrale $\mathrm{J}_i$ correspondante sera toujours normale. Reprenons par exemple les équations
(1'') et (3'') et faisons-y $n=1$. La théorie précédente semble alors en défaut, car l’équation
(3'') n’admet plus comme intégrale un polynome entier. L’intégrale générale de l’équation (3'')
est alors
\[
v=\frac{\mathrm{A}+\mathrm{B}z+\mathrm{C}z^2}{z^3-\alpha^3},
\]
$\mathrm{A}$, $\mathrm{B}$ et $\mathrm{C}$ étant des constantes arbitraires. Nous n’avons plus alors ni intégrale entière,
ni intégrale logarithmique, mais les intégrales sont méromorphes dans le voisinage des trois
points singuliers. L’équation (1'') doit donc encore admettre trois intégrales normales, ce
qu’il est d’ailleurs aisé de vérifier.

Dans le cas où $\beta_i$ est entier positif, et où l’intégrale $v_i$ n’est pas logarithmique,
une même intégrale de (3), holomorphe dans tout le plan, peut fournir
\Folio{318}%
plusieurs intégrales normales de (1). Ainsi si l’équation (3) admet une intégrale holomorphe
dans tout le plan et s’annulant, ainsi que ses $(n-1)$ premières dérivées en $k$ points
différents (qui doivent être alors des points à apparence singulière), l’équation (1) admettra
$k$ intégrales normales.

Dans les exemples que nous avons considérés plus haut [équations (1') et (1'')], les
transformées de Laplace (3') et (3'') avaient toutes leurs intégrales régulières. Cela arrivera
toutes les fois que $\mathrm{P}_n$ sera de degré $n$ et divisible par $x^n$, $\mathrm{P}_{n-1}$ divisible par
$x^{n-1}$, $\mathrm{P}_{n-2}$ divisible par $x^{n-2}$, \ldots, $\mathrm{P}_1$ divisible par $x$.

Supposons que l’équation (1) satisfasse à ces conditions. Alors l’équation (3) aura toutes ses
intégrales régulières tant à distance finie que dans le domaine du point $z=\infty$. Si donc
elle admet une intégrale égale à une fonction entière multipliée par une puissance de $z-a_i$,
cette fonction entière ne pourra être qu’un polynome.

D’où, cette conclusion, que si l’équation (1) satisfait aux conditions énoncées, une série
normale ne pourra converger qu’à la condition d’être limitée.

Il est aisé de former des équations admettant un nombre déterminé d’intégrales normales.

Soit une équation linéaire
\[
\mathrm{Q}_n\frac{d^n u}{dz^n}+\mathrm{Q}_{n-1}\frac{d^{n-1}u}{dz^{n-1}}+\ldots+\mathrm{Q}_1\frac{du}{dz}+\mathrm{Q}_0u=0,
\]
où les polynomes $\mathrm{Q}$ sont de degré $m<n$. Cette équation admettra $(n-m)$ intégrales holomorphes
dans tout le plan. Posons ensuite
\[
u=v(z-a)^n.
\]
Alors $v$ satisfera aussi à une équation linéaire (3''') facile à former. La transformée de
Laplace de (3''') aura alors évidemment $(n-m)$ intégrales normales.

\Unit{irr5}
\begin{headc}\textbf{V. --- Cas du second ordre.}\end{headc}

Nous allons chercher maintenant à étendre au cas général les résultats qui n’ont été jusqu’ici
obtenus qu’en supposant que toutes les séries normales sont du premier ordre et par conséquent
que tous les polynomes $\mathrm{P}$ sont de degré égal ou inférieur à celui de $\mathrm{P}_n$.

Considérons une équation
\[
\tag{1}
\mathrm{P}_n\frac{d^n y}{dx^n}+\mathrm{P}_{n-1}\frac{d^{n-1}y}{dx^{n-1}}+\ldots+\mathrm{P}_1\frac{dy}{dx}+\mathrm{P}_0 y=0,
\]
\Folio{319}%
où les degrés des polynomes $\mathrm{P}_n$ vont en croissant, mais de la manière suivante : $\mathrm{P}_n$ sera
par exemple de degré $m$; $\mathrm{P}_{n-1}$ sera de degré $(m+1)$ au plus; $\mathrm{P}_{n-2}$ de degré $(m+2)$ au
plus, etc.; $\mathrm{P}_1$ de degré $(m+n-1)$ au plus, et $\mathrm{P}_0$ de degré $(m+n)$ au plus. Il arrivera
alors en général que l’équation (1) admettra $n$ séries normales du deuxième ordre
\[
\varphi_1(x),\quad\varphi_2(x),\quad\ldots,\quad\varphi_n(x).
\]
On aura d’ailleurs
\[
\varphi_i(x)=e^{a_i x^2+b_i x}x^{\alpha_i}\psi_i\left(\frac{1}{x}\right),
\]
$\psi\left(\dfrac{1}{x}\right)$ étant une série ordonnée suivant les puissances croissantes de
$\dfrac{1}{x}$, mais généralement divergente.

Soit $y=f(x)$ une intégrale quelconque de l’équation (1). Posons
\[
u=f(x)f(-x).
\]
Il est aisé de voir que $u$ satisfait à une équation linéaire d’ordre $n^2$
\[
\tag{2}
\mathrm{Q}_{n^2}\frac{d^{n^2}u}{dx^{n^2}}+\mathrm{Q}_{n^2-1}\frac{d^{n^2-1}u}{dx^{n^2-1}}+\ldots+\mathrm{Q}_1\frac{du}{dx}+\mathrm{Q}_0u=0,
\]
où les coefficients $\mathrm{Q}$ sont des polynomes entiers en $x$.

Cette équation admettra les $n^2$ séries normales suivantes
\[
\begin{array}{@{}l@{\quad}l@{\quad}c@{\quad}l@{}}\varphi_1(x)\varphi_1(-x),&\varphi_2(x)\varphi_1(-x),&\ldots,&\varphi_n(x)\varphi_1(-x);\\
\varphi_1(x)\varphi_2(-x),&\varphi_2(x)\varphi_2(-x),&\ldots,&\varphi_n(x)\varphi_2(-x);\\
\ldots\ldots\ldots\ldots,&\ldots\ldots\ldots\ldots,&\ldots,&\ldots\ldots\ldots\ldots;\\
\varphi_1(x)\varphi_n(-x),&\varphi_2(x)\varphi_n(-x),&\ldots,&\varphi_n(x)\varphi_n(-x),\end{array}
\]
qui sont toutes du deuxième ordre. Donc les degrés des polynomes $\mathrm{Q}$ iront en croissant de telle
façon que le degré de $\mathrm{Q}_{n^2-h}$ ne puisse dépasser celui de $\mathrm{Q}_{n^2}$ de plus de $h$ unités.

De plus cette équation (2), d’après son mode de formation, ne devra pas changer quand on
changera $x$ en $-x$; d’où il résulte qu’un même polynome $\mathrm{R}$\Sic{h319a} ne pourra contenir que des
puissances de $x$ d’une même parité. Chacun des polynomes $\mathrm{Q}$ sera ou une fonction paire ou une
fonction impaire; si $\mathrm{Q}_{n^2}$ est pair, $\mathrm{Q}_{n^2-1}$ sera impair, $\mathrm{Q}_{n^2-2}$ sera pair et ainsi
de suite; ce sera le contraire si $\mathrm{Q}_{n^2}$ est impair.

Posons maintenant
\[
x^2=t,
\]
nous aurons
\[
\frac{d^p u}{dx^p}=\sum\frac{\underline{\vert p}}{\underline{\vert p-q}\,\underline{\vert 2q-p}}(2x)^{2q-p}\frac{d^q u}{dt^q}\qquad(q\le p;\ p\le 2q).
\]

\Folio{320}%
L’équation (2), qu’on peut écrire
\[
\sum \mathrm{Q}_p\frac{d^p u}{dx^p}=0\qquad (p\ge 0;\ p\le n^2),
\]
deviendra donc
\[
\sum\sum \mathrm{Q}_p(2x)^{2q-p}\frac{\underline{\vert p}}{\underline{\vert p-q}\,\underline{\vert 2q-p}}\frac{d^q u}{dt^q}=0,
\]
ou bien
\[
\sum \mathrm{R}_q\frac{d^q u}{dt^q}=0,
\]
les $\mathrm{R}_q$ sont des polynomes définis de la manière suivante :
\[
\mathrm{R}_q=\sum \mathrm{Q}_p(2x)^{2q-p}\frac{\underline{\vert p}}{\underline{\vert p-q}\,\underline{\vert 2q-p}}\qquad (p\ge q;\ p\le 2q;\ p\le n^2).
\]
Nous aurons en particulier
\[
\mathrm{R}_{n^2}=\mathrm{Q}_{n^2}(2x)^{n^2}.
\]

Soit $m$ le degré de $\mathrm{Q}_{n^2}$; celui de $\mathrm{Q}_p$ sera au plus égal à $(m+n^2-p)$. Le degré de
$\mathrm{R}_{n^2}$ (en $x$) sera égal à $(m+n^2)$. Le degré de $\mathrm{Q}_p(2x)_{2q-p}$\Sic{h320a} sera au plus égal à
$(m+n^2+2q-2p)$; mais l’on observe que $(q-p)$ est au plus égal à zéro, on verra que le degré de
$\mathrm{Q}_p(2x)^{2q-p}$ et par conséquent celui de $\mathrm{R}_q$ est au plus égal à $(m+n^2)$.

Donc le degré d’un quelconque des polynomes $\mathrm{R}_q$ est au plus égal au degré de $\mathrm{R}_{n^2}$.

Nous pouvons toujours supposer que $(m+n^2)$ est pair. Car si cela n’était pas, nous
multiplierions l’équation (2) par $x$, augmentant ainsi $m$ d’une unité. Alors $\mathrm{Q}_{n^2}$ sera
une fonction paire ou impaire selon que $m$ sera pair ou impair. De plus les polynomes $\mathrm{Q}_p$
devront être alternativement des fonctions paires ou impaires, d’où il suit que $\mathrm{Q}_p(2x)^{2q-p}$
et par conséquent $\mathrm{R}_q$ est toujours pair.

Si donc on remplace $x^2$ par $t$, $\mathrm{R}_q$ est un polynome entier en $t$.

L’équation (3) est alors une équation de même forme que (1), mais qui sera de rang $1$ et non
plus de rang $2$, pour employer l’expression du paragraphe 2.

Soit par exemple l’équation
\[
\tag{$1'$}
x\frac{d^2y}{dx^2}-(x^3+1)y=0.
\]
Soit $y_1$ ce qu’on obtient en changeant $x$ en $-x$ dans $y$; on aura
\[
x\frac{d^2y_1}{dx^2}-(x^3-1)y_1=0.
\]
Soit $u=yy_1$; nous désignerons par $y'$, $y_1'$, $u'$, $y''$, etc. les dérivées successives
\Folio{321}%
de $y$, $y_1$ et $u$. On obtiendra en tenant compte des équations différentielles
\[
\tag{$5'$}
\left\{\begin{aligned}u&=yy_1,\\
u'&=y'y_1+yy_1';\\
u''&=2x^2yy_1+2y'y_1',\\
u'''&=4xyy_1+\left(4x^2+\frac{2}{x}\right)yy_1'+\left(4x^2-\frac{2}{x}\right)y'y_1,\\
u^{\mathrm{IV}}&=\left(8x^4+4-\frac{4}{x^2}\right)yy_1+\left(12x-\frac{2}{x^2}\right)yy_1'\\
&\quad+\left(12+\frac{2}{x^2}\right)y'y_1+8x^2y'y_1'.\end{aligned}\right.
\]

En éliminant entre ces cinq équations (5') les quatre quantités $yy_1$, $y'y_1$, $yy_1'$,
$y'y_1'$, on arrive à l’équation
\[
\tag{$2'$}
x^2\frac{d^4u}{dx^4}+x\frac{d^3u}{dx^3}-4x^4\frac{d^2u}{dx^2}-16x^3\frac{du}{dx}-(8x^2-4)u=0.
\]
Il est aisé de vérifier que cette équation est de rang $2$.

On trouve ensuite
\[
\begin{aligned} \mathrm{R}_4&=\mathrm{Q}_4(2x)^4=16x^6,\\
\mathrm{R}_3&=\mathrm{Q}_4(2x)^2\cdot 12+\mathrm{Q}_3(2x)^3=56x^4,\\
\mathrm{R}_2&=\mathrm{Q}_4\cdot 12+\mathrm{Q}_3(2x)\cdot 6+\mathrm{Q}_2(2x)^2=-16x^6+24x^2,\\
\mathrm{R}_1&=\mathrm{Q}_2\cdot 2+\mathrm{Q}_1(2x)=-40x^4,\\
\mathrm{R}_0&=\mathrm{Q}_0=-8x^2+4;\end{aligned}
\]
d’où enfin l’équation
\[
\tag{$3'$}
4t^3\frac{d^4u}{dt^4}+14t^2\frac{d^3u}{dt^3}-(4t^3+6t)\Sic{h321a}\frac{d^2u}{dt^2}-10t^2\frac{du}{dt}-(2t-1)u=0
\]
qui, comme on le voit, est de rang $1$.

L’intégration de l’équation (1) est ainsi ramenée à celle de l’équattion\Sic{h321b} (3) qui est de rang $1$.
On formera donc la transformée de Laplace (4) de cette équation (3) et l’on obtiendra ainsi $u$
sous la forme d’une intégrale définie.

Comment, lorsque l’on connaîtra $u$, pourra-t-on obtenir $y$?

Appelons $y_1$ ce que devient $y$ quand on y change $x$ en $-x$. On trouvera $n^2+1$ équations
de la forme suivante :
\[
\tag{5}
\frac{d^\alpha u}{dx^\alpha}=\sum_{\beta\gamma}\mathrm{F}_{\alpha\beta\gamma}\frac{d^\beta y}{dx^\beta}\frac{d^\gamma y_1}{dx^\gamma}\qquad\begin{pmatrix}\alpha=0,\,1,\,2,\,\ldots,\,n^2\\
\beta=0,\,1,\,2,\,\ldots,\,n-1\\
\gamma=0,\,1,\,2,\,\ldots,\,n-1\end{pmatrix}.
\]
Dans ces équations, $\mathrm{F}_{\alpha\beta\gamma}$ désigne une série de fonctions rationnelles en $x$.

D’ailleurs naturellement $\dfrac{d^0u}{dx_0}$\Sic{h321c} représente $u$. Ces équations sont analogues aux
équations (5') écrites plus haut.

\Folio{322}%
Si l’on élimine par un déterminant, entre ces $(n^2+1)$ équations, les $n^2$ produits
\[
\tag{6}
\frac{d^\beta y}{dx^\beta}\frac{d^\gamma y}{dx^\gamma}\Sic{h322a},
\]
on obtiendra l’équation (2). Ne retenons plus maintenant que les $n^2$ premières équations (5),
celles où l’on a pour $\alpha$ successivement les valeurs
\[
\alpha=0,\ 1,\ 2,\ \ldots,\ n^2-1.
\]
On pourra alors résoudre les $n^2$ équations par rapport aux $n^2$ produits (6) (comme si ces
$n^2$ produits étaient des variables indépendantes) pourvu toutefois que le déterminant
correspondant ne soit pas nul, ce que nous supposerons. Nous nous réservons d’ailleurs de
revenir plus loin sur le cas particulier où ce déterminant est nul.

On tirera en particulier
\[
yy_1\quad \text{et}\quad y_1\frac{dy}{dx}
\]
sous la forme suivante :
\[
\begin{aligned}yy_1&=\Phi_0u+\Phi_1\frac{du}{dx}+\Phi_2\frac{d^2u}{dx^2}+\ldots+\Phi_{n^2-1}\frac{d^{n^2-1}u}{dx^{n^2-1}},\\[0.3em]
y_1\frac{dy}{dx}&=\Phi_0'u+\Phi_1'\frac{du}{dx}+\ldots\ldots\ldots+\Phi_{n^2-1}'\frac{d^{n^2-1}u}{dx^{n^2-1}},\end{aligned}
\]
ce qui donnera enfin
\[
\frac{dy}{y\,dx}=\frac{\displaystyle\sum\Phi_p'\frac{d^p u}{dx^p}}{\displaystyle\sum\Phi_p\frac{d^p u}{dx^p}}.
\]

Si $u$ est connu, cette équation donnera $y$ par une simple quadrature.

On peut d’ailleurs obtenir ce résultat d’une infinité de manières; en calculant
\[
y\frac{d^\alpha y_1}{dx^\alpha}\quad \text{et}\quad \frac{dy}{dx}\frac{d^\alpha y_1}{dx^\alpha}.
\]
Il n’arrivera pas que toutes ces quantités soient nulles à la fois.

Voyons maintenant ce qu’il faudrait faire si le déterminant était nul et si par conséquent on ne
pouvait pas résoudre les équations (5) par rapport aux $n^2$ produits (6).

Pour le voir, faisons $n=2$ et écrivons les équations (5) en reprenant la
\Folio{323}%
notation de Lagrange
\[
\tag{$5''$}
\left\{\begin{aligned}u&=yy_1,\\
u'&=y'y_1+yy_1',\\
u''&=\mathrm{A}yy_1+\mathrm{B}yy_1'+\mathrm{C}y'y_1+\mathrm{D}y'y_1',\\
u'''&=\mathrm{A}'yy_1+\mathrm{B}'yy_1'+\mathrm{C}'y'y_1+\mathrm{D}'y'y_1';\end{aligned}\right.
\]
$\mathrm{A}$, $\mathrm{B}$, $\mathrm{C}$, $\mathrm{D}$, $\mathrm{A}'$, $\mathrm{B}'$, $\mathrm{C}'$, $\mathrm{D}'$ seront des fonctions rationnelles de $x$ telles que
le déterminant
\[
\begin{vmatrix}1&0&0&0\\
0&1&1&0\\
\mathrm{A}&\mathrm{B}&\mathrm{C}&\mathrm{D}\\
\mathrm{A}'&\mathrm{B}'&\mathrm{C}'&\mathrm{D}'\end{vmatrix}
\]
soit nul. Nous supposerons toutefois que les mineurs du premier ordre ne soient pas tous nuls à
la fois. Nous pourrons alors écrire
\[
\begin{aligned} yy'\Sic{h323a}&=u,\\
yy_1'&=\alpha u+\beta u'+\gamma u''+\delta u'''+\varepsilon y'y_1',\\
y'y_1&=\alpha' u+\beta' u'+\gamma' u''+\delta' u'''+\varepsilon' y'y_1',\end{aligned}
\]
$\alpha$, $\beta$, $\gamma$, etc. étant rationnels en $x$. En faisant le produit des deux
dernières équations et en y remplaçant $yy_1$ par $u$, on obtient une équation du second degré
en $y'y_1'$. Il en résulte que $y'y_1'$ et par conséquent $yy_1$, $yy_1'$, $y'y_1$ et enfin
$\dfrac{y'}{y}$ sont des fonctions algébriques de $x$, $u$, $u'$, $u''$ et $u'''$.

Toutes les fois donc que le déterminant
\[
\sum\pm \mathrm{F}_{\alpha\beta\gamma}\qquad \begin{pmatrix}\alpha=0,\,1,\,2,\,\ldots,\,n^2-1\\
\beta=0,\,1,\,2,\,\ldots,\,n-1\\
\gamma=0,\,1,\,2,\,\ldots,\,n-1\end{pmatrix}
\]
sera nul, l’expression
\[
\frac{dy}{y\,dx}
\]
sera non plus une fonction rationnelle mais une fonction algébrique de $x$, de $u$ et de ses
dérivées. Donc quand on connaîtra $u$, on en déduira $y$ par une simple quadrature.

Il est facile maintenant d’étendre au cas général ce que nous venons de dire des équations de
rang $2$. Supposons que (1) soit une équation de rang $p$ et soit satisfaite par $n$ séries
normales d’ordre $p$. Soit
\[
y=f(x)
\]
\Folio{324}%
une intégrale quelconque de l’équation (1). Posons
\[
u=f(x)f(\alpha x)f(\alpha^2x)\ldots f(\alpha^{p-1}x),
\]
$\alpha$ étant une des racines $p$\textsuperscript{ièmes} primitives de l’unité.

Il arrivera alors que $u$ satisfera à une équation différentielle linéaire (2) de rang $p$ et
d’ordre $n^p$ dont les coefficients seront des polynomes en $x$. L’équation ne devra pas changer
si l’on change $x$ en $\alpha x$. Il en résulte que si l’on écrit cette équation sous la forme
\[
\tag{2}
\sum \mathrm{Q}_n\frac{d^h u}{dx^h}-\sum \mathrm{A}_{hk}x^k\frac{d^h u}{dx^h},
\]
on devra avoir
\[
k-h\equiv\text{une constante}\qquad(\bmod p).
\]

En multipliant l’équation par une puissance convenablement choisie de $x$, on aura alors
\[
k\equiv h\qquad(\bmod p).
\]

Faisons maintenant
\[
x^p=t.
\]
L’équation (2) deviendra par ce changement de variable
\[
\tag{3}
\sum \mathrm{R}_q\frac{d^q u}{dt^q}=0,
\]
les $\mathrm{R}_q$ étant des polynomes entiers en $t$. Cette équation (3) sera de rang $1$.

Supposons qu’on en tire $u$; comment obtiendra-t-on $y$? On obtiendra $n^p+1$ équations
\[
\tag{5}
\left\{\begin{gathered}\frac{d^\alpha u}{dx^\alpha}=\sum \mathrm{F}_{\alpha\beta\gamma\ldots\lambda}\frac{d^\beta y}{dx^\beta}\frac{d^\gamma y_1}{dx^\gamma}\ldots\frac{d^\lambda y_{n-1}}{dx^\lambda}\Sic{h324a}\\
(\alpha=0,\,1,\,2,\,\ldots,\,n^p;\ \beta,\,\gamma,\,\ldots,\,\lambda=0,\,1,\,2,\,\ldots,\,n-1).\end{gathered}\right.
\]
Dans ces équations, les $\mathrm{F}$ sont des fonctions rationnelles de $x$, et $y_q$ désigne la fonction
$f(\alpha^q x)$.

Des $n^p$ premières équations (5) on tirera les $n^p$ produits :
\[
\frac{d^\beta y}{dx^\beta},\quad\frac{d^\gamma y}{dx^\gamma},\quad\ldots,\quad\frac{d^\lambda y_{p-1}}{dx^\lambda}.
\]
Si l’on considère en effet ces $n^p$ produits comme des variables indépendantes, les $n^p$
premières équations (5) seront linéaires par rapport à ces $n^p$ variables. On pourra donc les
résoudre, pourvu que leur déterminant ne soit pas nul.

\Folio{325}%
On obtiendra ainsi
\[
\begin{aligned} yy_1y_2\ldots y_{p-1}&=\sum\Phi_q\frac{d^q u}{dx^q}\\[0.4em]
\frac{dy}{dx}y_1y_2\ldots y_{p-1}&=\sum\Phi_q'\frac{d^q u}{dx^q}\end{aligned}\qquad (q=0,\,1,\,2,\,\ldots,\,n^p-1),
\]
les $\Phi$ étant rationnelles en $x$. On en tirera
\[
\frac{dy}{y\,dx}=\frac{\displaystyle\sum\Phi_q'\frac{d^q u}{dx^q}}{\displaystyle\sum\Phi_q\frac{d^q u}{dx^q}},
\]
de sorte que la dérivée logarithmique de $y$ est une fonction rationnelle de $x$, de $u$ et de
ses dérivées.

Si le déterminant des équations (5) était nul, cette dérivée logarithmique ne serait plus
fonction rationnelle, mais serait fonction algébrique de $x$, de $u$ et de ses dérivées.

Dans tous les cas, si l’on suppose $u$ connu, $y$ s’obtiendra par une simple quadrature.

\Unit{irr6}
\begin{headc}
\textbf{VI. --- Généralisation des paragraphes III et IV.}
\end{headc}

Quelle est la condition pour que l’équation (1) envisagée dans le paragraphe précédent ait une intégrale normale, c’est-à-dire pour que l’une des séries normales qui y satisfont converge?

Supposons pour fixer les idées que cette équation
\[
\tag{1}
\mathrm{P}_n\frac{d^ny}{dx^n}+\mathrm{P}_{n-1}\frac{d^{n-1}y}{dx^{n-1}}+\cdots+\mathrm{P}_0y=0
\]
soit de rang 2 et soit
\[
e^{ax^2+bx}\varphi(x)
\]
une série normale qui y satisfasse; nous allons chercher la condition pour que cette série converge. Si elle converge, il en sera de même de
\[
e^{ax^2-bx}\varphi(x)\Sic{h325a}
\]
ou encore du produit
\[
\mathrm{S}=e^{2at}\varphi(\sqrt{t})\varphi(-\sqrt{t}),
\]
où l’on a posé
\[
t=x^2.
\]

Mais cette série normale $\mathrm{S}$, qui est du premier ordre, satisfera formellement
\Folio{326}%
à l’équation
\[
\tag{3}
\sum \mathrm{R}_q\frac{d^qu}{dt^q}=0,
\]
que l’on formera comme dans le paragraphe précédent, en appelant $y_1$ ce que devient $y$ quand on change $x$ en $-x$, et en faisant $u=yy_1$ et $t=x^2$.

Mais cette équation (3) est de rang 1; pour qu’elle admette une intégrale normale, il faut donc et il suffit que sa transformée de Laplace (4) admette une intégrale de la forme suivante :
\[
v=(z-a)^\alpha\mathrm{G}(z),
\]
$\mathrm{G}(z)$ étant une fonction entière de $z$.

Cette condition est donc aussi nécessaire pour que l’équation (1) ait une intégrale normale.

Je dis qu’elle est également suffisante. Supposons en effet qu’elle soit remplie; alors on pourra trouver une intégrale de l’équation (3) qui soit de la forme
\[
\tag{6}
u=e^{2at}t^\lambda\varphi(t)=e^{2ax^2}x^{2\lambda}\varphi(x^2),
\]
$\varphi$ désignant une fonction holomorphe en $\dfrac{1}{t}$ pour $t=\infty$.

Nous avons vu au paragraphe précédent qu’en supposant que le déterminant des équations (5) ne soit pas nul, on aura
\[
\begin{aligned}
yy_1&=\sum \Phi_q\frac{d^qu}{dx^q},\\
\frac{dy}{dx}y_1&=\sum \Phi'_q\frac{d^qu}{dx^q},
\end{aligned}
\]
les $\Phi$ et les $\Phi'$ étant rationnels en $x$. Si dans ces équations nous remplaçons $u$ par sa valeur (6), puis que nous les divisions l’une par l’autre, il vient
\[
\frac{dy}{y\,dx}=2ax+b+\frac{c}{x}+\frac{d}{x^2}+\frac{e}{x^3}+\cdots.
\]
Car on voit aisément que
\[
\frac{\displaystyle\sum \Phi'_q\frac{d^qu}{dx^q}}{\displaystyle\sum \Phi_q\frac{d^qu}{dx^q}}
\]
peut se développer en série suivant les puissances croissantes de $\dfrac{1}{x}$.

\Folio{327}%
On en déduit aisément
\[
y=e^{ax^2+bx}\psi(x)x^c,
\]
$\psi$ étant une série convergente ordonnée suivant les puissances croissantes de $\dfrac{1}{x}$. La condition énoncée plus haut comme nécessaire est donc aussi suffisante.

Elle l’est encore si le déterminant des équations (5) est nul. Il arrive alors que l’on a
\[
\frac{dy}{y\,dx}=\mathrm{F}\left(x,u,\frac{du}{dx},\ldots,\frac{d^{n^2-1}u}{dx^{n^2-1}}\right),
\]
$\mathrm{F}$ étant l’algorithme d’une fonction algébrique. De plus, la fonction $\mathrm{F}$ est homogène et de degré zéro par rapport à $u$, $\dfrac{du}{dx}$, $\ldots$, $\dfrac{d^{n^2-1}u}{dx^{n^2-1}}$.

Si donc on y remplace $u$ par son expression (6) l’exponentielle $e^{2ax^2}$ qui entre dans cette expression disparaîtra, ce qui montre qu’après cette substitution le point $x=\infty$ sera pour la fonction $\mathrm{F}$ (qui ne dépend plus maintenant que de $x$ puisqu’on a remplacé $u$ par une fonction connue de $x$) un point singulier algébrique.

On pourra donc développer $\mathrm{F}$ suivant les puissances décroissantes (entières ou fractionnaires) de $x$. Si l’on n’a que des puissances entières, il viendra
\[
\frac{dy}{y\,dx}=2ax+b+\frac{c}{x}+\cdots,
\]
et l’on retombera sur le cas précédent. Si au contraire on avait des puissances fractionnaires, on trouverait
\[
y=e^{\varphi\left(x^{\frac{1}{p}}\right)}x^c\psi\left(x^{\frac{1}{p}}\right),
\]
$\varphi$ étant l’algorithme d’un polynome entier et $\psi$ celui d’une fonction holomorphe.

L’équation (1) devrait donc être satisfaite par une série anormale, ce que nous n’avons pas supposé.

On doit donc en conclure que la condition énoncée est dans tous les cas nécessaire et suffisante pour qu’une équation de rang 2 ait une intégrale normale et l’on verrait de la même manière qu’il en est de même pour une équation de rang quelconque.

Supposons maintenant que la série normale que nous envisageons et qui satisfait à l’équation (1) ne soit pas convergente. Soit
\[
\mathrm{S}=e^{ax^2+bx}x^\lambda\varphi(x)
\]
cette série normale divergente; formons la série
\[
\mathrm{S}_1=e^{ax^2-bx}x^\lambda\varphi(-x).
\]
\Folio{328}%
et multiplions ces deux séries membre à membre, nous trouverons
\[
\mathrm{S}'=\mathrm{S}\mathrm{S}_1=e^{2at}t^\lambda\varphi(\sqrt{t})\varphi(-\sqrt{t})
\qquad (t=x^2)
\]
et $\mathrm{S}'$ sera une série normale du premier ordre en $t$ et qui satisfera formellement à l’équation (3) qui est de rang 1. Cette série $\mathrm{S}'$ représentera alors asymptotiquement une certaine intégrale $u$ de cette équation d’après ce que nous avons démontré au paragraphe III.

Si l’on pose ensuite
\[
\frac{dy}{y\,dx}=\frac{\displaystyle\sum \Phi'_q\frac{d^qu}{dx^q}}{\displaystyle\sum \Phi_q\frac{d^qu}{dx^q}}
\]
(les $\Phi$ et les $\Phi'$ ayant même signification que plus haut) $y$ sera une intégrale de l’équation (1).

Je dis que $y$ sera représenté asymptotiquement par la série $\mathrm{S}$.

En effet, on pourra former, d’après les règles ordinaires du calcul, les séries suivantes :
\[
\sum \Phi'_q\frac{d^q\mathrm{S}'}{dx^q}\qquad \text{et}\qquad
\sum \Phi_q\frac{d^q\mathrm{S}'}{dx^q},
\]
On obtiendra ainsi deux séries divergentes qui représenteront asymptotiquement
\[
\sum \Phi'_q\frac{d^qu}{dx^q}\qquad \text{et}\qquad
\sum \Phi_q\frac{d^qu}{dx^q}.
\]

Cela demande un mot d’explication; pour établir les égalités asymptotiques
\[
\tag{7}
\sum \Phi'_q\frac{d^q\mathrm{S}'}{dx^q}=\sum \Phi'_q\frac{d^qu}{dx^q};
\qquad
\sum \Phi_q\frac{d^q\mathrm{S}'}{dx^q}=\sum \Phi_q\frac{d^qu}{dx^q},
\]
il faut admettre que $\dfrac{d^qu}{dx^q}$ est représenté asymptotiquement par $\dfrac{d^q\mathrm{S}'}{dx^q}$, de la même manière que $u$ est représenté par $\mathrm{S}'$. Or les principes du paragraphe I ne permettent pas en général de différentier une égalité asymptotique comme une égalité ordinaire.

Mais ici cette difficulté ne peut nous arrêter. En effet $u$ satisfait à une équation linéaire d’ordre $n^2$ et de rang 1, qui est l’équation (3). Il en résulte immédiatement que $\dfrac{d^qu}{dt^q}$ doit satisfaire à une équation linéaire (8) qui sera comme l’équation (3) d’ordre $n^2$ et de rang 1. En raisonnant sur l’équation (8) comme sur l’équation (3), on verrait que cette équation est satisfaite
\Folio{329}%
formellement par une série normale et que cette série réprésente\Sic{h329a} asymptotiquement une des intégrales de l’équation. On vérifierait ensuite sans peine que cette intégrale est $\dfrac{d^qu}{dt^q}$ et que cette série est $\dfrac{d^q\mathrm{S}'}{dt^q}$. On a donc asymptotiquement
\[
\frac{d^qu}{dt^q}=\frac{d^q\mathrm{S}'}{dt^q}
\]
et par conséquent
\[
\frac{d^qu}{dx^q}=\frac{d^q\mathrm{S}'}{dx^q}.
\]
On a donc aussi asymptotiquement
\[
\begin{aligned}
yy_1
&=\sum \Phi'_q\Sic{h329b}\frac{d^q\mathrm{S}'}{dx^q}
=e^{2ax^2}\left(\alpha_0x^\lambda+\alpha_1x^{\lambda-1}+\alpha_2x^{\lambda-2}+\cdots\right),\\
\frac{dy}{dx}y_1
&=\sum \Phi'_q\frac{d^q\mathrm{S}'}{dx^q}
=e^{2ax^2}\left(\beta_0x^{\lambda+1}+\beta_1x^\lambda+\beta_2x^{\lambda-1}+\cdots\right)
\end{aligned}
\]
Il est d’ailleurs aisé de vérifier que
\[
\beta_0=a\alpha_0\Sic{h329c}.
\]
On aura donc asymptotiquement
\[
\begin{aligned}
\frac{e^{-2ax^2}}{\alpha_0x^\lambda}yy_1
&=1+\frac{\alpha_1}{\alpha_0}x^{-1}+\frac{\alpha_2}{\alpha_0}x^{-2}+\cdots=1+\Sigma_1,\\
\frac{e^{-2ax^2}}{\alpha_0x^\lambda}\frac{dy_1}{dx}\Sic{h329d}
&=ax+\frac{\beta_1}{\beta_0}+\frac{\beta_2}{\beta_0}x^{-1}\Sic{h329e}+\cdots=\Sigma_2.
\end{aligned}
\]

Si donc nous posons
\[
\begin{aligned}
\frac{e^{-2ax^2}}{\alpha_0x^\lambda}yy_1&=1+\omega_1,\\
\frac{e^{-2ax^2}}{\alpha_0x^\lambda}\frac{dy}{dx}y_1&=\omega_2,
\end{aligned}
\]
les fonctions $\omega_1$ et $\omega_2$ seront représentées asymptotiquement par les séries $\Sigma_1$ et $\Sigma_2$, et l’on aura
\[
\frac{dy}{y\,dx}=\frac{\omega_2}{1+\omega_1}.
\]
Mais
\[
\frac{1}{1+\omega_1}=1-\omega_1+\omega_1^2-\cdots
\]
est une fonction holomorphe de $\omega_1$ pour $\omega_1=0$. On peut donc, d’après les principes du paragraphe I, y substituer son expression asymptotique $\Sigma_1$ d’après les règles ordinaires du calcul; on obtiendra une série divergente $\Sigma_3$ qui représentera asymptotiquement $\dfrac{1}{1+\omega_1}$.

\Folio{330}%
Mais d’après les principes du même paragraphe, nous avons le droit de multiplier les deux égalités asymptotiques
\[
\begin{aligned}
\omega_2&=\Sigma_2,\\
\frac{1}{1+\omega_1}&=\Sigma_3,
\end{aligned}
\]
d’après les règles ordinaires du calcul, ce qui nous donne asymptotiquement
\[
\frac{dy}{y}=dx\,\Sigma_3\Sigma_2.
\]

Si je rappelle en outre que les principes du paragraphe I nous permettent d’intégrer les égalités asymptotiques comme les égalités ordinaires, j’écrirai
\[
\log y=\int dx\,\Sigma_3\Sigma_2,
\]
ce qui montre que $\log y$ peut être représenté asymptotiquement par une certaine sêrie\Sic{h330a} que l’on peut former aisément et que nous écrirons
\[
ax^2+bx+\lambda\log x+\frac{\gamma_1}{x}+\frac{\gamma_2}{x^2}+\cdots
=ax^2+bx+\lambda\log x+\Sigma_1\Sic{h330b}.
\]

Posons alors
\[
y=e^{ax^2+bx}x^\lambda e^\eta,
\]
$\eta$ sera représenté asymptotiquement par $\Sigma_4$. Mais $e^\eta$ est une fonction holomorphe de $\eta$ pour $\eta=0$; j’y puis donc substituer à la place de $\eta$ son expression asymptotique $\Sigma_4$, ce qui donne asymptotiquement
\[
y=e^{ax^2+bx}x^\lambda e^{\Sigma_4}.
\]
Il en résulte que $y$ est représenté asymptotiquement par une série de forme normale qui ne peut être différente de $\mathrm{S}$.

L’égalité asymptotique
\[
y=\mathrm{S}
\]
est donc démontrée.

Mais il convient d’observer que toutes les intégrales de l’équation linéaire (2) ne peuvent pas être regardées comme le produit d’une intégrale $y$ de l’équation (1) par ce que devient cette même intégrale lorsqu’on change $x$ en $-x$, ni même comme le produit d’une intégrale $y$ de l’équation (1) par une intégrale $y_1$ de l’équation $(1')$ obtenue en changeant $x$ en $-x$ dans l’équation (1). Cette propriété n’appartient qu’à certaines intégrales particulières de l’équation (2).

\Folio{331}%
Il résulte de là que si l’on tire $y$ de l’égalité
\[
\tag{8}
\frac{dy}{y\,dx}=\frac{\displaystyle\sum \Phi'_q\frac{d^qu}{dx^q}}{\displaystyle\sum \Phi_q\frac{d^qu}{dx^q}}
\]
la valeur de $y$ ainsi obtenue ne sera une intégrale de l’équation (1) que si l’on a choisi pour $u$ certaines intégrales particulières de l’équation (2). Parmi ces intégrales particulières, on peut toutefois en trouver $n^2$ qui sont linéairement indépendantes.

Il est aisé de voir que parmi les intégrales de l’équation (2) il y en a une (que j’appellerai $u_1$) qui est représentée asymptotiquement par une série normale $\mathrm{S}_1$ (en supposant par exemple, pour fixer les idées, que $x$ croisse indéfiniment par valeurs réelles positives) et qui est telle que l’on en puisse trouver $(n^2-1)$ autres dont le rapport à $u_1$ tende vers zéro quand $x$ croît indéfiniment.

En appelant $u_2$, $u_3$, $\ldots$, $u_{n^2}$ ces $(n^2-1)$ intégrales, on aura
\[
\lim\frac{u_2}{u_1}=0,\qquad
\lim\frac{u_3}{u_1}=0,\qquad
\ldots,\qquad
\lim\frac{u_{n^2}}{u_1}=0.
\]
L’intégrale générale de l’équation (2) sera alors de la forme
\[
\mathrm{A}_1u_1+\mathrm{A}_2u_2+\cdots+\mathrm{A}_{n^2}u_{n^2},
\]
et elle sera représentée asymptotiquement par la série $\mathrm{A}_1\mathrm{S}_1$ pourvu que $\mathrm{A}_1$ ne soit pas nul. Ainsi l’intégrale la plus générale de l’équation (2) sera représentée asymptotiquement par une série normale.

Considérons maintenant, non plus l’intégrale la plus générale de l’équation (2), mais la plus générale parmi celles qui, substituées à $u$ dans l’équation (8), donnent pour $y$ une intégrale de l’équation (1). Si l’on veut qu’il en soit ainsi, on ne peut pas choisir les constantes d’intégration $\mathrm{A}_1$, $\mathrm{A}_2$, $\ldots$, $\mathrm{A}_{n^2}$ d’une façon arbitraire; il faut qu’il y ait entre elles certaines relations quadratiques (9). Mais quand même on suppose que ces équations quadratiques (9) sont satisfaites, $\mathrm{A}_1$ ne sera pas nul en général. Donc l’intégrale de l’équation (2) la plus générale parmi celles qui satisfont aux relations (9) est encore représentée asymptotiquement par une série normale.

Il suit de là et des raisonnements développés plus haut que l’intégrale \emph{la plus générale} de l’équation (1) sera représentée asymptotiquement par une série normale.

\Folio{332}%
C’est dans ce sens que les résultats du paragraphe III peuvent être regardés comme généralisés.

Le raisonnement qui précède s’applique comme si le déterminant des équations (5) étant nul, l’expression $\dfrac{dy}{y\,dx}$ n’est plus une fonction rationnelle mais algébrique de $x$, de $u$ et de ses dérivées. Ce raisonnement est fondé en effet sur ce principe, démontré au paragraphe I, que toutes les opérations du calcul sont applicables aux égalités asymptotiques, si l’on excepte la différentiation. Il n’est pas permis en général de différentier une égalité asymptotique. Mais d’après ce que nous avons vu plus haut, dans le cas particulier où $u$ est une intégrale d’une équation linéaire, il est permis de différentier l’égalité asymptotique
\[
u=\mathrm{S}'.
\]

Il ne se présente donc aucune difficulté.

Il n’y aurait rien à changer aux développements qui précèdent, si l’équation (1) au lieu d’être de rang 2 était de rang quelconque.

Les résultats des paragraphes III et IV peuvent donc s’étendre au cas le plus général, avec les restrictions énoncées plus haut.

Je puis donc énoncer le résultat suivant qui sera la conclusion de ce Mémoire :

L’intégrale la plus générale d’une équation de rang quelconque est représentée asymptotiquement par une des séries normales qui satisfont formellement à cette même équation.

Il peut y avoir exception si l’équation admet des séries anormales.

\begin{quote}
\small Paris, le 7 février 1886.
\end{quote}

\ornament

\par\Needspace{13\baselineskip}
\clearpage
\Unit{thome}
\Folio{333}%
\noindent\rule{\linewidth}{0.4pt}\par
\begin{headc}
{\large REMARQUES}\\[0.45em]
{\small SUR}\\[0.45em]
{\Large LES INTÉGRALES IRRÉGULIÈRES}\\[0.45em]
{\small DES}\\[0.45em]
{\large ÉQUATIONS LINÉAIRES}\\[0.45em]
{\small (RÉPONSE A M. THOMÉ)}
\end{headc}
\shortline
\begin{headu}
\emph{Acta mathematica}, t.~10, p.~310--312 (1887).
\end{headu}
\shortline

J’ai publié deux Mémoires sur les intégrales irrégulières des équations linéaires, le premier \emph{Sur les équations linéaires aux différentielles ordinaires et aux différences finies} dans l’\emph{American Journal of mathematics} (t.~7, 1885, p.~203--258), le second \emph{Sur les intégrales irrégulières des équations linéaires} dans les \emph{Acta mathematica} (t.~8, 1886, p.~295--344). Ces deux Mémoires ont inspiré à M. Thomé une \emph{Bemerkung zur Theorie der linearen Differentialgleichungen} qu’il a fait imprimer dans le \emph{Journal de Crelle} (t.~101, 1887) et que je ne puis laisser sans réponse.

Soit une équation linéaire de la forme suivante :
\[
\tag{1}
\mathrm{P}_n\frac{d^ny}{dx^n}+\mathrm{P}_{n-1}\frac{d^{n-1}y}{dx^{n-1}}+\cdots+\mathrm{P}_1\frac{dy}{dx}+\mathrm{P}_0y=0,
\]
où les $\mathrm{P}$ sont des polynomes entiers en $x$ d’un même degré $m$.

On démontre que, pour $x$ très grand, cette équation admet $n$ intégrales de la forme suivante :
\[
x^{\rho_i}\psi_i\qquad (i=1,2,\ldots,n),
\]
les $\psi$ étant des séries convergentes doublement infinies procédant suivant les puissances positives et négatives de $x$. Mais on n’a aucun moyen de déterminer les exposants $\rho$ et les coefficients des séries $\psi$.

\Folio{334}%
D’autre part, on trouve $n$ séries que j’appellerai \emph{séries normales} et qui satisfont \emph{formellement} à l’équation (1). Ces séries, qui sont généralement divergentes, sont de la forme
\[
e^{a_ix}x^{r_i}\varphi_i\qquad (i=1,2,\ldots,n),
\]
les $\varphi$ étant des séries ordonnées suivant les puissances négatives de $x$. J’ai démontré à ce sujet deux théorèmes :

1\textsuperscript{o}\enspace Pour qu’une série normale soit convergente, il faut et il suffit que la transformée de Laplace de l’équation (1) admette une intégrale holomorphe dans tout le plan;

2\textsuperscript{o}\enspace Alors même qu’une série normale diverge, elle représente \emph{asymptotiquement} une des intégrales de l’équation (1), quand $x$ croît indéfiniment avec un argument déterminé.

M. Thomé attaque ces deux théorèmes, mais à deux points de vue différents. Quant au premier, il n’en conteste pas l’exactitude, mais il le déclare dénué d’intérêt. C’est là un point sur lequel il est malaisé de discuter.

D’après M. Thomé, il est aussi difficile de distinguer si l’équation transformée a une intégrale holomorphe, que de reconnaître si la série normale converge. J’en conviens volontiers, mais j’estime qu’il n’est pas inutile, quand on est en présence de deux problèmes également insolubles, de montrer qu’ils se ramènent l’un à l’autre.

On croirait que M. Thomé attendait de moi l’énoncé sous forme explicite des conditions de convergence des séries normales. Il ne dépendait pas de moi de le lui donner; ces conditions s’expriment évidemment par des relations entre les $(n+1)(m+1)$ coefficients des polynomes $\mathrm{P}$; mais ces relations ne sont pas algébriques. Tout ce que l’on peut faire, c’est étudier les transcendantes qui y entrent. En établissant que la convergence se rattache à une propriété du groupe de l’équation transformée, je montrais en même temps que ces transcendantes sont intimement liées à d’autres fonctions que j’ai étudiées dans mon Mémoire \emph{Sur les groupes des équations linéaires} (\emph{Acta mathematica}, t.~4, 1884, p.~201--311)\footnote{\emph{Œuvres} de H. Poincaré, t.~II, p.~300.}. Les résultats que j’ai donnés au sujet de ces deux classes de transcendantes sont, il est vrai, fort incomplets; mais il est probable que l’on n’en trouvera pas d’autres d’ici à quelque temps; c’est ce qui
\Folio{335}%
m’a déterminé à les publier, tout en partageant les regrets de M. Thomé au sujet des lacunes qui y subsistent encore.

Quant au second théorème, M. Thomé le regarde comme faux, et cela parce qu’il l’interprète de la façon suivante :

Ce serait toujours la même intégrale qui serait représentée asymptotiquement par la même série normale, quel que soit l’argument avec lequel $x$ croît indéfiniment; d’où il résulterait que les exposants $r_i$ devraient être égaux aux exposants $\rho_i$.

Je n’ai jamais dit une pareille bêtise et M. Thomé me la prête gratuitement. Le paragraphe V du Mémoire de l’\emph{American Journal} est tout entier destiné à démontrer le contraire et j’ai encore répété le contraire à plusieurs reprises dans le Mémoire des \emph{Acta mathematica}, et en particulier dans les deux dernières lignes de la page 309 et les huit premières lignes de la page 310.

En ce qui concerne ces dix lignes, je reconnais que j’aurais mieux fait de les souligner; mais, quant au paragraphe V, je ne pouvais imaginer qu’un paragraphe tout entier échappât au lecteur le plus inattentif.

Je prévois la réponse de M. Thomé : mais, dira-t-il, si vous ne pouvez nous donner explicitement la valeur des exposants $\rho$, votre travail est dénué d’intérêt. J’en suis fâché, mais cette détermination explicite est impossible; on est obligé de se contenter de procédés d’approximation indéfinie et c’est ce que j’ai fait en définitive, dans le paragraphe V, en ramenant le problème à la détermination du groupe d’une équation linéaire, question que j’avais traitée, quoique d’une façon incomplète, dans le Mémoire cité des \emph{Acta mathematica} (t.~4).

\begin{quote}
\small Paris, le 24 juillet 1887.
\end{quote}

\ornament

\par\Needspace{17\baselineskip}
\clearpage
\Unit{extract}
\Folio{336}%
\begin{headc}
{\large EXTRAIT}\\[0.65em]
{\small D’UN}\\[0.85em]
{\Large MÉMOIRE INÉDIT DE HENRI POINCARÉ}\footnotemark
\end{headc}

\shortline
\begin{headu}
\emph{Acta mathematica}, t.~39, p.~58--93 (1923).
\end{headu}
\shortline

\footnotetext{Ce Mémoire a été publié pour la première fois par M. Mittag-Leffler dans le Tome 39 des \emph{Acta mathematica}. On sait que le Tome 38 du même Recueil a été consacré, par l’éminent mathématicien suédois, à un exposé d’ensemble de l’Œuvre magistrale de H. Poincaré --- sous ses multiples aspects --- exposé dont nous avons déjà utilisé, dans ce Volume, l’« Analyse des travaux scientifiques de H. Poincaré faite par lui-même ». Le Tome 39 groupe Karl Weierstrass, Henri Poincaré et Sonja Kowalewsky dans un même sentiment de gratitude et comprend, avec une Conférence sur la vie de Weierstrass, une correspondance étendue de ces divers savants et le Mémoire inédit en question. Nous saisissons cette occasion de remercier publiquement M. Mittag-Leffler pour l’important service qu’il a ainsi rendu à la Science.

M. N.-E. Nörlund, qui présente le Mémoire inédit de H. Poincaré, l’accompagne de remarques auxquelles nous empruntons l’essentiel des lignes qui suivent :

[\,\ldots\,]\Slp{h336a}

Nous avons ici la première ébauche des recherches de H. Poincaré sur l’intégration des équations différentielles linéaires à coefficients rationnels par l’emploi des transcendantes \emph{uniformes} obtenues en regardant la variable indépendante comme fonction du quotient de deux solutions d’une équation du second ordre. Le Tome II de ces \emph{Œuvres}, tout entier, peut être regardé comme un développement, exceptionnel par son étendue et sa profondeur, des remarques faites dans ce premier travail.\hfill (J. D.)}

Dans la dernière livraison du Journal de Borchardt\footnote{T.~89, 1880, p.~151--169.}, M. Fuchs a publié un Mémoire dont le résumé se trouve dans une lettre à M. Hermite insérée
\Folio{337}%
aux \emph{Comptes rendus}\footnote{T.~90, 1880, p.~678--680.}. Ce Mémoire se rapporte aux équations du second ordre. Je supposerai que l’équation différentielle considérée est ramenée à la forme canonique
\[
\frac{d^2y}{dx^2}=\mathrm{Q}y.
\]

M. Fuchs démontre que, \emph{à certaines conditions}, si $f(x)$ et $\varphi(x)$ sont deux intégrales [linéairement distinctes] de l’équation proposée :

1\textsuperscript{o} Si l’on pose
\[
\frac{f(x)}{\varphi(x)}=z,
\]
$x$ est fonction méromorphe de $z$;

2\textsuperscript{o} Si l’on pose
\[
\begin{aligned}
\int_0^x f(x)\,dx+\int_0^{x_1} f(x_1)\,dx_1&=u_1,\\
\int_0^x \varphi(x)\,dx+\int_0^{x_1} \varphi(x_1)\,dx_1&=u_2,
\end{aligned}
\]
toute fonction rationnelle symétrique de $x$ et de $x_1$ est fonction méromorphe de $u_1$ et de $u_2$.

Ce dernier résultat lui permet de définir des fonctions analogues aux fonctions abéliennes; mais je ne m’occuperai ici que du premier qui permet de définir des fonctions analogues aux fonctions doublement périodiques.

Pour que ce premier résultat soit vrai, \emph{les conditions de M. Fuchs ne sont pas nécessaires et suffisantes}.

Il faut, pour que $x$ soit fonction méromorphe, que pour tous les points singuliers, y compris le point $\infty$, la différence des racines de l’équation déterminante soit une partie aliquote de l’unité.

En effet, soit une valeur quelconque de $z$,
\[
z=a,
\]
ne correspondant pas à un point singulier de l’équation proposée. On a
\[
f(x)-z\varphi(x)=0,
\]
d’où l’on tire $x$ ordonné suivant les puissances de $z-a$, à moins que les deux expressions
\[
\begin{gathered}
f(x)-a\varphi(x),\\
f'(x)-a\varphi'(x)
\end{gathered}
\]
\Folio{338}%
ne s’annulent à la fois. Mais comme nous avons supposé que la valeur $z=a$ correspondait à une valeur de $x$ qui n’est pas un point singulier de l’équation proposée, ces deux expressions ne pourraient s’annuler pour cette valeur de $x$, qu’à la condition que
\[
f(x)-a\varphi(x)
\]
fût identiquement nul, c’est-à-dire que $f(x)$ et $\varphi(x)$ ne fussent pas linéairement indépendants, ce qui a été exclu.

Supposons maintenant que $a$ corresponde à un point singulier $x=b$ situé à distance finie : on a alors $f_1(x)$ et $f_2(x)$ étant des fonctions de $x$, holomorphes et $\gtrless0$ pour $x=b$; $\alpha$, $\beta$, $\gamma$, $\delta$ étant des constantes; $\rho_1$ et $\rho_2$ étant les racines de l’équation déterminante,
\[
\begin{aligned}
&\alpha(x-b)^{\rho_1}f_1(x)+\beta(x-b)^{\rho_2}f_2(x)\\
&\qquad+z\bigl[\gamma(x-b)^{\rho_1}f_1(x)+\delta(x-b)^{\rho_2}f_2(x)\bigr]=0,
\end{aligned}
\]
ou si : partie réelle de $\rho_1$ $>$ partie réelle de $\rho_2$
\[
(x-b)^{\rho_1-\rho_2}f_1(x)(\alpha+\gamma z)+f_2(x)(\beta+\delta z)=0.
\]

Pour $z=a$, on doit avoir $x=b$, c’est-à-dire que
\[
\beta+\delta a=0.
\]

D’ailleurs on a
\[
\alpha+\gamma a\gtrless0,
\]
sans quoi l’on aurait
\[
\frac{\alpha}{\beta}=\frac{\gamma}{\delta},
\]
ce que nous n’avons pas supposé; on a donc
\[
(x-b)^{\rho_1-\rho_2}
=-\frac{f_2(x)}{f_1(x)}\frac{\delta(z-a)}{\alpha+\gamma a+\gamma(z-a)},
\]
ou
\[
(\rho_1-\rho_2)\mathrm{L}(x-b)=\mathrm{L}(z-a)+
\mathrm{L}\frac{-\delta f_2(x)}{f_1(x)[\alpha+\gamma a+\gamma(z-a)]},
\]
ou
\[
\frac{\mathrm{L}(z-a)}{\mathrm{L}(x-b)}
=\rho_1-\rho_2-
\frac{\displaystyle\mathrm{L}\frac{-\delta f_2(x)}{f_1(x)[\alpha+\gamma a+\gamma(z-a)]}}
{\mathrm{L}(x-b)},
\]
ou, pour $z=a$, $x=b$,
\[
\lim\frac{\mathrm{L}(z-a)}{\mathrm{L}(x-b)}=\rho_1-\rho_2;
\]
or si $x$ est fonction holomorphe de $z$ pour $z=a$, on a
\[
x-b=\mathrm{A}_n(z-a)^n+\mathrm{A}_{n+1}(z-a)^{n+1}+\ldots,
\]
\Folio{339}%
ou
\[
\lim\frac{\mathrm{L}(z-a)}{\mathrm{L}(x-b)}=\frac1n,
\]
et par suite
\[
\rho_1-\rho_2=\frac1n.
\]

Donc \emph{il faut que la différence des racines de l’équation déterminante soit une partie aliquote de l’unité}.

Réciproquement, si
\[
\rho_1-\rho_2=\frac1n,
\]
il vient
\[
\mathrm{F}(x,z)=(x-b)f_1^n(x)(\alpha+\gamma z)^n
+(-1)^{n-1}f_2^n(x)(\beta+\delta z)^n=0,
\]
et l’on en tirera $x$ en fonction holomorphe de $z$; car pour $z=a$,
\[
\frac{d\mathrm{F}}{dx}=f_1^n(x)(\alpha+\gamma a)^n
\]
n’est pas nulle.

Même raisonnement si, pour $z=a$, $x=\infty$.

\emph{Conséquence} : Pour que $x$ soit fonction méromorphe de $z$, --- toutes les fois que $z$ prendra une valeur correspondant soit à une valeur finie de $x$ qui ne soit pas un point singulier, soit à une valeur finie de $x$ qui soit un point singulier, soit à une valeur infinie de $x$ ---, il faut et il suffit que, pour tous les points singuliers, y compris le point $\infty$, $(\rho_1-\rho_2)$ soit une partie aliquote de l’unité.

Ces conditions sont donc nécessaires pour que $x$ soit fonction méromorphe de $z$ dans toute l’étendue du plan.

\emph{Sont-elles suffisantes ?} Elles le seraient si l’on pouvait faire voir que l’on peut obtenir toutes les valeurs de $z$ en faisant décrire à $x$ un nombre \emph{fini} de fois des contours \emph{finis} sur la sphère. C’est ce que M. Fuchs semble avoir admis sans démonstration.

Si cela était, si $x$ décrivant dans le plan un contour quelconque en ne franchissant chacune des coupures (qu’on y peut pratiquer entre les points singuliers) qu’un nombre fini de fois, $z$ prenait toutes les valeurs possibles, alors la fonction $x$ de $z$ serait non seulement méromorphe dans toute l’étendue du plan, mais \emph{dans toute l’étendue de la sphère}, et par conséquent \emph{rationnelle}.

Il s’ensuivrait que l’équation (1) admettrait une intégrale algébrique, ce qui arrive quelquefois mais ce qui n’arrive pas toujours, M. Fuchs lui-même l’a démontré.

\Folio{340}%
Donc en décrivant un certain contour donné (enveloppant plus d’un point singulier) un nombre infini de fois, on arrivera pour $z$ à une certaine valeur singulière qu’on ne pourrait obtenir en décrivant des contours finis un nombre fini de fois.

S’il n’y a sur la sphère qu’une ou deux de ces valeurs singulières de $z$, il n’y a pas de difficulté.

Soient, en effet, $\alpha$ et $\beta$ ces deux valeurs singulières; on posera
\[
z=\frac{\beta e^{it}+\alpha}{e^{it}+1}.
\]

Alors $z$ ne pourra être égal à $\alpha$ ou à $\beta$ pour aucune valeur finie de $t$; donc pour toutes les valeurs finies de $t$, $x$ est fonction méromorphe de $z$ et par conséquent de $t$. Donc $x$ est fonction monodrome de $t$ dans toute l’étendue du plan et par conséquent dans toute l’étendue de la sphère. On est donc, par un changement de variables, ramené au cas où $x$ est méromorphe dans toute l’étendue du plan; seulement, c’est de $t$ et non de $z$ que $x$ est fonction méromorphe; pour qu’il le fût également de $z$, il faudrait que $x$, considéré comme fonction de $t$, admît la période $2\pi$, ce qu’on ne peut prévoir \emph{a priori}.

S’il y a sur la sphère plus de deux valeurs singulières, un pareil artifice n’est plus applicable. Quel que soit le changement de variable qu’on effectue, il restera toujours au moins un point singulier à distance finie et, pour que $x$ soit fonction monodrome dans toute l’étendue du plan, il faudra que $x$ soit fonction monodrome dans le voisinage de ce point singulier. Or \emph{la démonstration de M. Fuchs ne s’applique pas à de pareils points}.

Cette objection ne se présente pas pour les démonstrations analogues qu’on rencontre dans la théorie des fonctions elliptiques ou abéliennes. Soit en effet, par exemple,
\[
\int_0^x\frac{dx}{\sqrt{(1-x^2)(1-k^2x^2)}}=z.
\]

On démontre aisément que $x$ est méromorphe en $z$ pour toutes les valeurs de $z$ que l’on peut obtenir en faisant décrire à $x$ un nombre fini de fois un contour fini sur la sphère. On peut en conclure que $x$ est monodrome dans toute l’étendue du plan, et par conséquent dans toute l’étendue de la sphère; car, quand on fait décrire à $x$ un contour quelconque un nombre infini de fois, $z$ tend vers l’infini.

Rien de pareil n’a lieu dans la théorie des équations différentielles linéaires.

\Folio{341}%
Je crois avoir montré que la démonstration de M. Fuchs est insuffisante. Considérons cependant encore la question à un autre point de vue.

L’équation différentielle peut toujours se mettre sous la forme
\[
\tag{1}
\frac{d^2y}{dx^2}=\mathrm{Q}y,
\]
$\mathrm{Q}$ étant fonction de $x$.

En posant $\dfrac{dy}{dx}=t$, on trouve\footnote{[A condition de poser $z=\dfrac{y_1}{y}$, puisque l’on peut prendre $y\dfrac{dy_1}{dx}-y_1\dfrac{dy}{dx}=1$.]} entre les fonctions $x$, $y$, $z$, $t$ les équations différentielles suivantes :
\[
\frac{dx}{dz}=y^2,\qquad
\frac{dy}{dz}=ty^2,\qquad
\frac{dt}{dz}=\mathrm{Q}y^3.
\]

Pour que $x$ soit fonction méromorphe de $z$, il faut et il suffit que, \emph{toutes les fois que $z$ est fini, toutes} les relations entre $x$ et $z$ tirées de ces équations différentielles soient de la forme
\[
x=\text{fonction monodrome de }z,
\]
ou
\[
z=\mathrm{const.}
\]

Or $x$, $y$, $t$ sont méromorphes en $z$, sauf :

\hspace*{2em}1\textsuperscript{o}\quad Quand\quad $\mathrm{Q}=\infty$;

\hspace*{2em}2\textsuperscript{o}\quad Quand\quad $x=\infty$;

\hspace*{2em}3\textsuperscript{o}\quad Quand\quad $y=\infty$;

\hspace*{2em}4\textsuperscript{o}\quad Quand\quad $t=\infty$.

\emph{M. Fuchs n’a examiné que les deux premières exceptions; il reste à examiner les deux autres.} Soit donc $y=\infty$. Comment $y$ peut-il devenir infini ? Supposons que $x$ décrive une infinité de fois un certain contour $\mathrm{C}$; que, quand $x$ décrit une fois ce contour, il y ait deux intégrales $f$ et $\varphi$ de l’équation (1) qui se changent respectivement en $\alpha f$ et en $\beta\varphi$, et soit
\[
y=\lambda f+\mu\varphi.
\]

Quand $x$ décrira $m$ fois le contour $\mathrm{C}$, $y$ se changera en
\[
\lambda\alpha^m f+\mu\beta^m\varphi;
\]
mais d’après la forme particulière de l’équation (1), on peut supposer
\[
\alpha\beta=1.
\]

\Folio{342}%
Donc, à moins que l’on n’ait $\operatorname{mod}\alpha=1$, on a
\[
\text{limite de }y\ (\text{pour }m=\infty)=\infty.
\]

Soit donc $y=\infty$. Posons alors $y=\dfrac1\eta$, les équations différentielles deviennent
\[
\frac{dx}{\eta}=\frac{d\eta}{-\eta^3t}
=\frac{dt}{\mathrm{Q}}=\frac{dz}{\eta^3},
\]
dont les intégrales, si $\mathrm{Q}\gtrless0$, $t\gtrless\infty$, se réduisent à
\[
\eta=0,\qquad x=\mathrm{const.},\qquad z=\mathrm{const.}
\]

La relation entre $x$ et $z$ se réduisant ici à $z=\mathrm{const.}$, il n’y a pas de difficultés.

Supposons donc $\mathrm{Q}=0$, et posons
\[
\eta=\eta_1 z^{\frac12},\qquad t=t_1 z^{-\frac12},
\]
il vient
\[
\frac{dz}{\eta_1^3 z}=\frac{dx}{\eta_1}
=\frac{d\eta_1}{-\eta_1^3t_1-\frac12\eta_1^4}
=\frac{dt_1}{\mathrm{Q}+\frac12 t_1\eta_1^3}.
\]

Il reste à démontrer que $x$ reste holomorphe en $z$; quand on a
\[
\eta_1=\mathrm{Q}=0,\qquad t_1\gtrless\infty,
\]
et c’est ce que M. Fuchs n’a pas fait.

Il faudrait ensuite examiner les cas suivants :
\[
\begin{gathered}
t=\infty,\\
y=\mathrm{Q}=\infty,\qquad y=t=\mathrm{Q}=\infty,\qquad y=x=\infty,\\
y=t=x=\infty.
\end{gathered}
\]

Ces considérations montrent, je pense, l’insuffisance de la démonstration de M. Fuchs et la nécessité d’une étude plus approfondie de la question.

Envisageons d’abord un exemple cité par M. Fuchs, à savoir l’équation (1) (\emph{Journal de Borchardt}, 2\textsuperscript{e} Heft, 89\textsuperscript{e} Band, p.~168) :
\[
\tag{1}
\frac{d^2y}{dx^2}=\left[-\frac{2}{9(x-a_1)^2}
+\frac{5}{18(x-a_1)(x-a_2)}-\frac{35}{144(x-a_2)^2}\right]y.
\]

Cette équation admet trois points singuliers :
\[
a_1,\quad a_2\quad\text{et}\quad\infty.
\]

La différence des racines de l’équation fondamentale déterminante est :
\[
\begin{array}{ll}
\text{pour }a_1,&\frac13;\\[0.35em]
\text{pour }a_2,&\frac16;\\[0.35em]
\text{pour }\infty,&\frac12.
\end{array}
\]

\Folio{343}%
Traçons sur la sphère représentative des $x$ deux coupures, allant l’une de $a_2$ à $a_1$, l’autre de $a_2$ à l’infini.

Soit $z=\dfrac{f(x)}{\varphi(x)}$, $f(x)$ et $\varphi(x)$ étant deux intégrales de l’équation (1), que l’on aura toujours pu choisir de telle sorte que $z$ se change en $-z$ quand $x$ tourne autour de l’infini, c’est-à-dire quand il décrit un contour fermé en franchissant la seconde coupure.

Quand $x$ franchira la première coupure de façon à tourner autour de $a_1$, $z$ se changera en $z'$, $z'$ étant lié à $z$ par une équation de la forme
\[
\frac{z'-\alpha}{z'-\beta}=e^{\frac{2i\pi}{3}}\frac{z-\alpha}{z-\beta}.
\]

Donc quand $x$ tournera autour de $a_2$ de façon à franchir successivement les deux coupures, $z$ se changera en $z''$, où
\[
\tag{2}
\frac{z''-\alpha}{z''-\beta}=e^{\frac{2i\pi}{3}}\frac{z+\alpha}{z+\beta}.
\]

Or les racines de l’équation déterminante relative à $a_2$ ayant pour différence $\frac16$, $z$ doit être lié à $z''$ par une équation de la forme
\[
\tag{3}
\frac{z''-\gamma}{z''-\delta}=e^{\frac{i\pi}{3}}\frac{z-\gamma}{z-\delta}.
\]

En identifiant les équations (2) et (3) on trouve, par des calculs algébriques faciles, que $\alpha\beta$ est nul, d’où
\[
\alpha\quad\text{ou}\quad\beta=0;
\]
soit par exemple
\[
\alpha=0,\qquad\text{et ensuite}\qquad\delta=0.
\]

Posons alors
\[
z=\frac1t,
\]
$x$ sera une fonction de $t$ qui ne changera pas quand on changera
\[
\begin{gathered}
t\quad\text{en}\quad -t,\\
t\quad\text{en}\quad\beta'+e^{\frac{2i\pi}{3}}(t-\beta'),\\
t\quad\text{en}\quad\gamma'+e^{\frac{i\pi}{3}}(t-\gamma'),\qquad
\text{où}\quad\beta\beta'=\gamma\gamma'=1;
\end{gathered}
\]
d’où l’on conclut que cette fonction ne change pas quand on change
\[
t\quad\text{en}\quad
t+\beta'\bigl(1-e^{\frac{2i\pi}{3}}\bigr)+\gamma'\bigl(1+e^{\frac{2i\pi}{3}}\bigr)
\]
\Folio{344}%
ou
\[
t\quad\text{en}\quad
t+\gamma'\bigl(1-e^{\frac{i\pi}{3}}\bigr)+\beta'\bigl(1+e^{\frac{i\pi}{3}}\bigr).
\]

De plus, en faisant un nombre infini de changements
\[
\text{de}\quad t\quad\text{en}\quad -t,
\]
ou
\[
\text{de}\quad t\quad\text{en}\quad \beta'+e^{\frac{2i\pi}{3}}(t-\beta'),
\]
ou
\[
\text{de}\quad t\quad\text{en}\quad \gamma'+e^{\frac{i\pi}{3}}(t-\gamma'),
\]
ou bien l’on fait tendre $t$ vers l’infini, ou bien l’on tourne toujours dans un cycle formé d’un nombre fini de valeurs de $t$. Il en résulte qu’il n’y a qu’un seul point singulier
\[
t=\infty.
\]

Or $x$ ne peut cesser d’être monodrome en $t$ que pour les valeurs de $t$ qui correspondent à des points singuliers; $x$ est donc monodrome pour toutes les valeurs finies de $t$; $x$ est donc méromorphe dans tout le plan.

\emph{Par conséquent, $x$ est une fonction doublement périodique de $t$.}

La figure donnera une idée des propriétés de cette fonction. Les parallélogrammes des périodes sont
\[
\mathrm{A}_1\mathrm{A}_2\mathrm{A}_5\mathrm{A}_6,\quad
\mathrm{A}_2\mathrm{A}_3\mathrm{A}_6\mathrm{A}_7,\quad
\mathrm{A}_5\mathrm{A}_6\mathrm{A}_{10}\mathrm{A}_{11},\quad\ldots.
\]

\begin{center}
\begin{minipage}{\linewidth}
\centering
{\small\textbf{Fig. 1.}}\\[0.35em]
\begin{tikzpicture}[x=1.38cm,y=-2.39023cm,line join=round,line width=.42pt,
    every node/.style={inner sep=.8pt,font=\scriptsize}]
\foreach \row/\col in {0/0,0/2,0/4,0/6,1/1,1/3,1/5,2/0,2/2,2/4,2/6}{
  \foreach \h in {1,...,11}{
    \draw[line width=.22pt]
      ({\col+\h/12},{\row}) -- ({\col+\h/24},{\row+\h/24});
    \draw[line width=.22pt]
      ({\col+1-\h/12},{\row+1}) -- ({\col+1-\h/24},{\row+1-\h/24});
  }
}
\foreach \row in {0,...,3}{\draw (0,\row)--(7,\row);}
\foreach \row in {0,1,2}{
  \foreach \col in {0,...,6}{
    \draw (\col,\row)--({\col+1},{\row+1});
    \draw ({\col+1},\row)--(\col,{\row+1});
  }
}
\foreach \col/\lab in {0/1,2/2,4/3,6/4}{
  \node[above] at (\col,0) {$\mathsf{A}_{\lab}$};
  \node[above] at ({\col+1},0) {$\mathsf{A}'_{\lab}$};
}
\foreach \col/\lab in {0/1,2/2,4/3,6/4}{
  \node[right] at ({\col+.55},.5) {$\mathsf{A}''_{\lab}$};
}
\foreach \col/\lab in {1/5,3/6,5/7,7/8}{
  \node[above right] at ({\col+.02},1) {$\mathsf{A}_{\lab}$};
}
\foreach \col/\lab in {2/5,4/6,6/7}{
  \node[below right] at ({\col+.02},1) {$\mathsf{A}'_{\lab}$};
}
\foreach \col/\lab in {1/5,3/6,5/7}{
  \node[right] at ({\col+.55},1.5) {$\mathsf{A}''_{\lab}$};
}
\node[below left] at (0,2) {$\mathsf{A}_9$};
\foreach \col/\lab in {1/9,3/10,5/11,7/12}{
  \node[below right] at ({\col+.02},2) {$\mathsf{A}'_{\lab}$};
}
\foreach \col/\lab in {2/10,4/11}{
  \node[above right] at ({\col+.02},2) {$\mathsf{A}_{\lab}$};
}
\node[below right] at (6,2) {$\mathsf{A}_{12}$};
\foreach \col/\lab in {0/9,2/10,4/11,6/12}{
  \node[right] at ({\col+.55},2.5) {$\mathsf{A}''_{\lab}$};
}
\foreach \col/\lab in {0/13,2/14,4/15,6/16}{
  \node[below] at (\col,3) {$\mathsf{A}'_{\lab}$};
}
\foreach \col/\lab in {1/14,3/15,5/16,7/17}{
  \node[below] at (\col,3) {$\mathsf{A}_{\lab}$};
}
\end{tikzpicture}
\end{minipage}
\end{center}

Ces parallélogrammes sont des losanges formés de deux triangles équilatéraux.

On décompose chacun d’eux en deux triangles équilatéraux (égaux à la huitième
\Folio{345}%
partie de la surface du parallélogramme) que l’on couvre de hachures, et en un hexagone régulier qui reste blanc.

La fonction $x$ ne change pas quand $t$ tourne :

1\textsuperscript{o} De $180^\circ$ autour du sommet d’un des triangles couverts de hachures;

2\textsuperscript{o} Ou bien de $120^\circ$ autour du centre d’un de ces triangles;

3\textsuperscript{o} Ou bien de $60^\circ$ autour du centre d’un des hexagones réguliers restés en blanc.

Quand on connaît $x$ en fonction de $t$, l’équation (1) s’intègre aisément; on a en effet pour intégrales :
\[
\sqrt{\frac{dx}{dt}},\qquad t\sqrt{\frac{dx}{dt}}.
\]

Or si $x$ est une fonction doublement périodique de $t$, $x$ sera lié à $\dfrac{dx}{dt}$ par une équation algébrique. \emph{L’une des intégrales sera donc algébrique en $x$.} Si, en effet, on forme l’équation (1), on trouve
\[
\frac{d^2y}{dx^2}
=\left[-\frac{2}{9(x-a_1)^2}+\frac5{18(x-a_1)(x-a_2)}-\frac{35}{144(x-a_2)^2}\right]y
\]
dont les intégrales sont évidemment
\[
y_1=(x-a_1)^{\frac13}(x-a_2)^{\frac5{12}}
\]
et
\[
y_2=(x-a_1)^{\frac13}(x-a_2)^{\frac5{12}}
\int(x-a_1)^{-\frac23}(x-a_2)^{-\frac56}\,dx.
\]

On a donc
\[
\frac{y_2}{y_1}=t=\int(x-a_1)^{-\frac23}(x-a_2)^{-\frac56}\,dx,
\]
d’où l’on tire effectivement $x$ en fonction doublement périodique de $t$.

\Stmt
\emph{Remarque.} --- L’équation (1) n’admet donc qu’une intégrale algébrique et en admet une; elle fait partie, en effet, d’une classe très nombreuse d’équations différentielles qui ont une intégrale algébrique et une seule.

Soit
\[
\tag{4}
\frac{d^2y}{dx^2}=y\left[\sum\frac{\mathrm{A}_i}{(x-a_i)^2}
+\sum\frac{2\mathrm{B}_{ik}}{(x-a_i)(x-a_k)}\right].
\]

Cette équation admettra une intégrale algébrique pourvu que l’on ait
\[
\mathrm{B}_{ik}=\left[\frac12\pm\sqrt{\frac14+\mathrm{A}_i}\right]
\left[\frac12\pm\sqrt{\frac14+\mathrm{A}_k}\right].
\]

\Folio{346}%
La seconde intégrale se trouve par une simple quadrature\footnote{Si l’on pose $\alpha_i=\frac12\pm\sqrt{\frac14+\mathrm{A}_i}$, ces conditions sont suffisantes (elles ne sont nécessaires que dans le cas de trois points singuliers) pour que $y_1=\Pi(x-a_i)^{\alpha_i}$ satisfasse à l’équation. Il faut donc en outre, pour que cette intégrale soit algébrique, après avoir fixé le signe des radicaux, que tous ces radicaux soient \emph{commensurables}. La deuxième intégrale $y_2=y_1\displaystyle\int\frac{dx}{y_1^2}$ donne alors
\[
\frac{y_2}{y_1}=t=\int\frac{dx}{y_1^2}.
\]
\hfill (J. D.)}.

\shortline

L’exemple qui précède fait voir que, dans certains cas, le théorème de M. Fuchs est exact, et que $x$ est fonction doublement périodique de $z$.

Cherchons comment cela peut avoir lieu; \emph{proposons-nous de trouver dans quel cas $x$ est une fonction de $z$ susceptible d’être ramenée aux fonctions doublement périodiques}.

Cherchons, ce qui revient au même, dans quel cas $x$ est une fonction de $z$ telle qu’il n’y ait, sur la sphère représentative des $z$, que \emph{un} ou que \emph{deux} points singuliers.

Supposons que le théorème de M. Fuchs soit vrai, c’est-à-dire que $x$ soit fonction monodrome de $z$; ce sera une fonction de $z$ qui se reproduira quand on changera $z$ en $z'$, où
\[
\tag{5}
z'=\frac{az+b}{a'z+b'},
\]
(et cela pour une infinité de systèmes de valeurs de $a$, $b$, $a'$, $b'$).

Or la relation (5) entre $z$ et $z'$ peut toujours se mettre sous la forme
\[
\tag{6}
\frac{z'-\alpha}{z'-\beta}=\lambda\frac{z-\alpha}{z-\beta}
\]
ou sous la forme
\[
\tag{7}
\frac1{z'-\alpha}=\frac1{z-\alpha}+\lambda.
\]

\begin{headc}\textbf{Premier cas.}\end{headc}

Supposons que $x$ ne change pas quand on change $z$ en $z'_0$, ou en $z'_1$, ou en $z'_2$, $\ldots$; et que \emph{toutes} les quantités $z'_0$, $z'_1$, $z'_2$, $\ldots$ soient liées à $z$ par des relations qui peuvent se mettre sous la forme (6) et de telle façon que
\[
\lambda=e^{2i\pi h},
\]
\Folio{347}%
$h$ étant commensurable. Dans ce cas, le nombre des quantités $z'_0$, $z'_1$, $z'_2$, $\ldots$ sera forcément limité et $x$ sera une fonction rationnelle de $z$. L’équation (1) sera intégrable algébriquement.

\begin{headc}\textbf{Deuxième cas.}\end{headc}

Supposons que $x$ ne change pas quand on change $z$ en $z'$, où
\[
\frac{z'-\alpha}{z'-\beta}=\lambda\frac{z-\alpha}{z-\beta}
\qquad(\operatorname{mod}\lambda\gtrless1).
\]

Posons
\[
\frac{z-\alpha}{z-\beta}=t,
\]
$x$ sera une fonction monodrome de $t$ qui ne changera pas quand on changera $t$ en $\lambda t$.

Il y aura alors deux points singuliers :
\[
t=0,\qquad t=\infty.
\]

Il ne pourrait y en avoir davantage sans qu’il y en eût une infinité, car les points $t=0$ et $t=\infty$ sont les seuls qui se reproduisent quand on change $t$ en $\lambda t$. Quand $x$ tourne autour d’un des points singuliers de l’équation (1), $t$ se change en $t'$, où
\[
\tag{8}
\frac{t'-a}{t'-b}=\lambda_1\frac{t-a}{t-b};
\]
ici
\[
\lambda_1=e^{\frac{2i\pi}{n}},
\]
$n$ étant entier. Si l’on veut qu’il n’y ait qu’un nombre fini de points singuliers, il faut que la substitution (8) reproduise le système des points
\[
t=0,\qquad t=\infty.
\]

Or cela peut arriver de deux manières :

1\textsuperscript{o} Si la substitution (8) reproduit le point $t=0$, et reproduit également le point $t=\infty$.

Pour cela, il faut que la substitution (8) s’écrive
\[
t'=t e^{\frac{2i\pi}{n}}.
\]

2\textsuperscript{o} Si la substitution (8) change le point $t=0$ en $t=\infty$, et le point $t=\infty$ en $t=0$.

\Folio{348}%
Un pareil échange ne peut avoir lieu que si la substitution (8) change $t$ en $t'$ et $t'$ en $t$, c’est-à-dire si
\[
\lambda_1=-1.
\]

Si, dans l’équation (8), on fait
\[
\lambda_1=-1,\qquad t=0,\qquad t'=\infty,
\]
il vient
\[
\frac{a}{b}=-1,
\]
d’où
\[
\frac{t'-a}{t'+a}=-\frac{t-a}{t+a},
\]
ou
\[
tt'-a^2=0,
\]
ou enfin
\[
t'=\frac{a^2}{t}.
\]

Pour qu’on n’ait qu’un nombre fini de points singuliers il faut donc que, quand $x$ tourne autour d’un des points singuliers de l’équation (1), $t$ se change soit en $te^{\frac{2i\pi}{n}}$, soit en $\dfrac{a^2}{t}$.

Nous aurons donc une fonction monodrome de $t$ qui ne changera pas quand on changera
\[
t\quad\text{en}\quad\lambda t,
\]
ou $t$ en
\[
te^{\frac{2i\pi}{n_1}},\quad te^{\frac{2i\pi}{n_2}},\quad\ldots,\quad te^{\frac{2i\pi}{n_h}},
\]
ou $t$ en
\[
\frac{\mathrm{K}_1}{t},\quad\frac{\mathrm{K}_2}{t},\quad\ldots,\quad\frac{\mathrm{K}_p}{t},
\]
et par conséquent quand on multipliera $t$ par $\dfrac{\mathrm{K}_1}{\mathrm{K}_2}$, $\dfrac{\mathrm{K}_1}{\mathrm{K}_3}$, $\ldots$, $\dfrac{\mathrm{K}_1}{\mathrm{K}_p}$, ou encore par $e^{\frac{2i\pi}{m}}$, $m$ étant le plus petit commun multiple de $n_1$, $n_2$, $\ldots$, $n_k$.

Posons maintenant
\[
t=e^u,
\]
$x$ sera une fonction monodrome de $u$ qui ne changera pas quand on changera $u$ en $u+\mathrm{L}\lambda$, ou $u$ en $u+\dfrac{2i\pi}{m}$, ou $u$ en $u+\mathrm{L}\mathrm{K}_1-\mathrm{L}\mathrm{K}_2$ ou en $u+\mathrm{L}\mathrm{K}_1-\mathrm{L}\mathrm{K}_3$, $\ldots$, ou en $u+\mathrm{L}\mathrm{K}_1-\mathrm{L}\mathrm{K}_p$.

Cette fonction admet donc un certain nombre de périodes; il faut que ces périodes soient compatibles, c’est-à-dire qu’on puisse trouver des quantités commensurables
\[
\alpha_2,\quad\alpha_3,\quad\ldots,\quad\alpha_p
\]
\Folio{349}%
telles que
\[
\alpha_2\mathrm{L}\lambda+\mathrm{L}\mathrm{K}_1-\mathrm{L}\mathrm{K}_2,\quad
\alpha_3\mathrm{L}\lambda+\mathrm{L}\mathrm{K}_1-\mathrm{L}\mathrm{K}_3,\quad\ldots,\quad
\alpha_p\mathrm{L}\lambda+\mathrm{L}\mathrm{K}_1-\mathrm{L}\mathrm{K}_p
\]
soient commensurables avec $2i\pi$.

On peut toujours supposer
\[
\lambda=\frac{\mathrm{K}_1}{\mathrm{K}_2},
\]
car on a pris pour $\lambda$ \emph{l’une quelconque} des quantités par lesquelles on peut multiplier $t$ sans altérer $x$. Il faut alors que l’on puisse trouver des quantités commensurables $\alpha_3$, $\ldots$, $\alpha_p$ telles que
\[
\alpha_3\mathrm{L}\frac{\mathrm{K}_2}{\mathrm{K}_1}+\mathrm{L}\frac{\mathrm{K}_3}{\mathrm{K}_1},\quad
\alpha_4\mathrm{L}\frac{\mathrm{K}_2}{\mathrm{K}_1}+\mathrm{L}\frac{\mathrm{K}_4}{\mathrm{K}_1},\quad\ldots,\quad
\alpha_p\mathrm{L}\frac{\mathrm{K}_2}{\mathrm{K}_1}+\mathrm{L}\frac{\mathrm{K}_p}{\mathrm{K}_1}
\]
soient commensurables avec $2i\pi$. Donc :

\emph{Condition I.} --- 1\textsuperscript{o} Les logarithmes des modules $\dfrac{\mathrm{K}_2}{\mathrm{K}_1}$, $\dfrac{\mathrm{K}_3}{\mathrm{K}_1}$, $\ldots$ doivent être commensurables entre eux.

\emph{Condition II.} --- 2\textsuperscript{o} Les quantités
\[
-\frac{\displaystyle\mathrm{L}\operatorname{mod}\frac{\mathrm{K}_3}{\mathrm{K}_1}}
{\displaystyle\mathrm{L}\operatorname{mod}\frac{\mathrm{K}_2}{\mathrm{K}_1}}\,
\mathrm{L}\frac{\mathrm{K}_2}{\mathrm{K}_1}+\mathrm{L}\frac{\mathrm{K}_3}{\mathrm{K}_1},\qquad\ldots
\]
doivent être commensurables avec $2i\pi$.

Si ces conditions sont remplies, $x$ sera une fonction doublement périodique de $u$.

Continuons cette discussion et tout d’abord remarquons qu’il ne peut jamais arriver que, lorsque $x$ tourne autour d’un point singulier $a$ de l’équation (1), $t$ se change en
\[
te^{\frac{2i\pi}{n}},
\]
comme il semblait au premier abord que cela pourrait se faire.

En effet, si cela était pour $x=a$, $t$ serait égal à zéro ou à l’infini, c’est-à-dire irait en un point singulier, \emph{ce qui est absurde}.

Toutes les fois que $x$ tournera autour d’un point singulier de l’équation (1), $t$ se changera en $\dfrac{\mathrm{K}_1}{t}$, ou $\dfrac{\mathrm{K}_2}{t}$, $\ldots$, ou $\dfrac{\mathrm{K}_p}{t}$.

Donc, pour tous les points singuliers de l’équation (1), la différence des racines de l’équation déterminante fondamentale est égale à $\frac12$.

\Stmt
\Folio{350}%
\textsc{Problème.} --- \emph{Une fonction doublement périodique peut-elle donner naissance ainsi à une équation différentielle linéaire du second ordre ?}

\Stmt
Soient $h$ et $k$ les deux périodes de $x$ considéré comme fonction doublement périodique de $u$; nous écrirons
\[
\mathrm{A}\equiv0\qquad[\operatorname{mod}(h,k)]
\]
quand on aura
\[
\mathrm{A}=mh+nk,
\]
$m$ et $n$ étant des entiers réels.

On devra avoir
\[
\begin{gathered}
\mathrm{L}\mathrm{K}_1-\mathrm{L}\mathrm{K}_2
\equiv\mathrm{L}\mathrm{K}_1-\mathrm{L}\mathrm{K}_3
\equiv\ldots\equiv\mathrm{L}\mathrm{K}_1-\mathrm{L}\mathrm{K}_p
\equiv0\quad[\operatorname{mod}(h,k)],\\
2i\pi\equiv0\qquad[\operatorname{mod}(h,k)].
\end{gathered}
\]

Pour une même valeur de $x$, $u$ pourra prendre une infinité de valeurs; soit $u_1$ l’une de ces valeurs; les autres devront satisfaire à l’une des congruences
\[
\begin{gathered}
u\equiv u_1,\quad
u\equiv\mathrm{L}\mathrm{K}_1-u_1,\quad
u\equiv\mathrm{L}\mathrm{K}_2-u_1,\quad\ldots,\\
u\equiv\mathrm{L}\mathrm{K}_p-u_1\qquad[\operatorname{mod}(h,k)],
\end{gathered}
\]
c’est-à-dire à l’une des deux congruences
\[
u\equiv u_1,\qquad
u\equiv\mathrm{L}\mathrm{K}_1-u_1\quad[\operatorname{mod}(h,k)],
\]
car on a évidemment
\[
\mathrm{L}\mathrm{K}_1-u_1\equiv\mathrm{L}\mathrm{K}_2-u_1
\equiv\ldots\equiv\mathrm{L}\mathrm{K}_p-u_1\qquad[\operatorname{mod}(h,k)].
\]

Il n’y a, dans le parallélogramme des périodes, que deux valeurs satisfaisant à ces congruences. Donc $x$ est une fonction doublement périodique de $u$ à deux infinis; nous supposerons que ces infinis sont $-a$ et $+a$, c’est-à-dire que
\[
\mathrm{L}\mathrm{K}_1=0;
\]
nous pouvons toujours le faire, car si cela n’était pas on n’aurait qu’à multiplier $t$ par un facteur convenable.

Nous poserons alors
\[
x=\Lambda(u);
\]
on a
\[
\frac{dx}{du}=0
\]
toutes les fois que
\[
u\equiv0\qquad\text{ou}\qquad u\equiv\frac h2,
\]
ou
\[
u\equiv\frac k2\qquad\text{ou}\qquad u\equiv\frac{h+k}{2}
\qquad[\operatorname{mod}(h,k)].
\]

\Folio{351}%
Toutes les fois que $\dfrac{dx}{du}\gtrless0$, $u$ se développe suivant les puissances croissantes de $(x-a)$ si $x$ est fini, ou de $\dfrac1x$ si $x$ est infini.

Supposons au contraire $u=0$, et soit
\[
\Lambda(0)=\alpha.
\]

Quand $x$ tourne autour du point $\alpha$, $u$ se change en $-u$ et $u$ est égal à zéro pour $x=\alpha$; enfin on a
\[
x-\alpha=\mathrm{A}_2u^2+\mathrm{A}_3u^3+\ldots,
\]
où $\mathrm{A}_2\gtrless0$; d’où l’on déduit
\[
u=\sqrt{x-\alpha}\,[\mathrm{B}_0+\mathrm{B}_1(x-\alpha)+\mathrm{B}_2(x-\alpha)^2+\ldots],
\]
où $\mathrm{B}_0\gtrless0$.

Soit de même
\[
\Lambda\left(\frac h2\right)=\beta,\qquad
\Lambda\left(\frac k2\right)=\gamma,\qquad
\Lambda\left(\frac{h+k}2\right)=\delta,
\]
on aura
\[
\begin{aligned}
u-\frac h2&=\sqrt{x-\beta}\,[\mathrm{B}'_0+\mathrm{B}'_1(x-\beta)+\mathrm{B}'_2(x-\beta)^2+\ldots],\\
u-\frac k2&=\sqrt{x-\gamma}\,[\mathrm{B}''_0+\mathrm{B}''_1(x-\gamma)+\mathrm{B}''_2(x-\gamma)^2+\ldots],\\
u-\frac{h+k}2&=\sqrt{x-\delta}\,[\mathrm{B}'''_0+\mathrm{B}'''_1(x-\delta)+\mathrm{B}'''_2(x-\delta)^2+\ldots],
\end{aligned}
\]
où
\[
\mathrm{B}'_0\gtrless0,\qquad\mathrm{B}''_0\gtrless0,\qquad\mathrm{B}'''_0\gtrless0.
\]

Soient maintenant
\[
\begin{aligned}
y_1&=e^{-\frac u2}\sqrt{\frac{d\Lambda}{du}},\\[0.35em]
y_2&=e^{\frac u2}\sqrt{\frac{d\Lambda}{du}}.
\end{aligned}
\]

A une même valeur de $x$ correspondent une infinité de valeurs de $u$; soit $u_0$ l’une d’entre elles; les autres seront
\[
\begin{gathered}
u_0+mh+nk,\\
-u_0+mh+nk,
\end{gathered}
\]
où $m$ et $n$ sont entiers. On aura
\[
\begin{aligned}
\Lambda(u_0+mh+nk)&=\Lambda(u_0),\\
\Lambda(-u_0+mh+nk)&=\Lambda(u_0),
\end{aligned}
\]
d’où l’on tire, par différentiation,
\[
\begin{aligned}
\Lambda'(u_0+mh+nk)&=\Lambda'(u_0),\\
-\Lambda'(-u_0+mh+nk)&=\Lambda'(u_0).
\end{aligned}
\]

\Folio{352}%
Si l’on fait $u=u_0$ dans les formules qui donnent $y_1$ et $y_2$, on trouve pour ces fonctions des valeurs
\[
y_{10}\quad\text{et}\quad y_{20}.
\]

Si maintenant on fait
\[
u=u_0+mh+nk,
\]
on trouve
\[
\begin{aligned}
y_1&=\pm y_{10}\,e^{-\frac{mh+nk}{2}},\\
y_2&=\pm y_{20}\,e^{+\frac{mh+nk}{2}}.
\end{aligned}
\]

Faisons maintenant
\[
u=-u_0+mh+nk,
\]
il viendra
\[
\begin{aligned}
y_1&=\pm\sqrt{-1}\,y_{20}\,e^{-\frac{mh+nk}{2}},\\
y_2&=\pm\sqrt{-1}\,y_{10}\,e^{\frac{mh+nk}{2}}.
\end{aligned}
\]

Donc $y_1$ et $y_2$ sont des fonctions de $x$ qui peuvent prendre une infinité de valeurs pour chaque valeur de $x$; mais si $y_{10}$ et $y_{20}$ sont un système de valeurs de ces fonctions, toutes les autres seront de la forme
\[
\begin{aligned}
y_1&=\alpha\,y_{10}+\beta\,y_{20},\\
y_2&=\alpha'y_{10}+\beta'y_{20},
\end{aligned}
\]
et de plus le déterminant
\[
\alpha\beta'-\alpha'\beta
\]
sera toujours égal à $1$. C’est dire que $y_1$ et $y_2$ satisfont à une équation de la forme
\[
\frac{d^2y}{dx^2}=\mathrm{U}y,
\]
où $\mathrm{U}$ est une fonction de $x$ monodrome dans tout le plan.

Pour étudier la fonction $\mathrm{U}$, il faut donner à $x$ toutes les valeurs possibles sur la sphère, et il suffit de les lui donner une seule fois; c’est ce que nous arriverons à faire en donnant à $u$ toutes les valeurs comprises dans l’intérieur du parallélogramme des périodes.

Donnons d’abord à $u$ une valeur telle que
\[
\frac{dx}{du}\gtrless0,
\]
il est clair que $y_1$ et $y_2$ sont développables suivant les puissances de $x-a$, si $x$ est fini. De plus, ni $y_1$ ni $y_2$ ne sont nuls. C’est dire que $\mathrm{U}$ est holomorphe en $x$ si $x$ est fini.

\Folio{353}%
Faisons maintenant $u=0$; on a alors
\[
\begin{aligned}
u&=\sqrt{x-\alpha}\,[\mathrm{B}_0+\mathrm{B}_1(x-\alpha)+\ldots],\\
x-\alpha&=\mathrm{A}_2u^2+\mathrm{A}_3u^3+\ldots,
\end{aligned}
\]
d’où
\[
\frac{dx}{du}=2\mathrm{A}_2u+3\mathrm{A}_3u^2+\ldots,
\]
ou
\[
\frac{d\Lambda}{du}=\frac{dx}{du}
=\sqrt{x-\alpha}\,[\mathrm{C}_0+\mathrm{C}_1(x-\alpha)+\ldots]
\]
avec
\[
\mathrm{C}_0\gtrless0,
\]
ou bien
\[
\sqrt{\frac{d\Lambda}{du}}=\sqrt[4]{x-\alpha}\,[\mathrm{D}_0+\mathrm{D}_1(x-\alpha)+\ldots]
\]
avec
\[
\mathrm{D}_0\gtrless0.
\]

De plus,
\[
e^{-\frac u2}
=[\mathrm{E}_0+\mathrm{E}_1(x-\alpha)+\ldots]
+\sqrt{x-\alpha}\,[\mathrm{F}_0+\mathrm{F}_1(x-\alpha)+\ldots],
\]
où
\[
\mathrm{E}_0\gtrless0,\qquad\mathrm{F}_0\gtrless0,
\]
ou enfin
\[
y_1=\sqrt[4]{x-\alpha}\,[a_0+a_1(x-\alpha)+\ldots]
+\sqrt{x-\alpha}\,\sqrt[4]{x-\alpha}\,[b_0+b_1(x-\alpha)+\ldots]
\]
et
\[
y_2=\sqrt[4]{x-\alpha}\,[a_0+a_1(x-\alpha)+\ldots]
-\sqrt{x-\alpha}\,\sqrt[4]{x-\alpha}\,[b_0+b_1(x-\alpha)+\ldots].
\]

Ici
\[
a_0\gtrless0,\qquad b_0\gtrless0.
\]

Donc, pour $x=\alpha$, $\mathrm{U}$ présente un infini double; le point $x=\alpha$ est donc un point singulier de l’équation
\[
\frac{d^2y}{dx^2}=\mathrm{U}y,
\]
et les racines de l’équation déterminante correspondante sont
\[
\frac14\qquad\text{et}\qquad\frac34.
\]

On arrive au même résultat en faisant
\[
u=\frac h2,\qquad u=\frac k2,\qquad u=\frac{h+k}{2},
\]
et par conséquent
\[
x=\beta,\qquad x=\gamma,\qquad x=\delta.
\]

\textsc{Conséquence.} --- $\mathrm{U}$ \emph{est une fonction méromorphe de $x$ dans toute l’étendue de la sphère; c’est donc une fonction rationnelle.}

\Folio{354}%
L’équation
\[
\frac{d^2y}{dx^2}=\mathrm{U}y
\]
est donc à coefficients rationnels; elle admet quatre points singuliers à distance finie, et, pour ces quatre points singuliers, les racines de l’équation déterminante sont
\[
\frac14\qquad\text{et}\qquad\frac34.
\]

On conclut de là :

\emph{On peut toujours former une équation différentielle linéaire, à coefficients rationnels, et s’intégrant à l’aide d’une fonction doublement périodique donnée à deux infinis.}

Si l’on choisit cette fonction doublement périodique (avec des périodes $h$ et $k$) de telle façon que
\[
2i\pi\equiv0\qquad[\operatorname{mod}(h,k)],
\]
$x$ sera une fonction monodrome de $u$ admettant la période $2i\pi$; \emph{ce sera donc une fonction monodrome de $t$ et par conséquent de $z$.}

Par conséquent, il existe des cas où le théorème de M. Fuchs est vrai.

Si, au contraire, on choisit cette fonction doublement périodique de telle façon que l’on n’ait pas
\[
2i\pi\equiv0\qquad[\operatorname{mod}(h,k)]
\]
$x$ sera une fonction monodrome de $u$; mais, n’admettant pas la période $2i\pi$, \emph{elle ne sera pas monodrome en $t$, ni par conséquent en $z$.}

\emph{Donc il existe des cas où le théorème de M. Fuchs est faux, bien que les conditions posées par ce géomètre soient remplies.}

Cherchons à former des équations différentielles linéaires qui satisfassent aux conditions précédentes.

Ces équations s’écriront
\[
\begin{aligned}
\frac1y\frac{d^2y}{dx^2}
&=\frac{\mathrm{A}_2}{(x-\alpha)^2}+\frac{\mathrm{B}_2}{(x-\beta)^2}
+\frac{\mathrm{C}_2}{(x-\gamma)^2}+\frac{\mathrm{D}_2}{(x-\delta)^2}\\
&\qquad+\frac{\mathrm{A}_1}{x-\alpha}+\frac{\mathrm{B}_1}{x-\beta}
+\frac{\mathrm{C}_1}{x-\gamma}+\frac{\mathrm{D}_1}{x-\delta}.
\end{aligned}
\]

Pour que, relativement aux quatre points singuliers $\alpha$, $\beta$, $\gamma$, $\delta$, les racines de
\Folio{355}%
l’équation déterminante soient $\frac14$ et $\frac34$, il faut que
\[
\tag{9}
\mathrm{A}_2=\mathrm{B}_2=\mathrm{C}_2=\mathrm{D}_2=-\frac3{16}.
\]

Faisons maintenant $x=\dfrac1z$, et étudions l’équation dans le voisinage de $z=0$; il vient
\[
\begin{aligned}
z^4\frac{d^2y}{dz^2}+2z^3\frac{dy}{dz}
&=\biggl[\frac{\mathrm{A}_2z^2}{(1-\alpha z)^2}
+\frac{\mathrm{B}_2z^2}{(1-\beta z)^2}+\frac{\mathrm{C}_2z^2}{(1-\gamma z)^2}
+\frac{\mathrm{D}_2z^2}{(1-\delta z)^2}\\
&\qquad+\frac{\mathrm{A}_1z}{1-\alpha z}+\frac{\mathrm{B}_1z}{1-\beta z}
+\frac{\mathrm{C}_1z}{1-\gamma z}+\frac{\mathrm{D}_1z}{1-\delta z}\biggr]y.
\end{aligned}
\]

1\textsuperscript{o} Dans le voisinage de $z=0$, les intégrales de l’équation doivent être régulières; donc, dans le développement du second membre, le coefficient de $z$ doit être nul; donc
\[
\tag{10}
\mathrm{A}_1+\mathrm{B}_1+\mathrm{C}_1+\mathrm{D}_1=0;
\]

2\textsuperscript{o} Les racines de l’équation déterminante doivent être égales à $0$ et à $-1$; donc, dans le développement du second membre, le coefficient de $z^2$ doit être nul; d’où
\[
\tag{11}
\mathrm{A}_2+\mathrm{B}_2+\mathrm{C}_2+\mathrm{D}_2
+\mathrm{A}_1\alpha+\mathrm{B}_1\beta+\mathrm{C}_1\gamma+\mathrm{D}_1\delta=0;
\]

3\textsuperscript{o} Les développements des intégrales ne doivent pas contenir de logarithmes; donc le coefficient de $z^3$ doit encore être nul, c’est-à-dire que l’on a
\[
\tag{12}
2\mathrm{A}_2\alpha+2\mathrm{B}_2\beta+2\mathrm{C}_2\gamma+2\mathrm{D}_2\delta
+\mathrm{A}_1\alpha^2+\mathrm{B}_1\beta^2+\mathrm{C}_1\gamma^2+\mathrm{D}_1\delta^2=0.
\]

L’équation ainsi formée dépend encore de cinq paramètres. En effet, nous avions primitivement douze paramètres :
\[
\begin{array}{cccc}
\alpha&\beta&\gamma&\delta.\\
\mathrm{A}_2&\mathrm{B}_2&\mathrm{C}_2&\mathrm{D}_2.\\
\mathrm{A}_1&\mathrm{B}_1&\mathrm{C}_1&\mathrm{D}_1,
\end{array}
\]
et nous avons trouvé entre ces douze paramètres les sept équations (9), (10), (11), (12).

Considérons maintenant une fonction doublement périodique quelconque à deux infinis. Cette fonction peut s’écrire
\[
\mathrm{A}\,\mathrm{Z}(u-a)-\mathrm{A}\,\mathrm{Z}(u-b)+\mathrm{B}=\Lambda(u).
\]

Cette fonction $\Lambda(u)$ dépend de six paramètres, à savoir :

\Folio{356}%
1\textsuperscript{o} Les deux périodes $h$ et $k$;

2\textsuperscript{o} Les deux infinis $a$ et $b$;

3\textsuperscript{o} Le résidu relatif aux deux infinis, c’est-à-dire $\mathrm{A}$;

4\textsuperscript{o} La constante $\mathrm{B}$.

Si deux fonctions $\Lambda(u)$ ne diffèrent ni par les périodes $h$ et $k$, ni par les quantités $\mathrm{A}$ et $\mathrm{B}$, mais seulement par les infinis $a$ et $b$; si de plus $(a-b)$ a la même valeur pour les deux fonctions, ces fonctions donneront naissance à une même équation différentielle.

Si, au contraire, les deux fonctions diffèrent de toute autre manière, elles ne pourront donner naissance à une même équation différentielle.

Donc la fonction $\Lambda(u)$ la plus générale donne naissance à une équation différentielle dépendant de cinq paramètres et de cinq seulement.

\emph{Donc pour que l’équation}
\[
\tag{13}
\begin{aligned}
\frac1y\frac{d^2y}{dx^2}
&=\frac{\mathrm{A}_2}{(x-\alpha)^2}+\frac{\mathrm{B}_2}{(x-\beta)^2}
+\frac{\mathrm{C}_2}{(x-\gamma)^3}\Sic{h356a}+\frac{\mathrm{D}_2}{(x-\delta)^2}\\
&\qquad+\frac{\mathrm{A}_1}{x-\alpha}+\frac{\mathrm{B}_1}{x-\beta}
+\frac{\mathrm{C}_1}{x-\gamma}+\frac{\mathrm{D}_1}{x-\delta}
\end{aligned}
\]
\emph{soit intégrable par des fonctions doublement périodiques, il faut et il suffit qu’il y ait entre les douze paramètres qui y entrent les relations} (9), (10), (11) \emph{et} (12).

Avec une condition de plus, on pourrait déterminer les périodes de $\Lambda(u)$ de telle façon que le théorème de M. Fuchs soit vrai. Mais cela n’a pas lieu en général.

\begin{headc}\textbf{Troisième cas.}\end{headc}

Supposons que $x$ soit une fonction monodrome de $z$ qui ne change pas quand on change $z$ en $z'$, où
\[
\frac{1}{z'-\alpha}=\frac{1}{z-\alpha}+\lambda.
\]

Faisons
\[
\frac{1}{z-\alpha}=t,
\]
$x$ sera une fonction monodrome de $t$, admettant la période $\lambda$; il n’y aura qu’un point singulier
\[
t=\infty,
\]
car s’il y en avait davantage, il y en aurait une infinité.

\Folio{357}%
Quand $x$ tournera autour d’un des points singuliers de l’équation (1), $t$ se changera en $t'$ où
\[
\tag{14} \frac{t'-\gamma}{t'-\delta}=e^{\frac{2i\pi}{n}}\frac{t-\gamma}{t-\delta}.
\]
Et cette substitution (14) devra reproduire le point singulier unique $t=\infty$; elle devra donc s’écrire
\[
t'-\gamma=e^{\frac{2i\pi}{n}}(t-\gamma);
\]
$x$ sera donc une fonction de $t$, monodrome, et qui ne changera pas quand $t$ se changera en
\[
t+\lambda,
\]
ou en
\[
\gamma_1+e^{\frac{2i\pi}{n_1}}(t-\gamma_1),\quad \gamma_2+e^{\frac{2i\pi}{n_2}}(t-\gamma_2),\quad \ldots,\quad \gamma_p+e^{\frac{2i\pi}{n_p}}(t-\gamma_p).
\]
Il est aisé de voir qu’on peut, en combinant de toutes les façons possibles ces différentes substitutions, faire voir que $x$ admet un certain nombre de périodes différentes.

Il faut donc que ces périodes soient compatibles, et, si elles le sont, $x$ est fonction doublement périodique de $t$.

On pourrait maintenant discuter la compatibilité de ces périodes. Je ne le ferai pas; car dans le cas qui nous occupe, \emph{l’équation différentielle (1) admet toujours une intégrale algébrique et une autre que l’on peut trouver par quadrature}, ainsi que je vais le faire voir.

Supposons que l’on ait
\[
x=\Lambda(t),
\]
$\Lambda(t)$ étant une fonction doublement périodique de $t$; on aura alors
\[
\begin{aligned}y_1&=\sqrt{\frac{d\Lambda}{dt}},\\[0.35em]y_2&=t\sqrt{\frac{d\Lambda}{dt}},\end{aligned}
\]
pour les deux intégrales de l’équation (1). Il est clair que $y_1$ est lié à $x$ par une relation algébrique, et que $t$, et par conséquent $y_2$, peut se calculer en fonction de $x$ par quadrature.

Donc, d’après ce qu’on a vu plus haut, si l’équation différentielle linéaire donnée (1) peut s’écrire
\[
\frac{1}{y}\frac{d^2y}{dx^2}=\sum\frac{\mathrm{A}_i}{(x-a_i)^2}+\sum\frac{2\mathrm{B}_{ik}}{(x-a_i)(x-a_k)}
\]

\Folio{358}%
(\emph{voir} p.~345), on devra avoir les relations
\[
\tag{15} \mathrm{B}_{ik}=\left[\frac12\pm\sqrt{\frac14+\mathrm{A}_i}\right]\left[\frac12\pm\sqrt{\frac14+\mathrm{A}_k}\right]
\]
[où les radicaux sont commensurables].

Remarquons que si les conditions (15) sont remplies, et s’il en est de même des conditions de M. Fuchs, le théorème de M. Fuchs sera toujours vrai.

Exemple : l’équation que nous avons étudiée plus haut, pages 342 et suivantes.

\Stmt
\emph{Résumé.} --- Résumons cette longue discussion :

Pour que l’équation (1) soit intégrable à l’aide d’une fonction doublement périodique, il faut et il suffit :

1\textsuperscript{o} Ou bien qu’elle satisfasse aux conditions (15), et en outre aux conditions de M. Fuchs;

2\textsuperscript{o} Ou bien qu’elle soit de la forme (13) et satisfasse aux conditions (9), (10), (11), (12); d’où il résultera par surcroît qu’elle satisfera aux conditions de M. Fuchs.

Dans le premier cas, il y a toujours une intégrale algébrique, et le théorème de M. Fuchs est toujours vrai. Dans le second cas, il n’y a pas d’intégrale algébrique, et le théorème de M. Fuchs est tantôt vrai et tantôt faux.

\begin{headc}\textbf{Cas particulier.}\end{headc}

Nous allons maintenant faire une étude spéciale d’un cas particulier fort important, c’est celui où l’on n’a à distance finie que deux points singuliers $a_1$ et $a_2$. Alors l’équation (1) s’écrit
\[
\frac{1}{y}\frac{d^2 y}{dx^2}=\frac{\mathrm{A}_1}{(x-a_1)^2}+\frac{2\mathrm{B}}{(x-a_1)(x-a_2)}+\frac{\mathrm{A}_2}{(x-a_2)^2}.
\]

Soient $\rho_1$, $\rho_2$ et $r$ les différences des racines des équations déterminantes relatives respectivement à
\[
x=a_1,\qquad x=a_2\qquad \text{et}\qquad x=\infty.
\]
$\mathrm{A}_1$, $\mathrm{B}$ et $\mathrm{A}_2$ sont parfaitement déterminés en fonction de $\rho_1$, $\rho_2$ et $r$.

\Folio{359}%
Si les conditions de M. Fuchs sont remplies, on a
\[
\rho_1=\frac{1}{n_1},\qquad \rho_2=\frac{1}{n_2},\qquad r=\frac{1}{p},
\]
où $n_1$, $n_2$ et $p$ sont des entiers. \emph{Ne supposons pas pour le moment qu’elles le soient.}

Soient, comme nous l’avons supposé jusqu’à présent, $\varphi(x)$ et $f(x)$ deux solutions de l’équation (1) et
\[
\frac{f(x)}{\varphi(x)}=z.
\]

On aura toujours pu choisir $f(x)$ et $\varphi(x)$ de telle sorte que, quand $x$ tourne autour de $a_1$, $z$ se change en $\lambda z$, où
\[
\lambda=e^{2i\pi\rho_1}.
\]

Cela posé, quand $x$ tournera autour de $a_2$, $z$ se changera en $z'$, où
\[
\tag{16} \frac{z'-\alpha}{z'-\beta}=\mu\frac{z-\alpha}{z-\beta},\qquad \mu=e^{2i\pi\rho_2}.
\]

On aura aussi toujours pu choisir $f(x)$ et $\varphi(x)$ de façon que $\alpha=1$ par exemple (ou $\beta=1$ si $\alpha=0$). Quand $x$ tournera autour de $\infty$, $z$ se changera en $z''$ où
\[
\tag{17} \frac{z''-\gamma}{z''-\delta}=\nu\frac{z-\gamma}{z-\delta},\qquad \nu=e^{2i\pi r}.
\]

Si $x$ tourne autour de $a_1$, puis autour de $a_2$, c’est comme s’il tournait autour de l’infini dans un certain sens; donc $z$ se change en $z''$; or $z$ se change d’abord en $\lambda z$ quand $x$ tourne autour de $a_1$; donc quand $x$ tourne autour de $a_2$, $\lambda z$ doit se changer en $z''$, c’est-à-dire que l’on a
\[
\tag{18} \frac{z''-\alpha}{z''-\beta}=\mu\frac{\lambda z-\alpha}{\lambda z-\beta}.
\]

Identifions les équations (17) et (18). Si l’équation (17) développée s’écrit
\[
azz''+bz+cz''+d=0,
\]
on aura
\[
\nu^2-\nu\frac{b^2+c^2-2ad}{ad-bc}+1=0.
\]

Or l’équation (18) développée s’écrit
\[
zz''\lambda(1-\mu)+z\lambda(\beta\mu-\alpha)+z''(\alpha\mu-\beta)+\alpha\beta(1-\mu)=0.
\]
On a donc
\[
\frac{a}{\lambda(1-\mu)}=\frac{b}{\lambda(\beta\mu-\alpha)}=\frac{c}{\alpha\mu-\beta}=\frac{d}{\alpha\beta(1-\mu)}
\]
\Folio{360}%
et par conséquent
\[
\begin{aligned}(\nu^2+1)\bigl[\alpha\beta\lambda(1-\mu)^2-\lambda(\beta\mu-\alpha)(\alpha\mu-\beta)\bigr]&\\{}-\nu\bigl[\lambda^2(\beta\mu-\alpha)^2+(\alpha\mu-\beta)^2-2\alpha\beta\lambda(1-\mu)^2\bigr]&=0\end{aligned}
\]
ou
\[
\resizebox{.96\linewidth}{!}{$\displaystyle \begin{aligned}\alpha^2\bigl[(\nu^2+1)\lambda\mu-\nu(\lambda^2+\mu^2)\bigr]+\beta^2\bigl[(\nu^2+1)\lambda\mu-\nu(\lambda^2\mu^2+1)\bigr]&\\{}-2\alpha\beta\bigl[(\nu^2+1)\lambda\mu-\nu\lambda(1-\mu)^2-\nu\mu(\lambda^2+1)\bigr]&=0\end{aligned}$},
\]
$\dfrac{\alpha}{\beta}$ est alors donné par une équation du second degré. Formons le discriminant de cette équation, nous aurons
\[
\resizebox{.96\linewidth}{!}{$\displaystyle \begin{aligned}\Lambda={}&\bigl[(\nu^2+1)\lambda\mu-\nu\lambda(1-\mu)^2-\nu\mu(\lambda^2+1)\bigr]^2\\&-\bigl[(\nu^2+1)\lambda\mu-\nu(\lambda^2+\mu^2)\bigr]\bigl[(\nu^2+1)\lambda\mu-\nu(\lambda^2\mu^2+1)\bigr]\end{aligned}$},
\]
ou
\[
\resizebox{.96\linewidth}{!}{$\displaystyle \begin{aligned}\Lambda={}&\nu(\nu^2+1)\lambda\mu(1+\lambda^2+\mu^2+\lambda^2\mu^2-2\lambda+4\lambda\mu-2\lambda\mu^2-2\mu\lambda^2-2\mu)\\&+2\nu^2\lambda\mu(1+\lambda^2+\mu^2+\lambda^2\mu^2-2\lambda+4\lambda\mu-2\lambda\mu^2-2\mu\lambda^2-2\mu)\end{aligned}$},
\]
ou enfin
\[
\Lambda=\lambda\mu\nu(\nu+1)^2(\lambda-1)^2(\mu-1)^2,
\]
d’où l’on tire
\[
\resizebox{.96\linewidth}{!}{$\displaystyle \frac{\alpha}{\beta}=\frac{(\nu^2-1)\lambda\mu\Sic{h360a}-\nu\lambda(1-\mu)^2-\nu\mu(\lambda^2+1)\pm(\nu+1)(\lambda-1)(\mu-1)\sqrt{\lambda\mu\nu}}{(\nu^2+1)\lambda\mu-\nu(\lambda^2+\mu^2)}$}.
\]

Laquelle des deux racines faut-il choisir? Cela est facile à décider. Supposons d’abord, en effet, que $\lambda=\lambda_0$, $\mu=\mu_0$, $\nu=\nu_0$; $\lambda_0$, $\mu_0$ et $\nu_0$ étant tels que l’équation (1) admette une intégrale algébrique. Alors le choix de la racine se fera sans difficulté. On fera ensuite varier d’une façon continue $\lambda$, $\mu$, $\nu$ depuis les valeurs initiales $\lambda_0$, $\mu_0$, $\nu_0$ jusqu’à des valeurs quelconques, et l’on fera varier de même $\dfrac{\alpha}{\beta}$ d’une façon continue; nous ne serons donc jamais embarrassés pour savoir quelle est celle des deux valeurs de $\dfrac{\alpha}{\beta}$ qui convient.

Soient deux équations $\mathrm{E}$ et $\mathrm{E}'$ de la forme (1); supposons que, pour la première, les différences des racines des équations déterminantes relatives à $a_1$, $a_2$ et $\infty$ soient respectivement
\[
\rho_1,\quad \rho_2,\quad r,
\]
et que pour la seconde ces différences soient
\[
\rho'_1,\quad \rho'_2,\quad r'.
\]

Supposons que les quantités $\rho_1-\rho'_1$, $\rho_2-\rho'_2$, $r-r'$ soient des nombres entiers, alors $\lambda$, $\mu$, $\nu$ auront les mêmes valeurs pour les deux équations $\mathrm{E}$ et $\mathrm{E}'$. L’équation du second degré en $\dfrac{\alpha}{\beta}$ sera la même pour les deux équations différentielles $\mathrm{E}$ et $\mathrm{E}'$. Devra-t-on choisir la même racine?

\Folio{361}%
Remarquons que les deux racines de l’équation en $\dfrac{\alpha}{\beta}$ se permutent quand $\lambda$, $\mu$ ou $\nu$ décrit un contour simple autour du point zéro. On retombera donc d’une racine sur l’autre, ou bien on retombera sur la même racine selon que le nombre des contours simples décrits autour du point zéro soit par $\lambda$, soit par $\mu$, soit par $\nu$, sera impair ou pair.

Or quand $\lambda$ décrit un contour simple autour du point zéro, $\rho_1$ se change en $\rho_1+1$ ou $\rho_1-1$; quand $\mu$ tourne autour de zéro, $\rho_2$ se change en $\rho_2+1$ ou $\rho_2-1$; quand $\nu$ tourne autour de zéro, $r$ se change en $r+1$ ou $r-1$.

Donc on devra prendre pour $\dfrac{\alpha}{\beta}$ la même valeur ou deux valeurs différentes pour les deux équations $\mathrm{E}$ et $\mathrm{E}'$, selon que
\[
\rho_1-\rho'_1+\rho_2-\rho'_2+r-r'\equiv 0\pmod{2},
\]
ou
\[
\rho_1-\rho'_1+\rho_2-\rho'_2+r-r'\equiv 1\pmod{2}.
\]
Si donc $\rho_1-\rho'_1$, $\rho_2-\rho'_2$, $r-r'$ sont entiers et si la somme de ces entiers est paire, on pourra choisir deux intégrales de l’équation $\mathrm{E}$,
\[
\varphi(x)\quad\text{et}\quad f(x),
\]
et deux intégrales de l’équation $\mathrm{E}'$,
\[
\varphi'(x)\quad\text{et}\quad f'(x),
\]
telles que, quand $x$ décrit un contour fermé quelconque, les valeurs finales de $\varphi'(x)$ et $f'(x)$ s’expriment linéairement à l’aide des valeurs initiales de ces mêmes intégrales \emph{par la même formule} qui exprime les valeurs finales de $\varphi(x)$ et $f(x)$ en fonctions linéaires des valeurs initiales de ces mêmes intégrales.

\Stmt
\emph{Remarque.} --- D’après ce qui précède on aura toujours le moyen, quand l’équation (1) n’admet que deux points singuliers à distance finie, d’exprimer les valeurs finales des intégrales de cette équation en fonctions linéaires des valeurs initiales en supposant que $x$ ait décrit un contour fermé quelconque, et par conséquent \emph{de reconnaître si} ces intégrales sont algébriques.

\begin{headc}\textbf{Discussion.}\end{headc}

Supposons que les conditions de M. Fuchs soient remplies; on a
\[
\resizebox{.96\linewidth}{!}{$\displaystyle \lambda=\cos 2\pi\rho_1+i\sin 2\pi\rho_1,\qquad \mu=\cos 2\pi\rho_2+i\sin 2\pi\rho_2,\qquad \nu=\cos 2\pi r+i\sin 2\pi r$},
\]
\Folio{362}%
d’où
\[
\resizebox{.96\linewidth}{!}{$\displaystyle \frac{\alpha}{\beta}=\frac{\left(\nu+\frac{1}{\nu}\right)-\left(\mu+\frac{1}{\mu}\right)-\left(\lambda+\frac{1}{\lambda}\right)+2\pm\left(\sqrt{\nu}+\frac{1}{\sqrt{\nu}}\right)\left(\sqrt{\lambda}-\frac{1}{\sqrt{\lambda}}\right)\left(\sqrt{\mu}-\frac{1}{\sqrt{\mu}}\right)}{\left(\nu+\frac{1}{\nu}\right)-\left(\frac{\lambda}{\mu}+\frac{\mu}{\lambda}\right)}$}
\]
ou
\[
\resizebox{.96\linewidth}{!}{$\displaystyle \frac{\alpha}{\beta}=\frac{\cos 2\pi r-\cos 2\pi\rho_1-\cos 2\pi\rho_2+1\mp 4\cos\pi r\sin\pi\rho_1\sin\pi\rho_2}{\cos 2\pi r-\cos 2\pi(\rho_1-\rho_2)}$}.
\]

Dans cette formule, $\dfrac{\alpha}{\beta}$ s’exprime par une fonction monodrome de $\rho_1$, $\rho_2$ et $r$.

Donc, par raison de continuité, la racine qui conviendra à la question sera ou bien \emph{toujours} celle qui correspond au signe $+$, ou bien \emph{toujours} celle qui correspond au signe $-$. En prenant pour exemple une équation ayant une intégrale algébrique, on déciderait aisément lequel des deux signes on doit prendre.

Soit donc, par exemple,
\[
y=(x-a_1)^{\frac12-\frac{\rho_1}{2}}(x-a_2)^{\frac12-\frac{\rho_2}{2}}.
\]

Cette fonction satisfait à l’équation différentielle
\[
\begin{aligned}\frac{1}{y}\frac{d^2y}{dx^2}={}&\frac{\left(\frac12-\frac{\rho_1}{2}\right)\left(-\frac12-\frac{\rho_1}{2}\right)}{(x-a_1)^2}+\frac{2\left(\frac12-\frac{\rho_1}{2}\right)\left(\frac12-\frac{\rho_2}{2}\right)}{(x-a_1)(x-a_2)}\\&+\frac{\left(\frac12-\frac{\rho_2}{2}\right)\left(-\frac12-\frac{\rho_2}{2}\right)}{(x-a_2)^2}\end{aligned}
\]
et il est clair que la différence des racines de l’équation déterminante est ici :
\[
\begin{array}{ll}\text{pour}\ a_1,&\rho_1;\\ \text{pour}\ a_2,&\rho_2;\\ \text{pour}\ \infty,&1-\rho_1-\rho_2.\end{array}
\]

Posons donc $r=1-\rho_1-\rho_2$, il viendra
\[
\resizebox{.96\linewidth}{!}{$\displaystyle \frac{\alpha}{\beta}=\frac{\left\{\begin{gathered}(1-\cos 2\pi\rho_1)(1-\cos 2\pi\rho_2)-\sin 2\pi\rho_1\sin 2\pi\rho_2\\\mp[-\sin 2\pi\rho_1\sin 2\pi\rho_2+(1-\cos 2\pi\rho_1)(1-\cos 2\pi\rho_2)]\end{gathered}\right\}}{-2\sin 2\pi\rho_1\sin 2\pi\rho_2}$};
\]
or il est clair que, dans le cas particulier qui nous occupe, on doit avoir $\dfrac{\alpha}{\beta}=0$; donc toutes les fois que
\[
r=1-\rho_1-\rho_2,
\]
c’est le signe $-$ qu’on doit prendre; et par raison de continuité, c’est le signe $-$ qu’on doit prendre, quels que soient $r$, $\rho_1$ et $\rho_2$.

Donc, quels que soient $r$, $\rho_1$ et $\rho_2$, on a
\[
\frac{\alpha}{\beta}=\frac{\cos 2\pi r-\cos 2\pi\rho_1-\cos 2\pi\rho_2+1-4\cos\pi r\sin\pi\rho_1\sin\pi\rho_2}{\cos 2\pi r-\cos 2\pi(\rho_1-\rho_2)}.
\]

\Folio{363}%
Si les conditions de M. Fuchs sont remplies, cette valeur est réelle.

Supposons en particulier
\[
\rho_2=\frac12,
\]
il vient
\[
\frac{\alpha}{\beta}=\frac{\cos 2\pi r-\cos 2\pi\rho_1+2-4\cos\pi r\sin\pi\rho_1}{\cos 2\pi r+\cos 2\pi\rho_1}.
\]

Ne supposons plus
\[
\rho_2=\frac12
\]
et revenons à l’expression générale; nous verrons qu’elle peut se simplifier et se mettre sous la forme suivante :
\[
\frac{\alpha}{\beta}=\frac{\cos\frac{\pi}{2}(\rho_1+\rho_2-r)\cos\frac{\pi}{2}(\rho_1+\rho_2+r)}{\cos\frac{\pi}{2}(\rho_1-\rho_2+r)\cos\frac{\pi}{2}(\rho_1-\rho_2-r)}
\]
ou bien encore
\[
\frac{\alpha}{\beta}=\frac{\cos\pi r+\cos\pi(\rho_1+\rho_2)}{\cos\pi r+\cos\pi(\rho_1-\rho_2)}.
\]

Soient en général $\varphi(x)$ et $f(x)$ deux intégrales d’une équation du second ordre. Quand $x$ décrit un certain contour fermé, les valeurs finales de ces intégrales sont données en fonctions linéaires des valeurs initiales par des formules
\[
\begin{aligned}\mathrm{A}\varphi(x)+\mathrm{B}f(x),\\ \mathrm{C}\varphi(x)+\mathrm{D}f(x).\end{aligned}
\]

En général, on ne sait pas calculer $\mathrm{A}$, $\mathrm{B}$, $\mathrm{C}$, $\mathrm{D}$. Mais si le contour fermé ne contient qu’un seul point singulier, on saura toujours trouver les racines de l’équation en $\omega$ :
\[
(\mathrm{A}-\omega)(\mathrm{D}-\omega)-\mathrm{BC}=0.
\]

On ne peut plus le faire, en général, quand le contour contient plus d’un point singulier.

Cependant, on vient de le voir, s’il n’y a que deux points singuliers à distance finie, on pourra toujours faire ce calcul, quel que soit le contour considéré; on pourra même, en faisant attention au choix des intégrales $\varphi(x)$ et $f(x)$, calculer les coefficients $\mathrm{A}$, $\mathrm{B}$, $\mathrm{C}$, $\mathrm{D}$ eux-mêmes.

Cette circonstance va nous permettre de discuter plus complètement, dans ce cas particulier, le théorème de M. Fuchs.

\Folio{364}%
Supposons, pour fixer les idées,
\[
\rho_1=\frac14,\qquad \rho_2=\frac12,\qquad r=\frac16;
\]
$x$ ne changera pas quand on changera
\[
z\quad\text{en}\quad iz,
\]
ou
\[
\frac{z-\alpha}{z-\beta}\quad\text{en}\quad -\frac{z-\alpha}{z-\beta},
\]
ou
\[
\frac{z-\gamma}{z-\delta}\quad\text{en}\quad e^{\frac{2i\pi}{6}}\frac{z-\gamma}{z-\delta}.
\]

Le premier de ces changements nous l’appellerons l’opération $\mathrm{L}$, le second l’opération $\mathrm{M}$, le troisième l’opération $\mathrm{N}$, et nous désignerons, par exemple, l’opération complexe qui consiste à faire $l$ fois l’opération $\mathrm{L}$, puis $m$ fois l’opération $\mathrm{M}$, puis $n$ fois l’opération $\mathrm{N}$, puis de nouveau $l_1$ fois l’opération $\mathrm{L}$, par la notation
\[
\mathrm{L}^l\mathrm{M}^m\mathrm{N}^n\mathrm{L}^{l_1}.
\]

On aura
\[
\frac{\alpha}{\beta}=\frac{\sqrt{3}-\sqrt{2}}{\sqrt{3}+\sqrt{2}},
\]
$\dfrac{\alpha}{\beta}$ est donc positif; on verrait aisément que $\dfrac{\gamma}{\alpha}$ a pour argument $\dfrac{\pi}{4}$.

Je suppose maintenant que, sur le plan représentatif des $x$, on fasse deux coupures en ligne droite, l’une de $a_1$ à $a_2$, l’autre de $a_2$ à l’infini. Supposons $a_1$ et $a_2$ réels. Supposons que les intégrales $\varphi(x)$ et $f(x)$ aient été choisies de telle sorte que si
\[
\frac{\varphi(x)}{f(x)}=z,
\]
$z=0$ pour $x=a_1$ et $z=1$ pour $x=a_2$ ou $\alpha=1$.

Toutes ces suppositions peuvent toujours être faites.

Quand $x$ suivra la coupure de $a_1$ à $a_2$ d’un certain côté de cette coupure, du côté que nous appellerons $\mathrm{A}$, $\varphi(x)$ et $f(x)$ resteront réels et par conséquent $z$ sera réel et variera en ligne droite de $0$ à $\alpha$, c’est-à-dire de $0$ à $1$. Quand $x$ suivra cette même coupure de l’autre côté, l’argument de
\[
\frac{\varphi(x)}{f(x)}=z,
\]
expression qui contient en facteur
\[
(x-a_1)^{\frac14},
\]
\Folio{365}%
sera constant et égal à $\dfrac{\pi}{2}$; $z$ variera donc de $0$ à $\alpha\sqrt{-1}$ ou de $0$ à $\sqrt{-1}$.

Quand $x$ suivra la coupure de $a_2$ à l’infini du côté $\alpha$\Slp{h365a} de cette coupure, l’argument de
\[
\frac{z-\alpha}{z-\beta},
\]
qui était zéro quand $x$ suivait du côté $\mathrm{A}$ la coupure $a_1a_2$, devient $\dfrac{\pi}{2}$, puisque l’expression
\[
\frac{z-\alpha}{z-\beta}
\]
contient $(x-a_2)^{\frac12}$ en facteur et que, quand en suivant la droite $a_1a_2\infty$, on dépasse le point $a_2$, on voit l’argument de $(x-a_2)$ augmenter de $\pi$.

Quand $x$ décrira cette coupure $a_2\infty$, $z$ décrira donc dans son plan un arc du cercle décrit sur $\alpha\beta$ comme diamètre, arc allant de $\alpha$ à $\beta$.

On démontrerait de même que, quand $x$ décrit cette même coupure de l’autre côté, $z$ suit un arc du cercle décrit sur $\alpha\sqrt{-1}$, $\beta\sqrt{-1}$ comme diamètre, arc allant de $\alpha\sqrt{-1}$ à $\gamma$.

Il en résulte que, si \emph{$x$ décrit tout son plan sans franchir aucune coupure, $z$ restera à l’intérieur du quadrilatère mixtiligne $\alpha\mathrm{o}\alpha'\gamma$.}

\begin{center}
{\small Fig. 2.}\par\nobreak\smallskip
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round,font=\small]
\draw[thin] (-3.38,0)--(3.38,0) (0,-3.38)--(0,3.38)
(-2.28,-2.28)--(2.73,2.73) (-2.28,2.28)--(2.28,-2.28);
\draw[semithick] (0,0) circle[radius=2.55];
\draw[semithick] (4.38,3.606)--(4.417,3.606);
\draw[semithick] (4.417,3.606) arc[start angle=90,end angle=195,radius=3.606];
\foreach \rot in {90,180,270}{
\begin{scope}[rotate=\rot]
\draw[semithick] (4.417,0) ++(165:3.606) arc[start angle=165,end angle=195,radius=3.606];
\end{scope}
}
\fill (0,0) circle[radius=1.05pt];
\node[below right,inner sep=2pt] at (0,0) {$\mathrm{o}$};
\node[below left] at (-2.55,0) {$\mathrm{H}$};
\node[below right] at (2.55,0) {$\mathrm{H}'$};
\node[below right,inner sep=1.2pt] at (.81,0) {$\alpha$};
\node[above right,inner sep=1.8pt] at (0,.81) {$\alpha'$};
\node[below left,inner sep=1.2pt] at (-.81,0) {$\alpha_1$};
\node[below right,inner sep=1.8pt] at (0,-.81) {$\alpha'_1$};
\node[right,inner sep=2pt] at (.934,.934) {$\gamma$};
\node[below right,inner sep=1.5pt] at (.934,-.934) {$\gamma_1$};
\node[below left,inner sep=1.5pt] at (-.934,-.934) {$\gamma_2$};
\node[left,inner sep=1.5pt] at (-.934,.934) {$\gamma_3$};
\node[below,inner sep=2pt] at (3.483,3.483) {$\delta$};
\end{tikzpicture}
\end{center}

Dans la figure 2, $\alpha$ représente la quantité imaginaire $\alpha$; $\alpha'$, $\alpha_1$, $\alpha'_1$ représentent les quantités $\alpha\sqrt{-1}$, $-\alpha$, $-\alpha\sqrt{-1}$; $\gamma$, $\gamma_1$, $\gamma_2$, $\gamma_3$ représentent $\gamma$, $-\gamma\sqrt{-1}$, $-\gamma$, $\gamma\sqrt{-1}$.

Le cercle $\gamma_1\alpha\gamma\delta$ est le cercle décrit sur $\alpha\beta$ comme diamètre. Permettons
\Folio{366}%
maintenant à $x$ de franchir la coupure $a_1a_2$; alors, pour voir la région où $z$ restera confiné, appliquons au polygone $\alpha\mathrm{o}\alpha'\gamma$ les opérations
\[
\mathrm{L},\quad \mathrm{L}^2,\quad \mathrm{L}^3
\]
et nous obtiendrons le quadrilatère curviligne
\[
\gamma\gamma_1\gamma_2\gamma_3;
\]
les cercles qui le forment se coupent aux sommets du quadrilatère sous des angles de $60^\circ$.

Du point $\mathrm{O}$ comme centre décrivons un cercle $\mathrm{HH}'$ coupant orthogonalement le cercle $\alpha\gamma\delta$.

Ce cercle n’est pas altéré par les opérations $\mathrm{L}$, $\mathrm{M}$, $\mathrm{N}$.

Or le quadrilatère $\gamma\gamma_1\gamma_2\gamma_3$ est tout entier intérieur à ce cercle. Si $x$ décrit dans son plan un contour quelconque, $z$ reste dans ce quadrilatère ou dans le transformé de ce quadrilatère par une des opérations combinées à l’aide de $\mathrm{L}$, $\mathrm{M}$, $\mathrm{N}$. Or tous ces transformés sont intérieurs au cercle $\mathrm{HH}'$, puisque le transformé d’un point intérieur à ce cercle est intérieur à ce cercle. \emph{Donc, quel que soit le contour décrit par $x$ dans son plan, $z$ ne pourra jamais sortir du cercle $\mathrm{HH}'$.}

Une autre remarque, c’est que tous les transformés des cercles $\gamma\gamma_1$, $\gamma_1\gamma_2$, $\gamma_2$, $\gamma_3$\Sic{h366a}, $\ldots$ par une opération quelconque combinée à l’aide de $\mathrm{L}$, $\mathrm{M}$, $\mathrm{N}$ coupent orthogonalement le cercle $\mathrm{HH}'$.

Cela posé, je suppose que l’on permette à $x$ de franchir un plus grand nombre de coupures; alors, la région décrite par $z$ ira en s’étendant de plus en plus. Pour s’en rendre compte, il faut ajouter au quadrilatère $\gamma\gamma_1\gamma_2\gamma_3$ un certain nombre de ces transformés obtenus par les opérations $\mathrm{L}$, $\mathrm{M}$, $\mathrm{N}$ répétées un certain nombre de fois.

Quelques définitions d’abord : J’appellerai \emph{conjugué} d’un point $a$ le point $a_1$ qui sera le pied de la perpendiculaire abaissée du point $a$ sur la polaire du point $a$ par rapport au cercle $\mathrm{HH}'$.

J’appelle opération $\mathrm{S}$ par rapport au point $a$ l’opération qui consiste à changer
\[
\frac{z-a}{z-a_1}\quad\text{en}\quad e^{\frac{2i\pi}{6}}\frac{z-a}{z-a_1}.
\]

Si $a$ est le transformé de $\gamma$ par une opération combinée à l’aide de $\mathrm{L}$, $\mathrm{M}$, $\mathrm{N}$, l’opération $\mathrm{S}$ sera une des opérations combinées à l’aide de $\mathrm{L}$, $\mathrm{M}$, $\mathrm{N}$.

J’appelle quadrilatères $\mathrm{Q}$ les différents quadrilatères curvilignes qui sont les
\Folio{367}%
transformés du quadrilatère $\gamma\gamma_1\gamma_2\gamma_3$ par une opération combinée à l’aide de $\mathrm{L}$, $\mathrm{M}$, $\mathrm{N}$.

Considérons un polygone curviligne $\mathrm{P}$ quelconque susceptible d’être décomposé en un certain nombre de quadrilatères $\mathrm{Q}$. J’applique aux différents quadrilatères $\mathrm{Q}$ qui composent ce polygone les opérations $\mathrm{S}$, $\mathrm{S}^2$, $\mathrm{S}^3$, $\mathrm{S}^4$, $\mathrm{S}^5$ par rapport à chacun de leurs sommets; sauf pour les quadrilatères qui ont un sommet sur le périmètre du polygone, ces opérations ne feront que reproduire des quadrilatères $\mathrm{Q}$ faisant déjà partie du polygone $\mathrm{P}$. Mais, appliquées aux quadrilatères qui ont un sommet sur le périmètre du polygone, ces opérations conduisent à des quadrilatères nouveaux, que \emph{j’annexerai} au polygone $\mathrm{P}$ de façon à former un polygone plus grand $\mathrm{P}'$. \emph{Cette transformation de $\mathrm{P}$ en $\mathrm{P}'$ s’appellera l’opération $\mathrm{T}$.}

Cela posé, appliquons l’opération $\mathrm{T}$ au quadrilatère $\gamma\gamma_1\gamma_2\gamma_3$, j’obtiendrai un premier polygone $\mathrm{P}_1$; j’applique de nouveau l’opération $\mathrm{T}$ à ce polygone et j’obtiens un second polygone $\mathrm{P}_2$, puis un troisième $\mathrm{P}_3$, etc. Les polygones $\mathrm{P}_m$ sont des régions que $z$ peut parcourir sans qu’on fasse franchir à $x$ des coupures en nombre infini.

Je dis que le polygone $\mathrm{P}_1$ a ses angles égaux à $60^\circ$ ou à $120^\circ$. En effet, considérons la figure 3 qui représente grossièrement la décomposition du polygone $\mathrm{P}_1$ en quadrilatères $\mathrm{Q}$.
\begin{center}
{\small Fig. 3.}\par\nobreak\smallskip
\begin{tikzpicture}[x=1.43cm,y=1.43cm,line cap=round,line join=round,
every node/.style={inner sep=1.7pt,font=\scriptsize}]
\draw (-1,-1) rectangle (1,1);
\draw (1,1)--(1.76,1)--(2.02,.65)--(1.57,.49)--(1,1)--(1.29,1.77)--(1.87,1.69)--(1.76,1);
\draw (1.57,.49)--(1.57,-.49)--(2.02,-.74)--(1.57,-1)--(1,-1)--(1.57,-.49);
\draw (1,-1)--(1,-1.56)--(1.79,-1.86)--(1.57,-1);
\draw (1,-1)--(.43,-1.56)--(.65,-2.03)--(1,-1.56);
\draw (.43,-1.56)--(-.43,-1.56)--(-.68,-2.03)--(-1,-1.56)--(-1,-1)--(-.43,-1.56);
\draw (-1,-1.56)--(-1.9,-1.79)--(-1.63,-1)--(-1,-1);
\draw (-1,-1)--(-1.61,-.43)--(-2.04,-.7)--(-1.63,-1);
\draw (-1.61,-.43)--(-1.61,.47)--(-2.04,.74)--(-1.58,1)--(-1,1)--(-1.61,.47);
\draw (-1.58,1)--(-1.9,1.9)--(-1,1.63)--(-1,1);
\draw (-1,1.63)--(-.70,2.08)--(-.41,1.59)--(-1,1);
\draw (-.41,1.59)--(.43,1.59)--(.99,2.08)--(1.29,1.77)
(1,1)--(.43,1.59);
\node[right] at (1.87,1.69) {$\mathrm{A}_1$};
\node[right] at (2.02,.65) {$\mathrm{A}_2$};
\node[right] at (2.02,-.74) {$\mathrm{A}_3$};
\node[right] at (1.79,-1.86) {$\mathrm{A}_4$};
\node[below] at (.65,-2.03) {$\mathrm{A}_5$};
\node[below] at (-.68,-2.03) {$\mathrm{A}_6$};
\node[below left] at (-1.90,-1.79) {$\mathrm{A}_7$};
\node[left] at (-2.04,-.70) {$\mathrm{A}_8$};
\node[left] at (-2.04,.74) {$\mathrm{A}_9$};
\node[above left] at (-1.90,1.90) {$\mathrm{A}_{10}$};
\node[above] at (-.70,2.08) {$\mathrm{A}_{11}$};
\node[above] at (.99,2.08) {$\mathrm{A}_{12}$};
\node[right] at (1.76,1) {$\mathrm{B}_1$};
\node[right] at (1.57,.49) {$\mathrm{B}_2$};
\node[above right] at (1.57,-.49) {$\mathrm{B}_3$};
\node[below right] at (1.57,-1) {$\mathrm{B}_4$};
\node[below right] at (1,-1.56) {$\mathrm{B}_5$};
\node[below left] at (.43,-1.56) {$\mathrm{B}_6$};
\node[below right] at (-.43,-1.56) {$\mathrm{B}_7$};
\node[below left] at (-1,-1.56) {$\mathrm{B}_8$};
\node[below left] at (-1.63,-1) {$\mathrm{B}_9$};
\node[above left] at (-1.61,-.43) {$\mathrm{B}_{10}$};
\node[below left] at (-1.61,.47) {$\mathrm{B}_{11}$};
\node[above left] at (-1.58,1) {$\mathrm{B}_{12}$};
\node[above left] at (-1,1.63) {$\mathrm{B}_{13}$};
\node[above right] at (-.41,1.59) {$\mathrm{B}_{14}$};
\node[above left] at (.43,1.59) {$\mathrm{B}_{15}$};
\node[above right] at (1.29,1.77) {$\mathrm{B}_{16}$};
\end{tikzpicture}
\end{center}
Sur cette figure, les arcs de cercle ont été remplacés par des droites. Comme les quadrilatères $\mathrm{Q}$ ont tous leurs angles égaux à $60^\circ$, on voit que les angles du polygone $\mathrm{P}_1$ :
\[
\mathrm{A}_1,\quad \mathrm{A}_2,\quad \ldots,\quad \mathrm{A}_{12}\quad\text{sont de}\quad 60^\circ
\]
et
\[
\mathrm{B}_1,\quad \mathrm{B}_2,\quad \ldots,\quad \mathrm{B}_{16}\quad\text{sont de}\quad 120^\circ.
\]

\begin{flushright}C. Q. F. D.\end{flushright}

De plus, on n’a jamais deux angles de $60^\circ$ de suite. Passons au polygone $\mathrm{P}_2$.

\Folio{368}%
Sur les figures 4 et 5, les angles marqués $\mathrm{A}$ sont de $60^\circ$, les angles marqués $\mathrm{B}$ de $120^\circ$.

En général, les quadrilatères \emph{annexés} au polygone $\mathrm{P}_1$ se divisent en deux catégories : 1\textsuperscript{o} ceux qui n’ont qu’un sommet commun avec $\mathrm{P}_1$ et trois avec $\mathrm{P}_2$; en ces trois sommets, les angles de $\mathrm{P}_2$ sont un de $60^\circ$ et deux de $120^\circ$; 2\textsuperscript{o} ceux qui ont deux sommets communs avec $\mathrm{P}_1$ et deux avec $\mathrm{P}_2$; les deux angles correspondants de $\mathrm{P}_2$ sont de $120^\circ$.

Sur les figures 4 et 5 les traits pleins représentent une portion du polygone $\mathrm{P}_1$ partagé en quadrilatères $\mathrm{Q}$, et les quadrilatères en pointillé sont ceux qu’on doit \emph{annexer} au polygone $\mathrm{P}_1$ pour former le polygone $\mathrm{P}_2$. Sur la figure à gauche on envisage une portion du périmètre de $\mathrm{P}_1$ où un angle de $120^\circ$ succède à un angle de $60^\circ$, sur la figure à droite une portion de ce périmètre où deux angles de $120^\circ$ se succèdent. On voit, à la seule inspection des figures, que les angles du polygone $\mathrm{P}_2$ sont encore de $60^\circ$ et de $120^\circ$.
\begin{center}
\begin{minipage}[t]{.46\linewidth}\centering
{\small Fig. 4.}\par\nobreak\smallskip
\begin{tikzpicture}[x=.010cm,y=-.010cm,line cap=round,
every node/.style={inner sep=1pt,font=\scriptsize}]
\draw (182,343)--(184,244)--(338,259)--(286,374) (338,259)--(402,365);
\draw[densely dotted] (184,244)--(60,231)--(60,156)--(187,124)--(184,244)
--(271,156)--(338,259)--(338,190)--(376,157)--(391,210)--(338,259)
--(485,272)--(500,233)--(391,210) (485,272)--(466,326)
(187,124)--(260,101)--(271,156)--(338,190)
(60,231)--(59,328)--(184,244)
(59,328)--(92,374)--(92,433)--(150,433);
\node[above left] at (60,156) {A};
\node[above left] at (187,124) {B};
\node[above] at (260,101) {A};
\node[above right] at (271,156) {B};
\node[above left] at (338,190) {B};
\node[above right] at (376,157) {A};
\node[above right] at (391,210) {B};
\node[above right] at (500,233) {A};
\node[right] at (485,272) {B};
\node[left] at (60,231) {B};
\node[left] at (59,328) {A};
\node[right] at (92,374) {B};
\node[left] at (92,433) {A};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[t]{.53\linewidth}\centering
{\small Fig. 5.}\par\nobreak\smallskip
\begin{tikzpicture}[x=.0084cm,y=-.0084cm,line cap=round,
every node/.style={inner sep=1pt,font=\scriptsize}]
\draw (766,432)--(769,355)--(894,274)--(1104,314)--(1015,443)
(894,274)--(899,403) (1104,314)--(1193,443);
\draw[densely dotted] (769,355)--(723,305)--(772,252)--(894,274)
--(887,118)--(775,139)--(772,252)
(887,118)--(1005,97)--(1034,183)--(894,274)
(1034,183)--(1098,216)--(1104,314)--(1207,225)--(1154,183)--(1098,216)
(1207,225)--(1278,251)--(1278,340)--(1104,314)
(1278,340)--(1337,389)--(1285,440);
\node[above left] at (775,139) {A};
\node[above] at (887,118) {B};
\node[above] at (1005,97) {A};
\node[above right] at (1034,183) {B};
\node[above] at (1098,216) {B};
\node[above] at (1154,183) {A};
\node[above right] at (1207,225) {B};
\node[above right] at (1278,251) {A};
\node[right] at (1278,340) {B};
\node[right] at (1337,389) {A};
\node[above left] at (772,252) {B};
\node[left] at (723,305) {A};
\end{tikzpicture}
\end{minipage}
\end{center}

On démontrerait de la même façon qu’il en est de même des angles du polygone $\mathrm{P}_3$, et en général du polygone $\mathrm{P}_m$.

\Stmt
\emph{Conséquence.} --- Les polygones $\mathrm{P}_m$ sont des polygones curvilignes dont les côtés sont formés par les arcs de certains cercles qui coupent orthogonalement le cercle $\mathrm{HH}'$, et dont les angles sont tous saillants.

Ces préliminaires établis, nous pouvons nous poser maintenant la question suivante :

La fonction
\[
x=\Theta(z),
\]
qui, nous l’avons vu, \emph{n’existe pas} quand le module de $z$ est plus grand que $\mathrm{OH}$, reste-t-elle méromorphe quand le module de $z$ est plus petit que $\mathrm{OH}$?

Pour résoudre cette question, reportons-nous à ce qui a été dit dans la
\Folio{369}%
Note VI\footnote{
\textsc{Note VI.} --- On peut se rendre compte de la manière suivante de l’insuffisance de la démonstration de M. Fuchs. Je suppose que, sur la sphère représentative des $x$, je joigne chaque point singulier au point $\infty$ par une coupure. Si l’on fait décrire à $x$ un chemin qui soit assujetti à ne pas traverser les diverses coupures plus de $m$ fois, le point représentatif de $z$ décrira un chemin qui sera assujetti à rester dans une certaine région $\mathrm{R}_m$ de la sphère. Quand $m$ va augmenter, la région $\mathrm{R}_m$ va s’étendre de plus en plus.
\par
Si, en s’étendant, la région $\mathrm{R}_m$ arrive à se recouvrir en partie elle-même, de telle sorte que le point représentatif de $z$ puisse venir de deux manières différentes en un certain point de la sphère, il est clair que $x$ ne sera pas fonction monodrome de $z$; si, au contraire, cela ne peut avoir lieu, $x$ sera monodrome en $z$.
\par
Or on peut concevoir de deux manières différentes que la région $\mathrm{R}_m$ se recouvre en partie elle-même, comme l’indiquent les figures qui suivent.
\begin{center}
{\small Fig. 6.}\par\nobreak\smallskip
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
\def\ExtraitLeftBand{(-2,.82) .. controls (-.56,.86) and (.46,.71) .. (.46,.18)
.. controls (.46,-.45) and (-.58,-.91) .. (-2,-1.55)}
\def\ExtraitRightBand{(2,1.03) .. controls (.41,1.09) and (-.49,.62) .. (-.49,-.04)
.. controls (-.49,-.54) and (.80,-1.07) .. (2,-.89)}
\begin{scope}
\clip (0,0) circle[radius=1.62];
\begin{scope}
\clip \ExtraitLeftBand --cycle;
\foreach \u in {-4,-3.85,...,4}{\draw[thin] (\u,-2)--++(3.05,4);}
\end{scope}
\begin{scope}
\clip \ExtraitRightBand --cycle;
\foreach \u in {-4,-3.85,...,4}{\draw[thin] (\u,-2)--++(-3.05,4);}
\end{scope}
\draw \ExtraitLeftBand;
\draw \ExtraitRightBand;
\end{scope}
\draw (0,0) circle[radius=1.62];
\begin{scope}[xshift=4.8cm]
\begin{scope}
\clip (0,0) circle[radius=1.62];
\begin{scope}
\clip (-2,.94)--(2,.88)--(2,-.92)--(-2,-.83)--cycle;
\foreach \u in {-4,-3.85,...,4}{\draw[thin] (\u,-2)--++(3.05,4);}
\end{scope}
\draw (-2,.94)--(2,.88) (2,-.92)--(-2,-.83);
\end{scope}
\draw (0,0) circle[radius=1.62];
\end{scope}
\end{tikzpicture}
\end{center}

\begin{center}
{\small Fig. 7.}\par\nobreak\smallskip
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
\draw (0,0) circle[radius=1.62] (4.8,0) circle[radius=1.62];
\def\ExtraitRing{(.03,.54) .. controls (-.99,1.06) and (-1.30,-.46) .. (-.14,-.77)
.. controls (1.14,-1.11) and (1.70,-.34) .. (1.14,.36)
.. controls (.91,.66) and (.32,.90) .. (.03,.54)
.. controls (-.30,.26) and (-.22,-.28) .. (.23,-.17)
.. controls (.68,-.08) and (.48,.34) .. (.03,.54)}
\begin{scope}
\clip \ExtraitRing;
\foreach \u in {-3,-2.85,...,3}{\draw[thin] (\u,-1.35)--++(1.4,2.7);}
\end{scope}
\begin{scope}
\clip (.03,.54) .. controls (-.30,.26) and (-.22,-.28) .. (.23,-.17)
.. controls (.68,-.08) and (.48,.34) .. (.03,.54);
\foreach \v in {-.3,-.17,...,.65}{\draw[thin] (-.45,\v)--++(1,.17);}
\end{scope}
\draw \ExtraitRing;
\end{tikzpicture}
\end{center}
\par
Dans ces figures, les deux cercles représentent les deux hémisphères; les parties restées en blanc sont les portions de la sphère qui ne font pas partie de la région $\mathrm{R}_m$; la région $\mathrm{R}$ est couverte de hachures et l’on observe deux couches de hachures dans les portions de la sphère où la région $\mathrm{R}_m$ se recouvre elle-même.
\par
M. Fuchs a démontré que la région $\mathrm{R}_m$ ne peut pas se recouvrir partiellement elle-même \emph{de la première manière}, puisqu’il a fait voir que, quand $z$ décrit \emph{dans l’intérieur de la région} $\mathrm{R}_m$ un cercle infiniment petit, $x$ revient à la même valeur.
\par
\emph{Mais il n’a pas démontré que la région $\mathrm{R}_m$ ne peut pas se recouvrir partiellement elle-même de la seconde manière.}}. On se rappelle qu’on a considéré, dans cette Note, certaines régions $\mathrm{R}_m$ et j’ai montré que la condition pour que $x$ reste monodrome en $z$, c’est que cette région $\mathrm{R}_m$ n’arrive jamais à se recouvrir partiellement elle-même.

Nous avons vu en outre que cette région $\mathrm{R}_m$ peut se recouvrir partiellement elle-même de deux manières différentes; ou bien en laissant tout le reste de la sphère d’un même côté de son contour, ou bien en formant une sorte d’anneau de telle façon que la portion de la sphère qui ne fait pas partie de $\mathrm{R}_m$ soit divisée en deux régions bien distinctes et qu’on ne puisse aller de l’une à l’autre sans traverser $\mathrm{R}_m$.

\Folio{370}%
La démonstration de M. Fuchs signifie, je le rappelle, que la région $\mathrm{R}_m$ ne peut se recouvrir elle-même de la première manière. Cherchons donc si elle peut se recouvrir elle-même de la seconde manière.

Or ici les régions $\mathrm{R}_m$ sont représentées par les polygones $\mathrm{P}_m$, ou du moins les polygones $\mathrm{P}_m$ peuvent jouer dans la démonstration identiquement le même rôle.

Considérons la sphère qui a pour grand cercle le cercle $\mathrm{HH}'$, projetons \emph{stéréographiquement} la figure qui est dans le plan de ce grand cercle sur cette sphère. Les polygones $\mathrm{P}_m$ vont se projeter suivant des polygones curvilignes sphériques $\mathrm{H}_m$ dont les côtés seront des petits cercles coupant orthogonalement $\mathrm{HH}'$ et par conséquent situés dans des plans perpendiculaires à celui de ce grand cercle et dont les angles seront tous saillants.

Projetons encore la figure \emph{orthogonalement} sur le plan de ce grand cercle $\mathrm{HH}'$; les polygones $\mathrm{H}_m$ vont se projeter suivant des polygones rectilignes $\mathrm{K}_m$ dont les angles seront tous saillants.

Or il est clair qu’un polygone rectiligne dont tous les angles sont saillants ne peut se recouvrir partiellement de la seconde manière.

Donc ni les polygones $\mathrm{K}_m$, ni par conséquent les polygones $\mathrm{P}_m$, ne peuvent se recouvrir partiellement de la seconde manière.

Donc $x$ est méromorphe en $z$ dans l’intérieur des polygones $\mathrm{P}_m$.

Mais quand $m$ tend vers l’infini, les polygones $\mathrm{P}_m$ se rapprochent de plus en plus du cercle $\mathrm{HH}'$. En effet, si cela n’était pas, quand $m$ tend vers l’infini le polygone $\mathrm{P}_m$ tendrait vers un certain contour $\mathrm{P}$ qui devrait être un contour fermé sans point double et reproductible par toutes les opérations combinées à l’aide de $\mathrm{L}$, $\mathrm{M}$, $\mathrm{N}$, ce qui n’est possible que du cercle $\mathrm{HH}'$.

\emph{Donc $x$ est méromorphe en $z$ dans l’intérieur du cercle $\mathrm{HH}'$.}

La fonction $x$, nous l’avons vu, n’existe pas dans toute l’étendue du plan, de sorte qu’on ne peut pas dire positivement que ce soit une \emph{fonction analytique} de $z$; mais c’est une \emph{fonction parfaitement déterminée} de cette variable. C’est ainsi qu’on doit entendre \emph{dans ce cas} le théorème de M. Fuchs, et cela d’ailleurs suffit pour les conséquences que ce géomètre en tire.

Faisons quelques remarques sur la fonction $x$.

D’abord elle peut être représentée par une série convergente : $\dfrac{1}{x-\lambda}$ est en effet, si $\lambda$ est convenablement choisi, une fonction méromorphe de $z$ qui reste finie tout le long du périmètre du quadrilatère $\gamma\gamma_1\gamma_2\gamma_3$, et par conséquent tout
\Folio{371}%
le long du périmètre du polygone $\mathrm{P}_m$. De plus, quand $m$ tend vers l’infini, le périmètre de ce polygone reste fini.

Donc l’intégrale [de Cauchy]
\[
\int\frac{d\zeta}{(x-\lambda)(z-\zeta)}
\]
prise le long du polygone $\mathrm{P}_m$ reste finie quand $m$ tend vers l’infini.

Or cette intégrale est égale d’une part à une série convergente ordonnée suivant les puissances de $z$; d’autre part à $-f(z)$ plus une série de termes en
\[
\frac{\mathrm{A}}{z-a}
\]
faciles à former. En effet, soit $a$ l’un des infinis de la fonction $\dfrac{1}{x-\lambda}$; nous aurons un terme en
\[
\frac{1}{z-a}.
\]

Supposons que l’on sache que $x$ ne change pas quand on change
\[
z\quad\text{en}\quad\frac{hz+k}{h'z+k'},
\]
alors nous aurons un autre infini
\[
z=-\frac{k-ak'}{h-ah'}
\]
avec le résidu
\[
\frac{k'h-h'k}{(h-ah')^2},
\]
ce qui nous donne le terme
\[
\frac{k'h-h'k}{(h-ah')^2}\frac{1}{z+\dfrac{k-ak'}{h-ah'}}.
\]

La somme de tous ces termes diminuée de $f(z)$ et multipliée par $2i\pi$ représente l’intégrale considérée. Bien entendu, on ne doit prendre que les termes relatifs aux infinis situés à l’intérieur de $\mathrm{P}_m$.

On a alors
\[
f(z)=\sum\frac{\mathrm{A}}{z-a}+\varphi(z),
\]
$\varphi(z)$ étant holomorphe en $z$; quand $m$ tend vers l’infini, $\varphi(z)$ qui est égal à l’intégrale divisée par $2i\pi$ tend vers une limite finie, en même temps que $\displaystyle\sum\frac{\mathrm{A}}{z-a}$ devient une série infinie. Cette série infinie est donc convergente.

\Folio{372}%
\emph{Donc $f(z)$ peut se mettre sous la forme suivante :
\[
\sum\frac{\mathrm{A}}{z-a}+\varphi(z),
\]
où $\varphi(z)$ est holomorphe dans l’intérieur du cercle $\mathrm{HH}'$ et où $\displaystyle\sum\frac{\mathrm{A}}{z-a}$ est une série convergente dont le terme général est facile à former.}

Une autre remarque : Soit une équation différentielle
\[
\frac{d^2y}{dx^2}=y\left[\frac{\mathrm{A}_1}{(x-a_1)^2}+\frac{2\mathrm{B}+2}{(x-a_1)(x-a_2)}+\frac{\mathrm{A}_2}{(x-a_2)^2}\right]
\]
telle que
\[
\rho_1=1+\frac14,\qquad \rho_2=1+\frac12,\qquad r=2+\frac16,
\]
par exemple.

Pour ne pas confondre la variable $x$ qui entre dans cette nouvelle équation avec celle qui entrait dans l’ancienne, appelons-là $x_1$, mais continuons à poser
\[
z=\frac{\varphi_1(x_1)}{f_1(x_1)},
\]
$\varphi_1(x_1)$ et $f_1(x_1)$ étant des intégrales convenablement choisies de la nouvelle équation; $z$ sera une fonction de $x_1$ qui aura une infinité de valeurs, mais on les obtiendra toutes en appliquant à l’une d’elles toutes les opérations combinées à l’aide de $\mathrm{L}$, $\mathrm{M}$, $\mathrm{N}$ (\emph{voir} p.~364); or $x$ est une fonction monodrome de $z$ qui ne change pas quand on applique à cette variable l’une de ces opérations. \emph{Donc $x$ est monodrome en $x_1$; seulement, ici encore, $x$ n’existe pas pour toutes les valeurs de $x_1$; cette fonction n’existe que pour les valeurs de $x_1$ telles que $z$ soit à l’intérieur du cercle $\mathrm{HH}'$.}

\begin{headc}\textbf{Dernières remarques.}\end{headc}

Le mode de discussion que nous venons d’employer peut être utilisé toutes les fois que l’on n’a que deux points singuliers. La difficulté augmente avec le nombre de ces points. Voyons comment on devrait aborder la question, si l’on avait par exemple trois points singuliers.

Soient $a_1$ et $a_2$ deux de ces points singuliers; supposons qu’ils sont réels et que les coefficients de l’équation différentielle sont également réels; réunissons ces deux points par une coupure en ligne droite, et joignons de même les autres points singuliers par des coupures.

\Folio{373}%
Quand $x$ décrira d’un certain côté la coupure $a_1a_2$, $z$ restera réel et variera de $\alpha$ à $\beta$; quand on appliquera aux différents points de ce segment de droite les diverses opérations qui ne font pas varier $x$ quand on les applique à la variable $z$, les transformés successifs de ce segment de droite seront une infinité d’arcs de cercle.

\emph{Pour que le théorème de M. Fuchs soit vrai, il faut et il suffit qu’aucun de ces arcs de cercle ne vienne couper le segment de droite.} \ornament

\par\Needspace{13\baselineskip}
\clearpage
\Unit{drach}
\Folio{375}%
\begin{headc}
{\Large\bfseries NOTES ET ERRATA}
\end{headc}

\shortline

Les pages 1 à 152 ont été définitivement imprimées sous la direction de G.~Darboux. C’est ce qui a motivé le numérotage en chiffres romains.

\textbf{1.} Page \textsc{xliv}, ligne~19 :

Divers travaux ont permis de compléter les résultats de Briot et Bouquet et de H.~Poincaré, et de les étendre à une équation
\[
\frac{dy}{dx}=\frac{a\,x+b\,y+\ldots}{a'x+b'y+\ldots},\qquad
\text{où}\qquad ab'-ba'\ne 0,
\]
et aussi à des cas plus généraux.

Il faut particulièrement citer :

E.~\textsc{Picard}, \emph{Traité d’Analyse}, t.~III, 2\textsuperscript{e} édition, p.~23--30; \emph{C. R. Acad. Sc.}, Paris, \textbf{87}, 1878, p.~430, 743; \emph{Bulletin Soc. math. France}, t.~\textbf{12}, 1883--1884, p.~48.

I.~\textsc{Bendixson}, \emph{Öfversigt Vetensk. Akad. förhandl.} (Stockholm), t.~\textbf{51}, 1894, p.~141--151; t.~\textbf{52}, 1895, p.~81.

J.~\textsc{Horn}, \emph{Zeit. Math. Phys.}, t.~\textbf{49}, 1903, p.~246; \emph{Arch. Math. Phys.}, 3\textsuperscript{e} série, t.~\textbf{8}, 1905, p.~237.

E.~\textsc{Lindelöf}, \emph{Acta Soc. scient. Fennicæ}, t.~\textbf{22}, 1897, Mém. n\textsuperscript{o}~7, p.~1--26.

H.~\textsc{Dulac}, \emph{J. Éc. Polyt.}, 2\textsuperscript{e} série, cah.~\textbf{9}, 1904, p.~1--125; \emph{Ann. Univ. Grenoble}, t.~\textbf{17}, 1905, p.~1; \emph{Journ. Math. pures et app.}, 6\textsuperscript{e} série, t.~\textbf{2}, 1906, p.~381; \emph{Bull. Sc. math.}, 2\textsuperscript{e} série, t.~\textbf{32}, 1908, p.~230--252.

Quand une intégrale $y(x)$ d’une équation du premier ordre est définie par une relation
\[
f(x,y)=\mathrm{C},
\]
où $\mathrm{C}$ est la constante d’intégration, il peut se faire que sous la seule condition : $x$ tend vers $x_0$, c’est-à-dire $|x-x_0|$ tend vers zéro, la valeur correspondante $y$ de l’une des branches $y(x)$ tende vers $y_0$; le point $x_0$ est alors un point de \emph{détermination} pour $y(x)$. Mais il existe des cas où la limite des valeurs que prend $y$ dépend du chemin suivi par $x$, c’est-à-dire des \emph{derniers éléments} de ce chemin. La branche $y(x)$ doit être regardée comme une intégrale \emph{prenant en $x_0$ la valeur $y_0$}, si cette valeur est la limite de $y$ pour certains chemins $\mathrm{L}$ sur lesquels $|x-x_0|$ tend vers zéro. Ces chemins $\mathrm{L}$ balaient une aire autour de $x_0$; ils ne sont soumis qu’à des conditions d’inégalité. Le point $x_0$ est alors un point d’\emph{indétermination} pour la fonction $y(x)$.

\Folio{376}%
% 376 — NOTES ET ERRATA.
Considérons l’équation de Briot et Bouquet
\[
x\frac{dy}{dx}=\lambda y+\alpha x+\ldots;
\]
si $\lambda$ n’est ni \emph{zéro}, ni un \emph{entier positif}, ni une \emph{quantité réelle négative}, il existe pour cette équation des solutions $y(x)$, non holomorphes mais développables en série suivant les puissances de $x$ et de $x^\lambda$ et convergeant lorsque $|x|$ et $|x^\lambda|$ sont assez petits; elles dépendent d’une constante arbitraire $\mathrm{C}$.

Soit $\lambda=a+ib$ avec $a$ \emph{négatif}; $y$ ne tend vers zéro avec $x$ que si le chemin $\mathrm{L}$ suivi par $x=r\,e^{i\theta}$ finit par rester compris entre deux spirales d’équation $r=e^{-m\theta}$, où lorsque $m>0$, $m>\dfrac{-b}{a}$, $\theta$ augmente indéfiniment par valeurs positives, ou bien entre deux spirales analogues, $-\theta$ augmentant indéfiniment par valeurs positives, lorsque
\[
m<0,\qquad m>\frac{-b}{a}.
\]

Ce dernier cas ne peut se présenter que pour $b$ négatif.

Soit maintenant $a$ \emph{positif}; le module de $x^\lambda$, qui est $e^{a\log r-b\theta}$, tend vers zéro sur tout chemin $\mathrm{L}$ où $r$ tend vers zéro et où $\theta$ demeure fini. Mais on peut prendre aussi pour chemin $\mathrm{L}$ tout chemin qui finit par demeurer entre deux spirales : $r=e^{-m\theta}$, pourvu que $m$ et $am+b$ soient positifs, $\theta$ croissant indéfiniment par valeurs positives.

Si $\lambda$ n’est pas un entier positif, il existe une solution $y(x)$ holomorphe en $x$ et s’annulant avec $x$; il n’en existe qu’une seule.

Si $\lambda$ est un \emph{entier positif} $m$, il n’existe pas en général de solution holomorphe en $x$ s’annulant avec $x$. La transformation de Briot et Bouquet
\[
y=x\left(z+\frac{\alpha}{1-m}\right)
\]
ramène l’équation donnée à la forme
\[
x\frac{dz}{dx}=(m-1)z+\alpha_1x+\ldots,
\]
où $m$ est remplacé par $(m-1)$; son application répétée conduit donc à une équation
\[
x\frac{dt}{dx}=t+\alpha_{m-1}x+\ldots
\]
et la condition nécessaire et suffisante pour l’existence d’une solution $t$ holomorphe en $x$ et nulle pour $x=0$ [et par suite aussi d’une solution $y$] est que $\alpha_{m-1}$ soit nul.

En dehors de cette solution l’équation possède, d’après H.~Poincaré, une infinité de solutions développables suivant les puissances de $x$ et de $x\log x$, quand les modules de ces quantités sont assez petits. Les chemins $\mathrm{L}$ que l’on doit suivre pour que $y$ tende vers zéro avec $x$ sont tous ceux pour lesquels $r$ et $r\theta$ tendent à la fois vers zéro.

Si $\lambda$ est une \emph{quantité réelle négative}, en dehors de la solution $y$ holomorphe il n’en existe pas qui s’annule avec $x$ de façon que $\dfrac{dy}{dx}$ tende vers une limite ou qui s’annule quand $x$ tend vers zéro sur un chemin $\mathrm{L}$ admettant une tangente à l’origine.

Lorsque $\lambda$, négatif, est \emph{rationnel}, H.~Dulac a montré qu’il y a en général une infinité d’intégrales $y$ tendant vers zéro avec $x$ sur des chemins $\mathrm{L}$ convenables. Il donne en
\Folio{377}%
% NOTES ET ERRATA. — 377
exemple l’équation
\[
x\frac{dy}{dx}=y(1+xy)
\]
dont l’intégrale générale est
\[
1+xy\log x=\mathrm{C}xy.
\]

Le cas $\lambda=1$ a été étudié en détail par H.~Poincaré, dans le domaine réel (\emph{Théorie des centres}). \emph{Voir} ce Tome, p.~95.

Enfin, lorsque $\lambda=0$, E.~\textsc{Picard} (\emph{Traité d’Analyse}, t.~III, 2\textsuperscript{e} édition, 1896, p.~36) établit qu’à côté de l’intégrale holomorphe il en existe une infinité d’autres $y$ tendant vers zéro avec $x$, sur des chemins $\mathrm{L}$ convenables.

\textbf{2.} Page \textsc{xlvii}, ligne~17 : \emph{au lieu de} chaquet erme, \emph{lire} chaque terme.

\textbf{3.} \Go{o-cr80}{Page~1}, ligne~4 : \emph{au lieu de} 24~avril 1881, \emph{lire} 22~mars 1880.

\textbf{4.} \Go{o-cr80}{Page~1}, ligne~4 à partir du bas : \emph{au lieu de} deux points caractéristiques, \emph{lire} deux caractéristiques.

\textbf{5.} Page~2, ligne~9, \emph{au lieu de}\quad:\quad,\quad \emph{lire}\hspace*{1.5em}

\textbf{6.} Page~8, ligne~9 : \emph{au lieu de} la caractéristique, \emph{lire} si la caractérijtique\Sic{h377a},

\textbf{7.} Page~8, ligne~25 : \emph{au lieu de} hypothèse, \emph{lire} l’hypothèse.

\textbf{8.} Page~8, ligne~30 : \emph{au lieu de} qui, \emph{lire} (qui.

\textbf{9.} Page~9, ligne~1 : \emph{au lieu de} $\beta$, \emph{lire} $\beta_i$.

\textbf{10.} Page~12, ligne~19 : \emph{au lieu de} la même, \emph{lire} de la même.

\textbf{11.} Page~13, note au bas de la page : \emph{au lieu de} ce Tome, \emph{lire} ce Tome, p.~\textsc{xlix}.

\textbf{12.} Page~20, dernière ligne : \emph{au lieu de} $\dfrac{dz}{z\mathrm{X}_1}$, \emph{lire} $\dfrac{-dz}{z\mathrm{X}_1}$.

\textbf{13.} Page~31\Sic{h377b}, dernière ligne : \emph{au lieu de} axe, \emph{lire} angle.

\textbf{14.} Page~37, ligne~4 à partir du bas : \emph{au lieu de} $\mu'$, $\mu$, \emph{lire} $\beta'$, $\beta$.

\textbf{15.} Page~51, première ligne : \emph{au lieu de} valeurs de, \emph{lire} valeurs.

\textbf{16.} Page~69, ligne~6 : \emph{au lieu de} trait plein, \emph{lire} trait pointillé.

\textbf{17.} Page~75, ligne~11 et note (\textsuperscript{1}) : Il faut ajouter au premier membre de l’inégalité le terme
\[
4\left(\frac{\partial\mathrm{X}}{\partial x}\frac{\partial\mathrm{Y}}{\partial y}
-\frac{\partial\mathrm{X}}{\partial y}\frac{\partial\mathrm{Y}}{\partial x}\right)
\left[\left(\frac{\partial^2\mathrm{F}}{\partial x\,\partial y}\right)^2
-\frac{\partial^2\mathrm{F}}{\partial x^2}\frac{\partial^2\mathrm{F}}{\partial y^2}\right].
\]

\textbf{18.} Page~75, ligne~13 : \emph{au lieu de} $y\,\dfrac{d\mathrm{F}_1}{dx}$, \emph{lire} $y\,\dfrac{d\mathrm{F}_1}{dy}$.

% Signature de cahier au bas de la p. 377 : H. P. — I.    48
\Folio{378}%
% 378 — NOTES ET ERRATA.
\textbf{19.} Page~87, ligne~1 : la Note en question est reproduite \Go{o-sing}{page~159} du présent Tome.

\textbf{20.} Page~92, ligne~14 : \emph{au lieu de} occupé un temps, \emph{lire} occupé au temps.

\textbf{21.} Page~98, ligne~8 : \emph{au lieu de} $-\dfrac{d\rho}{d\omega}$, \emph{lire} $-\dfrac{d\varphi}{d\omega}$.

\textbf{22.} Page~101, ligue\Sic{h378a}~19 et note (\textsuperscript{1}) : La valeur exacte de $\mathrm{F}_6$ est
\[
-\frac{x^6}{4}-\frac{3}{2}x^4y^2+\frac{3}{4}x^2y^4,
\]
qui donne
\[
\mathrm{H}_8=\frac{3}{4}x^8-6x^6y^2+\frac{39}{4}x^4y^4-\frac{3}{2}x^2y^6,
\]
d’où l’on déduit par la méthode indiquée
\[
\mathrm{C}_0=\frac{9}{64}\Slp{h378b}.
\]

\textbf{23.} Page~202, ligne~22 : \emph{au lieu de} aux points, \emph{lire} au point.

\textbf{24.} \hyperlink{poincare-curves-fr-3bis}{Page~213\Sic{h378c}}, ligne~14 : Dans les formules $(3\,\textit{bis})$ et jusqu’au bas de la page il faut remplacer partout $\mathrm{S}_2$ par $\mathrm{S}_1$, qui est plus grand, ce qui, de même que l’emploi des fonctions majorantes pour $-\Phi_1$ et $\Phi_2$, tend à augmenter le module des coefficients de $\psi(x)$.

La fonction $\psi'(x)$ est alors choisie de façon que la courbe
\[
y=\psi'(x)
\]
demeure invariante par la transformation
\[
y_1=\mathrm{S}_1y_0-\frac{\mathrm{M}\beta^2(x_0+y_0)^2}{1-\beta(x_0+y_0)};\qquad
x_1+y_1=\mathrm{S}_1(x_0+y_0).
\]

Posons
\[
x_0+y_0=z_0,\qquad x_1+y_1=z_1
\]
et cherchons d’abord une courbe
\[
x=\Phi(z)=\gamma_1z+\gamma_2z^2+\ldots+\gamma_nz^n+\ldots
\]
qui soit invariante par la transformation en $x$, $z$ :
\[
z_1=\mathrm{S}_1z_0;\qquad
x_1=\mathrm{S}_1x_0+\frac{\mathrm{M}\beta^2z_0^2}{1-\beta z_0},
\]
ce qui donne la condition
\[
\Phi(\mathrm{S}_1z_0)=\mathrm{S}_1\Phi(z_0)+\frac{\mathrm{M}\beta^2z_0^2}{1-\beta z_0}.
\]

Pour $|z_0|<\dfrac{1}{\beta}$ on obtient immédiatement, en égalant les coefficients des mêmes puissances de $z_0$ dans les deux membres,
\[
\gamma_1=1\qquad\text{et}\qquad \gamma_n(\mathrm{S}_1-\mathrm{S}_1^n)=-\mathrm{M}\beta^n.
\]

\Folio{379}%
% NOTES ET ERRATA. — 379
L’équation $x_0=\Phi(z_0)$ s’écrit alors, avec les variables $x_0$ $y_0$,
\[
y_0=\frac{\mathrm{M}\beta^2}{\mathrm{S}_1-\mathrm{S}_1^2}(x_0+y_0)^2+\ldots
+\frac{\mathrm{M}\beta^n}{\mathrm{S}_1-\mathrm{S}_1^n}(x_0+y_0)^n+\ldots,
\]
où la série du second membre est convergente, puisque $\mathrm{S}_1>1$.

Comme $y_0=\psi'(x_0)$, c’est bien là l’équation du texte; la fonction implicite $y_0$ est donc aussi développable en série convergente suivant les puissances de $x_0$.

L’étude des courbes invariantes par des transformations ponctuelles à deux variables, au voisinage d’un point double, a été poursuivie par :

T.~\textsc{Levi-Civita}, \emph{Sopra alcuni criteri di instabilità} (\emph{Annali di Matematica}, 3\textsuperscript{e} série, t.~V, 1901).

J.~\textsc{Hadamard}, \emph{Sur l’itération et les solutions asymptotiques des équations différentielles} (\emph{Bulletin de la Soc. math. de France}, t.~XXVI, 1901).

S.~\textsc{Lattès}, \emph{Sur les équations fonctionnelles qui définissent une courbe ou une surface invariante par une transformation} (\emph{Annali di Matematica}, 3\textsuperscript{e} série, t.~XIII, 1906).

\textbf{25.} \hyperlink{poincare-linear-fr-fig-2}{Page~266}, figure~2 : Les points $\mathrm{E}$, $\mathrm{C}$ d’une part, $\mathrm{D}$, $\mathrm{B}$, $\mathrm{A}$ d’autre part, sont sur des parallèles à l’axe horizontal.

\textbf{26.} \hyperlink{poincare-linear-fr-281}{Page~281}, ligne~13 : \emph{au lieu de} $\alpha$, \emph{lire} $\alpha'$.

\begin{flushright}
\textsc{Jules} DRACH.
\end{flushright}

\begin{headc}
{\small FIN DU TOME I.}
\end{headc}

\par\Needspace{13\baselineskip}
\clearpage
\Unit{contents}
\Folio{381}%

\begin{headc}\Large TABLE DES MATIÈRES DU TOME I.\end{headc}

\begingroup\small

\noindent\hfill Pages.\par

\noindent\begin{minipage}{\linewidth}\hangindent=1.2em\hangafter=1\relax\Go{o-pref}{\textsc{Préface}, par M. Paul \textsc{Appell}\nobreak\dotfill\mbox{\, \textsc{v}}}\end{minipage}\par

\begin{headc}\Go{o-part}{\textsc{Première section} : \emph{Analyse pure}.}\end{headc}

\noindent\begin{minipage}{\linewidth}\hangindent=1.2em\hangafter=1\relax\Go{o-analysis}{Analyse des Travaux scientifiques de Henri Poincaré faite par lui-même (\emph{Acta mathematica}, t.~38, 1921, p.~1--135). Première Partie : Équations différentielles, p.~35--64\nobreak\dotfill\mbox{\, \textsc{i}}}\end{minipage}\par

\noindent\begin{minipage}{\linewidth}\hangindent=1.2em\hangafter=1\relax\Go{o-early}{Note sur les propriétés des fonctions définies par les équations différentielles (\emph{Journal de l’École Polytechnique}, 45\textsuperscript{e} Cahier, 1878, p.~13--26)\nobreak\dotfill\mbox{\, \textsc{xxxvi}}}\end{minipage}\par

\noindent\begin{minipage}{\linewidth}\hangindent=1.2em\hangafter=1\relax\Go{o-thesis}{Sur les propriétés des fonctions définies par les équations aux différences partielles (\emph{Thèses} présentées à la Faculté des Sciences de Paris, 1\textsuperscript{er} août 1879)\nobreak\dotfill\mbox{\, \textsc{il--cxxxii}\Sic{h381a}}}\end{minipage}\par

\noindent\begin{minipage}{\linewidth}\hangindent=1.2em\hangafter=1\relax\Go{o-cr80}{Sur les courbes définies par une équation différentielle (\emph{Comptes rendus de l’Académie des Sciences}, t.~90, 22~mars 1880, p.~673--675)\nobreak\dotfill\mbox{\, 1}}\end{minipage}\par

\noindent\begin{minipage}{\linewidth}\hangindent=1.2em\hangafter=1\relax\Go{o-memoire}{Mémoire sur les courbes définies par une équation différentielle (\emph{Journal de Mathématiques}, 3\textsuperscript{e} série, t.~7, 1881, p.~375--422, et t.~8, 1882, p,~251--296)\nobreak\dotfill\mbox{\, 3}}\end{minipage}\par

\noindent\begin{minipage}{\linewidth}\hangindent=1.2em\hangafter=1\relax\Go{o-cr81}{Sur les courbes définies par les équations différentielles (\emph{Comptes rendus de l’Académie des Sciences}, t.~93, 5~décembre 1881, p.~951--952)\nobreak\dotfill\mbox{\, 85}}\end{minipage}\par

\noindent\begin{minipage}{\linewidth}\hangindent=1.2em\hangafter=1\relax\Go{o-cr84}{Id. (\emph{Comptes rendus de l’Académie des Sciences}, t.~98, 14~fév. 1884\Sic{h381b}, p.~287--289).\nobreak\dotfill\mbox{\, 87}}\end{minipage}\par

\noindent\begin{minipage}{\linewidth}\hangindent=1.2em\hangafter=1\relax\Go{o-curves3}{Sur les courbes définies par les équations différentielles (\emph{Journal de Mathématiques pures et appliquées}, 4\textsuperscript{e} série, t.~1, 1885, p.~167--244)\Slp{h381c}\nobreak\dotfill\mbox{\, 90}}\end{minipage}\par

\noindent\begin{minipage}{\linewidth}\hangindent=1.2em\hangafter=1\relax\Go{o-byseries}{Sur l’intégration des équations différentielles par les séries (\emph{Comptes rendus de l’Académie des Sciences}, t.~94, 27~février 1882, p.~577--578)\nobreak\dotfill\mbox{\, 162}}\end{minipage}\par

\noindent\begin{minipage}{\linewidth}\hangindent=1.2em\hangafter=1\relax\Go{o-trig}{Sur les séries trigonométriques (\emph{Comptes rendus de l’Académie des Sciences}, t.~101, 7~décembre 1883\Sic{h381d}, p.~1131--1134)\nobreak\dotfill\mbox{\, 163\Sic{h381e}}}\end{minipage}\par

\noindent\begin{minipage}{\linewidth}\hangindent=1.2em\hangafter=1\relax\Go{o-curves4}{Sur les courbes définies par les équations différentielles (\emph{Journal de Mathématiques}, 4\textsuperscript{e} série, t.~2, 1886, p.~151--217)\nobreak\dotfill\mbox{\, 167}}\end{minipage}\par

\noindent\begin{minipage}{\linewidth}\hangindent=1.2em\hangafter=1\relax\Go{o-poly}{Sur les séries de polynomes (\emph{Comptes rendus de l’Académie des Sciences}, t.~96, 9~mars 1883\Sic{h381f}, p.~637--639)\nobreak\dotfill\mbox{\, 222\Sic{h381g}}}\end{minipage}\par

\noindent\begin{minipage}{\linewidth}\hangindent=1.2em\hangafter=1\relax\Go{o-linear}{Sur les équations linéaires aux différentielles ordinaires et aux différences finies (\emph{American Journal of Mathematics}, vol.~VII, 1885, p.~1--56\Sic{h381h})\nobreak\dotfill\mbox{\, 225\Sic{h381i}}}\end{minipage}\par

\noindent\begin{minipage}{\linewidth}\hangindent=1.2em\hangafter=1\relax\Go{o-irreg}{Sur les intégrales irrégulières des équations linéaires (\emph{Acta mathematica}, t.~8, 1886, p.~295--344)\nobreak\dotfill\mbox{\, 290}}\end{minipage}\par

\Folio{382}%

\noindent\begin{minipage}{\linewidth}\hangindent=1.2em\hangafter=1\relax\Go{o-thome}{Remarques sur les intégrales irrégulières des équations linéaires (Réponse à M.~Thomé) (\emph{Acta mathematica}, t.~10, 1887, p.~310--312)\nobreak\dotfill\mbox{\, 333}}\end{minipage}\par

\noindent\begin{minipage}{\linewidth}\hangindent=1.2em\hangafter=1\relax\Go{o-extract}{Extrait d’un Mémoire inédit de Henri Poincaré (\emph{Acta mathematica}, t.~39, 1923, p.~58--93)\nobreak\dotfill\mbox{\, 336}}\end{minipage}\par

\noindent\begin{minipage}{\linewidth}\hangindent=1.2em\hangafter=1\relax\Go{o-drach}{\textsc{Notes} et \textsc{Errata}, par M.~Jules \textsc{Drach}\nobreak\dotfill\mbox{\, 375}}\end{minipage}\par

\noindent\begin{minipage}{\linewidth}\hangindent=1.2em\hangafter=1\relax\Go{o-contents}{\textsc{Table des Matières}\nobreak\dotfill\mbox{\, 381}}\end{minipage}\par

\begin{headc}\textsc{Fin de la Table des Matières du Tome I.}\end{headc}

\endgroup

% colophon

\shortline

\begin{headc}\small PARIS. --- IMPRIMERIE GAUTHIER-VILLARS ET C\textsuperscript{ie}\\56530-27\qquad Quai des Grands-Augustins, 55.\end{headc}

\shortline

\clearpage\endgroup
\begingroup\EnterLanguage{e}{o}{english}
\bookmark[dest=HP-e-tit,level=0]{English AI translation}
% Henri Poincare, Oeuvres, volume I, edited by Paul Appell with Jules Drach (Paris: Gauthier-Villars, 1928)
% English AI translation by OpenAI GPT-6.2 Sol at reasoning effort max, December 2026, from the text in original.tex.
% Read beside the original by Claude Opus 5.5 at effort medium and Claude Opus 5.6 at effort max; corrected by Claude Opus 5.6 at effort max.
% Generated under the coordination of Floris Alderliefste. The original is in the public domain; our part is dedicated to the public domain (CC0 1.0).
% The appendix, section "Text, sources and credits", says who did what. In this file \Sic{...} marks a misprint of the print and \Slp{...} a place with a remark.
\Folio{U901}%
\Unit{tit}

\begin{headc} {\Large WORKS}\\[1.2em] {\small OF}\\[1.2em] {\huge HENRI POINCARÉ} \end{headc}

\par\vfill

\begin{headc} PARIS. — GAUTHIER-VILLARS AND CO., PRINTERS,\\ Quai des Grands-Augustins, 55.\\ 56530-27 \end{headc}

\par\vfill

\begin{headc} {\Large WORKS}\\[-0.2em] {\small OF}\\[0.6em] {\huge HENRI POINCARÉ}\\[-0.2em] {\small PUBLISHED}\\[0.8em] {\normalsize UNDER THE AUSPICES OF THE ACADEMY OF SCIENCES}\\[0.8em] {\small BY}\\[0.4em] {\Large PAUL APPELL}\\[-0.1em] {\scriptsize MEMBER OF THE ACADEMY OF SCIENCES}\\[1.1em] {\Large VOLUME I}\\[0.8em] {\small PUBLISHED WITH THE COLLABORATION}\\[0.5em] {\small OF}\\[0.4em] {\large JULES DRACH,}\\[-0.1em] {\scriptsize PROFESSOR AT THE PARIS FACULTY OF SCIENCES}\\[1.0em] \publisheremblem {\Large PARIS,}\\ {\large GAUTHIER-VILLARS AND CO., PUBLISHERS,}\\[-0.1em] {\scriptsize BOOKSELLERS TO THE BUREAU OF LONGITUDES AND THE ÉCOLE POLYTECHNIQUE,}\\ {\small Quai des Grands-Augustins, 55.}\\[0.4em] {1928} \end{headc}

\par\vfill

\begin{headc} All rights of translation, reproduction, and adaptation reserved in all countries. \end{headc} \clearpage

\Folio{U903}%
\par\Needspace{13\baselineskip}
\clearpage
\Unit{pref}
\begin{headc} {\Large PREFACE} \end{headc} \shortline

Gaston Darboux undertook the publication of the Works of Henri Poincaré under the auspices of the Ministry of Public Instruction, and the work began as soon as the illustrious mathematician died. Only Volume II has appeared. The war interrupted the publication, as did the deaths of Gaston Darboux and Pierre Boutroux, who had taken on the greater part of the work.

The present economic difficulties would have made it hard to resume publication, necessary as it is to mathematics, had the Academy of Sciences not decided, on the unanimous recommendation of its Geometry Section, to devote a substantial sum to it out of the funds raised on Pasteur Day.

Thanks to the Academy’s decision, the Geometry Section hopes to bring out the successive volumes regularly with the help of Mr. Jules Drach, professor at the Paris Faculty of Sciences, who has kindly undertaken to review the manuscripts and proofs.

The firm of Gauthier-Villars, whose skill is known everywhere, continues to give the publication its much-appreciated help.

France will thus raise to Henri Poincaré the monument most worthy of his memory. Through his Works, young mathematicians will come to know the thinking of the incomparable master whose influence on mathematics was so great, and will be able to make further progress along the fruitful paths he opened.

\begin{flushright} PAUL APPELL. \end{flushright} \ornament

\Folio{U904}%
\par\Needspace{13\baselineskip}
\clearpage
\Unit{part}
\begin{headc} {\small FIRST SECTION}\\[1.4em] {\Large PURE ANALYSIS} \end{headc}

\Folio{I}%
\par\Needspace{17\baselineskip}
\Unit{analysis}
\begin{headc} {\Large ANALYSIS}\\[0.6em] {\small OF THE}\\[0.6em] {\huge SCIENTIFIC WORK}\\[0.7em] {\small OF}\\[0.5em] {\large Henri POINCARÉ}\\[0.5em] {\small BY POINCARÉ HIMSELF.}\\[0.8em] \shortline \emph{Acta mathematica}, vol. 38, pp.~1--135, 1921.\\ \shortline {\Large ANALYTICAL SUMMARY}\\[0.8em] \shortline {\large INTRODUCTION.} \end{headc}

I have arranged the work I am to summarize under the following seven headings:

\begin{enumerate}[label=\arabic*\textsuperscript{o}, leftmargin=3em, itemsep=0pt] \item Differential equations; \item General theory of functions; \item Various questions in pure mathematics (algebra, arithmetic, group theory, Analysis situs); \item Celestial mechanics; \item Mathematical physics; \item Philosophy of science; \item Teaching, popular exposition, miscellaneous (bibliography, various reports). \end{enumerate}

Needless to say, I did not pursue all these different aims independently of one another, and there is more than one unexpected connection between them.

\Folio{II}%
It will be seen, in fact, that some memoirs had to appear more than once, under two or three different headings.

The numbers in parentheses in bold refer to the numbered entries in the bibliography.

\ornament

\begin{headc} {\Large FIRST PART.}\\[0.4em] {\large DIFFERENTIAL EQUATIONS.} \end{headc} \shortline

\Joined\Unit{an1}
\begin{headc} \textbf{I. — Generalities (64, 78, 83, 57, 73, 182, 278, Chap. II).} \end{headc}

As soon as the principles of the infinitesimal calculus were established, the analyst was faced with three problems:

\begin{headc} Solving algebraic equations;\\ Integrating algebraic differentials;\\ Integrating differential equations. \end{headc}

These three problems have the same history. After long and fruitless efforts to reduce them to simpler problems, mathematicians finally resigned themselves to studying them for their own sake, and their reward was success.

For a long time there was reason to hope that all equations could be solved by radicals. That hope was given up, and today we know algebraic functions as well as the radicals to which we wanted to reduce them. Likewise, the integrals of algebraic differentials, which mathematicians long tried to reduce to logarithmic or trigonometric functions, are now expressed in terms of new transcendental functions.

Much the same was bound to happen with differential equations. The number of equations integrable by quadratures is extremely small, and until mathematicians decided to study the properties of the integrals themselves, this whole domain of analysis was nothing but a vast \emph{terra incognita} that seemed forever closed to them.

\Folio{III}%
Cauchy was the first to enter it, thanks to an ingenious method he invented and called the \emph{calculus of limits}. After him, Mr. Fuchs, Briot and Bouquet, and Madame Kovalevskaya used the same method successfully.

It was the work of these mathematicians, then, that served as my starting point.

Faced with so complicated a problem, these scientists, instead of studying how the integrals of differential equations or partial differential equations behave \emph{for all values of the variable}, that is, throughout the plane, first set out to determine the properties of these integrals \emph{in the neighborhood of a given point}. They found in this way that the properties differ greatly according as the point is ordinary or singular. In the neighborhood of an ordinary point, the differential equation can be put in the form
\begin{equation}
\frac{dy}{dx}=f(x,y)
\end{equation}

[where $f(x,y)$ is holomorphic in $x-x_0$, $y-y_0$], and $y$ can be expanded in powers of $x-x_0$.

In the neighborhood of a singular point, the differential equation can be put in one of the two forms
\begin{align}
(x-x_0)\frac{dy}{dx}&=f(x,y),\\
(x-x_0)^m\frac{dy}{dx}&=f(x,y)
\end{align}
if it is of the first order, or in analogous forms if it is of higher order or is a partial differential equation. When the differential equation can be put in form (2) (or in analogous forms for second or higher orders), Briot and Bouquet had pointed out certain properties of the integrals, and Mr. Fuchs had found their series expansions in the special case of linear equations.

I supplemented Cauchy’s results on ordinary points (278, Chap. II) by showing under what conditions the solution can be expanded not only in powers of the independent variable but also in powers of the initial values, or in powers of an arbitrary small parameter when the differential equations depend on such a parameter. I showed how series in powers of this parameter or of the initial values can remain convergent not only for
\Folio{IV}%
small values of the independent variable but for arbitrary values of that variable. But what chiefly occupied me was what happens in the neighborhood of a singular point.

I first set out to study equation (2), assuming it to be nonlinear, and to find series expansions for its integrals. I found (78)\footnote{The numbers in parentheses refer to the entries in the General Bibliography that accompanies the Analytical Summary; those for the first Part are reproduced at the end of the article.} that these integrals can be expanded in powers of $(x-x_0)$ and of $(x-x_0)^\lambda$, where $\lambda$ is an easily determined constant, or, in one special case, in powers of $(x-x_0)$ and of $\log(x-x_0)$. The result can also be extended to equations of higher order.

I then wanted to study first-order partial differential equations from the same point of view (64). Cauchy and Madame Kovalevskaya had shown us how to expand the integrals of these equations in series in the neighborhood of an ordinary point. It remained to study the integrals in the neighborhood of a singular point, as Briot and Bouquet had done for differential equations. In taking up this problem I came across two kinds of singularities: the first accidental and peculiar to the particular integral under consideration, the second essential and arising from the partial differential equation itself. In the first case I readily saw that the integrals satisfy algebraic equations whose coefficients are holomorphic in the variables. In the second case the difficulties were greater.

I began with the equation
\begin{equation}
\mathrm{X}_1\frac{dz}{dx_1}+\mathrm{X}_2\frac{dz}{dx_2}+\cdots+\mathrm{X}_n\frac{dz}{dx_n}=\lambda z,
\end{equation}
where the $\mathrm{X}$ are holomorphic functions of $x_1$, $x_2$, ..., $x_n$ (when these variables are sufficiently close to zero) and vanish when these variables vanish.

For this equation to admit a holomorphic integral, $\lambda$ must first satisfy a certain algebraic equation of degree $n$. But this condition is not sufficient; the roots of that equation must also satisfy a special condition: the convex polygon containing all the points of the plane that represent these roots must not contain the origin. If
\Folio{V}%
this condition is met, there is always a holomorphic integral, and in the opposite case there is generally none. We shall see later what consequences this has in the general theory of functions.

Turning next to the equations
\[
\frac{dx_1}{\mathrm{X}_1}=\frac{dx_2}{\mathrm{X}_2}=\cdots=\frac{dx_n}{\mathrm{X}_n},
\]
I found that the integrals of this system have the form
\[
\frac{\mathrm{T}_1^{\frac1{\lambda_1}}}{\mathrm{K}_1}=\frac{\mathrm{T}_2^{\frac1{\lambda_2}}}{\mathrm{K}_2}=\cdots=\frac{\mathrm{T}_n^{\frac1{\lambda_n}}}{\mathrm{K}_n},
\]
where the $\mathrm{T}$ are holomorphic functions of the $x$, the $\lambda$ are the roots of the algebraic equation we have just discussed, and the $\mathrm{K}$ are constants of integration.

This is true, moreover, only if the $\lambda$ satisfy the condition stated above, and in that case it is possible to find expansions for the various particular integrals of equation (4).

All that I have just said applies only to the simplest singular points, like the one in equation (2). We know next to nothing about singularities of higher order, such as the one in equation (3). Singularities of higher order occur in particular in the study of linear equations, whose integrals are then called \emph{irregular}; but even in this special case we know very little about them.

Mr. Thomé, who studied them, showed that the equations are then formally satisfied by series of the following form:
\[
e^{\mathrm{P}(x)}\varphi\!\left(\frac{1}{x}\right),
\]
with $\mathrm{P}(x)$ a polynomial in $x$ and $\varphi\!\left(\dfrac{1}{x}\right)$ a series in descending powers of $x$. (To fix ideas, I am assuming here that the singular point has been moved to infinity.) But if these series were to represent the integrals sought, they would have to converge, which happens only in special cases. It occurred to me to apply the Laplace transform to these irregular integrals (104, 83, 73 and 182), and in this way I found a new and simple form for the condition under which these series converge. But
\Folio{VI}%
convergence was the exception, and it seemed that in general nothing could be made of Mr. Thomé’s expansions. That was not so. We have long known a series, Stirling’s, which, though divergent, can legitimately be used to represent the function
\[
\frac{\Gamma'(x)}{\Gamma(x)};
\]
for if $x$ is very large, the error in this function when we stop the series at a suitably chosen term is extremely small. I showed that Mr. Thomé’s series have the same property. Even when they diverge, they represent the integrals of the equations in question in the same way that Stirling’s series represents the function $\dfrac{\Gamma'(x)}{\Gamma(x)}$. Along the way I also found a number of properties of linear equations, including this one:

If a linear equation of order $n$ has as its coefficients polynomials of degree $m$ ($m<n$), it will admit $n-m$ integrals holomorphic throughout the plane.

But studying the integrals of differential equations \emph{in the neighborhood of a given point}, useful as it is for numerical calculation, can be taken only as a first step. These expansions, valid only in a very limited domain, do not tell us about these equations what the $\theta$ functions tell us about the integrals of algebraic differentials. They cannot count as a genuine integration.

We must therefore take them as the starting point for a deeper study of the integrals of differential equations. We shall aim to get out of the limited domains to which we had deliberately confined ourselves and follow the integrals throughout the plane.

But this study can be made from two different points of view:

1\textsuperscript{o} We can set out to express the integrals by expansions that are \emph{always} valid and no longer confined to a particular domain. This leads us to introduce new transcendental functions into mathematics. But we have to introduce them, for the functions already known allow us to integrate only a very small number of differential equations.

2\textsuperscript{o} But this method of integration, which tells us the properties of the
\Folio{VII}%
equations from the point of view of the theory of functions, cannot suffice by itself if we want to apply differential equations, for example, to problems in mechanics or physics. Without a great deal of work, our expansions would not tell us, for example, whether the function keeps increasing or oscillates between certain bounds, whether it can increase without bound, \ldots{} In other words, if we take the function as defining a plane curve, we would not know the general shape of that curve. In some applications all these questions are as important as numerical calculation, and here was a new problem to solve.

In the sections that follow I shall describe my efforts to solve these two problems.

\Unit{an2}
\begin{headc} \textbf{II. — Fuchsian functions (6, 9, 11, 13, 15, 16, 17, 18, 19, 22, 25, 26, 27, 28, 30, 34, 36, 37, 59, 61, 65, 66, 68, 69, 70, 101, 104, 174, 191, 197).} \end{headc}

Since I wanted, as I explained above, to express the integrals of differential equations by series that \emph{always} converge, I was naturally led to tackle linear equations first. These equations, in fact, which had recently been studied by \textsc{Fuchs}, \textsc{Thomé}, \textsc{Frobenius}, \textsc{Schwarz}, \textsc{Klein}, and \textsc{Halphen}, were the best understood of all. Expansions for their integrals \emph{in the neighborhood of a given point} had long been known, and in quite a number of cases they had been fully integrated by means of functions already known. It was by studying these equations, then, that I had the best chance of arriving at a result.

But I also had to make an assumption about the coefficients of the equations I wanted to study. If I had taken \emph{arbitrary functions} as coefficients, I would likewise have found \emph{arbitrary functions} as integrals, and so I could have said nothing precise about the nature of those integrals, which was my aim. I was thus led to examine linear equations with rational and algebraic coefficients. To simplify what follows a little, I shall assume the coefficients are rational.

Here is the classification I adopted for these linear equations,
\Folio{VIII}%
and the one that comes most naturally from the problem we want to solve (28, 70). Let $y$ be an integral of a linear equation of order $n$ with rational coefficients. Set
\begin{equation}
 z=e^{\int \lambda\,dx}\left(\mathrm{F}_{n-1}\frac{d^{n-1}y}{dx^{n-1}}+\mathrm{F}_{n-2}\frac{d^{n-2}y}{dx^{n-2}}+\cdots+\mathrm{F}_1\frac{dy}{dx}+\mathrm{F}_0y\right),
\tag{5}
\end{equation}
where $\lambda$ and the $\mathrm{F}$ are rational functions of $x$. It is clear that $z$, like $y$, will satisfy a linear equation of order $n$ with rational coefficients. I shall say that these two equations belong to the same \emph{family}. It is easy to see, in fact, that knowing the properties of the function $y$ gives us the properties of the function $z$.

Each family contains infinitely many different equations, but certain functions of the coefficients have the same value for equations of the same family. In other words, as I showed in my note of May~22, 1882, there are \emph{invariants} that remain unchanged under the substitution given by equation (5). These invariants are not the same as \textsc{Halphen}’s. That learned mathematician considers the transformation that consists in replacing $x$ by an \emph{arbitrary} function of $x'$ and multiplying $y$ by another \emph{arbitrary} function of $x'$. The functions entering my substitution (5), by contrast, are not \emph{arbitrary} but \emph{rational}. Nothing could bring out the difference between \textsc{Halphen}’s point of view and mine better than this. \textsc{Halphen} is looking first and foremost for relations between different integrals, and he can introduce arbitrary functions into his calculations with impunity. My aim, by contrast, is to study the \emph{nature} of the integral itself, and that nature would obviously be altered if I multiplied the integral by an arbitrary function, as \textsc{Halphen} does.

But we can get at the nature of these integral functions only by introducing new transcendental functions, about which I shall now say a few words. These functions are very like elliptic functions, and that should come as no surprise: I devised these new functions to do for linear differential equations what elliptic and Abelian $\theta$ series had done for the integrals of algebraic differentials.

It was the analogy with elliptic functions, then, that guided me throughout this work. Elliptic functions are single-valued functions that are unchanged when the variable is increased by certain
\Folio{IX}%
periods. This notion is so useful in mathematical analysis that mathematicians must long have thought it should be generalized by looking for single-valued functions of a variable $x$ that remain unchanged when that variable undergoes certain transformations. But these transformations cannot be chosen arbitrarily. They must obviously form a group, and, moreover, it must not be possible to find in this group an infinitesimal transformation, that is, one that changes $x$ by only an infinitesimal amount. Otherwise, by repeating this transformation indefinitely we could make $x$ vary continuously, and our single-valued function, which would remain unchanged as the variable increased continuously, would reduce to a constant. In other words, our group must be \emph{discontinuous} (104, 6, 65). The first problem to solve, then, is to find all the discontinuous groups that can be formed.

For elliptic functions, the transformations of the group (which is obviously discontinuous) consist in adding certain constants to $x$. Here again another analogy with elliptic functions can help us. To study these functions, we divide the plane into infinitely many parallelograms known as \emph{period parallelograms}. We can get all the parallelograms by transforming one of them by the various substitutions of the group, so that knowing the function inside one parallelogram gives us the function throughout the plane. Likewise, if we consider a more complicated discontinuous group giving rise to a transcendental function of higher order, we can divide the plane (or the region of the plane where the function exists) into infinitely many regions or curvilinear polygons, in such a way that all these regions can be obtained by applying all the transformations of the group to one of them. Knowing the function inside one of these curvilinear polygons gives us the function for all possible values of the variable.

It is easy to see what particular kind of discontinuous group we should introduce. Recall how elliptic functions are generated: we consider certain integrals called integrals \emph{of the first kind}, and then, by a procedure known as \emph{inversion}, we take the variable $x$ as a function of the integral. The function so defined is single-valued and doubly periodic.

Here, likewise, we shall take a second-order linear equation and, by a kind of inversion, regard the variable $x$ as a function, no
\Folio{X}%
longer of an integral, but of the \emph{ratio} $z$ of the two integrals of our equation. In some cases the function so defined will be single-valued, and it will then remain unchanged under infinitely many linear substitutions taking $z$ to $\dfrac{\alpha z+\beta}{\gamma z+\delta}$.

For this to happen, the group formed by these substitutions must be discontinuous, and it is easy to see that the curvilinear polygons mentioned above are bounded by circular arcs. I first assumed that the coefficients of the substitutions $\left(z,\dfrac{\alpha z+\beta}{\gamma z+\delta}\right)$ were real or, what comes to the same thing, that the substitutions left a certain circle unchanged, called the \emph{fundamental circle}. In this case the circular arcs that form the sides of our curvilinear polygons are orthogonal to the fundamental circle.

What, then, is the condition for the group generated by a given curvilinear polygon to be discontinuous? There was a particular difficulty to overcome in solving this problem, and I want to explain it in a few words. Starting with the curvilinear generating polygon, we can easily construct its neighbors, then their neighbors, and so on. This gives us a sort of surface that keeps growing, and what we have to show is that the surface will not overlap itself in part or in whole; that is, a polygon newly added to our surface will not partly cover a polygon already constructed. It is not enough for this purpose to observe that our surface is simply connected and without branch points (\emph{unverzweigt}). This line of reasoning is merely a fallacy that has already led some scientists into various errors and would certainly lead us astray in this problem. We must also show that the surface covers a part of the plane that is itself simply connected. The opposite could happen: a simply connected surface could overlap itself several times and so cover a multiply connected plane region. Here the simply connected region covered once and only once by our surface is the interior of the fundamental circle.

We must therefore prove that, in constructing all our polygons in succession as described above, we never leave this circle and are bound to reach \emph{any} point of the circle. The second of these propositions might have held me up for a long time but for the help I found in a very different theory: I mean \emph{non-Euclidean geometry}. This geometry, based on the assumption that the sum of the angles of a triangle is less than two right angles, seems at first no more than an intellectual game,
\Folio{XI}%
of
interest only to the philosopher and of no possible use to the mathematician. That is not so. The theorems of \textsc{Lobachevsky}’s geometry are as true as those of \textsc{Euclid}’s geometry, provided they are interpreted as they should be. For example, these theorems are not true of the straight line as we understand it, but they become true if, wherever \textsc{Lobachevsky} says “a straight line,” we say a circle that cuts the fundamental circle orthogonally. I thus found myself with a whole theory, devised, to be sure, for a metaphysical purpose, but whose every proposition, properly interpreted, gave me a theorem applicable to ordinary geometry. As it turned out, by combining all these theorems I easily solved the difficulty I mentioned above.

In this way I was able to construct all the discontinuous groups formed by substitutions leaving the fundamental circle unchanged, and I called them \emph{Fuchsian groups}.

But an important problem arose: given a Fuchsian group, are there single-valued functions unchanged by the substitutions of that group (66)? I proved that there are, and I named these functions after Mr. \textsc{Fuchs}. To reach this result, it would have been possible in certain special cases to apply the proposition known as \emph{Dirichlet’s principle}, so often used by \textsc{Riemann} and more recently proved by Mr. \textsc{Schwarz}. I did not know this principle at the time, but even had I known it, I would not have used it. It could have given me the solution only in certain special cases, and even in those cases it could show that the function existed, but it did not give its analytic expansion.

Once again I had to appeal to the analogy with elliptic functions. As we know, these functions can be regarded as the quotient of two transcendental functions that are not only single-valued but also entire, and that we call $\theta$ series. These functions are no longer doubly periodic, but are multiplied by an exponential when the variable is increased by a period. Likewise, I had to try to express Fuchsian functions as the quotient of two finite, single-valued transcendental functions, closely analogous to $\theta$ functions, that reappear multiplied by a simple factor when the variable $z$ undergoes one of the transformations of the group.

I readily found series satisfying these conditions and called them \emph{thetafuchsian series}. The quotient of two such series was obviously a
\Folio{XII}%
Fuchsian function: at one stroke I had proved that these functions exist and found their analytic expression. The reciprocal of a thetafuchsian series also admits a simple expansion, and it was by considering these new expansions that I was able to prove the converse: every Fuchsian function can be regarded as the quotient of two thetafuchsian series.

These Fuchsian functions are of two kinds: some exist throughout the plane, while the others exist only inside the fundamental circle. In both cases, two Fuchsian functions with the same group satisfy an algebraic relation. Finding the \emph{genus} of this relation is of the utmost importance. I found it first by analytic methods, then more simply by the geometry of position.

These algebraic relations make it possible to use Fuchsian functions to study algebraic functions and curves. Thus \emph{the coordinates of the points of an algebraic curve can be expressed as Fuchsian functions, that is, as single-valued functions, of one and the same parameter.} These expressions for the coordinates can then be used to arrive at a number of theorems about these curves. They can also be used to present the theory of Abelian functions more simply.

If in an Abelian integral of the first kind we replace the variable by a Fuchsian function of $z$, the integral in turn becomes a single-valued function of $z$, and its analytic expansion is easy to find. Thus these integrals, which we already knew how to obtain using $\theta$ functions, admit an entirely different analytic expression involving transcendental functions that depend on only one variable.

But that is not all. Every Fuchsian function can be regarded as arising from the inversion of a second-order equation with algebraic coefficients; that is, we can obtain it by regarding the variable $x$ as a function of the ratio $z$ of the integrals of that equation. Our transcendental functions therefore give us at once the integration of infinitely many linear equations, which we may call \emph{Fuchsian}.

For the analogy with elliptic functions to be complete, the other properties of those functions, such as the laws of addition, multiplication, and transformation, would have to extend to the new transcendental functions.

The theory of transformation generalizes at once, with this
\Folio{XIII}%
difference, however: the group of Fuchsian functions is much more complicated than that of elliptic functions, and the cases to consider are therefore much more numerous and varied. What makes this particularly interesting is that we can use it to shed some light on the question of reducing Abelian integrals (59). I shall return to this later.

The addition theorem, on the other hand, cannot be extended to all Fuchsian functions. This is possible only in one particular case and for one special class of these transcendental functions (61, 191). I mean the Fuchsian functions that arise from the study of indefinite ternary quadratic forms, to which I shall return in the section on arithmetic.

Linear substitutions whose coefficients are no longer real but arbitrary can also form discontinuous groups, which I have called \emph{Kleinian} (15, 16, 68). In trying to prove that these groups exist, I met with the same difficulty as for Fuchsian groups, and at first it seemed impossible to apply non-Euclidean geometry. In certain special cases the difficulty was easily overcome; in general, however, it remained in full. I then devised a trick that let me use non-Euclidean geometry in three dimensions instead of two, and I readily proved the existence of Kleinian groups. I had only to apply the methods that had worked the first time to find a new category of functions closely analogous to Fuchsian functions. The only difference worth pointing out arises from the shape of the domain within which these functions exist. Instead of being a circle, this domain is bounded by a nonanalytic curve with no definite radius of curvature. In other cases, the domain is bounded by infinitely many circles.

Fuchsian functions can be generalized in another way: I mean the hyperfuchsian functions devised by Mr. \textsc{Picard}. But since they have hardly any application to differential equations proper, I shall return to them in the second Part, devoted to the general theory of functions.

The results already in hand suggested how interesting it would be to find the coefficients of the group of a linear equation as functions of the coefficients of the equation itself (34, 36, 69). This was not a new problem, and several
\Folio{XIV}%
German mathematicians had already worked on it, including Mr. \textsc{Fuchs} and Mr. \textsc{Hamburger}. I devised new methods of numerical calculation, like those of these scientists, and found that the procedures could be varied endlessly. But from the point of view of the general theory of functions, these methods tell us nothing about the properties of the transcendental functions; they give us only their numerical values. The problem also had to be tackled from this new point of view. Along these lines I found several results that may be of some interest. Thus, when we regard the coefficients of the group as functions of certain coefficients of the equation (keeping the other coefficients constant), they are entire functions of those coefficients. I also studied the inverse functions, which in some cases are single-valued.

The results reached in this way still gave a very incomplete solution to the problem I had set myself, that of integrating linear differential equations. The equations I called \emph{Fuchsian} above, which can be integrated by a simple inversion, are only very special cases of second-order linear equations. This should come as no surprise if we think a little about the analogy with elliptic functions. Inversion lets us calculate only elliptic integrals of the first kind. For integrals of the second and third kinds we have to proceed differently.

Take, for example, the integral of the second kind
\[
 u=\int_0^x \frac{x^2\,dx}{\sqrt{(1-x^2)(1-k^2x^2)}}.
\]

To find it, we shall take as an auxiliary equation the one that gives the integral of the first kind
\[
 z=\int_0^x \frac{dx}{\sqrt{(1-x^2)(1-k^2x^2)}};
\]
hence, by inversion,
\[
 x=\operatorname{sn} z.
\]

Replacing $x$ by $\operatorname{sn} z$, we find that $u$ equals a single-valued function of $z$, $\mathrm{Z}(z)$, which increases by a constant when $z$ is increased by a period. We are thus led to use a similar procedure here: given a linear equation $\mathrm{E}$ of arbitrary order, with coefficients algebraic in $x$, we use an auxiliary second-order equation $\mathrm{E}'$, and this auxiliary equation must
\Folio{XV}%
be chosen so that $x$ is a Fuchsian function of the ratio $z$ of the integrals of $\mathrm{E}'$, and the integrals of $\mathrm{E}$ are single-valued functions of $z$.

Can we always make this choice so as to meet all these conditions? That is the question that naturally arises. It amounts, in fact, to asking whether there is always a Fuchsian equation among the linear equations satisfying certain conditions that need not be stated here. I was able to prove that the answer must be yes. I cannot explain here what method Mr. \textsc{Klein} and I first used to study various special examples, how Mr. \textsc{Klein} tried to apply it in the general case, or how I filled the gaps still left in the German mathematician’s proof by introducing a theory very closely analogous to the reduction of quadratic forms (18, 19, 26, 27, 69).

We can reach the same result by an entirely different route, as several scientists have recognized. It is enough to prove that the equation
\[
 \Delta u=e^u
\]
always admits, on a given \textsc{Riemann} surface, a solution with prescribed singularities. Mr. \textsc{Picard} was the first to give a proof of this theorem. I gave an entirely different one (174, 197) that completes Mr. \textsc{Picard}’s result by extending it to a case he had left out and that is important for the theory of Fuchsian functions. This is the case in which one of the vertices of the generating polygon lies on the fundamental circle.

The auxiliary equation $\mathrm{E}'$ will therefore always exist. But it is not enough to prove that it exists; we must also know how to form it. That is the subject of the last part of my memoir \emph{Sur les groupes des équations linéaires}. In that last part I gave methods for calculating the coefficients of equation $\mathrm{E}'$, not exactly, which is impossible, but to any desired degree of approximation.

If we now take the ratio $z$ of the integrals of this auxiliary equation, $x$ is a Fuchsian function of $z$ that I call $f(z)$, and the integrals of equation $\mathrm{E}$ are single-valued functions of $z$ that undergo linear transformations when $z$ undergoes a transformation of the group, just as the function $\mathrm{Z}(z)$ increases by a constant when $z$ is increased
\Folio{XVI}%
by a period (70). These single-valued functions play the same part in integrating equation $\mathrm{E}$ that the function $\mathrm{Z}(z)$ plays in calculating elliptic integrals of the second kind. That is why I called them \emph{zetafuchsian functions}.

These zetafuchsian functions can obviously be written as the quotient of two series in ascending powers of $z$. Both series converge inside the fundamental circle. If the function $f(z)$ exists only inside the fundamental circle (as we are assuming), the variable $z$ can \emph{never} leave that circle, so both our series always converge. Moreover, their coefficients are easily calculated by recurrence. From this point of view we can already say that these expansions give us the complete integration of equation $\mathrm{E}$, since they are always valid instead of being confined to a particular domain. I was not content with that result, however, for it is possible to give much more satisfying expansions of zetafuchsian functions. The terms are connected by a simple law, so the expansion brings out the characteristic properties of these functions. In just this way the expression for $\operatorname{sn} z$ in terms of \textsc{Eisenstein} series is much more satisfying to the mind (though it converges more slowly) than the expansion of this function in powers of $z$ and $k^2$. With this aim in mind I expressed zetafuchsian functions as the quotient of two series. The denominator is a thetafuchsian series, and the numerator is a series of rational terms with a very simple expression for the general term.

It is thus possible to express the integrals of linear equations with algebraic coefficients in terms of the new transcendental functions, just as Abelian functions have been used to express the integrals of algebraic differentials. These latter integrals themselves can also be found by means of Fuchsian functions, giving a new expression entirely different from the one involving $\theta$ series in several variables.

\Unit{an3}
\begin{headc} \textbf{III. — Nonlinear equations (24, 48, 71).} \end{headc}

It remains to do for nonlinear equations what I did for linear equations, that is, to find expansions of the integrals
\Folio{XVII}%
that \emph{always} converge. I was unable to do this. I found only that there are infinitely many ways to express these integrals by series that converge for all real values of the variable. Here is how I went about it (24, 77).

I put the differential equations in the form
\[
\frac{dx_1}{\mathrm{X}_1}=\frac{dx_2}{\mathrm{X}_2}=\cdots=\frac{dx_n}{\mathrm{X}_n},
\]
with the $\mathrm{X}_i$ polynomials in the variables $x$. This is always possible. I then introduce an auxiliary variable $s$ defined by the equation
\[
\frac{dx_1}{\mathrm{X}_1}=\frac{dx_2}{\mathrm{X}_2}=\cdots=\frac{dx_n}{\mathrm{X}_n}=\frac{ds}{\mathrm{X}_1^2+\mathrm{X}_2^2+\cdots+\mathrm{X}_n^2+1}.
\]

I can then prove that if $\alpha$ is suitably chosen, the variables $x_i$ can be expanded in ascending powers of
\[
\frac{e^{\alpha s}-1}{e^{\alpha s}+1},
\]
and that the expansions remain valid for all real values of $s$.

If we apply this to the three-body problem, we see that as $s$ varies from $-\infty$ to $+\infty$, $t$ varies from $-\infty$ to $+\infty$, so that the expansions remain convergent for all real values of the time. The only exception would be the event, rather unlikely in any case, that two bodies collide at time $t_0$. The expansions would then tell us nothing about what happened after the collision; indeed, the problem does not even arise. If, moreover, we \emph{assume} that the initial elements were chosen so that the mutual distances always stay above a given bound, we can replace the auxiliary variable $s$ by time itself and expand in powers of
\[
\frac{e^{\alpha t}-1}{e^{\alpha t}+1}.
\]

As I said above, I gave this solution only by way of example. An integration of this sort is quite different in character, and obviously much less satisfying to the mind, than the integration of linear equations by Fuchsian functions. It was therefore natural to ask whether the methods that had worked for linear equations might
\Folio{XVIII}%
apply to other classes of equations, even though they did not apply in general.

A little thought makes the essential difference between the general case and that of linear equations immediately clear. Linear equations have only finitely many singular points, while nonlinear equations generally have infinitely many. This leads us to look for other classes of equations that have only finitely many singular points.

Mr. \textsc{Fuchs} published a memoir in the Berlin Academy’s \emph{Sitzungsberichte} setting out the necessary and sufficient conditions for a differential equation, and in particular one of the first order, to have only finitely many singular points. For a moment it looked as though we were on the way to a new category of single-valued transcendental functions and a new class of integrable equations.

I was thus led to look more closely at the question (48, 71), but this closer look forced me to give up the hope I had entertained. First-order equations satisfying Mr. \textsc{Fuchs}’s conditions either reduce to the \textsc{Riccati} equation and through it to linear equations, or can be integrated by elliptic or algebraic functions. So we are never led to a genuinely new class of integrable equations. Mr. \textsc{Painlevé} had better luck when he went on to equations of higher order.

Be that as it may, Mr. \textsc{Fuchs}’s result is still of interest, since it reveals a class of differential equations that can be integrated algebraically. But in any case the problem of integrating nonlinear equations cannot be taken as solved.

\Unit{an4}
\begin{headc} \textbf{IV. — Integration of equations\\ by algebraic and Abelian functions (7, 10, 40, 124, 219, 221).} \end{headc}

Although our new transcendental functions solve the problem of integrating linear equations in general, this takes nothing away from the interest of special cases in which the integration can be carried out with simpler functions, such as algebraic, elliptic, and Abelian functions. Moreover, the methods of integration by algebraic and elliptic functions fit readily into the general method, which thus includes the methods already
\Folio{XIX}%
known as special cases.
The general method therefore sheds some light on the difficulties that arise in using the special methods. In looking for cases of algebraic integrability, the first problem was to form the groups of finite order contained in the linear group. Mr. \textsc{Jordan} found these groups some years ago, but I do not think he proved that every group of finite order has a corresponding linear equation that can be integrated algebraically. By using Fuchsian functions I easily saw (40) that to every group of finite order there correspond, not one, but infinitely many equations whose integrals are algebraic. Going deeper into the question, I then asked under what conditions an algebraic function with a given \textsc{Galois} group satisfies a linear equation of order $p$. I found that certain determinants all had to vanish at once. Their entries can be expressed sometimes in terms of roots of unity, sometimes in terms of periods of the Abelian integrals of the first kind corresponding to the algebraic function in question. On the other hand, except in certain exceptional cases, we can find a fundamental system of integrals of the first kind such that the normal periods of any one of them are linear functions, with integer coefficients, of the normal periods of the first. I was thus led to express the condition I was looking for in the form of certain relations between the normal periods of the integrals of the first kind that can be formed with the algebraic function in question.

The methods of integration by Abelian functions, on the other hand, do not fit into the general method. We are led to them by trying to generalize the methods of integration by elliptic functions (10). As we know, the theory of elliptic functions lets us calculate the integrals of second-order linear equations in three entirely different cases:

1\textsuperscript{o} When the coefficients are rational and there are three singular points such that the differences between the roots of the three determining equations are, in order, $\frac12$, $\frac13$, and $\frac16$, or $\frac12$, $\frac14$, and $\frac14$, or again $\frac13$, $\frac13$, and $\frac13$;

2\textsuperscript{o} When the coefficients are rational and there are four singular points such that the difference between the roots of each determining equation is $\frac12$;

3\textsuperscript{o} When the coefficients are doubly periodic and the integrals have no singularities other than poles.

\Folio{XX}%
Mr.
\textsc{Appell} generalized the third case by showing that when the group of the linear equation reduces to a pencil, the logarithmic derivative of certain integrals is algebraic and the integration can be carried out by Abelian functions. I wanted to generalize the first and second cases in the same way.

In this way I arrived at infinitely many third-order linear equations with algebraic coefficients whose integrals can be expressed in terms of Abelian functions of two variables. Similarly, Abelian functions of $p$ variables let us integrate infinitely many linear equations of order $p+1$.

I then briefly set out the principal properties of the groups of these equations.

I also looked for cases in which nonlinear equations can be integrated algebraically, but I confined myself to equations of the first order and first degree.

Mr. \textsc{Darboux} had opened the way. I followed it in my turn in two memoirs published in the \emph{Rendiconti del Circolo Matematico di Palermo} (219, 221). The problem must be put this way: given a differential equation, decide in finitely many operations whether it can be integrated algebraically or not. The problem could obviously count as solved if we knew how to find an upper bound for the degree of the general integral, assuming it is algebraic.

After giving a number of numerical relations among the degree of the general integral, its genus, the numbers of singular points of the various kinds, the number of special values for which the algebraic curve representing the general integral breaks up, and the degrees of the components, I solve the problem in one special case, when the two characteristic integers for every saddle are both equal to 1.

In the general case I found only partial results. For example, I bounded the number of special values for which our curve breaks up and the number of components. But two integers that play a part in the problem are still unknown, which keeps me from bounding the degree except in certain special cases.

If we want to go further, the algebraic inequalities I used no longer suffice, and the difficulties to overcome are arithmetic, so to speak. I show this with a simple example in which these difficulties can be overcome by using elliptic functions.

\Folio{XXI}%
I end by studying what happens in the neighborhood of certain singular points. In the neighborhood of any node we can find two infinite series $\mathrm{X}_1$ and $\mathrm{X}_2$ in powers of the variables which, when set equal to zero, give two particular solutions of the differential equation. We then see that the general integral, if it is algebraic, reduces to a homogeneous rational function of two integer powers of $\mathrm{X}_1$ and $\mathrm{X}_2$. Now a similar expression for our general integral will correspond to each node. If we set two of these expressions equal to one another, the study of the resulting equality, which brings in Fuchsian functions, leads to several important results.

\Unit{an5}
\begin{headc} \textbf{V. — Curves defined by differential equations\\ (3, 20, 23, 74, 75, 76, 77).} \end{headc}

Even if we managed to do for an arbitrary equation what I did for linear equations, that is, to find expansions of the integrals valid throughout the plane, that would be no reason to set aside the results we can get by other methods. Those methods may reveal features that the expansions do not immediately bring out. This is what prompted me to take a new point of view, and I can think of no better way to make it clear than to reproduce what I wrote when I began this work\footnote{\emph{Journal de Liouville}, third series, vol. VII.}:

\begin{quote} “We must therefore study the functions defined by differential equations in their own right, without trying to reduce them to simpler functions, just as we have done with algebraic functions, which we once tried to reduce to radicals and now study directly, and just as we have done with integrals of algebraic differentials, which we long tried to express in finite terms.

Finding out what properties differential equations have is therefore a question of the greatest interest. A first step has already been taken in this direction by studying the given function \emph{in the neighborhood of one point of the plane}. The task today is to go further and study this function \emph{throughout
\Folio{XXII}%
the plane}. In this investigation, our starting point will obviously be what we already know about the function under study \emph{in a certain region of the plane}.

The complete study of a function consists of two parts: 1\textsuperscript{o} the qualitative part (so to speak), or the geometric study of the curve defined by the function; 2\textsuperscript{o} the quantitative part, or the numerical calculation of the values of the function.

Thus, for example, to study an algebraic equation, we begin by finding the number of real roots with the help of \textsc{Sturm}’s theorem: that is the qualitative part. Then we calculate the numerical values of these roots, which is the quantitative study of the equation. Likewise, to study an algebraic curve, we begin by \emph{constructing} it, as they say in Special Mathematics courses; that is, we find which branches are closed curves, which are infinite, and so on. After this qualitative study of the curve, we can determine a certain number of its points exactly.

Naturally, it is through the qualitative part that we must approach the theory of any function, and that is why the first problem that arises is the following: \emph{Construct the curves defined by differential equations}.

Once this qualitative study has been carried through, it will be of the greatest use in calculating the function numerically. It will lead to that calculation all the more readily because we already know convergent series that represent the desired function in a certain region of the plane, and the chief difficulty is to find a reliable guide for passing from a region where the function is represented by one series to another region of the plane where it can be expressed by a different series\footnote{These considerations did in fact guide me in my work on calculating the function numerically (24).}.

Besides, this qualitative study will be of the first importance in its own right. Several very important questions of analysis and mechanics can, in fact, be reduced to it. Take the three-body problem, for example. Can we not ask whether one of the bodies will always remain in a certain region of the sky or might go indefinitely far away; whether the distance between two of the bodies will increase or decrease indefinitely, or whether it will stay within certain bounds? Can we not ask a thousand questions of this kind, all of which will be answered once we know how to construct the trajectories of the three bodies qualitatively? And if we consider a larger number of
\Folio{XXIII}%
bodies, what is the question of the invariability of the planetary elements if not a genuine question of qualitative geometry, since to show that the major axis has no secular variations is to show that it oscillates continually within certain bounds?

Such is the vast field of discoveries that lies open to mathematicians. I did not presume to traverse it all, but I wanted at least to cross its borders, and I confined myself to a very particular case, the one that quite naturally presents itself first: the study of differential equations of the first order and first degree.” \end{quote}

I began my work, then (3, 74), by studying the curves defined by differential equations of the form
\begin{equation*}
\frac{dx}{\mathrm{X}}=\frac{dy}{\mathrm{Y}},
\tag{1}
\end{equation*}
where $\mathrm{X}$ and $\mathrm{Y}$ are polynomials in $x$ and $y$, and I first found that these curves could take the form of closed curves or of spirals. I also proved the following theorem:

\begin{quote} \emph{If a curve defined by an equation of the form (1) has no stopping point and meets any algebraic curve in only finitely many real points, it is a closed curve.} \end{quote}

To carry the study of the shape of these curves further, I first had to find out what happens in the neighborhood of an arbitrary singular point. In fact, the problem had been solved by the earlier work of \textsc{Briot} and \textsc{Bouquet} and by my own (\emph{Journal de l’École Polytechnique}, Cahier XLV, and inaugural thesis), but I had to adapt the solution to my new purpose. In the memoirs I have just cited, where I took the point of view of the theory of functions, I gave equal weight to the real and the imaginary. For my new purpose in qualitative geometry, only the real interested me, and I had to make a separate analysis. This led me to distinguish four kinds of singular points (not counting more complicated singular points that occur only in certain special cases and can be regarded as several simple singular points that have coalesced).

I gave these four kinds the following names:

\Folio{XXIV}%
1\textsuperscript{o} The \emph{saddles}, through which two curves defined by the equation pass, and only two;

2\textsuperscript{o} The \emph{nodes}, where infinitely many curves defined by the equation come together and cross;

3\textsuperscript{o} The \emph{foci}, around which these curves wind, drawing steadily closer like a logarithmic spiral;

4\textsuperscript{o} The \emph{centers}, around which these curves take the form of closed cycles that enclose one another and enclose the center. (Centers occur only in very exceptional cases.)

I then studied the distribution of these different singular points in the plane. In this way I showed that there are always some (at a finite or infinite distance), that there is a simple relation between the numbers of saddles, foci, and nodes, and that along the curve $\mathrm{X}=0$ saddles alternate with nodes or foci.

Once these problems were solved, I turned to the contacts that a given algebraic curve may have with the curves defined by equation (1). I saw that in a great many cases there are closed branches of curves that at no point touch any curve satisfying our differential equation. I called them \emph{cycles without contact} (75).

It is easy to see why it matters to find the cycles without contact. A curve defined by equation (1), in fact, can easily be seen to meet such a cycle in at most one point. Thus if we imagine a moving point tracing our curve, once it passes out of a cycle without contact it can never get back inside. In other words, if the point has once occupied a given position, it can never return to it, or even to its immediate neighborhood. The coordinates of the point will not oscillate within certain bounds and cannot be represented by trigonometric series, so that if we were to use for the trajectory of this moving point the same language astronomers use for planetary orbits, we would have to say that its orbit is \emph{unstable}.

Besides cycles without contact, there is another kind of closed curve that plays a central part in this theory: the \emph{limit cycles}. I give this name to the closed curves that satisfy our differential equation and that other curves defined by the same equation approach asymptotically without ever reaching them. This second notion is no less important than
\Folio{XXV}%
the first. Suppose, in fact, that we have drawn a limit cycle. Clearly the moving point we spoke of above can never cross it and will always stay either inside or outside it. It is true that limit cycles are generally transcendental curves that cannot be drawn exactly. But we can often draw two concentric closed algebraic curves forming a sort of ring, so that we can distinguish three regions in the plane: the interior of the ring, the annular region, and the exterior of the ring. Suppose we have proved in some way that the limit cycle lies in the annular region. Then we can be sure that if our moving point is inside the ring, it can never get outside it. Thus, despite the \emph{instability} of this moving point, we can assign upper bounds to its coordinates.

I then found that in every case one could lay out across the plane infinitely many closed curves, nested one inside another and recalling in their shape and arrangement the contour lines of a topographic map. To carry the comparison further, on this map the peaks and hollows would be represented by the nodes and foci, and the saddles by the singular points to which I gave that name above. Some of these closed curves are cycles without contact, and the others are limit cycles. Apart from these limit cycles, the curves defined by our differential equation are spirals approaching singular points and limit cycles asymptotically.

After proving that the number of limit cycles is finite except in certain exceptional cases, I gave a general method for finding that number and drawing annular regions containing one limit cycle and only one.

At the end of the memoir I gave several examples of how to apply this method. I will mention only the last of these examples, that of the equation
\[
\frac{dx}{-y+x(x^2+y^2-2x-3)(x^2+y^2-2x-8)}=
\frac{dy}{x+y(x^2+y^2-2x-3)(x^2+y^2-2x-8)}.
\]

I divided the plane into four regions bounded by the three circles\footnote{In such a way that the first region is inside the first of the circles (2), the second lies between the first and second of these circles, the third lies between the second and third, and the fourth region lies outside the third circle.}
\begin{equation*}
 x^2+y^2=1,\qquad x^2+y^2=2x+5.5,\qquad x^2+y^2=16,
\tag{2}
\end{equation*}
\Folio{XXVI}%
which are nested one inside another. Of these four regions, the second and third each contain a limit cycle and only one; the other two contain none. It follows that if, at the initial instant, our moving point is inside the first of the circles (2), it can never get outside the second, and that if it is inside the second, it can never get outside the third.

One special case deserves attention, although it occurs only very rarely: that in which all the curves defined by equation (1) are closed curves nested one inside another like the contour lines of a topographic map. This is the only case in which, to borrow another comparison from astronomy, the moving point we spoke of above has a \emph{stable} orbit. It is the only case, in fact, in which the plane cannot be crisscrossed by cycles without contact (76).

Infinitely many conditions are required for this special case to occur, and at first one might think it impossible to tell whether they are all met at once. On the contrary, this is usually very easy, and in a number of cases one can prove \emph{a priori} that all these conditions must be satisfied, in particular when we have
\[
\frac{d\mathrm{X}}{dx}+\frac{d\mathrm{Y}}{dy}=0.
\]

I applied these principles to a differential equation that \textsc{Delaunay} encountered in the theory of the Moon.

I then took up (20, 76) the study of first-order equations of higher degree of the following form:
\begin{equation*}
\mathrm{F}\left(x,y,\frac{dy}{dx}\right)=0,
\tag{3}
\end{equation*}
where $\mathrm{F}$ denotes a polynomial in $x$, $y$, and $\frac{dy}{dx}$. To study this equation more easily, I use three auxiliary variables $\xi$, $\eta$, $\zeta$, related to the original variables in such a way that $x$, $y$, and $\frac{dy}{dx}$ are rational functions of $\xi$, $\eta$, and $\zeta$, and I regard the three variables as the coordinates of a point in space. Equation (3) then means that this point lies on a certain algebraic surface. I take care to choose my new variables in such a
\Folio{XXVII}%
way that this surface has no infinite sheets and consists of a certain number of closed sheets. I consider in particular one of these sheets, which I call $\mathrm{S}$. With these conventions, one curve defined by equation (3), and only one, will pass through each nonsingular point of $\mathrm{S}$. As for the singular points, they fall into saddles, foci, nodes, and centers, and have the same properties as the points to which I gave these names above.

A notion that plays a central part here is the \emph{genus} of the sheet $\mathrm{S}$. I shall say that this sheet is of genus $0$ if it is convex like a sphere; of genus $1$ if it has a \emph{hole} like a torus; of genus $2$ if it has two holes, and so on.

I proved a very simple relation between the genus of this sheet and the numbers of saddles, foci, and nodes on it. This generalizes a relation I spoke of above that applies to equations of the first order and first degree.

The rest of the analysis, moreover, is just the same as for the curves defined by equation (1), that is, by an equation of the first degree. The sheet $\mathrm{S}$ is crossed by infinitely many closed curves, which are cycles without contact or limit cycles. There is, however, an essential difference to which I would like to draw attention. Suppose, for example, that the sheet $\mathrm{S}$ is a torus and that one of its meridian circles is a cycle without contact. Unlike what we saw with equations of the first degree, nothing prevents a curve defined by our differential equation from cutting this meridian circle at several points, or even at infinitely many points. If this happens and a moving point traces the curve from a given initial position, it will always eventually return to a position as close as we please to that initial position. We can therefore say that this moving point traces a \emph{stable} trajectory.

Thus the stability that arose only in very special cases with equations of the first degree is no longer an exception with equations of higher degree.

Moreover, the infinitely many points at which the moving point successively meets the meridian circle have an unexpected arithmetic property.

Let $\mu$ be a certain irrational number; let $\mathrm{M}_i$ be the point at which the moving point meets the meridian circle for the $i^{\text{th}}$ time. Let us find
\Folio{XXVIII}%
the circular order in which these points $\mathrm{M}_i$ occur on the circle. \emph{This order will be the same as that of the numbers $\mu i-\mathrm{E}(\mu i)$.}

Let us now turn (23, 77) to equations of the second order, which I shall write in the following form:
\begin{equation*}
\frac{dx}{\mathrm{X}}=\frac{dy}{\mathrm{Y}}=\frac{dz}{\mathrm{Z}}.
\tag{4}
\end{equation*}
Here $\mathrm{X}$, $\mathrm{Y}$, and $\mathrm{Z}$ denote polynomials in $x$, $y$, and $z$, and we regard the variables $x$, $y$, and $z$ as the coordinates of a point in space. We can then study the curves satisfying these equations, which I shall call the curves $\mathrm{C}$, and we shall see that through every point of space there passes a curve $\mathrm{C}$ and only one, provided we leave out the singular points, that is, the points of intersection of the three surfaces
\begin{equation*}
\mathrm{X}=0,\qquad \mathrm{Y}=0,\qquad \mathrm{Z}=0.
\tag{5}
\end{equation*}

The first task was to study these singular points. I found that there are four kinds (not counting singular points that occur only in very exceptional cases, such as centers):

1\textsuperscript{o} The \emph{nodes}, where all the curves $\mathrm{C}$ that pass close enough to the singular point converge;

2\textsuperscript{o} The \emph{saddles}, where infinitely many of these curves converge, together forming a surface, and through which there also passes another curve satisfying the equation and not lying on that surface;

3\textsuperscript{o} The \emph{foci}, through which one curve $\mathrm{C}$ and only one passes, while the other curves approach the singular point asymptotically, like spirals;

4\textsuperscript{o} The \emph{saddle-foci}, through which one curve $\mathrm{C}$ and only one passes, while infinitely many others, which together form a surface, approach the singular point asymptotically.

I also studied the case in which the three surfaces (5) have a curve in common, which then becomes a \emph{singular line}. I found that the various points of a singular line have properties analogous to those of the ordinary singular points we have just discussed.

In the case of first-order equations, we found a relation between the numbers of singular points of the different kinds. There is
\Folio{XXIX}%
no such relation for second-order equations. A closer analysis shows that there must be such relations for all equations of odd order, and that even-order equations, on the contrary, have none.

Still, quite a number of properties of first-order equations carry over to those of the second order. Surfaces without contact are closely analogous to cycles without contact, and we can prove, for example, that inside every surface without contact (if it is not triply connected) there are always singular points.

We saw above that it was by studying the singular points of first-order equations that we learned the main properties of the curves defined by those equations. By contrast, the theory of singular points of second-order equations is not enough on its own to take us as far in our understanding of the curves $\mathrm{C}$. We must also introduce a new notion that, to a certain extent, plays the same part as the singular points. Let $\mathrm{C}_0$ be an arbitrary \emph{closed} curve satisfying our equation, and let $\mathrm{D}$ be a domain containing all points sufficiently close to $\mathrm{C}_0$. We can study the shape and general position of the curves $\mathrm{C}$ inside this domain. We then find, apart from a great many less important cases, four main cases, as follows:

1\textsuperscript{o} Through the curve $\mathrm{C}_0$ we can pass two surfaces on which we can trace infinitely many curves $\mathrm{C}$ satisfying equations (4). The other curves $\mathrm{C}$, after entering the domain $\mathrm{D}$ and approaching $\mathrm{C}_0$, then move away from it and finally leave the domain. I have nothing to add about this first case, which tells us little about the properties of our curves.

2\textsuperscript{o} We can construct a surface $\mathrm{S}$ with a ringlike shape resembling a torus, inside which lies the curve $\mathrm{C}_0$, just as the circle formed by the centers of the meridian circles lies inside a torus. Furthermore, this surface $\mathrm{S}$ is nowhere tangent to any of the curves $\mathrm{C}$: it is a surface without contact. Consider a moving point tracing a curve $\mathrm{C}$; once it passes out of the surface $\mathrm{S}$, it can never get back inside. We therefore have \emph{instability}, and this seems to be the general case here.

3\textsuperscript{o} We can construct a surface $\mathrm{S}$ like the one we have just described, but it will not be a surface without contact. On the contrary, it will be
\Folio{XXX}%
traversed by infinitely many curves $\mathrm{C}$. Then if our moving point lies on the surface $\mathrm{S}$, it will always stay there. Moreover, if it starts from any initial position, it will always eventually return as close as we please to that position. Its orbit is therefore \emph{stable}.

4\textsuperscript{o} In the fourth case, finally, the moving point can come as close as we please to \emph{any} point of the domain $\mathrm{D}$, and if it starts from a given initial position, it will always eventually return as close as we please to that position. In this sense, then, there is \emph{stability}, and the proof of this stability would be complete if we knew how to bound the coordinates of the moving point.

Unfortunately, my methods almost never let me distinguish the third case from the fourth or, in the fourth case, find the bounds within which the coordinates of the moving point stay. This is an important gap that I have so far tried in vain to fill.

The third and fourth cases arise only if $\mathrm{X}$, $\mathrm{Y}$, and $\mathrm{Z}$ satisfy infinitely many conditions, so at first they seem very exceptional. Yet they are of great practical importance. We can also prove that they always arise if the last multiplier $\mathrm{M}$, defined by the equation
\[
\frac{d(\mathrm{MX})}{dx}+\frac{d(\mathrm{MY})}{dy}+\frac{d(\mathrm{MZ})}{dz}=0,
\]
is always single-valued and positive in the domain under consideration. Now this is precisely what happens in most applications.

To extend the preceding results to equations of order higher than the second, we must give up the geometric representation that has been so convenient for us, unless we use the language of hypergeometry in $n$ dimensions. But that language is so unfamiliar to most mathematicians that we would lose the main advantages we can expect from this representation. The results still stand, though, and we find the four cases we spoke of above. What is remarkable is that the third and fourth cases, that is, the ones that correspond to stability, occur precisely in the general equations of dynamics. This should make us all the more eager to see the gap I pointed out above filled.

To get any further, I needed to create an instrument to replace
\Folio{XXXI}%
the geometric instrument that failed me when I wanted to enter a space of more than three dimensions. This was the main reason I took up the study of Analysis situs. I shall describe my work on it later in a section of its own.

I went on with my work on curves defined by differential equations, but since my new results concern chiefly celestial mechanics, I shall present them in the fourth Part of this account\footnote{The other parts of this Analysis by H. Poincaré will precede the corresponding collection of memoirs in the later volumes of the Works of H. Poincaré.\par\hfill J. D.}.

\Folio{XXXII}%
\Unit{anb}
\begin{headc} {\large BIBLIOGRAPHY FOR THE FIRST PART:}\\[1em] {\Large DIFFERENTIAL EQUATIONS}\\[1em] {of the Analysis of the Scientific Work of Henri Poincaré, by Poincaré Himself.} \end{headc} \shortline

\begin{headu} {\scshape I. — Generalities.} \end{headu}

\begin{description}[leftmargin=3.4em,labelwidth=2.8em,style=nextline] \item[64.] Sur les propriétés des fonctions définies par les équations aux différences partielles (\emph{Inaugural thesis}, Paris, Gauthier-Villars, 1879). \item[78.] Note sur les propriétés des fonctions définies par les équations différentielles (\emph{Journal de l’École Polytechnique}, Cahier XLV, 1878, pp.~13--26). \item[83.] Sur les équations linéaires aux différentielles ordinaires et aux différences finies (\emph{American Journal of Mathematics}, vol. VII, no. 3, 1885, 56 pages). \item[57.] Sur les intégrales irrégulières des équations linéaires (\emph{Comptes rendus des séances de l’Académie des Sciences}, November 9 and 16, 1885). \item[73.] Sur les intégrales irrégulières des équations linéaires (\emph{Acta mathematica}, vol. VIII, 1886, pp.~295--344). \item[182.] Remarques sur les intégrales irrégulières des équations linéaires (réponse à M. Thomé) (\emph{Acta mathematica}, vol. 10). \item[278.] \emph{Les méthodes nouvelles de la mécanique céleste}, vol. I, chap. II (Paris, Gauthier-Villars, 1892). \end{description}

\begin{headc} {\scshape II. — Fuchsian functions.} \end{headc}

\begin{description}[leftmargin=3.4em,labelwidth=2.8em,style=nextline] \item[6.] Sur les fonctions fuchsiennes (\emph{Comptes rendus des séances de l’Académie des Sciences}, February 14 and 21, 1881). \item[9.] Sur une nouvelle application et quelques propriétés importantes des fonctions fuchsiennes (\emph{Ibid.}, April~4, 1881). \item[11.] Sur les fonctions fuchsiennes (\emph{Ibid.}, April~18, 1881). \item[13.] Sur les fonctions fuchsiennes (\emph{Ibid.}, May 23 and 30, 1881). \item[15.] Sur les fonctions fuchsiennes (\emph{Ibid.}, June~27, 1881). \item[16.] Sur les groupes kleinéens (\emph{Ibid.}, July~11, 1881). \item[17.]
\Folio{XXXIII}%
Sur une fonction analogue aux fonctions modulaires (\emph{Ibid.}, July~18, 1881). \item[18.] Sur les fonctions fuchsiennes (\emph{Ibid.}, August~8, 1881). \item[19.] Sur les fonctions fuchsiennes (\emph{Ibid.}, October~17, 1881). \item[22.] Sur les fonctions fuchsiennes (\emph{Ibid.}, January~23, 1882). \item[25.] Sur les groupes discontinus (\emph{Ibid.}, March~27, 1882). \item[26.] Sur les fonctions fuchsiennes (\emph{Ibid.}, April~10, 1882). \item[27.] Sur les fonctions fuchsiennes (\emph{Ibid.}, April~24, 1882). \item[28.] Sur une classe d’invariants relatifs aux équations linéaires (\emph{Ibid.}, May~22, 1882). \item[30.] Sur les fonctions fuchsiennes (\emph{Ibid.}, October~9, 1882). \item[34.] Sur les groupes des équations linéaires (\emph{Ibid.}, March~12, 1883). \item[36.] Sur les groupes des équations linéaires (\emph{Ibid.}, April~30, 1883). \item[37.] Sur les fonctions fuchsiennes (\emph{Ibid.}, May~21, 1883). \item[59.] Sur la transformation des fonctions fuchsiennes et la réduction des intégrales abéliennes (\emph{Ibid.}, January~4, 1886). \item[61.] Sur les fonctions fuchsiennes et les formes quadratiques ternaires indéfinies (\emph{Ibid.}, March~29, 1886). \item[65.] Théorie des groupes fuchsiens (\emph{Acta mathematica}, vol. I, 1882, pp.~1--62). \item[66.] Mémoire sur les fonctions fuchsiennes (\emph{Acta mathematica}, vol. I, 1883, pp.~193--294). \item[68.] Mémoire sur les groupes kleinéens (\emph{Acta mathematica}, vol. III, 1883, pp.~49--92). \item[69.] Sur les groupes des équations linéaires (\emph{Acta mathematica}, vol. IV, 1884, pp.~201--312). \item[70.] Mémoire sur les fonctions zêtafuchsiennes (\emph{Acta mathematica}, vol. V, 1884, pp.~209--278). \item[101.] Sur les fonctions uniformes qui se reproduisent par des substitutions linéaires (\emph{Mathematische Annalen}, vol. XIX, 1882, pp.~553--564; vol. XX, 1882, pp.~52--53). \item[104.] Memoir submitted for the Grand Prize in Mathematical Sciences, 1880.

“To improve the theory of linear differential equations in a single independent variable in some important respect.”

This memoir, which received a very honorable mention, was not published in its original form. \item[174.] Les fonctions fuchsiennes et l’équation $\Delta u=e^u$ (\emph{Comptes rendus des séances de l’Académie des Sciences}, vol. 126, 1898, p. 627). \item[191.]
\Folio{XXXIV}%
Les fonctions fuchsiennes et l’Arithmétique (\emph{Journal de Mathématiques pures et appliquées} [Journal de Liouville], 4th series, 1887). \item[197.] Les fonctions fuchsiennes et l’équation $\Delta u=e^u$ (\emph{Journal de Mathématiques pures et appliquées}, 5th series, vol. IV, 1898). \end{description}

\begin{headc} {\scshape III. — Nonlinear equations.} \end{headc}

\begin{description}[leftmargin=3.4em,labelwidth=2.8em,style=nextline] \item[24.] Sur l’intégration des équations différentielles par les séries (\emph{Comptes rendus des séances de l’Académie des Sciences}, February~27, 1882). \item[48.] Sur un théorème de M. Fuchs (\emph{Comptes rendus des séances de l’Académie des Sciences}, July~15, 1884). \item[71.] Sur un théorème de M. Fuchs (\emph{Acta mathematica}, vol. VII, 1885, pp.~1--32). \end{description}

\begin{headc} {\scshape IV. — Integration of equations}\\ {\scshape by algebraic and Abelian functions.} \end{headc}

\begin{description}[leftmargin=3.4em,labelwidth=2.8em,style=nextline] \item[7.] Sur les équations différentielles linéaires à intégrales algébriques (\emph{Comptes rendus des séances de l’Académie des Sciences}, March~21, 1881). \item[10.] Sur l’intégration des équations linéaires par le moyen des fonctions abéliennes (\emph{Comptes rendus des séances de l’Académie des Sciences}, April~11, 1881). \item[40.] Sur l’intégration algébrique des équations linéaires (\emph{Comptes rendus des séances de l’Académie des Sciences}, November 5 and 26, 1883). \item[124.] Sur l’intégration algébrique des équations différentielles (\emph{Comptes rendus des séances de l’Académie des Sciences}, April~13, 1891). \item[219.] Sur l’intégration algébrique des équations différentielles du premier ordre et du premier degré (\emph{Rendiconti del Circolo Matematico di Palermo}, vol. 5). \item[221.] Sur l’intégration algébrique des équations différentielles du premier ordre et du premier degré (\emph{Rendiconti del Circolo Matematico di Palermo}, vol. 11). \end{description}

\begin{headc} {\scshape V. — Curves defined by differential equations.} \end{headc}

\begin{description}[leftmargin=3.4em,labelwidth=2.8em,style=nextline] \item[3.] Sur les courbes définies par une équation différentielle (\emph{Comptes rendus des séances de l’Académie des Sciences}, March~22, 1880). \item[20.] Sur les courbes définies par les équations différentielles (\emph{Comptes rendus des séances de l’Académie des Sciences}, December~5, 1881). \item[23.] Sur les points singuliers des équations différentielles (\emph{Comptes rendus des séances de l’Académie des Sciences}, February~13, 1882). \item[74.]
\Folio{XXXV}%
Mémoire sur les courbes définies par une équation différentielle (first part) (\emph{Journal de Mathématiques pures et appliquées}, 3rd series, vol. VII, pp.~375--422, November and December 1881). \item[75.] Id. (second part) (same journal, 3rd series, vol. VIII, August 1882, pp.~251--296). \item[76.] Id. (third part) (same journal, 4th series, vol. I, 1885, pp.~167--244). \item[77.] Id. (fourth part) (same journal, 4th series, vol. II, 1886, pp.~151--217). \end{description}

\ornament

\Folio{XXXVI}%
\par\Needspace{13\baselineskip}
\clearpage
\Unit{early}
\begin{headc} {\Large NOTE}\\[0.8em] {\small ON}\\[0.8em] {\LARGE THE PROPERTIES OF FUNCTIONS DEFINED}\\[0.8em] {\small BY}\\[0.8em] {\Large DIFFERENTIAL EQUATIONS.}\\[1.2em] {\small (\emph{Journal de l’École Polytechnique}, Cahier 45, 1878, pp.~13--26.)} \end{headc} \shortline

Messrs. Briot and Bouquet studied the properties of functions defined by differential equations. They proved that when the derivative is a holomorphic function of $y$ and $x$, the equation admits an integral $y$ that is a holomorphic function of $x$. They then examined what happens when the derivative ceases to be a holomorphic function of $x$ and $y$, and showed that two cases could arise:

1\textsuperscript{o} $y$ is a holomorphic function of $x$ or of $x^{\frac1n}$, where $n$ is any integer;

2\textsuperscript{o} $y$ is a function with more complex singularities. In this case the differential equation can be reduced to one of the three forms
\[
\begin{array}{lll}
x\dfrac{dy}{dx}=f(x,y), & \dfrac{df}{dy}\gtrless0, & \text{for } x=0,\quad y=0,\\\noalign{\vskip 5pt}
x\dfrac{dy}{dx}=f(x,y), & \dfrac{df}{dy}=0, & \text{''} x=0,\quad y=0,\\\noalign{\vskip 5pt}
\cdots\cdots\cdots & \cdots\cdots & \text{''} \cdots\cdots\quad \cdots\cdots,\\\noalign{\vskip 5pt}
x^m\dfrac{dy}{dx}=f(x,y), & &
\end{array}
\]
where $f(x,y)$ is holomorphic in $x$ and $y$. The first of these forms will arise if the given differential equation is algebraic and is the most general \emph{of its degree}.

\Folio{XXXVII}%
It is also the one that Messrs. Briot and Bouquet studied in particular, and it is the one to which the present study will be confined.

Messrs. Briot and Bouquet proved that:

1\textsuperscript{o} If $\dfrac{df}{dy}$, at $x=y=0$, is not a positive integer, the equation admits a holomorphic integral that vanishes with $x$;

2\textsuperscript{o} If $\dfrac{df}{dy}$, at $x=y=0$, is rational and positive, but not an integer, the equation admits infinitely many integrals holomorphic in $x^{\frac1m}$, where $m$ is the denominator of $\dfrac{df}{dy}$;

3\textsuperscript{o} If $\dfrac{df}{dy}$, at $x=y=0$, has negative real part, the equation admits no integral that vanishes with $x$ other than the holomorphic integral;

4\textsuperscript{o} If $\dfrac{df}{dy}$, at $x=y=0$, has positive real part, the equation admits, besides the holomorphic integral, infinitely many nonholomorphic integrals that vanish with $x$.

But these mathematicians left aside the study of the nonholomorphic integrals. For these integrals we prove:

1\textsuperscript{o} That if $\dfrac{df}{dy}=\lambda$ at $x=y=0$, they are holomorphic in $x$ and $x^\lambda$ if $\lambda$ is not a positive integer and has positive real part;

2\textsuperscript{o} That if $\dfrac{df}{dy}$ at $x=y=0$ is a positive integer, they are holomorphic in $x$ and $x\mathrm{L}x$.

In what cases can a function $y$ defined by a differential equation of the form
\begin{equation*}\tag{1}
x\frac{dy}{dx}=f(x,y),
\end{equation*}
where $f$ is a holomorphic function of $x$ and $y$ near $x=0$, $y=0$, be represented near $x=0$ by a convergent double series in ascending powers of $x$ and $x^\lambda$, where $\lambda$ is any real or complex number?

Suppose this is possible, and let us see what the coefficients of the series must be. We will have
\[
y\equiv\varphi(x,z),\qquad z=x^\lambda,
\]
\Folio{XXXVIII}%
where $y$ is a holomorphic function of $x$ and $z$ near $x=0$ and $z=0$.

In equation (1), replace $y$ by its value $\varphi(x,z)$ and $\dfrac{dy}{dx}$ by its value $\dfrac{d\varphi}{dx}+\dfrac{dz}{dx}\dfrac{d\varphi}{dz}$ or $\dfrac{d\varphi}{dx}+\lambda x^{\lambda-1}\dfrac{d\varphi}{dz}$:
\[
x\frac{dy}{dx}=x\frac{d\varphi}{dx}+\lambda z\frac{d\varphi}{dz}.
\]
Now differentiate equation (1), as thus transformed, any number of times with respect to $x$ and any number of times with respect to $z$. We will have the following series of equations:
\begin{align*}
x\frac{d^2y}{dx^2}+\lambda z\frac{d^2y}{dx\,dz}+\frac{dy}{dx}
&=\frac{df}{dx}+\frac{df}{dy}\frac{dy}{dx},\\
x\frac{d^2y}{dx\,dz}+\lambda z\frac{d^2y}{dz^2}+\lambda\frac{dy}{dz}
&=\frac{df}{dy}\frac{dy}{dz},\\
x\frac{d^3y}{dx^3}+\lambda z\frac{d^3y}{dx^2\,dz}+2\frac{d^2y}{dx^2}
&=\frac{d^2f}{dx^2}+2\frac{dy}{dx}\frac{d^2f}{dy\,dx}+\frac{d^2f}{dy^2}\frac{dy^2}{dx^2}+\frac{d^2y}{dx^2}\frac{df}{dy},\\[-0.2em]
&\hspace{6em}\cdots\cdots\cdots\cdots\cdots\cdots
\end{align*}

Let us see what makes up the equation obtained by $m$ differentiations with respect to $x$ and $n$ with respect to $z$:

1\textsuperscript{o} I say that the left-hand side will be
\[
x\frac{d^{m+n+1}y}{d^{m+1}x\,d^nz}+\lambda z\frac{d^{m+n+1}y}{d^m x\,d^{n+1}z}+(m+n\lambda)\frac{d^{m+n}y}{d^m x\,d^nz}.
\]
Indeed, if this is true for the integers $m$, $n$, it will also be true for the integers $m+1$, $n$, or for $n+1$, $m$. In fact, differentiate the preceding expression with respect to $x$ and then with respect to $z$. We will have
\begin{align*}
x\frac{d^{m+n+2}y}{d^{m+2}x\,d^nz}+\lambda z\frac{d^{m+n+2}y}{d^{m+1}x\,d^{n+1}z}+(m+1+n\lambda)\frac{d^{m+n+1}y}{d^{m+1}x\,d^nz},\\
x\frac{d^{m+n+2}y}{d^{m+1}x\,d^{n+1}z}+\lambda z\frac{d^{m+n+2}y}{d^m x\,d^{n+2}z}+(m+\lambda+n\lambda)\frac{d^{m+n+1}y}{d^m x\,d^{n+1}z}.
\end{align*}

2\textsuperscript{o} I say that the right-hand side will consist of a sum of products with the following factors: 1\textsuperscript{o} a positive constant coefficient; 2\textsuperscript{o} a partial derivative of $f$ with respect to $x$ and $y$; 3\textsuperscript{o} various factors of the form $\dfrac{d^{\alpha+\beta}y}{d^\alpha x\,d^\beta z}$, where $\alpha\le m$, $\beta\le n$.

Moreover, $\dfrac{d^{m+n}y}{d^m x\,d^n z}$ occurs only in a term in which it is multiplied by $\dfrac{df}{dy}$.

\Folio{XXXIX}%
Indeed, a single differentiation with respect to $x$ or $z$ easily shows that if this is true for the integers $m$, $n$, it is still true for the integers $m+1$, $n$ and $m$, $n+1$.

With this established, let us see how we can determine the successive coefficients
\[
\frac{1}{1.2\ldots m\,1.2\ldots n}\frac{d^{m+n}y}{d^m x\,d^nz}.
\]
Notice that $x$ and $z$ are zero. The left-hand side of each equation will reduce to $\dfrac{d^{m+n}y}{d^m x\,d^nz}(m+n\lambda)$; the second equation will become $\lambda=\dfrac{df}{dy}$, while $\dfrac{dy}{dz}$ can take any value.

If we move the term $\dfrac{d^{m+n}y}{d^m x\,d^n z}\dfrac{df}{dy}$ to the left-hand side, that side becomes $\dfrac{d^{m+n}y}{d^m x\,d^n z}\,[m+(n-1)\lambda]$, and the right-hand side now contains only terms in $\dfrac{d^{\alpha+\beta}y}{d^\alpha x\,d^\beta z}$, where $\alpha\le m$, $\beta\le n$, $\alpha+\beta<m+n$. We can therefore calculate each of the partial derivatives of $y$ in turn.

1\textsuperscript{o} $\dfrac{d^{m+n}y}{d^m x\,d^n z}$ equals a sum of products with the following factors: 1\textsuperscript{o} a positive coefficient; 2\textsuperscript{o} various partial derivatives of $f$; 3\textsuperscript{o} a product of terms of the form $\dfrac{1}{\alpha+\beta\lambda}$, where $\alpha=0,1,2,\ldots,m$, $\beta=-1,0,1,2,\ldots,n-1$.

Indeed, it is easy to see that if this holds for all values of $\dfrac{d^{\alpha+\beta}y}{d^\alpha x\,d^\beta z}$ with $\alpha\le m$, $\beta\le n$, except for $\dfrac{d^{m+n}y}{d^m x\,d^n z}$, then replacing all the known derivatives by their values in the equation for this derivative will give an expression of the same form.

2\textsuperscript{o} The factor $\dfrac{1}{a-\lambda}$ cannot occur in any of the products to a power greater than $\dfrac{m}{a}$.

Indeed, we saw that the right-hand side of these equations reduces to
\[
\Sigma \mathrm{KP}\left(\frac{d^{\alpha+\beta}y}{d^\alpha x\,d^\beta z}\right)\frac{d^{\gamma+\delta}f}{d^\gamma x\,d^\delta y},
\]
where $\mathrm{P}$ denotes a product of several factors of the same form.

If we differentiate this expression with respect to $x$, we get several terms. In each of them, either one of the $\alpha$’s increases by one, or $\gamma$ increases by one, or $\delta$ increases by one and we
\Folio{XL}%
multiply by $\dfrac{dy}{dx}$. If we differentiate with respect to $z$, none of the $\alpha$’s changes.

Thus the expression $\gamma+\Sigma\alpha$ increases by one when we differentiate with respect to $x$, and does not change under differentiations with respect to $z$. Therefore
\[
\gamma+\Sigma\alpha=m,
\qquad
\Sigma\alpha<m\Slp{h1040a}.
\]
Suppose that the power to which the factor $\dfrac{1}{a-\lambda}$ occurs is less than $\dfrac{\alpha}{a}$ for all values of $\alpha$ less than $m$, and substitute the values of these known derivatives in the expression for $\dfrac{d^{m+n}y}{d^m x\,d^n z}$, as we did above. The term $\dfrac{1}{a-\lambda}$ will occur to a power less than $\dfrac{\Sigma\alpha}{a}$ and, \emph{a fortiori}, less than $\dfrac{m}{a}$. \hfill\mbox{Q. E. D.}

Let us now see in what cases the series converges. To do this, notice that each term of the series is made up of a sum of products. Let us count each product as a term of the series and prove that the array of moduli of the resulting series converges.

\Stmt
\emph{First case.} --- Let the equation be
\[
x\frac{dy}{dx}=\alpha_0+\beta_0y+\frac{\mathrm{M}}{\left(1-\frac{x}{\mathrm{R}}\right)\left(1-\frac{y}{\mathrm{R}'}\right)},
\]
where $\alpha_0$ and $\beta_0$ are chosen so that the right-hand side vanishes at $x=y=0$ and $\lambda=\dfrac{df}{dy}=\dfrac1p$, where $p$ is an integer.

The partial derivatives of the right-hand side are all positive. So are the terms $\dfrac{1}{\alpha+\beta\lambda}$ where $\alpha$ is zero or positive and $\beta>-1$.

Thus all the terms of the series are positive. So if we prove that the terms form a convergent series when arranged in a certain way, the array of moduli of the terms of the series will converge as well.

Now, since $\lambda=\dfrac1p$, setting $x=z^p$ gives an equation of the same form, in which $\lambda=1$ and in which, consequently, as Messrs. Briot and Bouquet showed, $y$ can be expanded in a convergent series in powers of $z$, that is, of $x^{\frac1p}$.

\Folio{XLI}%
Thus in this case the series always converges, since it converges when the terms are arranged so that $m+n\lambda$ keeps increasing.

\Stmt
\emph{Second case.} --- Take the general case, except that the real part of $\lambda$ is positive:
\[
x\frac{dy}{dx}=f(x,y).
\]
We can always choose $\lambda'=\dfrac1p$ so that the real part of $\lambda$ is greater than $\lambda'$.

Now consider an equation of the form examined in the preceding case, with $\lambda$ equal to the value of $\lambda'$ we have just chosen, and with $\mathrm{M}$ the greatest modulus that $f$ can attain while the modulus of $x$ is less than $\mathrm{R}$ and that of $y$ is less than $\mathrm{R}'$. The series for this second equation will have a convergent array of moduli.

To pass from this series to the one for the given equation, we need only multiply each term:

1\textsuperscript{o} By the ratio of the partial derivatives of $f$ to those of the right-hand side of the second equation, a ratio always less than 1, since each derivative of $f$ is smaller than the corresponding derivative of $\dfrac{\mathrm{M}}{\left(1-\frac{x}{\mathrm{R}}\right)\left(1-\frac{y}{\mathrm{R}'}\right)}$;

2\textsuperscript{o} By the ratio $\dfrac{x^m x^{n\lambda}}{x'^m x'^{n\lambda'}}$;

3\textsuperscript{o} By the ratio $\dfrac{\text{product of the }\alpha+\beta\lambda'}{\text{product of the }\alpha+\beta\lambda}$, where for the moment we consider only the terms in which $\beta$ is positive. By hypothesis the real part of $\alpha+\beta\lambda'$ is smaller than that of $\alpha+\beta\lambda$; moreover, $\alpha+\beta\lambda'$ is real. Therefore
\[
\mathrm{mod}.\,\alpha+\beta\lambda'<\mathrm{mod}.\,\alpha+\beta\lambda.
\]
Thus the ratio in question is less than 1.

4\textsuperscript{o} By the ratio $\dfrac{\text{product of the }\alpha-\lambda'}{\text{product of the }\alpha-\lambda}$.

First, since $\alpha-\lambda'$ is real and its real part is greater than that of $\alpha-\lambda$, we can always take $\alpha$ large enough for the modulus of $\dfrac{\alpha-\lambda'}{\alpha-\lambda}$ to be greater than 1.

Consequently, unless $\lambda$
\Folio{XLII}%
is a positive integer, the ratio in question can be represented by
\[
\theta^m
\frac{(1-\lambda')^m(2-\lambda')^{\frac m2}\cdots(\alpha-\lambda')^{\frac m\alpha}\cdots}
{(1-\lambda)^m(2-\lambda)^{\frac m2}\cdots(\alpha-\lambda)^{\frac m\alpha}\cdots},
\]
with $\alpha$ ranging from 1 to $\infty$, and $\theta$ cannot exceed a certain quantity $\mathrm{K}$, provided I prove that the infinite product in question converges.

Consider its $m^{\text{th}}$ root,
\[
\frac{1-\lambda'}{1-\lambda}\frac{(2-\lambda')^{\frac12}}{(2-\lambda)^{\frac12}}\cdots;
\]
Its logarithm will be the series
\[
\sum_{\alpha=1}^{\alpha=\infty}\left[\frac1\alpha \mathrm{L}\left(1-\frac{\lambda'}{\alpha}\right)-\frac1\alpha \mathrm{L}\left(1-\frac{\lambda}{\alpha}\right)\right].
\]
Multiply the general term by $\alpha^2$. We get
\[
\mathrm{L}\left(1-\frac{\lambda'}{\alpha}\right)^\alpha-\mathrm{L}\left(1-\frac{\lambda}{\alpha}\right)^\alpha,
\]
whose limit as $\alpha=\infty$ is
\[
\mathrm{L} e^{-\lambda'}-\mathrm{L} e^{-\lambda}\qquad \text{or}\qquad \lambda-\lambda',
\]
which is finite. So the series converges; let $\mu$ be its value. The product multiplying $\theta^m$ has the value $e^{m\mu}$.

Thus, to pass from the series whose convergence we proved in the first case to the series we now have to examine, we need only multiply by a term that is always less than
\[
\mathrm{K}^m e^{m\mu}\left(\frac{x}{x'}\right)^m\frac{x^{n\lambda}}{x'^{n\lambda'}}.
\]
Now we can always take the modulus of $\dfrac{x}{x'}$ small enough that, in modulus, $\mathrm{K}e^\mu\dfrac{x}{x'}<1$.

Let $x=\rho e^{i\varphi}$, $x'=\rho'e^{i\varphi'}$;
\[
\frac{x^\lambda}{x'^{\lambda'}}=\left(\frac{\rho^\lambda}{\rho'^{\lambda'}}\frac{e^{i\varphi\lambda}}{e^{i\varphi'\lambda'}}\right).
\]
\Folio{XLIII}%
Let $\lambda=\alpha+i\beta$, $\rho=e^r$. We get
\[
\frac{x^\lambda}{x'^{\lambda'}}=\frac{\rho^{\alpha}e^{-\varphi\beta}}{\rho'^{\lambda'}}e^{i(\varphi\alpha-\varphi'\lambda'+r\beta)},
\]
whose modulus is $\rho^{\alpha}e^{-\varphi\beta}\rho'^{-\lambda'}$.

Now if $\alpha$ is positive, we can always take $\rho$ small enough (whatever $\varphi$ may be) for this modulus to be less than 1. Thus every term of the first series is multiplied by a factor less than 1, so the series still converges.

Thus:

\begin{quote}\itshape Every function defined by a differential equation of the form
\[
x\frac{dy}{dx}=f(x,y),
\]
where $\dfrac{df}{dy}=\lambda$, and where $\lambda$ has positive real part and is not a positive integer, can be expanded near $x=0$ in ascending powers of $x$ and $x^\lambda$. \end{quote}

\emph{Limits of convergence.} --- The two conditions
\[
\mathrm{K}e^\mu\frac{x}{x'}<1,
\qquad
\rho^\alpha e^{-\varphi\beta}\rho'^{-\lambda'}<1
\]
show that the region of convergence is bounded both by a circle and by a logarithmic spiral. We see at the same time that the series can converge for one of the values that $x^\lambda$ can take at a given value of $x$ without also converging for other values of $x^\lambda$. When we cross the logarithmic spiral toward the origin, the number of values of $x^\lambda$ for which convergence occurs increases by one.

\emph{The arbitrary parameter.} --- The arbitrary parameter here is the value of $\dfrac{dy}{dz}$, which we were free to choose. Notice that all the terms of the series are polynomials in this parameter, so that the function $y$ can be arranged in ascending powers of $x$, of $x^\lambda$, and of this parameter.

\emph{Equations of higher order.} --- This proof would extend without difficulty to equations of higher order. Indeed, these equations can,
\Folio{XLIV}%
in cases where $z$ and $y$ are not holomorphic functions of $x^{\frac1n}$, be written in one of the forms
\[
\begin{array}{rcl}
x\dfrac{dy}{dx}&=&\lambda y+\varphi(x,y,z),\\\noalign{\vskip 5pt}
x\dfrac{dz}{dx}&=&\mu z+\psi(x,y,z),
\end{array}
\]
where $\varphi$ and $\psi$ contain neither a constant term nor terms of the first degree in $x$, $y$, $z$, or
\[
\begin{array}{rcl}
x^m\dfrac{dy}{dx}&=&f(x,y,z),\\\noalign{\vskip 5pt}
x^m\dfrac{dz}{dx}&=&f_1(x,y,z).
\end{array}
\]
In the first case, if $\lambda$ and $\mu$ are neither positive integers nor numbers with negative real part, $y$ and $z$ are holomorphic in $x$, $x^\lambda$, $x^\mu$. Indeed, if we go back to the preceding proof, we need only replace $\lambda$ by $\mu$ in a certain number of factors of the products in $m+n\lambda$.

The preceding discussion will obviously apply without any change.

\begin{headc} \emph{The case where $\lambda=1$.} \end{headc}

We left two cases out of the result we have just obtained:

1\textsuperscript{o} The case where the real part of $\lambda$ is negative. Now in this case Messrs. Briot and Bouquet proved that there was no function defined by the equation that vanishes at $x=0$\footnote{It is known that this assumes certain restrictions on how $y$ tends to zero: \emph{see} the Notes.\par\hfill (J. D.)};

2\textsuperscript{o} The case where $\lambda$ is a positive integer. This last case is easily reduced to the one where $\lambda=1$ by a very simple transformation, also due to Messrs. Briot and Bouquet. We will therefore confine ourselves to the case where $\lambda=1$.

Let
\begin{equation*}\tag{1}
x\frac{dy}{dx}=f(x,y),\qquad \frac{df}{dy}=1.
\end{equation*}
Consider the auxiliary equation
\begin{equation*}\tag{2}
x\frac{dy}{dx}=\alpha y+f(x,y),\qquad \alpha+\frac{df}{dy}=\lambda.
\end{equation*}
All the partial derivatives of the right-hand side of equation (2) are the
\Folio{XLV}%
same as for equation (1), except for the first derivative with respect to $y$. Moreover, we saw that for equation (2), $y$ could be expanded in ascending powers of $x$ and $x^\lambda$, that the coefficient of each term was a sum of monomials, and that the array of moduli of the terms formed from these individual monomials converged.

Let
\begin{equation*}\tag{3}
\mathrm{A} x^m x^{n\lambda}
\end{equation*}
be one of these monomials, and for simplicity let $\lambda$ be real. The series of monomials
\begin{equation*}\tag{4}
\mathrm{mod}.\,\mathrm{A}(\mathrm{mod}.\,x)^m(\mathrm{mod}.\,x)^{n\lambda}
\end{equation*}
also converges.

Set
\[
x^\lambda=t+x.
\]
We can expand expression (3) by the binomial formula. We get a succession of terms of the form
\begin{equation*}\tag{5}
\mathrm{AK}x^{m+p}t^{n-p}.
\end{equation*}
Replace $x^\lambda$ in the series for a moment by $z$, which will be independent of $x$. The series then converges when $x$ and $z$ have moduli below certain limits $\rho$ and $\rho_1$. Suppose that $t$ and $x$ are positive and that these conditions are met. The array of moduli of series (4) will converge, and so will that of the series
\[
\mathrm{K}\,\mathrm{mod}.\,\mathrm{A}\,x^{m+p}t^{n-p},
\]
since the terms of this second series are positive and reproduce series (4) when grouped in a certain way. The same will hold for series (5), whose terms have the same moduli as those of the preceding series, and it will still hold when we replace $t$ and $x$ by complex quantities of the same modulus.

The limits of convergence are given by the inequalities
\[
\mathrm{mod}.\,x<\rho,
\qquad
\mathrm{mod}.\,x+\mathrm{mod}.\,(x^\lambda-x)<\rho_1.
\]

Any term has the
form
\[
\mathrm{K}\frac{\mathrm{A}}{\mathrm{P}(m+n\lambda)}x^{m+p}t^{n-p},
\]
\Folio{XLVI}%
where $\mathrm{A}$ is a polynomial in the arbitrary parameter $\dfrac{dy}{dz}$, which we will denote by $\alpha$\Slp{h1046a}.

Factors of the form $\dfrac{1}{\beta-\lambda}$ cannot occur to a power greater than $\dfrac{m}{\beta}$ or, \emph{a fortiori}, to a power greater than $\dfrac{(m+p)}{\beta}$.

Consider the series obtained directly:
\[
\begin{gathered}
t=x^\lambda-x\Slp{h1046b},\\
\frac{dt}{dx}=\lambda x^{\lambda-1}-1,\\
x\frac{dy}{dx}=x\frac{dy}{dx}+(\lambda t-x)\frac{dy}{dt}.
\end{gathered}
\]
Equating this to the right-hand side of equation (2), we get
\[
x\frac{dy}{dx}+(\lambda t-x)\frac{dy}{dt}=\alpha y+f(x,y);
\]
From this, by successive differentiations and by noting that at the origin
\[
x=y=t=0,
\]
we get
\begin{align*}
\frac{dy}{dx}-\frac{dy}{dt}&=\frac{df}{dx}+\left(\alpha+\frac{df}{dy}\right)\frac{dy}{dx},\\
\lambda\frac{dy}{dt}&=\left(\alpha+\frac{df}{dy}\right)\frac{dy}{dt},\\[-0.2em]
&\hspace{3em}\cdots\cdots\cdots\cdots\cdots
\end{align*}
It is easy to see that when we deduce the values of the partial derivatives of $y$ from these equations, we get them in the form of a sum of monomials $\displaystyle\sum\frac{\mathrm{A}_1}{\mathrm{P}(m+n\lambda)}$; any one of these monomials, multiplied by $x^{m+p}t^{n-p}$, by $\dfrac{1}{1.2\ldots(m+p)}$, and by $\dfrac{1}{1.2\ldots(n-p)}$, is the sum of a certain number of terms of the series we have just considered.

Thus the series
\[
\sum\frac{\mathrm{A}_1}{1.2\ldots(m+p)\,1.2\ldots(n-p)\,\mathrm{P}(m+n\lambda)}x^{m+p}t^{n-p}
\]
has a convergent array of moduli.

Moreover, it is easy to see that the first two equations written above always give
\[
\alpha+\frac{df}{dy}=\lambda,\qquad \frac{dy}{dt}\ \text{remaining arbitrary},
\]
\Folio{XLVII}%
and if we take
\[
\frac{dy}{dt}=\alpha,
\]
we will have
\[
\frac{dy}{dx}=\frac{\alpha+\dfrac{df}{dx}}{1-\lambda}.
\]
Thus, since the factor $\dfrac{1}{1-\lambda}$ can enter a monomial only if it contains $\dfrac{dy}{dx}$ to some power, if any of these monomials contains the factor $\dfrac{1}{1-\lambda}$, the numerator $\mathrm{A}_1$ will contain the factor $\alpha+\dfrac{df}{dx}$ to the same power.

Let us now return to equation (1) and find the coefficients of the series in the same way. Nothing in the preceding calculation will change except that $\lambda$ must be replaced by 1.

Of the first two equations written above, the first gives
\[
-\frac{dy}{dt}=\frac{df}{dx},
\]
and the second,
\[
\frac{dy}{dt}=\frac{df}{dy}\cdot\frac{dy}{dt}
\]
holds identically. Thus $\dfrac{dy}{dx}$ will become the arbitrary parameter, since we can give it an arbitrary value $\beta$.

Nothing in the series will change except that each term will be multiplied by
\begin{equation*}\tag{7}
\frac{\beta^q(1-\lambda)^q}{\left(\alpha+\dfrac{df}{dx}\right)^q}\frac{\mathrm{P}(m+n\lambda)}{\mathrm{P}(m+n)}\frac{x'^r t'^s}{x^r t^s}\Slp{h1047b}.
\end{equation*}
where $r=m+p$, $s=n-p$.

Now we know that if we suppose $\lambda<1$, the second fraction is always less than $\mathrm{K}^r$, where $\mathrm{K}$ is a finite quantity.

Since $q\le r$, the same holds for the first factor.

We can therefore always take the moduli of $x$ and $t$ small enough for the modulus of expression (7) to be less than 1.

Thus the new series converges.

\begin{quote}\itshape Every function defined by a differential equation of the
form
\[
x\frac{dy}{dx}=f(x,y),
\]
\Folio{XLVIII}%
where $\dfrac{df}{dy}=1$, can be expanded in ascending powers of $x$ and of a variable $t$ defined by $x\dfrac{dt}{dx}=t-x$, or of $x\mathrm{L}x$, near $x=0$, $y=0$. \end{quote}

The limits of convergence are given by
\[
\mathrm{mod}.\,x<\rho,
\qquad
\mathrm{mod}.\,(x\mathrm{L}x)<\rho_1.
\]

The arbitrary parameter is $\dfrac{dy}{dx}$, and the function $y$ can again be expanded in ascending powers of $x$, of $t$, and of this parameter.

\ornament

\Folio{XLIX}%
\par\Needspace{19\baselineskip}
\clearpage
\Unit{thesis}
\begin{headc} (THESES submitted to the PARIS FACULTY OF SCIENCES for the degree of Doctor of Mathematical Sciences, defended on August~1, 1879, before the examining committee: Messrs. Bouquet, \emph{Chair}; O. Bonnet, Darboux, \emph{Examiners}.) \end{headc} \shortline

\begin{headu} {\large FIRST THESIS.} \end{headu} \ornament

\begin{headc} {\Large ON THE PROPERTIES OF FUNCTIONS}\\[0.5em] {\small DEFINED BY}\\[0.5em] {\large PARTIAL DIFFERENTIAL EQUATIONS.} \end{headc} \ornament

\begin{headu} {\large INTRODUCTION.} \end{headu}

Mathematicians began to tackle the problem of integrating partial differential equations as early as the last century; but it was not until the beginning of this century that Cauchy and Jacobi managed to reduce the integration of first-order partial differential equations entirely to that of ordinary differential equations.

The question was not settled, however, for this last problem, the integration of ordinary differential equations, was far from solved. Even the existence of the integral had not been rigorously proved.

Cauchy takes up this new problem and, in vol. XIV of the \emph{Comptes rendus des séances de l'Académie des Sciences} (pp.~1020--1023), devises a new method to solve it, which he calls the \emph{calculus of limits}. He proves that ordinary differential equations admit an integral and completely determines this integral, or rather an element of it, by showing that in general it can be represented by a series
\Folio{L}%
in ascending powers of the variable that converges within certain limits. This is therefore a complete integration, but it does not tell us the value of the function we are after for an arbitrary value of the variable; it tells us only when the modulus of the variable stays below a given quantity.

In vol. XV of the \emph{Comptes rendus des séances de l'Académie des Sciences}, he applies the methods of the calculus of limits first to linear partial differential equations of the first order (pp.~44--58), then to an arbitrary system of partial differential equations of arbitrary order (pp.~85--101). He seeks the integral of these equations that is required to reduce to certain given functions of the other independent variables when one variable vanishes, and proves that in general this integral, too, can be represented by a series in ascending powers of the variables.

Finally, in vol. XVI (p. 572), he asks how to approach the problem when the particular integral under study is subject to conditions other than that of reducing to certain given functions of the other variables when one variable vanishes.

Thus, in the most general case, the problem before us was completely solved by Cauchy.

Two mathematicians have since taken it up again. In an inaugural thesis published in vol. 80 of the \emph{Journal de Crelle} (p. 1 and following), Madame Kovalevskaya proved again some theorems that Cauchy had already found. Finally, Mr. Darboux published a new proof of them in vol. LXXX of the \emph{Comptes rendus des séances de l'Académie des Sciences} (p. 101). There are still cases, however, in which Cauchy’s theorem does not apply and in which the integral of an ordinary or a partial differential equation cannot be represented by a convergent series in ascending powers of the variables.

For ordinary differential equations, these exceptional cases were studied by Messrs. Briot and Bouquet in a memoir entitled \emph{Mémoire sur les fonctions définies par les équations différentielles}, published in Cahier XXXVI of the \emph{Journal de l'École Polytechnique}.

My purpose in this work is likewise to study, for first-order partial differential equations, the exceptional cases in which Cauchy’s theorem no longer applies.

\Folio{LI}%
These cases are of two kinds: either the difficulty comes not from the form of the given equation itself but from the way the particular integral under study is defined, or it is due to the form of the given equation. Hence the natural division of this work into two parts. The first will deal with exceptions of the first kind and will lead us to see that we can get an implicit expression for the integral by setting certain functions of the variables, the integral, and its first derivatives equal to zero, and that these functions can be represented by series in ascending powers of these quantities.

The second part deals with the second kind of singularity. But I was able to reach results only when certain coefficients satisfied certain sign conditions, and I had to leave aside the cases in which these conditions are not met.

Before taking up the main problem of this memoir, I had to study some general properties of functions in preliminary lemmas and, in particular, to see what happens when we can no longer apply the theorems of Messrs. Briot and Bouquet on functions defined by equations whose right-hand side is zero and whose left-hand side is a series in ascending powers of the variables and of the functions sought.

\Unit{th1}
\begin{headc} {\large PRELIMINARY LEMMAS.} \end{headc}

Recall that a function $z$ of $n$ variables $x_1,x_2,\ldots,x_n$ (or rather an element of this function) is said to be \emph{holomorphic} in $x_1-\alpha_1$, $x_2-\alpha_2$, $\ldots$, $x_n-\alpha_n$ when it can be represented within a certain region by a convergent series in ascending powers of $x_1-\alpha_1$, $x_2-\alpha_2$, $\ldots$, $x_n-\alpha_n$ (where $\alpha_1,\alpha_2,\ldots,\alpha_n$ are given constants).

For this to hold, it is necessary and sufficient that the function $z$ remain finite, continuous, and single-valued while the moduli of $x_1-\alpha_1$, $x_2-\alpha_2$, $\ldots$, $x_n-\alpha_n$ stay below certain given quantities.

\begin{headc} \textbf{Messrs. Briot and Bouquet’s Theorem.} \end{headc}

Messrs. Briot and Bouquet proved that \emph{if $p$ functions $z_1,z_2,\ldots,z_p$ of $n$ variables $x_1,x_2,\ldots,x_n$ are defined by $p$ equations whose right-hand}
\Folio{LII}%
\emph{side is zero and whose left-hand sides are $p$ functions holomorphic in $z_1-\beta_1$, $z_2-\beta_2$, $\ldots$, $z_p-\beta_p$, $x_1-\alpha_1$, $x_2-\alpha_2$, $\ldots$, $x_n-\alpha_n$ (the $\alpha$ and the $\beta$ being constants), if these $p$ equations are satisfied when we set}
\[
z_1=\beta_1,\quad z_2=\beta_2,\quad \ldots,\quad z_p=\beta_p,
\quad x_1=\alpha_1,\quad x_2=\alpha_2,\quad \ldots,\quad x_n=\alpha_n,
\]
\emph{and if for the same set of values the functional determinant of the left-hand sides of the $p$ equations with respect to the $p$ functions $z$ is nonzero, then the $p$ functions $z$ thus defined are holomorphic in $x_1-\alpha_1$, $x_2-\alpha_2$, $\ldots$, $x_n-\alpha_n$.}

I will make frequent use of this theorem in what follows, and in particular I will use it to prove the lemmas that follow.

\Stmt
\emph{Definition.} --- We will say that a function $z$ of $n$ variables $x_1,x_2,\ldots,x_n$ is \emph{algebroid} of degree $m$ in $x_1-\alpha_1$, $x_2-\alpha_2$, $\ldots$, $x_n-\alpha_n$ when it satisfies an equation of the form
\[
(z-\beta)^m+\mathrm{A}_{m-1}(z-\beta)^{m-1}+\cdots+\mathrm{A}_1(z-\beta)+\mathrm{A}_0=0,
\]
where $\mathrm{A}_{m-1},\ldots,\mathrm{A}_1,\mathrm{A}_0$ are series in ascending powers of $x_1-\alpha_1$, $x_2-\alpha_2$, $\ldots$, $x_n-\alpha_n$, which converge while the moduli of $x_1-\alpha_1$, $x_2-\alpha_2$, $\ldots$, $x_n-\alpha_n$ stay below certain given quantities, and which vanish when
\[
x_1=\alpha_1,
\quad x_2=\alpha_2,
\quad \ldots,
\quad x_n=\alpha_n.
\]

In all that follows we will suppose that
\[
\alpha_1=\alpha_2=\cdots=\alpha_n=\beta=0.
\]
We can always do this, for otherwise we could set
\[
x_1=y_1+\alpha_1,
\quad x_2=y_2+\alpha_2,
\quad \ldots,
\quad x_n=y_n+\alpha_n,
\quad z=z_1+\beta,
\]
and with these new variables we would be back in the case where the $\alpha$ and $\beta$ are zero.

\Stmt
\textsc{Lemma I.} --- \emph{If a function $z$ is algebroid of degree $m$ in $x_1,x_2,\ldots,x_n$, and we replace $x_1,x_2,\ldots,x_n$ in it by functions holomorphic in $t$ that vanish when $t=0$, then $z$ can be expanded in a series converging within a certain region and arranged in ascending powers of $t^{1/p}$, where $p$ is an integer such that}
\[
p\le m.
\]
To see this, return to the equation
\[
z^m+\mathrm{A}_{m-1}z^{m-1}+\cdots+\mathrm{A}_1z+\mathrm{A}_0=0.
\]
\Folio{LIII}%
Replace $x_1,x_2,\ldots,x_n$ in this equation by certain functions
\[
\varphi_1(t),\quad \varphi_2(t),\quad \ldots,
\quad \varphi_n(t)
\]
holomorphic in $t$ and vanishing with it. The $\mathrm{A}$ will become holomorphic functions of $t$ and will vanish at $t=0$, since they vanish at
\[
x_1=x_2=\cdots=x_n=0.
\]
The function $z$ thus becomes a function of $t$ that can take $m$ values. When $t$ varies so that the point representing its complex value in a plane traces a contour around the point $t=0$, $p$ of these $m$ values will be permuted cyclically, like the $p$ values of $t^{1/p}$. It is clear that if we give $z$ one of these $p$ values to start with and let $t$ trace a path on which $t^{1/p}$ returns to its original value, $z$ will also return to its initial value. Moreover, $z$ remains finite while the modulus of $t$ stays below a given limit and, being a continuous function of $t$, is also a continuous function of $t^{1/p}$.

\Stmt
Thus $z$ is holomorphic in $t^{1/p}$, and it is clear, moreover, that
\[
p\le m. \qquad \text{Q. E. D.}
\]

In the next two lemmas we will consider a function $z$ of $n$ variables $x_1,x_2,\ldots,x_n$ defined by an equation
\[
\varphi(z)=0,
\]
whose left-hand side $\varphi(z)$ is a series
\[
\mathrm{A}_0+\mathrm{A}_1z+\mathrm{A}_2z^2+\cdots
\]
in ascending powers of $z$, with coefficients $\mathrm{A}_0,\mathrm{A}_1,\ldots$ that are holomorphic functions of $x_1,x_2,\ldots,x_n$.

We will suppose that when we set
\[
x_1=x_2=\cdots=x_n=0,
\]
in the $\mathrm{A}$, we have
\[
\mathrm{A}_0=\mathrm{A}_1=\mathrm{A}_2=\cdots=\mathrm{A}_{m-1}=0
\qquad (\mathrm{A}_m\gtrless0).
\]

\Stmt
\textsc{Lemma II.} --- \emph{There are $m$ functions $z$ that satisfy the preceding definition and tend to zero as $x_1,x_2,\ldots,x_n$ tend to zero.}

\Stmt
\Folio{LIV}%
Indeed, let $\varphi_0(z)$ be what $\varphi(z)$ becomes when we set
\[
x_1=x_2=\cdots=x_n=0.
\]
If we represent the real and imaginary parts of $z$ by the coordinates of a point in a plane, we can always draw a circle C in this plane centered at the point $z=0$, with radius R small enough for $\varphi_0(z)$ to vanish inside this circle only at $z=0$. With this established, it is clear that if we take the integral
\[
\int \frac{\varphi'_0(z)}{\varphi_0(z)}\,dz
\]
along any circle $\mathrm{C}_1$ concentric with C and of radius $\mathrm{R}_1<\mathrm{R}$, this integral will equal $2i\pi m$.

Now let $\varphi_1(z)$ be what $\varphi(z)$ becomes when we give $x_1,x_2,\ldots,x_n$ certain fixed nonzero values. We can always take the moduli of these fixed values small enough that: \begin{enumerate}[label=\arabic*\textsuperscript{o}, leftmargin=3em, itemsep=0pt] \item $\varphi_1(z)$ differs as little as we like from $\varphi_0(z)$; \item $\varphi'_1(z)$ differs as little as we like from $\varphi'_0(z)$; \item $\dfrac{\varphi'_1(z)}{\varphi_1(z)}$ differs as little as we like from $\dfrac{\varphi'_0(z)}{\varphi_0(z)}$; \item Finally, $\displaystyle\int \frac{\varphi'_1(z)}{\varphi_1(z)}\,dz$ taken along the circle $\mathrm{C}_1$ differs as little as we like from $\displaystyle\int \frac{\varphi'_0(z)}{\varphi_0(z)}\,dz$ taken along the same circle, that is, since this integral always equals $2i\pi$ times an integer, equals $2i\pi m$. \end{enumerate} Thus we can always take the moduli of $x_1,x_2,\ldots,x_n$ small enough for $\varphi_1(z)$ to vanish $m$ times inside the circle $\mathrm{C}_1$, \emph{however small the radius of this circle.}

Thus there are $m$ functions $z_1,z_2,\ldots,z_m$ of $x_1,x_2,\ldots,x_n$ that make the function $\varphi(z)$ vanish and that tend to zero as $x_1,x_2,\ldots,x_n$ tend to zero.
\[
\text{Q. E. D.}
\]

\Stmt
\textsc{Lemma III.} --- \emph{The $m$ functions $z_1,z_2,\ldots,z_m$ are algebroid of degree $m$ in $x_1,x_2,\ldots,x_n$.}

\Stmt
Indeed, the $m$ functions $z_1,z_2,\ldots,z_m$ are defined by the $m$ equations
\begin{equation*}\tag{1}
\varphi(z_1)=0,
\quad \varphi(z_2)=0,
\quad \ldots,
\quad \varphi(z_m)=0.
\end{equation*}
\Folio{LV}%
I will first replace system (1) by an equivalent system. For this purpose, I set
\[
f(v)=(v-z_1)(v-z_2)\cdots(v-z_m),
\qquad
f_1(v)=\frac{df}{dv},
\qquad \ldots,
\qquad
f_p(v)=\frac{d^p f}{dv^p}.
\]
I also set
\[
\begin{gathered}
\mathrm{B}_1=\sum_{i=1}^{i=m} \frac{\varphi(z_i)f_1(z_i)}{f_1(z_i)},\\
\mathrm{B}_2=\sum_{i=1}^{i=m} \frac{\varphi(z_i)f_2(z_i)}{f_1(z_i)},\qquad \ldots,\\
\mathrm{B}_p=\sum_{i=1}^{i=m} \frac{\varphi(z_i)f_p(z_i)}{f_1(z_i)},\qquad \ldots,\\
\mathrm{B}_m=\sum_{i=1}^{i=m} \frac{\varphi(z_i)f_m(z_i)}{f_1(z_i)}.
\end{gathered}
\]
It is clear that the system
\begin{equation*}\tag{2}
\mathrm{B}_1=0,
\quad \mathrm{B}_2=0,
\quad \ldots,
\quad \mathrm{B}_m=0
\end{equation*}
is equivalent to system (1).

The $\mathrm{B}$ are symmetric in $z_1,z_2,\ldots,z_m$. Moreover, they are entire functions of these variables. Indeed, the denominators $f_1(z_i)$ contain only factors of the form $z_i-z_k$, and each of these factors occurs only to the first power. Thus the $\mathrm{B}$ will be quotients of functions holomorphic in $z_1,z_2,\ldots,z_m,x_1,x_2,\ldots,x_n$ by the product of all factors of the form $z_i-z_k$. I will therefore have proved that the $\mathrm{B}$ are themselves holomorphic functions of $z_1,z_2,\ldots,z_m,x_1,x_2,\ldots,x_n$ if I show that multiplying them by $z_i-z_k$ and setting $z_i=z_k$ makes them vanish. Now this is clear: since the $\mathrm{B}$ are symmetric in $z_i$ and $z_k$, $\mathrm{B}(z_i-z_k)$ changes sign when we interchange $z_i$ and $z_k$. So it vanishes when $z_i=z_k$. Thus the $\mathrm{B}$ are holomorphic in $x_1,x_2,\ldots,x_n$ and in $z_1,z_2,\ldots,z_m$, and symmetric in these last $m$ variables.

\Folio{LVI}%
Set
\[
\mathrm{S}_1=\sum z_i,
\quad \mathrm{S}_2=\sum z_i^2,
\quad \ldots,
\quad \mathrm{S}_m=\sum z_i^m.
\]
These $m$ new variables will vanish when the $z$ do.

Moreover, we know that any polynomial symmetric in the $z$ and of degree $p$ is a polynomial in
\[
\mathrm{S}_1,\mathrm{S}_2,\ldots,\mathrm{S}_p,\quad \text{if }p\le m,
\]
and in
\[
\mathrm{S}_1,\mathrm{S}_2,\ldots,\mathrm{S}_m,
\quad \text{if }p\ge m.
\]
Thus the $\mathrm{B}$ will be holomorphic functions of $\mathrm{S}_1,\mathrm{S}_2,\ldots,\mathrm{S}_m,x_1,x_2,\ldots,x_n$.

The $\mathrm{S}$ are therefore defined as functions of the $x$ by $m$ equations whose right-hand sides are zero and whose left-hand sides are holomorphic functions of $\mathrm{S}_1,\mathrm{S}_2,\ldots,\mathrm{S}_m,x_1,x_2,\ldots,x_n$ that vanish when
\[
\mathrm{S}_1=\mathrm{S}_2=\cdots=\mathrm{S}_m=x_1=x_2=\cdots=x_n=0.
\]
Thus, by the theorem of Messrs. Briot and Bouquet, the $\mathrm{S}$ will be holomorphic in $x_1,x_2,\ldots,x_n$ if the functional determinant of the $\mathrm{B}$ with respect to the $\mathrm{S}$ does not vanish when
\[ \mathrm{S}_1=\mathrm{S}_2=\cdots=\mathrm{S}_m=x_1=x_2=\cdots=x_n=0.
\]
We must therefore calculate the functional determinant of the $\mathrm{B}$ with respect to the $\mathrm{S}$ for this set of values, and to do so we must calculate, still for the same values of the variables, the partial derivatives
\[
\frac{d\mathrm{B}_p}{d\mathrm{S}_k}.
\]

1\textsuperscript{o} If $k<m-p+1$,
\[
\frac{d\mathrm{B}_p}{d\mathrm{S}_k}=0.
\]
Indeed, if in $\varphi(z)$ we set
\[
x_1=x_2=\cdots=x_n=0,
\]
then $\varphi(z)$ becomes
\[
\lambda_m z^m+\lambda_{m+1}z^{m+1}+\cdots.
\]
Likewise, when the $x$ vanish, we have
\begin{equation*}\tag{3}
\mathrm{B}_p=\sum_{i=1}^{i=m} \frac{\lambda_m z_i^m f_p(z_i)}{f_1(z_i)}+
\sum_{i=1}^{i=m} \frac{\lambda_{m+1}z_i^{m+1} f_p(z_i)}{f_1(z_i)}+\cdots .
\end{equation*}
\Folio{LVII}%
The first term is homogeneous of degree $m-p+1$ in the $z$, the second homogeneous of degree $m-p+2$, and so on.

Thus, if we now express the $\mathrm{B}$ in terms of the $\mathrm{S}$, the first term of $\mathrm{B}_p$ in expansion (3) will give a term in $\mathrm{S}_{m-p+1}$ and terms made up of products of two or more of the $\mathrm{S}_k$ with $k<m-p+1$, but it will give no term in $\mathrm{S}_k$ $(k<m-p+1)$ independent of the other $\mathrm{S}$. The later terms of expansion (3) will give none either, for the same reasons.

Thus $\mathrm{B}_p$, expanded in terms of the $\mathrm{S}$, will contain no terms in $\mathrm{S}_k$. Therefore
\[
\frac{d\mathrm{B}_p}{d\mathrm{S}_k}=0.
\]
Thus the functional determinant of the $\mathrm{B}$ with respect to the $\mathrm{S}$ reduces, up to sign, to the product of the
\[
\frac{d\mathrm{B}_p}{d\mathrm{S}_{m-p+1}}.
\]
So to show that the determinant is nonzero, it is enough to show that none of these partial derivatives vanishes.

To calculate $\dfrac{d\mathrm{B}_p}{d\mathrm{S}_{m-p+1}}$, let us go back to expansion (3) and ask where a term in $\mathrm{S}_{m-p+1}$ can come from when we expand $\mathrm{B}_p$ in terms of the $\mathrm{S}$. It can come only from the first term of expansion (3), which for short we will call $\mathrm{T}_p$, because the later terms of (3) are homogeneous in the $z$ and of degree greater than $m-p+1$.

So we need consider only the terms coming from $\mathrm{T}_p$; we have
\[
\mathrm{T}_p=\alpha_p \mathrm{S}_{m-p+1}+\theta,
\]
where $\theta$ is a function of $\mathrm{S}_1,\mathrm{S}_2,\ldots,\mathrm{S}_{m-p}$ that vanishes with these variables, and it is $\alpha_p$ that we have to calculate. Since $\alpha_p$ is a constant independent of the $z$, we need only calculate its value for any values we choose for the $z$, for example the roots of the equation
\[
z^m-z^{p-1}-1=0.
\]
All the $\mathrm{S}_k$ are zero, and $\mathrm{S}_{m-p+1}=m-p+1$. Thus
\[
\mathrm{T}_p=\alpha_p(m-p+1).
\]
Now we have
\[
2i\pi \mathrm{T}_p=\lambda_m\int \frac{v^m f_p(v)}{f(v)}\,dv,
\]
\Folio{LVIII}%
the integral being taken along a circle of sufficiently large radius.

Indeed, the residue of the integrand at the root $v=z_i$ is
\[
\frac{z_i^m f_p(z_i)}{f_1(z_i)}.
\]
The sum of the residues of this function is therefore the sum of these quantities, that is, $\dfrac{\mathrm{T}_p}{\lambda_m}$. Now in the particular case we have chosen,
\[
f(v)=v^m-v^{p-1}-1,
\quad
f_p(v)=\mathrm{C}_m^p v^{m-p},
\quad \text{where}\quad \mathrm{C}_m^p=m(m-1)\cdots(m-p+1).
\]
Thus
\[
\frac{1}{\lambda_m}2i\pi \mathrm{T}_p=\mathrm{C}_m^p\int \frac{v^{2m-p}}{v^m-v^{p-1}-1}\,dv,
\]
\[
\frac{1}{\lambda_m}2i\pi \mathrm{T}_p=\mathrm{C}_m^p\int v^{m-p}\,dv+\mathrm{C}_m^p\int \frac{v^{m-1}+v^{m-p}}{v^m-v^{p-1}-1}\,dv.
\]
The first integral is zero. As for the second, its integrand can be expanded (since the radius of the circle of integration is very large) in a series in ascending powers of $\dfrac1v$ whose first term is $\dfrac1v$. This first term gives an integral of $2i\pi$, and the others give zero. Thus
\[
\frac{1}{\lambda_m}2i\pi \mathrm{T}_p=2i\pi \mathrm{C}_m^p,
\qquad
\mathrm{T}_p=\lambda_m \mathrm{C}_m^p,
\qquad
\alpha_p=\frac{\mathrm{C}_m^p\lambda_m}{m-p+1}=\mathrm{C}_m^{p-1}\lambda_m.
\]
So the $\alpha_p$ are nonzero; hence so is the functional determinant of the $\mathrm{B}$ with respect to the $\mathrm{S}$, and the $\mathrm{S}$ are holomorphic functions of $x_1,x_2,\ldots,x_n$.

The $m$ values of $z$, namely $z_1,z_2,\ldots,z_m$, satisfy an equation
\[
z^m+\mathrm{A}'_{m-1}z^{m-1}+\cdots+\mathrm{A}'_1z+\mathrm{A}'_0=0,
\]
where the $\mathrm{A}'$ are polynomials symmetric in $z_1,z_2,\ldots,z_m$. These polynomials are therefore also polynomials in $\mathrm{S}_1,\mathrm{S}_2,\ldots,\mathrm{S}_m$, and hence holomorphic functions of $x_1,x_2,\ldots,x_n$.

That is, the $m$ values of $z$ are algebroid of degree $m$ in $x_1,x_2,\ldots,x_n$.
\[
\text{Q. E. D.}
\]
The preceding proof assumes that the equation
\[
\varphi(z)=0
\]
\Folio{LIX}%
has
no multiple roots; but it is easy to extend it to this exceptional case.

Indeed, let us again set
\[
f(v)=(v-z_1)(v-z_2)\cdots(v-z_m)
\quad \text{and}\quad
f_p(v)=\frac{d^p f}{dv^p},
\]
where $z_1,z_2,\ldots,z_m$ stand for arbitrary quantities for the moment, and let us again set
\[
\mathrm{S}_p=\sum z_i^p;
\]
in which case $f(v)$ and $f_p(v)$ are polynomials in $v$ and the $\mathrm{S}$.

Now let
\[
2i\pi \mathrm{B}_p=\int \frac{\varphi(v)f_p(v)}{f(v)}\,dv,
\]
where the integral is taken along a circle whose radius is small enough for the series for $\varphi(v)$ to converge for certain values of the $x$, and large enough to contain the $m$ roots of the equation
\[
\varphi(v)=0
\]
for those same values of the $x$.

Suppose also that we give $z_1,z_2,\ldots,z_m$ only values whose representative points lie inside this circle.

This is always possible.

This integral is a continuous function of the $\mathrm{S}$ and the $x$, and we saw that when all the $z$ are distinct, that is, when the $\mathrm{S}$ avoid certain particular sets of values, this integral reduces to a holomorphic function of the $\mathrm{S}$ and the $x$. The same therefore holds when the $z$ cease to be all distinct.

To express that the $z$ are precisely the $m$ roots of the equation
\[
\varphi(z)=0
\]
counted with their multiplicities, we must again write that the $\mathrm{B}_p$ vanish, that is, we must set the same holomorphic functions of the $\mathrm{S}$ and the $x$ equal to zero as in the case where there are only simple roots. Thus the preceding proof applies.

\Stmt
\textsc{Corollary I.} --- \emph{If $\varphi$ is an algebroid function of $z,x_1,x_2,\ldots,x_n$
\Folio{LX}%
such that one of its values vanishes when all the equalities}
\[
z=x_1=x_2=\cdots=x_n=0,
\]
\emph{hold, but none of its values vanishes for every $z$ when all the equalities}
\[
x_1=x_2=\cdots=x_n=0,
\]
\emph{hold, and if $z$ is defined as a function of the $x$ by the equation}
\[
\varphi=0,
\]
\emph{then $z$ is an algebroid function of $x_1,x_2,\ldots,x_n$.}

\Stmt
Indeed, since the function $\varphi$ is algebroid in $z,x_1,x_2,\ldots,x_n$, it is given by an equation
\[
\varphi^m+\mathrm{A}_{m-1}\varphi^{m-1}+\cdots+\mathrm{A}_1\varphi+\mathrm{A}_0=0,
\]
where the $\mathrm{A}$ are holomorphic in $z,x_1,x_2,\ldots,x_n$.

The equation $\varphi=0$ is therefore equivalent to the equation
\[
\mathrm{A}_0=0.
\]
But $\mathrm{A}_0$ is a holomorphic function of $z,x_1,\ldots,x_n$ that vanishes when all these variables vanish, since $\varphi$ vanishes in that case, but does not vanish for every $z$ when all the $x$ vanish, since $\varphi$ does not do so in that case.

Thus $\mathrm{A}_0$ contains one or more terms involving a power of $z$ and independent of the $x$.

If $z^m$ is the lowest-degree term among these, we are back in the case studied in the preceding lemma, and $z$ is an algebroid function of degree $m$ in $x_1,x_2,\ldots,x_n$.
\[
\text{Q. E. D.}
\]

\Stmt
\textsc{Corollary II.} --- \emph{If in a holomorphic function $\mathrm{F}$ of $x_1,x_2,\ldots,x_n$ we replace these variables by $n$ functions $\varphi_1,\varphi_2,\ldots,\varphi_n$ of $p$ new variables $y_1,y_2,\ldots,y_p$, algebroid in $y_1,y_2,\ldots,y_p$ and vanishing with these variables, then $\mathrm{F}$ becomes an algebroid function of $y_1,y_2,\ldots,y_p$.}

\Stmt
Indeed, the functions $\varphi_1,\varphi_2,\ldots,\varphi_n$ can take $m_1,m_2,\ldots,m_n$ distinct values, respectively. By substituting any combination of these values in $\mathrm{F}$, we give this function
\[
m_1m_2\cdots m_n=\mathrm{M}
\]
distinct values.

\Folio{LXI}%
Let $\mathrm{F}_1,\mathrm{F}_2,\ldots,\mathrm{F}_{\mathrm{M}}$ be these values. The functions
\[
\sum_{i=1}^{i=\mathrm{M}}\mathrm{F}_i,
\quad \sum_{i=1}^{i=\mathrm{M}}\mathrm{F}_i^2,
\quad \ldots,
\quad \sum_{i=1}^{i=\mathrm{M}}\mathrm{F}_i^{\mathrm{M}}
\]
are holomorphic in the different values of $\varphi_1,\varphi_2,\ldots,\varphi_n$. Moreover, they are symmetric in the different values of $\varphi_1$, in the different values of $\varphi_2$, and so on.

Thus, if we call $\mathrm{S}_{1p}$ the sum of the $p^\text{th}$ powers of the various values of $\varphi_1$, and $\mathrm{S}_{2p}$ the sum of the $p^\text{th}$ powers of the various values of $\varphi_2$, the functions $\sum_{i=1}^{i=\mathrm{M}}\mathrm{F}_i^k$ are holomorphic in the $\mathrm{S}$, that is (since the $\mathrm{S}$ are holomorphic in the $y$), holomorphic in the $y$. In other words, the function $\mathrm{F}$ itself is algebroid in $y_1,y_2,\ldots,y_p$.
\[
\text{Q. E. D.}
\]

\Stmt
\textsc{Lemma IV.} --- \emph{If $\varphi_1,\varphi_2,\ldots,\varphi_p$ are $p$ holomorphic functions of $z_1,z_2,\ldots,z_p,x_1,x_2,\ldots,x_n$, if these functions vanish when we set all the $z$ and all the $x$ equal to zero, if the equations}
\[
\varphi_1=\varphi_2=\cdots=\varphi_p=0
\]
\emph{remain distinct when we set all the $x$ equal to zero, and if we define the $z$ as functions of the $x$ by the equations}
\[
\varphi_1=\varphi_2=\cdots=\varphi_p=0,
\]
\emph{then the $p$ functions thus defined are algebroid.}

\Stmt
Indeed, suppose $p=2$ for definiteness. Then $z_1$ and $z_2$ are defined by the equations
\[
\varphi_1=0,
\quad \varphi_2=0;
\]
$\varphi_1$ and $\varphi_2$ cannot both vanish identically when we set
\[
z_2=x_1=x_2=\cdots=x_n=0,
\]
for then the equations
\[
\varphi_1=\varphi_2=0
\]
would cease to be distinct when we set all the $x$ equal to zero and would both reduce to
\[
z_2=0.
\]
\Folio{LXII}%
Suppose it is $\varphi_1$ that does not vanish identically when
\[
z_2=x_1=x_2=\cdots=x_n=0;
\]
We can solve
\[
\varphi_1=0
\]
for $z_1$ as an algebroid function of $z_2,x_1,x_2,\ldots,x_n$ (Lemma III and Corollary I).

Substitute this value of $z_1$ in $\varphi_2$. This function will become algebroid in $z_2,x_1,x_2,\ldots,x_n$ (\emph{see} Lemma III, Corollary II). The equation
\[
\varphi_2=0
\]
therefore has an algebroid function of $z_2,x_1,x_2,\ldots,x_n$ on its left-hand side, and this function vanishes with these variables. Moreover, $\varphi_2$ does not vanish for every $z_2$ when $x_1,x_2,\ldots,x_n$ vanish. If it did, the equations
\[
\varphi_1=0,
\quad \varphi_2=0
\]
would cease to be distinct when the $x$ are zero. Thus $z_2$ is defined by the equation $\varphi_2=0$ as an algebroid function of $x_1,x_2,\ldots,x_n$. The same holds for $z_1$, since nothing distinguishes it from $z_2$.

This proves the lemma.

\Stmt
\emph{Remark.} --- Notice that in the preceding lemma we have to impose a restriction, since we suppose that the equations
\[
\varphi_1=\varphi_2=\cdots=\varphi_p=0
\]
remain distinct when the $x$ vanish.

The next two lemmas are meant to examine what happens when this restriction is not satisfied.

\Stmt
\textsc{Lemma V.} --- \emph{If a function $z$ is defined as a function of $x_1,x_2,\ldots,x_n$ by an equation}
\[
\varphi=0
\]
\emph{whose left-hand side is a holomorphic function of $z,x_1,x_2,\ldots,x_n$ that vanishes with these variables, then we can express $z,x_1,x_2,\ldots,x_n$ as algebroid functions of $n$ auxiliary variables $\mu_1,\mu_2,\ldots,\mu_n$ that vanish with these variables.}

\Stmt
Indeed, not all the partial derivatives of $\varphi$ vanish, for otherwise this function would be identically zero. Suppose that not all the partial
\Folio{LXIII}%
derivatives of order $m$ vanish, but that all derivatives of lower order do.

If among the derivatives of order $m$ that do not vanish we find, for example, $\dfrac{d^m\varphi}{dx_1^m}$, then we can express $x_1$ as an algebroid function of $z,x_2,x_3,\ldots,x_n$,
\[
x_1=f(z,x_2,x_3,\ldots,x_n),
\]
and then we need only set
\[
z=\mu_1,
\quad x_2=\mu_2,
\quad x_3=\mu_3,
\quad \ldots,
\quad x_n=\mu_n,
\quad x_1=f(\mu_1,\mu_2,\mu_3,\ldots,\mu_n)
\]
to satisfy the statement of the lemma.

If, on the other hand, we have
\[
\frac{d^m\varphi}{dz^m}=\frac{d^m\varphi}{dx_1^m}=\cdots=\frac{d^m\varphi}{dx_n^m}=0,
\]
we will set
\[
\begin{gathered}
z=\lambda_1y_1+\lambda_2y_2+\cdots+\lambda_ny_n+\lambda_{n+1}y_{n+1},\\
x_1=\alpha_{1,1}y_1+\alpha_{1,2}y_2+\cdots+\alpha_{1,n+1}y_{n+1},\\
\cdots\cdots\cdots\cdots\cdots\cdots\cdots,\\
x_n=\alpha_{n,1}y_1+\alpha_{n,2}y_2+\cdots+\alpha_{n,n+1}y_{n+1}.
\end{gathered}
\]
We can always choose the $\lambda$ and the $\alpha$ so that their determinant is nonzero and so that after the substitution
\[
\frac{d^m\varphi}{dy_{n+1}^m}\gtrless0.
\]
We will then have $y_{n+1}$ as an algebroid function of $y_1,y_2,\ldots,y_n$,
\[
y_{n+1}=f(y_1,y_2,\ldots,y_n),
\]
and again we need only set
\[
y_1=\mu_1,
\quad y_2=\mu_2,
\quad \ldots,
\quad y_n=\mu_n,
\]
\[
\begin{gathered}
z=\sum_{i=1}^{i=n}\lambda_i\mu_i+\lambda_{n+1}f(\mu_1,\mu_2,\ldots,\mu_n),\\
x_1=\sum_{i=1}^{i=n}\alpha_{1,i}\mu_i+\alpha_{1,n+1}f,\\
\cdots\cdots\cdots\cdots,\\
x_n=\sum_{i=1}^{i=n}\alpha_{n,i}\mu_i+\alpha_{n,n+1}f
\end{gathered}
\]
to satisfy the statement of the lemma.

\Stmt
\Folio{LXIV}%
\emph{Remark.} --- Notice that this new way of defining the function $z$ tells us only about an element more restricted than those that Lemmas III and IV allowed us to study. For the algebroid functions defined by those lemmas, we knew an element limited by the conditions that the moduli of $x_1,x_2,\ldots,x_n$ stay below certain given quantities, one for each variable.

The elements defined by Lemma V will be further restricted by other conditions: for example, while the moduli of the $x$ stay below certain given quantities, the moduli of
\[
\frac{x_2}{x_1},\quad \frac{x_3}{x_1},\quad \ldots,
\quad \frac{x_n}{x_1}
\]
must themselves stay below certain given quantities.

\Stmt
\textsc{Lemma VI.} --- \emph{If $p$ functions $z_1,z_2,\ldots,z_p$ of $n$ variables $x_1,x_2,\ldots,x_n$ are defined by $p$ equations}
\[
\varphi_1=0,
\quad \varphi_2=0,
\quad \ldots,
\quad \varphi_p=0
\]
\emph{whose left-hand sides are holomorphic functions of $z_1,z_2,\ldots,z_p,x_1,x_2,\ldots,x_n$ that vanish with these variables, then the functions $z_1,z_2,\ldots,z_p$ and the old variables $x_1,x_2,\ldots,x_n$ can be expressed as algebroid functions of $n$ suitably chosen new variables $\mu_1,\mu_2,\ldots,\mu_n$, with these functions vanishing when the new variables vanish.}

\Stmt
Indeed, suppose $p=2$ for definiteness. Then $z_1$ and $z_2$ are defined by the equations
\[
\varphi_1=0,
\quad \varphi_2=0.
\]
By Lemma V, we can solve $\varphi_1=0$ for the $z$ and the $x$ as algebroid functions of $n+1$ new variables, which we will call $\nu_1,\nu_2,\ldots,\nu_{n+1}$, with the functions vanishing when these variables vanish. Substitute these values in $\varphi_2$. This function will become an algebroid function of $\nu_1,\nu_2,\ldots,\nu_{n+1}$ (Lemma III, Corollary II).

Thus we have
\[
\varphi_2^m+\mathrm{A}_{m-1}\varphi_2^{m-1}+\cdots+\mathrm{A}_1\varphi_2+\mathrm{A}_0=0,
\]
where the $\mathrm{A}$ are holomorphic in $\nu_1,\nu_2,\ldots,\nu_n,\nu_{n+1}$. So setting $\varphi_2$ equal to zero amounts to setting $\mathrm{A}_0$ equal to zero.

Now by Lemma V we can
solve
\[
\mathrm{A}_0=0
\]
\Folio{LXV}%
for $\nu_1,\nu_2,\ldots,\nu_{n+1}$ as algebroid functions of $n$ new variables $\mu_1,\mu_2,\ldots,\mu_n$, vanishing when these variables vanish.

Thus the $z$ and the $x$, being algebroid functions of the $\nu$, which are algebroid functions of the $\mu$, are algebroid functions of the $\mu$. Moreover, $z$ and the $x$ vanish when the $\nu$ vanish, and the $\nu$ in turn vanish when the $\mu$ are zero, so they reduce to zero when we set
\[
\mu_1=\mu_2=\cdots=\mu_n=0. \qquad \text{Q. E. D.}
\]

\Stmt
\emph{Remark.} --- The remark on Lemma V applies equally to Lemma VI.

\begin{headc} \textbf{Generalities.} \end{headc}

We propose to study the properties of a function $z$ of $n$ variables $x_1,x_2,\ldots,x_n$ that is related to its first partial derivatives, which we will call
\[
p_1=\frac{dz}{dx_1},
\quad p_2=\frac{dz}{dx_2},
\quad \ldots,
\quad p_n=\frac{dz}{dx_n},
\]
by a relation of the form
\[
\mathrm{F}(z,x_1,x_2,\ldots,x_n,p_1,p_2,\ldots,p_n)=0.
\]
For simplicity we will suppose that $\mathrm{F}$ is a polynomial in $z$, the $p$, and the $x$, and as usual we will set
\[
\mathrm{Z}=\frac{d\mathrm{F}}{dz},
\quad \mathrm{X}_i=\frac{d\mathrm{F}}{dx_i},
\quad \mathrm{P}_i=\frac{d\mathrm{F}}{dp_i}.
\]
Like Cauchy, we will confine ourselves to studying an element of the function $z$, that is, the set of values this function takes when we let $x_1,x_2,\ldots,x_n$ range over values such that, if
\[
\alpha_1,\alpha_2,\ldots,\alpha_n
\]
are given complex constants and
\[
\beta_1,\beta_2,\ldots,\beta_n
\]
are real positive constants, then the moduli of $x_1-\alpha_1$, $x_2-\alpha_2$, $\ldots$, $x_n-\alpha_n$ stay below $\beta_1,\beta_2,\ldots,\beta_n$, respectively.

We can always suppose that
\[
\alpha_1=\alpha_2=\cdots=\alpha_n=0,
\]
\Folio{LXVI}%
for otherwise we would set
\[
x_1=y_1+\alpha_1,
\quad x_2=y_2+\alpha_2,
\quad \ldots,
\quad x_n=y_n+\alpha_n,
\]
and with these new variables we would be back in the case where the $\alpha$ are zero.

Likewise, we will always suppose that the value the function $z$ takes when the $x$ vanish is zero. For if this were not so and $z$, for example, then took a finite value $\beta$, we would set
\[
z=z_1+\beta,
\]
If $z$ took an infinite value, we would set
\[
z=\frac1{z_1},
\]
and either way we would be brought back to the case where $z$ vanishes with the $x$.

We might have to study an even more restricted element of a function, as we saw happens, for example, in cases where Lemma V applies (\emph{see} the Remark).

The study we propose to make of the equation
\[
\mathrm{F}=0
\]
involves solving three problems.

\begin{headc} \textbf{PROBLEM I.} \end{headc}

\begin{quoteu}\itshape Find which integrals $z$ of the equation $\mathrm{F}=0$ are holomorphic in $x_1,x_2,\ldots,x_n$. \end{quoteu}

\begin{headc} \textbf{PROBLEM II.} \end{headc}

\begin{quoteu}\itshape Integrate the differential equations \end{quoteu}
\begin{equation*}\tag{4}
\frac{dz}{\sum_i p_i\mathrm{P}_i}=\frac{dx_1}{\mathrm{P}_1}=\frac{dx_2}{\mathrm{P}_2}=\cdots=\frac{dx_n}{\mathrm{P}_n}=\frac{-dp_1}{\mathrm{X}_1+p_1\mathrm{Z}}=\cdots=\frac{-dp_n}{\mathrm{X}_n+p_n\mathrm{Z}}:
\end{equation*}
\begin{quote}\itshape 1\textsuperscript{o} In the form \end{quote}
\begin{equation*}\tag{5}
\varphi_1=\mathrm{K}_1,
\quad \varphi_2=\mathrm{K}_2,
\quad \ldots,
\quad \varphi_{2n}=\mathrm{K}_{2n},
\end{equation*}
\emph{where the $\mathrm{K}$ are arbitrary constants and the $\varphi$ are known functions of $z$, the $x$, and the $p$;}

\begin{quote}\itshape 2\textsuperscript{o} In the form \end{quote}
\begin{equation*}\tag{6}
x_1=\psi_1,
\quad x_2=\psi_2,
\quad \ldots,
\quad x_{n-1}=\psi_{n-1},
\quad z=\psi_n,
\quad p_1=\psi_{n+1},
\quad \ldots,
\quad p_n=\psi_{2n},
\end{equation*}
\emph{where the $\psi$ are known functions of $x_n$ and of $2n$ arbitrary constants.}

\Folio{LXVII}%
\begin{headc} \textbf{PROBLEM III.} \end{headc}

\begin{quoteu}\itshape Find the integral
\[
z=f(x_1,x_2,\ldots,x_n)
\]
that satisfies the equation $\mathrm{F}=0$ and reduces identically to a given holomorphic function of $x_1,x_2,\ldots,x_n$
\[
\beta(x_1,x_2,\ldots,x_n)
\]
when another given holomorphic function of $x_1,x_2,\ldots,x_n$
\[
\theta(x_1,x_2,\ldots,x_n)
\]
is zero. \end{quoteu}

The problem can also be stated another way. In fact, the two equations
\[
z-\beta=0,
\quad \theta=0
\]
allow us, by Lemma VI, to express $z,x_1,x_2,\ldots,x_n$ as algebroid functions of $n-1$ auxiliary variables $\mu_1,\mu_2,\ldots,\mu_{n-1}$, with these functions vanishing when the new variables vanish. Write
\[
\begin{gathered}
z=\beta_1(\mu_1,\mu_2,\ldots,\mu_{n-1}),\\
x_1=\theta_1(\mu_1,\mu_2,\ldots,\mu_{n-1}),\\
\cdots\cdots\cdots\cdots,\\
x_n=\theta_n(\mu_1,\mu_2,\ldots,\mu_{n-1}).
\end{gathered}
\]
Problem III then reads:

\begin{quote}\itshape Find an integral of the equation $\mathrm{F}=0$ that reduces identically to $\beta_1$ when we replace $x_1,x_2,\ldots,x_n$ by $\theta_1,\theta_2,\ldots,\theta_n$, respectively. \end{quote}

Cauchy and Jacobi managed at about the same time to reduce the solution of Problem III to that of Problem II. Let us briefly recall what these two great mathematicians found.

\begin{headc} \textbf{Linear equations.} \end{headc}

Suppose that the equation $\mathrm{F}=0$ is of
the form
\[
\mathrm{X}_1p_1+\mathrm{X}_2p_2+\cdots+\mathrm{X}_np_n-\mathrm{Z}=0,
\]
\Folio{LXVIII}%
where $\mathrm{X}_1,\mathrm{X}_2,\ldots,\mathrm{X}_n,\mathrm{Z}$ are known functions of $x_1,x_2,\ldots,x_n,z$. The differential equations (4), known as the \emph{characteristic equations}, then take the form
\begin{equation*}\tag{4}
\frac{dx_1}{\mathrm{X}_1}=\frac{dx_2}{\mathrm{X}_2}=\cdots=\frac{dx_n}{\mathrm{X}_n}=\frac{dz}{\mathrm{Z}}.
\end{equation*}
Suppose that Problem II has been solved, that is, that we have the integrals of equations (4) in both forms
\begin{equation*}\tag{5}
\varphi_1=\mathrm{K}_1,
\quad \varphi_2=\mathrm{K}_2,
\quad \ldots,
\quad \varphi_n=\mathrm{K}_n,
\end{equation*}
\begin{equation*}\tag{6}
x_1=\psi_1,
\quad x_2=\psi_2,
\quad \ldots,
\quad x_{n-1}=\psi_{n-1}
\quad z=\psi_n;
\end{equation*}
we will find the integral sought in Problem III by substituting, in $\varphi_1,\varphi_2,\ldots,\varphi_n$, $\beta_1,\theta_1,\theta_2,\ldots,\theta_n$ for $z,x_1,x_2,\ldots,x_n$, respectively. This will give these functions $\varphi$ the form
\[
\gamma_1(\mu_1,\mu_2,\ldots,\mu_{n-1}),
\quad
\gamma_2(\mu_1,\mu_2,\ldots,\mu_{n-1}),
\quad \ldots,
\quad
\gamma_n(\mu_1,\mu_2,\ldots,\mu_{n-1});
\]
then, substituting $\gamma_1,\gamma_2,\ldots,\gamma_n$ for $\mathrm{K}_1,\mathrm{K}_2,\ldots,\mathrm{K}_n$ in $\psi_1,\psi_2,\ldots,\psi_n$, respectively, we will have $z,x_1,x_2,\ldots,x_{n-1}$ expressed as functions of $x_n$ and the $\mu$. This will be the implicit expression for the integral sought. Then, when possible, we will eliminate the $\mu$ from the equations making up this expression and solve for the integral to get its explicit expression.

\begin{headc} \textbf{Nonlinear equations.} \end{headc}

For nonlinear equations, Cauchy first showed that, if the integral sought exists:

1\textsuperscript{o} The first-order partial derivatives $p_1,p_2,\ldots,p_n$ must reduce identically to certain functions $\omega_1,\omega_2,\ldots,\omega_n$, which are easy to determine, when $x_1,x_2,\ldots,x_n$ are replaced in them by $\theta_1,\theta_2,\ldots,\theta_n$, respectively.

2\textsuperscript{o} If the equations
\begin{equation*}\tag{4}
\frac{dz}{\sum p_i\mathrm{P}_i}=\frac{dx_1}{\mathrm{P}_1}=\cdots=\frac{dx_n}{\mathrm{P}_n}=\frac{-dp_1}{\mathrm{X}_1+p_1\mathrm{Z}}=\cdots=\frac{-dp_n}{\mathrm{X}_n+p_n\mathrm{Z}}
\end{equation*}
have been integrated in the two forms
\begin{equation*}\tag{5}
\varphi_1=\mathrm{K}_1,
\quad \ldots,
\quad \varphi_{2n}=\mathrm{K}_{2n},
\end{equation*}
\begin{equation*}\tag{6}
x_1=\psi_1,
\quad \ldots,
\quad p_n=\psi_{2n},
\end{equation*}
\Folio{LXIX}%
we will find the implicit expression for this integral as follows.

In $\varphi_1,\varphi_2,\ldots,\varphi_{2n}$, let us replace
\[
z,p_1,p_2,\ldots,p_n,x_1,x_2,\ldots,x_n
\]
by
\[
\beta_1,\omega_1,\omega_2,\ldots,\omega_n,\theta_1,\theta_2,\ldots,\theta_n;
\]
respectively. The functions $\varphi$ become functions of the $\mu$’s, which we will call
\[
y_1,y_2,\ldots,y_{2n}.
\]
In $\psi_1,\psi_2,\ldots,\psi_{2n}$, let us replace
\[
\mathrm{K}_1,\mathrm{K}_2,\ldots,\mathrm{K}_{2n}
\]
by
\[
y_1,y_2,\ldots,y_{2n},
\]
respectively. We will then have $x_1,x_2,\ldots,x_{n-1},\allowbreak z,\allowbreak p_1,p_2,\ldots,p_n$ as functions of $x_n$ and the $\mu$’s, and this will be the implicit expression for the integral sought, if it exists.

Finally, Cauchy showed that, for the function $z$ defined in this way to \emph{actually} represent an integral of the equation $\mathrm{F}=0$, it is necessary and sufficient that the functions
\[
\mathrm{J}_i=\frac{dz}{d\mu_i}-p_1\frac{dx_1}{d\mu_i}-p_2\frac{dx_2}{d\mu_i}-\cdots-p_{n-1}\frac{dx_{n-1}}{d\mu_i}
\]
vanish identically.

\Stmt
\emph{Remark I.} --- We may always assume that $\omega_1,\omega_2,\ldots,\omega_n$ are algebroid in $\mu_1,\mu_2,\ldots,\mu_{n-1}$.

Indeed, the functions $\omega_1,\omega_2,\ldots,\omega_n$ are defined by
\[
\mathrm{F}(\beta_1,\theta_1,\theta_2,\ldots,\theta_n,\omega_1,\omega_2,\ldots,\omega_n)=0
\]
and by $n-1$ equations of the form
\[
\frac{d\beta_1}{d\mu_i}=\frac{d\theta_1}{d\mu_i}\omega_1+\frac{d\theta_2}{d\mu_i}\omega_2+\cdots+\frac{d\theta_n}{d\mu_i}\omega_n.
\]
If these $n$ equations allow us to express the $\omega$’s as algebroid functions of the $\mu$’s, there is no difficulty.

If, on the contrary, they do not, then by Lemma VI we can always solve these $n$ equations for
\[
\mu_1,\mu_2,\ldots,\mu_{n-1},\omega_1,\omega_2,\ldots,\omega_n,
\]
\Folio{LXX}%
expressing them as algebroid functions of $n-1$ new variables
\[
\nu_1,\nu_2,\ldots,\nu_{n-1}.
\]
We then give these new variables the role previously played by $\mu_1,\mu_2,\ldots,\mu_{n-1}$, and it is easy to see that $\beta_1$, the $\theta$’s, and the $\omega$’s can be expressed as algebroid functions of $\nu_1,\nu_2,\ldots,\nu_{n-1}$.

\Stmt
\emph{Remark II.} --- The preceding remark does not apply when $\omega_1,\omega_2,\ldots,\omega_n$ do not retain finite values as the $\mu$’s are set to zero.

\Stmt
\emph{Remark III.} --- Among the integrals of the characteristic equations in the form
\begin{equation*}\tag{5}
\varphi_1=\mathrm{K}_1,
\quad \varphi_2=\mathrm{K}_2,
\quad \ldots,
\quad \varphi_{2n}=\mathrm{K}_{2n},
\end{equation*}
one of them, $\varphi_{2n}$ for example, is none other than the left-hand side $\mathrm{F}$ of the equation $\mathrm{F}=0$. Thus, when we take the integrals of equations (4) in the second form
\[
\tag{6} x_1=\psi_1,\quad x_2=\psi_2,\quad \ldots,\quad p_n=\psi_{2n},
\]
we can replace $\mathrm{K}_{2n}$ by zero throughout $\psi_1,\psi_2,\ldots,\psi_{2n}$.

\begin{headc} \textbf{Properties of the functions $\mathrm{J}$.} \end{headc}

We have seen that Cauchy’s method for integrating partial differential equations is subject to a restriction.

The function it leads to represents the integral sought only if certain functions $\mathrm{J}_1,\mathrm{J}_2,\ldots,\mathrm{J}_{n-1}$ vanish identically.

Now Cauchy proved:

1\textsuperscript{o} That these functions vanish when $x_n$ is replaced in them by $\theta_n(\mu_1,\mu_2,\ldots,\mu_{n-1})$;

2\textsuperscript{o} That they satisfy the equation
\[
\mathrm{P}_n\frac{d\mathrm{J}}{dx_n}=-\mathrm{JZ},
\]
that is, if $\mathrm{J}_0$ is the value of $\mathrm{J}$ when $x_n=\theta_n$,
\[
\mathrm{J}=\mathrm{J}_0e^{-\int \frac{\mathrm{Z}}{\mathrm{P}_n}\,dx_n}.
\]
\Folio{LXXI}%
Suppose we have assigned arbitrary values to the $\mu$’s, for example
\[
\mu_1=\mu_2=\cdots=\mu_{n-1}=0;
\]
the integral is taken from the value of $x_n$ corresponding to $x_n=\theta_n$, that is, from zero, to any value of this variable.

If $\mathrm{P}_n\gtrless0$, the integral
\[
\int dx_n\,\frac{\mathrm{Z}}{\mathrm{P}_n}
\]
obviously retains a finite and determinate value, and consequently, since
\[
\mathrm{J}_0=0,
\]
$\mathrm{J}$ vanishes identically.

If $\mathrm{P}_n=0$ but, for example, $\mathrm{P}_i$ is not zero, we give $x_i$ the role we had given $x_n$. That is, instead of solving equations
\begin{equation*}\tag{5}
\varphi_1=\mathrm{K}_1,
\quad \ldots,
\quad \varphi_{2n}=\mathrm{K}_{2n}
\end{equation*}
in terms of $x_n$ to put them in the form
\begin{equation*}\tag{6}
x_1=\psi_1,
\quad x_2=\psi_2,
\quad \ldots,
\quad x_{n-1}=\psi_{n-1},
\quad z=\psi_n,
\quad p_1=\psi_{n+1}
\quad \ldots,
\end{equation*}
we solve them in terms of $x_i$; the integral $\displaystyle\int dx_n\,\frac{\mathrm{Z}}{\mathrm{P}_n}$ is replaced by the integral $\displaystyle\int dx_i\,\frac{\mathrm{Z}}{\mathrm{P}_i}$, which retains a finite value, and the functions $\mathrm{J}$ still vanish.

If
\[
\mathrm{P}_1=\mathrm{P}_2=\cdots=\mathrm{P}_n=0,
\]
but
\[
\mathrm{X}_i+p_i\mathrm{Z}\gtrless0,
\]
we solve equations (5) in terms of $p_i$, and in place of the integral $\displaystyle\int dx_n\,\frac{\mathrm{Z}}{\mathrm{P}_n}$ we encounter the integral $\displaystyle\int dp_i\,\frac{\mathrm{Z}}{\mathrm{X}_i+p_i\mathrm{Z}}$, whose value is also finite.

In this case too, the functions $\mathrm{J}$ vanish identically.

We therefore need to concern ourselves with the restriction on the functions $\mathrm{J}$ only when both
\[
\mathrm{P}_1=\mathrm{P}_2=\cdots=\mathrm{P}_n=0,
\]
\[
\mathrm{X}_1+p_1\mathrm{Z}=\mathrm{X}_2+p_2\mathrm{Z}=\cdots=\mathrm{X}_n+p_n\mathrm{Z}=0.
\]

\ornament

\Folio{LXXII}%
\Unit{th2}
\begin{headc} {\Large FIRST PART.}\\[0.8em] {\small STUDY OF THE CASES IN WHICH WE DO NOT HAVE BOTH}\\[0.6em] $\mathrm{P}_1=\mathrm{P}_2=\cdots=\mathrm{P}_n=0,$\\[0.35em] $\mathrm{X}_1+p_1\mathrm{Z}=\mathrm{X}_2+p_2\mathrm{Z}=\cdots=\mathrm{X}_n+p_n\mathrm{Z}=0.$ \end{headc}

In these cases, as we have just seen, we need not concern ourselves with the condition on the J’s.

We first assume:

1\textsuperscript{o} That we wish to study an integral near the point
\[
z=x_1=x_2=\cdots=x_n=0,
\]
and that this integral is required to reduce to
\[
\beta(x_1,x_2,\ldots,x_n)
\]
when
\[
\theta(x_1,x_2,\ldots,x_n)=0,
\]
where $\beta$ and $\theta$ are holomorphic functions of the $x$’s and vanish when these variables vanish;

2\textsuperscript{o} That the functions $\omega_1,\omega_2,\ldots,\omega_n$, to which the derivatives $p_1,p_2,\ldots,p_n$ are required to reduce, as we saw above, when
\[
\theta=0,
\]
take finite values when the $x$’s vanish:
\[
y_1,\quad y_2,\quad \ldots,\quad y_n;
\]

3\textsuperscript{o} That when we substitute
\[
0,\quad 0,\quad 0,\quad \ldots,\quad 0,\quad y_1,\quad y_2,\quad \ldots,\quad y_n,
\]
in
\[
\mathrm{P}_1,\quad \mathrm{P}_2,\quad \ldots,\quad \mathrm{P}_n,
\]
\[
\mathrm{X}_1+p_1\mathrm{Z},\quad \ldots,\quad \mathrm{X}_n+p_n\mathrm{Z},
\]
for
\[
z,\quad x_1,\quad x_2,\quad \ldots,\quad x_n,\quad p_1,\quad p_2,\quad \ldots,\quad p_n,
\]
these functions do not all vanish at once.

\begin{headc} \textbf{PROBLEM I.} \end{headc}

Problem I was solved in turn by Cauchy, by Madame Kovalevskaya, and by Mr. Darboux.

\Stmt
\Folio{LXXIII}%
\textsc{Madame Kovalevskaya’s theorem.} --- \emph{If $\theta(x_1,x_2,\ldots,x_n)$ reduces identically to $x_n$, that is, if we are to study an integral that reduces to $\beta$ for $x_n=0$, then this integral is holomorphic, provided that}
\[
\mathrm{P}_n\gtrless0.
\]
(\emph{Journal de Crelle}, vol. 80, p. 13.)

\begin{headc} \textbf{PROBLEM II.} \end{headc}

I. \emph{Integrate equations} (4) \emph{in the form} (5).

This amounts to finding $2n$ distinct integrals of the linear equation
\begin{equation*}\tag{7}
\sum_i \frac{d\varphi}{dp_i}(\mathrm{X}_i+p_i\mathrm{Z})-\sum_i \frac{d\varphi}{dx_i}\mathrm{P}_i-
\frac{d\varphi}{dz}\sum_i \mathrm{P}_ip_i=0.
\end{equation*}

Now at least one of the coefficients in this equation, say $\mathrm{P}_1$, is different from zero.

Let us therefore look for $2n$ integrals of equation (7) that are required to reduce, when $x_1=0$, to the respective functions
\[
\begin{gathered}
f_1(x_2,x_3,\ldots,x_n,\allowbreak z,\allowbreak p_1,p_2,\ldots,p_n),\\
f_2(x_2,x_3,\ldots,x_n,\allowbreak z,\allowbreak p_1,p_2,\ldots,p_n),\\
\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots,\\
f_{2n}(x_2,x_3,\ldots,x_n,\allowbreak z,\allowbreak p_1,p_2,\ldots,p_n).
\end{gathered}
\]

1\textsuperscript{o} where $f_1,f_2,\ldots,f_{2n}$ are holomorphic functions of $x_2,x_3,\ldots,x_n,z,p_1-y_1,p_2-y_2,\ldots,p_n-y_n$;

2\textsuperscript{o} where $f_{2n}$ is simply what the left-hand side of $\mathrm{F}=0$ becomes when we set $x_1=0$ in it;

3\textsuperscript{o} where the functional determinant of the $f$’s with respect to
\[
x_2,\quad x_3,\quad \ldots,\quad x_n,\quad z,\quad p_1,\quad p_2,\quad \ldots,\quad p_n
\]
does not vanish when these variables reduce, respectively, to
\[
0,\quad 0,\quad \ldots,\quad 0,\quad 0,\quad y_1,\quad y_2,\quad \ldots,\quad y_n.
\]

We may always make all these assumptions.

Now, by Madame Kovalevskaya’s theorem, the $2n$ integrals defined in this way are holomorphic in
\[
x_1,\quad x_2,\quad \ldots,\quad x_n,\quad z,\quad p_1-y_1,\quad p_2-y_2,\quad \ldots,\quad p_n-y_n
\]
and, moreover, the last of them reduces to $\mathrm{F}$.

\Folio{LXXIV}%
The integrals sought for system (4) are therefore
\[
\varphi_1=\mathrm{K}_1,\quad \varphi_2=\mathrm{K}_2,\quad \ldots,\quad \varphi_{2n-1}=\mathrm{K}_{2n-1},\quad \mathrm{F}=\mathrm{K}_{2n},
\]
where $\varphi_1,\varphi_2,\ldots,\varphi_{2n-1}$ are holomorphic in $x_1,x_2,\ldots,x_n,z,p_1-y_1,\ldots,p_n-y_n$.

II. Let us now \emph{put the integrals of system} (4) \emph{in the form} (6).

This amounts to solving system (5) for all the variables that occur in it in terms of one of them, say $x_1$.

Now, at the initial values, the functional determinant of the $\varphi$’s with respect to $x_2,\ldots,x_n,\allowbreak z,\allowbreak p_1,\ldots,p_n$ is simply the functional determinant of the $f$’s with respect to the same variables, which by hypothesis is not zero.

Thus the theorem of Messrs. Briot and Bouquet applies, and we can express
\[x_2,x_3,\ldots,x_n,\allowbreak z,\allowbreak p_1,p_2,\ldots,p_n\]
as holomorphic functions of $x_1$ and the K’s:
\begin{equation*}\tag{6}
\begin{gathered}
z=\psi_1,\quad x_2=\psi_2,\quad \ldots,\quad x_n=\psi_n,\\
p_1=\psi_{n+1},\quad \ldots,\quad p_n=\psi_{2n}.
\end{gathered}
\end{equation*}

\begin{headc} \textbf{PROBLEM III.} \end{headc}

\begin{headu} \textsc{First case.} \end{headu}

\Stmt
\textsc{Theorem I.} --- \emph{When}
\[
\sum_i \mathrm{P}_i\frac{d\theta}{dx_i}
\]
\emph{does not vanish at the initial values of the variables, the integral $z$ is holomorphic.}

\Stmt
Indeed, let us make a change of variables by putting
\begin{equation*}\tag{8}
y=\theta(x_1,x_2,\ldots,x_n).
\end{equation*}
Since
\begin{equation*}\tag{9}
\sum \mathrm{P}_i\frac{d\theta}{dx_i}\gtrless0,
\end{equation*}
the initial values of the $\dfrac{d\theta}{dx_i}$ do not all vanish; suppose, for example, that
\[
\frac{d\theta}{dx_1}\gtrless0.
\]
We can then solve equation (8) for $x_1$, and we
have
\[
x_1=\mathrm{G}(y,x_2,\ldots,x_n),
\]
where $\mathrm{G}$ is holomorphic.

\Folio{LXXV}%
Let $q_1,q_2,\ldots,q_n$ be the new partial derivatives of $z$ with respect to
\[
y,\quad x_2,\quad \ldots,\quad x_n;
\]
we then have
\[
\begin{gathered}
p_1=q_1\frac{d\theta}{dx_1},\\
p_2=q_1\frac{d\theta}{dx_2}+q_2,\\
\cdots\cdots\cdots\cdots,\\
p_n=q_1\frac{d\theta}{dx_n}+q_n.
\end{gathered}
\]
Let $\mathrm{Q}_1,\mathrm{Q}_2,\ldots,\mathrm{Q}_n$ be the derivatives of $\mathrm{F}$ with respect to $q_1,q_2,\ldots,q_n$. We have
\[
\mathrm{Q}_1=\sum \mathrm{P}_i\frac{d\theta}{dx_i}\gtrless0.
\]

The integral sought is therefore required to reduce to the function
\[
\beta[\mathrm{G}(y,x_2,\ldots,x_n),x_2,\ldots,x_n],
\]
which is holomorphic in $y,x_2,\ldots,x_n$, when
\[
y=0,
\]
and, moreover,
\[
\mathrm{Q}_1\gtrless0.
\]
Thus Madame Kovalevskaya’s theorem applies, and $z$ is holomorphic in $y,x_2,\ldots,x_n$, and consequently in $x_1,x_2,\ldots,x_n$ as well.
\[
\text{Q. E. D.}
\]

\Stmt
\emph{Geometric interpretation.} --- Suppose we have only two independent variables $x$ and $y$; the integral
\[
z=f(x,y)
\]
can then be regarded as representing a surface S.

In this case it is easy to find a geometric interpretation of condition (9).

The equation $\mathrm{F}=0$ means that at the point
\[
x=y=z=0,
\]
that is, at the origin, the tangent plane P to the surface S is tangent to a given cone C.

To say that the integral $z$ is required to reduce to $\beta$ when $\theta=0$ is to say that S must pass through a given curve A, which itself passes
\Folio{LXXVI}%
through the origin, and consequently that the plane P contains the tangent T to the curve A at the origin.

We will therefore find the plane P by drawing through T a plane tangent to C. In general we can draw several, which means that we can draw several surfaces S through the curve A.

Consider one of these surfaces. To say that $y_1,y_2,\ldots,y_n$ are finite is to say that the corresponding plane P is not parallel to the $z$-axis. To say that
\[
\sum \mathrm{P}_i\frac{d\theta}{dx_i}\gtrless0,
\]
is to say that T does not lie on the cone C.

Under these conditions, the surface S can be represented by an equation setting $z$ equal to a holomorphic function of $x$ and $y$.

\begin{headc} \textsc{Second case.} \end{headc}

$y_1,y_2,\ldots,y_n$ remain finite, but condition (9) is not satisfied.

Geometrically, this means that the plane P does not contain the $z$-axis, but that T lies on the cone C.

Let us first suppose that the equation $\mathrm{F}=0$ is linear.

\Stmt
\textsc{Theorem II.} --- In this case, \emph{the integral $z$ can be expressed by setting a function $\Phi$ equal to zero, where $\Phi$ is holomorphic in $z$ and the $x$’s and vanishes when these variables vanish, provided that, if}
\[
\varphi_1=\mathrm{K}_1,\quad \ldots,\quad \varphi_n=\mathrm{K}_n
\]
\emph{represent the integrals of system} (4), \emph{and if $\varphi_1,\varphi_2,\ldots,\varphi_n$ vanish when $z$ and the $x$’s vanish, then $z-\beta$ and $\theta$ do not both vanish identically when all the $\varphi$’s are zero.}

\Stmt
Indeed, if such an expression for the integral exists, it can be written
\begin{equation*}\tag{10}
\Phi(\varphi_1,\varphi_2,\ldots,\varphi_n)=0;
\end{equation*}
$\varphi_1,\varphi_2,\ldots,\varphi_n$ are functions that represent the integrals of system (4) when set equal to constants; as we saw in solving Problem II, they are holomorphic in $z$ and the $x$’s and vanish when these variables vanish.

Moreover, $\Phi$ must vanish identically whenever both
\begin{equation*}\tag{11}
z-\beta=0,\quad \theta=0.
\end{equation*}

\Folio{LXXVII}%
Let us change variables, taking $x_1,\varphi_1,\varphi_2,\ldots,\varphi_n$ as the new variables. We will have
\begin{equation*}\tag{6}
z=\psi_1,
\quad x_2=\psi_2,
\quad \ldots,
\quad x_n=\psi_n,
\end{equation*}
where the $\psi$’s are holomorphic in $x_1$ and the $\varphi$’s and vanish when these variables vanish. (\emph{See} the solution of Problem II.)

Equations (11) then become
\[
\mathrm{B}=0,\quad \mathrm{C}=0,
\]
where $\mathrm{B}$ and $\mathrm{C}$ are holomorphic in $x_1$ and the $\varphi$’s and vanish when these variables vanish.

We would find the integral (10) by eliminating $x_1$ between these two equations.

Now $\mathrm{B}$ and $\mathrm{C}$ cannot both vanish identically for every $x_1$ when the $\varphi$’s vanish, for otherwise we would have identically
\[
z-\beta=0,\quad \theta=0
\]
when
\[
\varphi_1=\varphi_2=\cdots=\varphi_n=0,
\]
contrary to the hypotheses made at the outset.

We can therefore solve, say, $\mathrm{C}=0$ (Lemma III) for $x_1$ as an algebroid function of the $\varphi$’s. If we substitute this value of $x_1$ in $\mathrm{B}$, the latter function becomes algebroid in the $\varphi$’s; that is, it is related to the $\varphi$’s by an equation of the form
\[
\mathrm{B}^m+\mathrm{A}_{m-1}\mathrm{B}^{m-1}+\cdots+\mathrm{A}_1\mathrm{B}+\mathrm{A}_0=0,
\]
where the $\mathrm{A}$’s are holomorphic in the $\varphi$’s.

The equation $\mathrm{B}=0$ is then equivalent to $\mathrm{A}_0=0$, and the left-hand side of this equation, which is none other than the integral (10) sought, is holomorphic in the $\varphi$’s.

Thus, if we replace the $\varphi$’s by their values, $\mathrm{A}_0$ becomes a function $\Phi$ that is holomorphic in $z,x_1,x_2,\ldots,x_n$ and vanishes when these variables vanish. Setting this function equal to zero gives the integral sought, as we had to prove.

\begin{headc} \textsc{Third case.} \end{headc}

The $y$’s remain finite and condition (9) is not satisfied, but the equation $\mathrm{F}=0$ is not linear.

\Stmt
\textsc{Theorem III.} --- In this case, \emph{the integral $z$ can be expressed by setting
\Folio{LXXVIII}%
to
zero $n+1$ functions $\mathrm{F}_1,\mathrm{F}_2,\ldots,\mathrm{F}_{n+1}$ that are holomorphic in $z,x_1,x_2,\ldots,x_n,p_1-y_1,p_2-y_2,\ldots,p_n-y_n$ and vanish when these variables vanish, provided that, if}
\[
\varphi_1=\mathrm{K}_1,\quad \varphi_2=\mathrm{K}_2,\quad \ldots,\quad \varphi_{2n}=\mathrm{K}_{2n}
\]
\emph{represent the integrals of system} (4), \emph{and if $\varphi_1,\varphi_2,\ldots,\varphi_{2n}$ vanish when $z$ and the $x$’s reduce to zero and the $p$’s to the $y$’s, then the functions $z-\beta$, $p_1-\omega_1$, $p_2-\omega_2$, $\ldots$, $p_n-\omega_n$, $\theta$ do not all vanish identically at once when}
\[
\varphi_1=\varphi_2=\cdots=\varphi_{2n}=0.
\]

\Stmt
Indeed, by reasoning as we did for the preceding theorem, we would see that to find the integral sought we need only:

1\textsuperscript{o} Change variables by putting
\[
z=\psi_1,
\quad x_2=\psi_2,
\quad \ldots,
\quad x_n=\psi_n,
\quad p_1=\psi_{n+1},
\quad \ldots,
\quad p_n=\psi_{2n},
\]
where the $\psi$’s are the functions defined when equations (4) are solved in the form (6);

2\textsuperscript{o} Make this substitution in the left-hand sides of the equations
\[
z-\beta=0,
\quad p_1-\omega_1=0,
\quad \ldots,
\quad p_n-\omega_n=0,
\quad \theta=0,
\]
which then become
\[
\mathrm{B}_1=0,
\quad \mathrm{B}_2=0,
\quad \ldots,
\quad \mathrm{B}_{n+1}=0,
\quad \mathrm{B}_{n+2}=0,
\]
where the $\mathrm{B}$’s are holomorphic functions of $x_1$ and the $\varphi$’s and vanish when these variables vanish;

3\textsuperscript{o} Eliminate $x_1$ between these $n+2$ equations.

Now $\mathrm{B}_1,\mathrm{B}_2,\ldots,\mathrm{B}_{n+2}$ cannot all vanish identically at once for every $x_1$ when the $\varphi$’s vanish, because of the restriction imposed at the outset. Suppose, for example, that $\mathrm{B}_{n+2}$ is the one that does not vanish identically in this case.

We can solve $\mathrm{B}_{n+2}=0$ for $x_1$ as an algebroid function of the $\varphi$’s. Substituting this value of $x_1$ in $\mathrm{B}_1,\mathrm{B}_2,\ldots,\mathrm{B}_{n+1}$ makes these functions algebroid in the $\varphi$’s (Corollary II of Lemma III).

The integral is therefore expressed by setting $n+1$ algebroid functions of the $\varphi$’s equal to zero, or, what amounts to the same thing, by setting $n+1$ holomorphic functions of the $\varphi$’s equal to zero, or, again, $n+1$ holomorphic functions of $z,x_1,x_2,\ldots,x_n,p_1-y_1,p_2-y_2,\ldots,p_n-y_n$.
\[
\text{Q. E. D.}
\]

\Stmt
\Folio{LXXIX}%
\textsc{Theorem IV.} --- \emph{If}, in the third case, \emph{neither $z$ nor the $p$’s become indeterminate when the $x$’s vanish, then $z$ is an algebroid function of the $x$’s.}

\Stmt
Indeed, we have just seen that the integral sought was expressed by setting $n+1$ functions equal to zero, holomorphic in $z,x_1,x_2,\ldots,x_n,p_1-y_1,p_2-y_2,\ldots,p_n-y_n$ and vanishing when $z$ and the $x$’s are set equal to zero and the $p$’s to the $y$’s.

Let
\[
\mathrm{H}_1=\mathrm{H}_2=\mathrm{H}_3=\cdots=\mathrm{H}_{n+1}=0
\]
be these $n+1$ equations. If they remain distinct when the $x$’s vanish, we can apply Lemma IV to them.

But to say that they are not distinct is to say that $z$ or the $p$’s cease to be determinate when the $x$’s vanish. Now by hypothesis this does not happen, so Lemma IV applies, and therefore $z$ is an algebroid function of the $x$’s.
\[
\text{Q. E. D.}
\]

\Stmt
\emph{Remark I.} --- In the case of two variables, it is easy to find a geometric interpretation of the restrictions in the statement of the preceding theorem.

Indeed, to say that $z$ ceases to be determinate when $x$ and $y$ vanish is to say that the surface S contains the $z$-axis.

To say that $p$ and $q$ cease to be determinate when $x$ and $y$ vanish is to say that the surface S has a conical point at the origin.

If neither of these cases occurs, Theorem IV applies.

\Stmt
\emph{Remark II.} --- In the second case, the $n+1$ equations
\[
\mathrm{H}_i=0
\]
reduce to a single equation in which the $p$’s do not occur.

Theorem IV will therefore apply whenever $z$ does not become indeterminate as we set the $x$’s equal to zero.

\Stmt
\textsc{Theorem V.} --- In the second and third cases, \emph{the integral sought can be expressed by setting $z$ and the $x$’s equal to algebroid functions of $n$ new variables $\mu_1,\mu_2,\ldots,\mu_n$.}

\Stmt
Indeed, to prove this theorem we need only go back to equations
\[
\mathrm{H}_1=\mathrm{H}_2=\cdots=\mathrm{H}_{n+1}=0
\]
and apply Lemma VI to them.

\Folio{LXXX}%
The left-hand sides of these equations are holomorphic in $z,p_1-y_1,p_2-y_2,\ldots,p_n-y_n,x_1,\ldots,x_n$. Thus $z,x_1,\ldots,x_n$ can be expressed as algebroid functions of $n$ auxiliary variables $\mu_1,\mu_2,\ldots,\mu_n$.

\Stmt
\emph{Example I.} --- Let us find an integral of the equation
\[
p+q=1
\]
that reduces to $x+x^3$ when we set
\[
y=x+x^2.
\]
Equations (4), which can be written
\[
\frac{dx}{1}=\frac{dy}{1}=\frac{dz}{1},
\]
have the integrals
\begin{equation*}\tag{5}
z-x=\mathrm{K}_1,
\qquad y-x=\mathrm{K}_2,
\end{equation*}
or else
\begin{equation*}\tag{6}
z=x+\mathrm{K}_1,
\qquad y=x+\mathrm{K}_2.
\end{equation*}
Replacing $z$ and $y$ by their values (6) in the equations
\[
z=x+x^3,
\qquad y=x+x^2,
\]
gives
\[
\mathrm{K}_1=x^3,
\qquad \mathrm{K}_2=x^2,
\]
or, eliminating $x$,
\[
\mathrm{K}_1^2=\mathrm{K}_2^3,
\]
or
\[
(z-x)^2=(y-x)^3.
\]

We were in the second case, for the given equation is linear and
\[
\mathrm{P}\frac{d\theta}{dx}+\mathrm{Q}\frac{d\theta}{dy}=1-1=0.
\]
That is why we were able to express the integral by setting a holomorphic function of $x,y,z$ equal to zero:
\[
(z-x)^2-(y-x)^3;
\]
moreover, this function does not vanish for every $z$ when $x=y=0$.

Thus Theorem IV applies, and $z$ is algebroid in $x$ and $y$.

\Stmt
\emph{Example II.} --- Let us find an integral of the equation
\[
p+q(1-2z)=1
\]
that reduces to $\dfrac{x}{2}$ when we set
\[
y=x.
\]
\Folio{LXXXI}%
We are again in the second case, for the equation is linear and condition (9) is not satisfied. Theorem II therefore applies.

Equations (4), which can be written
\[
\frac{dx}{1}=\frac{dz}{1}=\frac{dy}{1-2z},
\]
have the integrals
\begin{equation*}\tag{5}
z-x=\mathrm{K}_1,
\qquad z^2+y-x=\mathrm{K}_2,
\end{equation*}
or else
\begin{equation*}\tag{6}
z=x+\mathrm{K}_1,
\qquad y=x+\mathrm{K}_2-(x+\mathrm{K}_1)^2;
\end{equation*}
replacing $y$ and $z$ by their values (6) in the equations
\[
y-x=0,
\qquad z-\frac{x}{2}=0,
\]
gives
\[
\mathrm{K}_2-(x+\mathrm{K}_1)^2=0,
\qquad x=-2\mathrm{K}_1,
\]
or, eliminating $x$,
\[
\mathrm{K}_2-\mathrm{K}_1^2=0,
\]
or again
\begin{equation*}\tag{12}
(z^2+y-x)-(z-x)^2=0,
\end{equation*}
This is the integral sought, expressed by an equation whose right-hand side is zero and whose left-hand side is a holomorphic function of $x,y,z$.

But here equation (12) is satisfied for every $z$ when
\[
x=y=0.
\]
Thus Theorem IV does not apply.

\Stmt
\emph{Example III.} --- Let us find the integral of
\[
p^2+q=x+y,
\]
that reduces to $\dfrac{x}{2}$ for $y=\dfrac{x}{2}$.

The partial derivatives $p$ and $q$ are then required to reduce, when $y=\dfrac{x}{2}$, to
\[
p=1\pm\sqrt{\frac{3x}{2}},
\]
\[
q=-1\mp 2\sqrt{\frac{3x}{2}}
\]
[because of the relation $\dfrac12=p+\dfrac12q$ (\emph{Remark I}, p. \textsc{lxix})].

The initial values of $p$ and $q$ are $1$ and $-1$, and so are finite. Moreover, condition (9) is not satisfied; thus we are in the third case, and Theorem III applies.

\Folio{LXXXII}%
Equations (4), which can be written
\[
\frac{dp}{1}=\frac{dq}{1}=\frac{dx}{2p}=\frac{dy}{1},
\]
have the integrals
\begin{equation*}\tag{5}
y-p=\mathrm{K}_1,
\qquad q-p=\mathrm{K}_2,
\qquad p^2+q-x-y=\mathrm{K}_3,
\end{equation*}
or else
\begin{equation*}\tag{6}
q=\mathrm{K}_2+p,
\qquad y=\mathrm{K}_1+p,
\qquad x=p^2+\mathrm{K}_2-\mathrm{K}_1-\mathrm{K}_3.
\end{equation*}

If in the equations
\[
y=\frac{x}{2},
\qquad (p-1)^2-\frac{3x}{2}=0,
\]
we replace $q,y$ and $x$ by their values (6), we get
\[
2\mathrm{K}_1+2p=p^2+\mathrm{K}_2-\mathrm{K}_1-\mathrm{K}_3,
\]
\[
2(p-1)^2-3p^2-3\mathrm{K}_2+3\mathrm{K}_1+3\mathrm{K}_3=0.
\]
These equations can be written
\[
2\mathrm{K}_1+1=(p-1)^2+\alpha,
\qquad 2(p-1)^2=3p^2+3\alpha;
\]
where, for short, we put
\[
\mathrm{K}_2-\mathrm{K}_1-\mathrm{K}_3=\alpha,
\]
whence
\[
4\mathrm{K}_1+2-5\alpha=3p^2,
\]
\begin{equation*}\tag{13}
p=\sqrt{\frac{4\mathrm{K}_1+2-5\alpha}{3}},
\end{equation*}
and replacing $p$ by its value in the first equation gives
\begin{equation*}\tag{14}
\frac{4}{3}(4\mathrm{K}_1+2-5\alpha)=
\left(\frac{4\mathrm{K}_1+2-5\alpha}{3}+\alpha-2\mathrm{K}_1\right)^2.
\end{equation*}

In this relation, let us replace $\alpha$ by $\mathrm{K}_2-\mathrm{K}_1-\mathrm{K}_3$, then $\mathrm{K}_1$ and $\mathrm{K}_2$ by their values (5), and $\mathrm{K}_3$ by zero. We can always do this, since
\[
p^2+q-x-y=0;
\]
we will then have an equation between $p,q,x,y$ whose two sides are holomorphic in these variables.

This relation, together with
\[
p^2+q-x-y=0,
\]
defines $p$ and $q$ as functions of $x$ and $y$.

If in the equation
\[
z=\frac{x}{2}
\]
\Folio{LXXXIII}%
we had replaced $z$ and $x$ by their values (6), then $p$ by its value (13), and then $\mathrm{K}_1,\mathrm{K}_2,\mathrm{K}_3$ by their values (5), we would have found an equation whose two sides were holomorphic in $z,x,y,p,q$.

$z,p$ and $q$ would then have been defined by three equations, both sides of which are holomorphic in $z,x,y,p,q$, as Theorem III requires.

Let us now see whether Theorem IV applies.

To do so, let us substitute $\mathrm{K}_2-\mathrm{K}_1-\mathrm{K}_3$ for $\alpha$ in equation (14), then the values (5) for $\mathrm{K}_1,\mathrm{K}_2,\mathrm{K}_3$, and finally set $x=y=0$. We must see whether the resulting equation in $p$ and $q$ is distinct from $p^2+q=0$. But if in expressions (5) we set
\[
x=y=0,
\]
we get
\[
\mathrm{K}_1=-p,
\qquad \alpha=-p^2.
\]
The transformed equation (14) does not contain $q$; it is therefore distinct from $p^2+q=0$, provided it does not reduce to an identity. Now it is easy to see that its left-hand side has degree 2 in $p$, whereas its right-hand side has degree 4. The two equations are therefore distinct. Thus by Lemma IV we can solve the untransformed equation (14) and
\[
p^2+q=x+y,
\]
for $p$ and $q$ as algebroid functions of $x$ and $y$.

Thus $z$ will also be an algebroid function of $x$ and $y$. Theorem IV therefore applies.

\begin{headc} {\bfseries Calculating the coefficients.} \end{headc}

In the preceding examples, we formed the functions $\mathrm{H}_1,\mathrm{H}_2,\ldots,\mathrm{H}_{n+1}$ that give the expression for the integral when set equal to zero, using the very method by which we proved they exist. In general, however, it is better to calculate their coefficients directly by the procedure I will now describe briefly.

\begin{headc} {\bfseries Homogeneous linear equations.} \end{headc}

Take the equation
\[
\mathrm{X}_1\frac{d\varphi}{dx_1}+\mathrm{X}_2\frac{d\varphi}{dx_2}+\cdots+\mathrm{X}_n\frac{d\varphi}{dx_n}=0,
\]
and let us find an integral that
reduces to
\[
\beta(x_1,x_2,\ldots,x_n),
\]
\Folio{LXXXIV}%
when
\[
\theta(x_1,x_2,\ldots,x_n)=0.
\]

We have seen that to find this integral we must:

1\textsuperscript{o} Replace $x_2,\ldots,x_n$ by the expressions
\begin{equation*}\tag{6}
x_2=\psi_2,\qquad \ldots,\qquad x_n=\psi_n;
\end{equation*}
the expressions $\varphi-\beta,\theta$ then become holomorphic in $x_1$ and in $\varphi_1,\varphi_2,\ldots,\varphi_{n-1}$;

2\textsuperscript{o} Solve the transformed equation
\[
\theta=0
\]
for $x_1$, and substitute its value in the equation
\[
\varphi-\beta=0,
\]
after transforming that equation as well;

3\textsuperscript{o} In the equation
\[
\varphi-\beta=0,
\]
after this twofold transformation, replace $\varphi_1,\varphi_2,\ldots,\varphi_{n-1}$ by their values in terms of $x_1,x_2,\ldots,x_n$.

If in the equation $\theta=0$, after the transformation, the first partial derivative of $\theta$ with respect to $x_1$ that does not vanish when the $x$’s vanish is $\frac{d^m\theta}{dx_1^m}$, this equation gives $x_1$ as an algebroid function of degree $m$ of $\varphi_1,\varphi_2,\ldots,\varphi_{n-1}$. Thus $\varphi$ is also algebroid of degree $m$ in $\varphi_1,\varphi_2,\ldots,\varphi_{n-1}$, and consequently in $x_1,x_2,\ldots,x_n$.

If, for example, we have
\[
\frac{d\theta}{dx_1}=0,\qquad \frac{d^2\theta}{dx_1^2}\gtrless0,
\]
when the $x$’s are zero, $\varphi$ will be given by an equation of the form
\[
\varphi^2+\mathrm{A}_1\varphi+\mathrm{A}_0=0,
\]
where $\mathrm{A}_0$ and $\mathrm{A}_1$ are holomorphic in $x_1,x_2,\ldots,x_n$.

It is the coefficients of the two series $\mathrm{A}_0,\mathrm{A}_1$ that we have to calculate.

To make what follows clearer, we will use the following notation.

We put
\[
\Delta u=\mathrm{X}_1\frac{du}{dx_1}+\mathrm{X}_2\frac{du}{dx_2}+\cdots+\mathrm{X}_n\frac{du}{dx_n},
\]
\Folio{LXXXV}%
where $u$ is any function, and
\[
\Delta^2u=\Delta(\Delta u),\qquad \ldots,\qquad \Delta^m u=\Delta(\Delta^{m-1}u).
\]

Let us also note that, in the calculations that prove the existence of the functions $\mathrm{A}_0,\mathrm{A}_1$, we used two systems of variables:
\begin{align*}
\tag{14}
&x_1,\quad x_2,\quad \ldots,\quad x_n,\\
\tag{15}
&x_1,\quad \varphi_1,\quad \ldots,\quad \varphi_{n-1}.
\end{align*}
We will denote partial derivatives by the symbol $d$ when the variables (14) are taken as independent variables, and by the symbol $\partial$ when the variables (15) play that role.

With this understood, let us first see what is meant by the conditions
\begin{equation*}\tag{16}
\frac{\partial\theta}{\partial x_1}
=\frac{\partial^2\theta}{\partial x_1^2}
=\cdots=
\frac{\partial^{m-1}\theta}{\partial x_1^{m-1}}=0,
\qquad
\frac{\partial^m\theta}{\partial x_1^m}\gtrless0,
\end{equation*}
that must be satisfied for $\varphi$ to be algebroid of degree $m$. We have
\[
\frac{\partial\theta}{\partial x_1}
=
\frac{d\theta}{dx_1}
+\frac{d\theta}{dx_2}\frac{d\psi_2}{dx_1}
+\frac{d\theta}{dx_3}\frac{d\psi_3}{dx_1}
+\cdots+
\frac{d\theta}{dx_n}\frac{d\psi_n}{dx_1}.
\]
Now
\[
\frac{1}{\mathrm{X}_1}
=
\frac{\dfrac{d\psi_2}{dx_1}}{\mathrm{X}_2}
=\cdots=
\frac{\dfrac{d\psi_n}{dx_1}}{\mathrm{X}_n}.
\]
Therefore
\[
\mathrm{X}_1\frac{\partial\theta}{\partial x_1}
=
\mathrm{X}_1\frac{d\theta}{dx_1}+\cdots+\mathrm{X}_n\frac{d\theta}{dx_n}
=\Delta\theta.
\]
Now $\mathrm{X}_1$ is not zero; we can always assume this. Hence the condition
\[
\frac{\partial\theta}{\partial x_1}=0
\]
is equivalent to
\[
\Delta\theta=0.
\]
Likewise,
\[
\mathrm{X}_1^2\frac{\partial^2\theta}{\partial x_1^2}
+\mathrm{X}_1\frac{\partial \mathrm{X}_1}{\partial x_1}\frac{\partial\theta}{\partial x_1}
=\Delta^2\theta.
\]
Thus the conditions
\[
\frac{\partial\theta}{\partial x_1}
=
\frac{\partial^2\theta}{\partial x_1^2}
=0
\]
are equivalent to
\[
\Delta\theta=\Delta^2\theta=0.
\]
Thus conditions (16) are equivalent to
\[
\Delta\theta=\Delta^2\theta=\cdots=\Delta^{m-1}\theta=0,
\qquad
\Delta^m\theta\gtrless0.
\]

Thus, if the first of the $\Delta\theta$’s that does not vanish when the $x$’s vanish is $\Delta^m\theta$, then $\varphi$
is
\Folio{LXXXVI}%
algebroid of degree $m$ in the $x$’s and is expressed by an equation
\[
\varphi^m+\mathrm{A}_{m-1}\varphi^{m-1}+\cdots+\mathrm{A}_1\varphi+\mathrm{A}_0=0.
\]

I say that we have identically
\[
\beta^m+\mathrm{A}_{m-1}\beta^{m-1}+\cdots+\mathrm{A}_1\beta+\mathrm{A}_0=\lambda\theta,
\]
where $\lambda$ is a holomorphic function of the $x$’s, and that, moreover,
\[
\Delta \mathrm{A}_0=\Delta \mathrm{A}_1=\cdots=\Delta \mathrm{A}_{m-1}=0.
\]
Indeed, let us put
\[
\theta_1=\theta(x_1,\varphi_1,\ldots,\varphi_{n-1})
\]
and treat $\theta_1$ as a new variable. We can solve for $x_1$ as an algebroid function of degree $m$ of $\varphi_1,\ldots,\varphi_{n-1}$ and $\theta_1$.

Let
\[
x'_1,\quad x''_1,\quad \ldots,\quad x_1^{(m)}
\]
be the $m$ values of $x_1$; every symmetric function of these $m$ values is holomorphic in $\varphi_1,\ldots,\varphi_{n-1},\theta_1$.

Let
\[
\beta',\quad \beta'',\quad \ldots,\quad \beta^{(m)}
\]
be the $m$ values taken by $\beta$ when $x_1$ is replaced in it by
\[
x'_1,\quad x''_1,\quad \ldots,\quad x_1^{(m)}.
\]

Let $\mathrm{B}_0,\mathrm{B}_1,\ldots,\mathrm{B}_{m-1}$ be the coefficients of the equation
\begin{equation*}\tag{17}
\beta^m+\mathrm{B}_{m-1}\beta^{m-1}+\cdots+\mathrm{B}_1\beta+\mathrm{B}_0=0,
\end{equation*}
that these $m$ values of $\beta$ satisfy.

These $\mathrm{B}$’s will be holomorphic functions of $x'_1,\ldots,x_1^{(m)}$ and $\varphi_1,\ldots,\varphi_{n-1}$, and symmetric in the first $m$ variables. They will therefore be holomorphic functions of $\varphi_1,\ldots,\varphi_{n-1},\theta_1$.

To eliminate $x_1$ between the equations
\[
\theta=0,\qquad \varphi-\beta=0,
\]
with the variables (15) taken as independent variables, is to eliminate $\theta_1$ between
\[
\theta_1=0,
\qquad
\varphi^m+\mathrm{B}_{m-1}\varphi^{m-1}+\cdots+\mathrm{B}_1\varphi+\mathrm{B}_0=0.
\]
Thus, when we set $\theta_1=0$ in
\[
\mathrm{B}_0,\quad \mathrm{B}_1,\quad \ldots,\quad \mathrm{B}_{m-1},
\]
these functions reduce to
\[
\mathrm{A}_0,\quad \mathrm{A}_1,\quad \ldots,\quad \mathrm{A}_{m-1}.
\]

\Folio{LXXXVII}%
Since the $\mathrm{A}$’s are functions of the $\varphi$’s alone, we have identically
\[
\Delta \mathrm{A}_0=\Delta \mathrm{A}_1=\cdots=\Delta \mathrm{A}_{m-1}=0.
\]
Moreover, we have identically
\[
\mathrm{B}_0=\mathrm{A}_0+\lambda_0\theta_1,\qquad
\mathrm{B}_1=\mathrm{A}_1+\lambda_1\theta_1,\qquad
\ldots,\qquad
\mathrm{B}_{m-1}=\mathrm{A}_{m-1}+\lambda_{m-1}\theta_1,
\]
where the $\lambda$’s are holomorphic in $\varphi_1,\varphi_2,\ldots,\varphi_{n-1},\theta_1$. Now $\beta$ satisfies equation (17) identically. Hence we have identically
\[
\beta^m+\mathrm{A}_{m-1}\beta^{m-1}+\cdots+\mathrm{A}_1\beta+\mathrm{A}_0=\lambda\theta_1,
\]
where $\lambda$ is holomorphic in $\varphi_1,\varphi_2,\ldots,\varphi_{n-1},\theta_1$, or, returning to the variables (14),
\begin{equation*}\tag{18}
\beta^m+\mathrm{A}_{m-1}\beta^{m-1}+\cdots+\mathrm{A}_1\beta+\mathrm{A}_0=\lambda\theta,
\end{equation*}
where $\lambda$ is holomorphic in $x_1,x_2,\ldots,x_n$.
\[
\text{Q. E. D.}
\]

We have proved that the functions $\mathrm{A}$ satisfying these conditions exist; it remains to find their coefficients. To do this, we will suppose there are only three variables $x_1,x_2,x_3$, and that
\[
\Delta\theta=0,\qquad \Delta^2\theta\gtrless0,
\]
that is, $m=2$:

Take the $\Delta$ of both sides of equation (18). Since
\[
\Delta \mathrm{A}_0=\Delta \mathrm{A}_1=0,
\]
this gives
\begin{equation*}\tag{19}
\Delta\beta^2+\mathrm{A}_1\Delta\beta=\lambda\Delta\theta+\theta\Delta\lambda.
\end{equation*}
This equation and those we get by differentiating it any number of times with respect to each of the variables will give us, when we set the $x$’s equal to zero, relations between the coefficients of $\mathrm{A}_1$ and $\lambda$. It is these relations we will use to determine them.

If $\mathrm{U}$ is the difference between the two sides of equation (19), we then calculate the coefficients of $\mathrm{A}_1$ and $\lambda$ using the equations
\[
0=\frac{d\mathrm{U}}{dx_1}=\frac{d\mathrm{U}}{dx_2}=\frac{d\mathrm{U}}{dx_3}
=\frac{d^2\mathrm{U}}{dx_1^2}
=\frac{d^2\mathrm{U}}{dx_1dx_2}
=\cdots,
\]
where
\[
x_1=x_2=x_3=0.
\]
But we can replace the system
\[
\frac{d\mathrm{U}}{dx_1}=\frac{d\mathrm{U}}{dx_2}=\frac{d\mathrm{U}}{dx_3}=0
\]
by the system
\[
\frac{d\mathrm{U}}{dx_1}=\frac{d\mathrm{U}}{dx_2}=\Delta \mathrm{U}=0,
\]
\Folio{LXXXVIII}%
and the system
\[
\frac{d^2\mathrm{U}}{dx_1^2}
=\frac{d^2\mathrm{U}}{dx_2^2}
=\frac{d^2\mathrm{U}}{dx_3^2}
=\frac{d^2\mathrm{U}}{dx_1dx_2}
=\frac{d^2\mathrm{U}}{dx_1dx_3}
=\frac{d^2\mathrm{U}}{dx_2dx_3}=0
\]
by
\[
\frac{d^2\mathrm{U}}{dx_1^2}
=\frac{d^2\mathrm{U}}{dx_1dx_2}
=\frac{d^2\mathrm{U}}{dx_2^2}
=\frac{d\Delta \mathrm{U}}{dx_1}
=\frac{d\Delta \mathrm{U}}{dx_2}
=\Delta^2\mathrm{U}=0,
\]
and so on.

We will use these new systems in place of the old ones.

\begin{headc} {\scshape First case.}\\[0.3em] $\Delta\beta\gtrless0.$ \end{headc}

In this case, the equation $\mathrm{U}=0$ gives $\mathrm{A}_1=0$; the equation $\Delta^m\mathrm{U}=0$ contains only
\[
\mathrm{A}_1,\quad \lambda,\quad \Delta\lambda,\quad \ldots,\quad \Delta^{m-1}\lambda.
\]
The equations
\[
0=\Delta \mathrm{U}=\Delta^2\mathrm{U}=\Delta^3\mathrm{U}=\cdots
\]
will therefore give us
\[
\lambda,\quad \Delta\lambda,\quad \Delta^2\lambda,\quad \ldots.
\]

The equation $\dfrac{d\mathrm{U}}{dx_1}=0$ contains only $\mathrm{A}_1$ and $\dfrac{d\mathrm{A}_1}{dx_1}$, so it lets us calculate the latter coefficient.

The equation $\dfrac{d\Delta^m\mathrm{U}}{dx_1}=0$ contains only $\mathrm{A}_1$, terms of the form $\Delta^p\lambda$, and
\[
\frac{d\mathrm{A}_1}{dx_1},\quad
\frac{d\lambda}{dx_1},\quad
\frac{d\Delta\lambda}{dx_1},\quad
\ldots,\quad
\frac{d\Delta^{m-1}\lambda}{dx_1}.
\]
The equations
\[
0=\frac{d\Delta \mathrm{U}}{dx_1}=\frac{d\Delta^2\mathrm{U}}{dx_1}=\cdots
\]
will therefore let us calculate
\[
\frac{d\lambda}{dx_1},\quad
\frac{d\Delta\lambda}{dx_1},\quad \ldots.
\]

Likewise, if $\mathrm{D}$ stands for any number of differentiations with respect to $x_1$ and $x_2$, the equations
\[
0=\mathrm{DU}=\mathrm{D}(\Delta \mathrm{U})=\mathrm{D}(\Delta^2\mathrm{U})=\cdots
\]
will let us calculate
\[
\mathrm{D}\mathrm{A}_1,\quad \mathrm{D}\lambda,\quad \mathrm{D}(\Delta\lambda),\quad \ldots,
\]
provided we have already solved the same problem for derivatives of $\mathrm{A}_1,\lambda,\Delta\lambda,\ldots$, of order lower than that of $\mathrm{D}$.

\Folio{LXXXIX}%
Once we know the coefficients of $\mathrm{A}_1$ and $\lambda$, nothing will be easier than calculating those of $\mathrm{A}_0$. We will then know $\varphi$, since we need only put
\[
\varphi^2+\mathrm{A}_1\varphi+\mathrm{A}_0=0.
\]

\begin{headc} {\scshape Second case.}\\[0.3em] $\Delta\beta\gtrless0,\qquad \Delta\theta=\Delta^2\theta=0,\qquad \Delta^3\theta\gtrless0.$ \end{headc}

In this case, $\varphi$ takes the form
\[
\varphi^3+\mathrm{A}_2\varphi^2+\mathrm{A}_1\varphi+\mathrm{A}_0=0,
\]
and we have identically
\[
\beta^3+\mathrm{A}_2\beta^2+\mathrm{A}_1\beta+\mathrm{A}_0=\lambda\theta,
\qquad
\Delta \mathrm{A}_2=\Delta \mathrm{A}_1=\Delta \mathrm{A}_0=0.
\]

We start, as before, from the equation
\[
\mathrm{U}=\Delta\beta^3+\mathrm{A}_2\Delta\beta^2+\mathrm{A}_1\Delta\beta-\lambda\Delta\theta-\theta\Delta\lambda=0
\]
and from the equations we get by differentiating it, and we easily see that
\[
\begin{array}{rclcl}
\mathrm{U}&=&0&\text{ gives }&\mathrm{A}_1,\\\noalign{\vskip 5pt}
\Delta \mathrm{U}&=&0&\text{ '' }&\mathrm{A}_2,\\\noalign{\vskip 5pt}
\Delta^2 \mathrm{U}&=&0&\text{ '' }&\lambda,\\\noalign{\vskip 5pt}
\Delta^3 \mathrm{U}&=&0&\text{ '' }&\Delta\lambda,\\\noalign{\vskip 5pt}
\cdots&&&\text{ '' }&\cdots,\\\noalign{\vskip 5pt}
\dfrac{d\mathrm{U}}{dx_1}&=&0&\text{ '' }&\dfrac{d\mathrm{A}_1}{dx_1},\\\noalign{\vskip 5pt}
\dfrac{d\Delta \mathrm{U}}{dx_1}&=&0&\text{ '' }&\dfrac{d\mathrm{A}_2}{dx_1},\\\noalign{\vskip 5pt}
\dfrac{d\Delta^2 \mathrm{U}}{dx_1}&=&0&\text{ '' }&\dfrac{d\lambda}{dx_1},\\\noalign{\vskip 5pt}
\dfrac{d\Delta^3 \mathrm{U}}{dx_1}&=&0&\text{ '' }&\dfrac{d\Delta\lambda}{dx_1},\\\noalign{\vskip 5pt}
\cdots&&&\text{ '' }&\cdots;
\end{array}
\]
and, in general,
\[
\begin{array}{rclcl}
\mathrm{DU}&=&0&\text{ gives }&\mathrm{D}\mathrm{A}_1,\\
\mathrm{D}\Delta \mathrm{U}&=&0&\text{ '' }&\mathrm{D}\mathrm{A}_2,\\
\mathrm{D}\Delta^2 \mathrm{U}&=&0&\text{ '' }&\mathrm{D}\lambda,\\
\mathrm{D}\Delta^3 \mathrm{U}&=&0&\text{ '' }&\mathrm{D}\Delta\lambda,\\
\cdots&&&\text{ '' }&\cdots.
\end{array}
\]
Once we know $\mathrm{A}_1,\mathrm{A}_2$ and $\lambda$, we will therefore know $\mathrm{A}_0$.

\Folio{XC}%
\begin{headc} {\scshape Third case.}\\[0.3em] $\Delta\beta=\Delta\theta=0,\qquad \Delta^2\beta\gtrless0,\qquad \Delta^2\theta\gtrless0.$ \end{headc}

In this case, the equation
\[
\mathrm{U}=0
\]
reduces to an identity.

The equations of the form $\mathrm{DU}=0$ no longer contain $\mathrm{D}\mathrm{A}_1$, but only derivatives of $\mathrm{A}_1$ of order lower than that of $\mathrm{D}$.

In this case,
\[
\begin{array}{rclcl}
\Delta^2\mathrm{U}=\dfrac{d\mathrm{U}}{dx_1}=\dfrac{d\mathrm{U}}{dx_2}=\Delta \mathrm{U}&=&0&\text{ gives }&\mathrm{A}_1,\quad \lambda,\quad \Delta\lambda,\\\noalign{\vskip 5pt}
\Delta^3\mathrm{U}&=&0&\text{ '' }&\Delta^2\lambda,\\\noalign{\vskip 5pt}
\Delta^4\mathrm{U}&=&0&\text{ '' }&\Delta^3\lambda,\\\noalign{\vskip 5pt}
\cdots&&&\text{ '' }&\cdots,\\\noalign{\vskip 5pt}
\mathrm{D}_2\mathrm{U}=\mathrm{D}_1\Delta \mathrm{U}=\mathrm{D}_1\Delta^2\mathrm{U}&=&0&\text{ '' }&\mathrm{D}_1\mathrm{A}_1,\quad \mathrm{D}_1\lambda,\quad \mathrm{D}_1\Delta\lambda,\\\noalign{\vskip 5pt}
\mathrm{D}_1\Delta^3\mathrm{U}&=&0&\text{ '' }&\mathrm{D}_1\Delta^2\lambda,\\\noalign{\vskip 5pt}
\mathrm{D}_1\Delta^4\mathrm{U}&=&0&\text{ '' }&\mathrm{D}_1\Delta^3\lambda,\\\noalign{\vskip 5pt}
\cdots&&&\text{ '' }&\cdots,\\\noalign{\vskip 5pt}
\mathrm{D}_3\mathrm{U}=\mathrm{D}_2\Delta \mathrm{U}=\mathrm{D}_2\Delta^2\mathrm{U}&=&0&\text{ '' }&\mathrm{D}_2\mathrm{A}_1,\quad \mathrm{D}_2\lambda,\quad \mathrm{D}_2\Delta\lambda,\\\noalign{\vskip 5pt}
\mathrm{D}_2\Delta^3\mathrm{U}&=&0&\text{ '' }&\mathrm{D}_2\Delta^2\lambda,\\\noalign{\vskip 5pt}
\mathrm{D}_2\Delta^4\mathrm{U}&=&0&\text{ '' }&\mathrm{D}_2\Delta^3\lambda,\\\noalign{\vskip 5pt}
\cdots&&&\text{ '' }&\cdots.
\end{array}
\]

In the preceding table, $\mathrm{D}_1$ stands for one differentiation with respect to $x_1$ or $x_2$, $\mathrm{D}_2$ for two differentiations with respect to the same variables, and so on.

Notice that we have more equations here than we would need to determine the unknowns we are looking for. But the equations are obviously compatible, since we have proved that the series $\mathrm{A}_0,\mathrm{A}_1,\lambda$ exist.

It is quicker to calculate as follows. Let us introduce a new variable $\alpha$ and suppose we have to find functions $\mathrm{A}_1,\mathrm{A}_0,\lambda$ of $x_1,x_2,x_3$ and $\alpha$ satisfying the conditions
\[
(\beta+\alpha\gamma)^2+\mathrm{A}_1(\beta+\alpha\gamma)+\mathrm{A}_0=\lambda\theta,
\qquad
\Delta \mathrm{A}_0=\Delta \mathrm{A}_1=0,
\]
where $\gamma$ is a given function of $x_1,x_2,x_3$ such that
\[
\Delta\gamma\gtrless0\qquad \text{for}\qquad x_1=x_2=x_3=0.
\]
In this case, if
\[
\mathrm{U}=\Delta(\beta+\alpha\gamma)^2+\mathrm{A}_1\Delta(\beta+\alpha\gamma)-\Delta(\lambda\theta)=0,
\]
\Folio{XCI}%
the equation
\[
\begin{array}{rclcl}
0&=&\dfrac{d\mathrm{U}}{d\alpha}&\text{ will give }&\mathrm{A}_1,\\\noalign{\vskip 5pt}
0&=&\Delta \mathrm{U}&\text{ '' }&\lambda,\\\noalign{\vskip 5pt}
0&=&\Delta^2 \mathrm{U}&\text{ '' }&\Delta\lambda,\\\noalign{\vskip 5pt}
\cdots&&&\text{ '' }&\cdots,\\\noalign{\vskip 5pt}
0&=&\dfrac{d^2\mathrm{U}}{d\alpha^2}&\text{ '' }&\dfrac{d\mathrm{A}_1}{d\alpha},\\\noalign{\vskip 5pt}
0&=&\dfrac{d\Delta \mathrm{U}}{d\alpha}&\text{ '' }&\dfrac{d\lambda}{d\alpha},\\\noalign{\vskip 5pt}
0&=&\dfrac{d\Delta^2 \mathrm{U}}{d\alpha}&\text{ '' }&\dfrac{d\Delta\lambda}{d\alpha},\\\noalign{\vskip 5pt}
\cdots&&&\text{ '' }&\cdots,\\\noalign{\vskip 5pt}
0&=&\dfrac{d^2\mathrm{U}}{d\alpha\,dx_1}&\text{ '' }&\dfrac{d\mathrm{A}_1}{dx_1},\\\noalign{\vskip 5pt}
0&=&\dfrac{d\Delta \mathrm{U}}{dx_1}&\text{ '' }&\dfrac{d\lambda}{dx_1},\\\noalign{\vskip 5pt}
0&=&\dfrac{d\Delta^2 \mathrm{U}}{dx_1}&\text{ '' }&\dfrac{d\Delta\lambda}{dx_1},\\\noalign{\vskip 5pt}
\cdots&&&\text{ '' }&\cdots
\end{array}
\]
In general, the series of equations
\[
0=\frac{d}{d\alpha}\mathrm{DU}=\mathrm{D}\Delta \mathrm{U}=\mathrm{D}\Delta^2\mathrm{U}=\cdots
\]
will give us
\[
\mathrm{D}\mathrm{A}_1,\quad \mathrm{D}\lambda,\quad \mathrm{D}\Delta\lambda,\quad \mathrm{D}\Delta^2\lambda,\quad \ldots.
\]

Notice that $\mathrm{A}_1$ is a polynomial of the first degree, and $\lambda$ a polynomial of the second degree, in $\alpha$.

Once we have found $\mathrm{A}_0,\mathrm{A}_1,\lambda$ as functions of $\alpha,x_1,x_2,x_3$ in this way, we set $\alpha=0$ in them and have the values sought for $\mathrm{A}_0,\mathrm{A}_1,\lambda$ as functions of $x_1,x_2,x_3$.

\begin{headc} {\scshape Fourth case.}\\[0.3em] $\Delta\beta=\Delta\theta=\Delta^2\theta=0,\qquad \Delta^3\theta\gtrless0.$ \end{headc}

In this case, again putting
\[
\mathrm{U}=\Delta(\beta+\alpha\gamma)^3+\mathrm{A}_2\Delta(\beta+\alpha\gamma)^2+\mathrm{A}_1\Delta(\beta+\alpha\gamma)-\Delta(\lambda\theta)=0,
\]
we calculate the coefficients of $\mathrm{A}_1,\mathrm{A}_2,\lambda$ using the equation $\mathrm{U}=0$ and the equations we get from it by successive differentiations.

\Folio{XCII}%
The equation
\[
\begin{array}{rclcl}
\dfrac{d}{d\alpha}\mathrm{DU}&=&0&\text{ will give }&\mathrm{D}\mathrm{A}_1,\\\noalign{\vskip 5pt}
\dfrac{d^2}{d\alpha^2}\mathrm{D}\Delta \mathrm{U}&=&0&\text{ '' }&\mathrm{D}\mathrm{A}_2,\\\noalign{\vskip 5pt}
\mathrm{D}\Delta^2\mathrm{U}&=&0&\text{ '' }&\mathrm{D}\lambda,\\\noalign{\vskip 5pt}
\mathrm{D}\Delta^3\mathrm{U}&=&0&\text{ '' }&\mathrm{D}\Delta\lambda,\\\noalign{\vskip 5pt}
\cdots&&&\text{ '' }&\cdots,
\end{array}
\]
and then, setting $\alpha=0$, we will have the values sought for $\mathrm{A}_0,\mathrm{A}_1,\mathrm{A}_2,\lambda$.

\begin{headc} {\bfseries Nonhomogeneous linear equations.} \end{headc}

Let us find an integral of the equation
\[
\mathrm{X}_1\frac{dz}{dx_1}+\mathrm{X}_2\frac{dz}{dx_2}+\cdots+\mathrm{X}_n\frac{dz}{dx_n}=\mathrm{Z},
\]
where $\mathrm{X}_1,\mathrm{X}_2,\ldots,\mathrm{X}_n,\mathrm{Z}$ are holomorphic in $z,x_1,x_2,\ldots,x_n$, and the integral is required to reduce to
\[
\beta(x_1,x_2,\ldots,x_n)
\]
when
\[
\theta(x_1,x_2,\ldots,x_n)=0.
\]

This amounts to finding an integral $\varphi$ of the equation
\[
\mathrm{X}_1\frac{d\varphi}{dx_1}+\mathrm{X}_2\frac{d\varphi}{dx_2}+\cdots+\mathrm{X}_n\frac{d\varphi}{dx_n}
+\mathrm{Z}\frac{d\varphi}{dz}=0,
\]
that reduces to $z-\beta$ when $\theta=0$, which we do as we have just seen.

If this integral $\varphi$ is expressed as an algebroid function of $z$ and the $x$’s,
\[
\varphi^2+\mathrm{A}_1\varphi+\mathrm{A}_0=0,
\]
then $\mathrm{A}_0=0$ is the equation giving us the implicit expression for $z$ as a function of the $x$’s.

The condition for Theorem IV to apply, for $z$, say, to be algebroid of degree $m$, is that the coefficient of $z^m$ in $\mathrm{A}_0$, which we calculate as we have just seen, should not be zero.

\begin{headc} {\bfseries Nonlinear equations.} \end{headc}

Let us find an integral of
\[
\mathrm{F}=0,
\]
\Folio{XCIII}%
that reduces to $\beta$ when $\theta=0$. We calculate the functions $\omega_1,\omega_2,\ldots,\omega_n$ to which $p_1,p_2,\ldots,p_n$ must reduce when $\theta=0$, and then, by the procedures I have just described, look for $n+1$ integrals of
\[
\sum_i (\mathrm{X}_i+p_i\mathrm{Z})\frac{d\varphi}{dp_i}
-\sum_i\left(\frac{d\varphi}{dx_i}+p_i\frac{d\varphi}{dz}\right)\frac{d\mathrm{F}}{dp_i}=0,
\]
that reduce respectively to
\[
z-\beta,\qquad p_1-\omega_1,\qquad p_2-\omega_2,\qquad \ldots,\qquad p_n-\omega_n
\]
when
\[
\theta=0.
\]
This gives us $n+1$ functions $\varphi_1,\varphi_2,\ldots,\varphi_{n+1}$, which will be given by equations of the form
\[
\varphi_i^m+\mathrm{A}_{m-1}\varphi_i^{m-1}+\cdots+\mathrm{A}_1\varphi_i+\mathrm{A}_0=0,
\]
where the terms $\mathrm{A}_0$ reduce respectively to
\[
\mathrm{H}_1,\qquad \mathrm{H}_2,\qquad \ldots,\qquad \mathrm{H}_{n+1},
\]
which will be holomorphic functions of $z$, the $x$’s, and the $p$’s.

Equations
\[
\mathrm{H}_1=\mathrm{H}_2=\cdots=\mathrm{H}_n=\mathrm{H}_{n+1}=0
\]
will contain the implicit expression for the integral.

\begin{headc} {\scshape Fifth case.} \end{headc}

The $\omega$’s do not remain finite, but remain determinate when the $x$’s vanish.

If the integral is required to reduce to $\beta$ when $\theta=0$, the $\omega$’s are given by the equations
\begin{equation*}\tag{20}
\left\{
\begin{aligned}
\mathrm{F}_1&=0,\\
\omega_1-\frac{d\beta}{dx_1}&=\lambda\frac{d\theta}{dx_1},\\
\omega_2-\frac{d\beta}{dx_2}&=\lambda\frac{d\theta}{dx_2},\\
&\hspace{1.2em}\cdots\cdots\cdots\cdots\cdots,\\
\omega_n-\frac{d\beta}{dx_n}&=\lambda\frac{d\theta}{dx_n},
\end{aligned}
\right.
\end{equation*}
where $\omega_1,\omega_2,\ldots,\omega_n$ are the unknowns sought, $\lambda$ is a parameter to be eliminated, and $\mathrm{F}_1$ is what $\mathrm{F}$ becomes when we replace $z$ by $\beta$
and $p_1,p_2,\ldots,p_n$ by $\omega_1,\omega_2,\ldots,\omega_n$.

\Folio{XCIV}%
If in equations (20) we set
\[
x_1=x_2=\cdots=x_n=z=0,
\]
the equations become algebraic. They therefore always give
\[
\frac{\omega_1}{\mathrm{A}_1}=\frac{\omega_2}{\mathrm{A}_2}=\cdots=\frac{\omega_n}{\mathrm{A}_n}=\frac{1}{\mathrm{A}_{n+1}},
\]
where $\mathrm{A}_1,\mathrm{A}_2,\ldots,\mathrm{A}_n,\mathrm{A}_{n+1}$ are algebraic functions of the coefficients of $\mathrm{F}_1$, $\beta$, and $\theta$, and remain finite when those coefficients themselves remain finite.

If
\[
\mathrm{A}_{n+1}\lessgtr0,
\]
then $\gamma_1,\gamma_2,\ldots,\gamma_n$, that is, the values taken by $\omega_1,\omega_2,\ldots,\omega_n$ for $x_1=x_2=\cdots=x_n=0$, are finite and determinate. This is what we have assumed up to now.

If, on the contrary,
\[
\mathrm{A}_{n+1}=0,
\]
the $\gamma$’s do not remain finite. Suppose we do not have all of
\[
\mathrm{A}_1=\mathrm{A}_2=\cdots=\mathrm{A}_n=\mathrm{A}_{n+1}=0;
\]
suppose, for example, that
\[
\mathrm{A}_1\gtrless0.
\]

We change variables, and instead of considering $z$ as a function of $x_1,x_2,\ldots,x_n$, we consider $x_1$ as a function of $z,x_2,\ldots,x_n$.

Let $q_1,q_2,\ldots,q_n$ be the derivatives of $x_1$ with respect to $z,x_2,\ldots,x_n$. Let $\omega'_1,\omega'_2,\ldots,\omega'_n$ be the values taken by these derivatives when we set $\theta=0$. Let $\mathrm{F}_2$ be what $\mathrm{F}_1$ becomes when we replace $\omega_1,\omega_2,\ldots,\omega_n$ by $\frac{1}{\omega'_1},-\frac{\omega'_2}{\omega'_1},-\frac{\omega'_3}{\omega'_1},\ldots,-\frac{\omega'_n}{\omega'_1}$ and make the resulting function a polynomial by multiplying it by a suitable power of $\omega'_1$.

$\omega'_1,\omega'_2,\ldots,\omega'_n$ are given by the equations
\[
\begin{aligned}
\mathrm{F}_2&=0,\\
1-\omega'_1\frac{d\beta}{dx_1}&=\lambda\frac{d\theta}{dx_1}\omega'_1,\\
\frac{d\beta}{dx_2}+\frac{d\beta}{dx_1}\omega'_2+\lambda\frac{d\theta}{dx_1}\omega'_2+\lambda\frac{d\theta}{dx_2}&=0,\\
\frac{d\beta}{dx_3}+\frac{d\beta}{dx_1}\omega'_3+\lambda\frac{d\theta}{dx_1}\omega'_3+\lambda\frac{d\theta}{dx_3}&=0,\\
&\hspace{1.2em}\cdots\cdots\cdots\cdots\cdots,\\
\frac{d\beta}{dx_n}+\frac{d\beta}{dx_1}\omega'_n+\lambda\frac{d\theta}{dx_1}\omega'_n+\lambda\frac{d\theta}{dx_n}&=0,
\end{aligned}
\]
\Folio{XCV}%
or
\[
\begin{aligned}
\mathrm{F}_2&=0,\\
1-\omega'_1\frac{d\beta}{dx_1}&=\lambda\omega'_1\frac{d\theta}{dx_1},\\
\omega'_2+\omega'_1\frac{d\beta}{dx_2}+\lambda\omega'_1\frac{d\theta}{dx_2}&=0,\\
&\hspace{1.2em}\cdots\cdots\cdots\cdots\cdots,\\
\omega'_n+\omega'_1\frac{d\beta}{dx_n}+\lambda\omega'_1\frac{d\theta}{dx_n}&=0,
\end{aligned}
\]
whence
\[
\frac{1}{\mathrm{A}_1}
=
-\frac{\omega'_2}{\mathrm{A}_2}
=
-\frac{\omega'_3}{\mathrm{A}_3}
=\cdots=
-\frac{\omega'_n}{\mathrm{A}_n}
=
\frac{\omega'_1}{\mathrm{A}_{n+1}};
\]
$\omega'_1,\omega'_2,\ldots,\omega'_n$ therefore remain finite and determinate when
\[
x_1=x_2=\cdots=x_n=0.
\]

This brings us back to the cases already studied, and we can find the implicit expression for the integral by setting $n+1$ holomorphic functions of $z,x_1,x_2,\ldots,x_n,q_1-\gamma'_1,q_2-\gamma'_2,\ldots,q_n-\gamma'_n$ equal to zero, where $\gamma'_1,\gamma'_2,\ldots,\gamma'_n$ are what $\omega'_1,\omega'_2,\ldots,\omega'_n$ become for
\[
x_1=x_2=\cdots=x_n=z=0.
\]

This is a property analogous to Theorem III.

\Stmt
\emph{Example.} --- Take the equation
\[
p_1^2-p_2^2=1,
\]
and suppose we wish to study the integral of this equation that is required to reduce to
\[
2x_1+x_1^2
\]
when we set
\[
x_2=x_1+x_1^2.
\]
$\omega_1$ and $\omega_2$ are given by the equations
\[
\omega_1^2-\omega_2^2=1,\qquad
2+2x_1=\omega_1+\omega_2(1+2x_1);
\]
from these we would find two values of $\omega_1$ and two values of $\omega_2$ as functions of $x_1$, and it is easy to see that, when $x_1$ vanishes, one value of $\omega_1$ and one value of $\omega_2$ become infinite.

Let us then consider $x_2$ as a function of $x_1$ and $z$.

Let
\[
q_1=\frac{dx_2}{dx_1},\qquad q_2=\frac{dx_2}{dz},
\]
\Folio{XCVI}%
whence
\[
p_1=-\frac{q_1}{q_2},\qquad p_2=+\frac{1}{q_2}.
\]
The given equation becomes
\[
q_1^2-1=q_2^2,
\]
and we are to study the integral of this equation that reduces to $x_1+x_1^2$ when we set $z=2x_1+x_1^2$; $\omega'_1$ and $\omega'_2$ are then given by
\[
\omega_1'^2-\omega_2'^2=1,\qquad
1+2x_1=\omega'_1+\omega'_2(2+2x_1),
\]
which, for $x_1=0$, reduce to
\[
\gamma_1'^2-\gamma_2'^2=1,\qquad 1=\gamma'_1+2\gamma'_2,
\]
whence
\[
\gamma'_2=0,\qquad \gamma'_1=1,
\]
\[
\frac{d\mathrm{F}}{dq_1}=2q_1,\qquad
\frac{d\mathrm{F}}{dq_2}=-2q_2,\qquad
\theta=-z+2x_1+x_1^2,
\]
\[
\frac{d\theta}{dx_1}=2+2x_1,\qquad
\frac{d\theta}{dz}=-1.
\]
For $x_1=0$, we have
\[
\frac{d\mathrm{F}}{dq_1}=2,\qquad
\frac{d\mathrm{F}}{dq_2}=0,\qquad
\frac{d\theta}{dx_1}=2,\qquad
\frac{d\theta}{dz}=-1,
\]
and finally
\[
\frac{d\mathrm{F}}{dq_1}\frac{d\theta}{dx_1}
+
\frac{d\mathrm{F}}{dq_2}\frac{d\theta}{dz}=4.
\]

Thus condition (9), which here reduces to
\[
\frac{d\mathrm{F}}{dq_1}\frac{d\theta}{dx_1}
+
\frac{d\mathrm{F}}{dq_2}\frac{d\theta}{dz}\gtrless0,
\]
is satisfied.

Therefore $x_2$ is a holomorphic function of $x_1$ and $z$.

Let
\begin{equation*}\tag{21}
x_2=q_1x_1+q_2z+\frac{r_1}{1\cdot2}x_1^2+s_1x_1z+\frac{t_1}{1\cdot2}z^2+\cdots
\end{equation*}
be the first terms of the series representing this function: $q_2$ is zero and $q_1$ is equal to $1$, as we have already seen. As for $r_1,s_1,t_1$, we find them as follows. Differentiate
\[
q_1^2-q_2^2=1
\]
with respect to $x_1$ and $z$, and then set $x_1=z=0$; we
get
\begin{equation*}\tag{22}
q_1r_1-q_2s_1=0,\qquad q_1s_1-q_2t_1=0.
\end{equation*}
\Folio{XCVII}%
Now set in (21)
\[
x_2=x_1+x_1^2,\qquad z=2x_1+x_1^2,
\]
and equate the coefficients of $x_1^2$. We have
\begin{equation*}\tag{23}
1=\frac{r_1}{2}+2s_1+2t_1+q_2,
\end{equation*}
but if we recall that, for $x_1=0$, $q_1=1$, $q_2=0$, we see that equations (22) and (23) reduce to
\[
r_1=s_1=0,\qquad t_1=\frac{1}{2}.
\]
Thus $t_1$ is not zero. Thus, by Lemma III, $z$ is algebroid of degree 2 in $x_1$ and $x_2$.

\Stmt
\emph{Geometric interpretation.} --- What is the geometric meaning of the case we have just examined when we have only the three variables $x_1,x_2$ and $z$, so that every expression for $z$ is a function of $x_1$ and $x_2$?

Going back to what we said about the preceding cases and using the same notation, we can easily see that the tangent plane P drawn through the line T to the cone C is now parallel to the $z$-axis. But since it cannot be parallel to all three coordinate axes at once, we can always use a device: instead of studying the surface S as defined by an equation in which $z$ is set equal to a function of $x_1$ and $x_2$, we study it as defined by an equation in which $x_2$, for example, is set equal to a function of $x_1$ and $z$. Since the plane P is then no longer parallel to the $x_2$-axis, the difficulty has disappeared. This is the geometric meaning of the analytic device that has just let us get around the difficulty.

\begin{headc} {\scshape Sixth case.} \end{headc}

$\omega_1,\omega_2,\ldots,\omega_n$ do not remain determinate when
\[
x_1=x_2=\cdots=x_n=0.
\]
This is what happens when
\[
\mathrm{A}_1=\mathrm{A}_2=\cdots=\mathrm{A}_n=\mathrm{A}_{n+1}=0
\]
\Folio{XCVIII}%
and consequently the equations
\begin{equation*}\tag{24}
\left\{
\begin{aligned}
\mathrm{F}_1&=0,\\
\omega_1-\frac{d\beta}{dx_1}&=\lambda\frac{d\theta}{dx_1},\\
\omega_2-\frac{d\beta}{dx_2}&=\lambda\frac{d\theta}{dx_2},\\
&\hspace{1.2em}\cdots\cdots\cdots\cdots\cdots,\\
\omega_n-\frac{d\beta}{dx_n}&=\lambda\frac{d\theta}{dx_n}
\end{aligned}
\right.
\end{equation*}
do not remain distinct when we set the $x$’s equal to zero in them.

Let $\gamma_1,\gamma_2,\ldots,\gamma_n$ be any system of values that, when substituted for $\omega_1,\omega_2,\ldots,\omega_n$ in equations (24), satisfy them when the $x$’s vanish.

Suppose we wish to study an element of the function $z$ for which $x_1,x_2,\ldots,x_n$ are sufficiently close to zero and $p_1,p_2,\ldots,p_n$ are sufficiently close to $\gamma_1,\gamma_2,\ldots,\gamma_n$. Suppose, for example, that we are in the case of two variables and that
\[
z=f(x_1,x_2)
\]
is regarded as representing a surface. Since $p_1$ and $p_2$ are not determinate when
\[
z=x_1=x_2=0,
\]
the surface has a conical point at the origin, and what we propose to study is not the whole part of the surface sufficiently close to the conical point, but the part bounded by two curves crossing at the origin.

Clearly, we will find the integral sought by setting equal to zero $n$ integrals of the equation
\begin{equation*}\tag{25}
\sum_i\left(\frac{d\mathrm{F}}{dx_i}+p_i\frac{d\mathrm{F}}{dz}\right)\frac{d\varphi}{dp_i}
-
\sum_i\frac{d\mathrm{F}}{dp_i}\left(\frac{d\varphi}{dx_i}+p_i\frac{d\varphi}{dz}\right)=0,
\end{equation*}
that reduce respectively to
\begin{equation*}\tag{26}
\left\{
\begin{aligned}
&z-\beta,\\
&\left(p_1-\frac{d\beta}{dx_1}\right)\frac{d\theta}{dx_2}
-\frac{d\theta}{dx_1}\left(p_2-\frac{d\beta}{dx_2}\right),\\
&\left(p_1-\frac{d\beta}{dx_1}\right)\frac{d\theta}{dx_3}
-\frac{d\theta}{dx_1}\left(p_3-\frac{d\beta}{dx_3}\right),\\
&\hspace{1.2em}\cdots\cdots\cdots\cdots\cdots,\\
&\left(p_1-\frac{d\beta}{dx_1}\right)\frac{d\theta}{dx_n}
-\frac{d\theta}{dx_1}\left(p_n-\frac{d\beta}{dx_n}\right)
\end{aligned}
\right.
\end{equation*}
\Folio{XCIX}%
when
\[
\theta=0.
\]

The expressions (26) are holomorphic in $x_1,x_2,\ldots,x_n,z,p_1-\gamma_1,p_2-\gamma_2,\ldots,p_n-\gamma_n$.

Thus the $n$ integrals of equation (25) are algebroid in the same variables. If these integrals are $\varphi_1,\varphi_2,\ldots,\varphi_n$, the equations
\[
\varphi_1=\varphi_2=\cdots=\varphi_n=0
\]
are equivalent to $n$ equations
\begin{equation*}\tag{27}
\mathrm{H}_1=\mathrm{H}_2=\cdots=\mathrm{H}_n=0,
\end{equation*}
where the $\mathrm{H}$’s are holomorphic in $x_1,x_2,\ldots,x_n,z,p_1-\gamma_1,p_2-\gamma_2,\ldots,p_n-\gamma_n$.

Equations (27), together with the given equation
\[
\mathrm{F}=0,
\]
give the implicit expression for the integral sought, $z$, and its first-order derivatives $p_1,p_2,\ldots,p_n$ as functions of $x_1,x_2,\ldots,x_n$; that is, Theorem III always applies.

\shortline

\Unit{th3}
\begin{headc} {\bfseries SECOND PART.}\\[0.8em] {\scshape Study of the cases in which we have both} \end{headc}
\[
\mathrm{P}_1=\mathrm{P}_2=\cdots=\mathrm{P}_n=0,
\]
\[
\mathrm{X}_1+p_1\mathrm{Z}=\mathrm{X}_2+p_2\mathrm{Z}=\cdots=\mathrm{X}_n+p_n\mathrm{Z}=0.
\]

\shortline

\begin{headc} {\bfseries FIRST SECTION.}\\[0.8em] {\bfseries The given equation is of the form} \end{headc}
\begin{equation*}\tag{1}
\mathrm{X}_1p_1+\mathrm{X}_2p_2+\cdots+\mathrm{X}_np_n=\lambda_1z,
\end{equation*}
where $\mathrm{X}_1,\mathrm{X}_2,\ldots,\mathrm{X}_n$ are holomorphic functions of $x_1,x_2,\ldots,x_n$, expressible as series whose terms of degree zero vanish and whose first-degree terms reduce respectively to
\[
\lambda_1x_1,\qquad \lambda_2x_2,\qquad \ldots,\qquad \lambda_nx_n.
\]

\Stmt
\Folio{C}%
\emph{Hypothesis I.} --- If we represent the real and imaginary parts of $\lambda_1,\lambda_2,\ldots,\lambda_n$ by the coordinates of $n$ points in a plane, all $n$ points lie on the same side of some straight line through the origin; or, what amounts to the same thing, the convex polygon enclosing the points $\lambda_1,\lambda_2,\ldots,\lambda_n$ does not contain the origin.

\Stmt
\emph{Hypothesis II.} --- The quantities $\lambda_1,\lambda_2,\ldots,\lambda_n$ satisfy no relation of the form
\[
m_2\lambda_2+m_3\lambda_3+\cdots+m_n\lambda_n=\lambda_1,
\]
where $m_2,\ldots,m_n$ are positive integers.

\Stmt
\textsc{Theorem I.} --- \emph{If these hypotheses are satisfied, the modulus of the expression}
\[
\frac{\sum m_i\lambda_i-\lambda_1}{\sum m_i-1}
\qquad\text{(where the index $i$ runs from $1$ to $n$)}
\]
\emph{is always greater than some positive number $\mathrm{K}$ when the $m_i$ are given positive integer values that are otherwise arbitrary.}

\Stmt
Indeed:

1\textsuperscript{o} This expression never vanishes, for it could vanish only if
\[
\sum m_i\lambda_i-\lambda_1=0.
\]
Now whenever $m_1>0$, the point whose coordinates are the real and imaginary parts of
\[
\frac{\sum m_i\lambda_i-\lambda_1}{\sum m_i-1}
\]
is inside the convex polygon enclosing all the points $\lambda_i$; but this polygon does not enclose the origin. (We leave aside the case $m_1=1$, $m_2=\cdots=m_n=0$.)

If, on the contrary, $m_1=0$, we cannot have
\[
m_2\lambda_2+m_3\lambda_3+\cdots+m_n\lambda_n-\lambda_1=0,
\]
either, by Hypothesis II. Therefore
\[
\frac{\sum m_i\lambda_i-\lambda_1}{\sum m_i-1} \gtrless 0.
\]

2\textsuperscript{o} This expression does not tend to zero when the $m$’s tend to infinity in any manner, while remaining
positive integers.

\Folio{CI}%
Indeed, suppose that $m_1,m_2,\ldots,m_n$ tend to infinity in such a way that
\[
\lim\frac{m_i}{m_1}=\frac{\alpha_i}{\alpha_1},
\]
where the $\alpha_i$ and $\alpha_1$ are finite, determinate, positive quantities that are otherwise arbitrary. We then have
\[
\lim\frac{\sum m_i\lambda_i-\lambda_1}{\sum m_i-1}
=
\frac{\sum \alpha_i\lambda_i}{\sum \alpha_i}.
\]
Now $\frac{\sum \alpha_i\lambda_i}{\sum \alpha_i}$ is represented by the center of gravity of $n$ masses equal respectively to $\alpha_1,\alpha_2,\ldots,\alpha_n$ and placed at the points $\lambda_1,\lambda_2,\ldots,\lambda_n$.

This center of gravity lies inside the convex polygon circumscribed about the points $\lambda_1,\lambda_2,\ldots,\lambda_n$. Therefore
\[
\frac{\sum \alpha_i\lambda_i}{\sum \alpha_i} \gtrless 0.
\]
\hfill\mbox{Q. E. D.}

Thus we can choose a positive number $\mathrm{K}$ such that
\[
\operatorname{mod}\frac{\sum m_i\lambda_i-\lambda_1}{\sum m_i-1}>\mathrm{K}.
\]
\hfill\mbox{Q. E. D.}

\Stmt
\textsc{Theorem II.} --- \emph{There are infinitely many holomorphic functions satisfying the equation}
\begin{equation*}\tag{2}
\sum_{i=1}^{i=n}p_i\left(x_i-\frac{\mathrm{M}\mathrm{S}^2}{1-\alpha \mathrm{S}}\right)=z,
\end{equation*}
where $\mathrm{S}=x_1+x_2+\cdots+x_n$.

\Stmt
Indeed, let us set in equation (2)
\[
z=x_i-x_k;
\]
This gives
\[
p_i=1,\qquad p_k=-1,
\]
and we easily see that the equation is satisfied.

Now let
\[
z=f(\mathrm{S})=\mathrm{S}\left(\frac{1}{1-\mathrm{HS}}\right)^{\frac{\mathrm{H}-\alpha}{\mathrm{H}}},
\]
where $\mathrm{H}=n\mathrm{M}+\alpha$, whence
\[
f'(\mathrm{S})=\left[\frac{1-\alpha \mathrm{S}}{\mathrm{S}-(n\mathrm{M}+\alpha)\mathrm{S}^2}\right]z;
\]
We then have
\[
p_i=f'(\mathrm{S}),
\]
\Folio{CII}%
and consequently the left-hand side of equation (2) can be written
\[
f'(\mathrm{S})\left(\sum x_i-\frac{n\mathrm{M}\mathrm{S}^2}{1-\alpha \mathrm{S}}\right)
=f'(\mathrm{S})\frac{\mathrm{S}-(n\mathrm{M}+\alpha)\mathrm{S}^2}{1-\alpha \mathrm{S}}=z.
\]
Thus the function $f(\mathrm{S})$, which is holomorphic, also satisfies the given equation.

The same is true of the functions
\begin{equation*}\tag{3}
\mathrm{K}_1f(\mathrm{S})+\mathrm{K}_2(x_2-x_1)+\mathrm{K}_3(x_3-x_1)+\cdots+\mathrm{K}_n(x_n-x_1),
\end{equation*}
where $\mathrm{K}_1,\mathrm{K}_2,\ldots,\mathrm{K}_n$ are arbitrary constants.

\Stmt
\textsc{Corollary I.} --- \emph{Among these functions, there is one represented by a series whose first-degree terms reduce to $x_1$.}

\Stmt
Indeed, $f(\mathrm{S})$ is represented by a series whose first term is $\mathrm{S}$. So if in expression (3) we set
\[
\mathrm{K}_1=\frac1n,\qquad \mathrm{K}_2=\mathrm{K}_3=\cdots=\mathrm{K}_n=-\frac1n,
\]
this expression becomes a series that we will call $\varphi(x)$, whose first-degree terms reduce to $x_1$.

\Stmt
\textsc{Corollary II.} --- \emph{If $\mathrm{M}$ and $\alpha$ are positive real numbers, then $\mathrm{H}$ and $\frac{\mathrm{H}-\alpha}{\mathrm{H}}$ will be positive real numbers, and all the coefficients of the series $\varphi(x)$ are real and positive.}

\Stmt
\textsc{Theorem III.} --- \emph{If Hypotheses I and II are satisfied, equation (1) admits one and only one holomorphic integral whose first-degree terms reduce to $x_1$.}

\Stmt
1\textsuperscript{o} There is one and only one series that formally satisfies equation (1) and whose first-degree terms reduce to $x_1$.

Indeed, if such a series exists, we find the coefficient of the term in
\[
x_1^{m_1}x_2^{m_2}\cdots x_n^{m_n},
\]
by differentiating equation (1) $m_1$ times with respect to $x_1$, $\ldots$, $m_n$ times with respect to $x_n$, and setting the $x$’s equal to zero.

For short, let us put
\[
\mathrm{DU}=\frac{d^{m_1+m_2+\cdots+m_n}\mathrm{U}}{dx_1^{m_1}dx_2^{m_2}\cdots dx_n^{m_n}};
\]
We will have
\[
\mathrm{D}\mathrm{X}_rp_r=\bigl[(\mathrm{X}_r)_1+(p_r)_1\bigr]^{m_1}\bigl[(\mathrm{X}_r)_2+(p_r)_2\bigr]^{m_2}\cdots\bigl[(\mathrm{X}_r)_n+(p_r)_n\bigr]^{m_n},
\]
\Folio{CIII}%
an equation whose right-hand side is a symbolic expression: we agree to carry out the multiplication by the ordinary rules of calculation and then to replace
\[
(\mathrm{X}_r)_1^{\mu_1}(\mathrm{X}_r)_2^{\mu_2}\cdots(\mathrm{X}_r)_n^{\mu_n}
\quad\text{by}\quad
\frac{d^{\mu_1+\mu_2+\cdots+\mu_n}\mathrm{X}_r}{dx_1^{\mu_1}dx_2^{\mu_2}\cdots dx_n^{\mu_n}},
\]
and to do the same for $p_r$. Thus we have
\[
\mathrm{D}(\mathrm{X}_rp_r)=\mathrm{X}_r\frac{d\mathrm{D}z}{dx_r}
+m_1\frac{d\mathrm{X}_r}{dx_1}\mathrm{D}_1z
+m_2\frac{d\mathrm{X}_r}{dx_2}\mathrm{D}_2z
+\cdots+
 m_n\frac{d\mathrm{X}_r}{dx_n}\mathrm{D}_nz+\sum \mathrm{B}.
\]
In this expression, $\mathrm{D}_i\mathrm{U}$ denotes a partial derivative of $\mathrm{U}$ that differs from $\mathrm{DU}$ only in that one differentiation with respect to $x_i$ has been replaced by a differentiation with respect to $x_r$, so that
\[
\mathrm{D}_1\mathrm{U}=\frac{d}{dx_r}\frac{d^{m_1+m_2+\cdots+m_n-1}\mathrm{U}}{dx_1^{m_1-1}dx_2^{m_2}dx_3^{m_3}\cdots dx_n^{m_n}}.
\]
The $\mathrm{B}$’s are terms made up of a positive coefficient, a derivative of $\mathrm{X}_r$ of order higher than the first, and a derivative of $z$ of order lower than $m_1+m_2+\cdots+m_n$.

When we set the $x$’s equal to zero, $\mathrm{X}_r$ vanishes, as do its first-order derivatives, except for $\frac{d\mathrm{X}_r}{dx_r}$, which reduces to $\lambda_r$. We therefore have
\[
\mathrm{D}(\mathrm{X}_rp_r)=m_r\lambda_r\mathrm{D}z+\sum \mathrm{B},
\]
and $\mathrm{D}z$ is given by the equation
\[
\sum \mathrm{D}(\mathrm{X}_rp_r)=\lambda_1\mathrm{D}z
\]
or
\begin{equation*}\tag{4}
(m_1\lambda_1+m_2\lambda_2+\cdots+m_n\lambda_n-\lambda_1)\mathrm{D}z+\sum \mathrm{B}=0.
\end{equation*}
If we know the derivatives of order lower than that of $\mathrm{D}z$, this equation lets us calculate $\mathrm{D}z$, since
\[
m_1\lambda_1+m_2\lambda_2+\cdots+m_n\lambda_n-\lambda_1 \gtrless 0.
\]
Thus, if we knew the first-order derivatives, we could calculate all the others and would find only one value for each of them.

Now the first-order derivatives are given by the equation
\[
(\lambda_i-\lambda_1)p_i=0.
\]
If $i\gtrless1$,
\[
p_i=0;
\]
\Folio{CIV}%
if $i=1$,
the equation is indeterminate. We can choose any value we like for $p_1$, and in particular we can set
\[
p_1=1.
\]
Thus there is a series formally satisfying equation (1), whose first-degree terms reduce to $x_1$, and there is only one.

2\textsuperscript{o} There is also a series that formally satisfies equation (2) and whose first-degree terms reduce to $x_1$, and there is only one, since equation (2) is of the form (1).

The coefficients of this series are given by the equations
\begin{equation*}\tag{5}
(m_1+m_2+\cdots+m_n-1)\mathrm{D}z+\sum \mathrm{B}_1=0,
\end{equation*}
where the $\mathrm{B}_1$’s are formed from the partial derivatives of the coefficients of the $p$’s in equation (2) just as the $\mathrm{B}$’s are formed from the partial derivatives of the $\mathrm{X}$’s.

This series can be none other than $\varphi(x)$; it is therefore convergent.

3\textsuperscript{o} We can form an auxiliary equation of the form (2) that will help us prove the convergence of the series defined by equations (4).

Indeed, let
\[
\mathrm{S}=x_1+x_2+\cdots+x_n;
\]
and suppose we always have
\[
\operatorname{mod.}\frac{\sum m_i\lambda_i-\lambda_1}{\sum m_i-1}>\mathrm{K}
\qquad\text{($\mathrm{K}$ being positive)},
\]
which is always possible by Theorem I.

Suppose that the functions $\mathrm{X}_1,\mathrm{X}_2,\ldots,\mathrm{X}_n$ remain holomorphic when the moduli of $x_1,x_2,\ldots,x_n$ remain smaller than $\frac1\alpha$ ($\alpha$ being a positive real number), and that at the same time the moduli of these functions $\mathrm{X}_1,\mathrm{X}_2,\ldots,\mathrm{X}_n$ remain smaller than $\frac{\mathrm{KM}}{\alpha^2}$ ($\mathrm{M}$ being a positive real number).

Let
\[
\mathrm{X}'_r=x_r-\frac{\mathrm{M}\mathrm{S}^2}{1-\alpha \mathrm{S}}.
\]
Equation
\[
\sum \mathrm{X}'_rp'_r=z'
\]
is of the form (2); it therefore admits a holomorphic integral
\[
z'=\varphi(x),
\]
whose first-degree terms reduce to $x_1$ and whose
\Folio{CV}%
coefficients we can calculate using equations (5) or equations
\begin{equation*}\tag{5 \textit{bis}}
\mathrm{K}(m_1+m_2+\cdots+m_n-1)\mathrm{D}z'+\sum \mathrm{K}\mathrm{B}_1=0.
\end{equation*}

4\textsuperscript{o} All partial derivatives of $\mathrm{K}\mathrm{X}'_r$ of order higher than the first are real and negative, and have modulus greater than that of the corresponding derivative of $\mathrm{X}_r$.

5\textsuperscript{o} The $\mathrm{D}z'$ are positive and their moduli are greater than those of the corresponding $\mathrm{D}z$.

Indeed, suppose this is true for derivatives of order lower than that of $\mathrm{D}z$: I say it will also be true for $\mathrm{D}z$.

Indeed, let $\mathrm{B}_i$ be one of the terms $\mathrm{B}$, and $\mathrm{B}_{1i}$ the corresponding term $\mathrm{B}_1$:
\[
\mathrm{B}_i=h\Delta(\mathrm{X}_r)\Delta_1(z),
\]
where $\Delta$ denotes a derivative of order higher than $1$ and $\Delta_1$ a derivative of order lower than that of $\mathrm{D}z$; likewise,
\[
\mathrm{K}\mathrm{B}_{1i}=h\Delta(\mathrm{K}\mathrm{X}'_r)\Delta_1(z').
\]
$\Delta_1(z')$ is positive and has modulus greater than that of $\Delta_1(z)$; $\Delta(\mathrm{K}\mathrm{X}'_r)$ is negative and has modulus greater than that of $\Delta(\mathrm{X}_r)$. Thus $\mathrm{K}\mathrm{B}_{1i}$ is negative and has modulus greater than that of $\mathrm{B}_i$.

Thus $\sum \mathrm{K}\mathrm{B}_1$ is negative and has modulus greater than that of $\sum \mathrm{B}$. Moreover,
\[
\mathrm{K}(m_1+m_2+\cdots+m_n-1)
\]
is positive and has modulus smaller than that of
\[
m_1\lambda_1+m_2\lambda_2+\cdots+m_n\lambda_n-\lambda_1.
\]
Therefore
\[
-\frac{\mathrm{K}\sum \mathrm{B}_1}{\mathrm{K}(m_1+m_2+\cdots+m_n-1)},
\]
that is, $\mathrm{D}z'$, is positive and has modulus greater than that of
\[
-\frac{\sum \mathrm{B}}{\sum m_i\lambda_i-\lambda_1},
\]
that is, of $\mathrm{D}z$.

Now the series
\[
\sum
\frac{\mathrm{D}z'\,x_1^{m_1}x_2^{m_2}\cdots x_n^{m_n}}
{1\cdot2\cdots m_1\cdot1\cdot2\cdots m_2\cdots1\cdot2\cdots m_n}
\]
is convergent. Therefore the series
\[
\sum
\frac{\mathrm{D}z\,x_1^{m_1}x_2^{m_2}\cdots x_n^{m_n}}
{1\cdot2\cdots m_1\cdot1\cdot2\cdots m_2\cdots1\cdot2\cdots m_n}
\]
is convergent as well. \hfill\mbox{Q. E. D.}

\Folio{CVI}%
\begin{headc} {\bfseries SECOND SECTION.}\\[0.8em] {\bfseries Case in which the given equation is of the form} \end{headc}
\[
\mathrm{X}_1p_1+\mathrm{X}_2p_2+\cdots+\mathrm{X}_np_n=\mathrm{Z}.
\]
$\mathrm{X}_1,\mathrm{X}_2,\ldots,\mathrm{X}_n,\mathrm{Z}$ are series arranged in ascending powers of $x_1,x_2,\ldots,x_n,z$, vanishing when these variables vanish and containing terms of the first degree in the $x$’s and in $z$.

\begin{headc} {\scshape First case.} \end{headc}

Let us integrate the differential equations
\[
\frac{dx_1}{\mathrm{X}_1}=\frac{dx_2}{\mathrm{X}_2}=\cdots=\frac{dx_n}{\mathrm{X}_n},
\]
where the $\mathrm{X}$’s are assumed independent of $z$ and the first-degree terms of $\mathrm{X}_i$ are written
\[
\sum \alpha_{ik}x_k.
\]
For this purpose we will consider the equation
\begin{equation*}\tag{15}
\mathrm{X}_1p_1+\mathrm{X}_2p_2+\cdots+\mathrm{X}_np_n=\mathrm{S}z,
\end{equation*}
where $\mathrm{S}$ is set equal to one of the roots of the equation
\begin{equation*}\tag{16}
\left|
\begin{array}{ccccc}
\alpha_{11}-\mathrm{S}&\alpha_{12}&\alpha_{13}&\cdots&\alpha_{1n}\\
\alpha_{21}&\alpha_{22}-\mathrm{S}&\alpha_{23}&\cdots&\alpha_{2n}\\
\cdots&\cdots&\cdots&\cdots&\cdots\\
\alpha_{n1}&\alpha_{n2}&\alpha_{n3}&\cdots&\alpha_{nn}-\mathrm{S}
\end{array}
\right|=0.
\end{equation*}
We will call the $n$ roots of this equation (16) $\lambda_1,\lambda_2,\ldots,\lambda_n$.

\Stmt
\emph{Hypothesis I.} --- Equation (16) has no multiple roots.

\Stmt
\emph{Hypothesis II.} --- If we represent the real and imaginary parts of the $\lambda$’s by the coordinates of $n$ points in a plane, all $n$ points lie on the same side of some straight line through the origin.

\Stmt
\emph{Hypothesis III.} --- One of the $\lambda$’s is not equal to a linear function of the other $\lambda$’s with positive coefficients.

\Stmt
\textsc{Lemma I.} --- \emph{If Hypothesis I is satisfied, we can use a
\Folio{CVII}%
change of variables to reduce the study of equation (15) to that of an equation of the same form, but in which the first-degree terms of $\mathrm{X}_1,\mathrm{X}_2,\ldots,\mathrm{X}_n$ reduce respectively to}
\[
\lambda_1x_1,\qquad \lambda_2x_2,\qquad \ldots,\qquad \lambda_nx_n,
\]
\emph{that is, to an equation of the form (1).}

\Stmt
Indeed, take a linear change of variables
\begin{equation*}\tag{17}
\left\{
\begin{aligned}
x_1&=\beta_{11}y_1+\beta_{12}y_2+\cdots+\beta_{1n}y_n,\\
x_2&=\beta_{21}y_1+\beta_{22}y_2+\cdots+\beta_{2n}y_n,\\
&\hspace{1em}\cdots\cdots\cdots\cdots\cdots\cdots\cdots,\\
x_n&=\beta_{n1}y_1+\beta_{n2}y_2+\cdots+\beta_{nn}y_n.
\end{aligned}
\right.
\end{equation*}
If the determinant of the $\beta$’s is not zero, we can write equations (17) as
\begin{equation*}\tag{18}
\left\{
\begin{aligned}
y_1&=\gamma_{11}x_1+\gamma_{12}x_2+\cdots+\gamma_{1n}x_n,\\
y_2&=\gamma_{21}x_1+\gamma_{22}x_2+\cdots+\gamma_{2n}x_n,\\
&\hspace{1em}\cdots\cdots\cdots\cdots\cdots\cdots\cdots,\\
y_n&=\gamma_{n1}x_1+\gamma_{n2}x_2+\cdots+\gamma_{nn}x_n.
\end{aligned}
\right.
\end{equation*}
After the transformation, the equations
\[
\frac{dx_1}{\mathrm{X}_1}=\frac{dx_2}{\mathrm{X}_2}=\cdots=\frac{dx_n}{\mathrm{X}_n}=\frac{dz}{\mathrm{S}z}
\]
become
\begin{equation*}\tag{19}
\frac{dy_1}{\sum \gamma_{1i}\mathrm{X}_i}
=\frac{dy_2}{\sum \gamma_{2i}\mathrm{X}_i}
=\cdots=
\frac{dy_n}{\sum \gamma_{ni}\mathrm{X}_i}
=\frac{dz}{\mathrm{S}z}.
\end{equation*}
The conditions for the first-degree terms of $\sum\gamma_{1i}\mathrm{X}_i$ to reduce to $\lambda_1y_1$ are written
\[
\frac{\gamma_{11}\alpha_{11}+\gamma_{12}\alpha_{21}+\cdots+\gamma_{1n}\alpha_{n1}}{\gamma_{11}}
=
\frac{\gamma_{11}\alpha_{12}+\gamma_{12}\alpha_{22}+\cdots+\gamma_{1n}\alpha_{n2}}{\gamma_{12}}
=\cdots
\]
\[
=\frac{\gamma_{11}\alpha_{1n}+\gamma_{12}\alpha_{2n}+\cdots+\gamma_{1n}\alpha_{nn}}{\gamma_{1n}}
=\lambda_1,
\]
whence
\[
\begin{aligned}
(\alpha_{11}-\lambda_1)\gamma_{11}+\alpha_{21}\gamma_{12}+\cdots+\alpha_{n1}\gamma_{1n}&=0,\\
&\hspace{-3em}\cdots\cdots\cdots\cdots\cdots\cdots\cdots,\\
\alpha_{1n}\gamma_{11}+\alpha_{2n}\gamma_{12}+\cdots+(\alpha_{nn}-\lambda_1)\gamma_{1n}&=0.
\end{aligned}
\]
These equations, which are linear in the $\gamma_{1i}$, give nonzero values for these variables, for the determinant of their coefficients is zero, since $\lambda_1$ is one of the roots of equation (16).

The condition that the first-degree terms of $\sum\gamma_{ki}\mathrm{X}_i$ reduce to $\lambda_ky_k$ would likewise let us calculate the $\gamma_{ki}$.

\Folio{CVIII}%
By a known theorem, since equation (16) has no multiple roots, the determinant of the $\gamma$’s is not zero. Thus from the values of the $\gamma$’s we can deduce those of the $\beta$’s.

We can therefore choose the coefficients of the change of variables (17) so that the conditions in the statement of the lemma are satisfied. That is, after the transformation, equation (15) becomes
\[
\sum\gamma_{1i}\mathrm{X}_iq_1+\sum\gamma_{2i}\mathrm{X}_iq_2+\cdots+\sum\gamma_{ni}\mathrm{X}_iq_n=\mathrm{S}z
\]
or
\begin{equation*}\tag{20}
\mathrm{Y}_1q_1+\mathrm{Y}_2q_2+\cdots+\mathrm{Y}_nq_n=\mathrm{S}z,
\end{equation*}
where
\[
q_1=\frac{dz}{dy_1},\qquad q_2=\frac{dz}{dy_2},\qquad \ldots,\qquad q_n=\frac{dz}{dy_n},
\]
and where the first-degree terms of the $\mathrm{Y}$’s reduce respectively to
\[
\lambda_1y_1,
\qquad \lambda_2y_2,
\qquad \ldots,
\qquad \lambda_ny_n.
\]
\hfill\mbox{Q. E. D.}

\Stmt
\textsc{Lemma II.} --- \emph{If Hypothesis II is satisfied for equation (15), it is also satisfied for equation (20), and conversely.}

\Stmt
For equation (16), derived from equation (15), has the same roots as the analogous equation derived from equation (20).

\Stmt
\textsc{Lemma III.} --- \emph{If there is a series, arranged in powers of the $x$’s, that formally satisfies equation (15), then this series will formally satisfy equation (20) after the $x$’s have been replaced in it by their values in terms of the $y$’s, and conversely.}

\Stmt
\textsc{Lemma IV.} --- \emph{For equation (15) to admit a holomorphic integral, it is necessary and sufficient that equation (20) admit one.}

\Stmt
For any holomorphic function of $n$ variables $x_1,x_2,\ldots,x_n$ is also a holomorphic function of $n$ linear combinations of these variables,
\[
\gamma_{i1}x_1+\gamma_{i2}x_2+\cdots+\gamma_{in}x_n,
\]
and the converse is true provided that the determinant of the $\gamma$’s is not zero.

\Stmt
\textsc{Theorem V.} --- \emph{If Hypotheses I, II, and III are satisfied for equation (15), this equation admits a nonzero holomorphic integral.}

\Stmt
\Folio{CIX}%
Indeed, in this case equation (20), which is of the form (1), also satisfies Hypotheses I and II, that is, Hypotheses I and II of the first section. It therefore has a nonzero holomorphic integral, by Theorem III. Thus, by Lemma IV, equation (15) also admits a holomorphic integral.

\begin{headc} {\bfseries PROBLEM II.} \end{headc}

To solve this problem, we will use a theorem whose statement was communicated to us by Mr. Darboux.

\Stmt
\textsc{Theorem VI.} --- \emph{If the conditions in the statement of Theorem V are met, the equations}
\[
\frac{dx_1}{\mathrm{X}_1}=\frac{dx_2}{\mathrm{X}_2}=\cdots=\frac{dx_n}{\mathrm{X}_n}
\]
\emph{have integrals of the form}
\[
\frac{\mathrm{T}_1^{\frac1{\lambda_1}}}{\mathrm{K}_1}
=
\frac{\mathrm{T}_2^{\frac1{\lambda_2}}}{\mathrm{K}_2}
=\cdots=
\frac{\mathrm{T}_n^{\frac1{\lambda_n}}}{\mathrm{K}_n},
\]
\emph{where the $\mathrm{T}$’s are holomorphic functions of the $x$’s and the $\mathrm{K}$’s are arbitrary constants.}

\Stmt
Indeed, consider the two equations
\[
\mathrm{X}_1p_1+\mathrm{X}_2p_2+\cdots+\mathrm{X}_np_n=\lambda_1z,
\]
\[
\mathrm{X}_1p'_1+\mathrm{X}_2p'_2+\cdots+\mathrm{X}_np'_n=\lambda_2z'.
\]
Let
\[
z=\mathrm{T}_1,\qquad z'=\mathrm{T}_2
\]
be two holomorphic integrals of these two equations; the function
\[
\varphi=\frac{\mathrm{T}_1^{\frac1{\lambda_1}}}{\mathrm{T}_2^{\frac1{\lambda_2}}}
\]
will satisfy the equation
\[
\mathrm{X}_1\frac{d\varphi}{dx_1}+\mathrm{X}_2\frac{d\varphi}{dx_2}+\cdots+\mathrm{X}_n\frac{d\varphi}{dx_n}=0,
\]
that is,
\[
\frac{\mathrm{T}_1^{\frac1{\lambda_1}}}{\mathrm{K}_1}
=
\frac{\mathrm{T}_2^{\frac1{\lambda_2}}}{\mathrm{K}_2},
\]
\Folio{CX}%
where $\mathrm{K}_1$ and $\mathrm{K}_2$ are arbitrary constants, will be an integral of the equations
\[
\frac{dx_1}{\mathrm{X}_1}=\frac{dx_2}{\mathrm{X}_2}=\cdots=\frac{dx_n}{\mathrm{X}_n}.
\]
\hfill\mbox{Q. E. D.}

\Stmt
\textsc{Theorem VII.} --- \emph{If the conditions in the statement of Theorem V are met, the integrals of the equations}
\begin{equation*}\tag{27}
\frac{dx_1}{\mathrm{X}_1}=\frac{dx_2}{\mathrm{X}_2}=\cdots=\frac{dx_n}{\mathrm{X}_n}=\frac{dt}{t}
\end{equation*}
\emph{can be expressed by setting $x_1,x_2,\ldots,x_n$ equal to $n$ holomorphic functions of}
\[
\mathrm{K}_1t^{\lambda_1},\quad \mathrm{K}_2t^{\lambda_2},\quad \ldots,\quad \mathrm{K}_nt^{\lambda_n},
\]
\emph{where $\mathrm{K}_1,\mathrm{K}_2,\ldots,\mathrm{K}_n$ are arbitrary constants.}

\Stmt
Indeed, the integrals of equations (27) can be written
\[
\frac{\mathrm{T}_1^{\frac1{\lambda_1}}}{\mathrm{K}_1}
=
\frac{\mathrm{T}_2^{\frac1{\lambda_2}}}{\mathrm{K}_2}
=\cdots=
\frac{\mathrm{T}_n^{\frac1{\lambda_n}}}{\mathrm{K}_n}=t,
\]
so that
\begin{equation*}\tag{28}
\mathrm{T}_1=\mathrm{K}_1^{\lambda_1}t^{\lambda_1},
\qquad
\mathrm{T}_2=\mathrm{K}_2^{\lambda_2}t^{\lambda_2},
\qquad \ldots,
\qquad
\mathrm{T}_n=\mathrm{K}_n^{\lambda_n}t^{\lambda_n}.
\end{equation*}
In $\mathrm{T}_1,\mathrm{T}_2,\ldots,\mathrm{T}_n$, replace the $x$’s by their values (17), and then solve equations (28) for the $y$’s. The only first-degree terms in $\mathrm{T}_1,\mathrm{T}_2,\ldots,\mathrm{T}_n$ are respectively the terms in $y_1,y_2,\ldots,y_n$, and none of these terms is zero.

Thus equations (28) will give the $y$’s as holomorphic functions of
\[
\mathrm{K}_1^{\lambda_1}t^{\lambda_1},\quad \mathrm{K}_2^{\lambda_2}t^{\lambda_2},\quad \ldots,\quad \mathrm{K}_n^{\lambda_n}t^{\lambda_n}.
\]

So the $x$’s are also holomorphic functions of these same quantities. \hfill\mbox{Q. E. D.}

\begin{headc} {\bfseries PROBLEM I.}\\[0.6em] {\scshape Second case.} \end{headc}

The equation has the general form
\begin{equation*}\tag{29}
\mathrm{X}_1p_1+\mathrm{X}_2p_2+\cdots+\mathrm{X}_np_n=\mathrm{Z},
\end{equation*}
but the conditions in the statement of Theorem V are met for the equation
\[
\mathrm{X}_1\frac{d\varphi}{dx_1}+\mathrm{X}_2\frac{d\varphi}{dx_2}+\cdots+\mathrm{X}_n\frac{d\varphi}{dx_n}+\mathrm{Z}\frac{d\varphi}{dz}=\mathrm{S}\varphi.
\]

\Stmt
\Folio{CXI}%
\textsc{Theorem VIII.} --- \emph{Equation} (29) \emph{admits} in general $n+1$ \emph{holomorphic integrals.}

\Stmt
Indeed, by Theorem VI the equations
\[
\frac{dx_1}{\mathrm{X}_1}=\frac{dx_2}{\mathrm{X}_2}=\cdots=\frac{dx_n}{\mathrm{X}_n}=\frac{dz}{\mathrm{Z}}
\]
admit integrals of the form
\[
\frac{\mathrm{T}_1^{\frac1{\lambda_1}}}{\mathrm{K}_1}
=
\frac{\mathrm{T}_2^{\frac1{\lambda_2}}}{\mathrm{K}_2}
=\cdots=
\frac{\mathrm{T}_n^{\frac1{\lambda_n}}}{\mathrm{K}_n}
=
\frac{\mathrm{T}_{n+1}^{\frac1{\lambda_{n+1}}}}{\mathrm{K}_{n+1}}.
\]
Thus the values of $z$ found from the equations
\begin{equation*}\tag{30}
\mathrm{T}_1=0,
\qquad
\mathrm{T}_2=0,
\qquad \ldots,
\qquad
\mathrm{T}_n=0,
\qquad
\mathrm{T}_{n+1}=0
\end{equation*}
will be integrals of equation (29).

Now, \emph{in general}, the quantities
\[
\frac{d\mathrm{T}_1}{dz},\quad \frac{d\mathrm{T}_2}{dz},\quad \ldots,\quad \frac{d\mathrm{T}_n}{dz},\quad \frac{d\mathrm{T}_{n+1}}{dz}
\]
will not be zero when $z$ and the $x$’s vanish.

We can therefore solve equations (30) for $z$ as a holomorphic function of the $x$’s in $n+1$ ways. \hfill\mbox{Q. E. D.}

\begin{headc} {\bfseries PROBLEM III.} \end{headc}

\emph{Find an integral $z$ of equation (29) that reduces to a given function $\psi(\mu_1,\mu_2,\allowbreak\ldots,\mu_{n-1})$ when $x_1,x_2,\ldots,x_n$ are replaced in it by given functions $\theta_1,\theta_2,\ldots,\theta_n$ of $\mu_1,\mu_2,\ldots,\mu_{n-1}$, respectively.}

As in the first Part, we assume that the functions $\psi,\theta_1,\theta_2,\ldots,\theta_n$ are algebroid and vanish with the $\mu$’s.

Let us return to the equations
\begin{equation*}\tag{30}
\mathrm{T}_1=\mathrm{K}_1t^{\lambda_1},
\qquad
\mathrm{T}_2=\mathrm{K}_2t^{\lambda_2},
\qquad \ldots,
\qquad
\mathrm{T}_{n+1}=\mathrm{K}_{n+1}t^{\lambda_{n+1}},
\end{equation*}
\begin{equation*}\tag{31}
\left\{
\begin{aligned}
z&=f(\mathrm{K}_1t^{\lambda_1},\mathrm{K}_2t^{\lambda_2},\ldots,\mathrm{K}_{n+1}t^{\lambda_{n+1}}),\\
x_1&=f_1(\mathrm{K}_1t^{\lambda_1},\mathrm{K}_2t^{\lambda_2},\ldots,\mathrm{K}_{n+1}t^{\lambda_{n+1}}),\\
x_2&=f_2(\mathrm{K}_1t^{\lambda_1},\mathrm{K}_2t^{\lambda_2},\ldots,\mathrm{K}_{n+1}t^{\lambda_{n+1}}),\\
&\hspace{1em}\cdots\cdots\cdots\cdots\cdots\cdots\cdots,\\
x_n&=f_n(\mathrm{K}_1t^{\lambda_1},\mathrm{K}_2t^{\lambda_2},\ldots,\mathrm{K}_{n+1}t^{\lambda_{n+1}}).
\end{aligned}
\right.
\end{equation*}
To find the integral, we must replace $z$ in equations (30) by $\psi$, $x_1,x_2,\ldots,x_n$ by $\theta_1,\theta_2,\ldots,\theta_n$, and finally $t$ by a new auxiliary variable $\nu$
like the $\mu$’s.

\Folio{CXII}%
$\mathrm{T}_1,\mathrm{T}_2,\ldots,\mathrm{T}_{n+1}$ then become algebroid in the $\mu$’s; moreover,
\begin{equation*}\tag{32}
\left\{
\begin{aligned}
\mathrm{K}_1&=\nu^{-\lambda_1}\mathrm{T}_1(\mu_1,\mu_2,\ldots,\mu_{n-1}),\\
\mathrm{K}_2&=\nu^{-\lambda_2}\mathrm{T}_2(\mu_1,\mu_2,\ldots,\mu_{n-1}),\\
&\hspace{1em}\cdots\cdots\cdots\cdots\cdots\cdots\cdots,\\
\mathrm{K}_{n+1}&=\nu^{-\lambda_{n+1}}\mathrm{T}_{n+1}(\mu_1,\mu_2,\ldots,\mu_{n-1}).
\end{aligned}
\right.
\end{equation*}
We must then replace the $\mathrm{K}$’s in equations (31) by the values (32) and set
\[
\frac{t}{\nu}=\mu_n.
\]
$z,x_1,x_2,\ldots,x_n$ are then expressed as algebroid functions of $\mu_1,\mu_2,\ldots,\mu_{n-1},\mu_n^{\lambda_1},\mu_n^{\lambda_2},\ldots,\mu_n^{\lambda_{n+1}}$ and vanish with these variables.

\begin{headc} {\bfseries THIRD SECTION.}\\[0.8em] {\bfseries The equation is not linear.} \end{headc}

We will suppose that, if the proposed equation is written
\[
\mathrm{F}=0,
\]
where $\mathrm{X}_1,\mathrm{X}_2,\ldots,\mathrm{X}_n,\mathrm{Z},\mathrm{P}_1,\mathrm{P}_2,\ldots,\mathrm{P}_n$ are the first derivatives of $\mathrm{F}$ with respect to $x_1,x_2,\ldots,x_n,\allowbreak z,\allowbreak p_1,p_2,\ldots,p_n$, the equation
\begin{equation*}\tag{33}
\left\{
\begin{aligned}
&(\mathrm{X}_1+p_1\mathrm{Z})\frac{d\varphi}{dp_1}+(\mathrm{X}_2+p_2\mathrm{Z})\frac{d\varphi}{dp_2}+\cdots+(\mathrm{X}_n+p_n\mathrm{Z})\frac{d\varphi}{dp_n}\\
&\quad-\mathrm{P}_1\frac{d\varphi}{dx_1}-\mathrm{P}_2\frac{d\varphi}{dx_2}-\cdots-\mathrm{P}_n\frac{d\varphi}{dx_n}-(\Sigma p_i\mathrm{P}_i+\mathrm{F})\frac{d\varphi}{dz}=\mathrm{S}\varphi
\end{aligned}
\right.
\end{equation*}
satisfies the conditions in the statement of Theorem V.

We will suppose that the integral we are looking for reduces to $\psi(\mu_1,\mu_2,\ldots,\mu_{n-1})$ when we replace $x_1,x_2,\ldots,x_n$ by $\theta_1,\theta_2,\ldots,\theta_n$, and that, in the same case, $p_1,p_2,\ldots,p_n$ also reduce to known functions $\omega_1,\omega_2,\ldots,\omega_n$ of $\mu_1,\mu_2,\ldots,\mu_{n-1}$.

We can always suppose that when $\mu_1,\mu_2,\ldots,\mu_{n-1}$ vanish, $\omega_1,\omega_2,\ldots,\omega_n$ vanish as well, for if their values were $\gamma_1,\gamma_2,\ldots,\gamma_n$, we would set
\[
z=z'+\gamma_1x_1+\gamma_2x_2+\cdots+\gamma_nx_n,
\]
and be back in the case where the $\omega$’s vanish.

When we set
\[
z=x_1=x_2=\cdots=x_n=p_1=p_2=\cdots=p_n=0,
\]
\Folio{CXIII}%
we have
\[
\mathrm{X}_1+p_1\mathrm{Z}=\mathrm{X}_2+p_2\mathrm{Z}=\cdots=\mathrm{X}_n+p_n\mathrm{Z}=\mathrm{P}_1=\mathrm{P}_2=\cdots=\mathrm{P}_n=0.
\]

But when equation (33) satisfies the conditions in the statement of Theorem V, these quantities cannot all be zero at once when $z$, the $x$’s, and the $p$’s are given values sufficiently close to zero that make $\mathrm{F}$ vanish. That is, the equations
\[
\mathrm{F}=0,
\]
\[
\mathrm{X}_1+p_1\mathrm{Z}=\mathrm{X}_2+p_2\mathrm{Z}=\cdots=\mathrm{X}_n+p_n\mathrm{Z}=0,
\]
\[
\mathrm{P}_1=\mathrm{P}_2=\cdots=\mathrm{P}_n=0
\]
are distinct, for if they were not, the functional determinant of the left sides of these equations with respect to $z,x_1,x_2,\ldots,x_n,p_1,p_2,\ldots,p_n$ would be zero.

Now the equation corresponding to equation (16) is formed by setting equal to zero a determinant that differs from the value this functional determinant would take if $z$, the $x$’s, and the $p$’s were set equal to zero only in that the unknown $\mathrm{S}$ is subtracted from certain terms.

Thus if the functional determinant were zero, this equation would have a zero root. It would therefore not satisfy the conditions in the statement of Theorem V.

\begin{headc} {\bfseries PROBLEM II.} \end{headc}

The equations
\[
\frac{dx_1}{\mathrm{P}_1}=\frac{dx_2}{\mathrm{P}_2}=\cdots=\frac{dx_n}{\mathrm{P}_n}
=\frac{dz}{\Sigma p_i\mathrm{P}_i+\mathrm{F}}
=\frac{-dp_1}{\mathrm{X}_1+p_1\mathrm{Z}}=\cdots=\frac{-dp_n}{\mathrm{X}_n+p_n\mathrm{Z}}
\]
admit, from what we saw in the second section, integrals of the form
\begin{equation*}\tag{34}
\mathrm{T}_1=\mathrm{K}_1t^{\lambda_1},\qquad \mathrm{T}_2=\mathrm{K}_2t^{\lambda_2},\qquad \ldots,\qquad \mathrm{T}_{2n+1}=\mathrm{K}_{2n+1}t^{\lambda_{2n+1}},
\end{equation*}
where the $\mathrm{K}$’s are arbitrary constants, $t$ is an auxiliary variable, the $\lambda$’s are given constants, and the $\mathrm{T}$’s are holomorphic functions of $z$, the $x$’s, and the $p$’s, vanishing with these variables.

These integrals can be put in the form
\begin{equation*}\tag{35}
\left\{
\begin{aligned}
z&=f,& x_1&=f_1,& \ldots,& x_n=f_n,\\
p_1&=f_{n+1},& p_2&=f_{n+2},& \ldots,& p_n=f_{2n},
\end{aligned}
\right.
\end{equation*}
where the $f$’s are holomorphic functions of $\mathrm{K}_1t^{\lambda_1},\mathrm{K}_2t^{\lambda_2},\ldots,\mathrm{K}_{2n+1}t^{\lambda_{2n+1}}$ that vanish with these variables.

\Folio{CXIV}%
\begin{headc} {\bfseries PROBLEM III.} \end{headc}

\emph{Find an integral of}
\[
\mathrm{F}=0
\]
\emph{that reduces to}
\[
\beta(\mu_1,\mu_2,\ldots,\mu_{n-1})
\]
\emph{when we set}
\[
\begin{aligned}
x_1&=\theta_1(\mu_1,\mu_2,\ldots,\mu_{n-1}),\\
x_2&=\theta_2(\mu_1,\mu_2,\ldots,\mu_{n-1}),\\
&\hspace{1em}\cdots\cdots\cdots\cdots\cdots\cdots,\\
x_n&=\theta_n(\mu_1,\mu_2,\ldots,\mu_{n-1}),
\end{aligned}
\]
\emph{where $\beta$ and the $\theta$’s are holomorphic functions of the $\mu$’s that vanish with these variables.}

When we set
\[
x_1=\theta_1,\qquad x_2=\theta_2,\qquad \ldots,\qquad x_n=\theta_n,
\]
the $p$’s are required to reduce to certain functions of the $\mu$’s: $\omega_1,\omega_2,\ldots,\omega_n$.

These functions are determined by the equations
\begin{equation*}\tag{37}
\left\{
\begin{aligned}
\mathrm{F}(\beta,\theta_1,\theta_2,\ldots,\theta_n,\omega_1,\omega_2,\ldots,\omega_n)&=0,\\
\frac{d\beta}{d\mu_1}&=\omega_1\frac{d\theta_1}{d\mu_1}+\omega_2\frac{d\theta_2}{d\mu_1}+\cdots+\omega_n\frac{d\theta_n}{d\mu_1},\\
\frac{d\beta}{d\mu_2}&=\omega_1\frac{d\theta_1}{d\mu_2}+\omega_2\frac{d\theta_2}{d\mu_2}+\cdots+\omega_n\frac{d\theta_n}{d\mu_2},\\
&\hspace{1em}\cdots\cdots\cdots\cdots\cdots\cdots\cdots,\\
\frac{d\beta}{d\mu_{n-1}}&=\omega_1\frac{d\theta_1}{d\mu_{n-1}}+\omega_2\frac{d\theta_2}{d\mu_{n-1}}+\cdots+\omega_n\frac{d\theta_n}{d\mu_{n-1}}.
\end{aligned}
\right.
\end{equation*}

\begin{headc} {\scshape First case.} \end{headc}

Equations (37) give the $\omega$’s as algebroid functions of the $\mu$’s. This case presents no special difficulty, and we will see later how to treat it.

\begin{headc} {\scshape Second case.} \end{headc}

Equations (37) do not give the $\omega$’s as algebroid functions of the $\mu$’s. Both sides of each of equations (37) are holomorphic in the $\mu$’s and the $\omega$’s. So by Lemma VI (Part I), we can solve them for the $\omega$’s and the $\mu$’s as functions that are algebroid in $n-1$ new
\Folio{CXV}%
variables
\[
\nu_1,\qquad \nu_2,\qquad \ldots,\qquad \nu_{n-1}
\]
and vanish with these variables.

Thus $\beta$, the $\theta$’s, and the $\omega$’s will be algebroid in the $\nu$’s and will vanish with them. We are therefore back in the first case.

\Stmt
\emph{Example.} --- An example will make what precedes clearer. Take the equation
\[
p_3^2=p_1^2+p_2^2.
\]
We are to find an integral of this equation that reduces to
\[
\mu_1^3+\mu_2^3
\]
when
\[
\begin{aligned}
x_3&=0,\\
x_2&=\mu_2^2,\\
x_1&=\mu_1^2+\mu_2\mu_1.
\end{aligned}
\]
Equations (37) can be written
\[
\begin{aligned}
\omega_3^2&=\omega_1^2+\omega_2^2,\\
3\mu_1^2&=\omega_1(2\mu_1+\mu_2),\\
3\mu_2^2&=2\omega_2\mu_2+\omega_1\mu_1.
\end{aligned}
\]
We cannot solve these equations for the $\omega$’s as algebroid functions of the $\mu$’s. But let us set
\[
\omega_1=\nu_1,\qquad \omega_2=\nu_2;
\]
This gives
\[
\begin{aligned}
\omega_3^2&=\nu_1^2+\nu_2^2,\\
3\mu_1^2&=\nu_1(2\mu_1+\mu_2),\\
3\mu_2^2&=2\nu_2\mu_2+\nu_1\mu_1,
\end{aligned}
\]
and hence
\[
\begin{aligned}
3(3\mu_1^2-2\nu_1\mu_1)^2&=2\nu_1\nu_2(3\mu_1^2-2\nu_1\mu_1)+\nu_1^3\mu_1,\\
3(3\mu_2^2-2\nu_2\mu_2)^2&=\nu_1^2(6\mu_2^2-4\nu_2\mu_2+\nu_1\mu_2),
\end{aligned}
\]
equations that define $\mu_1$ and $\mu_2$ as algebroid functions of the $\nu$’s. In the same way, $\mu_2^2$, $\mu_1^2+\mu_2\mu_1$, and $\mu_1^3+\mu_2^3$ would be expressed as algebroid functions of the $\nu$’s.

\begin{headc} {\scshape General case.} \end{headc}

Thus in every case we may assume:

1\textsuperscript{o} That the $\theta$’s, $\beta$, and the $\omega$’s are algebroid in the $\mu$’s;

2\textsuperscript{o} That they vanish with these variables.

\Folio{CXVI}%
We
can always suppose that the equations of the form
\[
\theta_i^m+\mathrm{A}_{m-1}\theta_i^{m-1}+\cdots+\mathrm{A}_1\theta_i+\mathrm{A}_0=0,
\]
that define the $\theta$’s, for example, as well as those defining $\beta$ and the $\omega$’s, are irreducible, that is, are not the product of two equations of the same form.

Notice that for the same set of values of the $\mu$’s, $\beta$, the $\theta$’s, and the $\omega$’s may take several values.

Let
\[
\mu_{1,0},\qquad \mu_{2,0},\qquad \ldots,\qquad \mu_{n-1,0}
\]
be a fixed set of values of the $\mu$’s.

Let
\[
\beta_0,\quad \theta_{1,0},\quad \theta_{2,0},\quad \ldots,\quad \theta_{n,0},\quad
\omega_{1,0},\quad \omega_{2,0},\quad \ldots,\quad \omega_{n,0}
\]
be a fixed set of values of $\beta$, the $\theta$’s, and the $\omega$’s, such that when we substitute in equations (37), in place of
\[
\mu_1,\ \mu_2,\ \ldots,\ \mu_{n-1},\ \beta,\ \theta_1,\ \theta_2,\ \ldots,\ \theta_n,\ \omega_1,\ \omega_2,\ \ldots,\ \omega_n,
\]
the values
\[
\mu_{1,0},\ \mu_{2,0},\ \ldots,\ \mu_{n-1,0},\ \beta_0,\ \theta_{1,0},\ \theta_{2,0},\ \ldots,\ \theta_{n,0},\ \omega_{1,0},\ \omega_{2,0},\ \ldots,\ \omega_{n,0},
\]
those equations are satisfied.

Now suppose that we vary the $\mu$’s in any way, starting from the fixed set of values
\[
\mu_{1,0},\qquad \mu_{2,0},\qquad \ldots,\qquad \mu_{n-1,0}
\]
and ending at the arbitrary set of values
\[
\mu_{1,1},\qquad \mu_{2,1},\qquad \ldots,\qquad \mu_{n-1,1}.
\]
Suppose that $\beta$, the $\theta$’s, and the $\omega$’s vary continuously along with the $\mu$’s, starting from the initial set of values
\[
\beta_0,\quad \theta_{1,0},\quad \theta_{2,0},\quad \ldots,\quad \theta_{n,0},\quad
\omega_{1,0},\quad \omega_{2,0},\quad \ldots,\quad \omega_{n,0},
\]
and that they become equal to
\begin{equation*}\tag{37\,\textit{bis}}
\beta_1,\quad \theta_{1,1},\quad \theta_{2,1},\quad \ldots,\quad \theta_{n,1},\quad
\omega_{1,1},\quad \omega_{2,1},\quad \ldots,\quad \omega_{n,1},
\end{equation*}
when the $\mu$’s become equal to
\[
\mu_{1,1},\qquad \mu_{2,1},\qquad \ldots,\qquad \mu_{n-1,1}.
\]
We will call the values (37\,\textit{bis}) corresponding values of $\beta$, the $\theta$’s, and the $\omega$’s.

\Folio{CXVII}%
To solve Problem III, we must first replace, in the $\mathrm{T}$’s,
\[
z,\quad x_1,\quad x_2,\quad \ldots,\quad x_n,\quad p_1,\quad p_2,\quad \ldots,\quad p_n
\]
by
\[
\beta,\quad \theta_1,\quad \theta_2,\quad \ldots,\quad \theta_n,\quad \omega_1,\quad \omega_2,\quad \ldots,\quad \omega_n;
\]
This gives
\[
\mathrm{T}_1=\psi_1,\qquad \mathrm{T}_2=\psi_2,\qquad \ldots,\qquad \mathrm{T}_{2n+1}=\psi_{2n+1},
\]
where the $\psi$’s are algebroid in the $\mu$’s. If we have substituted only corresponding values of $\beta$, the $\theta$’s, and the $\omega$’s for $z$, the $x$’s, and the $p$’s in the $\mathrm{T}$’s, the equations defining the $\psi$’s are irreducible.

We will call a set of values of the $\psi$’s a set of corresponding values if it is found by substituting the same set of corresponding values of $\beta$, the $\theta$’s, and the $\omega$’s in the $\mathrm{T}$’s.

Then, as we saw in the preceding Section, we must replace the $\mathrm{K}$’s by the $\psi$’s and $t$ by $\mu_n$ in equations (35).

$z$, the $x$’s, and the $p$’s are then expressed as algebroid functions of
\[
\mu_1,\mu_2,\ldots,\mu_{n-1},\mu_n^{\lambda_1},\mu_n^{\lambda_2},\ldots,\mu_n^{\lambda_{2n+1}}.
\]

If we have taken care to give the $\psi$’s only corresponding values in this substitution, the equations defining $z$, the $x$’s, and the $p$’s are irreducible. We will again say that values of $z$, the $x$’s, and the $p$’s are corresponding when we have found them by substituting the same set of corresponding values of the $\psi$’s in equations (35). Do the expressions we have just found for $z$, the $x$’s, and the $p$’s give the implicit expression for the integral we are looking for?

For this to be so, it is necessary and sufficient that we have identically
\[
\frac{dz}{dx_1}=p_1,\qquad \frac{dz}{dx_2}=p_2,\qquad \ldots,\qquad \frac{dz}{dx_n}=p_n.
\]

1\textsuperscript{o} I say that these conditions are met, provided that the $\mu$’s do not take certain particular sets of values.

Indeed, $\omega_1,\omega_2,\ldots,\omega_n,\beta,\theta_1,\theta_2,\ldots,\theta_n$ are not all identically zero. It follows that, provided we do not give $\mu_1,\mu_2,\ldots,\mu_{n-1}$ values that satisfy \emph{at least one} given relation
\[
\gamma(\mu_1,\mu_2,\ldots,\mu_{n-1})=0,
\]
we will not have all at once
\[
\beta=\omega_1=\omega_2=\cdots=\omega_n=\theta_1=\theta_2=\cdots=\theta_n=0.
\]
We can always choose the $\mu$’s in infinitely many ways so that
\Folio{CXVIII}%
the moduli of $\beta$, the $\omega$’s, and the $\theta$’s are as small as we please and the $\mu$’s do not satisfy
\[
\gamma=0.
\]
In this case, as we saw at the beginning of this Section, the functions
\[
\mathrm{F},\quad \mathrm{P}_1,\quad \mathrm{P}_2,\quad \ldots,\quad \mathrm{P}_n,
\]
\[
\mathrm{X}_1+p_1\mathrm{Z},\quad \mathrm{X}_2+p_2\mathrm{Z},\quad \ldots,\quad \mathrm{X}_n+p_n\mathrm{Z}
\]
will not all vanish at once when we replace $z$, the $p$’s, and the $x$’s in them by $\beta$, the $\omega$’s, and the $\theta$’s. But then the functions $\mathrm{J}$ are identically zero, as we saw in the \emph{Generalities} (Part I); the equations giving $z,x_1,x_2,\ldots,x_n,p_1,p_2,\ldots,p_n$ as functions of the $\mu$’s are indeed the implicit expression for the integral, and consequently
\[
\frac{dz}{dx_1}=p_1,\qquad \frac{dz}{dx_2}=p_2,\qquad \ldots,\qquad \frac{dz}{dx_n}=p_n.
\]

Now suppose that we give
\[
\mu_1,\qquad \mu_2,\qquad \ldots,\qquad \mu_{n-1}
\]
values that make all of
\[
\omega_1,\qquad \omega_2,\qquad \ldots,\qquad \omega_n,\qquad \beta,\qquad \theta_1,\qquad \theta_2,\qquad \ldots,\qquad \theta_n,
\]
vanish at once, and let us see whether the expressions we have found still actually represent the integral we are looking for.

\Stmt
\emph{Geometric interpretation.} --- Suppose that we have only two independent variables $x_1$ and $x_2$, so that the integral can represent a surface $\mathrm{S}$.

The problem is to determine the surface $\mathrm{S}$ so that it passes through a given curve $\mathrm{C}$, itself passing through the origin, and so that at each of its points its tangent plane $\mathrm{P}$ is tangent to a given cone. We found an expression for the surface $\mathrm{S}$ by setting $z,x_1,x_2$ equal to certain functions of two auxiliary variables $\mu_1$ and $\mu_2$.

If we give $\mu_1$ a constant value that does not make all of
\[
\omega_1,\qquad \omega_2,\qquad \beta,\qquad \theta_1,\qquad \theta_2,
\]
vanish and continue to treat $\mu_2$ as a variable, these expressions for $z,x_1,x_2$ as functions of $\mu_1$ and $\mu_2$ will define a curve $\mathrm{K}_m$ that passes through the point
\[
[z=\beta(\mu_1),\ x_1=\theta_1(\mu_1),\ x_2=\theta_2(\mu_1)],
\]
\Folio{CXIX}%
which lies on the curve $\mathrm{C}$ and which we will call $m$, and that also passes through the origin.

We saw that if the surface $\mathrm{S}$ we are looking for exists, the curve $\mathrm{K}_m$ is part of it, and that, indeed, all along this curve $\mathrm{C}$ the surface generated by the curves $\mathrm{K}_m$ satisfies the conditions defining the surface $\mathrm{S}$.

Now suppose that $\mu_1$ tends to a value that makes the $\omega$’s, $\beta$, and the $\theta$’s all vanish at once, to zero for example. In other words, the point $m$ moves along the curve $\mathrm{C}$, drawing indefinitely closer to the origin.

In this case, either $\mu_2$ will remain finite, and then $z,x_1$ and $x_2$ will tend to zero, or $\mu_2$ will increase without bound and $z,x_1,x_2$ will tend to finite limits. That is, as the point $m$ tends to the origin, the curve $\mathrm{K}_m$ will draw indefinitely closer to a certain limiting curve $\mathrm{K}_0$.

We must show:

1\textsuperscript{o} That at the origin, that is, when
\[
\mu_1=0,
\qquad
\mu_2\gtrless\infty
\]
or when
\[
\mu_1\gtrless0,
\qquad
\mu_2=0,
\]
the surface generated by the curves $\mathrm{K}_m$ and the curve $\mathrm{K}_0$ satisfies the conditions defining the surface $\mathrm{S}$;

2\textsuperscript{o} That along the curve $\mathrm{K}_0$, that is, when
\[
\mu_1=0,
\qquad
\mu_2=\infty,
\]
this surface still satisfies those conditions.

\Stmt
\emph{Hypothesis I.} --- First suppose, then, that the equations
\[
\theta_1=\theta_2=\cdots=\theta_{n-1}=0
\]
are distinct, which is the most general case. Then in order to have
\[
\beta=\omega_1=\omega_2=\cdots=\omega_n=\theta_1=\theta_2=\cdots=\theta_n=0,
\]
and consequently
\[
0=\mathrm{F}=\mathrm{P}_1=\mathrm{P}_2=\cdots=\mathrm{P}_n=\mathrm{X}_1+p_1\mathrm{Z}=\mathrm{X}_2+p_2\mathrm{Z}=\cdots=\mathrm{X}_n+p_n\mathrm{Z},
\]
we must have
\begin{equation*}\tag{$\alpha$}
\mu_1=\mu_2=\mu_3=\cdots=\mu_{n-1}=0.
\end{equation*}
Thus whenever conditions ($\alpha$) are not met, we will have,
\Folio{CXX}%
if $\mu_n\gtrless0$,
\[
\frac{dz}{dx_1}=p_1,
\qquad
\frac{dz}{dx_2}=p_2,
\qquad
\ldots,
\qquad
\frac{dz}{dx_n}=p_n.
\]

\Stmt
\emph{Hypothesis II.} --- We can always suppose that the real parts of the quantities $\lambda_1,\lambda_2,\ldots,\lambda_{2n+1}$ are positive. For we have assumed that if $\alpha_i$ and $\beta_i$ are the real and imaginary parts of $\lambda_i$, then the points whose coordinates are $\alpha_i$ and $\beta_i$ all lie on the same side of a certain line through the origin; that is, whatever $i$ may be,
\[
\mathrm{A}\alpha_i+\mathrm{B}\beta_i>0,
\]
where $\mathrm{A}$ and $\mathrm{B}$ are two real constants independent of $i$.

If the real parts of the $\lambda_i$’s were not positive, we would multiply the equation $\mathrm{F}=0$ by $\mathrm{A}-i\mathrm{B}$.

$\lambda_1,\lambda_2,\ldots,\lambda_{2n+1}$ would then become
\[
(\mathrm{A}-i\mathrm{B})\lambda_1,
\qquad
(\mathrm{A}-i\mathrm{B})\lambda_2,
\qquad
\ldots,
\qquad
(\mathrm{A}-i\mathrm{B})\lambda_{2n+1},
\]
whose real parts are
\[
\mathrm{A}\alpha_1+\mathrm{B}\beta_1,
\qquad
\mathrm{A}\alpha_2+\mathrm{B}\beta_2,
\qquad
\ldots,
\qquad
\mathrm{A}\alpha_{2n+1}+\mathrm{B}\beta_{2n+1},
\]
and are therefore positive.

\begin{headc} {\scshape Cases to examine.} \end{headc}

We have examined the case in which we have neither
\[
\mu_1=\mu_2=\cdots=\mu_{n-1}=0
\]
nor
\[
\mu_n=0
\]
so there remain three cases to consider:
\[
\begin{array}{rl}
1^\circ& \mu_1=\mu_2=\cdots=\mu_{n-1}=0,\quad \mu_n=\infty;\\[0.3em]
2^\circ& \mu_n=0;\ \text{but the following do not all hold at once}\quad \mu_1=\mu_2=\cdots=\mu_{n-1}=0;\\[0.3em]
3^\circ& \mu_n\ \text{is finite, and moreover}\quad \mu_1=\mu_2=\cdots=\mu_{n-1}=0.
\end{array}
\]

\begin{headc} {\scshape First case.} \end{headc}

Let us recall how we found the implicit expression for the integral.

\Folio{CXXI}%
In the $\mathrm{T}$’s, we replaced $z$, the $x$’s, and the $p$’s by $\beta$, the $\theta$’s, and the $\omega$’s, and the $\mathrm{T}$’s became equal to functions $\psi$ of the $\mu$’s, defined by equations of the form
\[
\psi_i^{m}+\mathrm{A}_{m-1}^{(i)}\psi_i^{m-1}+\cdots+\mathrm{A}_1^{(i)}\psi_i+\mathrm{A}_0^{(i)}=0,
\]
where the $\mathrm{A}$’s are holomorphic functions of the $\mu$’s and vanish with these variables.

Then, in the equations
\[
\mathrm{T}_i=\mathrm{K}_it^{\lambda_i},
\]
we replaced the $\mathrm{K}_i$’s by the $\psi_i$’s and $t$ by $\mu_n$, and the $\mathrm{T}$’s were then defined by the equations
\begin{equation*}\tag{38}
\mathrm{T}_i^{m}+\mathrm{A}_{m-1}^{(i)}\mu_n^{\lambda_i}\mathrm{T}_i^{m-1}+\cdots+\mathrm{A}_1^{(i)}\mu_n^{(m-1)\lambda_i}\mathrm{T}_i+\mathrm{A}_0^{(i)}\mu_n^{m\lambda_i}=0.
\end{equation*}
It is clear that if we set $\mu_n$ equal to zero, or set the first $n-1$ of the $\mu$’s equal to zero without making $\mu_n$ infinite, we make the $\mathrm{T}$’s vanish, and consequently $z$, the $x$’s, and the $p$’s as well.

We will first suppose that $\mu_n$ tends to infinity while the other $\mu$’s tend to zero.

Equations (38) give us an implicit expression for the integral. In these equations the $\mathrm{A}$’s are series in ascending powers of the $\mu$’s, so that we can set
\[
\mathrm{A}=\Sigma\chi,
\]
where
\[
\chi=\mathrm{K}_1\mu_1^{\beta_1}\mu_2^{\beta_2}\cdots\mu_{n-1}^{\beta_{n-1}},
\]
with $\mathrm{K}_1$ a constant and $\beta_1,\beta_2,\ldots,\beta_{n-1}$ integers.

Equation (38) can then be written
\[
\Sigma\chi\,\mathrm{T}_i^{m-\mathrm{K}}\mu_n^{\mathrm{K}\lambda_i}=0.
\]

Suppose we make the change of variables
\begin{equation*}\tag{39}
\mu_1=\nu^{\alpha_1},\qquad
\mu_2=\nu^{\alpha_2}\xi_2,
\qquad
\mu_3=\nu^{\alpha_3}\xi_3,
\qquad \ldots,\qquad
\mu_{n-1}=\nu^{\alpha_{n-1}}\xi_{n-1},
\qquad
\mu_n=\nu^{-1}\xi_n,
\end{equation*}
where $\alpha_1,\alpha_2,\ldots,\alpha_{n-1}$ are constants whose real parts are positive and which we will determine later. Equation (38) can then be written
\[
\Sigma\Xi\xi_n^{\mathrm{K}\lambda_i}\nu^{\mathrm{K}\delta}\mathrm{T}_i^{m-\mathrm{K}}=0,
\]
where
\[
\Xi=\mathrm{K}_1\xi_2^{\beta_2}\xi_3^{\beta_3}\cdots\xi_{n-1}^{\beta_{n-1}}
\]
and
\[
\delta=\frac{\beta_1}{\mathrm{K}}\alpha_1+\frac{\beta_2}{\mathrm{K}}\alpha_2+\cdots+\frac{\beta_{n-1}}{\mathrm{K}}\alpha_{n-1}-\lambda_i.
\]
\Folio{CXXII}%
Notice that, in this expression,
\[
\frac{\beta_1}{\mathrm{K}},\quad \frac{\beta_2}{\mathrm{K}},\quad \ldots,\quad \frac{\beta_{n-1}}{\mathrm{K}}
\]
are positive real numbers, whereas $\alpha_1,\alpha_2,\ldots,\alpha_{n-1},\lambda_i$ are imaginary.

We can always choose the quantities $\alpha_1,\alpha_2,\ldots,\alpha_{n-1}$ so that one or more of the $\delta$’s vanish while the others have positive real parts.

Indeed, let us set
\[
\begin{aligned}
\alpha_1&=h_1\alpha+ik_1,& \alpha_2&=h_2\alpha+ik_2,& \ldots,& \alpha_{n-1}=h_{n-1}\alpha+ik_{n-1},\\
\lambda_1&=\eta_1+i\zeta_1,& \lambda_2&=\eta_2+i\zeta_2,& \ldots,& \lambda_{2n+1}=\eta_{2n+1}+i\zeta_{2n+1}.
\end{aligned}
\]
In these expressions, $h_1,h_2,\ldots,h_{n-1}$ are positive quantities, otherwise arbitrary and freely chosen; $\alpha$ and the $k$’s are the unknowns to be determined; the $\eta$’s and the $\zeta$’s are the real and imaginary parts of the $\lambda$’s.

In each of equations (38) and in each coefficient $\mathrm{A}$ that occurs in it, take each term $\chi$ and consider the corresponding $\delta$,
\[
\delta=\frac{\beta_1}{\mathrm{K}}\alpha_1+\frac{\beta_2}{\mathrm{K}}\alpha_2+\cdots+\frac{\beta_{n-1}}{\mathrm{K}}\alpha_{n-1}-\lambda_i,
\]
whose real part is
\[
\alpha\left(\frac{\beta_1}{\mathrm{K}}h_1+\frac{\beta_2}{\mathrm{K}}h_2+\cdots+\frac{\beta_{n-1}}{\mathrm{K}}h_{n-1}\right)-\eta_i.
\]
Consider the various quantities
\begin{equation*}\tag{40}
\frac{\mathrm{K}\eta_i}{\beta_1h_1+\beta_2h_2+\cdots+\beta_{n-1}h_{n-1}};
\end{equation*}
we have
\[
\mathrm{K}\leqq m;
\]
so these quantities cannot exceed
\[
\frac{m_1\eta}{h},
\]
where $h$ is the smallest of the numbers $h_1,h_2,\ldots,h_{n-1}$; $\eta$ is the largest of the numbers $\eta_1,\eta_2,\ldots,\eta_{2n+1}$; and $m_1$ is the largest of the numbers $m$ corresponding to the several equations (38).

Thus one or more of the quantities (40) will be larger than all the others.

\Folio{CXXIII}%
\begin{headc} {\scshape First case.} \end{headc}

In general, there is only one. Let
\[
\beta_{1,0},\qquad \beta_{2,0},\qquad \ldots,\qquad \beta_{n-1,0},\qquad \mathrm{K}_0,\qquad \eta_0
\]
be the corresponding values of
\[
\beta_1,\qquad \beta_2,\qquad \ldots,\qquad \beta_{n-1},\qquad \mathrm{K},\qquad \eta_i;
\]
we set
\[
\alpha=\frac{\mathrm{K}_0\eta_0}{\beta_{1,0}h_1+\beta_{2,0}h_2+\cdots+\beta_{n-1,0}h_{n-1}}.
\]
The real part of the corresponding $\delta$ will be
\[
\frac1{\mathrm{K}_0}(\beta_{1,0}h_1+\beta_{2,0}h_2+\cdots+\beta_{n-1,0}h_{n-1})\alpha-\eta_0=0;
\]
the real part of the other $\delta$’s will be
\begin{equation*}\tag{41}
\frac1{\mathrm{K}}(\beta_1h_1+\beta_2h_2+\cdots+\beta_{n-1}h_{n-1})\alpha-\eta_i,
\end{equation*}
and it will be positive, since
\[
\alpha=\frac{\mathrm{K}_0\eta_0}{\beta_{1,0}h_1+\beta_{2,0}h_2+\cdots+\beta_{n-1,0}h_{n-1}}
>
\frac{\mathrm{K}\eta_i}{\beta_1h_1+\beta_2h_2+\cdots+\beta_{n-1}h_{n-1}}.
\]
As for the quantities $k_1,k_2,\ldots,k_{n-1}$, we impose the condition
\[
\frac1{\mathrm{K}_0}(\beta_{1,0}k_1+\beta_{2,0}k_2+\cdots+\beta_{n-1,0}k_{n-1})-\zeta_0=0,
\]
where $\zeta_0$ is the imaginary part of the $\lambda$ whose real part is $\eta_0$.

Then all the $\delta$’s have positive real parts except the one corresponding to
\[
\beta_{1,0},\beta_{2,0},\ldots,\beta_{n-1,0},\eta_0+i\zeta_0,
\]
which is zero.

So if we make substitution (39) in equations (38), these equations take the form
\begin{equation*}\tag{38\,\textit{bis}}
0=\mathrm{T}_i^m+\xi_n^{\lambda_i}\mathrm{T}_i^{m-1}\mathrm{A}_{m-1}^{\prime(i)}+\cdots+\mathrm{T}_i\mathrm{A}_1^{\prime(i)}\xi_n^{(m-1)\lambda_i}+\mathrm{A}_0^{\prime(i)}\xi_n^{m\lambda_i},
\end{equation*}
where the $\mathrm{A}'$’s are holomorphic in $\xi_2,\xi_3,\ldots,\xi_{n-1}$ and in various powers of $\nu$ whose exponents have positive real parts.

Moreover, in at least one of equations (38\,\textit{bis}), at least one of the $\mathrm{A}'$’s does not vanish with $\nu$, whatever the $\xi$’s may be.

\Folio{CXXIV}%
\begin{headc} {\scshape Second case.} \end{headc}

Several of the quantities (40) are equal to one another and larger than all the others.

If there are no more than $n-1$ of these quantities, there will be no difficulty; but however many there are, we can get around the difficulty, as we will see.

Again, set $\alpha$ equal to this positive number, which equals several of the quantities (40) and is larger than all the others. Expression (41) will again be zero for the $\delta$’s corresponding to a quantity (40) equal to $\alpha$, and positive for all the others. Again we set
\begin{equation*}\tag{42}
\frac1{\mathrm{K}}(\beta_1k_1+\beta_2k_2+\cdots+\beta_{n-1}k_{n-1})-\zeta_i=0,
\end{equation*}
where we give the $\beta$’s and $\zeta_i$ the values corresponding to the $\delta$’s whose real parts we have just made zero.

If the number of equations (42) is
\[
<n-1\qquad \text{or}\qquad =n-1,
\]
we can choose the $k$’s to satisfy these equations, and, as in the preceding case, equations (38) will be reduced to form (38\,\textit{bis}).

If the number of equations (42) is
\[
>n-1,
\]
we can no longer choose the $k$’s in this way, but we can choose them so that all but finitely many of the $\delta$’s have positive imaginary parts, and so that all those whose real parts are already zero have positive imaginary parts except for one or more whose imaginary parts must be zero.

Indeed, take, for example,
\[
k_1=k_2=\cdots=k_{n-1}.
\]
The imaginary part of a $\delta$ is written
\begin{equation*}\tag{42\,\textit{bis}}
\frac1{\mathrm{K}} k_1\Sigma\beta-\zeta_i.
\end{equation*}
First consider those $\delta$’s whose real parts are already zero; for at least one of them, $\zeta_i$ is positive, for otherwise we would change $\sqrt{-1}$ to $-\sqrt{-1}$;

\Folio{CXXV}%
so for $k_1=0$, not all the expressions (42\,\textit{bis}) are positive; for $k_1$ positive and very large, they all are. We can therefore choose $k_1$ positive so that it makes one or more of the expressions (42\,\textit{bis}) zero while leaving the others positive.

Now consider those $\delta$’s whose real parts are positive; there will be only finitely many for which
\[
\Sigma\beta<\frac{\text{the largest of the }\zeta_i\times \text{the largest of the }\mathrm{K}}{k_1}
\]
and whose imaginary parts can therefore be zero or negative. All the other $\delta$’s will have positive imaginary parts.

Now set
\[
\nu=\nu_1^{1-ib}.
\]
In this case, equations (38) can be written
\[
\Sigma\Xi\xi_n^{\mathrm{K}\lambda_i}\nu_1^{\mathrm{K}\delta_1}\mathrm{T}_i^{m-\mathrm{K}}=0,
\]
where
\[
\delta_1=(1-ib)\delta;
\]
if $\delta=\varepsilon+i\varepsilon_1$,
\[
\delta_1=(\varepsilon+b\varepsilon_1)+i(\varepsilon_1-b\varepsilon).
\]

1\textsuperscript{o} For finitely many of the quantities $\delta$,
\[
\varepsilon=\varepsilon_1=0;
\]
then
\[
\varepsilon+b\varepsilon_1=0,
\qquad
\varepsilon_1-b\varepsilon=0,
\qquad
\delta_1=0.
\]

2\textsuperscript{o} For finitely many of the quantities $\delta$,
\[
\varepsilon=0,
\qquad
\varepsilon_1>0;
\]
then
\[
\varepsilon+b\varepsilon_1>0,
\]
if $b>0$.

3\textsuperscript{o} For finitely many of the quantities $\delta$,
\[
\varepsilon>0,
\qquad
\varepsilon_1\underset{<}{=} 0;
\]
we can then always choose $b$ positive and small enough that
\[
\varepsilon+b\varepsilon_1>0.
\]

4\textsuperscript{o} For a finite or infinite number of the quantities $\delta$,
\[
\varepsilon>0,
\qquad
\varepsilon_1>0;
\]
if $b>0$,
\[
\varepsilon+b\varepsilon_1>0.
\]

\Folio{CXXVI}%
In short, all the $\delta_1$’s have positive real parts except one or more that are zero. So here too equations (38) take the form (38\,\textit{bis}); that is, the $\mathrm{T}$’s are algebroid functions of $\xi_2,\xi_3,\ldots,\xi_{n-1}$ and of various powers of $\xi_n$ and $\nu_1$ whose exponents have positive real parts, and the $\mathrm{T}$’s do not all vanish when $\nu_1$ vanishes, whatever the $\xi$’s may be.

\begin{headc} {\scshape General case.} \end{headc}

In the two cases we have just examined, equations (38) have been reduced to equations (38\,\textit{bis}). Solving equations (38\,\textit{bis}) for the $x$’s, $z$, and the $p$’s, we find
\begin{equation*}\tag{43}
\left\{
\begin{aligned}
z&=\beta',& x_1&=\theta'_1,& x_2&=\theta'_2,& \ldots,& x_n&=\theta'_n,\\
p_1&=\omega'_1,& p_2&=\omega'_2,&& \ldots,& p_n&=\omega'_n.
\end{aligned}
\right.
\end{equation*}
These equations give the implicit expression for the integral provided that we do not have
\[
\mu_1=\mu_2=\cdots=\mu_{n-1}=0\qquad \text{or}\qquad \mu_n=0,
\]
that is, provided that
\[
\nu\gtrless0,
\qquad
\xi_2\gtrless0,
\qquad
\xi_3\gtrless0,
\qquad \ldots,
\qquad
\xi_n\gtrless0.
\]
Equations (38\,\textit{bis}) show that when the $\xi$’s tend in a certain way to certain nonzero values,
\[
\xi_{2,0},\qquad \xi_{3,0},\qquad \ldots,
\qquad \xi_{n,0},
\]
while $\nu$ tends in a certain way to zero, the $\mathrm{T}$’s tend to certain finite, nonzero values,
\[
\mathrm{T}_{1,0},\qquad \mathrm{T}_{2,0},\qquad \ldots,\qquad \mathrm{T}_{2n+1,0},
\]
and that, consequently, $z$, the $x$’s, and the $p$’s tend to certain finite, nonzero values,
\[
z_0,\qquad x_{1,0},\qquad x_{2,0},\qquad \ldots,
\qquad x_{n,0},\qquad p_{1,0},\qquad p_{2,0},\qquad \ldots,
\qquad p_{n,0}.
\]
These values obviously satisfy the equation
\[
\mathrm{F}(z_0,x_{1,0},x_{2,0},\ldots,x_{n,0},p_{1,0},p_{2,0},\ldots,p_{n,0})=0,
\]
for $\mathrm{F}$ is a continuous function of $z$, the $x$’s, and the $p$’s, and we have seen that the equation $\mathrm{F}=0$ can be satisfied by giving these variables values as close as we please to
\[
z_0,\qquad x_{1,0},\qquad x_{2,0},\qquad \ldots,
\qquad x_{n,0},\qquad p_{1,0},\qquad p_{2,0},\qquad \ldots,
\qquad p_{n,0}.
\]

\Folio{CXXVII}%
It remains to show that for
\[
x_1=x_{1,0},\qquad x_2=x_{2,0},\qquad \ldots,\qquad x_n=x_{n,0},
\]
we have
\[
\frac{dz}{dx_1}=p_1,
\qquad
\frac{dz}{dx_2}=p_2,
\qquad \ldots,
\qquad
\frac{dz}{dx_n}=p_n,
\]
or that we can take $\nu$ and the $\xi$’s close enough to their limits that
\[
z-z_0=(x_1-x_{1,0})(p_{1,0}+\varepsilon_1)+(x_2-x_{2,0})(p_{2,0}+\varepsilon_2)+\cdots+(x_n-x_{n,0})(p_{n,0}+\varepsilon_n),
\]
where the moduli of $\varepsilon_1,\varepsilon_2,\ldots,\varepsilon_n$ are as small as we please.

Now we have
\[
p_1=\frac{dz}{dx_1},
\qquad
p_2=\frac{dz}{dx_2},
\qquad \ldots,
\qquad
p_n=\frac{dz}{dx_n}
\]
whenever
\[
\nu\gtrless0.
\]
For a moment, regard $\nu,\xi_2,\xi_3,\ldots,\xi_n$ as arbitrary holomorphic functions of a variable $t$ that tend to
\[
0,\qquad \xi_{2,0},\qquad \xi_{3,0},\qquad \ldots,
\qquad \xi_{n,0}
\]
as $t$ tends to zero.

\Stmt
\emph{Remark.} --- Notice that we can always suppose that at $t=0$,
\[
\frac{dz}{dt},\qquad \frac{dx_1}{dt},\qquad \frac{dx_2}{dt},\qquad \ldots,
\qquad \frac{dx_n}{dt}
\]
do not tend to infinity.

Indeed, one of the $\mathrm{T}$’s is given by the equation
\begin{equation*}\tag{39}
\mathrm{T}^m+\mathrm{A}_{m-1}\mathrm{T}^{m-1}+\cdots+\mathrm{A}_1\mathrm{T}+\mathrm{A}_0=0,
\end{equation*}
where the $\mathrm{A}$’s are holomorphic functions of various powers of $t$ whose exponents have positive real parts.

If $\mathrm{T}_0$ is the value of $\mathrm{T}$ at $t=0$, we have
\[
(\mathrm{T}-\mathrm{T}_0)^m+\mathrm{B}_{m-1}(\mathrm{T}-\mathrm{T}_0)^{m-1}+\cdots+\mathrm{B}_1(\mathrm{T}-\mathrm{T}_0)+\mathrm{B}_0=0,
\]
where the $\mathrm{B}$’s have the same form as the $\mathrm{A}$’s.

Let $t^{\mathrm{K}(\alpha_{\mathrm{K}}+i\beta_{\mathrm{K}})}$ be the power of $t$ occurring in the expansion of $\mathrm{B}_{m-\mathrm{K}}$ whose exponent has the smallest real part. If all the $\alpha_{\mathrm{K}}$’s are greater than $1$, $\dfrac{\mathrm{T}-\mathrm{T}_0}{t}$ tends to zero as $t$ tends to zero. Now we can always suppose that all the $\alpha_{\mathrm{K}}$’s are greater than $1$, for otherwise we would set
\[
t=\tau^\lambda,
\]
with $\lambda$
\Folio{CXXVIII}%
a number greater than all the $\frac1{\alpha_{\mathrm{K}}}$’s, and we would have
\[
t^{\mathrm{K}(\alpha_{\mathrm{K}}+i\beta_{\mathrm{K}})}=\tau^{\mathrm{K}(\lambda\alpha_{\mathrm{K}}+i\lambda\beta_{\mathrm{K}})},
\]
where $\lambda\alpha_{\mathrm{K}}>1$.

So we can always suppose that for $t=0$ we have
\[
\frac{d\mathrm{T}}{dt}=0,
\]
and consequently
\[
\frac{dz}{dt}=\frac{dx_1}{dt}=\frac{dx_2}{dt}=\cdots=\frac{dx_n}{dt}=0.
\]
\hfill\mbox{Q. E. D.}

With that settled, let $t_1$ be any value of $t$, and let $z_1,x_{1,1},x_{2,1},\ldots,x_{n,1}$ be the corresponding values of $z$ and the $x$’s. We have
\[
z_1=z_0+\int_0^{t_1}dt\left(\frac{dx_1}{dt}p_1+\frac{dx_2}{dt}p_2+\cdots+\frac{dx_n}{dt}p_n\right).
\]
This integral exists, since the quantities under the sign $\int$ remain finite.

Now we can take $t_1$ small enough that $p_1,p_2,\ldots,p_n$ are as close as we please to $p_{1,0},p_{2,0},\ldots,p_{n,0}$. Thus
\[
z_1-z_0=\left(\int_0^{t_1}dt\,\frac{dx_1}{dt}\right)(p_{1,0}+\varepsilon_1)+\cdots+\left(\int_0^{t_1}dt\,\frac{dx_n}{dt}\right)(p_{n,0}+\varepsilon_n),
\]
with the moduli of the $\varepsilon$’s as small as we please, that is,
\[
z_1-z_0=(p_{1,0}+\varepsilon_1)(x_{1,1}-x_{1,0})+\cdots+(p_{n,0}+\varepsilon_n)(x_{n,1}-x_{n,0}).
\]
\hfill\mbox{Q. E. D.}

\begin{headc} {\scshape Second case.} \end{headc}

$\mu_1,\mu_2,\ldots,\mu_{n-1}$ are not all zero at once, $(\mu_n=0)$.

In this case, equations (38) show that the $\mathrm{T}$’s vanish, and so do $z$, the $x$’s, and the $p$’s. I say that we also have
\[
\frac{dz}{dx_1}=\frac{dz}{dx_2}=\cdots=\frac{dz}{dx_n}=0.
\]
To show this, we must show that whatever the first $n-1$ of the $\mu$’s may be, we can take $\mu_n$ small enough that
\[
z=\zeta_1x_1+\zeta_2x_2+\cdots+\zeta_nx_n,
\]
where $\operatorname{mod}.\,\zeta_1<\varepsilon_1$, $\operatorname{mod}.\,\zeta_2<\varepsilon_2$, $\ldots$, $\operatorname{mod}.\,\zeta_n<\varepsilon_n$, with $\varepsilon_1,\varepsilon_2,\ldots,\varepsilon_n$ as
\Folio{CXXIX}%
small as we please. Now we have
\[
z=\int_0^{\mu_n}d\mu_n\left(\frac{dz}{dx_1}\frac{dx_1}{d\mu_n}+\frac{dz}{dx_2}\frac{dx_2}{d\mu_n}+\cdots+\frac{dz}{dx_n}\frac{dx_n}{d\mu_n}\right)\mbox{\footnotemark}.
\]
\footnotetext{\emph{See} the remark at the foot of the page.} But whenever $\mu_n\gtrless0$ we have
\[
\frac{dz}{dx_1}=p_1,
\qquad
\frac{dz}{dx_2}=p_2,
\qquad \ldots,
\qquad
\frac{dz}{dx_n}=p_n;
\]
hence
\[
z=\int_0^{\mu_{n,0}}d\mu_n\sum p_i\frac{dx_i}{d\mu_n}.
\]
Now we can have taken $\mu_{n,0}$ small enough that, as $\mu_n$ varies from zero to $\mu_{n,0}$ (with the point representing it tracing a straight line), we have
\[
\operatorname{mod}.\,p_i<\varepsilon_i.
\]
In this case, we have
\[
\int_0^{\mu_{n,0}}d\mu_n\,p_i\frac{dx_i}{d\mu_n}=\zeta_i x_i
\qquad(\operatorname{mod}.\,\zeta_i<\varepsilon_i),
\]
and hence
\[
z=\Sigma\zeta_i x_i.
\]
\hfill\mbox{Q. E. D.}

\begin{headc} {\scshape Third case.} \end{headc}
\[
\mu_1=\mu_2=\cdots=\mu_{n-1}=0,
\qquad
\mu_n\gtrless\infty.
\]
In this case, the $\mathrm{T}$’s are zero, as are the $x$’s, $z$, and the $p$’s; I say that
\[
\frac{dz}{dx_1}=\frac{dz}{dx_2}=\cdots=\frac{dz}{dx_n}=0.
\]
Indeed, we need only make substitution (39) to return to the preceding case.

\Stmt
\emph{Remark.} --- The preceding proof (second case) assumes that $\frac{dx_1}{d\mu_n}$, $\frac{dx_2}{d\mu_n}$, $\ldots$, $\frac{dx_n}{d\mu_n}$ are finite. Now we can always make this assumption, as we saw in the first case.

\ornament

\begin{headc} {\bfseries SECOND THESIS.} \end{headc}

\shortline

\Folio{U1130}%
\begin{headu} {\Large\bfseries PROPOSITIONS SET BY THE FACULTY.} \end{headu}

\shortline

Prove that an ellipsoid with three unequal axes can be the form of relative equilibrium of a homogeneous fluid body that rotates uniformly about an axis and whose molecules attract one another in direct proportion to their masses and in inverse proportion to the square of their distances.

\ornament

\Folio{1}%
\par\Needspace{15\baselineskip}
\Unit{cr80}
\begin{headc} {\Large\bfseries ON CURVES DEFINED}\\[1.2em] {\small BY}\\[1.2em] {\large\bfseries A DIFFERENTIAL EQUATION\footnote{This Note is the extract Henri Poincaré wrote from the memoir he had submitted.}} \end{headc}

\shortline

\begin{headu} \emph{Comptes rendus de l’Académie des Sciences}, vol. 90, pp.~673--675 (March~22, 1880). \end{headu}

\shortline

The purpose of this memoir is to study the geometry of curves defined by a differential equation of the form
\[
\frac{dx}{\mathrm{X}}=\frac{dy}{\mathrm{Y}},
\]
where X and Y are polynomials in $x$ and $y$.

To avoid the difficulties that would arise in studying branches at infinity, I call the point $(x,y)$ not the point in a plane whose ordinate and abscissa are $y$ and $x$, but the gnomonic projection of that point onto the sphere. In this way, to one set of values of $x$ and $y$ there correspond two diametrically opposite points of the sphere.

Before studying these curves (which I call \emph{characteristics}) over the whole sphere, I naturally had to recall what their study in a limited region of the sphere had already shown. We see, then: 1\textsuperscript{o} through every point of the sphere, except certain singular points, there passes one characteristic and only one; 2\textsuperscript{o} through certain singular points there pass two characteristics; 3\textsuperscript{o} through other singular points there pass infinitely many characteristics; 4\textsuperscript{o} finally, there is a third kind of singular point around which the neighboring characteristics wind like spirals without any of them passing through it. I call these
\Folio{2}%
three kinds of singular points the \emph{saddles}, \emph{nodes}, and \emph{foci} of the given equation.

Considering the distribution of these singular points on the sphere, I prove that the number of nodes and foci exceeds the number of saddles by two.

After proving various other theorems whose statements there is no room for in this summary, I turn to the study of the curves over the whole sphere and reach the following result: the sphere is traversed by a series of closed curves such that: 1\textsuperscript{o} through each ordinary point there passes one of these closed curves and only one; 2\textsuperscript{o} every saddle is a double point of a closed curve; 3\textsuperscript{o} none of these closed curves passes through a node or a focus. Some of these closed curves are not characteristics and touch no characteristic at any point: I call them \emph{cycles without contact}. The others are characteristics: I call them \emph{limit cycles}, because they are asymptotes to the neighboring characteristics.

No cycle without contact meets a characteristic at more than one point. Knowing the system of cycles without contact and limit cycles would give a complete idea of the geometric form of the characteristics. I first give examples in which the equation of this system can be expressed in finite terms. But since this is not generally the case, I have to resort to another procedure. Just as, when we cannot express the roots of an equation as commensurable numbers, we separate them and then confine them within narrower and narrower bounds, I seek to divide the sphere into \emph{acyclic} regions, through which no limit cycle passes, and \emph{monocyclic} regions, as small as possible, that contain a whole limit cycle and contain only one. I give a general method for doing this, and three applications of the method.

The results given in this summary concern the most general case; but in the memoir I had to examine various exceptional cases, though I could not consider all those that arise.

\ornament

\Folio{3}%
\par\Needspace{16\baselineskip}
\clearpage
\Unit{memoire}
\begin{headc} {\large\bfseries MEMOIR}\\[0.8em] {\small ON}\\[0.8em] {\Large\bfseries CURVES DEFINED}\\[0.8em] {\small BY}\\[0.8em] {\large\bfseries A DIFFERENTIAL EQUATION} \end{headc}

\shortline

\begin{headu} \emph{Journal de Mathématiques}, 3rd series, vol. 7, pp.~375--422 (1881) and vol. 8, pp.~251--296 (1882). \end{headu}

\shortline

A complete theory of the functions defined by differential equations would be of great use in a great many questions of pure mathematics or mechanics. Unfortunately, it is obvious that, in the vast majority of cases that arise, we cannot integrate these equations using functions already known, for example, functions defined by quadratures. So if we were to restrict ourselves to cases we can study using definite or indefinite integrals, the scope of our investigations would be greatly narrowed, and the vast majority of the questions that arise in applications would remain insoluble.

We must therefore study the functions defined by differential equations in their own right, without trying to reduce them to simpler functions, just as we have done with algebraic functions, which we once tried to reduce to radicals and now study directly, and just as we have done with integrals of algebraic differentials, which we long tried to express in finite terms.

Finding out what properties differential equations have is therefore a question of the greatest interest. A first step has already been taken in this direction by studying the given function \emph{in the neighborhood of one point of the plane}. The task today is to go further and study this function \emph{throughout
\Folio{4}%
the plane}. In this investigation, our starting point will obviously be what we already know about the function under study \emph{in a certain region of the plane}.

The complete study of a function consists of two parts:

1\textsuperscript{o} The qualitative part (so to speak), or the geometric study of the curve defined by the function;

2\textsuperscript{o} The quantitative part, or the numerical calculation of the values of the function.

Thus, for example, to study an algebraic equation, we begin by finding the number of real roots with the help of Sturm’s theorem: that is the qualitative part. Then we calculate the numerical values of these roots, which is the quantitative study of the equation. Likewise, to study an algebraic curve, we begin by \emph{constructing} it, as they say in Special Mathematics courses; that is, we find which branches are closed curves, which are infinite, and so on. After this qualitative study of the curve, we can determine a certain number of its points exactly.

Naturally, it is through the qualitative part that we must approach the theory of any function, and that is why the first problem that arises is the following:

\begin{headc} \emph{Construct the curves defined by differential equations.} \end{headc}

Once this qualitative study has been carried through, it will be of the greatest use in calculating the function numerically. It will lead to that calculation all the more readily because we already know convergent series that represent the desired function in a certain region of the plane, and the chief difficulty is to find a reliable guide for passing from a region where the function is represented by one series to another region of the plane where it can be expressed by a different series.

Besides, this qualitative study will be of the first importance in its own right. Several very important questions of analysis and mechanics can, in fact, be reduced to it. Take the three-body problem, for example. Can we not ask whether one of the bodies will always remain in a certain region of the sky or might go indefinitely far away; whether the distance between two of the bodies will increase or decrease indefinitely, or whether it will stay within certain bounds? Can we not ask a thousand questions of this
\Folio{5}%
kind, all of which will be answered once we know how to construct the trajectories of the three bodies qualitatively? And if we consider a larger number of bodies, what is the question of the invariability of the planetary elements if not a genuine question of qualitative geometry, since to show that the major axis has no secular variations is to show that it oscillates continually within certain bounds?

Such is the vast field of discoveries that lies open to mathematicians. I did not presume to traverse it all, but I wanted at least to cross its borders, and I confined myself to a very particular case, the one that quite naturally presents itself first: the study of differential equations of the first order and first degree.

In what follows, I consider the curves defined by an equation of the form
\[
\frac{dx}{\mathrm{X}}=\frac{dy}{\mathrm{Y}},
\]
where X and Y are two polynomials in $x$ and $y$. I call these curves \emph{characteristics}.

If we consider the two portions of a characteristic on either side of one of its points, we will have divided the characteristic, unless it is a closed curve, into two distinct \emph{half-characteristics}. These two half-characteristics will play a role of some importance in what follows. For example, suppose the characteristic is the logarithmic spiral
\[
\rho=e^{\omega};
\]
We can divide it into two half-characteristics, the first containing all the points for which
\[
\rho<1;
\]
and the second all the points for which
\[
\rho>1.
\]

To avoid the difficulties that might arise in studying branches at infinity, we will suppose the curves projected gnomonically onto a sphere. Take a plane P and any point $(x,y)$ in that plane. Consider any sphere divided into two hemispheres by a plane parallel to P, which we will call the \emph{plane of the equator}. If we join
\Folio{6}%
the center of the sphere to the point $(x,y)$, the line so determined will meet the sphere in two diametrically opposite points; we will call the one in the first hemisphere $(x,y,1)$ and the one in the second hemisphere $(x,y,2)$.

Every straight line in the plane P will project along a great circle on the sphere. So when we speak of the tangent to a characteristic at a point, we mean the arc of a great circle that touches the characteristic at that point.

Every great circle meets the equator at two points $\omega_1$ and $\omega_2$; the direction angle of the great circle through the diametrically opposite points $\omega_1$ and $\omega_2$ will be the arc between $\omega_1$ and a fixed point on the equator. The slope will be the tangent of the direction angle.

Finally, the inflection points of a characteristic will be the points where it osculates a great circle.

It is obvious that, under these conditions, except for a few singular points, through every point of the sphere there passes one characteristic and only one, and the slope of the tangent is given by the equation
\[
\frac{dx}{\mathrm{X}}=\frac{dy}{\mathrm{Y}}.
\]

Besides, everything is symmetric about the center of the sphere.

\ornament

\Unit{ch1}
\ChapHead{CHAPTER I.}{DEFINITIONS AND GENERALITIES.}

Before going further, we need to give some definitions and some general theorems that will be of great help in the qualitative study of spherical curves.

Let us first consider spherical curves with neither a double point nor a stopping point.

We will call a curve a \emph{spherical cycle} if, after traversing a finite arc of it, we return to the starting point: a small circle or a great circle, for example.

\Folio{7}%
We will call a curve that meets a spherical cycle in just one point a \emph{spherical spiral}: for example, the loxodrome, which meets each parallel in just one point.

A spherical cycle divides the surface of the sphere into two regions, which we will call the \emph{interior} and the \emph{exterior} of the cycle; we cannot pass from one to the other without crossing the cycle.

If we join two points of a characteristic by any arc that has no points in common with the characteristic except its two endpoints, the arc and the arc of the characteristic between the two points together form a spherical cycle. For example, if we join the endpoints of an arc of a small circle by an arc of a great circle, the two arcs will form a closed cycle.

But two cases can arise.

\Stmt
\emph{First case.} --- The two branches formed by prolonging the characteristic beyond the two points joined by an arbitrary arc are both inside or both outside the cycle formed by the two arcs.

In this case, we will say that the arc \emph{subtends} the arc of the characteristic.

This happens, for example, when the two endpoints of an arc of a small circle are joined by an arc of a great circle.

\Stmt
\emph{Second case.} --- Of the two branches formed by prolonging the characteristic beyond the two points joined by an arbitrary arc, one lies inside and the other outside the cycle formed by the two arcs.

In this case, we will say that the arc \emph{supertends} the arc of the characteristic.

Suppose, for example, that the characteristic is a loxodrome. It meets any meridian in infinitely many points. Take two consecutive points of intersection and imagine joining them, on the one hand by an arc of the loxodrome and on the other by an arc of the meridian. The meridian arc will supertend the loxodrome arc.

From the very definition of cycles we can immediately draw the following conclusions:

\Folio{8}%
1\textsuperscript{o} Two
cycles intersect in an even or infinite number of points;

2\textsuperscript{o} Every algebraic curve consists of one or more cycles;

3\textsuperscript{o} Every algebraic curve intersects any cycle in an even or infinite number of points.

\Stmt
\textsc{Theorem I.} --- \emph{If we divide a characteristic that has neither a double point nor a stopping point into two half-characteristics, and if one of these half-characteristics meets each algebraic cycle in only finitely many points, then the given characteristic is a cycle.}

\Stmt
Indeed, let us construct a plane curve C defined as follows: the abscissa of any point $\beta_i$ of the curve C will be the arc length along the characteristic reckoned from a fixed point $\alpha_0$ to a point $\alpha_i$ corresponding to $\beta_i$, and the ordinate of $\beta_i$ will be the direction angle of the tangent to the characteristic at $\alpha_i$.

1\textsuperscript{o} To a point $\beta_i$ of the curve C there always corresponds one point $\alpha_i$ of the characteristic and only one;

2\textsuperscript{o} Since the characteristic has no stopping point, the curve C will have none either;

3\textsuperscript{o} To a point $\alpha_i$ of the characteristic there corresponds either one point $\beta_i$ of the curve C, if the characteristic is not a cycle, or infinitely many points $\beta_i$ if the characteristic is a cycle;

4\textsuperscript{o} The curve C meets lines parallel to the $y$-axis in just one point;

5\textsuperscript{o} To one half-characteristic there corresponds the part of the curve C to the right of the $y$-axis; to the other, the part to the left of that axis. To fix ideas, we will suppose that the half-characteristic which, by hypothesis, meets each algebraic cycle in only finitely many points is the one corresponding to the half of C to the right of the $y$-axis.

\Stmt
\emph{First hypothesis.} --- On the half of C there are infinitely many points $\beta_i$ corresponding to points $\alpha_i$ on the equator.

Since, by hypothesis, the half-characteristic in question meets the equator (which is an algebraic cycle) in only finitely many points, there are only finitely many points $\alpha_i$ on the equator. So infinitely many points $\beta_i$ must correspond to one point $\alpha_i$; that is, the characteristic is a cycle.

\Stmt
\Folio{9}%
\emph{Second hypothesis.} --- On the half of C there are infinitely many points $\beta_i$ at which the tangent to the curve C is parallel to the $x$-axis.

In other words, there are infinitely many points $\beta_i$ corresponding to points $\alpha_i$ that are inflection points of the characteristic. Now the locus of the inflection points of the characteristics is an algebraic curve; so, by the hypothesis in the statement of the theorem, the given characteristic has only finitely many inflection points. Once again, infinitely many points $\beta_i$ must correspond to one point $\alpha_i$; that is, the characteristic is a cycle.

If neither hypothesis 1 nor hypothesis 2 holds, then once the abscissa of $\beta_i$ exceeds a certain value $x_0$, its corresponding point $\alpha_i$ will always be in the same hemisphere, the first hemisphere, for example, and the ordinate of $\beta_i$ will either always decrease or always increase, always increase, for example. We thus have a third case, which in turn gives us two hypotheses.

\Stmt
\emph{Third hypothesis.} --- As $x$ varies from $x_0$ to infinity, the ordinate of $\beta_i$, that is, the direction angle of the tangent to the characteristic, keeps increasing but remains less than a given quantity.

\Fig{1}

Let
\begin{align*}
&\beta_1 \text{ be the point of the curve C whose abscissa is } x_0;\\
&\alpha_1 \text{ be the corresponding point of the characteristic;}\\
&\alpha_1\omega_1 \text{ be the tangent to the characteristic at } \alpha_1;\\
&\omega_1 \text{ be the point where } \alpha_1\omega_1 \text{ meets the equator;}\\
&\alpha_i \text{ be any point of the characteristic corresponding to a point } \beta_i \text{ to the right of } \beta_1;\\
&\alpha_i\omega_i \text{ be the tangent at that point;}\\
&\omega_i \text{ be the point where this tangent meets the equator.}
\end{align*}

\Folio{10}%
As $\alpha_i$ moves along the characteristic, $\omega_i$ will move to the right but will always remain on the equatorial arc $\omega_1\omega_2$\Slp{h10a}; the half-characteristic $\alpha_1\alpha_i$, which cannot cross the equator, is convex by hypothesis and lies entirely within the spherical triangle $\alpha_1\omega_1\omega_2$. That is, its arc length always remains less than $\alpha_1\omega_1+\omega_1\omega_2$, so it is finite, which is absurd. The third hypothesis is therefore inadmissible.

\Stmt
\emph{Fourth hypothesis.} --- As $x$ varies from $x_0$ to infinity, the ordinate of the point $\beta_i$, that is, the direction angle of the tangent to the characteristic, keeps increasing to infinity.

In other words, the direction angle of the tangent to the characteristic can take all the values
\[
y_0+n\pi,
\]
where $y_0$ is a given constant and $n$ is any positive integer. That is, the tangent of the direction angle, or the slope of the tangent to the characteristic, is equal to
\[
\operatorname{tang} y_0
\]
at infinitely many distinct points $\beta_i$.

Now the locus of points where the slope of the tangent to the characteristic equals $\operatorname{tang} y_0$ is an algebraic curve that, by hypothesis, can meet the half-characteristic in only finitely many points $\alpha_i$. So here too infinitely many points $\beta_i$ must correspond to one point $\alpha_i$; that is, the given characteristic is a cycle.

In short, of the four hypotheses we can make, the first, second, and fourth lead to the conclusion that the characteristic is a cycle; the third is inadmissible.

This proves the theorem.

\Stmt
\emph{Definition.} --- We will call a curve that is closed like a cycle but has double points a \emph{polycycle}.

Example: the intersection of the sphere with a cylinder tangent to it at one point.

\Folio{11}%
\emph{Topographic
system.} --- If we draw on the sphere a system of cycles and polycycles such that through each point of the sphere there passes one cycle or polycycle, and only one, except for a few singular points through which no cycle passes, we will call this system of cycles a \emph{topographic system}, because it is analogous to the system of contour lines of a terrain.

The double points of the polycycles are then analogous to the \emph{saddles} of that terrain, and the singular points through which no cycle passes are analogous to its \emph{bottoms} and \emph{summits}; thus we will call these various points the \emph{saddles}, \emph{bottoms}, and \emph{summits} of the system.

For example, the system of curves
\[
f(x,y)=\operatorname{const.},
\]
where $f$ is a polynomial in $x$ and $y$, is a topographic system if these curves do not meet the equator. The saddles are the points where we have at once
\[
\frac{df}{dx}=\frac{df}{dy}=0,
\qquad
\left(\frac{d^2f}{dx\,dy}\right)^2-\frac{d^2f}{dx^2}\frac{d^2f}{dy^2}>0;
\]
the summits are the points where we have
\[
\frac{df}{dx}=\frac{df}{dy}=0,
\qquad
\left(\frac{d^2f}{dx\,dy}\right)^2-\frac{d^2f}{dx^2}\frac{d^2f}{dy^2}<0,
\qquad
\frac{d^2f}{dx^2}<0;
\]
the bottoms are the points where we have
\[
\frac{df}{dx}=\frac{df}{dy}=0,
\qquad
\left(\frac{d^2f}{dx\,dy}\right)^2-\frac{d^2f}{dx^2}\frac{d^2f}{dy^2}<0,
\qquad
\frac{d^2f}{dx^2}>0.
\]

Likewise, if between $z$, $x$, and $y$ we have an algebraic relation
\[
f(z,x,y)=0,
\]
such that we never have
\[
\frac{df}{dz}=0,
\]
and such that $z$ cannot remain finite and real when $x$ and $y$ are infinite and real, then the system of curves
\[
z=\operatorname{const.}
\]
is a topographic system.

For example, let
\[
f(z,x,y)=(z-x)^2-2(x^2+y^2+1)=0;
\]
\Folio{12}%
$\dfrac{df}{dz}$ can be zero only if
\[
x^2+y^2+1=0,
\]
which is impossible.

Moreover, if we regard $z$ as constant, the terms of highest degree are
\[
-(x^2+2y^2),
\]
that is, the curves $z=\operatorname{const.}$ do not meet the equator, which means that these curves form a topographic system.

The locus of points where the cycles of a topographic system are tangent to a characteristic will be called the \emph{curve of contacts}.

If the topographic system is algebraic, the curve of contacts will itself be an algebraic curve.

If we consider a topographic system and one of its polycycles corresponding to one of the saddles of the system, some of the bottoms and summits lie outside the polycycle and others inside it, so that each saddle \emph{distributes in a certain way} the bottoms and summits of the system.

Two topographic systems are \emph{analogous} when they have the same saddles, the same bottoms, and the same summits, and the bottoms and summits are \emph{distributed in the same way by the saddles}.

\ornament

\Unit{ch2}
\ChapHead{CHAPTER II.}{STUDY OF THE CHARACTERISTICS IN THE NEIGHBORHOOD OF A POINT OF THE SPHERE.}

Before studying the properties of the characteristics over the whole sphere, we must recall the results already established about these curves in a limited region of the sphere. The main theorems on the subject are stated and proved in various memoirs by Cauchy entitled \emph{Mémoires sur le calcul des limites}, published in volumes XIV, XV, and XVI of the \emph{Comptes rendus des séances de l’Académie des Sciences}, and in the famous memoir by Messrs. Briot and Bouquet, published in Cahier XXXVI of the \emph{Journal de l’École Polytechnique}. I have dealt with this question myself, both in a note in Cahier XLV of the
\Folio{13}%
\emph{Journal de l’École Polytechnique} and in a doctoral thesis that I defended before the Faculty of Sciences in Paris\footnote{\emph{See} this volume, p.~\textsc{xlix}.}.

First suppose that the point around which we wish to study the characteristics is
\[
x=\alpha,\qquad y=\beta.
\]
X and Y, which are polynomials in $x$ and $y$, can also be regarded as polynomials in $x-\alpha$ and $y-\beta$.

Thus
\[
\begin{aligned}
\mathrm{X}&=a_0+a_1(x-\alpha)+a_2(y-\beta)+\cdots,\\
\mathrm{Y}&=b_0+b_1(x-\alpha)+b_2(y-\beta)+\cdots.
\end{aligned}
\]

\Stmt
\emph{First case.} --- $a_0$ and $b_0$ are not both zero. Suppose, for example, that
\[
a_0\gtrless0;
\]
the differential equation can be written
\[
\frac{dy}{dx}=\frac{\mathrm{Y}}{\mathrm{X}}=f(x,y),
\]
where $f$ is a series in ascending powers of $x-\alpha$ and $y-\beta$.

So by the theorem proved by Cauchy (\emph{Comptes rendus}, vol. XIV), $y$ can be expressed as a series in ascending powers of $x-\alpha$ that reduces to $\beta$ when $x=\alpha$.

Thus through the point $(\alpha,\beta)$ there passes one characteristic and only one.

\Stmt
\emph{Second case.} --- $a_0=b_0=0$.

But $a_1$, $a_2$, $b_1$, and $b_2$ are not all zero at once.

The point $(\alpha,\beta)$ is then an ordinary singular point. Let us begin by recalling a theorem about these singular points that I proved in my inaugural thesis.

\emph{If equation}
\[
\begin{array}{r@{\quad}c}
(5)&(a_1-\lambda)(b_2-\lambda)-b_1a_2=0
\end{array}
\]
\emph{has two distinct roots, $\lambda_1$ and $\lambda_2$;}

\emph{If the ratio of these roots is positive or nonreal, the
general integral of the equation}
\[
\frac{dx}{\mathrm{X}}=\frac{dy}{\mathrm{Y}}
\]
\Folio{14}%
\emph{has the form}
\[
z_1^{\lambda_1}z_2^{-\lambda_2}=\operatorname{const.},
\]
\emph{where $z_1$ and $z_2$ are series in ascending powers of $x-\alpha$, $y-\beta$ and vanish when}
\[
x=\alpha,\qquad y=\beta.
\]

Suppose that the point $(x,y)$ draws indefinitely closer to the point $(\alpha,\beta)$ in such a way that
\[
\lim\frac{y-\beta}{x-\alpha}=\mu;
\]
the slope of the tangent at that point $(x,y)$ will tend to
\[
\frac{b_1+b_2\mu}{a_1+a_2\mu}.
\]

Thus the limiting line joining the points $(x,y)$ and $(\alpha,\beta)$ and the limiting tangent to the characteristic at $(x,y)$ form a homographic pencil.

The double lines of this pencil are given by the equation
\[
\mu(a_1+a_2\mu)=b_1+b_2\mu.
\]

Let $\mu_1$ and $\mu_2$ be the two roots of this equation; it is easy to calculate $\lambda_1$ and $\lambda_2$ as rational functions of $a_1$, $a_2$, $b_1$, $b_2$, $\mu_1$, and $\mu_2$.

We can now divide the second case into four main subcases.

\emph{First subcase.} --- The double lines of the homographic pencil are real, and any two conjugate lines of the pencil are either both in the acute angle formed by the two double lines or both in the obtuse angle.

In this case, $\lambda_1$ and $\lambda_2$ are real and their ratio is positive; the theorem we recalled at the outset therefore applies, and the general integral is written
\[
z_1^{\lambda_1}z_2^{-\lambda_2}=\operatorname{const.},
\]
where $z_1$, $z_2$ are real functions of $x$ and $y$ vanishing when
\[
x=\alpha,\qquad y=\beta,
\]
while $\lambda_1$ and $\lambda_2$ are two positive real numbers.

\Folio{15}%
It follows that all the characteristics will pass through the singular point $(\alpha,\beta)$, provided they enter a region of the sphere close enough to this point for $z_1$ and $z_2$ to converge.

Such a singular point will be called a \emph{node}.

Suppose, for example, we are to study the characteristics that satisfy the equation
\[
\frac{dx}{x}=\frac{dy}{2y}
\]
in the neighborhood of the point
\[
x=y=0.
\]

The general equation of these characteristics will be written
\[
y=kx^2,
\]
where $k$ is a constant. In the plane, this equation represents a series of parabolas with the same axis and with their vertices at the origin; on the sphere, the same equation will represent the intersections of the sphere with cones whose vertex is the center of the sphere and whose bases are these parabolas.

All these intersections obviously pass through the point
\[
x=y=0.
\]

\emph{Second subcase.} --- The double lines of the homographic pencil are real, but two conjugate lines of the pencil lie on opposite sides of the two double lines.

In this case, $\dfrac{\lambda_1}{\lambda_2}$ is real and negative, and the theorem we spoke of no longer applies.

But Messrs. Briot and Bouquet showed, in a memoir published in the \emph{Journal de l’École Polytechnique}, Cahier XXXVI, that through the point $(\alpha,\beta)$ there pass two characteristics and only two.

Such a singular point will be called a \emph{saddle}.

Suppose, for example, we are to study, in the neighborhood of the origin, the characteristics defined by the equation
\[
\frac{dx}{x}=-\frac{dy}{y}.
\]

The general integral is written
\[
xy=\operatorname{const.},
\]
and the only characteristics passing through the point
\[
x=y=0
\]
\Folio{16}%
are the two great circles
\[
x=0,\qquad y=0.
\]

\emph{Third subcase.} --- The double lines of the homographic pencil are nonreal, and the pencil does not reduce to a system of lines in involution.

In this case, $\lambda_1$ and $\lambda_2$ are nonreal conjugates and their ratio is nonreal. The general theorem applies and the general integral is written
\[
z_1^{\lambda_1}z_2^{-\lambda_2}=\operatorname{const.},
\]
where $z_1$ and $z_2$, and $\lambda_1$ and $\lambda_2$, are nonreal conjugate pairs.

Let
\[
\begin{aligned}
z_1&=\xi+i\eta,& \lambda_1&=\gamma+i\delta,\\
z_2&=\xi-i\eta,& \lambda_2&=-\gamma+i\delta\Slp{h16a}.
\end{aligned}
\]

The general integral can then be written
\[
(\xi^2+\eta^2)^\gamma\left(\frac{\xi+\eta i}{\xi-\eta i}\right)^{i\delta}=\operatorname{const}.
\]

The curves $\xi^2+\eta^2=\operatorname{const.}$ (where $\xi$ and $\eta$ are series in ascending powers of $x-\alpha$ and $y-\beta$, and vanish when $x=\alpha$, $y=\beta$) are obviously cycles that do not meet at any point and that form, in the neighborhood of the point $(\alpha,\beta)$, a topographic system of which $(\alpha,\beta)$ is a summit.

Now if we notice that the equations
\[
\xi^2+\eta^2=\mathrm{A},
\qquad
\left(\frac{\xi+i\eta}{\xi-i\eta}\right)^i=\mathrm{B}
\]
give only one set of real values for $\xi$ and $\eta$, and hence for $x$ and $y$, we will see that the characteristics meet the cycles
\[
\xi^2+\eta^2=\mathrm{A}
\]
at only one point and that, consequently, the characteristics are nothing but spirals; a point traveling along these spirals in a certain direction draws indefinitely closer to the origin.

Such a singular point will be called a \emph{focus}.

Take,
for example, the equation
\[
\frac{dx}{x-y}=\frac{dy}{x+y},
\]
\Folio{17}%
whose general integral is
\[
(x^2+y^2)\left(\frac{x+iy}{x-iy}\right)^i=\operatorname{const.}.
\]

If we pass to polar coordinates, this integral becomes
\[
\rho^2e^{-2\omega}=\operatorname{const.},
\]
which gives us a logarithmic spiral in the plane and, consequently, a spherical spiral on the sphere.

\emph{Fourth subcase.} --- The double lines of the homographic pencil are nonreal, and the pencil reduces to a system of lines in involution.

In this case, $\lambda_1$ and $\lambda_2$ are nonreal conjugates, but their ratio is $-1$. So the theorem we recalled at the beginning does not apply in general.

This fourth case is more special than the preceding ones and will not occur if X and Y are \emph{the most general polynomials of their degree}. Let us confine ourselves, then, to a few remarks.

First, it is impossible for a branch of a characteristic to pass through the point $\alpha$, $\beta$, since its tangent would have to be precisely one of the double lines of the involution, which are nonreal.

But, as we will see later, every characteristic is a cycle or a spiral. Thus either the characteristics will be spirals, and a point traveling along them would wind about $(\alpha,\beta)$ and draw indefinitely closer to it, in which case $(\alpha,\beta)$ would again be a \emph{focus}; or the characteristics form a topographic system of which $(\alpha,\beta)$ is a summit, in which case $(\alpha,\beta)$ is a \emph{center}.

This is what happens when the theorem we stated at the beginning applies despite the negative value of $\dfrac{\lambda_1}{\lambda_2}$.

Indeed, in this case the integral is written
\[
z_1z_2=\mathrm{A},
\]
where
\[
z_1=\xi+i\eta,
\qquad
z_2=\xi-i\eta;
\]
that is,
\[
\xi^2+\eta^2=\mathrm{A};
\]
\Folio{18}%
and in this case the characteristics obviously form a topographic system of cycles.

For example, the equation
\[
\frac{dx}{y}=\frac{dy}{-x}
\]
has as its general integral
\[
x^2+y^2=\mathrm{A}.
\]

\emph{Special cases left aside.} --- In what precedes, we left aside the special cases where
\[
\lambda_1=\lambda_2,
\qquad
\lambda_1=0,
\]
cases that will not arise if X and Y are \emph{the most general polynomials of their degree}.

Now, in order that
\[
\lambda_1=\lambda_2,
\]
it is necessary and sufficient that
\[
(a_1+b_2)^2+4(b_1a_2-a_1b_2)=0.
\]

In this case, Messrs. Briot and Bouquet showed that infinitely many characteristics pass through the point $(\alpha,\beta)$; that is, we are again dealing with a \emph{node}.

The preceding five cases include all the singular points $\alpha$, $\beta$ at which the two curves
\[
\mathrm{X}=0,\qquad \mathrm{Y}=0
\]
intersect in a single point and not in several coincident points. These singular points will be called \emph{singular points of the first kind}, and we saw that there are four sorts of them: nodes, saddles, foci, and centers.

It remains to examine the cases where
\[
\lambda_1=0
\]
and those where
\[
a_1=a_2=0
\]
or
\[
b_1=b_2=0.
\]

These cases arise when the curves $\mathrm{X}=\mathrm{Y}=0$ intersect in several coincident points at $(\alpha,\beta)$.

Indeed, to say that
\[
a_1=a_2=0,
\]
is to say that $\mathrm{X}=0$ has a multiple point at $(\alpha,\beta)$.

\Folio{19}%
To say that
\[
b_1=b_2=0,
\]
is to say that $\mathrm{Y}=0$ has a multiple point at $(\alpha,\beta)$.

To say that
\[
\lambda_1=0,
\]
is to say that
\[
\frac{a_1}{a_2}=\frac{b_1}{b_2},
\]
that is, that the curves $\mathrm{X}=0$, $\mathrm{Y}=0$ are tangent at $(\alpha,\beta)$.

Such singular points will be called \emph{singular points of the second kind}, and it is obvious from what precedes that they can always be regarded as the limit of a system of several singular points of the first kind that have come together.

The peculiarities that such points can present are too numerous and too varied for us to study them in detail. Notice that such points cannot exist if X and Y are the most general polynomials of their degree.

\emph{Points on the equator.} --- In what precedes, we implicitly supposed that $\alpha$ and $\beta$ remain finite, that is, that the point $(\alpha,\beta)$ is not on the equator.

But the case where $\alpha$, $\beta$ is on the equator can easily be reduced to the cases already studied.

Consider first a point on the equator that is not on the great circle
\[
x=0;
\]
we set
\[
x=\frac1z,
\qquad
y=\frac{t}{z}.
\]

If we then regard $z$ and $t$ as the coordinates of a point in a plane, that point is simply the gnomonic projection of the point $(x,y)$ of the sphere onto a plane parallel to the plane of the great circle
\[
x=0.
\]

For the point $(\alpha,\beta)$ of the sphere, these coordinates $z$ and $t$ will be finite, so we are back in the cases studied at the beginning of this Chapter.

If we wished to study the characteristics in the neighborhood of the intersection
\Folio{20}%
of
the equator and the great circle
\[
x=0,
\]
we would set
\[
x=\frac{t}{z},
\qquad
y=\frac1z,
\]
and reason in the same way.

\ornament

\Unit{ch3}
 \ChapHead{CHAPTER III.}{DISTRIBUTION OF SINGULAR POINTS.}

\Stmt
\textsc{Theorem II.} --- \emph{Every system of characteristics admits singular points.}

\Stmt
\emph{First hypothesis.} --- The curves
\[
\mathrm{X}=0,\qquad \mathrm{Y}=0
\]
intersect at points not on the equator.

In this case, the points of intersection are obviously singular points.

\Stmt
\emph{Second hypothesis.} --- The curves
\[
\mathrm{X}=0,\qquad \mathrm{Y}=0
\]
intersect at a point on the equator.

Suppose this point does not lie on the great circle
\[
x=0;
\]
we set
\[
x=\frac1z,\qquad y=\frac{t}{z},
\]
and, if $m$ is the degree of whichever of the two polynomials X and Y has the higher degree, we set
\[
z^m\mathrm{X}=\mathrm{X}_1,\qquad z^m\mathrm{Y}=\mathrm{Y}_1.
\]
The differential equation then becomes
\[
\frac{-dz}{z\mathrm{X}_1}=\frac{dt}{\mathrm{Y}_1-t\mathrm{X}_1};
\]
\Folio{21}%
by hypothesis, for $t=\alpha$, $z=0$, we have
\[
\mathrm{Y}_1=\mathrm{X}_1=0,
\]
and consequently
\[
z\mathrm{X}_1=0,\qquad \mathrm{Y}_1-t\mathrm{X}_1=0,
\]
that is, the point
\[
t=\alpha,\qquad z=0
\]
is a singular point of the given equation.

\Stmt
\emph{Third hypothesis.} --- The curves $\mathrm{X}=0$, $\mathrm{Y}=0$ do not intersect at any point. The degree of X is greater than that of Y. In this case, at least one of the two polynomials X and Y is of even degree. Moreover, $\mathrm{Y}_1$ is divisible by $z$, so that
\[
\mathrm{Y}_1=z\mathrm{Y}_2.
\]
Now it is clear that for
\[
z=t=0,
\]
we have
\[
z\mathrm{X}_1=z\mathrm{Y}_2-t\mathrm{X}_1=0,
\]
and consequently the point
\[
z=t=0
\]
is a singular point.

\Stmt
\emph{Fourth hypothesis.} --- The curves $\mathrm{X}=0$, $\mathrm{Y}=0$ do not intersect at any point. The degree of X is less than that of Y. In this case we would set
\[
x=\frac{t}{z},\qquad y=\frac1z,
\]
and, reasoning as in the preceding case, we would show that
\[
z=t=0
\]
is a singular point.

\Stmt
\emph{Fifth hypothesis.} --- The curves $\mathrm{X}=0$, $\mathrm{Y}=0$ do not intersect at any point. X and Y have the same degree.

If, moreover, $\mathrm{X}_2$ and $\mathrm{Y}_2$ denote the highest-degree terms of X and Y, we do not have identically
\[
x\mathrm{Y}_2-y\mathrm{X}_2=0.
\]
In this case, since the degree of X and Y is $m$, and is necessarily even, the function $x\mathrm{Y}_2-y\mathrm{X}_2$ is homogeneous in $x$ and $y$ and of degree $m+1$, and is consequently of odd degree.

\Folio{22}%
It therefore vanishes either for $x=0$ or for some finite value of $\dfrac yx$.

If it vanishes for some value $\alpha$ of $\dfrac yx$, then for
\[
t=\alpha,\qquad z=0,
\]
we will have at once
\[
z\mathrm{X}_1=\mathrm{Y}_1-t\mathrm{X}_1=0
\]
once we have set
\[
x=\frac1z,\qquad y=\frac{t}{z},
\]
that is, the point
\[
t=\alpha,\qquad z=0
\]
will be a singular point.

If the function $x\mathrm{Y}_2-y\mathrm{X}_2$ vanishes for $x=0$, we set
\[
x=\frac{t}{z},\qquad y=\frac1z,
\]
and see, as before, that the point
\[
t=z=0
\]
is a singular point.

\emph{Sixth hypothesis.} --- The curves X and Y do not intersect at any point. The degree of X is the same as that of Y; if, moreover, $\mathrm{X}_2$ and $\mathrm{Y}_2$ denote the highest-degree terms of X and Y, we have identically
\[
x\mathrm{Y}_2-y\mathrm{X}_2=0.
\]
This hypothesis is inadmissible.

Indeed, if we have identically
\[
x\mathrm{Y}_2=y\mathrm{X}_2,
\]
then $\mathrm{X}_2$ is divisible by $x$ and equal to $x\mathrm{X}_3$, and $\mathrm{Y}_2$ is divisible by $y$ and equal to $y\mathrm{Y}_3$, so that we have identically
\[
xy\mathrm{Y}_3=yx\mathrm{X}_3
\]
or
\[
\mathrm{Y}_3=\mathrm{X}_3.
\]
Now $\mathrm{Y}_3=\mathrm{X}_3$ is a homogeneous function of \emph{odd degree} in $x$ and $y$; it therefore vanishes either for $x=0$ or for some real value $\alpha$ of $\dfrac yx$.

Hence, either for $x=0$ or for $\dfrac yx=\alpha$, we would necessarily have
\[
\mathrm{X}_2=\mathrm{Y}_2=0,
\]
\Folio{23}%
that is, the curves $\mathrm{X}=0$, $\mathrm{Y}=0$ would intersect at a point on the equator, contrary to the hypothesis.

To sum up, of the six hypotheses we can make, the sixth is inadmissible; if any of the other five holds, the differential equation admits singular points, either on or off the equator.

\emph{General case.} --- Without loss of generality, we may suppose:

1\textsuperscript{o} That the polynomials X and Y have the same degree;

2\textsuperscript{o} That if $\mathrm{X}_2$ and $\mathrm{Y}_2$ denote the highest-degree terms of X and Y, we do not have identically
\[
x\mathrm{Y}_2-y\mathrm{X}_2=0;
\]

3\textsuperscript{o} That the curves $\mathrm{X}=\mathrm{Y}=0$ nowhere intersect in several coincident points and do not intersect on the equator;

4\textsuperscript{o} That the equation
\[
x\mathrm{Y}_2-y\mathrm{X}_2=0
\]
has no multiple roots.

In this case \emph{the equator is always a characteristic}, and all the singular points are of the first kind. Moreover, without loss of generality we may suppose that all the singular points are \emph{nodes}, \emph{saddles}, and \emph{foci}.

\emph{The number of singular points is obviously even}, since everything is symmetric about the center of the sphere.

The minimum number of singular points is therefore $2$, and this case can arise in two ways:

1\textsuperscript{o} The curves
\[
\mathrm{X}=0,\qquad \mathrm{Y}=0
\]
do not intersect at any point; but the homogeneous equation
\[
x\mathrm{Y}_2-y\mathrm{X}_2=0
\]
admits one and only one real solution.

There are then two diametrically opposite singular points on the equator. I say that these singular points are always nodes. To prove this, we must study the general properties of singular points on the equator.

Suppose that for
\[
t=\alpha,\qquad z=0,
\]
we have
\[
z\mathrm{X}_1=\mathrm{Y}_1-t\mathrm{X}_1=0
\]
and
\[
\mathrm{X}_1\gtrless0,\qquad \mathrm{Y}_1\gtrless0.
\]
\Folio{24}%
Set
\[
t=u+\alpha,
\]
and let
\[
\begin{aligned}
\mathrm{X}_1&=z\xi_1+\lambda_0+\lambda_1u+\lambda_2u^2+\cdots+\lambda_mu^m,\\
\mathrm{Y}_1&=z\eta_1+\mu_0+\mu_1u+\mu_2u^2+\cdots+\mu_mu^m,
\end{aligned}
\]
where $\xi_1$ and $\eta_1$ are polynomials in $z$ and $u$, and the $\lambda$'s and $\mu$'s are constants. Then, setting
\[
\begin{aligned}
\lambda_2u^2+\cdots+\lambda_mu^m&=\xi_2u^2,\\
\mu_2u^2+\cdots+\mu_mu^m&=\eta_2u^2,\\
\mathrm{X}_1&=u^2\xi_2+z\xi_1+\lambda_0+\lambda_1u,\\
\mathrm{Y}_1&=u^2\eta_2+z\eta_1+\mu_0+\mu_1u;
\end{aligned}
\]
we find
\[
\mathrm{Y}_1-t\mathrm{X}_1=z\theta_1+u^2\theta_2+(\mu_0-\lambda_0\alpha)+(\mu_1-\lambda_1\alpha-\lambda_0)u.
\]
where $\theta_1$ and $\theta_2$ are polynomials in $z$ and $u$. The differential equation can now be written, on noting that we must have $\mu_0=\lambda_0\alpha$, as
\[
\frac{dz}{-z(\lambda_0+\lambda_1u+z\xi_1+u^2\xi_2)}=
\frac{du}{(\mu_1-\lambda_1\alpha-\lambda_0)u+z\theta_1+u^2\theta_2}\Slp{h24a}.
\]
The roots of equation (5) are then
\[
-\lambda_0\quad\text{and}\quad \mu_1-\lambda_1\alpha-\lambda_0.
\]
These two roots are real.

Thus \emph{every singular point on the equator is a node or a saddle}. (This was to be expected, since the equator is a characteristic.)

For it to be a node, it is necessary and sufficient that
\[
\lambda_0^2+\lambda_0\lambda_1\alpha-\lambda_0\mu_1>0.
\]
Now the left-hand side of this inequality is precisely the value taken, for
\[
y=\alpha x,
\]
by the expression
\[
-\frac1{x^{2m}}\frac{d}{dy}(x\mathrm{Y}_2\mathrm{X}_2-y\mathrm{X}_2^2).
\]
We will not change its sign by writing
\[
-\frac{d}{dy}\left(\frac{\mathrm{Y}_2}{\mathrm{X}_2}-\frac yx\right),
\]
\Folio{25}%
that is, the singular point
\[
\frac yx=\alpha
\]
will be a saddle if, as $\dfrac yx$ goes from $\alpha-\varepsilon$ to $\alpha+\varepsilon$, the expression $\dfrac{\mathrm{Y}_2}{\mathrm{X}_2}-\dfrac yx$ goes from negative to positive; and it will be a node if, as $\dfrac yx$ goes from $\alpha-\varepsilon$ to $\alpha+\varepsilon$, the expression $\dfrac{\mathrm{Y}_2}{\mathrm{X}_2}-\dfrac yx$ goes from positive to negative.

With this in place, we are going to introduce a new consideration that will be of the greatest use to us. Take a cycle lying wholly in one hemisphere. This cycle divides the sphere into two regions; the one lying wholly in one of the hemispheres will be called the \emph{interior of the cycle}.

If the cycle lies wholly in the first hemisphere, we will say that a moving point describes the cycle in the positive direction if it always has the interior of the cycle \emph{on its left}; if, on the other hand, the cycle were in the second hemisphere, a point would describe it in the positive direction if it always had the interior \emph{on its right}.

Suppose a moving point describes the cycle in the positive direction, and consider how the expression $\dfrac{\mathrm{Y}}{\mathrm{X}}$ varies. Let $h$ be the number of times this expression jumps from $-\infty$ to $+\infty$; let $k$ be the number of times it jumps from $+\infty$ to $-\infty$. Set
\[
i=\frac{h-k}{2};
\]
the number $i$ will be called the \emph{index of the cycle}.

If we join two points A and C of a cycle ABCDA by an arc AMC lying \Fig{2}
\noindent wholly in the interior of the cycle, the cycle ABCDA splits into two cycles ABCMA, AMCDA, and we
obviously have
\[
\operatorname{ind.}\mathrm{ABCDA}=\operatorname{ind.}\mathrm{ABCMA}+\operatorname{ind.}\mathrm{AMCDA},
\]
\Folio{26}%
so that we can reduce the calculation of the index of any cycle to the calculation of the indices of the various infinitesimal cycles that make it up.

\Stmt
\textsc{Theorem III.} --- \emph{An infinitesimal cycle that contains no singular point in its interior has index $0$.}

\Stmt
Indeed, if the curve $\mathrm{X}=0$ does not cross the cycle,
\[
h=0,\qquad k=0,\qquad i=\frac{h-k}{2}=0.
\]
If the curve $\mathrm{X}=0$ crosses the cycle, the curve $\mathrm{Y}=0$ does not; Y always has the same sign, and X goes once from positive to negative and once from negative to positive; hence
\[
h=1,\qquad k=1,\qquad i=\frac{h-k}{2}=0.
\]
Likewise, if the curve $\mathrm{X}=0$ had a multiple point of order $m$ in the interior of the cycle, we would have
\[
h=m,\qquad k=m,\qquad i=\frac{h-k}{2}=0.
\]

\Stmt
\textsc{Theorem IV.} --- \emph{If an infinitesimal cycle contains a singular point in its interior, its index is equal to $\pm1$.}

\Stmt
It is equal to $+1$ if the singular point is a saddle, and to $-1$ if the singular point is a node or a focus.

Indeed, set
\[
y-\beta=\rho\sin\omega,\qquad x-\alpha=\rho\cos\omega,
\]
and suppose we consider the cycle
\[
(y-\beta)^2+(x-\alpha)^2=\rho^2,
\]
where $\rho$ is an \emph{infinitesimal} constant.

To describe this cycle in the positive direction, we must let $\omega$ vary from $0$ to $2\pi$.

Now, neglecting infinitesimals and using the notation of the preceding chapter again, we have
\[
\frac{\mathrm{Y}}{\mathrm{X}}=\frac{b_1+b_2\operatorname{tang}\omega}{a_1+a_2\operatorname{tang}\omega}.
\]
X vanishes twice, for as $\omega$ varies from $0$ to $2\pi$,
\[
a_1+a_2\operatorname{tang}\omega
\]
\Folio{27}%
vanishes twice, for two values of $\omega$ that we will call $\omega_0$ and $\omega_0+\pi$.

For $\omega=\omega_0-\varepsilon$, where $\varepsilon$ is infinitesimal, we have
\[
\operatorname{tang}\omega=\operatorname{tang}\omega_0-\zeta,
\]
where $\zeta$ is positive and infinitesimal. We therefore have
\[
\frac{\mathrm{Y}}{\mathrm{X}}=\frac{b_1+b_2\operatorname{tang}\omega_0-b_2\zeta}{a_1+a_2\operatorname{tang}\omega_0-a_2\zeta}.
\]
Note that $\operatorname{tang}\omega_0=-\dfrac{a_1}{a_2}$; neglecting $b_2\zeta$ in comparison with $b_1+b_2\operatorname{tang}\omega_0$, we get
\[
\frac{\mathrm{Y}}{\mathrm{X}}=\frac{a_1b_2-a_2b_1}{a_2^2}\,\frac1\zeta.
\]
Thus, if $a_1b_2-a_2b_1<0$, $\dfrac{\mathrm{Y}}{\mathrm{X}}$ jumps from $-\infty$ to $+\infty$ at $\omega=\omega_0$ and at $\omega=\omega_0+ \pi$, and we have
\[
h=2,\qquad k=0,\qquad i=\frac{h-k}{2}=1.
\]
If, on the other hand, $a_1b_2-a_2b_1>0$, $\dfrac{\mathrm{Y}}{\mathrm{X}}$ jumps from $+\infty$ to $-\infty$ at $\omega=\omega_0$ and at $\omega=\omega_0+ \pi$, and we have
\[
h=0,\qquad k=2,\qquad i=\frac{h-k}{2}=-1.
\]
Now, what is the condition for
\[
a_1b_2-a_2b_1>0?
\]
Let us return to equation (5), which can be written
\[
(a_1-\lambda)(b_2-\lambda)-a_2b_1=0.
\]
It is obvious that we will have
\[
a_1b_2-a_2b_1>0,
\]
if the two roots of the equation are imaginary or have the same sign, that is, if the singular point is a node or a focus. On the other hand, we will have
\[
a_1b_2-a_2b_1<0,
\]
if the two roots are real and have opposite signs, that is, if the singular point is a saddle.

This proves the theorem.

\Stmt
\Folio{28}%
\textsc{Problem I.} --- \emph{Calculate the index of a cycle lying wholly in one of the hemispheres.}

\Stmt
Let N be the number of nodes, F the number of foci, and C the number of saddles in the interior of the cycle.

If we split the given cycle into infinitely many infinitesimal cycles $y$,
\[
\begin{array}{rcl}
\text{An infinite number of the cycles }y\text{ will have index} & 0;\\
\mathrm{N}+\mathrm{F}\text{ of the cycles }y & \text{''} \quad -1;\\
\mathrm{C}\text{ of the cycles }y & \text{''} \quad +1.
\end{array}
\]
The index of the given cycle will therefore be
\[
-(\mathrm{N}+\mathrm{F}-\mathrm{C}).
\]

\Stmt
\textsc{Problem II.} --- \emph{Calculate the index of the equator.}

\Stmt
Let $2\mathrm{N}'$ be the number of nodes and $2\mathrm{C}'$ the number of saddles on the equator.

Let $t=\dfrac yx=\operatorname{tang}\omega$.

Let $\omega$ vary from $-\dfrac\pi2$ to $+\dfrac\pi2$, that is, let $\operatorname{tang}\omega$ vary from $-\infty$ to $+\infty$. Since everything is symmetric about the center of the sphere,
\[
\frac{\mathrm{Y}}{\mathrm{X}}=\frac{\mathrm{Y}_2}{\mathrm{X}_2}
\]
takes the same value for $\omega+\pi$ as for $\omega$; if we let $\omega$ vary from $+\dfrac\pi2$ to $+\dfrac{3\pi}{2}$, $\dfrac{\mathrm{Y}}{\mathrm{X}}$ would run through the same values again as when $\omega$ varied from $-\dfrac\pi2$ to $+\dfrac\pi2$.

Thus, as $\omega$ varies from $-\dfrac\pi2$ to $+\dfrac\pi2$, $\dfrac{\mathrm{Y}}{\mathrm{X}}$ will jump $\dfrac h2$ times from $-\infty$ to $+\infty$, and $\dfrac k2$ times from $+\infty$ to $-\infty$.

With this in mind, consider the expression
\[
\mathrm{H}=\frac{\mathrm{Y}_2}{\mathrm{X}_2}-\frac yx=\frac{\mathrm{Y}}{\mathrm{X}}-\operatorname{tang}\omega,
\]
For $\omega=-\dfrac\pi2$ we have
\[
\mathrm{H}=+\infty;
\]
for $\omega=+\dfrac\pi2$ we have
\[
\mathrm{H}=-\infty.
\]
Let $\lambda$ be the number of times H goes from negative to positive, and $\mu$ the number of times H goes from positive to negative; we will obviously have
\[
\mu-\lambda=1.
\]
\Folio{29}%
Now H can go from negative to positive either through 0, which corresponds to a saddle, or through $\infty$, which corresponds to one of the $\dfrac h2$ values of $\omega$ for which $\dfrac{\mathrm{Y}}{\mathrm{X}}$ jumps from $-\infty$ to $+\infty$.

We therefore have
\[
\lambda=\mathrm{C}'+\frac h2.
\]
Likewise,
\[
\mu=\mathrm{N}'+\frac k2,
\]
hence
\[
\mathrm{N}'-\mathrm{C}'=1+\frac{h-k}{2}=1+i,
\]
and hence
\[
i=\mathrm{N}'-\mathrm{C}'-1.
\]

\emph{Scholium.} --- If the number of nodes off the equator is $2\mathrm{N}$, the number of foci off the equator $2\mathrm{F}$, the number of saddles off the equator $2\mathrm{C}$, the number of nodes on the equator $2\mathrm{N}'$, and the number of saddles on the equator $2\mathrm{C}'$, we have the relation
\[
\mathrm{N}'+\mathrm{N}+\mathrm{F}=\mathrm{C}+\mathrm{C}'+1.
\]
Indeed, to get this result, we need only equate the two values for the index of the equator found in the two preceding problems.

\Stmt
\emph{Corollary I.} --- The total number of nodes and foci is equal to the total number of saddles plus $2$.

\Stmt
\emph{Corollary II.} --- The total number of singular points is a multiple of $4$ plus $2$.

\Stmt
\emph{Corollary III.} --- If there are only $2$ singular points, these points are nodes and foci; they are always nodes if they are on the equator.

The curve $\mathrm{X}=0$ and the curve $\mathrm{Y}=0$ consist of a certain number of cycles. Take any two of these cycles: they will intersect in an even number of points.

Let $\alpha_0$, $\alpha_1$, \ldots, $\alpha_{2n-1}$ be the $2n$ points of intersection of these two cycles, listed in the order in which we meet them as we go around one of the two cycles, the cycle $\mathrm{X}=0$, for example, in the positive direction.

\Stmt
\textsc{Theorem V.} --- \emph{Suppose two consecutive points $\alpha_k$ and $\alpha_{k+1}$ lie
\Folio{30}%
in the same hemisphere: I say that if $\alpha_k$ is a node or a focus, $\alpha_{k+1}$ is a saddle, or conversely.}

\Stmt
To show this, it is enough to see that every cycle enclosing $\alpha_k$ and $\alpha_{k+1}$ has index $0$.

Indeed, let AB (\textit{fig.} 3) be the arc of the cycle $\mathrm{X}=0$ on which the points $\alpha_k$ and $\alpha_{k+1}$ lie; let CD and EF be the arcs of the cycle $\mathrm{Y}=0$ that cross AB at $\alpha_k$ and $\alpha_{k+1}$, respectively. \Fig{3}

It is obvious that for the cycle ADFBECA,
\[
h=1,\qquad k=1,\qquad i=\frac{h-k}{2}=0.
\]
Suppose instead that the points $\alpha_k$ and $\alpha_{k+1}$ lie in different hemispheres. \Fig{4}

I say that if $\alpha_k$ is a saddle, $\alpha_{k+1}$ is a saddle, and that if $\alpha_k$ is a node or a focus, $\alpha_{k+1}$ is a node or a focus.

\Folio{31}%
Indeed, suppose AB crosses the equator MN at H (\textit{fig.} 4). Consider the cycle ACHFBEHDA. This cycle is traversed in the positive direction \emph{in both hemispheres}.

Suppose $\dfrac{\mathrm{Y}}{\mathrm{X}}$ jumps from $-\infty$ to $+\infty$ as we pass through A; it will do the same when we pass through H or B; that is, if
\[
\operatorname{ind.}\mathrm{ACHDA}=1,\qquad \operatorname{ind.}\mathrm{ACHFBEHDA}=2.
\]
Likewise, if
\[
\operatorname{ind.}\mathrm{ACHDA}=-1,\qquad \operatorname{ind.}\mathrm{ACHFBEHDA}=-2,
\]
Thus in every case
\[
\operatorname{ind.}\mathrm{ACHDA}=\operatorname{ind.}\mathrm{HFBEH}.
\]
Q. E. D.

\Stmt
\emph{Second case.} --- In all that precedes, we have supposed that $\mathrm{X}_2$ and $\mathrm{Y}_2$ have the same degree, without
\[
x\mathrm{Y}_2-y\mathrm{X}_2
\]
being identically zero.

We have not examined what would happen if we had identically
\[
x\mathrm{Y}_2-y\mathrm{X}_2=0.
\]
From one point of view, the case we have studied is more general than the one we have set aside.

From another point of view, the reverse is true; for any two polynomials X and Y can be viewed as particular cases of the polynomials
\[
\mathrm{X}+\lambda x\mathrm{Z},
\qquad
\mathrm{Y}+\lambda y\mathrm{Z},
\]
where $\lambda$ is a constant and Z is a polynomial of the same degree as X and Y.

We are therefore going to suppose that we have identically
\[
\mathrm{X}_2=x\mathrm{Z},
\qquad
\mathrm{Y}_2=y\mathrm{Z},
\]
where Z is a homogeneous function of $x$ and $y$.

In this case \emph{the equator is no longer a characteristic}, and consequently the singular points on the equator can just as well be nodes, foci, or saddles.

The rule that let us find the index of the equator in the preceding case no longer works; besides, if the equator contains singular points, the curves
\[
\mathrm{X}=0,
\qquad
\mathrm{Y}=0
\]
\Folio{32}%
intersect on this great circle, which consequently no longer has an index, strictly speaking.

Let us suppose, then, that the equator contains no singular point, and find the index of this great circle.

We will find that all along the equator we have
\[
\frac{\mathrm{Y}}{\mathrm{X}}=\frac yx,
\]
that is, the index of the equator will be equal to $-1$; and if we note that it is already equal to
\[
-(\mathrm{N}+\mathrm{F}-\mathrm{C}),
\]
where $2\mathrm{N}$, $2\mathrm{F}$, $2\mathrm{C}$ are the numbers of nodes, foci, and saddles, we see that
\[
\mathrm{F}+\mathrm{N}=\mathrm{C}+1,
\]
that is, the theorem we proved in the preceding case is still true.

Suppose now that the equator contains singular points, namely $2\mathrm{N}'$ nodes, $2\mathrm{F}'$ foci, and $2\mathrm{C}'$ saddles, and let us see how we can get around the difficulty.

Let $\alpha x+\beta y+\gamma=0$ be a great circle that passes through no singular point.

Set
\[
x'=\frac{x}{\alpha x+\beta y+\gamma},
\qquad
 y'=\frac{y}{\alpha x+\beta y+\gamma};
\]
the differential equation becomes
\[
\frac{dx'}{\mathrm{X}'}=\frac{dy'}{\mathrm{Y}'},
\]
where $\mathrm{X}'$ and $\mathrm{Y}'$ are polynomials in $x'$ and $y'$.

We can choose the circle $\alpha x+\beta y+\gamma=0$ in such a way that:

1\textsuperscript{o} With no reduction taking place, $\mathrm{X}'$ and $\mathrm{Y}'$ have the same degree;

2\textsuperscript{o} The great circle $\alpha x+\beta y+\gamma=0$ is not a characteristic, that is, the highest-degree terms of $y'\mathrm{X}'-x'\mathrm{Y}'$ cancel.

If $a$, $b$ is a singular point of the equation
\[
\frac{dx}{\mathrm{X}}=\frac{dy}{\mathrm{Y}},
\]
then
\[
a'=\frac{a}{\alpha a+\beta b+\gamma},
\qquad
b'=\frac{b}{\alpha a+\beta b+\gamma},
\]
\Folio{33}%
will also be a singular point of the equation
\[
\frac{dx'}{\mathrm{X}'}=\frac{dy'}{\mathrm{Y}'}.
\]
If $a$, $b$ is a node, a saddle, or a focus, $a'$, $b'$ will be a node, a saddle, or a focus, so that the numbers of nodes, saddles, and foci are $2(\mathrm{N}+\mathrm{N}')$, $2(\mathrm{C}+\mathrm{C}')$, $2(\mathrm{F}+\mathrm{F}')$; and since we are back in the case where the equator contained no singular point, we can write
\[
\mathrm{N}+\mathrm{N}'+\mathrm{F}+\mathrm{F}'=\mathrm{C}+\mathrm{C}'+1.
\]

\ornament

\Unit{ch4}
 \ChapHead{CHAPTER IV.}{THEORY OF CONTACTS.}

The study of singular points that we have just made will at last let us take up the question of the geometric shapes that characteristics can assume \emph{over the whole surface of the sphere}.

A first consideration, of the greatest importance, is the number of points where a given arc or cycle touches a characteristic, that is, the number of contacts of the arc or cycle.

The number of contacts of an \emph{algebraic} arc or cycle is always finite.

\emph{Preliminary remarks.} --- We have seen that an algebraic curve with no double point consists of a certain number of cycles; likewise, an algebraic curve with double points consists of a certain number of cycles and polycycles. Now these polycycles can themselves be viewed as breaking up into a certain number of cycles that touch at the double points and have corner points there.

Thus the curve
\[
x^2-y^2=(x^2+y^2)^2
\]
consists of two diametrically opposite polycycles; each of these polycycles consists of two cycles that touch at the point
\[
x=y=0
\]
and have a corner point there at which the angle between the two tangents is $90^\circ$.

\Folio{34}%
We have
seen that an algebraic curve C intersects any algebraic cycle in a finite and even number of points. This calls for some explanation.

If at a given point the algebraic curve C goes from the interior of the cycle to the exterior, or conversely, we will say that the curve \emph{crosses} the cycle, and this point will count as a single point of intersection or as an \emph{odd} number of coincident points of intersection. If, on the other hand, near a given point common to the curve C and the cycle, the curve C stays wholly outside or wholly inside the cycle, we will say that the curve \emph{touches} the cycle, and this point will count as an \emph{even} number of coincident points of intersection.

Suppose, for example, that the given cycle has a corner point at the origin and that its equation can be written
\[
0=(y-\lambda x)(y-\mu x)+\theta_3,
\]
where $\theta_3$ is a polynomial containing only terms of degree $3$ and higher.

Suppose that a point infinitesimally close to the origin is inside the given cycle whenever\Slp{h34b}
\[
x>0,\qquad (y-\lambda x)(y-\mu x)<0,
\]
and outside if
\[
x<0\qquad\text{or if}\qquad x>0,\qquad (y-\lambda x)(y-\mu x)>0.
\]
Let
\[
0=y-mx+\theta_2
\]
be the equation of the curve C, where $\theta_2$ denotes a polynomial containing only terms of degree $2$ and higher.

It is easy to see that the curve C crosses the cycle whenever
\[
(m-\lambda)(m-\mu)<0
\]
and touches it in the opposite case.

\Stmt
\textsc{Theorem VI.} --- \emph{The number of contacts of an algebraic cycle that has no corner point, has no higher-order contact with a characteristic, and passes through no singular point is always finite and even.}

\Stmt
Indeed, let
\[
\mathrm{F}(x,y)=0
\]
\Folio{35}%
be the equation of this cycle. We find its contacts by looking for its intersections with the curve
\[
\varphi=\mathrm{X}\frac{d\mathrm{F}}{dx}+\mathrm{Y}\frac{d\mathrm{F}}{dy}=0.
\]
Since this curve is algebraic, it has an even number of intersections with the given cycle, provided we count the points where the curve touches the cycle as two intersections. Now at such points the cycle would have a contact of even order with a characteristic, which we have not supposed. Thus there are nowhere several coincident points of intersection of the curves
\[
\varphi=0,\qquad \mathrm{F}=0.
\]
The number of contacts is therefore even. \hfill\mbox{Q. E. D.}

\Stmt
\emph{Remark I.} --- The theorem is still true even when the given cycle has higher-order contacts with a characteristic, provided, however, that we count a contact of order $n$ as $n$ contacts.

\Stmt
\emph{Remark II.} --- Suppose now that the algebraic cycle has a corner point. To fix ideas, suppose that this corner point is at the origin, that the equation of the cycle can again be written
\[
0=(y-\lambda x)(y-\mu x)+\theta_3
\]
and that the interior of the cycle is defined by the conditions
\[
x>0,\qquad (y-\lambda x)(y-\mu x)<0.
\]
The polynomial $\varphi$ can then be written, if $\mathrm{X}_0$ and $\mathrm{Y}_0$ are the values of X and Y for
\[
x=y=0,
\]
as
\[
\varphi=\mathrm{X}_0[2\lambda\mu x-(\lambda+\mu)y]+\mathrm{Y}_0[2y-(\lambda+\mu)x]+\theta'_2,
\]
where $\theta'_2$ is a polynomial containing only terms of degree $2$ and higher.

The slope of the tangent at the origin to the curve $\varphi=0$ is then
\[
\frac{\mathrm{Y}_0(\lambda+\mu)-2\mathrm{X}_0\lambda\mu}{2\mathrm{Y}_0-\mathrm{X}_0(\lambda+\mu)},
\]
and the condition for the curve $\varphi=0$ to cross the cycle is that
\[
\begin{aligned}
\alpha&=[\mathrm{Y}_0(\lambda+\mu)-2\mathrm{X}_0\lambda\mu]-\lambda[2\mathrm{Y}_0-\mathrm{X}_0(\lambda+\mu)],\\
\beta&=[\mathrm{Y}_0(\lambda+\mu)-2\mathrm{X}_0\lambda\mu]-\mu[2\mathrm{Y}_0-\mathrm{X}_0(\lambda+\mu)]
\end{aligned}
\]
have opposite signs.

\Folio{36}%
Now, simplifying, we can write
\[
\alpha=(\mathrm{Y}_0-\mathrm{X}_0\lambda)(\mu-\lambda),
\qquad
\beta=(\mathrm{Y}_0-\mathrm{X}_0\mu)(\lambda-\mu);
\]
which proves that the condition for $\alpha$ and $\beta$ to have opposite signs is that $\mathrm{Y}_0-\mathrm{X}_0\lambda$ and $\mathrm{Y}_0-\mathrm{X}_0\mu$ have the same sign, or, in other words, that the condition for the curve $\varphi=0$ to cross the given cycle is that the characteristic passing through the origin does not cross it.

Thus a corner point will count as one contact if the characteristic passing through that point does not cross the cycle, and as two contacts if it does.

\Stmt
\emph{Remark III.} --- Suppose now that the cycle still passes through the origin, but that the origin is a singular point. Let
\[
\mathrm{X}=\alpha x+\beta y+\theta_2,
\qquad
\mathrm{Y}=\alpha'x+\beta'y+\theta'_2,
\]
where $\theta_2$ and $\theta'_2$ are polynomials whose terms are of degree $2$ and higher. We will have
\[
\varphi=(\alpha x+\beta y)\frac{d\mathrm{F}}{dx}+(\alpha'x+\beta'y)\frac{d\mathrm{F}}{dy}
+\theta_2\frac{d\mathrm{F}}{dx}+\theta'_2\frac{d\mathrm{F}}{dy}.
\]
The curve $\varphi=0$ passes through the origin.

If it is not tangent to the curve $\mathrm{F}=0$, the singular point must count as one contact; but if it has contact of the $n^{\text{th}}$ order with the cycle $\mathrm{F}=0$, the singular point must count as $n+1$ contacts.

Now for it to be tangent to $\mathrm{F}=0$, it is necessary and sufficient that, if
\[
\frac{d\mathrm{F}}{dx}+\lambda\frac{d\mathrm{F}}{dy}=0,
\]
we have
\[
-\lambda(\alpha+\beta\lambda)+\alpha'+\beta'\lambda=0,
\]
that is, it is necessary and sufficient that the cycle $\mathrm{F}=0$ be tangent to a characteristic, since the slope $m$ of the tangent to one of the characteristics passing through the origin is given by the equation
\[
-m(\alpha+\beta m)+\alpha'+\beta'm=0.
\]
We would see in the same way that the cycle $\mathrm{F}=0$ has contact of the $n^{\text{th}}$ order with the curve $\varphi=0$ at the origin if it has contact of the $n^{\text{th}}$ order with one of the characteristics passing through the origin.

\Folio{37}%
Thus a singular point through which the given cycle passes, but which is not a corner point, will count as $n+1$ contacts if the cycle has contact of the $n^{\text{th}}$ order with a characteristic at that point.

\Stmt
\emph{Remark IV.} --- Finally, suppose that the origin is both a singular point and a corner point of the given cycle.

Let, again,
\[
\mathrm{X}=\alpha x+\beta y+\theta_2,
\qquad
\mathrm{Y}=\alpha'x+\beta'y+\theta'_2,
\]
\[
\mathrm{F}=(y-\lambda x)(y-\mu x)+\theta_3,
\]
and, in the interior of the cycle,
\[
x>0,
\qquad
(y-\lambda x)(y-\mu x)<0.
\]
We will have
\[
\begin{aligned}
\varphi={}&(\alpha x+\beta y)[2\lambda\mu x-(\lambda+\mu)y]\\
&+(\alpha'x+\beta'y)[2y-(\lambda+\mu)x]+\theta'_3,
\end{aligned}
\]
where $\theta'_3$ is a polynomial containing only terms of degree $3$ and higher.

The curve $\varphi=0$ thus has two branches at the origin. The origin will therefore count as an even number of contacts if these two branches both touch or both cross the cycle, and as an odd number otherwise; that is, for the origin to count as an odd number of contacts, it is necessary and sufficient that the two tangents at the origin to the curve $\varphi=0$ not both lie in one of the angles formed by the tangents at the origin to the curve $\mathrm{F}=0$; that is, it is necessary and sufficient that
\[
\begin{aligned}
a={}&[(\alpha'+\beta'\lambda)(\lambda+\mu)-2\lambda\mu(\alpha+\beta\lambda)]\\
&-\lambda[2(\alpha'+\beta'\lambda)-(\alpha+\beta\lambda)(\lambda+\mu)],\\
b={}&[(\alpha'+\beta'\mu)(\lambda+\mu)-2\lambda\mu(\alpha+\beta\mu)]\\
&-\mu[2(\alpha'+\beta'\mu)-(\alpha+\beta\mu)(\lambda+\mu)],
\end{aligned}
\]
have opposite signs.

Now, simplifying, we can write
\[
a=[(\alpha'+\beta'\lambda)-\lambda(\alpha+\beta\lambda)](\mu-\lambda),
\]
\[
b=[(\alpha'+\beta'\mu)-\mu(\alpha+\beta\mu)](\lambda-\mu).
\]
If the singular point is a focus, the equation
\[
(\alpha'+\beta'x)-x(\alpha+\beta x)=0
\]
has only imaginary roots. Its left-hand side therefore always has the same sign, $a$ and $b$ have opposite signs, and the singular point counts as an odd number of contacts.

\Folio{38}%
If the singular point is a saddle or a node, it counts as either an even or an odd number of contacts, depending on the positions of the tangents at the origin to the cycle $\mathrm{F}=0$.

\Stmt
\emph{Summary.} --- The number of contacts of an algebraic cycle is always even, provided:

\begin{enumerate}[label=\arabic*\textsuperscript{o}] \item A contact of the $n^{\text{th}}$ order is counted as $n$ contacts; \item A corner point of the given cycle is counted as one or two contacts, according as the characteristic passing through it touches or crosses the cycle there; \item A singular point is counted as $n+1$ contacts if the cycle has contact of the $n^{\text{th}}$ order with a characteristic at that point; \item A focus that is a corner point of the given cycle is counted as one contact; \item A saddle or a node that is a corner point of the given cycle is counted as one or two contacts, depending on the positions of the tangents to the cycle at the corner point. \end{enumerate}

\Stmt
\emph{Corollary.} --- If two algebraic arcs have the same endpoints, their numbers of contacts can be of the same or of different parity if the two endpoints are not both foci; they are always of the same parity if the two endpoints are both foci.

\Stmt
\textsc{Theorem VII.} --- \emph{If an} arbitrary \emph{arc without contact can be drawn between two points of the sphere, an} algebraic \emph{arc without contact can also be drawn between these two points.}

\Stmt
Indeed, let
\[
x=\varphi(t),\qquad y=\psi(t)
\]
be the equations of the given arc, where $t$ is a suitably chosen parameter. We can choose the parameter so that the endpoints of the arc correspond to
\[
t=0,
\qquad
t=\pi.
\]
If the given arc does not cross the equator, $x$ and $y$ remain finite as $t$ varies from $0$ to $\pi$; they are therefore finite and continuous functions of $t$ between these limits, and the same is true of their derivatives.

Let $x_1$, $y_1$ and $x_2$, $y_2$ be the values of $x$ and $y$ for $t=0$ and for $t=\pi$; the
\Folio{39}%
functions
\[
x-x_1\cos\frac t2-x_2\sin\frac t2,
\]
\[
y-y_1\cos\frac t2-y_2\sin\frac t2
\]
vanish for $t=0$ and for $t=\pi$.

The functions $x$ and $y$ can therefore be expanded in convergent series in $\sin mt$, as follows:
\[
\begin{aligned}
x&=\sum_{m=1}^{m=\infty}\mathrm{A}_m\sin mt+x_1\cos\frac t2+x_2\sin\frac t2,\\
y&=\sum_{m=1}^{m=\infty}\mathrm{B}_m\sin mt+y_1\cos\frac t2+y_2\sin\frac t2;
\end{aligned}
\]
and we will likewise have the convergent series
\[
\begin{aligned}
\frac{dx}{dt}&=\sum_{m=1}^{m=\infty}m\mathrm{A}_m\cos mt-\frac{x_1}{2}\sin\frac t2+\frac{x_2}{2}\cos\frac t2,\\
\frac{dy}{dt}&=\sum_{m=1}^{m=\infty}m\mathrm{B}_m\cos mt-\frac{y_1}{2}\sin\frac t2+\frac{y_2}{2}\cos\frac t2.
\end{aligned}
\]
If we substitute these values for $x$, $y$, $\dfrac{dy}{dt}$, $\dfrac{dx}{dt}$ in the expression
\[
\mathrm{X}\frac{dy}{dt}-\mathrm{Y}\frac{dx}{dt},
\]
we will have a function of $t$ that does not vanish as $t$ varies from $0$ to $\pi$, and whose square will consequently always remain greater than some given quantity $\varepsilon^2$.

Let
\[
\mathrm{A}_\mu=\sum_{m=1}^{m=\mu}\mathrm{A}_m\sin mt+x_1\cos\frac t2+x_2\sin\frac t2,
\]
\[
\mathrm{B}_\mu=\sum_{m=1}^{m=\mu}\mathrm{B}_m\sin mt+y_1\cos\frac t2+y_2\sin\frac t2.
\]
The arc
\[
x=\mathrm{A}_\mu,
\qquad
 y=\mathrm{B}_\mu
\]
is algebraic and has the same endpoints as the given arc.

Moreover, we can always take $\mu$ large
enough for $\mathrm{A}_\mu$, $\mathrm{B}_\mu$, $\dfrac{d\mathrm{A}_\mu}{dt}$,
\Folio{40}%
$\dfrac{d\mathrm{B}_\mu}{dt}$ to differ as little as we like from $\varphi(t)$, $\psi(t)$, $\dfrac{d\varphi}{dt}$, $\dfrac{d\psi}{dt}$, or for
\[
\mathrm{X}\frac{d\mathrm{B}_\mu}{dt}-\mathrm{Y}\frac{d\mathrm{A}_\mu}{dt},
\]
where $x$ and $y$ in X and Y are replaced by $\mathrm{A}_\mu$ and $\mathrm{B}_\mu$, to differ as little as we like from
\[
\mathrm{X}\frac{d\psi}{dt}-\mathrm{Y}\frac{d\varphi}{dt},
\]
where $x$ and $y$ in X and Y are replaced by $\varphi$ and $\psi$; for example, so that this expression differs from $\mathrm{X}\dfrac{d\psi}{dt}-\mathrm{Y}\dfrac{d\varphi}{dt}$ by less than $\varepsilon$, so that we always have
\[
\mathrm{X}\frac{d\mathrm{B}_\mu}{dt}-\mathrm{Y}\frac{d\mathrm{A}_\mu}{dt}\lessgtr 0.
\]
In that case, the arc
\[
x=\mathrm{A}_\mu,
\qquad
 y=\mathrm{B}_\mu
\]
will be both algebraic and without contact. \hfill\mbox{Q. E. D.}

If the given arc crossed the equator but did not cross the great circle
\[
\alpha x+\beta y+\gamma=0,
\]
we would make a change of variables by setting
\[
x'=\frac{x}{\alpha x+\beta y+\gamma},
\qquad
 y'=\frac{y}{\alpha x+\beta y+\gamma},
\]
and the theorem would be proved in the same way.

If the given arc crossed every great circle of the sphere, we would split it into a certain number of smaller arcs, none of which crossed every great circle of the sphere; once the theorem had been proved for each of these smaller arcs in turn, it would also be proved for the whole arc.

\Stmt
\textsc{Theorem VIII.} --- \emph{If AB is an algebraic arc without contact, and if $\mathrm{A}\mathrm{A}_1$ and $\mathrm{B}\mathrm{B}_1$ are two arcs of characteristics, an arc without contact can be drawn from $\mathrm{A}_1$ to $\mathrm{B}_1$.}

\Stmt
Indeed, let
\[
x=\varphi(t),
\qquad
 y=\psi(t)
\]
be the equations of the arc AB, where $\varphi$ and $\psi$ are continuous functions of $t$, with only one value for each value of $t$. Let $\alpha$ and $\beta$ be the values of $t$ corresponding to A and B.

To each value of $t$ there corresponds one characteristic and only one, so that the characteristics $\mathrm{A}\mathrm{A}_1$ and $\mathrm{B}\mathrm{B}_1$ correspond to $\alpha$ and $\beta$. Let $t_0$, $t_1$, $t_2$, \dots{} be the values of $t$ to which there correspond characteristics that go on to pass through a saddle.

\Folio{41}%
Consider the characteristic corresponding to a given value of $t$; let $s$ be the arc of this characteristic measured from the point where it crosses the arc AB. The two values of $s$ and $t$ determine a point on the sphere and form, so to speak, a new system of coordinates. Let
\[
\begin{array}{lll}
t=\alpha, & s=\gamma & \text{the coordinates of } \mathrm{A}_1,\\
t=\beta,  & s=\delta & \text{the coordinates of } \mathrm{B}_1,\\
t=t_0,    & s=s_0    & \text{the coordinates of the saddles,}\\
t=t_1,    & s=s_1,   & \\
\cdots,   & \cdots.&
\end{array}
\]
An equation
\[
s=\mathrm{F}(t).
\]
where $\mathrm{F}$ is a continuous function of $t$ that takes only one value for each value of $t$, represents a continuous arc without contact whenever $t$ is not equal to any of $t_0$, $t_1$, \dots{} and, if $t=t_0$, for example, whenever $s<s_0$.

Now we can always choose $\mathrm{F}$ so that
\[
\begin{array}{ll}
\text{for } t=\alpha, & \mathrm{F}=\gamma,\\
\text{for } t=\beta,  & \mathrm{F}=\delta,\\
\text{for } t=t_0,    & \mathrm{F}<s_0,\\
\text{for } t=t_1,    & \mathrm{F}<s_1,
\end{array}
\]
that is, an arc without contact, and consequently an algebraic arc without contact, can be drawn from $\mathrm{A}_1$ to $\mathrm{B}_1$. \hfill\mbox{Q. E. D.}

\Stmt
\textsc{Theorem IX.} --- \emph{If AB and $\mathrm{A}_1\mathrm{B}_1$ (fig. 5) are two characteristics, and if $\mathrm{A}\mathrm{A}_1$ and $\mathrm{B}\mathrm{B}_1$ are two algebraic arcs that do not intersect AB and $\mathrm{A}_1\mathrm{B}_1$ at any point other than A, B, $\mathrm{A}_1$ or $\mathrm{B}_1$, the numbers of contacts of $\mathrm{A}\mathrm{A}_1$ and $\mathrm{B}\mathrm{B}_1$ have the same parity.}

\Fig{5}

\Folio{42}%
Let $\mathrm{A}'$ be a point close enough to A for the arc $\mathrm{A}\mathrm{A}'$ to be without contact and for the characteristic $\mathrm{A}'\mathrm{B}'$ to go on to intersect $\mathrm{B}\mathrm{B}_1$ at a point $\mathrm{B}'$ such that $\mathrm{B}\mathrm{B}'$ is without contact.

Suppose likewise that $\mathrm{A}'_1\mathrm{B}'_1$ is an arc of a characteristic and that $\mathrm{A}_1\mathrm{A}'_1$, $\mathrm{B}_1\mathrm{B}'_1$ are without contact.

By the preceding theorem, we can draw algebraic arcs $\mathrm{A}\mathrm{B}'$, $\mathrm{A}'_1\mathrm{B}_1$ without contact.

The number of contacts of the algebraic cycle
\[
\mathrm{A}\mathrm{B}'\mathrm{B}_1\mathrm{A}'_1\mathrm{A}
\]
must be even.

Now the characteristics AB, $\mathrm{A}_1\mathrm{B}_1$ touch the cycle at A and at $\mathrm{B}_1$; the characteristics $\mathrm{A}'\mathrm{B}'$, and $\mathrm{A}'_1\mathrm{B}'_1$ cross it at $\mathrm{B}'$ and at $\mathrm{A}'_1$. The four corner points therefore count as an even number of contacts. Thus we have
\[
\begin{aligned}
&\text{number of contacts of } \mathrm{A}\mathrm{B}' + \text{number of contacts of } \mathrm{B}'\mathrm{B}_1\\
&\quad + \text{number of contacts of } \mathrm{B}_1\mathrm{A}'_1 + \text{number of contacts of } \mathrm{A}'_1\mathrm{A} \equiv 0 \pmod 2,
\end{aligned}
\]
or, what amounts to the same thing,
\[
\text{number of contacts of } \mathrm{A}\mathrm{A}_1 + \text{number of contacts of } \mathrm{B}\mathrm{B}_1 \equiv 0 \pmod 2.
\]
\hfill\mbox{Q. E. D.}

\Stmt
\textsc{Theorem X.} --- \emph{If an arc of a characteristic that passes through no singular point is subtended by an arc of a curve, the number of contacts of that arc of the curve is odd.}

\Stmt
Indeed, let $\mathrm{F}=0$ be the equation of the subtending arc. Consider the function $\mathrm{F}$; this function goes, for example, from positive to negative when the point $(x,y)$, as it describes the characteristic, passes through one endpoint of the subtending arc, and from negative to positive when it passes through the other endpoint of this arc. In other words, as the point $(x,y)$ describes the given arc of the characteristic, the function $\mathrm{F}$ goes through an odd number of maxima and minima.

Now these maxima and minima are given by the equation
\[
\varphi=\mathrm{X}\frac{d\mathrm{F}}{dx}+\mathrm{Y}\frac{d\mathrm{F}}{dy}=0;
\]
in other words, the arc of the characteristic intersects the curve $\varphi=0$ in an odd number of points.

\Folio{43}%
Now this curve, which is algebraic, intersects the cycle H formed by the arc of the characteristic and the subtending arc in an even number of points; it therefore intersects the subtending arc in an odd number of points.

The number of contacts of this arc is therefore odd. \hfill\mbox{Q. E. D.}

\Stmt
\emph{Remark I.} --- If the arc of the characteristic passes through a saddle, how must the theorem be modified?

The saddle obviously lies on the curve $\varphi=0$, but it is a maximum or minimum of $\mathrm{F}$ only if the arc of the characteristic has a corner point there.

Indeed, suppose first that there is no corner point. The curves $\mathrm{F}=\mathrm{F}(x_0,y_0)$ and $\varphi=0$ will in general both cross the cycle H; that is, the saddle will be a simple point of intersection of the cycle and $\varphi=0$, without corresponding to a maximum or a minimum of $\mathrm{F}$.

If, on the other hand, there is a corner point, one of the curves $\varphi=0$, $\mathrm{F}=\mathrm{F}(x_0,y_0)$ will cross the cycle H while the other touches it, so that either the saddle will be a simple point of intersection of H and $\varphi=0$ and at the same time a maximum of $\mathrm{F}$, or it will be a double point of H and $\varphi=0$ without being a maximum of $\mathrm{F}$.

Thus, if the arc of the characteristic passes through a saddle and has no corner point there, the number of contacts of the subtending arc is even.

If the arc of the characteristic passes through a saddle and has a corner point there, the number of these contacts is odd.

\Stmt
\emph{Remark II.} --- We could prove in the same way that if an arc of a characteristic passes through no singular point, any arc of a curve that supertends it has an even number of contacts.

\emph{Contacts of topographic systems.} --- If we consider an algebraic topographic system, the contacts of this system will form an algebraic curve.

We will distinguish between interior and exterior contacts of the topographic system, according as the characteristic passing through such a contact stays inside or outside, near the contact, the cycle of the topographic system that it touches.

The curve of contacts will thus be divided into a certain number of arcs, the arcs of interior contacts and those of exterior contacts.

\Folio{44}%
These
arcs will be separated:

\begin{enumerate}[label=\arabic*\textsuperscript{o}] \item By the singular points; \item By the points where the curve of contacts touches one of the cycles of the topographic system. \end{enumerate}

\ornament
\Unit{ch5}
 \ChapHead{CHAPTER V.}{THEORY OF CONSEQUENTS.}

\emph{Fundamental convention.} --- Take any \emph{half-characteristic}; we will extend it indefinitely if we can do so without meeting a singular point; if, on the other hand, in following the half-characteristic we reach a node, we will stop it at the node; if we reach a saddle, three paths will open before us when we try to go on following the characteristic, the first straight along the path we have followed up to then, the other two to the right and to the left; we agree to take one of the paths to the right or left, \emph{never} taking the one directly ahead. For example, we will count OB or OD (\textit{fig.} 6), and not OC, as the continuation of AO.

\Fig{6}

In this way we can say that near a saddle there are four characteristics stuck together, sharing a branch two at a time: these are the characteristics AOB, BOC, COD, DOA.

\Stmt
\emph{Definition of consequents.} --- Let
\[
x=\varphi(t),\qquad y=\psi(t)
\]
\Folio{45}%
be an algebraic arc without contact; $\varphi$ and $\psi$ are algebraic functions of $t$ and have only one value for each value of $t$. The endpoints of the arc will correspond to the values of $t$,
\[
t=\alpha,\qquad t=\beta.
\]

Such an arc, without contact, will have two sides that we will call its right and left; in fact, a point \emph{infinitesimally close to the arc} AB can be to the right or to the left of that arc. For example, the point $m$ will be to the left of the arc AB (\textit{fig.} 7), and the point $m'$ to the right of the arc AB, because we cannot go from one to the other without crossing the arc AB, moving a finite distance from the arc, or passing through a circle of infinitesimal radius drawn with A or B as its center.

\Fig{7}

With this in place, take any point $\mathrm{M}_0$ of the arc AB (\textit{fig.} 8); two \emph{half-characteristics} start from this point, one to the left of the arc AB and the other to the right; let us take the one on the left.

\Fig{8}

Several cases can arise: \begin{enumerate}[label=\arabic*\textsuperscript{o}] \item This half-characteristic can be extended indefinitely without meeting the arc AB again. \item This half-characteristic ends by winding around a focus before meeting the arc AB again. \item
\Folio{46}%
It ends at a node, where, by the fundamental convention, we must stop it, and it does so before meeting the arc AB again. \end{enumerate}

In these first three cases, we will say that \emph{the point $\mathrm{M}_0$ has no consequent.}

\begin{enumerate}[label=\arabic*\textsuperscript{o},start=4] \item The half-characteristic goes on to meet the arc AB at $\mathrm{M}_1$ before passing through a singular point. We will then say that \emph{the point $\mathrm{M}_1$ is the consequent of the point $\mathrm{M}_0$.} \item The half-characteristic ends at a saddle before it has met the arc AB again. In this case, by the fundamental convention, we must turn either right or left, and either path may or may not lead us to meet the arc AB again. The point $\mathrm{M}_0$ can then have $0$, $1$, or $2$ consequents. \end{enumerate}

Finally, the half-characteristic may meet two saddles or more, and in that case the point $\mathrm{M}_0$ could have more than two consequents.

If, starting at the point $\mathrm{M}_0$, we had taken the half-characteristic on the right instead of the one on the left, we might have reached a point $\mathrm{M}'$ on the arc AB.

\emph{This point $\mathrm{M}'$ will be called the antecedent of the point $\mathrm{M}_0$.}

Under these conditions, the point $\mathrm{M}_0$ will itself be the antecedent of its consequent $\mathrm{M}_1$.

If $t_0$ and $t_1$ are the values of $t$ corresponding to $\mathrm{M}_0$ and $\mathrm{M}_1$, the \emph{law of consequence} will be the relation linking $t_0$ to $t_1$.

\Stmt
\textsc{Theorem XI.} --- \emph{If $t_0=t_1$, the characteristic is a cycle. If $t_0\lessgtr t_1$, the characteristic is a spiral.}

\Stmt
Indeed, the first part of the statement is really a tautology. The second is easily proved as follows:

Note first that the arc $\mathrm{M}_0\mathrm{D}\mathrm{M}_1$ (\textit{fig.} 9) \emph{supertends} the arc $\mathrm{M}_0\mathrm{C}\mathrm{M}_1$ of the characteristic, for it is \emph{without contact}.

Moreover, this arc $\mathrm{M}_0\mathrm{D}\mathrm{M}_1$ cannot meet the characteristic at any point other than $\mathrm{M}_0$ and $\mathrm{M}_1$. For arcs such as $\mathrm{M}_1\mathrm{F}\mathrm{M}_2$, $\mathrm{M}_0\mathrm{H}\mathrm{M}_3$ would be \emph{subtended} by the arcs $\mathrm{M}_1\mathrm{M}_2$, $\mathrm{M}_0\mathrm{M}_3$, which is impossible, since these arcs are supposed to be \emph{without contact}.

\Fig{9}

\Folio{47}%
With this in place, through the point $\mathrm{N}_0$, infinitesimally close to $\mathrm{M}_0$ and to its left, we can draw an arc of a characteristic $\mathrm{N}_0\mathrm{E}\mathrm{N}_1$ that will meet the arc $\mathrm{M}_0\mathrm{M}_1$ at a point $\mathrm{N}_1$ infinitesimally close to $\mathrm{M}_1$ and to its left, for it could not pass to the right without crossing the characteristic $\mathrm{M}_0\mathrm{C}\mathrm{M}_1$, which is impossible.

The cycle $\mathrm{N}_1\mathrm{M}_0\mathrm{N}_0\mathrm{E}\mathrm{N}_1$ therefore meets the characteristic $\mathrm{M}_0\mathrm{C}\mathrm{M}_1$ at only one point, namely $\mathrm{M}_0$. Thus this characteristic is a spiral. \hfill\mbox{Q. E. D.}

\Stmt
\textsc{Theorem XII.} --- \emph{Every characteristic that does not end at a node is a cycle or a spiral.}

\Stmt
Indeed, if this characteristic does not meet any algebraic cycle in infinitely many points, it is a cycle, by Theorem I.

If, on the other hand, it meets an algebraic cycle in infinitely many points, then, since this cycle consists of a finite number of arcs without contact, it will meet one of these arcs and have contact at more than one point\Slp{h47a}; that is, one of the points of intersection will have a consequent.

If it coincides with its consequent, the characteristic is a cycle; if it does not coincide with its consequent, the characteristic is a spiral, by Theorem XI.

This proves the theorem.

\Stmt
\textsc{Theorem XIII.} --- \emph{If $\mathrm{M}_0$ does not correspond to a characteristic passing through a saddle, and if it has a consequent $\mathrm{M}_1$; if $t_1=\varphi_1(t_0)$ is the law of
\Folio{48}%
consequence, the function $\varphi_1$ is holomorphic for values of $t_0$ close to the value corresponding to $\mathrm{M}_0$.}

\Stmt
Indeed, we supposed at the outset that if
\[
x=\varphi(t),\qquad y=\psi(t)
\]
are the equations of the arc without contact, $\varphi$ and $\psi$ are holomorphic functions of $t$ near the value of $t$ corresponding to $\mathrm{M}_0$, and also near the value corresponding to $\mathrm{M}_1$.

Suppose we look for an integral of the partial differential equation
\[
\mathrm{X}\frac{dz}{dx}+\mathrm{Y}\frac{dz}{dy}=0,
\]
subject to the condition that it reduce identically to $t_0$ when we set
\[
x=\varphi(t_0),\qquad y=\psi(t_0).
\]

This integral represents a surface that passes through the skew curve
\[
x=\varphi(z),\qquad y=\psi(z).
\]

Near the point $\mathrm{M}_0$, this integral is holomorphic in $x$ and $y$, for the arc
\[
x=\varphi(t_0),\qquad y=\psi(t_0)
\]
does not touch a characteristic.

It will likewise be holomorphic in $x$ and $y$ all along the characteristic passing through the point $\mathrm{M}_0$, unless this characteristic passes through a singular point. Now we have supposed that this characteristic goes on to pass through the point $\mathrm{M}_1$ without meeting any singular point. Near the point $\mathrm{M}_1$, then, $z$ is a holomorphic function of $x$ and $y$; and if we set
\[
x=\varphi(t_1),\qquad y=\psi(t_1),
\]
$z$ becomes a holomorphic function of $t_1$ near the value of $t_1$ corresponding to $\mathrm{M}_1$.

Now $z$ is nothing other than $t_0$. Thus $t_0$ is a holomorphic function of $t_1$. We could prove in exactly the same way that $t_1$ is a holomorphic function of $t_0$ near the value of $t_0$ corresponding to $\mathrm{M}_0$.

\Stmt
\emph{Corollary I.} --- The function $t_1=\varphi_1(t_0)$, expressing the law of consequence,
\Folio{49}%
can be discontinuous only at values of $t_0$ corresponding to characteristics passing through saddles.

\Stmt
\emph{Corollary II.} --- If we divide the arc without contact AB into smaller arcs such that either all the points of each arc have a consequent or none of them do, the endpoints of these smaller arcs will be points that have an endpoint of the arc without contact AB as their consequent, or that correspond to characteristics passing through saddles.

\Stmt
\emph{Corollary III.} --- If the endpoints of the arc without contact correspond to the values
\[
t=\alpha,
\qquad
 t=\beta;
\]
if there is no value of $t$ such that
\[
\alpha<t<\beta,
\]
for which the corresponding characteristic passes through a saddle;

if, for every value of $t$ such that (with $\alpha_1$ and $\beta_1$ given constants)
\[
\alpha<\alpha_1<t<\beta_1<\beta,
\]
the corresponding characteristic is a cycle;

then the characteristics corresponding to \emph{any} value of $t$ between $\alpha$ and $\beta$ are \emph{all} cycles.

\Stmt
\textsc{Theorem XIV.} --- \emph{The value of $\dfrac{dt_1}{dt_0}$ is always positive.}

\Stmt
Indeed, let AB be the arc without contact (\textit{fig.} 10), and let $\mathrm{M}_0\mathrm{M}_1$ be a characteristic,

\Fig{10}
\noindent and let $\mathrm{N}_0$ be a point infinitesimally close to $\mathrm{M}_0$ and to its right. Let $\mathrm{N}_0\mathrm{N}_1$ be the characteristic passing through this point. The point $\mathrm{N}_1$ is infinitesimally close to $\mathrm{M}_1$;
\Folio{50}%
I say that it is to the right of this point. For if it were to the left, the characteristic $\mathrm{N}_0\mathrm{N}_1$ would have to leave the cycle $\mathrm{M}_0\mathrm{H}\mathrm{M}_1\mathrm{N}_0\mathrm{M}_0$ when extended beyond $\mathrm{N}_1$; that is, the arc of the characteristic $\mathrm{N}_0\mathrm{N}_1$ would have to be subtended by the arc $\mathrm{N}_0\mathrm{N}_1$, which is impossible, since this arc is without contact.

\emph{Study of the curve of consequence.} --- If we take the quantities $t_0$ and $t_1$ as the coordinates of a point, the law of consequence
\[
t_1=\varphi_1(t_0)
\]
represents a curve. This curve lies wholly in the square
\[
\begin{array}{ll}
t_0=\alpha, & t_1=\alpha,\\
t_0=\beta, & t_1=\beta.
\end{array}
\]

\Stmt
\emph{First case.} --- No value of $t$ between $\alpha$ and $\beta$ corresponds to a characteristic that goes on to pass through a saddle.

In this case, the curve of consequence is continuous; it meets lines parallel to the axes at only one point; as we follow the curve in a suitable direction, we move continually away from both axes.

That is, if KLCD is the square (\textit{fig.} 11)
\[
\begin{array}{ll}
t_0=\alpha, & t_1=\alpha,\\
t_0=\beta, & t_1=\beta,
\end{array}
\]
the curve takes forms such as
\[
\mathrm{AB},\quad \mathrm{CD},\quad \mathrm{EF},\quad \mathrm{GH}.
\]

\Fig{11}

It takes the form CD when the values $\alpha$ and $\beta$ of $t_0$ correspond to cycles, while no value of $t_0$ between $\alpha$ and $\beta$ corresponds to a cycle.

\Stmt
\Folio{51}%
\emph{Second case.} --- Suppose that to certain values $\gamma_0$, $\gamma'_0$, \ldots{} of $t_0$ between $\alpha$ and $\beta$ there correspond characteristics that go on to pass through a saddle;

suppose, moreover, that the values $\alpha$ and $\beta$ correspond to cycles, and that no intermediate value corresponds to a cycle:

Four branches of characteristics issue from every saddle; some of these branches go on to meet the given arc without contact; others do not.

Suppose first that all the branches that go on to meet the given arc without contact issue from one and the same saddle:

1\textsuperscript{o} It is impossible for the four branches issuing from the same saddle all to go on to meet the arc without contact. Indeed, let AB (\textit{fig.} 12) be the given arc without contact

\Fig{12}
\noindent and let C be the given saddle; let $\mathrm{C}\mathrm{M}_0$, $\mathrm{C}\mathrm{M}_1$, $\mathrm{C}\mathrm{N}_0$, $\mathrm{C}\mathrm{N}_1$ be the four branches of characteristics issuing from this saddle, so that $\mathrm{M}_1\mathrm{C}\mathrm{M}_0$, $\mathrm{N}_1\mathrm{C}\mathrm{N}_0$ do not form corner points.

By Theorem X, Remark I, the part $\mathrm{M}_0\mathrm{M}_1$ of the arc AB subtends the characteristic $\mathrm{M}_0\mathrm{C}\mathrm{M}_1$.

The two arcs $\mathrm{A}\mathrm{M}_0$, $\mathrm{M}_1\mathrm{B}$ are therefore on the same side of the cycle $\mathrm{M}_0\mathrm{M}_1\mathrm{C}\mathrm{M}_0$; let us call this side of the cycle \emph{the exterior of the cycle}. Of the two branches $\mathrm{C}\mathrm{N}_0$, $\mathrm{C}\mathrm{N}_1$, one lies outside and the other inside the cycle $\mathrm{M}_0\mathrm{M}_1\mathrm{C}\mathrm{M}_0$. Let $\mathrm{C}\mathrm{N}_1$ be the one inside; it could meet the arc AB only between $\mathrm{M}_0$ and $\mathrm{M}_1$ and on the same side as the branches $\mathrm{C}\mathrm{M}_0$, $\mathrm{C}\mathrm{M}_1$, so that the algebraic arc $\mathrm{M}_1\mathrm{N}_1$ would subtend the arc of the characteristic $\mathrm{M}_1\mathrm{C}\mathrm{N}_1$, which is impossible by Theorem X.

\Stmt
\emph{Remark I.} --- The hypothesis we made at the outset is therefore absurd. \hfill\mbox{Q. E. D.}

2\textsuperscript{o} It may happen that three of the branches issuing from the same saddle go on to
\Folio{52}%
meet the arc without contact. In that case, either there is a point with two consequents, and the points between these two consequents have no antecedent; or there is a point with two antecedents, and the points between these two antecedents have no consequent.

The curve of consequence thus takes either the form CHFD or the form CABD (\textit{fig.} 13).

\Fig{13}

3\textsuperscript{o} It cannot happen that just two or just one of the branches issuing from the same saddle go on to meet the arc without contact.

Indeed, suppose first that there are two branches of characteristics $\mathrm{C}\mathrm{M}_0$ and $\mathrm{C}\mathrm{M}_1$ that meet AB, and that $\mathrm{M}_0\mathrm{C}\mathrm{M}_1$ (\textit{fig.} 14) has a corner point

\Fig{14}
\noindent at C. A point infinitesimally close to $\mathrm{M}_0$ will have a consequent if it is to the right of $\mathrm{M}_0$, and will have none if it is to the left. Thus, by Corollary II of Theorem XIII, the points of the arc $\mathrm{M}_0\mathrm{A}$ will have no consequent. A point infinitesimally close to A would therefore have no consequent, which is absurd since A is its own consequent. Likewise, if we supposed that $\mathrm{M}_1\mathrm{C}\mathrm{M}_0$ has no corner point, or that $\mathrm{C}\mathrm{M}_1$ does not meet the arc AB, we would reach the absurd conclusion that a point infinitesimally close to A has no consequent. The hypotheses made at the outset are therefore equally absurd. \hfill\mbox{Q. E. D.}

\Folio{53}%
We will not examine in detail the cases where the branches of characteristics that go on to meet the arc without contact issue from several different saddles. We would discuss them on the same principles; it would only take longer. Let us give just a few examples of possible combinations\Slp{h53a}.

1\textsuperscript{o} \emph{Curve} CABD (\emph{fig}. 15). --- The arc without contact is met by two

\Fig{15}
\noindent branches of characteristics issuing from a first saddle $\lambda$ and by two branches issuing from a second saddle $\mu$. Each of these two systems of two branches of characteristics has a corner point, one at $\lambda$, the other at $\mu$.

If we let $t_0$ vary from $\alpha$ to the value corresponding to the point A and to the characteristic passing through $\lambda$, there is a consequent; then, as $t_0$ varies from the value corresponding to the point A to the one corresponding to the point B and the characteristic passing through $\mu$, there is no longer a consequent; and there is one again when $t_0$ varies from the value corresponding to B to $\beta$.

\ornament
\Unit{ch6}
 \ChapHead{CHAPTER VI.}{THEORY OF LIMIT CYCLES.}

From what we have seen above, characteristics can be divided into four categories: \begin{enumerate}[label=\arabic*\textsuperscript{o}] \item Cycles; \item
\Folio{54}%
Spirals that can be followed indefinitely in both directions without ending at a node or winding around a focus, and without returning to the starting point; \item Characteristics that can be followed indefinitely in one direction without meeting a node or approaching a focus, but that in the other direction end at a node or approach a focus indefinitely; \item Those that end at a node or a focus in both directions. \end{enumerate}

On the same principles, \emph{half-characteristics} fall into four categories: \begin{enumerate}[label=\arabic*\textsuperscript{o}] \item Cycles; \item Half-spirals that we follow along an infinite arc without reaching a node or a focus and without returning to the starting point; \item Half-characteristics that end at a node; \item Those that wind indefinitely around a focus. \end{enumerate}

By Theorem I, half-characteristics of the second category meet certain algebraic cycles, and consequently certain algebraic arcs without contact, in infinitely many points.

Let AB be one of these algebraic arcs without contact.

Let $\mathrm{M}_0$ (\emph{fig}. 16) be the point from which the half-characteristic under consideration starts.

\Fig{16}

Let $\mathrm{M}_1$ be the consequent of $\mathrm{M}_0$, and suppose that $\mathrm{M}_1$ is to the right of $\mathrm{M}_0$.

Let $\mathrm{M}_2$ be the consequent of $\mathrm{M}_1$, $\mathrm{M}_3$ that of $\mathrm{M}_2$, and so on; $\mathrm{M}_2$ will be to the right of $\mathrm{M}_1$, $\mathrm{M}_3$ will be to the right of $\mathrm{M}_2$, and so on.

In general, $\mathrm{M}_{n+1}$ will be to the right of $\mathrm{M}_n$, and since, however large $n$ may be, $\mathrm{M}_n$ is always on the arc AB, $\mathrm{M}_n$ will tend to a limit as $n$ increases indefinitely. Let H be this limit.

\Folio{55}%
The consequent of $\mathrm{M}_n$, when $n$ is infinitely large, is infinitesimally close to $\mathrm{M}_n$. Thus H is its own consequent; thus the characteristic passing through H is a cycle; we will call it the \emph{limit cycle} of the given half-characteristic. We can follow a long enough arc on the characteristic passing through $\mathrm{M}_0$ to get as close as we like to the point H.

Let HK be an arc of the characteristic passing through the point H. Let CD be an algebraic arc passing through K.

We can take $n$ large enough for the arc of the characteristic issuing from $\mathrm{M}_n$ to go on to meet CD.

Suppose, for example, that the arc issuing from $\mathrm{M}_2$ goes on to meet CD at $\mathrm{N}_2$. The arc issuing from $\mathrm{M}_3$ will go on to meet CD at $\mathrm{N}_3$, ... the arc issuing from $\mathrm{M}_n$, at a point $\mathrm{N}_n$.

$\mathrm{N}_3$ will be to the right of $\mathrm{N}_2$, ..., $\mathrm{N}_{n+1}$ will be to the right of $\mathrm{N}_n$. Thus the given half-characteristic will meet CD in infinitely many points $\mathrm{N}_2$, $\mathrm{N}_3$, ..., $\mathrm{N}_n$, and $\mathrm{N}_n$ will tend to K as $n$ increases indefinitely.

To sum up, every half-characteristic of the second category has a limit cycle.

Any algebraic arc, however small, that crosses this cycle crosses the half-characteristic in infinitely many points.

We can find a point of the half-characteristic as close as we like to any point of its limit cycle.

Let AB (\emph{fig}. 17) be an algebraic arc without contact. Suppose that to no

\Fig{17}
\noindent point M between A and B there corresponds a characteristic that goes on to pass through a saddle; that to the point $\mathrm{M}_0$ there corresponds a limit cycle, and that to no point M other than $\mathrm{M}_0$ between A and B there corresponds a limit cycle. Every characteristic that meets AB will have as its limit cycle the cycle passing through $\mathrm{M}_0$.

If we consider a limit cycle C (\emph{fig}. 18) that does not pass through a saddle and that passes through a point $\mathrm{M}_0$, we can draw through $\mathrm{M}_0$ an algebraic arc AB small enough to be without contact and to have no point between A and $\mathrm{M}_0$ or between $\mathrm{M}_0$ and B that corresponds to a characteristic passing through a saddle or to a limit cycle. All the characteristics that meet AB then have C
\Folio{56}%
as their limit cycle, so that C is the limit cycle of two families of characteristics, one inside the cycle and the other outside.

Let us see what happens when C goes on to pass through a saddle.

\Fig{18}

Let H be the saddle, and HA, HB, HC, HD the four branches of characteristics issuing from it. Suppose that two of these branches, HA and HB for example, go on to meet at the same point M so as to form a cycle HAMBH; this cycle will always be a limit cycle of curves such as $\alpha\alpha$; we can see this by looking at the figure (\emph{fig}. 19).

\Fig{19}

Take, on the other hand, the curve $\beta\beta$; it is easy to see that if the branches HC, HD do not go on to meet at the same point N, the cycle HAMBH is not a limit cycle of $\beta\beta$.

If, on the other hand, HC and HD go on to meet at N, $\beta\beta$ has as its limit cycle the polycycle
\[
\mathrm{HAMBHDNCH}.
\]

\Stmt
\Folio{57}%
\textsc{Theorem XV.} --- \emph{Inside and outside any limit cycle there is always at least one focus or node.}

\Stmt
To prove this theorem, we are going to call the points where a cycle touches one of the great circles $x=\mathrm{const.}$ the \emph{tangencies of the cycle}.

The tangencies will be direct if, near the point of contact, the tangent great circle stays outside the cycle. They will be inverse in the opposite case.

We will then prove the following two lemmas:

\Stmt
\textsc{Lemma I.} --- \emph{If the points of intersection of the equator with the great circle $x=0$, which we will call $m$, $m'$, are both outside a cycle, the number of direct tangencies of this cycle exceeds the number of its inverse tangencies by 2.}

\Stmt
If the points $m$, $m'$ are both inside the cycle, this excess is $-2$.

If one of the points $m$, $m'$ is outside and the other inside, this excess is 0.

Indeed, we can pass from any cycle A to any other cycle B by continuous deformation; that is, by passing from the cycle A to a cycle A$'$ that differs infinitesimally from it, and then through a series of cycles C that differ infinitesimally from one another, we will reach a cycle B$'$ that differs infinitesimally from B.

In these successive deformations, a direct tangency will never turn into an inverse tangency, nor an inverse tangency into a direct tangency, for this could happen only if one of the great circles $x=\mathrm{const.}$ came to osculate one of the cycles; in that case, two tangencies, one direct and the other inverse, would have come to coincide, and they would in general disappear for one of the cycles infinitesimally close to C.

The excess we are to calculate in this lemma can change under these continuous deformations of the cycle only if two of the tangencies come to coincide and then disappear. Now this can happen in two cases:

1\textsuperscript{o} When one of the cycles C comes to pass through one of the points $m$, $m'$; but we will suppose: 1\textsuperscript{o} that the points $m$, $m'$ are both inside A and both inside B; 2\textsuperscript{o} or that the points $m$, $m'$ are both outside
\Folio{58}%
A and outside B; 3\textsuperscript{o} or that $m$ is outside A and B while $m'$ is inside both cycles; and consequently we can always choose the series of cycles C that take us from the cycle A to the cycle B in such a way that none of the cycles C passes through either $m$ or $m'$.

2\textsuperscript{o} It can also happen if one of the cycles C comes to osculate one of the circles $x=\mathrm{const.}$ But in this case it is a direct tangency and an inverse tangency that coincide and disappear. The excess we are to calculate is therefore unchanged.

This excess is therefore the same for A and B.

But suppose that A is any convex cycle and B is the given cycle.

The excess in question will be 2 for A if $m$ and $m'$ are outside A; it will be $-2$ if they are both inside, and 0 if one is inside and the other outside.

The excess in question will therefore be 2, $-2$, and 0 for B under the same conditions.

This proves the lemma.

\Stmt
\textsc{Lemma II.} --- \emph{If we go around a cycle so as to keep the interior always on our left and observe how the slope $\frac{dy}{dx}$ varies, we will see that at each direct tangency $\frac{dy}{dx}$ jumps from $+\infty$ to $-\infty$ if we are in the first hemisphere, and from $-\infty$ to $+\infty$ if we are in the second hemisphere, and that the reverse holds for inverse tangencies.}

\emph{Proof of the theorem.} --- Suppose first that the limit cycle under consideration is such that the two points $m$ and $m'$ lie on the same side of it, which we will call the \emph{exterior of the cycle}.

Let:

$\nu$ be the number of nodes and foci inside the cycle;

$\nu'$ be the number of nodes and foci outside the cycle;

$\gamma$ and $\gamma'$ be the numbers of saddles inside and outside the cycle.

We have
\[
\nu+\nu'-\gamma-\gamma'=2.
\]

The cycle crosses the equator at a certain number of points, in such a way
\Folio{59}%
that we can split it into a certain number of smaller cycles, some lying wholly in the first hemisphere, others wholly in the second, and formed from arcs of the original cycle and arcs of the equator.

To fix ideas, suppose the given cycle is the cycle ALDKCGBHA, which crosses the equator at the points A, B, C, D (\emph{fig}. 20). The cycle splits

\Fig{20}
\noindent into three smaller cycles:
\[
\mathrm{AEBHA},\qquad \mathrm{CFDKC},\qquad \mathrm{CGBEALDFC}.
\]

Now by Theorem IV we have
\[
-(\nu-\gamma)=\operatorname{ind.}\mathrm{AEBHA}+\operatorname{ind.}\mathrm{CFDKC}+\operatorname{ind.}\mathrm{CGBEALDFC}.
\]

Let $\alpha$, $\alpha'$, $\alpha''$, $\alpha'''$ now be the numbers of direct tangencies of the arcs AHB, CKD, CGB, ALD; let $\beta$, $\beta'$, $\beta''$, $\beta'''$ be the numbers of their inverse tangencies; let $\lambda$ and $\lambda'$ be the numbers of times $\frac{\mathrm{Y}}{\mathrm{X}}$ jumps from $-\infty$ to $+\infty$ as we traverse the arcs AEB and CFD; let $\mu$ and $\mu'$ be the numbers of times $\frac{\mathrm{Y}}{\mathrm{X}}$ jumps from $+\infty$ to $-\infty$ as we traverse the arcs AEB and CFD. By Lemma II, and noting that all along the given cycle we have
\[
\frac{dy}{dx}=\frac{\mathrm{Y}}{\mathrm{X}},
\]
we have
\[
\begin{aligned}
2\operatorname{ind.}\mathrm{AEBHA}&=-\alpha+\lambda-\mu+\beta,\\
2\operatorname{ind.}\mathrm{CFDKC}&=-\alpha'+\lambda'-\mu'+\beta',\\
2\operatorname{ind.}\mathrm{CGBEALDFC}&=-\alpha''-\alpha'''+\beta''+\beta'''-\lambda-\lambda'+\mu+\mu'.
\end{aligned}
\]
hence
\[
-(2\nu-2\gamma)=\beta+\beta'+\beta''+\beta'''-\alpha-\alpha'-\alpha''-\alpha''',
\]
\Folio{60}%
or, by Lemma I,
\[
-(2\nu-2\gamma)=-2,\qquad \nu-\gamma=1.
\]
We therefore also have
\[
\nu'-\gamma'=1,
\]
hence
\[
\nu>0,\qquad \nu'>0.
\]
\hfill\mbox{Q. E. D.}

In cases where the points $m$, $m'$ lie on opposite sides of the cycle, the difficulty is easy to get around. Indeed, we can always find on the sphere two diametrically opposite points on the same side of the cycle, and a change of variables is enough to bring us back to the preceding case.

If we cannot find on the sphere two diametrically opposite points on the same side of the cycle, it is because the points of the cycle are diametrically opposite in pairs, that is, the cycle is symmetric about the center of the sphere, and then the theorem is obvious in itself.

\Stmt
\textsc{Theorem XVI.} --- \emph{An algebraic cycle that passes through all the nodes and all the foci meets every limit cycle.}

\Stmt
Indeed, take any limit cycle C; it has certain nodes and certain foci inside it, and certain nodes and certain foci outside it.

Thus there are points of the given algebraic cycle outside C and others inside, that is, the given algebraic cycle meets C. \hfill\mbox{Q. E. D.}

\Stmt
\emph{Corollary.} --- Every algebraic cycle that passes through all the nodes and all the foci meets every characteristic.

\Stmt
\textsc{Theorem XVII.} --- \emph{There are finitely many limit cycles, provided none of them passes through a saddle.}

\Stmt
Indeed, let us draw an algebraic cycle C through all the nodes and all the foci. Let
\[
x=\varphi(t),\qquad y=\psi(t)
\]
be the equations of this cycle C.

Since this cycle C meets every limit cycle, it would have infinitely many points of intersection with the limit cycles if there were infinitely many of them. There would therefore be a point of this cycle C about which these points of intersection
\Folio{61}%
would be infinitely close together; that is, if
\[
t_1=\varphi_1(t_0)
\]
is the law of consequence of a certain arc without contact of the cycle C, there will be a certain value $\tau$ of $t_0$ such that, as $t_0$ varies from $\tau-\varepsilon$ to $\tau+\varepsilon$, $t_1$ becomes equal to $t_0$ infinitely many times.

But if $\tau$ does not correspond to a characteristic passing through a saddle, $\varphi_1(t_0)$ is holomorphic at $t_0=\tau$, and we therefore cannot have (as $t_0$ varies from $\tau-\varepsilon$ to $\tau+\varepsilon$) infinitely many instances of
\[
t_0=\varphi_1(t_0).
\]

Nor can this happen if $\tau$ does not correspond to a limit cycle.

Thus there can be infinitely many limit cycles only if one of them goes on to pass through a saddle.

\emph{Theory of limit annuli.} --- Once more, let C be an algebraic cycle passing through all the nodes and all the foci. We can cut out of it a certain number of arcs without contact containing all the points corresponding to limit cycles and none of the points corresponding to characteristics passing through saddles.

Let $t_1=\varphi(t_0)$ be the law of consequence for one of these arcs, and suppose we let $t_0$ vary from $\alpha$ to $\beta$, and that the points $t_0=\alpha$, $t_0=\beta$ have the two

\Fig{21}
\noindent consequents $t_1=\alpha'$, $t_1=\beta'$. Let $\mathrm{A}_1$ be the point of the arc without contact that corresponds to $t_0=\tau$. Suppose we take the point on the sphere that lies on the characteristic passing through $\mathrm{A}_1$ and is separated from $\mathrm{A}_1$ by an arc $s$ of the characteristic, and let a point in the plane correspond to it with
coordinates $s$ and $\tau$ (\emph{fig}. 21).

\Folio{62}%
To the arc without contact there will correspond:

1\textsuperscript{o} The segment of the line $s=0$ between the points
\[
\tau=\alpha,\qquad \tau=\beta,\qquad \text{say}\quad \mathrm{AB}\ (\textit{fig.}\ 21);
\]

2\textsuperscript{o} A certain arc CD defined by the equation
\[
s=\lambda(\tau),
\]
where $\lambda(\tau)$ is the length we must travel along the characteristic passing through $\mathrm{A}_1$ before meeting the arc without contact again.

Any point of the arc without contact will be represented by a point $\mathrm{B}_i$ of the segment AB and by a point $\mathrm{D}_i$ of the arc CD. Any arc going from $\mathrm{D}_i$ to $\mathrm{B}_i$ represents a cycle; this cycle will be without contact if the arc $\mathrm{D}_i\mathrm{B}_i$ is not tangent to any of the lines $\tau=\mathrm{const.}$

Now it is clear that we can join A to C and B to D by straight lines, then thread the curvilinear quadrilateral ABCD with arcs that are not tangent to any of the lines $\tau=\mathrm{const.}$ and do not intersect at any point.

\Stmt
\emph{Consequence.} --- Around any limit cycle there is an annular region bounded by two cycles without contact, which we will call \emph{boundary cycles}, and threaded with cycles without contact that do not intersect at any point.

These annular regions will be called \emph{limit annuli} and will be finite in number.

Around nodes and foci, too, we can draw a series of cycles without contact, each enclosing the next, so that nodes and foci also have their limit annuli.

We have implicitly supposed that no limit cycle passes through a saddle, for on the algebraic cycle C we considered arcs containing all the points that correspond to limit cycles and none of the points that correspond to characteristics passing through saddles.

Suppose now that a limit cycle goes on to pass through a saddle; we know that two cases can arise:

1\textsuperscript{o} Such a characteristic is a limit cycle only of characteristics close enough to it and lying inside the cycle (see \emph{fig}. 19). In this case we will cut out of the cycle C an arc without contact ending
\Folio{63}%
at the point corresponding to the limit cycle that passes through a saddle and containing no other point corresponding to a characteristic passing through a saddle; then, reasoning as in the general case, we will see that the cycle passing through a saddle also has a limit annulus, but is itself the boundary cycle of that annulus.

2\textsuperscript{o} The cycles HAMBH, HCNDH (\emph{fig}. 19) are limit cycles of characteristics lying inside these cycles, while the polycycle HAMBHDNCH is the limit cycle of the characteristics outside.

Reasoning as in the first special case, we would see that each of these three cycles has a limit annulus, of which it is itself the boundary cycle; so that when set side by side these three limit annuli form a single annular region.

\emph{Interannular regions.} --- The boundary cycles divide the sphere into two kinds of regions: 1\textsuperscript{o} the limit annuli we have just studied; 2\textsuperscript{o} the interannular regions.

A moving point traveling along a characteristic at a uniform speed and starting from a point in an interannular region will, after a finite time, cross a boundary cycle and enter a limit annulus.

\Fig{22}

For the interannular regions contain neither a node nor a focus nor any point of a limit cycle.

I say that the interannular regions, like the limit annuli, are threaded with cycles without contact. Indeed, to fix ideas, suppose
\Folio{64}%
that an interannular region is bounded by three boundary cycles A, B, C and divided into two parts, the first threaded with characteristics going from A to B, the second with characteristics going from A to C. The two parts of the region must be separated by a characteristic that goes on to pass through a saddle D (\emph{fig}. 22). Let $\alpha \mathrm{D}$, $\alpha'\mathrm{D}$, $\beta \mathrm{D}$, $\beta'\mathrm{D}$ be the four branches of characteristics issuing from D.

Let $\tau$ be any parameter defining a point $\lambda_1$ of the cycle A. Let $(x,y)$ be a point on a characteristic issuing from $\lambda_1$, and $s$ the arc of the characteristic separating $(x,y)$ from $\lambda_1$. Let us represent the point $(x,y)$ of the sphere by the point of the plane whose coordinates are $s$ and $\tau$. The straight line $\mathrm{A}_1\mathrm{C}_1\mathrm{B}_1$ ($s=0$) (\emph{fig}. 23)

\Fig{23}
\noindent will represent the cycle A; $\mathrm{A}_1$ and $\mathrm{B}_1$ will represent the point $\alpha$; $\mathrm{C}_1$ will represent the point $\alpha'$; the arcs $\mathrm{E}_4\mathrm{E}_3$, $\mathrm{E}_2\mathrm{E}_1$ will represent the cycles B and C, respectively; $\mathrm{D}_1$, $\mathrm{D}_2$, $\mathrm{D}_3$ will represent the point D; $\mathrm{E}_4$ and $\mathrm{E}_3$ will represent $\beta$; $\mathrm{E}_2$ and $\mathrm{E}_1$ will represent $\beta'$. Moreover, we will have
\[
\mathrm{E}_4\mathrm{D}_3=\mathrm{E}_3\mathrm{D}_1,\qquad
\mathrm{E}_2\mathrm{D}_1=\mathrm{E}_1\mathrm{D}_2,\qquad
\mathrm{A}_1\mathrm{D}_3=\mathrm{B}_1\mathrm{D}_2.
\]

The arcs $\alpha\beta\gamma$, $\delta\varepsilon$, $\zeta\theta$, for which we have
\[
\begin{array}{lll}
\mathrm{A}_1\alpha<\mathrm{A}_1\mathrm{D}_3, & \beta\mathrm{C}_1<\mathrm{D}_1\mathrm{C}_1, & \mathrm{A}_1\alpha=\mathrm{B}_1\gamma,\\
 & \varepsilon\mathrm{C}_1>\mathrm{D}_1\mathrm{C}_1, & \varepsilon\mathrm{D}_1=\delta\mathrm{D}_3,\\
 & \zeta\mathrm{C}_1>\mathrm{D}_1\mathrm{C}_1, & \theta\mathrm{D}_2=\zeta\mathrm{D}_1,
\end{array}
\]
represent cycles, and these cycles will be without contact if the arcs $\alpha\beta\gamma$, $\delta\varepsilon$, $\zeta\theta$ have no tangent parallel to the $s$-axis. Now it is clear that we can thread the curvilinear polygon $\mathrm{A}_1\mathrm{B}_1\mathrm{E}_1\mathrm{E}_2\mathrm{E}_3\mathrm{E}_4$ with arcs satisfying this
\Folio{65}%
condition. We can therefore thread the interannular region with cycles without contact, which allows us to state the following theorem:

\Stmt
\textsc{Theorem XVIII.} --- \emph{There is always a topographic system formed of cycles without contact, polycycles without contact, and limit cycles. This topographic system threads the whole surface of the sphere. The bottoms and summits are the nodes and foci of the given equation. The saddles are the saddles of the given equation.}

\Stmt
Knowing this topographic system allows us to discuss completely the shapes assumed by the curves defined by the given differential equation. This will be clearer, moreover, from the examples that follow.

\ornament

\Unit{ch7}
 \ChapHead{CHAPTER VII.}{EXAMPLES OF COMPLETE DISCUSSIONS.}

\emph{First example.} --- Consider the equation (\emph{fig}. 24)
\[
\frac{dy}{xy-1}=\frac{dx}{1-x^2-y^2}.
\]

We may first note that the curves $\mathrm{X}=0$ and $\mathrm{Y}=0$, one of which is
\[
xy=1,
\]
and the other
\[
x^2+y^2=1,
\]
do not meet at any point, either off the equator or on it.

If, moreover, $\mathrm{X}_2$ and $\mathrm{Y}_2$ are the terms of second degree in $\mathrm{X}$ and $\mathrm{Y}$, we have
\[
\mathrm{X}_2=-(x^2+y^2),\qquad \mathrm{Y}_2=xy,
\]
\[
x\mathrm{Y}_2-y\mathrm{X}_2=y(2x^2+y^2).
\]

The expression $x\mathrm{Y}_2-y\mathrm{X}_2$ vanishes only for $y=0$.

Thus the equation has no singular points off the equator, and on the equator itself it has two, at the intersections of the equator with the great circle $y=0$. These are obviously nodes.

Since the equator passes through all the singular points, it meets every limit cycle. But since it is a characteristic and passes through no saddle, it cannot meet any other characteristic except at the two nodes N and N$'$; it therefore meets no limit cycle. Thus
\Folio{66}%
there are no limit cycles, and all the characteristics start at N and end at N$'$.

Figure 24 shows the stereographic projection of the first hemisphere.

\Fig{24}

NBN$'$B$'$ is the equator; NN$'$ are the nodes; NAN$'$ and NA$'$N$'$ are characteristics.

\emph{Second example.} --- Consider the equation (\emph{fig}. 25)
\[
\frac{dy}{5xy-5}=\frac{dx}{x^2+y^2-1}.
\]

Here again the curves $\mathrm{X}=0$ and $\mathrm{Y}=0$ do not meet, but the expression $x\mathrm{Y}_2-y\mathrm{X}_2$ reduces to
\[
y(4x^2-y^2),
\]
so that it vanishes for
\[
y=0,\qquad y=2x,\qquad y=-2x.
\]
This means: \begin{enumerate}[label=\arabic*\textsuperscript{o}] \item That there is no singular point off the equator; \item That there are six singular points on the equator, four of them nodes and two saddles. \end{enumerate}

If we set
\[
x=\frac1z,\qquad y=\frac tz,
\]
\Folio{67}%
the equation becomes
\[
\frac{dz}{z(-1-t^2+z^2)}
=
\frac{dt}{t(4-t^2)-z^2(5-t)}.
\]

Let $t=0$, $t=2$, and $t=-2$ in turn; the coefficient of $z$ in the denominator of $dz$ will always be negative.

\Fig{25}

Consider the derivative of the denominator of $dt$ with respect to $t$; it will be
\[
\begin{array}{ll}
\text{Negative} & \text{for }t=-2,\\
\text{Positive} & \text{for }t=0,\\
\text{Negative} & \text{for }t=2.
\end{array}
\]

Thus the points $z=0$, $t=\pm2$ are nodes; the point $z=t=0$ is a saddle.

The figure again shows the stereographic projection of the first hemisphere: A and B are the two saddles; C, D, E, and F are the four nodes.

The topographic system of cycles without contact has C, D, E, and F as its bottoms and summits, and A and B as its saddles.

Now consider the great circle
\[
x=2.
\]
At no point of this great circle, which projects to GH, do we have
\[
x^2+y^2=1,
\]
or consequently $dx=0$. It is therefore a cycle without contact. Thus if C is a
\Folio{68}%
bottom of the topographic system of cycles without contact, E is also a bottom, while D and F are summits.

The solid lines in the figure then show the topographic system of cycles without contact. Moreover, just as in the first example, one could show that there is no limit cycle.

The characteristics issuing from C will therefore end either at F or at D, and the region occupied by the characteristics going from C to F will be separated from the region occupied by those going from C to D by a characteristic going from C to A.

Thus there is a characteristic going from C to A if there are any going from C to D. In that case there is also one going from D to B.

We are therefore faced with two hypotheses:
\[
\begin{array}{r|c|c}
& \text{\emph{First hypothesis.}} & \text{\emph{Second hypothesis.}}\\[0.2em]
\text{Infinitely many characteristics going}\ldots &
\begin{array}{c}\text{from C to F}\\\text{from C to D}\\\text{from E to D}\end{array}&
\begin{array}{c}\text{from C to F}\\\text{from E to F}\\\text{from E to D}\end{array}\\[1em]
\text{One characteristic going}\ldots &
\begin{array}{c}\text{from C to A}\\\text{from D to B}\end{array}&
\begin{array}{c}\text{from E to A}\\\text{from F to B}\end{array}
\end{array}
\]

To decide between these two hypotheses, note that the arc of the great circle $y=0$ that goes from A to B is an arc without contact. The characteristic issuing from A therefore cannot cross it. It therefore lies entirely in one of the two quarters of the sphere, AOBCGF and AOBDHE.

In the neighborhood of A, the differential equation reads
\[
z\frac{dt}{dz}
=\frac{4t-t^3-5z^2+tz^2}{-1-t^2+z^2}
=-4t+5z^2-5tz^2+5t^3+\varphi_4,
\]
where $\varphi_4$ is a series beginning with terms of fourth degree in $z$ and $t$; from this we get\Slp{h68a}
\[
t=-\frac52 z^2+z^3\theta\ldots,
\]
where $\theta$ is a holomorphic function of $z$.

\Folio{69}%
Thus in the neighborhood of A the characteristic through that point passes through points corresponding to $t<0$, that is, the characteristic is in the quarter of the sphere AFGCBO. It therefore lies entirely in that quarter and so cannot end at the node E; it therefore ends at the node C. It is the first hypothesis that must be adopted, and the characteristics take the forms shown by the dotted lines in Figure 25.

\emph{Third example.} --- Consider the equation (\emph{fig}. 26)
\[
\frac{dx}{x(x^2+y^2-1)-y(x^2+y^2+1)}
=
\frac{dy}{y(x^2+y^2-1)+x(x^2+y^2+1)}.
\]

There is only one singular point in each hemisphere: it is the point
\[
x=y=0
\]
which is a focus.

There is no singular point on the equator, which is a characteristic and is consequently a limit cycle.

\Fig{26}

Consider the topographic system of circles centered at the origin, that is, the cycles
\[
x^2+y^2=\mathrm{const.}
\]

The curve of contacts of this topographic system is
\[
(x^2+y^2)(x^2+y^2-1)=0,
\]
that is, all these circles are cycles without contact except the circle
\Folio{70}%
of
radius 1, which is a limit cycle. There is no other limit cycle. The system of characteristics therefore looks as shown in Figure 26.

\emph{Fourth example.} --- Consider the equation (\emph{fig}. 27)
\[
\begin{aligned}
&\frac{dx}{x(x^2+y^2-1)(x^2+y^2-9)-y(x^2+y^2-2x-8)}\\[0.3em]
&\qquad =\frac{dy}{y(x^2+y^2-1)(x^2+y^2-9)+x(x^2+y^2-2x-8)}.
\end{aligned}
\]

We see that there are three singular points: \begin{enumerate}[label=\arabic*\textsuperscript{o}] \item The point O
\[
x=y=0;
\]
\item The points A and B where the circles
\[
x^2+y^2-9=0,\qquad x^2+y^2-2x-8=0.
\]
meet. \end{enumerate}

The point O is a focus; the point A is a node; the point B is a saddle. One could show, as in the preceding example, that the equator is a limit cycle\Slp{h70b}, and that the circles centered at the origin are cycles without contact except for the circles
\[
x^2+y^2-1=0,
\]
\[
x^2+y^2-9=0,
\]
which are characteristics.

\Fig{27}

\Folio{71}%
The first, which passes through no singular point, is a limit cycle; the second passes through a node and a saddle.

There are therefore three classes of characteristics: the first turn around the focus O (\emph{fig}. 27) and have as their limit cycle
\[
x^2+y^2-1=0;
\]
the second end at the node A and have as their limit cycle
\[
x^2+y^2-1=0;
\]
the third end at the node A and have the equator as their limit cycle.

The exceptional characteristics are: \begin{enumerate}[label=\arabic*\textsuperscript{o}] \item The equator; \item The circle $x^2+y^2=1$; \item The circle $x^2+y^2=9$; \item A characteristic starting at the saddle B and having the equator as its limit cycle; \item A characteristic starting at the saddle B and having as its limit cycle
\[
x^2+y^2=1.
\]
\end{enumerate}

A moving point that, with $t$ denoting time, moves according to the law
\[
\frac{dx}{dt}=x(x^2+y^2-1)(x^2+y^2-9)-y(x^2+y^2-2x-8),
\]
\[
\frac{dy}{dt}=y(x^2+y^2-1)(x^2+y^2-9)+x(x^2+y^2-2x-8)
\]
cannot leave the circle
\[
x^2+y^2=1
\]
if it is inside that circle.

\emph{Fifth example.} --- Consider the equation (\emph{fig}. 28)
\[
\frac{dx}{\mathrm{AC}-\mathrm{B}}=\frac{dy}{\mathrm{BC}+\mathrm{A}},
\]
where
\[
\mathrm{A}=x(2x^2+2y^2+1),
\]
\[
\mathrm{B}=y(2x^2+2y^2-1),
\]
\[
\mathrm{C}=(x^2+y^2)^2+x^2-y^2+0.1.
\]

The singular points are given by the equations
\[
\mathrm{AC}-\mathrm{B}=0,
\]
\[
\mathrm{BC}+\mathrm{A}=0;
\]
\Folio{72}%
hence
\[
\mathrm{A}=\mathrm{B}=0.
\]

There are therefore three in each hemisphere, namely: \begin{enumerate}[label=\arabic*\textsuperscript{o}] \item Two foci
\[
x=0,\qquad y=\pm\frac1{\sqrt2};
\]
\item One saddle
\[
x=y=0.
\]
\end{enumerate}

\Fig{28}

If we consider the curves
\[
\mathrm{F}=(x^2+y^2)^2+x^2-y^2=\mathrm{const.},
\]
their contacts will be given by the equation
\[
\frac{d\mathrm{F}}{dx}(\mathrm{AC}-\mathrm{B})+\frac{d\mathrm{F}}{dy}(\mathrm{BC}+\mathrm{A})=0.
\]
Now
\[
\mathrm{A}=\frac12\frac{d\mathrm{F}}{dx},\qquad \mathrm{B}=\frac12\frac{d\mathrm{F}}{dy};
\]
so the preceding equation becomes
\[
(\mathrm{A}^2+\mathrm{B}^2)\mathrm{C}=0,
\]
or
\[
\mathrm{C}=0.
\]

\Folio{73}%
But the curve $\mathrm{C}=0$ is itself one of the curves
\[
\mathrm{F}=\mathrm{const.}
\]

All the curves $\mathrm{F}=\mathrm{const.}$ are therefore made up of cycles without contact, except for the curve $\mathrm{C}=0$, which is made up of limit cycles.

The equator is also a limit cycle.

It remains to construct the algebraic curves
\[
(x^2+y^2)^2+x^2-y^2=\mathrm{K}.
\]

For $\mathrm{K}<-\frac14$, the curve is entirely imaginary.

For $\mathrm{K}=-\frac14$, it reduces to the two singular points
\[
x=0,\qquad y=\pm\frac1{\sqrt2}.
\]

For $0>\mathrm{K}>-\frac14$, it consists of two cycles.

This is true in particular of the curve $\mathrm{C}=0$, which consists of two limit cycles.

For $\mathrm{K}=0$, it reduces to a polycycle with a double point at the origin.

For $\mathrm{K}>0$, it consists of a single cycle.

The system of characteristics therefore takes the form shown in Figure 28.

\ornament

\Unit{ch8}
 \ChapHead{CHAPTER VIII.}{FINDING CYCLES WITHOUT CONTACT.}

There are two reasons why the preceding examples can be discussed so easily and so completely. First, since the limit cycles are algebraic, the topographic system of cycles without contact and limit cycles is itself algebraic; second, the very form of the differential equation lets us find this topographic system at once. But obviously this will not be so in general.

When the limit cycles are not algebraic, a complete discussion is obviously impossible, for we will never be able to find the equation of the limit cycles in finite terms. But we can manage to divide the sphere: 1\textsuperscript{o} into
\Folio{74}%
acyclic regions, where we are certain that there is no point of any limit cycle; 2\textsuperscript{o} into monocyclic regions, each of which contains every point of one limit cycle and no point of any other.

Such a separation of the limit cycles will always be possible when there are only finitely many of them.

In what follows we will assume: 1\textsuperscript{o} that there are only two singular points off the equator and that these two points are therefore foci or nodes; 2\textsuperscript{o} that these two points have coordinates
\[
x=y=0.
\]
In cases with more than two singular points the discussion would be longer and more complicated.

In the case to which we are restricting ourselves, there are only finitely many limit cycles, so that they can always be separated.

We will consider only what happens in the first hemisphere. Indeed, everything happens in the same way on the other side of the equator, which is generally a limit cycle.

We will divide this hemisphere: \begin{enumerate}[label=\arabic*\textsuperscript{o}, leftmargin=3em] \item Into acyclic regions, which no limit cycle can cross; \item Into monocyclic regions, each of which contains a whole limit cycle and is not crossed by any other; \item Into cyclic regions, which \emph{certainly} contain a whole limit cycle and \emph{may} be crossed by one or more other limit cycles; \item Into doubtful regions, which \emph{may} contain one whole limit cycle, \emph{may} contain several, and \emph{may} not be crossed by any limit cycle at all. \end{enumerate}

We will carry the discussion further by trying to enlarge the acyclic regions, so as to confine the limit cycles to smaller and smaller monocyclic regions and to get rid of the cyclic and doubtful regions. We may, if we wish, end the discussion when only acyclic and monocyclic regions are left. We may also take it further, so as to enlarge the acyclic regions still more and draw more cycles without contact in them.

\Folio{75}%
\emph{General method.} --- Consider an algebraic function
\[
\mathrm{F}_1(x,y):
\]
\begin{enumerate}[label=\arabic*\textsuperscript{o}, leftmargin=3em] \item That, together with its derivatives, always remains finite and determinate when $x$ and $y$ take real and finite values, and that becomes infinite when $x$ or $y$ is infinite; \item That is zero for $x=y=0$ and positive whenever $x$ or $y$ is different from 0; \item Whose first derivatives vanish simultaneously only if
\[
x=y=0;
\]
\item Such that, for $x=y=0$, we have the inequality
\[
\left(\frac{d^2\mathrm{F}_1}{dx\,dy}\right)^2\left(\frac{d\mathrm{X}}{dy}-\frac{d\mathrm{Y}}{dx}\right)^2
-4\frac{d\mathrm{X}}{dx}\frac{d\mathrm{Y}}{dy}\frac{d^2\mathrm{F}_1}{dx^2}\frac{d^2\mathrm{F}_1}{dy^2}<0\Slp{h75b};
\]
\item Such that the curve
\[
\mathrm{X}\frac{d\mathrm{F}_1}{dx}+\mathrm{Y}\frac{d\mathrm{F}_1}{dy}=0
\]
does not meet the equator. \end{enumerate}

The equation
\[
\mathrm{F}_1=\mathrm{K}_1,
\]
where $\mathrm{K}_1$ is an arbitrary constant, represents a topographic system with the origin as a summit and the equator as one of its cycles.

The curve of contacts, whose equation is
\[
\mathrm{X}\frac{d\mathrm{F}_1}{dx}+\mathrm{Y}\frac{d\mathrm{F}_1}{dy}=0
\]
does not meet the equator, by the fifth condition, and has an isolated point at the origin, by the fourth condition.

The cycles $\mathrm{F}_1=\mathrm{K}_1$ are therefore without contact if $\mathrm{K}_1$ is very small or very large. Let $\mathrm{K}_1$ vary from 0 to $+\infty$, and suppose, for example, that for
\[
\begin{array}{ll}
0<\mathrm{K}_1<\alpha, & \text{the cycle }\mathrm{F}_1=\mathrm{K}_1\text{ is without contact;}\\
\alpha<\mathrm{K}_1<\beta, & \text{» is not without contact;}\\
\beta<\mathrm{K}_1<\gamma, & \text{» is without contact;}\\
\gamma<\mathrm{K}_1<\delta, & \text{» is not without contact;}\\
\delta<\mathrm{K}_1<+\infty & \text{» is without contact.}
\end{array}
\]

Then the regions of the sphere defined by the inequalities
\[
0<\mathrm{F}_1<\alpha,
\qquad
\beta<\mathrm{F}_1<\gamma,
\qquad
\delta<\mathrm{F}_1<+\infty,
\]
\Folio{76}%
will be acyclic; the regions defined by the inequalities
\[
\alpha<\mathrm{F}_1<\beta,
\qquad
\gamma<\mathrm{F}_1<\delta
\]
will be doubtful.

First problem. --- \emph{To tell whether a doubtful region is cyclic.}

For this we will give a way to tell whether an even or an odd number of limit cycles pass through a doubtful region. Clearly, if we find that the number of limit cycles crossing a doubtful region is odd, the region is cyclic. To solve the problem we have set ourselves, we must introduce a new notion.

Let ABC be an arc of a cycle without contact, and let EBD be an arc of the great circle $y=0$. Let EB (\emph{fig}. 29) be the part of this arc lying outside the cycle ABC;

\Fig{29}
\noindent BD the part lying inside it; BC the part of the arc ABC that would be on the right of an observer standing on the sphere at B and looking toward E; BA the part that would be on the observer's left. We will say that the cycle ABC is positive relative to the great-circle arc $y=0$ when the characteristic through B lies in the angle EBC, along FB for instance, and that it is negative when the characteristic lies in the angle EBA, along F$'$B for instance.

This said, note that if we vary the cycle ABC, it changes sign: 1\textsuperscript{o} whenever it becomes a limit cycle; 2\textsuperscript{o} whenever EB is tangent to FB.

We are now in a position to solve the problem. To do so, consider the doubtful region between the
cycles
\[
\mathrm{F}_1=\alpha,
\qquad
\mathrm{F}_1=\beta.
\]
\Folio{77}%
Let A and B be the points where the great-circle arc $y=0$ meets these cycles. Let $\lambda$ be the number of limit cycles in the doubtful region; let $\mu$ be the number of contacts of the great circle $y=0$ between A and B; let $\nu$ be a number that is even if the cycles $\mathrm{F}_1=\alpha$, $\mathrm{F}_1=\beta$ have the same sign, and odd otherwise; let $\theta$ be the number of times the cycles without contact of the topographic system defined in Theorem XVIII change sign as we pass from the cycle $\mathrm{F}_1=\alpha$ to the cycle $\mathrm{F}_1=\beta$. We have
\[
\theta=\lambda+\mu,
\qquad
\theta\equiv\nu\pmod 2;
\]
hence
\[
\lambda\equiv\mu+\nu\pmod 2,
\]
which tells us whether the number of limit cycles is even or odd.

\Stmt
\textsc{Problem II.} --- \emph{To tell whether a region is monocyclic.}

\Stmt
To solve this problem, let us use the following theorem.

\Stmt
\textsc{Theorem XIX.} --- \emph{If we set}
\[
x=\rho\cos\omega,
\qquad
 y=\rho\sin\omega,
\]
\emph{and the differential equation becomes}
\[
\frac{d\rho}{d\omega}=\varphi(\rho,\omega);
\]
\emph{if $\psi(\rho)$ is any function of $\rho$ with only one finite value for each finite value of $\rho$; then between any two limit cycles there are always points where}
\[
\frac{d\psi}{d\rho}=\infty
\qquad\text{or}\qquad
\varphi(\rho,\omega)=\infty,
\]
\emph{or else where}
\[
\frac{d}{d\rho}\left(\varphi\frac{d\psi}{d\rho}\right)=0.
\]

\Stmt
Indeed, let $\omega_0$ be a particular value of $\omega$, and let $\rho_0$ and $\rho'_0$ be the values of $\rho$ corresponding to the points where the two limit cycles in question meet the great-circle arc
\[
\omega=\omega_0.
\]
Consider the function
\[
\psi(\rho'_0)-\psi(\rho_0)=\Theta(\omega_0),
\]
and let us see how it varies as $\omega_0$ goes from 0 to $2\pi$. Clearly it varies continuously, remains finite, and returns to the same value.

\Folio{78}%
It therefore reaches a maximum, and for a certain value $\omega_1$ of $\omega_0$, corresponding to values $\rho_1$ and $\rho'_1$ of $\rho_0$ and $\rho'_0$, we have
\[
\frac{d\Theta}{d\omega_0}=0,
\]
or
\[
\frac{d\psi}{d\rho'_0}\varphi(\rho'_1,\omega_1)=\frac{d\psi}{d\rho_0}\varphi(\rho_1,\omega_1).
\]
So if we hold $\omega$ constant at $\omega_1$, and vary $\rho$ from $\rho_1$ to $\rho'_1$, the function
\[
\frac{d\psi}{d\rho}\varphi(\rho,\omega)
\]
will become infinite or reach a maximum; that is, we will have either
\[
\frac{d\psi}{d\rho}=\infty,
\]
or
\[
\varphi=\infty,
\]
or
\[
\frac{d}{d\rho}\left[\frac{d\psi}{d\rho}\varphi(\rho,\omega)\right]=0.
\]

\Stmt
\textsc{Theorem XIX generalized.} --- \emph{If} $\varphi(x,y)$ \emph{and} $\psi(x,y)$ \emph{are two continuous functions of $x$ and $y$ such that each pair of values of $x$ and $y$ corresponds to one and only one pair of values of $\varphi$ and $\psi$, and each pair of values of $\varphi$ and $\psi$ corresponds to one and only one pair of values of $x$ and $y$,} \emph{if we set}
\[
\varphi(x,y)=\xi,
\qquad
\psi(x,y)=\eta,
\]
\emph{and if, after this transformation, the equation becomes}
\[
\frac{d\xi}{d\eta}=\theta(\xi,\eta),
\]
\emph{then in the region between two limit cycles there will always be points such that}
\[
\theta=\infty,
\]
\emph{or else}
\[
\frac{d\theta}{d\xi}=0.
\]

\Stmt
Indeed, let C and C$'$ be the two given limit cycles. Suppose that at no point of the region R between these two cycles do we have $\theta=\infty$; I
\Folio{79}%
say that there
will be points in this region where
\[
\frac{d\theta}{d\xi}=0.
\]

Indeed, let $m$ be a point of the cycle C, and let $\eta_0$ be the corresponding value of the function $\psi(x,y)$; the arc of the curve
\[
\psi(x,y)=\eta_0,
\]
through $m$ will meet the cycle C$'$ at a point $m'$. For if it did not meet C$'$, it could leave R only by meeting C again; it would therefore have to be tangent to a characteristic in R (by Theorem X). But that is impossible, since we have assumed that nowhere in R do we have
\[
\theta=\infty.
\]

Let $\xi_0$ and $\xi'_0$, then, be the values of $\xi$ corresponding to the points $m$ and $m'$. As $m$ goes around C, the function
\[
\xi'_0-\xi_0
\]
will reach a maximum. That is, for a certain value $\eta_1$ of $\eta_0$, to which correspond the values $\xi_1$ and $\xi'_1$ of $\xi_0$ and $\xi'_0$, we have
\[
\theta(\xi'_1,\eta_1)=\theta(\xi_1,\eta_1),
\]
That is, when $\eta$ is equal to $\eta_1$ and we vary $\xi$ from $\xi_1$ to $\xi'_1$, the function $\theta$ reaches a maximum or a minimum, or
\[
\frac{d\theta}{d\xi}=0.
\]
\begin{flushright}Q. E. D.\end{flushright}

\emph{Solution of the second problem.} --- To prove that a doubtful region is monocyclic or acyclic, it is therefore enough to show that we can find two functions $\xi$ and $\eta$ satisfying the conditions in the statement of the preceding theorem, such that at no point in the region do we have
\[
\theta=\infty
\qquad\text{or}\qquad
\frac{d\theta}{d\xi}=0.
\]

\emph{Continuing the discussion.} --- If the topographic system
\[
\mathrm{F}_1=k_1
\]
does not suffice to separate the limit cycles completely, we will consider as many systems as we like satisfying the same
\Folio{80}%
conditions
\[
\mathrm{F}_2=k_2,
\qquad
\mathrm{F}_3=k_3;
\]
\begin{enumerate}[label=\arabic*\textsuperscript{o}, leftmargin=3em] \item Clearly, since each of these systems supplies new cycles without contact, some parts of the doubtful regions left by the system $\mathrm{F}_1=k_1$ will be threaded by these cycles and will become acyclic; \item Among the doubtful regions left by all these systems together, there will be some in which it is impossible to draw a cycle enclosing the origin; these regions will therefore also be acyclic (\emph{see} Example II in the next chapter); \item As the doubtful regions grow smaller and smaller, they will generally all end up acyclic or monocyclic, so that the separation of the limit cycles is complete. This separation will in fact always be possible; and when no two limit cycles coincide, we will always be able to tell when it is complete; \item As the cyclic regions grow smaller and smaller, we will know the limit cycle to any degree of approximation we like. \end{enumerate}

\Stmt
\emph{Remark.} --- The theory of separating limit cycles bears some resemblance to the methods used to separate the roots of an algebraic equation.

From this point of view, the way the first problem is solved recalls the method of substitutions, which lets us tell whether an algebraic equation has an even or an odd number of roots in a given interval.

Theorem XIX is the counterpart of Rolle's theorem.

As for coincident limit cycles, the case corresponding to multiple roots, it presents certain difficulties of its own that I have not yet resolved.

\ornament

\Unit{ch9}

\ChapHead{CHAPTER IX.}{EXAMPLES OF INCOMPLETE DISCUSSIONS.}

\Stmt
\emph{Example I.} --- Consider the differential equation
\[
\frac{dx}{x(x^2+y^2-2x-3)-y}
=
\frac{dy}{y(x^2+y^2-2x-3)+x},
\]
\Folio{81}%
which, on setting
\[
x=\rho\cos\omega,
\qquad
 y=\rho\sin\omega,
\]
becomes
\[
d\rho=\rho(\rho^2-2\rho\cos\omega-3)\,d\omega.
\]

For the topographic system $\mathrm{F}_1=k_1$, take the system of circles
\[
\rho=k_1.
\]
The curve of contacts of these circles reduces to the spherical ellipse
\[
\rho^2-2\rho\cos\omega-3=0,
\]
which encloses the origin. Consequently, the regions
\[
\rho<1,
\qquad
\rho>3
\]
are acyclic, while the region
\[
1<\rho<3
\]
is doubtful. But if we note that the cycles $\rho=1$, $\rho=3$ have opposite signs, we will see that it is cyclic.

Let us now use Theorem XIX, setting
\[
\psi(\rho)=\mathrm{L}\rho,
\qquad
\varphi(\rho,\omega)=\rho(\rho^2-2\rho\cos\omega-3),
\]
so that
\[
\frac{d}{d\rho}\left(\varphi\frac{d\psi}{d\rho}\right)=2\rho-2\cos\omega.
\]

The curve $2\rho-2\cos\omega=0$ is a spherical ellipse through the origin, tangent to the circle $\rho=1$. Thus at no point of the region $1<\rho<3$ do we have any of
\[
\frac{d\psi}{d\rho}=\infty,
\qquad
\varphi=\infty,
\qquad
\frac{d}{d\rho}\left(\varphi\frac{d\psi}{d\rho}\right)=0.
\]
Therefore this region is monocyclic.

\Stmt
\emph{Consequences.} --- Besides the equator, there is one limit cycle in each hemisphere, and only one; this cycle lies entirely in the region
\[
1<\rho<3.
\]
If a moving point follows the law below ($t$ being
time):
\[
\begin{aligned}
dx&=[x(x^2+y^2-2x-3)-y]dt,\\
dy&=[y(x^2+y^2-2x-3)+x]dt,
\end{aligned}
\]
\Folio{82}%
and if for $t=0$ we have $\rho<1$, the moving point will certainly leave the circle $\rho=1$\Slp{h82a}, and will certainly not leave the circle $\rho=3$.

\Stmt
\emph{Example II.} --- Consider the equation
\[
\frac{dx}{-y+2x(x^2+y^2-4x+3)}
=
\frac{dy}{x+2y(x^2+y^2-4x+3)},
\]
from which
\[
\frac{d\rho}{d\omega}=2\rho(\rho^2-4\rho\cos\omega+3).
\]

Let us again consider the circles $\rho=k_1$; we will see that the regions $\rho<1$, $\rho>3$ are acyclic, while the region $1<\rho<3$ is doubtful.

Only here the cycles $\rho=1$, $\rho=3$ have the same sign, so we cannot say that this region is cyclic.

Consider the cycle
\[
\varphi(\rho,\omega)=\rho^2-3.5\rho\cos\omega-2=0.
\]
For there to be a contact, we would have to have
\begin{equation*}
\tag{$\lambda$}
\frac1\rho\frac{d\varphi}{d\omega}=-2\frac{d\varphi}{d\rho}(\rho^2-4\rho\cos\omega+3).
\end{equation*}

But all along the cycle $\varphi=0$, we have
\[
\left|\frac{\frac1\rho\frac{d\varphi}{d\omega}}{\frac{d\varphi}{d\rho}}\right|<1.5
\]
and
\[
\rho^2-4\rho\cos\omega+3>1.25.
\]
The relation $(\lambda)$ therefore cannot hold; that is, the cycle $\varphi=0$ is without contact. The same will be true of the cycles $\varphi=k_2$, provided that $-\varepsilon<k_2<+\varepsilon$ and that $\varepsilon$ is small enough.

The region $-\varepsilon<\varphi<+\varepsilon$ is therefore acyclic. That would leave two doubtful regions:
\[
\begin{array}{ll}
1\textsuperscript{o} & \text{The region }1<\rho<3,\quad \varphi>+\varepsilon;\\
2\textsuperscript{o} & \text{The region }1<\rho<3,\quad \varphi<-\varepsilon.
\end{array}
\]
But in neither of these regions can we draw a cycle enclosing the origin. They are therefore acyclic as well.

\Stmt
\emph{Consequences.} --- There is no limit cycle other than the equator.

\Folio{83}%
A moving point following the law
\[
\begin{aligned}
dx&=[-y+2x(x^2+y^2-4x+3)]dt,\\
dy&=[x+2y(x^2+y^2-4x+3)]dt
\end{aligned}
\]
can come indefinitely close to the equator.

\Stmt
\emph{Example III.} --- Consider the equation
\[
\frac{d\rho}{d\omega}=\rho(\rho^2-2\rho\cos\omega-3)(\rho^2-2\rho\cos\omega-8).
\]
The cycles $\rho=\mathrm{const.}$ show us: \begin{enumerate}[label=\arabic*\textsuperscript{o}, leftmargin=3em] \item That the regions $\rho<1$ and $\rho>4$ are acyclic; \item That the region $1<\rho<4$ is doubtful. \end{enumerate}

Furthermore, since the cycles $\rho=1$ and $\rho=4$ have the same sign, there must be an even number of limit cycles in this region.

Consider the cycle
\[
\theta(\rho,\omega)=\rho^2-2\rho\cos\omega-5.5=0.
\]
This cycle lies entirely in the doubtful region. It is without contact, as are the cycles
\[
\rho^2-2\rho\cos\omega-5.5=k_2,
\qquad\text{where}\qquad
k_2<+\varepsilon,
\qquad
k_2>-\varepsilon,
\]
and where $\varepsilon$ is very small. Moreover, these cycles do not have the same sign as the cycles $\rho=1$ and $\rho=4$.

We therefore have the following regions:
\[
\begin{array}{llll}
1^{\mathrm{re}}\ \text{region} & \rho<1 & & \text{Acyclic}\\
2^{\mathrm{e}}\ \text{region} & 1<\rho<4, & \theta< -\varepsilon & \text{Cyclic}\\
3^{\mathrm{e}}\ \text{region} & 1<\rho<4, & -\varepsilon<\theta<+\varepsilon & \text{Acyclic}\\
4^{\mathrm{e}}\ \text{region} & 1<\rho<4, & \theta>+\varepsilon & \text{Cyclic}\\
5^{\mathrm{e}}\ \text{region} & \rho>4 & & \text{Acyclic}
\end{array}
\]

Let us now apply Theorem XIX, setting
\[
\psi(\rho)=\mathrm{L}\rho,
\qquad
\varphi(\rho,
\omega)=\rho(\rho^2-2\rho\cos\omega-3)(\rho^2-2\rho\cos\omega-8),
\]
so that
\[
\frac{d}{d\rho}\left(\varphi\frac{d\psi}{d\rho}\right)=4(\rho-
\cos\omega)(\rho^2-2\rho\cos\omega-5.5).
\]

\Folio{84}%
The curve
\[
\frac{d}{d\rho}\left(\varphi\frac{d\psi}{d\rho}\right)=0
\]
thus reduces to the two cycles
\[
\rho=\cos\omega,
\qquad
\rho^2=2\rho\cos\omega+5.5,
\]
one lying entirely in the first region, the other entirely in the third.

Since, moreover, neither $\varphi$ nor $\dfrac{d\psi}{d\rho}$ becomes infinite, the second and fourth regions are monocyclic.

\emph{Conclusion.} --- Off the equator there are two limit cycles in each hemisphere, and only two.

\ornament

\Folio{85}%
\par\Needspace{15\baselineskip}
\Unit{cr81}
\begin{headc} {\Large ON CURVES DEFINED}\\[0.8em] {\small BY}\\[0.8em] {\large DIFFERENTIAL EQUATIONS} \end{headc} \shortline \begin{headu} \emph{Comptes rendus de l’Académie des Sciences}, vol. 93, pp.~951--952 (December~5, 1881). \end{headu} \shortline

In a note I had the honor of presenting to the Academy in 1880, I studied the properties of a differential equation of the form
\begin{equation}\tag{1}
\frac{dx}{\mathrm{X}}=\frac{dy}{\mathrm{Y}},
\end{equation}
where X and Y are polynomials in $x$ and $y$. Taking $x$ and $y$ as the coordinates of a point in a plane, I projected this point gnomonically onto a sphere and studied the geometric form of the \emph{characteristics}, that is, the spherical curves defined by equation (1).

I found that through a nonsingular point of the sphere there passes only one characteristic, and that the singular points fall \emph{in general} into three classes: \emph{nodes}, through which infinitely many characteristics pass; \emph{saddles}, through which two characteristics pass; and \emph{foci}, through which no characteristic passes, but around which infinitely many characteristics wind like spirals, coming indefinitely close to them. I also proved that the number of nodes and foci exceeds the number of saddles by two.

Today I will consider a more general case: I will study the equation
\begin{equation}\tag{2}
\mathrm{F}\left(x,y,\frac{dy}{dx}\right)=0,
\end{equation}
where F is a polynomial. I
will set
\[
x=\varphi_1(\xi,\eta,\zeta),\qquad
 y=\varphi_2(\xi,\eta,\zeta),\qquad
\frac{dy}{dx}=\varphi_3(\xi,\eta,\zeta),
\]
\Folio{86}%
where $\varphi_1$, $\varphi_2$, and $\varphi_3$ are rational functions of $\xi$, $\eta$, and $\zeta$; from this we get
\begin{equation}\tag{3}
\Phi(\xi,\eta,\zeta)=0.
\end{equation}

If $\xi$, $\eta$, and $\zeta$ are the coordinates of a point in space, equation (3) represents a surface, and equation (2) defines certain \emph{characteristics}, or curves drawn on that surface. Through a nonsingular point of the surface there will pass only one characteristic, and the singular points will be, as above, nodes, foci, and saddles.

The rational functions $\varphi_1$, $\varphi_2$, and $\varphi_3$ can be chosen so that the surface (3) has no infinite branches. The surface then consists of a certain number of closed sheets.

Let S be one of these sheets and $p$ its genus, that is, the number of disjoint cycles that can be drawn on the sheet without dividing it into two distinct regions (thus a sphere, and in general a convex surface, has genus 0; a torus has genus 1; a surface originally convex in which $p$ holes have been made has genus $p$).

Let N, F, and C be the numbers of nodes, foci, and saddles on S. We have the relation
\[
\mathrm{N}+\mathrm{F}-\mathrm{C}=2-2p.
\]

The other results stated in the note cited above can likewise be extended to the case before us.

\ornament

\Folio{87}%
\par\Needspace{13\baselineskip}
\Unit{cr84}
\begin{headc} {\Large ON CURVES DEFINED}\\[0.8em] {\small BY}\\[0.8em] {\large DIFFERENTIAL EQUATIONS} \end{headc} \shortline \begin{headu} \emph{Comptes rendus de l’Académie des Sciences}, vol. 98, pp.~287--289 (February~4, 1884). \end{headu} \shortline

In a note I had the honor of presenting to the Academy on February~13, 1882\Slp{h87a}, I studied the singular points of the curves in space defined by the equations
\begin{equation}\tag{1}
\frac{dx}{\mathrm{X}}=\frac{dy}{\mathrm{Y}}=\frac{dz}{\mathrm{Z}},
\end{equation}
where X, Y, and Z are polynomials in $x$, $y$, and $z$. But studying these curves in the neighborhood of a singular point would give us only an imperfect idea of their general form. We need to bring in a new kind of consideration here.

We must first try to find out whether there are any closed curves among those satisfying equations (1), which for short I will call the curves C. We can do this by using methods like those I used in my note of July~23, 1883. Suppose, then, that we have found a closed curve $\mathrm{C}_0$ among the curves C, and let us study the form of the curves C near $\mathrm{C}_0$.

Take a point of $\mathrm{C}_0$ as the origin, and let $(x,y)$ be a point of the $xy$-plane very close to this origin. A curve C will pass through this point and meet the $xy$-plane again at a point $(x_1,y_1)$. In general, $x_1$ and $y_1$, which vanish when $x$ and $y$ do, will be holomorphic functions of these initial coordinates, so that
\begin{equation}\tag{2}
\left\{
\begin{aligned}
x_1&=\alpha x+\beta y+\cdots,\\
y_1&=\gamma x+\delta y+\cdots.
\end{aligned}
\right.
\end{equation}

\Stmt
\Folio{88}%
\emph{First case.} --- If $\alpha\delta-\beta\gamma<0$, the curves C passing near $\mathrm{C}_0$ first approach this curve and then end up moving away from it.

\Stmt
\emph{Second case.} --- If $\alpha\delta-\beta\gamma>0$, $\alpha+\delta\lessgtr 0$, we can construct a surface enclosing $\mathrm{C}_0$ that does not touch any of the curves C at any point. It is a \emph{surface without contact}, which a curve C can cross only once. A point following the curve C will come indefinitely close to the curve $\mathrm{C}_0$.

\Stmt
\emph{Third case.} --- Suppose now that $\alpha\delta-\beta\gamma>0$, $\alpha+\delta=0$. If infinitely many other conditions involving the coefficients of the higher-order terms in the expansions (2) are not all satisfied at once, there is still a surface without contact, and we are back in the preceding case.

\Stmt
\emph{Fourth case.} --- Suppose now that all the conditions I have just spoken of are satisfied at once. It may then happen that there is a surface S on which the curve C always remains and which it fills completely (\emph{überalldicht}).

\emph{Fifth case.} --- But it may also happen that there is no such surface and that the coordinates $x$, $y$, $z$ of a point of the curve C can grow without bound. In that case the curve C fills all of space completely (\emph{überalldicht}).

\emph{Sixth case.} --- Finally, it may happen that the curve C does not always remain on a surface but always remains \emph{inside} a certain surface, so that it fills completely (\emph{überalldicht}) not all of space but an entire region of space.

Let us now see how the foregoing may be connected with the question of the convergence of Mr. Lindstedt's series.

We can write the equations of the curve $\mathrm{C}_0$ in the form
\begin{equation}\tag{3}
x=\varphi(t),\qquad y=\psi(t),\qquad z=\theta(t),
\end{equation}
where $\varphi$, $\psi$, and $\theta$ are series arranged in sines and cosines of multiples of $t$. Next, for a curve C near $\mathrm{C}_0$, let us set
\[
x=\varphi(t)+\delta x,\qquad
 y=\psi(t)+\delta y,\qquad
 z=\theta(t)+\delta z;
\]
\Folio{89}%
equations (1) will become
\begin{equation}\tag{4}
\frac{d\delta x}{dt}
=\frac{d\mathrm{X}}{dx}\delta x+\frac{d\mathrm{X}}{dy}\delta y+\frac{d\mathrm{X}}{dz}\delta z+
\frac{1}{2}\frac{d^2\mathrm{X}}{dx^2}\delta x^2+\cdots,
\end{equation}
with two analogous equations giving the values of $\dfrac{d\delta y}{dt}$ and $\dfrac{d\delta z}{dt}$.

In equations (4), in the coefficients $\dfrac{d\mathrm{X}}{dx}$, $\dfrac{d\mathrm{X}}{dy}$, \ldots, we have replaced $x$, $y$, and $z$ by their values (3). These coefficients are therefore periodic functions of $t$ with period $2\pi$, so that equations (4) are indeed of the form studied by Mr. Lindstedt.

Let us therefore apply his method to these equations. In the first three cases, secular terms will appear in the series we are led to, and the method will not apply. In the last three cases, on the contrary, and this is what generally happens in the equations of dynamics, there will never be such a term, and the trigonometric series will always exist. But in the fourth case they will converge, and indeed converge uniformly for all values of $t$; in the fifth case they will still converge, but not uniformly (\emph{gleichmässig}). In the sixth case, finally, they no longer converge.

\ornament

\Folio{90}%
\par\Needspace{13\baselineskip}
\clearpage
\Unit{curves3}
\begin{headc} {\Large ON CURVES DEFINED}\\[0.8em] {\small BY}\\[0.8em] {\large DIFFERENTIAL EQUATIONS} \end{headc} \shortline \begin{headu} \emph{Journal de Mathématiques pures et appliquées}, 4th series, vol. 1, pp.~167--244 (1885). \end{headu} \shortline

The first two parts of this work appeared in this journal, the first in November and December 1881 (3rd series, vol. VII), and the second in August 1882 (3rd series, vol. VIII)\footnote{These first two parts are reprinted in this volume, the first from page 3 to page 44, the second from page 44 to page 84.}. In what follows, despite the objections that might be raised against them, I will keep the names used in the first two parts so that I need not give new definitions.

\ornament

\Unit{ch10}
 \ChapHead{CHAPTER X.}{STABILITY AND INSTABILITY.}

No one can have read the first two parts of this memoir without being struck by the resemblance between the various questions treated there and the great astronomical problem of the stability of the solar system. The latter problem is, of course, much more complicated, since the differential equations of the motion of heavenly bodies are of very high order. There is more: in this problem we will meet a new difficulty, essentially different from those we have had to overcome in studying first-order equations, and I intend to bring it out, if not in this third part, then at least in the continuation of this work.

\Folio{91}%
But in any
case, although the solution calls for greater effort and new methods, the analogy between the questions to be solved is no less obvious. To study the differential equation
\[
\frac{dx}{\mathrm{X}}=\frac{dy}{\mathrm{Y}},
\]
we can set
\[
\frac{dx}{dt}=\mathrm{X},\qquad \frac{dy}{dt}=\mathrm{Y}.
\]

Taking $x$ and $y$ as the coordinates of a moving point and $t$ as time, we then have to find how a point moves when its velocity is given as a function of its coordinates. It is this motion that we have studied, and we have tried to answer such questions as these: Will the moving point describe a closed curve? Will it always stay within a certain part of the plane? In other words, to speak the language of astronomy, we have asked whether the orbit of this point is stable or unstable.

We can ask similar questions when X and Y are no longer polynomials in $x$ and $y$, but algebraic functions of these variables, or again when the differential equation is of order higher than the first.

But first we must define exactly what is to be understood by stability or instability. For this we will study the following five equations, which will give us examples of all the cases that can arise:

1\textsuperscript{o} First let
\[
\frac{dx}{dt}=-y,
\qquad
\frac{dy}{dt}=x,
\]
The equation of the trajectory is then
\[
x^2+y^2=\mathrm{const.}
\]
Since the trajectories are closed curves, stability is complete.

2\textsuperscript{o} Now let us take, in polar coordinates,
\[
\frac{d\omega}{dt}=h,
\qquad
\frac{d\rho}{dt}=\sqrt{1-(\rho-2)^2},
\]
where $h$ is an arbitrary constant. It would, moreover, be easy to go from this equation in polar coordinates to the corresponding equation in
\Folio{92}%
rectangular coordinates, and we would see that if we put this equation in the form
\[
\frac{dx}{dt}=\mathrm{X},
\qquad
\frac{dy}{dt}=\mathrm{Y},
\]
X and Y will no longer be polynomials in $x$ and $y$, but algebraic functions of these variables. The differential equation will still be of first order, but of higher degree.

We immediately find the integral
\[
\rho=2+\sin\left(\frac{\omega}{h}+\mathrm{C}\right),
\]
where C is a constant of integration.

If $h$ is rational, the trajectory is a closed curve, and we are back in the preceding case. Suppose that this is not so.

The trajectory will then not be a closed curve, but it will nonetheless have a certain stability; we may even say it has a certain periodicity of a special kind. Indeed, let M be a point of the trajectory occupied at time $t$ by the moving point. Draw a circle around M with its radius $r$ as small as we please. The moving point, starting from M, will obviously leave this circle, but it will pass through this little circle again \emph{infinitely many times}, however small $r$ may be. In other words, the moving point starting from M can never return to M itself, but it will come back to points infinitely close to M.

Second, the point M will always remain within the annulus bounded by the two circles
\[
\rho=1\qquad\text{and}\qquad \rho=3.
\]
But its trajectory will fill this annulus entirely, leaving no gaps. By this I mean that in every area of the plane, however small, lying inside the annulus, there are points of the trajectory. The Germans would say that the \emph{Punktmenge} made up of the various points of the trajectory is \emph{überalldicht} inside the annulus.

This second case cannot arise for differential equations of first order and first degree. That is why we have never met it until now.

3\textsuperscript{o} Now take, in polar coordinates,
\[
\frac{d\rho}{dt}=1+\rho^2,
\qquad
\frac{d\omega}{dt}=\frac{1}{h},
\]
\Folio{93}%
or, in rectangular coordinates,
\[
\frac{dx}{dt}=\frac{1+x^2+y^2}{\sqrt{x^2+y^2}}x-\frac{y}{h},
\qquad
\frac{dy}{dt}=\frac{1+x^2+y^2}{\sqrt{x^2+y^2}}y+\frac{x}{h}.
\]
The general integral is
\[
\rho=\operatorname{tang}(h\omega+\mathrm{C}),
\]
where C is a constant of integration.

Here again, if $h$ is irrational, the moving point can never return to its starting point, but it can come back to points infinitely close to it.

The difference from the preceding case is that the moving point is no longer bound to stay within a certain region of the plane, and it is the whole plane that the trajectory fills without gaps (\emph{überalldicht}).

This third case, any more than the second, cannot arise for equations of first order and first degree.

4\textsuperscript{o} For our fourth example, we will take the logarithmic spiral, whose differential equation reads
\[
\frac{d\rho}{d\omega}=m\rho
\]
or
\[
\frac{dx}{d\omega}=mx-y,
\qquad
\frac{dy}{d\omega}=my+x.
\]
The general integral is, as we know,
\[
\rho=\mathrm{C}e^{m\omega}.
\]

Let M be the starting point of the moving point. If we draw a circle of sufficiently small radius around M, we will see the moving point start from M, leave the circle, and, once it has left, \emph{never enter it again}. This is the opposite of what happened in the three cases examined above, where the moving point, after leaving a very small circle, returned to it infinitely many times. From this point of view, we may say that the trajectory is unstable.

We know that the circles $\rho=\mathrm{const.}$ are \emph{cycles without contact} for our trajectories. Moreover, the whole plane is threaded by these cycles without contact, with no \emph{limit cycles}. It is the presence of these cycles without contact that makes the trajectory unstable.

5\textsuperscript{o} Finally consider the equation
\[
\frac{d\rho}{d\omega}=(\rho-1)(\rho-2).
\]
\Folio{94}%
The circles $\rho=\mathrm{const.}$ are again cycles without contact, except for the circles $\rho=1$ and $\rho=2$, which are limit cycles. Since the general integral is
\[
\rho=\frac{\mathrm{C}e^\omega-2}{\mathrm{C}e^\omega-1},
\]
we readily see that the trajectory is unstable; that is, after leaving a sufficiently small circle drawn around its starting point, it cannot enter it again.

The difference from the preceding case is that there are limit cycles. As a result, if the starting point is inside the annulus bounded by the two circles $\rho=1$ and $\rho=2$, the moving point will always remain inside that annulus.

We can now refer back to the preceding examples and give a precise definition of stability. We will say that the trajectory of a moving point is stable when, if we draw a circle or a sphere of radius $r$ around the starting point, the moving point, after leaving this circle or sphere, will reenter it infinitely many times, however small $r$ may be. This is what happens in the first three examples.

It will be unstable if, after leaving this circle or sphere, the moving point does not enter it again. This is what happens in the last two examples.

Stability as defined here is of theoretical importance only. For practical purposes, we would need to determine a region of space in which the moving point is always confined. As it happens, finding such a region is much more difficult in the stable case than in the unstable case. There is a difficulty here that I do not want to dwell on now, but that will take up quite a bit of this work later on.

In the cases we have studied so far, that is, for equations of first order and first degree, the trajectories are cycles, that is, closed curves or spirals (\emph{see} Theorem XII, vol. VIII, p. 255)\footnote{\emph{See} this volume, p. 47.}. In the first case they are stable; in the second they are unstable. We can therefore never meet anything like what we have just observed in the second and third examples.

In general, the plane is threaded by infinitely many cycles without contact and limit cycles (Theorem XVIII, vol. VIII, p. 274)\footnote{\emph{See} this volume, p. 65.}. All trajectories are spirals except the limit cycles.

\Folio{95}%
Instability is therefore the rule, and stability the exception.

It can also happen, in very exceptional cases, that the plane, instead of being threaded by infinitely many cycles without contact, is threaded by infinitely many closed curves satisfying the given differential equation and forming one of the systems we called \emph{topographic} (vol. VII, p. 383)\footnote{\emph{See} this volume, p. 11.}. There is then stability. This happens in particular near the exceptional singular points I called \emph{centers} (vol. VII, p. 391)\footnote{\emph{See} this volume, p. 17.}, which we are now going to study more closely.

\ornament

\Unit{ch11}
 \ChapHead{CHAPTER XI.}{THEORY OF CENTERS.}

Let us write our differential equation in the form
\[
\frac{dx}{dt}=\mathrm{X},\qquad \frac{dy}{dt}=\mathrm{Y},
\]
so that it represents the motion of a moving point. Suppose X and Y are polynomials of degree $n$ in $x$ and $y$. Suppose further that we have taken the singular point we want to study as the origin, so that X and Y vanish when $x$ and $y$ do. We can then write
\[
\mathrm{X}=\mathrm{X}_1+\mathrm{X}_2+\cdots+\mathrm{X}_n,
\qquad
\mathrm{Y}=\mathrm{Y}_1+\mathrm{Y}_2+\cdots+\mathrm{Y}_n,
\]
where $\mathrm{X}_i$ and $\mathrm{Y}_i$ are homogeneous polynomials of degree $i$ in $x$ and $y$. Let us now see whether we can form a polynomial F in $x$ and $y$ in such a way that, in the expression
\[
\Phi=\frac{d\mathrm{F}}{dx}\mathrm{X}+\frac{d\mathrm{F}}{dy}\mathrm{Y},
\]
which is also a polynomial in $x$ and $y$, the terms of degree less than $p$ in $x$ and $y$ are all zero.

We can write
\[
\mathrm{F}=\mathrm{F}_2+\mathrm{F}_3+\mathrm{F}_4+\cdots
\]
($\mathrm{F}_i$ being homogeneous of degree $i$ in $x$ and $y$), assuming, as we must for our purpose, that F contains no term of degree 0 or 1.

\Folio{96}%
Next let us set
\[
\Phi_{ik}=\frac{d\mathrm{F}_i}{dx}\mathrm{X}_k+\frac{d\mathrm{F}_i}{dy}\mathrm{Y}_k;
\]
$ \Phi_{ik} $ will be a homogeneous polynomial of degree $i+k-1$.

If we write that all terms in $\Phi$ of degree less than $p$ vanish, we get
\begin{equation}\tag{1}
\left\{
\begin{aligned}
\Phi_{21}&=0,\\
\Phi_{31}&=-\Phi_{22},\\
\Phi_{41}&=-\Phi_{32}-\Phi_{23},\\
\Phi_{51}&=-\Phi_{42}-\Phi_{33}-\Phi_{24},\\
&\hspace{2em}\cdots\cdots\cdots\cdots\cdots\cdots\cdots,\\
\Phi_{p-1,1}&=-\Phi_{p-2,2}-\Phi_{p-3,3}-\cdots-\Phi_{2,p-2}.
\end{aligned}
\right.
\end{equation}

The first of these equations will give us $\mathrm{F}_2$, the second $\mathrm{F}_3$, $\ldots$, and finally the $p-2^{\text{th}}$ will give us $\mathrm{F}_{p-1}$, \emph{provided, of course, that they can be satisfied}.

Let us first consider the first equation.

Let
\[
\mathrm{F}_2=ax^2+2bxy+cy^2,
\qquad
\mathrm{X}_1=\alpha x+\beta y,
\qquad
\mathrm{Y}_1=\gamma x+\delta y,
\]
then
\[
\frac{1}{2}\Phi_{21}=(ax+by)(\alpha x+\beta y)+(bx+cy)(\gamma x+\delta y),
\]
so the first of equations (1) implies the following three:
\begin{equation}\tag{2}
\left\{
\begin{aligned}
a\alpha+b\gamma&=0,\\
a\beta+b(\alpha+\delta)+c\gamma&=0,\\
b\beta+c\delta&=0;
\end{aligned}
\right.
\end{equation}
these equations are compatible only if
\begin{equation}\tag{3}
\begin{vmatrix}
\alpha&\gamma&0\\
\beta&\alpha+\delta&\gamma\\
0&\beta&\delta
\end{vmatrix}=0.
\end{equation}

We will assume further that the values of $a$, $b$, and $c$ found from equations (2) are such that the form $\mathrm{F}_2$ is positive definite.

If these two conditions are met, we are back in the \emph{fourth subcase}, of which we said a few words on page 390 of Volume VII\footnote{\emph{See} this volume, p. 17.}, but which we have not yet studied in depth.

If, on the contrary, these conditions were not met, the singular point would be a
\Folio{97}%
node,
a focus, or a saddle, and we would have nothing to add to what we have already said about such points. We will therefore assume both conditions are met.

Since the form $\mathrm{F}_2$ is positive definite, we can always write it in the following form:
\[
(\lambda x+\mu y)^2+(\lambda' x+\mu' y)^2.
\]

If we then change variables by setting
\[
x'=(\lambda x+\mu y),
\qquad
y'=(\lambda'x+\mu'y),
\]
we get
\[
\mathrm{F}_2=x'^2+y'^2.
\]

Consequently, we can always suppose that
\[
\mathrm{F}_2=x^2+y^2;
\]
for otherwise a linear change of variables would suffice to bring $\mathrm{F}_2$ to this form. We will make this assumption from now on.

What does this imply for $\mathrm{X}_1$ and $\mathrm{Y}_1$?

Equations (2) become
\[
\alpha=0,
\qquad
\delta=0,
\qquad
\beta+\gamma=0;
\]
hence
\[
\mathrm{X}_1=\beta y,
\qquad
\mathrm{Y}_1=-\beta x
\]

The other equations (1) then read
\begin{equation}\tag{4}
y\frac{d\mathrm{F}_q}{dx}-x\frac{d\mathrm{F}_q}{dy}=\mathrm{H}_q,
\end{equation}
where $\mathrm{F}_q$ is a homogeneous polynomial of degree $q$ that we have to determine, while $\mathrm{H}_q$ is a homogeneous polynomial of degree $q$ that we may take as given, since it depends only on the polynomials X and Y and on the homogeneous polynomials $\mathrm{F}_2$, $\mathrm{F}_3$, $\ldots$, $\mathrm{F}_{q-1}$, which we will have had to compute before $\mathrm{F}_q$.

When is it possible to satisfy an equation of the form (4)?

To answer this question we will pass to polar coordinates, setting
\[
x=\rho\cos\omega,
\qquad
y=\rho\sin\omega.
\]
We get
\[
y\frac{d\mathrm{F}}{dx}-x\frac{d\mathrm{F}}{dy}=-\frac{d\mathrm{F}}{d\omega}
\]
and
\[
\mathrm{F}_q=\rho^q\varphi(\omega),
\qquad
\mathrm{H}_q=\rho^q\psi(\omega).
\]

\Folio{98}%
Moreover, we have
\[
\varphi(\omega)=\sum \mathrm{A}_k\cos k\omega+\sum \mathrm{B}_k\sin k\omega,
\]
\[
\psi(\omega)=\sum \mathrm{C}_k\cos k\omega+\sum \mathrm{D}_k\sin k\omega.
\]

In these expressions, $k$ can take only values less than or at most equal to $q$, and of the same parity as $q$. In particular, if $q$ is odd, there can be no constant term (that is, no term with $k=0$).

Equation (4) then reads
\[
-\frac{d\varphi}{d\omega}=\psi(\omega).
\]

For this equation to be satisfied, it is necessary and sufficient that $\psi(\omega)$ have no constant term, that is, that
\[
\mathrm{C}_0=0.
\]

As we have just seen, this condition is met of itself when $q$ is odd. When $q$ is even, on the other hand, it is not met in general.

If $q$ is odd, then, there is always one and only one way to satisfy equation (4); we need only set
\[
\mathrm{A}_k=\frac{\mathrm{D}_k}{k},
\qquad
\mathrm{B}_k=-\frac{\mathrm{C}_k}{k}.
\]

If $q$ is even and yet $\mathrm{C}_0$ is zero, there are infinitely many ways to satisfy our equation. Indeed, we again set
\[
\mathrm{A}_k=\frac{\mathrm{D}_k}{k},
\qquad
\mathrm{B}_k=-\frac{\mathrm{C}_k}{k},
\]
if $k$ is not zero, and may choose $\mathrm{A}_0$ arbitrarily.

Finally, what happens if $q$ is even and $\mathrm{C}_0$ is not zero? In that case it is impossible to satisfy equation (4), but we can choose $\mathrm{F}_q$ in such a way that
\[
y\frac{d\mathrm{F}_q}{dx}-x\frac{d\mathrm{F}_q}{dy}<\mathrm{H}_q
\]
for all values of $x$ and $y$ if $\mathrm{C}_0$ is positive.

If, on the contrary, $\mathrm{C}_0$ is negative, we can choose $\mathrm{F}_q$ so that we always have
\[
y\frac{d\mathrm{F}_q}{dx}-x\frac{d\mathrm{F}_q}{dy}>\mathrm{H}_q.
\]

To do so, we need only set
\[
\mathrm{A}_k=\frac{\mathrm{D}_k}{k},
\qquad
\mathrm{B}_k=-\frac{\mathrm{C}_k}{k}
\]
\Folio{99}%
for all nonzero values of $k$, leaving $\mathrm{A}_0$ arbitrary. We then get
\[
\psi(\omega)+\frac{d\varphi}{d\omega}=\mathrm{C}_0
\]
or
\[
\mathrm{H}_q-y\frac{d\mathrm{F}_q}{dx}+x\frac{d\mathrm{F}_q}{dy}=\mathrm{C}_0(x^2+y^2)^{\frac q2}.
\]

Let, for example,
\[
q=4,
\qquad
\mathrm{H}_q=\beta x^4-2\alpha x^2y^2+\beta y^4.
\]
We get
\[
\mathrm{H}_4=\rho^4\left(\frac{3\beta-\alpha}{4}+\frac{\alpha+\beta}{4}\cos4\omega\right).
\]
Let us then set
\[
\mathrm{F}_4=\rho^4\left(-\frac{\alpha+\beta}{16}\sin4\omega\right)
=-\frac{\alpha+\beta}{4}(x^2-y^2)xy.
\]
We get
\[
\mathrm{H}_4-y\frac{d\mathrm{F}_4}{dx}+x\frac{d\mathrm{F}_4}{dy}=\frac{3\beta-\alpha}{4}(x^2+y^2)^2.
\]

If $3\beta=\alpha$, the left side of this equation is zero, and we have satisfied equation (4). If $3\beta>\alpha$, the left side is positive, whatever $x$ and $y$ may be. If $3\beta<\alpha$, the left side is negative, whatever $x$ and $y$ may be.

This said, we readily see that there are two possibilities:

1\textsuperscript{o} We may suppose first that we can determine $\mathrm{F}_2$, $\mathrm{F}_3$, $\ldots$, $\mathrm{F}_{q-1}$ so as to satisfy the first $q-2$ equations (1), but that it is then impossible to determine $\mathrm{F}_q$ so as to satisfy the $q-1^{\text{th}}$ equation (1). In that case $q$ is necessarily even, and we will determine $\mathrm{F}_q$, as we have just said, so that
\[
\mathrm{H}_q-y\frac{d\mathrm{F}_q}{dx}+x\frac{d\mathrm{F}_q}{dy}=\mathrm{C}_0(x^2+y^2)^{\frac q2}.
\]
We will then set
\[
\mathrm{F}=\mathrm{F}_2+\mathrm{F}_3+\cdots+\mathrm{F}_{q-1}+\mathrm{F}_q.
\]
I say that if $k$ is a sufficiently small positive constant, the equation
\[
\mathrm{F}=k
\]
will represent a closed curve that is a cycle without contact.

Indeed, if $\rho$ is small enough (less than $\rho_0$, for example), the function F decreases as $\rho$ decreases from $\rho_0$ to zero, with $\omega$ held constant. For if $\rho$ is very small, it is $\dfrac{d\mathrm{F}_2}{d\rho}=2\rho$ that determines the sign of $\dfrac{d\mathrm{F}}{d\rho}$.

\Folio{100}%
Let $k_0$ be the least value F can take along the circle $\rho=\rho_0$, and let $k<k_0$.

Clearly $\mathrm{F}=k$ will be a closed curve, or rather, among the branches of this algebraic curve, one is closed, encloses the origin, and lies inside the circle $\rho=\rho_0$. It is this branch that we will consider, to the exclusion of all the others.

Now, for there to be contact between this cycle and one of our trajectories, we would have to have
\[
\Phi=\mathrm{X}\frac{d\mathrm{F}}{dx}+\mathrm{Y}\frac{d\mathrm{F}}{dy}=0.
\]

But by hypothesis the polynomial $\Phi$ has no term of degree less than $q$, and its terms of degree $q$ reduce to
\[
-\mathrm{C}_0(x^2+y^2)^{\frac q2}.
\]

If $\rho$ is below a certain bound (and we can always suppose that $\rho_0$ is below that bound), these terms of degree $q$ determine the sign of $\Phi$, and since they always have the same sign, $\Phi$ cannot vanish.

Thus there can be no contact between our two curves.

The interior of the curve $\mathrm{F}=k_0$ is thus threaded by infinitely many cycles without contact, each enclosing the origin and nested inside one another.

Suppose $\mathrm{C}_0$ is negative, to fix ideas. Inside the circle $\rho=\rho_0$ we have
\[
\frac{d\mathrm{F}}{dt}=\mathrm{X}\frac{d\mathrm{F}}{dx}+\mathrm{Y}\frac{d\mathrm{F}}{dy}>0.
\]

Thus as $t$ tends to $+\infty$, the moving point will go farther and farther from the origin until it leaves the curve $\mathrm{F}=k_0$, and once it has left that curve it will not be able to enter it again. As $t$ tends to $-\infty$, the moving point will come indefinitely and asymptotically closer to the origin, making infinitely many turns around it. The trajectory is therefore a spiral.

In other words, \emph{there will be instability, and the origin will be a focus}.

If $\mathrm{C}_0$ were positive, we would only have to change the sign of $t$ to get the same results.

Let, for example,
\[
\frac{dx}{dt}=y-\frac{\beta x^3}{2},
\qquad
\frac{dy}{dt}=-x+\frac{2\alpha x^2y-\beta y^3}{2}.
\]

\Folio{101}%
We will set $\mathrm{F}_2=x^2+y^2$, $\mathrm{F}_3=0$, and the third of equations (1) will read
\[
y\frac{d\mathrm{F}_4}{dx}-x\frac{d\mathrm{F}_4}{dy}=\beta x^4-2\alpha x^2y^2+\beta y^4=\mathrm{H}_4.
\]

We have seen that in general this equation cannot be satisfied. We will take
\[
\mathrm{F}_4=\frac{\alpha+\beta}{4}(y^2-x^2)xy,
\]
and, as we have seen, we get
\[
\mathrm{H}_4-y\frac{d\mathrm{F}_4}{dx}+x\frac{d\mathrm{F}_4}{dy}=\frac{3\beta-\alpha}{4}(x^2+y^2)^2.
\]

From what we have just seen, if $3\beta-\alpha$ is not zero, the curves
\[
\mathrm{F}_2+\mathrm{F}_4=k
\]
will be cycles without contact, provided $k$ is small enough. There will be instability, and the origin will be a focus.

Now suppose $3\beta=\alpha$. The third of equations (1) will then be satisfied. We will take $\mathrm{F}_5=0$, and the fifth of equations (1) will read
\[
y\frac{d\mathrm{F}_6}{dx}-x\frac{d\mathrm{F}_6}{dy}=\mathrm{H}_6.
\]

Moreover, on setting $\beta=1$, $\alpha=3$, we find
\[
\mathrm{H}_6=\frac{3}{2}x^5y-9x^3y^3+\frac{3}{2}y^5x,
\]
and we see that we can satisfy the fifth of equations (1) by setting
\[
\mathrm{F}_6=\frac{5}{4}x^6+3x^4y^2+\frac{3}{4}x^2y^4\Slp{h101b}.
\]
We will then take $\mathrm{F}_7=0$, and the seventh of equations (1) will read
\[
y\frac{d\mathrm{F}_8}{dx}-x\frac{d\mathrm{F}_8}{dy}=\mathrm{H}_8,
\]
where
\[
8\mathrm{H}_8=30x^8-96x^6y^2-42x^4y^4+12x^2y^6
\]
or
\[
\frac{4}{3}\mathrm{H}_8=5x^8-16x^6y^2-7x^4y^4+2x^2y^6.
\]

Let us set $x=\rho\cos\omega$, $y=\rho\sin\omega$, then expand $\mathrm{H}_8$ in sines and
\Folio{102}%
cosines of multiples of $\omega$, and see whether the constant term
\[
\frac{4}{3}\mathrm{C}_0\rho^8
\]
is zero. We find
\[
\frac{\frac{4}{3}\mathrm{H}_8}{\rho^8}=12\cos^8\omega+4\cos^6\omega-13\cos^4\omega+2\cos^2\omega;
\]
hence
\[
\frac{4}{3}\mathrm{C}_0=\frac{12\cdot35}{128}+\frac{4\cdot5}{16}-\frac{13\cdot6}{16}+\frac{2}{2}=\frac{84}{128}.
\]

Thus it is impossible to satisfy the seventh of equations (1); the origin is therefore still a focus.

We must conclude from this that if the motion of a moving point is defined by the equations
\[
\frac{dx}{dt}=y-\frac{\beta x^3}{2},
\qquad
\frac{dy}{dt}=-x+\frac{2\alpha x^2y-\beta y^3}{2},
\]
its trajectory will always be unstable, whatever $\alpha$ and $\beta$ may be.

So we will try to solve all of equations (1) in succession, and as soon as we come to a stop we can be certain that the trajectory is unstable.

2\textsuperscript{o} But it may also happen that we are never stopped, which requires infinitely many conditions. These conditions are obviously necessary for the trajectory to be stable, or for the origin to be a center. Are they sufficient? That is what we will examine.

Let us use equations (1) to form the polynomials $\mathrm{F}_2$, $\mathrm{F}_3$, $\ldots$, $\mathrm{F}_q$ in succession, and consider the infinite series
\[
\mathrm{F}=\mathrm{F}_2+\mathrm{F}_3+\cdots+\mathrm{F}_q+\cdots.
\]
If it converges, there is no difficulty, since it will satisfy the equation
\[
\frac{d\mathrm{F}}{dx}\mathrm{X}+\frac{d\mathrm{F}}{dy}\mathrm{Y}=0.
\]
The curves $\mathrm{F}=k$ will therefore be the trajectories of the moving point, and they will be closed curves if $k$ is small enough.

It remains to see whether the series F converges.

Let us set
\[
\mathrm{X}=\mathrm{R}\cos\omega-\rho\Omega\sin\omega,
\qquad
\mathrm{Y}=\mathrm{R}\sin\omega+\rho\Omega\cos\omega.
\]
The preceding equation will become
\[
\frac{d\mathrm{F}}{d\rho}\mathrm{R}+\frac{d\mathrm{F}}{d\omega}\Omega=0.
\]

\Folio{103}%
We can expand the function $-\dfrac{\mathrm{R}}{\Omega}$ in ascending powers of $\rho$, the expansion beginning with a term in $\rho^2$. We will write
\[
-\frac{\mathrm{R}}{\Omega}=\rho^2\theta_2+\rho^3\theta_3+\cdots,
\]
where $\theta_2$, $\theta_3$, $\ldots$ are functions of $\omega$. The preceding equation will become
\[
\frac{d\mathrm{F}}{d\omega}=\frac{d\mathrm{F}}{d\rho}(\rho^2\theta_2+\rho^3\theta_3+\cdots);
\]
and if we set
\[
\mathrm{F}_q=\rho^qz_q,
\qquad
z'_q=\frac{dz_q}{d\omega},
\]
where the $z_q$ are functions of $\omega$, we will determine the $z_q$ in succession using the following equations, which will replace equations (1):
\begin{equation}\tag{1 \textit{bis}}
\left\{
\begin{aligned}
z_2&=1,\\
z'_3&=2z_2\theta_2,\\
z'_4&=3z_3\theta_2+2z_2\theta_3,\\
z'_5&=4z_4\theta_2+3z_3\theta_3+2z_2\theta_4,\\
&\hspace{2em}\cdots\cdots\cdots\cdots\cdots\cdots\cdots,\\
z'_q&=(q-1)z_{q-1}\theta_2+(q-2)z_{q-2}\theta_3+\cdots+3z_3\theta_{q-2}+2z_2\theta_{q-1},\\
&\hspace{2em}\cdots\cdots\cdots\cdots\cdots\cdots\cdots.
\end{aligned}
\right.
\end{equation}

If equations (1) can be satisfied by polynomials in $x$ and $y$, then equations (1 \emph{bis}) can be satisfied by purely trigonometric functions of $\omega$ (that is, by polynomials in $\cos\omega$ and $\sin\omega$).

If, on the contrary, equations (1) cannot be satisfied (that is, if the quantities $\mathrm{C}_0$ are not all zero), we can still solve equations (1 \emph{bis}) and compute the functions $z_q$ in succession. But instead of containing only trigonometric terms, these functions will contain terms in which $\omega$ occurs outside the sine and cosine signs, either to the first power or to a higher power.

It is impossible not to be struck by the resemblance of the terms introduced in this way to those that astronomers call \emph{secular}. There is, however, an essential difference that we must note. When we meet a secular term in the usual methods of celestial mechanics, we are not entitled to conclude on that account that the orbit is unstable. For the series may diverge, or the term we have found may
\Folio{104}%
be only the first term of an expansion whose sum always remains finite. Thus $\alpha\omega$ may be the first term of the expansion
\[
\sin\alpha\omega=\alpha\omega-\frac{\alpha^3\omega^3}{6}+\frac{\alpha^5\omega^5}{120}-\cdots.
\]

It is not so in the case before us and with the method I have just explained. If we meet a secular term in the course of the calculations, we can conclude at once that there is instability; we do not even need the series
\[
\mathrm{F}=\rho^2z_2+\rho^3z_3+\cdots
\]
to converge.

We can ask about convergence even when the functions $z_q$ contain secular terms. For although the question is then of much less interest, it is useful, in order to reach the solution more easily, to get rid of unnecessary restrictions.

Let us begin by saying a few words about the following three simple cases:
\[
-\frac{\mathrm{R}}{\Omega}=\rho^2\frac{d\varphi}{d\omega},
\qquad
-\frac{\mathrm{R}}{\Omega}=(\rho^2+\rho^3)\frac{d\varphi}{d\omega},
\qquad
-\frac{\mathrm{R}}{\Omega}=(\rho^2+\rho^4)\frac{d\varphi}{d\omega}.
\]
Then, writing $k$ for a constant of integration, we find the general integrals of the equations of motion to be
\[
\frac1\rho-\varphi=k,
\qquad
\frac1\rho+\mathrm{L}\frac{\rho}{\rho+1}-\varphi=k,
\qquad
\frac1\rho+\operatorname{arc\ tang}\rho-\varphi=k.
\]

Let us try to form F.

In the first case we readily find
\[
\mathrm{F}=\frac{\rho^2}{(1-\varphi\rho)^2}.
\]

In the third case, if we set
\[
\frac{\rho}{1+\rho\operatorname{arc\ tang}\rho}=\zeta,
\]
the left side of this equality will be a holomorphic function of $\rho$ (at $\rho=0$) that vanishes with $\rho$, but whose derivative does not vanish there. By a familiar theorem, we get
\[
\rho=\psi(\zeta),
\]
\Folio{105}%
where $\psi$ is a holomorphic function of $\zeta$. We will then have
\[
\mathrm{F}=\left[\psi\left(\frac{\rho}{1+\rho\operatorname{arc\ tang}\rho-\rho\varphi}\right)\right]^2.
\]

This function, as in the first case, is holomorphic in $\rho$ and $\varphi$, provided these variables are small enough.

In the second case we cannot use this procedure, because the function
\[
\frac{1}{\frac1\rho+\mathrm{L}\frac{\rho}{\rho+1}}
\]
is not holomorphic. Let us then set
\[
\mathrm{F}=\mathrm{H}_0+\mathrm{H}_1\varphi+\frac{\mathrm{H}_2\varphi^2}{1\cdot2}+\cdots+\frac{\mathrm{H}_n\varphi^n}{1\cdot2\cdots n}+\cdots,
\]
expanding F not in powers of $\rho$, but in powers of $\varphi$. We will then determine the functions H in succession using the following equations:
\begin{equation}\tag{1 \textit{ter}}
\left\{
\begin{aligned}
\mathrm{H}_0&=\rho^2,\\
\mathrm{H}_1&=(\rho^2+\rho^3)\frac{d\mathrm{H}_0}{d\rho},\\
\mathrm{H}_2&=(\rho^2+\rho^3)\frac{d\mathrm{H}_1}{d\rho},\\
&\hspace{2em}\cdots\cdots\cdots\cdots,\\
\mathrm{H}_n&=(\rho^2+\rho^3)\frac{d\mathrm{H}_{n-1}}{d\rho},\\
&\hspace{2em}\cdots\cdots\cdots\cdots.
\end{aligned}
\right.
\end{equation}

The functions H defined in this way are polynomials in $\rho$, and it is easy to see that all the coefficients are positive, that the degree of $\mathrm{H}_n$ is $2(n+1)$, and that the polynomial $\mathrm{H}_n$ contains no term of degree less than $n+2$.

Let $\mathrm{S}_n$ be the sum of the coefficients of $\mathrm{H}_n$, and $\mathrm{S}'_n$ the sum of the coefficients of its derivative $\dfrac{d\mathrm{H}_n}{d\rho}$. Since $\mathrm{H}_n$ is of degree $2(n+1)$, we have
\[
\mathrm{S}'_n<2\mathrm{S}_n(n+1).
\]

Moreover, formulas (1 \textit{ter}) give us
\[
\mathrm{S}_{n+1}=2\mathrm{S}'_n;
\]
hence
\[
\mathrm{S}_{n+1}<4\mathrm{S}_n(n+1)
\]
and
\[
\mathrm{S}_{n+1}<4^{n+1}(n+1)!
\]

\Folio{106}%
Suppose $\rho$ is positive and less than 1, and consider the general term of the series defining F. We have
\[
\left|\frac{\mathrm{H}_n\varphi^n}{n!}\right|<(4\rho\varphi)^n.
\]

So if $\rho\varphi$ is positive and less than $\dfrac14$, the series converges and, since all its terms are positive, it converges absolutely.

The conclusion is that F is a holomorphic function of $\rho$ and $\varphi$, provided
\[
|\rho|<1,
\qquad
|\rho\varphi|<\frac14.
\]

This result was easy to foresee. Indeed, let us set
\begin{equation}\tag{5}
\frac1\rho+\mathrm{L}\frac{\rho}{\rho+1}-\varphi
=\frac1\zeta+\mathrm{L}\frac{\zeta}{\zeta+1}.
\end{equation}
I say that $\zeta$ is a holomorphic function of $\rho$ and $\varphi$ in the neighborhood of the point $\rho=\varphi=0$\Slp{h106a}. To see this, we must prove two things:

1\textsuperscript{o} That $\zeta$ tends to zero whenever $\rho$ and $\varphi$ tend to zero together.

Indeed, if $\rho$ and $\varphi$ tend to zero, both sides of equation (5) will grow without bound. Now for
\[
\frac1\zeta+\mathrm{L}\frac{\zeta}{\zeta+1}
\]
to grow without bound, $\zeta$ must tend to zero or to $-1$. But if the initial value of $\zeta$ is sufficiently close to zero, then $\zeta$ will have to tend to zero and not to $-1$. It will be enough to check this, which is easy, when the modulus of $\rho$ tends to zero with $\varphi$ and the argument of $\rho$ held constant. That will suffice, because we will see in a moment that $\zeta$ is a \emph{single-valued} function of $\rho$ and $\varphi$.

2\textsuperscript{o} We must then prove that $\zeta$ returns to the same value when $\rho$ in its plane and $\varphi$ in its own each describe a sufficiently small contour enclosing zero. Under these conditions, the left side, and consequently the right side, of equation (5) will increase by a multiple of $2i\pi$, which will make the point $\zeta$ describe a closed contour enclosing zero.

\Folio{107}%
Thus $\zeta$, and consequently
\[
\mathrm{F}=\zeta^2
\]
are holomorphic functions of $\rho$ and $\varphi$ if these variables are small enough.

Suppose now that
\[
-\frac{\mathrm{R}}{\Omega}=\mathrm{P}(\rho)=\rho^2+\beta\rho^3+\gamma\rho^4+\cdots,
\]
where $\mathrm{P}(\rho)$ is a series arranged in powers of $\rho$ and convergent provided $\rho$ is small enough.

The general integral of the differential equations will be
\[
\omega+\int\frac{d\rho}{\mathrm{P}(\rho)}=\mathrm{const.}
\]
Moreover, we find
\[
\int\frac{d\rho}{\mathrm{P}(\rho)}=-\frac1\rho-\beta\mathrm{L}\rho-\mathrm{Q}(\rho),
\]
where $\mathrm{Q}(\rho)$ is a function of $\rho$ that is holomorphic at $\rho=0$.

Now let us set
\begin{equation}\tag{5 \textit{bis}}
\frac1\rho+\beta\mathrm{L}\rho+\mathrm{Q}(\rho)-\omega
=\frac1\zeta+\beta\mathrm{L}\zeta+\mathrm{Q}(\zeta).
\end{equation}

Among the functions $\zeta$ that satisfy this equation, we will consider the one that reduces to $\rho$ for $\omega=0$. I say that it will be a holomorphic function of $\rho$ and $\omega$ if these variables are small enough.

For this we must show that, if $\rho$ and $\omega$ are small enough, $\zeta$ is a single-valued function of $\rho$ and $\omega$ that tends to zero when these variables tend to zero together. The reasoning would be exactly the same as in the preceding case. It follows that
\[
\mathrm{F}=\zeta^2
\]
is a holomorphic function of $\rho$ and $\omega$.

Moreover, it is easy to find the coefficients of the expansion of F in powers of $\rho$ and $\omega$. Indeed, let us write
\[
\mathrm{F}=\mathrm{H}_0+\mathrm{H}_1\omega+\frac{\mathrm{H}_2\omega^2}{2}+\cdots+\frac{\mathrm{H}_n\omega^n}{n!}+\cdots,
\]
\[
\mathrm{P}(\rho)=\sum a_p\rho^p,
\qquad
\mathrm{H}_n=\sum h_{np}\rho^p.
\]
We will assume, as is useful for our purpose, that all the $a_p$ are positive, and we can find two numbers $\mu$ and $a$ such
that
\[
a_p<\mu a^p.
\]

\Folio{108}%
The functions H will be given by the equations
\[
\mathrm{H}_0=\rho^2,
\qquad
\mathrm{H}_1=\mathrm{P}(\rho)\frac{d\mathrm{H}_0}{d\rho},
\qquad
\cdots\cdots\cdots,
\qquad
\mathrm{H}_{n+1}=\mathrm{P}(\rho)\frac{d\mathrm{H}_n}{d\rho}.
\]

We will adopt the following notation: the inequality
\[
f(\rho)\ll\varphi(\rho),
\]
with a double inequality sign, will mean (when the coefficients of the functions $f$ and $\varphi$ expanded in powers of $\rho$ are positive, as we will assume) that each coefficient of $f$ is less than the corresponding coefficient of $\varphi$. We can then write
\[
\mathrm{P}(\rho)\ll\frac{\mu}{1-a\rho}.
\]

I say that we can always find a number $\mathrm{M}_n$ such that
\[
\mathrm{H}_n(\rho)\ll\frac{\mathrm{M}_n n!}{(1-a\rho)^{2n+1}}.
\]

Suppose, indeed, that this is true for $\mathrm{H}_n$. I say that it will be true for $\mathrm{H}_{n+1}$. Under this assumption we get
\[
\frac{d\mathrm{H}_n}{d\rho}\ll
\frac{\mathrm{M}_n a n!(2n+1)}{(1-a\rho)^{2n+2}}
\ll
\frac{2a\mathrm{M}_n(n+1)!}{(1-a\rho)^{2n+2}};
\]
hence
\[
\mathrm{H}_{n+1}=\mathrm{P}\frac{d\mathrm{H}_n}{d\rho}
\ll
\frac{2a\mu \mathrm{M}_n(n+1)!}{(1-a\rho)^{2n+3}};
\]
hence
\[
\mathrm{M}_{n+1}=2a\mu \mathrm{M}_n,
\qquad
\mathrm{M}_n=\mathrm{M}_0(2a\mu)^n.
\]
We then get
\[
\mathrm{F}=\sum\frac{\mathrm{H}_n\omega^n}{n!}
\ll
\sum\frac{\mathrm{M}_0(2a\mu\omega)^n}{(1-a\rho)^{2n+1}}
=\frac{\mathrm{M}_0}{1-a\rho}\frac{1}{1-\dfrac{2a\mu\omega}{(1-a\rho)^2}}.
\]

We conclude from this inequality that the series F converges provided, for example, that
\[
|\rho|<\frac{1}{2a},
\qquad
|\omega|<\frac{1}{8a\mu}.
\]

But it is easy to see that the expansion of $\mathrm{H}_0$ begins with a term
\Folio{109}%
in $\rho^2$, that of $\mathrm{H}_1$ with a term in $\rho^3$, $\ldots$, and that of $\mathrm{H}_n$ with a term in $\rho^{n+2}$. Thus F is a holomorphic function not only of $\rho$ and $\omega$, but of $\rho$ and $\rho\omega$. The series F will therefore converge provided
\[
|\rho|<\frac{1}{2a},
\qquad
|\rho\omega|<\frac{1}{16a^2\mu}.
\]
Thus this series will converge for all values of $\omega$ from zero to $2\pi$, provided
\[
|\rho|<\frac{1}{2a},
\qquad
|\rho|<\frac{1}{32a^2\mu\pi}.
\]

Here is how the foregoing is connected with the principles set out by Briot and Bouquet in Cahier XXXVI of the \emph{Journal de l’École Polytechnique}.

If we regard $\omega$ as constant, we have the differential equation relating $\zeta$ and $\rho$
\[
\frac{d\zeta}{\mathrm{P}(\zeta)}=\frac{d\rho}{\mathrm{P}(\rho)}
\]
or
\[
\frac{d\zeta}{d\rho}
=\frac{\zeta^2}{\rho^2}\frac{1+\beta\zeta+\cdots}{1+\beta\rho+\cdots}
=\frac{\zeta^2}{\rho^2}[1+\beta(\zeta-\rho)+\psi],
\]
where $\psi$ denotes a collection of terms of degree at least 2 in $\zeta$ and $\rho$.

Let us set
\[
\zeta=\rho(1+\upsilon).
\]
We get
\[
\rho\frac{d\upsilon}{d\rho}=\upsilon+\upsilon^2+\beta(1+\upsilon)^2\rho\upsilon+(1+\upsilon)^2\psi,
\]
with the function $\psi$ containing $\rho^2$ as a factor.

This is a type of equation that, by a theorem of Briot and Bouquet, admits infinitely many holomorphic integrals that vanish with $\rho$.

Thus $\zeta$ is a holomorphic function of $\rho$. \hfill Q. E. D.

Let us now turn to the general case.

First we must recall and make precise the meaning of the notation $\ll$ used above. When I write in what follows
\[
f(\rho,\omega)\ll\varphi(\rho,\omega),
\]
I will regard the two functions $f$ and $\varphi$ as expanded in ascending powers of $\rho$. The coefficients of the two expansions will be functions of $\omega$, which for the moment I will regard as a constant and assume to be real and between zero and $2\pi$.

\Folio{110}%
The inequality will then mean that, for all real values of $\omega$ between zero and $2\pi$, all the coefficients in the expansion of $\varphi$ are positive and greater in absolute value than the corresponding coefficients in the expansion of $f$.

Let
\[
\mathrm{R}=\mathrm{R}_2\rho^2+\mathrm{R}_3\rho^3+\cdots+\mathrm{R}_p\rho^p,
\]
\[
\Omega=1+\Omega_1\rho+\Omega_2\rho^2+\cdots+\Omega_q\rho^q.
\]
The coefficients $\mathrm{R}_i$ and $\Omega_i$ of the two polynomials R and $\Omega$ will be trigonometric functions of $\omega$. Suppose that all these trigonometric functions remain less in absolute value than a certain positive quantity L. We get
\begin{equation}\tag{6}
-\frac{\mathrm{R}}{\Omega}
\ll
\frac{(\rho^2+\rho^3+\cdots+\rho^p)\mathrm{L}}{1-(\rho+\rho^2+\cdots+\rho^q)\mathrm{L}}
\ll
\frac{\rho^2\mathrm{L}}{1-\rho(\mathrm{L}+1)}.
\end{equation}

The function $\dfrac{\rho^2\mathrm{L}}{1-\rho(\mathrm{L}+1)}$, which depends only on $\rho$, can be expanded in powers of $\rho$, provided $\rho$ is small enough.

It follows that there is a series $\mathrm{F}_1$, arranged in ascending powers of $\rho$ and $\omega$, which converges for all real values of $\omega$ between zero and $2\pi$, provided $\rho$ is small enough, and satisfies the equality
\[
\frac{d\mathrm{F}_1}{d\omega}=\frac{d\mathrm{F}_1}{d\rho}\frac{\rho^2\mathrm{L}}{1-\rho(\mathrm{L}+1)}.
\]

Moreover, $\mathrm{F}_1$ reduces to $\rho^2$ for $\omega=0$. Let us set, as above,
\[
\mathrm{F}=z_2\rho^2+z_3\rho^3+\cdots+z_q\rho^q+\cdots,
\]
\[
\mathrm{F}_1=u_2\rho^2+u_3\rho^3+\cdots+u_q\rho^q+\cdots.
\]
The functions $z_q$ will be defined by equations (1 \textit{bis}), and the functions $u_q$ by the analogous equations
\begin{equation}\tag{7}
\begin{aligned}
u_2&=1,\\
u'_q&=(q-1)u_{q-1}\theta'_2+(q-2)u_{q-2}\theta'_3+\cdots+2u_2\theta'_{q-1},
\end{aligned}
\end{equation}
where
\[
\theta'_{q+2}=(\mathrm{L}+1)^q\mathrm{L}.
\]

This said, I claim that we always have, with $\omega$ real and less than $2\pi$,
\begin{equation}\tag{8}
|z_q|<u_q.
\end{equation}
To show this, I will suppose that inequality (8) holds for $z_2$, $z_3$, $\ldots$, $z_{q-1}$, and prove that it still holds for $z_q$.

\Folio{111}%
Indeed, if that is so, on comparing relations (1 \textit{bis}), (6), and (7), we have
\begin{equation}\tag{9}
|z'_q|<u'_q.
\end{equation}

The function $z_q$ is not completely determined by equations (1 \textit{bis}); these equations in fact give us only the derivative of $z_q$ in terms of $z_2$, $z_3$, $\ldots$, $z_{q-1}$. It follows that $z_q$ is known only up to a constant of integration. We will choose this constant so that $z_q$ vanishes with $\omega$.

Under these conditions, inequality (9) implies inequality
\begin{equation}\tag{8}
|z_q|<u_q.
\end{equation}
\hfill\mbox{Q. E. D.}

Thus we have
\[
\mathrm{F}\ll \mathrm{F}_1,
\]
and since for small values of $\rho$ the series $\mathrm{F}_1$ converges as $\omega$ varies from zero to $2\pi$, so does F.

But given the way we have determined the $z_q$, they are trigonometric functions of $\omega$ (when all the $\mathrm{C}_0$ are zero). Thus if F converges for values of $\omega$ from zero to $2\pi$, this series must converge for all real values of $\omega$.

Note that if we start with the series F as we have just defined it and go back from the polar coordinates $\rho$ and $\omega$ to the rectilinear coordinates $x$ and $y$, F will no longer be a series arranged in ascending powers of $x$ and $y$. This is due to our choice of the constants of integration so that $z_q$ vanishes with $\omega$.

It may then happen, for example, that we have
\[
\mathrm{F}=\rho^2+\rho^3(1-\cos\omega)+\cdots,
\]
which gives
\[
\mathrm{F}=x^2+y^2+(x^2+y^2)^{\frac32}-x(x^2+y^2)+\cdots.
\]

Indeed, if we insist that F be a holomorphic function of $x$ and $y$, we can choose the constant of integration (which we called $\mathrm{A}_0$ above) when $q$ is even, but we no longer have that choice when $q$ is odd. It will therefore not generally be possible to arrange for $z_q$ to vanish with $\omega$.

This is of little importance for our purpose, moreover, but the difficulty is easily got around.
We have
\[
\frac{d\mathrm{F}}{d\omega}=-\frac{\mathrm{R}}{\Omega}\frac{d\mathrm{F}}{d\rho}.
\]
\Folio{112}%
Let $\mathrm{F}_2$ be what F becomes when we change $\rho$ to $-\rho$ and $\omega$ to $\omega+\pi$. As is easy to check, we still have
\[
\frac{d\mathrm{F}_2}{d\omega}=-\frac{\mathrm{R}}{\Omega}\frac{d\mathrm{F}_2}{d\rho},
\]
since $-\dfrac{\mathrm{R}}{\Omega}$ changes sign when we change $\rho$ to $-\rho$ and $\omega$ to $\omega+\pi$. We will therefore still have
\[
\frac{d(\mathrm{F}+\mathrm{F}_2)}{d\omega}=-\frac{\mathrm{R}}{\Omega}\frac{d(\mathrm{F}+\mathrm{F}_2)}{d\rho},
\]
and the series $\mathrm{F}+\mathrm{F}_2$ will converge for all real values of $\omega$ provided $\rho$ is small enough. Moreover, if we go back to the rectilinear coordinates $x$ and $y$, $\mathrm{F}+\mathrm{F}_2$ will be a holomorphic function of $x$ and $y$. Thus we see that, if all the $\mathrm{C}_0$ are zero, there is always a convergent series F, arranged in powers of $x$ and $y$, that satisfies the equation
\[
\mathrm{X}\frac{d\mathrm{F}}{dx}+\mathrm{Y}\frac{d\mathrm{F}}{dy}=0.
\]

In short, \emph{for the origin to be a center, that is, for the trajectory of the moving point to be stable, it is necessary and sufficient that all the quantities we have called $\mathrm{C}_0$ vanish at once}.

It will often be difficult, however, to tell whether all these infinitely many conditions are met at once. It is therefore useful to point out cases in which we can be certain in advance that all the $\mathrm{C}_0$ are zero.

I will point out only the simplest of them.

Suppose that when we change $y$ to $-y$ without changing $x$, X changes to $-\mathrm{X}$ and Y does not change. I say that the trajectories of the moving point will be closed curves symmetric about the $x$-axis.

Indeed, at $t=0$ let us start at an initial point on the $x$-axis. By our assumptions, the initial velocity of the moving point will be perpendicular to that axis. If we change $t$ to $-t$ and $y$ to $-y$ without changing $x$, the equations of motion and their initial conditions do not change. Thus at times $t$ and $-t$ the moving point will occupy two points of the plane symmetric about the $x$-axis. From the form of the equations, if the starting point of our moving point is close enough to the origin, there will come a time $t_0$ when its trajectory meets the $x$-axis again. Thus at the two times $t_0$ and $-t_0$, the moving point will occupy the same point of the $x$-axis. Its trajectory will therefore be
\Folio{113}%
a closed curve, and it follows from what precedes that it must be symmetric about the $x$-axis. We are therefore certain in advance that all the $\mathrm{C}_0$ are zero.

An example of the case we have just pointed out occurs in an astronomical problem that Mr. Tisserand was kind enough to bring to my attention. In his theory of the Moon, Delaunay came across the following equations:
\[
\frac{de}{dt}=\mathrm{M}(1+\mathrm{M}_1e^2+\mathrm{M}_2e^4)\sin\theta,
\]
\[
\frac{d\theta}{dt}=\mathrm{N}(1+\mathrm{N}_1e^2+\mathrm{N}_2e^4+\mathrm{N}_3e^6)+\frac{\mathrm{M}}{e}(1+\mathrm{P}_1e^2+\mathrm{P}_2e^4)\cos\theta.
\]

It is assumed that for $t=0$, $e$ is very small, and that, with the coefficient M of the order of the square of this small quantity, the other coefficients are finite (\emph{Mémoires de l’Académie des Sciences}, vol. XXVIII, p. 107).

Delaunay gives the following expressions:
\[
e\cos\theta=\sum \mathrm{A}_i\cos i(\alpha t+c),
\]
\[
e\sin\theta=\sum \mathrm{B}_i\sin i(\alpha t+c);
\]
but he does not consider whether the expansions are possible or whether they converge.

The equations are of the same form as those we are studying. Indeed, let us set
\[
e\cos\theta=x,
\qquad
e\sin\theta=y,
\]
We get
\[
\frac{dx}{dt}=\mathrm{M}xy(\mathrm{M}_1-\mathrm{P}_1+\mathrm{M}_2e^2-\mathrm{P}_2e^2)-\mathrm{N}y(1+\mathrm{N}_1e^2+\mathrm{N}_2e^4+\mathrm{N}_3e^6)=\mathrm{X},
\]
\[
\frac{dy}{dt}=\mathrm{M}+\mathrm{M}y^2(\mathrm{M}_1+\mathrm{M}_2e^2)+\mathrm{M}x^2(\mathrm{P}_1+\mathrm{P}_2e^2)+\mathrm{N}x(1+\mathrm{N}_1e^2+\mathrm{N}_2e^4+\mathrm{N}_3e^6)=\mathrm{Y},
\]
where
\[
e^2=x^2+y^2;
\]
for $y=0$, X and Y vanish when
\begin{equation}\tag{10}
\mathrm{M}(1+\mathrm{P}_1x^2+\mathrm{P}_2x^4)+\mathrm{N}x(1+\mathrm{N}_1x^2+\mathrm{N}_2x^4+\mathrm{N}_3x^6)=0.
\end{equation}

By the assumptions on the coefficients, equation (10) is satisfied for $x=x_1$, where $x_1$ is a very small quantity of the order of M.

The point $x=x_1$, $y=0$ is a center, for X changes sign and Y does not
\Folio{114}%
when we change $y$ to $-y$. We are therefore certain in advance that all the quantities we have called $\mathrm{C}_0$ vanish at once.

It follows that $x$ and $y$ are periodic functions of time $t$, and can be represented by series of the form Delaunay found.

If we have found in one way or another that all the quantities $\mathrm{C}_0$ are zero, we can be certain that there is a region R of the plane around the center, threaded by closed curves or cycles that enclose the center and are the trajectories of the moving point in that region. Beyond R the trajectories will generally be spirals. This region will be bounded by a certain boundary cycle that will be the last closed trajectory. I say that this boundary cycle must pass through a singular point.

Indeed, we can always draw an arc without contact meeting this boundary cycle and the closed trajectories very close to it, and extending beyond the boundary cycle, outside R. We will specify the position of a point on this arc by a parameter $t$ that, for example, is zero on the boundary cycle, negative inside R, and positive outside R.

Let us now go back to Chapter V (Part II)\footnote{\emph{See} this volume, p. 44.} and to what we called the law of consequence
\[
t_1=\varphi_1(t_0).
\]

For negative values of $t_0$ we are inside R; the trajectories are closed, and we have
\[
\varphi_1(t_0)=t_0.
\]

On the contrary, for positive values of $t_0$ we are outside R; the trajectories are no longer closed, and we have
\[
\varphi_1(t_0)\gtrless t_0.
\]

The function $\varphi_1$ therefore cannot be holomorphic at $t_0=0$. Thus by Theorem XIII (vol. VIII, p. 255)\footnote{\emph{See} this volume, p. 47.}, the boundary cycle must pass through a singular point.

\ornament

\Folio{115}%
\Unit{ch12}

\ChapHead{CHAPTER XII.}{EQUATIONS OF HIGHER DEGREE.}

We are now going to study differential equations of the first order and higher degree, that is, equations of the form
\begin{equation}\tag{1}
\mathrm{F}\left(x,y,\frac{dy}{dx}\right)=0,
\end{equation}
where F is a polynomial in $x$, $y$, and $\frac{dy}{dx}$.

Here is the geometric representation we will use. We might begin by considering the surface
\begin{equation}\tag{2}
\mathrm{F}(x,y,z)=0,
\end{equation}
and write the equations of motion of the moving point on this surface as follows:
\begin{equation}\tag{2 \textit{bis}}
\frac{dx}{dt}=-\frac{d\mathrm{F}}{dz},\qquad
\frac{dy}{dt}=-z\frac{d\mathrm{F}}{dz},\qquad
\frac{dz}{dt}=\frac{d\mathrm{F}}{dx}+z\frac{d\mathrm{F}}{dy},
\end{equation}
so that $\frac{dx}{dt}$, $\frac{dy}{dt}$, and $\frac{dz}{dt}$ are equal to polynomials in $x$, $y$, and $z$.

This is the simplest representation whenever the surface $\mathrm{F}(x,y,z)$ has no unbounded sheets or troublesome singularities. But in some cases it may be better to use a more general representation.

Let us put
\begin{equation}\tag{3}
\xi=\varphi_1(x,y,z),\qquad
\eta=\varphi_2(x,y,z),\qquad
\zeta=\varphi_3(x,y,z),
\end{equation}
where the functions $\varphi_1$, $\varphi_2$, and $\varphi_3$ are rational in $x$, $y$, and $z$.

Apart from exceptional cases that we will leave aside, we can deduce from equations (2) and (3) the equations
\begin{equation}\tag{4}
\mathrm{F}_1(\xi,\eta,\zeta)=0
\end{equation}
and
\begin{equation}\tag{5}
x=\theta_1(\xi,\eta,\zeta),\qquad
y=\theta_2(\xi,\eta,\zeta),\qquad
z=\theta_3(\xi,\eta,\zeta),
\end{equation}
where $\mathrm{F}_1$ is a polynomial and $\theta_1$, $\theta_2$, and $\theta_3$ are rational functions. The two surfaces (2) and (4) will then correspond point for point under a
\Folio{116}%
birational transformation, and we will have
\[
\frac{d\xi}{\psi_1(\xi,\eta,\zeta)}
=
\frac{d\eta}{\psi_2(\xi,\eta,\zeta)}
=
\frac{d\zeta}{\psi_3(\xi,\eta,\zeta)},
\]
where the functions $\psi_1$, $\psi_2$, and $\psi_3$ are rational.

We can use the freedom in the birational transformation (3) to ensure that surface (4) has no unbounded sheets, and also for various other purposes, such as getting rid of troublesome singularities. Here, then, is how we will set up the problem of differential equations of higher degree.

We are given a surface S with equation
\[
\mathrm{F}(x,y,z)=0
\]
and with no unbounded sheets. We are asked to study the motion of a point on this surface, given the equations of motion
\[
\frac{dx}{dt}=\mathrm{X},
\qquad
\frac{dy}{dt}=\mathrm{Y},
\qquad
\frac{dz}{dt}=\mathrm{Z},
\]
where X, Y, and Z are polynomials in $x$, $y$, and $z$, subject to the condition
\[
\frac{d\mathrm{F}}{dx}\mathrm{X}+\frac{d\mathrm{F}}{dy}\mathrm{Y}+\frac{d\mathrm{F}}{dz}\mathrm{Z}=\mathrm{MF}.
\]

Let us first study the trajectories of the moving point near a point M on the surface. We will distinguish the case where M is an ordinary point of the surface S (though it may be a singular point of the differential equations) from the case where M is a singular point of S.

In the first case, near M, we can express $x$, $y$, and $z$ as holomorphic functions of two parameters $u$ and $v$, in such a way that the three functional determinants
\[
\frac{\partial(x,y)}{\partial(u,v)},
\qquad
\frac{\partial(y,z)}{\partial(u,v)}
\quad\text{and}\quad
\frac{\partial(x,z)}{\partial(u,v)}
\]
do not all vanish at once.

We can then write
\[
\frac{du}{dt}=\mathrm{U},
\qquad
\frac{dv}{dt}=\mathrm{V},
\]
where U and V are holomorphic functions of $u$ and $v$. This brings us back to the study of plane curves defined by a differential equation of the first
\Folio{117}%
order and first degree, for near the point in question the functions U and V have all the characteristics of polynomials.

If the point in question is an ordinary point, one and only one trajectory passes through it.

If it is a singular point of the differential equation, that is, if
\[
\mathrm{U}=\mathrm{V}=0,
\]
it may be a \emph{saddle}, a \emph{focus}, a \emph{node}, or a \emph{center}, with the same properties as the points of the same names defined in Part I\footnote{\emph{See} this volume, pp.~14--17.}.

In the case of equations (2) and (2 \emph{bis}), the singular points are given by the equations
\[
\mathrm{F}=0,
\qquad
\frac{d\mathrm{F}}{dz}=\frac{d\mathrm{F}}{dx}+z\frac{d\mathrm{F}}{dy}=0.
\]

Suppose now that the point in question is a singular point of the surface S itself, that is, that
\[
\frac{d\mathrm{F}}{dx}=\frac{d\mathrm{F}}{dy}=\frac{d\mathrm{F}}{dz}=0.
\]

This case can be reduced to the preceding one. Suppose first, for example, that the surface S has a double curve, that the point in question is on this double curve, and that the two tangent planes at this point are distinct. Then, near the point in question, we can express $x$, $y$, and $z$ as holomorphic functions of two parameters $u$ and $v$, and do so in two ways, one for one of the sheets of the surface that pass through the double curve, and the other for the other sheet. We are thus back in the preceding case.

Likewise, suppose that the point in question, which we can take as the origin of coordinates, is a conical point of the second order. Let, for example,
\[
\mathrm{F}=\mathrm{F}_2+\mathrm{F}_3+\cdots+\mathrm{F}_n,
\]
where $\mathrm{F}_i$ is a homogeneous polynomial of degree $i$ in $x$, $y$, and $z$. Consider the portion of this surface near the origin, that is, near the conical point. I claim that by a birational transformation we can turn this portion of the surface into another with no singular point. To do so we need only
set
\[
\xi=\frac{x}{z}(1-z),
\qquad
\eta=\frac{y}{z}(1-z),
\qquad
\zeta=1-z;
\]
\Folio{118}%
whence
\[
x=\frac{\xi}{\zeta}(1-\zeta),
\qquad
y=\frac{\eta}{\zeta}(1-\zeta),
\qquad
z=1-\zeta.
\]

This birational transformation is therefore its own inverse, and it transforms the surface F into the following surface:
\[
z^{n-2}\mathrm{F}_2+z^{n-3}(1-z)\mathrm{F}_3+z^{n-4}(1-z)^2\mathrm{F}_4+\cdots+(1-z)^{n-2}\mathrm{F}_n=0.
\]

The plane $z=1$ cuts this transformed surface along the conic
\[
\mathrm{F}_2(x,y,1)=0,
\]
and the surface has no singular point along this conic. Moreover, the portion of S near the conical point becomes, after the transformation, the portion of the transformed surface near this conic, that is, a portion of surface with no singular point.

So once again we are back in the preceding case. In any event, in what follows we will suppose that the surface S has no such singular points.

By our assumptions, the algebraic surface S has no unbounded sheets. It therefore consists of a number of closed sheets $\mathrm{S}_1$, $\mathrm{S}_2$, $\ldots$, $\mathrm{S}_p$, separated from one another. For our purposes it will be enough to study the shape of the trajectories on one of these sheets separately, on $\mathrm{S}_1$, for example.

One notion will play a fundamental role in what follows: the genus of the sheet $\mathrm{S}_1$ from the standpoint of the geometry of position.

Here is the definition of this genus. If we can draw $p$ closed cycles on the closed surface $\mathrm{S}_1$, with no point in common, without dividing the surface into two separate regions, and if we cannot draw any more, we say that the surface $\mathrm{S}_1$ is of genus $p$ (or, what amounts to the same thing, that it is $2p+1$-connected). Thus the sphere is of genus 0, because no closed cycle can be drawn on it without dividing its surface into two regions. The torus is of genus 1, because neither a meridian circle nor a parallel circle divides it into two regions; and once we have drawn a meridian circle on the surface, for example, we cannot draw another closed cycle \emph{that does not meet the first} without dividing the torus into two regions.

Let us end this chapter by extending an important theorem of Part I\footnote{\emph{See} this volume, p. 8.} to the case before us.

\Folio{119}%
We will keep the convention made at the beginning of Part II\footnote{\emph{See} this volume, p. 44.}: we will suppose that any trajectory that comes to a node is stopped at that node, and that any trajectory that comes to a saddle is continued either to the right or to the left along one of the branches of curve that pass through that saddle.

With this understood, it is clear that the trajectories fall into four categories:

1\textsuperscript{o} Cycles or closed curves;

2\textsuperscript{o} Trajectories that are stopped at a node;

3\textsuperscript{o} Trajectories that end by winding indefinitely around a focus, which they approach asymptotically;

4\textsuperscript{o} Trajectories that can be continued indefinitely without ever returning to their starting point, meeting a node, or approaching a focus asymptotically.

It is clear that these last trajectories have infinite length, whether we measure the arc on the surface $\mathrm{S}_1$ itself or on the projection of the curve onto any plane.

Now consider a trajectory that meets each algebraic cycle in only finitely many points. It plainly cannot belong to the third category, for any algebraic arc through a focus meets every trajectory that winds indefinitely around that focus in infinitely many points. I claim that it cannot belong to the fourth category either. To show this, I will show that if a trajectory of this category met each algebraic cycle in only finitely many points, its projection onto a certain plane would have to be of finite length, contrary to what we have just seen.

In fact, consider the portion of the trajectory described by the moving point from a certain time $t=t_0$, which we will specify more precisely later, to $t=+\infty$.

We will divide the surface $\mathrm{S}_1$ by a number of algebraic cycles into a number of regions, in such a way that a line parallel to the $z$-axis can meet each of them at only one point. The trajectory will meet these algebraic cycles in only finitely many points. We can therefore take $t_0$ large enough that from time $t_0$ onward the
\Folio{120}%
moving point meets none of these cycles again and consequently stays inside one of the regions we have just defined.

From time $t_0$ onward, then, the projection of the moving point onto the $xy$-plane will stay inside a certain finite region R of that plane.

Consider the locus on the surface $\mathrm{S}_1$ of points at which the projection onto the $xy$-plane of the trajectory through the point has an inflection. This locus will be algebraic, and consequently the trajectory we are considering can meet it in only finitely many points. We can therefore take $t_0$ large enough that from time $t_0$ onward the projection of this trajectory onto the $xy$-plane has no more inflections and is consequently a convex curve.

The locus of points on the surface $\mathrm{S}_1$ where $\frac{dx}{dt}=0$, and the locus where $\frac{dy}{dt}=0$, are again algebraic. By reasoning as we have just done, we can conclude that $t_0$ can be taken large enough that from that time onward $\frac{dx}{dt}$ and $\frac{dy}{dt}$ each keep the same sign, both positive, for example.

Now let $\mathrm{M}_0$ be the projection of the moving point at time $t_0$, and $\mathrm{M}_1$ its projection at time $t_1$ ($t_1>t_0$). Through $\mathrm{M}_0$ I draw a parallel to the $x$-axis, and through $\mathrm{M}_1$ a parallel to the $y$-axis, meeting the first at P.

Let R$'$ be a rectangle with sides parallel to the two axes, large enough to contain the whole region R defined above. The curvilinear triangle $\mathrm{M}_0\mathrm{M}_1\mathrm{P}$, formed by the trajectory arc $\mathrm{M}_0\mathrm{M}_1$ and the two straight lines $\mathrm{M}_0\mathrm{P}$ and $\mathrm{M}_1\mathrm{P}$, will be \emph{convex} and will lie entirely inside R$'$. Its perimeter will therefore be smaller than that of R$'$.

So the arc $\mathrm{M}_0\mathrm{M}_1$ is always shorter than the perimeter of R$'$, whatever the point $\mathrm{M}_1$ may be. The projection of our trajectory would therefore have finite length, which is absurd and forces us to reject the assumption that the trajectory belongs to the fourth category.

Hence the following conclusion:

Any trajectory that meets each algebraic cycle in only finitely many points is a closed cycle or ends at a node, where it must be stopped.

\ornament

\Folio{121}%
\Unit{ch13}

\ChapHead{CHAPTER XIII.}{DISTRIBUTION OF SINGULAR POINTS.}

Let us return to the sheet $\mathrm{S}_1$, of genus $p$, and suppose that it has neither a conical point nor a multiple curve.

Let C be the number of saddles on this sheet, N the number of nodes, and F the number of foci. I claim that we have the relation
\[
\mathrm{N}+\mathrm{F}-\mathrm{C}=2-2p.
\]

Draw any cycle on the surface $\mathrm{S}_1$. Various trajectories will touch this cycle at certain points, but some will touch it on the outside, others on the inside. Let E be the number of external contacts and I the number of internal contacts. The number
\[
\mathrm{J}=\frac{\mathrm{E}-\mathrm{I}-2}{2}
\]
will be called the \emph{index} of the cycle. If the cycle has a corner point, the trajectory through that point may cross the cycle, passing from the outside to the inside, in which case the point must not count as a contact. It may also happen that this trajectory does not pass from the outside of the cycle to the inside, but stays outside if the corner is convex, or inside if it is reentrant. The corner point must then count as an external or an internal contact (\emph{see} Part I, p. 35). We will suppose that the cycle has been chosen so as to divide the sheet $\mathrm{S}_1$ into two regions, at least one of which is simply connected.

If the sheet $\mathrm{S}_1$ is of genus 0, both regions are simply connected, and we will need a special convention to decide which of the two to take as the inside of the cycle.

If the sheet $\mathrm{S}_1$ has genus $>0$, one region is simply connected and the other multiply connected, and we will take the first as the inside of the cycle.

With this understood, join two points A and B by three arcs AMB, ANB, and
\Folio{122}%
APB (\emph{fig}. 30). We thus determine three cycles
\[
\begin{gathered}
\mathrm{C}_1=\mathrm{ANBMA},\\
\mathrm{C}_2=\mathrm{APBNA},\\
\mathrm{C}_3=\mathrm{APBMA}.
\end{gathered}
\]
The third can be regarded as the sum of the other two:
\[
\mathrm{C}_3=\mathrm{C}_1+\mathrm{C}_2,
\]
I claim that
\[
\operatorname{ind}.\,\mathrm{C}_3=\operatorname{ind}.\,\mathrm{C}_1+\operatorname{ind}.\,\mathrm{C}_2
\]
or, what amounts to the same thing,
\begin{equation}\tag{1}
\mathrm{E}_3-\mathrm{I}_3-\mathrm{E}_1+\mathrm{I}_1-\mathrm{E}_2+\mathrm{I}_2=-2,
\end{equation}
where $\mathrm{E}_1$, $\mathrm{E}_2$, and $\mathrm{E}_3$ are the numbers of external contacts, and $\mathrm{I}_1$, $\mathrm{I}_2$, and $\mathrm{I}_3$ the numbers of internal contacts, of the trajectories with the three cycles.

\Fig{30}

These contacts fall into five categories:

1\textsuperscript{o} Those along AMB.

2\textsuperscript{o} Those along APB.

The first belong only to cycles $\mathrm{C}_1$ and $\mathrm{C}_3$, and the second only to cycles $\mathrm{C}_2$ and $\mathrm{C}_3$. A contact in either category therefore enters twice on the left-hand side of equation (1), once with the sign $+$ and once with the sign $-$; the corresponding terms cancel.

3\textsuperscript{o} Those along ANB.

A contact in this category is external for $\mathrm{C}_1$ and internal for $\mathrm{C}_2$, or the other way around. It therefore enters twice on the left-hand side of equation (1), once with the sign $+$ and once with the sign $-$. The corresponding terms cancel.

\Folio{123}%
4\textsuperscript{o}
Those that may occur at A.

Depending on the position of the trajectory through A, we may have:

An external contact for all three cycles;

Or an external contact for cycle $\mathrm{C}_1$ alone or for cycle $\mathrm{C}_2$ alone;

Or (only if A is a reentrant corner of cycle $\mathrm{C}_3$) an internal contact for cycle $\mathrm{C}_3$;

Or again (only if A is a reentrant corner of both cycles $\mathrm{C}_1$ and $\mathrm{C}_3$) an internal contact for cycles $\mathrm{C}_1$ and $\mathrm{C}_3$ and an external contact for $\mathrm{C}_2$.

In every case the sum of the corresponding terms on the left-hand side of (1) comes to $-1$.

5\textsuperscript{o} The contacts that occur at B.

For the same reason the sum of the corresponding terms comes to $-1$.

The left-hand side of (1) therefore comes to $-2$, so the equation holds.

Thus the index of a whole cycle is equal to the sum of the indices of the partial cycles that make it up.

Let us now find the index of an infinitesimal cycle.

If the infinitesimal cycle encloses no singular point, we can always suppose that it is convex, for if it were not, we could divide it into several still smaller convex cycles. Figure 31 then shows that the cycle has only two external contacts, with the trajectories MP and M$''$P$''$.

\FigPair{31}{32}

The index is therefore 0.

If the cycle encloses a saddle, we will again suppose it convex, and Figure 32 will show that it has four external contacts and that its index is 1.

\Folio{124}%
If the cycle encloses a node or a focus, I claim that its index is $-1$. In fact, near a node or a focus we can always draw a cycle without contact, which we will suppose lies entirely inside the cycle in question. We can then divide the latter cycle into several others: the cycle without contact just mentioned, and other convex cycles that do not enclose the singular point. The index of the cycle without contact will be $-1$, and that of the other cycles, 0.

The index of the whole cycle will therefore be $-1$.

It follows from all this that the index of any cycle is the number of saddles it contains minus the number of nodes and the number of foci.

Centers, which are exceptional singular points, will count as foci for this purpose. In fact, around a center we can draw a closed cycle with two internal and two external contacts; its index will then be $-1$.

We will now divide the surface of the sheet $\mathrm{S}_1$ into a number of \emph{simply connected} regions by drawing a number of cycles on it.

The sum of the indices of all these cycles is clearly
\[
\mathrm{C}-\mathrm{F}-\mathrm{N}.
\]

To evaluate this sum of indices in another way, we will treat the figure formed by the sheet $\mathrm{S}_1$ divided into simply connected regions as a polyhedron.

Everyone knows Euler’s theorem: if $\alpha$, $\beta$, and $\gamma$ are the numbers of faces, edges, and vertices of a \emph{convex} polyhedron, then
\[
\alpha-\beta+\gamma=2.
\]

This theorem extends readily to a polyhedron that, instead of being convex, forms a surface of genus $p$. We then find
\[
\alpha-\beta+\gamma=2-2p.
\]

But in the geometry of position we need not worry about the shapes of the faces and edges. We need not, therefore, suppose that the faces of the polyhedron are plane or its edges straight. As a result, the figure formed by the sheet $\mathrm{S}_1$ divided into simply connected regions is a genuine
\Folio{125}%
curvilinear polyhedron to which Euler’s theorem applies. The faces are the simply connected regions themselves; an edge is the part of the perimeter of one of these regions that serves as its common boundary with an adjoining region; and a vertex is the endpoint of an edge, that is, a point common to the perimeters of three or more regions.

Suppose that a vertex is common to the perimeters of $\nu$ regions. It can be treated as a solid angle with $\nu$ faces of a straight-edged polyhedron. Moreover, we have
\[
\sum \nu=2\beta.
\]

We can also suppose that the angles formed by the various edges meeting at a vertex are all convex.

We want to find, for all our cycles taken together, the excess of the number $\sum\mathrm{E}$ of external contacts over the number $\sum\mathrm{I}$ of internal contacts.

To begin with, we need not worry about contacts at a point of an edge. If such a contact is external for the cycle that forms the perimeter of one of the two regions with that edge as their common boundary, it will be internal for the perimeter of the other region, and conversely.

We need consider only the contacts that may occur at the vertices. Take a vertex common to $\nu$ cycles. The trajectory through this point will cross two of these cycles and have an external contact with the other $\nu-2$. Hence
\[
\sum\mathrm{E}-\sum\mathrm{I}=\sum(\nu-2)=\sum\nu-2\gamma=2\beta-2\gamma.
\]

Now the sum of the indices we are looking for is equal to
\[
\sum \frac{\mathrm{E}-\mathrm{I}-2}{2}
=\frac12\left(\sum\mathrm{E}-\sum\mathrm{I}\right)-\alpha,
\]
or to
\[
\beta-\alpha-\gamma=2p-2.
\]
So we have
\[
\mathrm{C}-\mathrm{F}-\mathrm{N}=2p-2.
\]
\begin{flushright}Q. E. D.\end{flushright}

It follows at once from this formula that only surfaces of genus 1 can have no singular point.

\ornament

\Folio{126}%
\Unit{ch14}

\ChapHead{CHAPTER XIV.}{GENERALIZATION OF THE FIRST TWO PARTS.}

We will now take up each of the theorems of Chapters IV to VI again to see whether they extend to the present case and how far they must be modified.

Theorem VI, which says that every algebraic cycle has an even number of contacts, is still true, but only for cycles that divide the sheet $\mathrm{S}_1$ into two regions, at least one of which is simply connected.

Indeed, the index of such a cycle, which depends on the number of singular points it contains, is necessarily an integer. Thus $\Sigma\mathrm{E}-\Sigma\mathrm{I}$, and consequently $\Sigma\mathrm{E}+\Sigma\mathrm{I}$, that is, the number of contacts, are always even.

Theorem VII, which says that if \emph{any} arc without contact can be drawn between two points, an \emph{algebraic} arc without contact can also be drawn between them, still holds for equations of higher degree. To see this we need only go back to the proof on page 38 of Part I. We will, however, have to make one change: we will represent the arc without contact by the equations
\[
x=\varphi(t),\qquad y=\psi(t),\qquad \mathrm{F}(x,y,z)=0,
\]
with the endpoints of the arc corresponding to $t=0$ and $t=\pi$. The rest of the proof would go as in Part I.

It is important to notice that the series
\[
\begin{aligned}
\frac{dx}{dt}&=\sum m\mathrm{A}_m\cos mt-\frac{x_1}{2}\sin\frac{t}{2}+\frac{x_2}{2}\cos\frac{t}{2},\\
\frac{dy}{dt}&=\sum m\mathrm{B}_m\cos mt-\frac{y_1}{2}\sin\frac{t}{2}+\frac{y_2}{2}\cos\frac{t}{2}
\end{aligned}
\]
are not only convergent but uniformly convergent, as is necessary for the rest of the proof. For the sum of the series
\[
\sum m\mathrm{A}_m\cos mt,
\]
taking the same value at $t$ and at $2\pi-t$, is a continuous function of $t$ as this variable increases from $-\infty$ to $+\infty$.

\Folio{127}%
Theorem VIII and its proof also hold without change. Thus if we can join two points A and B by an arc without contact, and if $\mathrm{A}_1$ and $\mathrm{B}_1$ are points on the trajectories through A and B, we can likewise join $\mathrm{A}_1$ and $\mathrm{B}_1$ by an arc without contact.

Theorem IX reads as follows:

\emph{If $\mathrm{AB}$ and $\mathrm{A}_1\mathrm{B}_1$ are two trajectory arcs, and $\mathrm{AA}_1$ and $\mathrm{BB}_1$ are algebraic arcs that meet $\mathrm{AB}$ and $\mathrm{A}_1\mathrm{B}_1$ at no points other than $\mathrm{A}$, $\mathrm{B}$, $\mathrm{A}_1$, and $\mathrm{B}_1$, then the numbers of contacts of $\mathrm{AA}_1$ and $\mathrm{BB}_1$ have the same parity.}

This theorem will still hold in the case before us, provided the cycle $\mathrm{ABB}_1\mathrm{A}_1$ divides the sheet $\mathrm{S}_1$ into two regions, one of them simply connected.

\Stmt
\textsc{Theorem X.} --- \emph{If a trajectory arc that passes through no singular point is subtended by an arc of a curve, the number of contacts of this latter arc is odd.}

\Stmt
This theorem will still hold if the cycle formed by the two arcs divides the sheet $\mathrm{S}_1$ into two regions, one of them simply connected.

Thus the theorems of Chapter IV, which make up what I have called the theory of contacts, extend with a few changes to the case before us. I now turn to the theory of consequents.

Let
\[
x=\varphi(t),\qquad y=\psi(t)
\]
be an algebraic arc without contact, and let $\mathrm{M}_0$ and $\mathrm{M}_1$ be two consecutive intersections of this arc with the same trajectory. $\mathrm{M}_1$ is the consequent of $\mathrm{M}_0$, and $\mathrm{M}_0$ the antecedent of $\mathrm{M}_1$; if $t_0$ and $t_1$ are the values of $t$ corresponding to these two points $\mathrm{M}_0$ and $\mathrm{M}_1$, the relation connecting $t_1$ and $t_0$ is the law of consequence.

Theorems XI and XII hold only with substantial changes, which we will come back to later.

Theorem XIII, on the other hand, still holds for equations of higher degree.

If $t_1=\varphi_1(t_0)$ is the law of consequence, the function $\varphi_1$ is holomorphic. The only exceptions are values of $t_0$ corresponding to a trajectory that reaches a singular point before meeting the arc without contact again, and values of $t_0$ or $t_1$ corresponding to the endpoints of that arc.

\Folio{128}%
Theorem XIV still holds as well, but the proof must be changed, since the cycle $\mathrm{M}_0\mathrm{H}\mathrm{M}_1\mathrm{N}_0\mathrm{M}_0$ mentioned in the proof in Chapter V might not divide the sheet $\mathrm{S}_1$ into two regions. But let $\mathrm{P}_0$ be a point on the arc without contact between $\mathrm{N}_0$ and $\mathrm{M}_1$ (see \emph{fig}. 10, p. 49, Part II), at a finite distance from $\mathrm{N}_0$. Let $\mathrm{P}_1$ be a point on the arc without contact to the right of $\mathrm{M}_1$, at a finite distance from it. Join $\mathrm{P}_0\mathrm{P}_1$ by an arc such that the closed cycle $\mathrm{M}_0\mathrm{M}_1\mathrm{P}_1\mathrm{P}_0\mathrm{M}_0$ encloses a simply connected region. The trajectory $\mathrm{N}_0\mathrm{N}_1$ could not leave this region without moving a finite distance from the trajectory $\mathrm{M}_0\mathrm{M}_1$ or crossing it, which is impossible. The point $\mathrm{N}_1$ must therefore be to the right of $\mathrm{M}_1$. \begin{flushright}Q. E. D.\end{flushright}

I claim that we can always draw cycles without contact on the sheet $\mathrm{S}_1$. In fact:

1\textsuperscript{o} Near nodes and foci we can draw cycles without contact enclosing the singular points.

2\textsuperscript{o} If $\mathrm{M}_0$ and $\mathrm{M}_1$ are two consecutive intersections of a trajectory $\mathrm{M}_0\mathrm{P}\mathrm{M}_1$ and an arc without contact $\mathrm{M}_0\mathrm{Q}\mathrm{M}_1$, the cycle $\mathrm{M}_0\mathrm{Q}\mathrm{M}_1\mathrm{P}\mathrm{M}_0$ can be regarded as a cycle without contact. In fact, let $\mathrm{N}_0$ be a point infinitely close to $\mathrm{M}_0$ and to its right, as in Figure 10 just cited, and let $\mathrm{N}_1$ be the consequent of $\mathrm{N}_0$. In the infinitely narrow region between the two trajectories $\mathrm{M}_0\mathrm{M}_1$ and $\mathrm{N}_0\mathrm{N}_1$, we can draw an arc $\mathrm{N}_0\mathrm{R}\mathrm{M}_1$ meeting each trajectory only once. The cycle $\mathrm{N}_0\mathrm{R}\mathrm{M}_1\mathrm{Q}\mathrm{N}_0$, which differs infinitely little from $\mathrm{M}_0\mathrm{P}\mathrm{M}_1\mathrm{Q}\mathrm{M}_0$, will then be without contact.

Thus if the sheet $\mathrm{S}_1$ contains a node or a focus, we can be sure of drawing a cycle without contact. If it contains neither, every trajectory must meet at least one algebraic cycle in infinitely many points (unless it is itself a closed cycle, as we saw in Chapter XII). This algebraic cycle can be divided into finitely many arcs without contact. So the trajectory meets at least one of these arcs in infinitely many points. We select two consecutive points $\mathrm{M}_0$ and $\mathrm{M}_1$ from among them, and these give us a cycle without contact, as we have just seen. \emph{There are therefore always cycles without contact unless all the trajectories are closed cycles.}

If a cycle without contact divides the sheet $\mathrm{S}_1$ into two regions, one of them simply connected, the latter contains at least one node or focus.

\Folio{129}%
Indeed, the index of the cycle without contact is $-1$. Thus if N, F, and C denote the numbers of nodes, foci, and saddles inside our simply connected region, we have
\[
\mathrm{N}+\mathrm{F}-\mathrm{C}=1,
\]
which proves the theorem just stated.

Suppose now that the cycle without contact divides the sheet $\mathrm{S}_1$ into two regions that may both be multiply connected. I claim that there are singular points in each of these two regions.

Let R be one of these regions, and suppose it is $q$-connected. We want to find the index of the cycle without contact C, taking the region R as its inside. We can construct a simply connected cap $\mathrm{R}_1$ with the cycle C as its boundary. The two regions R and $\mathrm{R}_1$ together will then form a closed surface of genus $\frac{q-1}{2}$, which shows in passing that $q$ must be odd (\emph{cf.} Riemann, \emph{Gesammelte Mathematische Werke}, 1\textsuperscript{st} ed., p. 12; Leipzig, Teubner, 1876). Let us therefore put
\[
q=2h+1.
\]

If we divide R into a number of simply connected regions, we can treat the closed surface $\mathrm{R}+\mathrm{R}_1$ as a polyhedron. Applying Euler’s theorem to this polyhedron and reasoning as in the preceding chapter, we find
\[
\text{index of }\mathrm{C}=\Sigma i-2h,
\]
where $\Sigma i$ denotes the sum of the indices of the cycles used to divide R into simply connected regions. Now if N, F, and C are the numbers of nodes, foci, and saddles in R, we have
\[
\Sigma i=\mathrm{C}-\mathrm{N}-\mathrm{F}.
\]
Moreover, since the cycle C is without contact, we have
\[
\text{index of }\mathrm{C}=-1;
\]
whence
\[
\mathrm{C}-\mathrm{N}-\mathrm{F}=2h-1
\]
or
\[
\mathrm{N}+\mathrm{F}+\mathrm{C}\equiv 1,\qquad (\mathrm{mod}.\ 2),
\]
which shows that N, F, and C cannot all vanish at once.

For our present purpose, any closed trajectory through no singular point can be treated as a cycle without
\Folio{130}%
contact: I mean that its index will be $-1$. Strictly speaking, a closed trajectory has no index, but cycles differing infinitely little from it do, and I claim that their index will be $-1$.

In fact, there are two possible cases:

Let $\mathrm{M}_0\mathrm{P}\mathrm{M}_0$ be a closed trajectory, let $\mathrm{A}\mathrm{M}_0\mathrm{B}$ be an arc without contact, let $t$ be the parameter giving the position of a point on this arc, and let 0 be the value of $t$ at $\mathrm{M}_0$. Let
\[
t_1=\varphi_1(t_0)
\]
be the law of consequence on our arc. We will have
\[
\varphi_1(0)=0.
\]

It may happen, first, that the function $\varphi_1-t_0$ does not vanish identically. In this case let $t_0$ be an infinitely small value of $t$, let $\mathrm{N}_0$ be the corresponding point, let $\mathrm{N}_1$ be its consequent, and let $t_1$ be the corresponding infinitely small value of $t$. Let $\mathrm{N}_0\mathrm{Q}\mathrm{N}_1$ be the trajectory arc joining $\mathrm{N}_0$ to $\mathrm{N}_1$. The cycle $\mathrm{N}_0\mathrm{Q}\mathrm{N}_1\mathrm{N}_0$, which will differ infinitely little from $\mathrm{M}_0\mathrm{P}\mathrm{M}_0$, can be treated, as we saw above, as a cycle without contact. In this case the closed trajectory $\mathrm{M}_0\mathrm{P}\mathrm{M}_0$ is a \emph{limit cycle} and has the properties proved for such cycles in Part II\footnote{\emph{See} this volume, p. 53.}.

It may also happen that the function $\varphi_1-t_0$ vanishes identically. In this case the trajectories near $\mathrm{M}_0\mathrm{P}\mathrm{M}_0$ are closed cycles lying one inside another.

If we then draw a cycle differing infinitely little from $\mathrm{M}_0\mathrm{P}\mathrm{M}_0$, it will have as many external as internal contacts, and its index will again be $-1$. \begin{flushright}Q. E. D.\end{flushright}

So if a closed trajectory divides the sheet $\mathrm{S}_1$ into two regions, there will be singular points in each of them.

Thus \emph{any algebraic cycle through all the singular points meets every cycle without contact and every closed trajectory that divides the sheet $\mathrm{S}_1$ into two regions.}

This is the generalization of Theorem XVI of Part II\footnote{\emph{See} this volume, p. 60.}.

Let us turn now to the generalization of Theorem XVIII, which is the main purpose of this chapter. The generalized theorem reads as follows:

\Folio{131}%
\emph{We
can sweep out the sheet $\mathrm{S}_1$ with a series of cycles and polycycles (closed curves with a double point), in such a way that one and only one of these cycles passes through each point of the sheet, except for the foci and nodes, which are to be regarded as infinitesimal cycles. Some of these cycles will be cycles without contact and the others closed trajectories.}

If the genus $p$ of the sheet $\mathrm{S}_1$ is 0, the generalization is immediate. In fact, to prove Theorems X to XVIII of the first two parts\footnote{\emph{See} this volume, pp.~42--65.} on the sphere, we used only one property of the sphere, namely, that it is simply connected or of genus 0.

There is another case where the generalization is immediate. Suppose that we have cut out of the sheet $\mathrm{S}_1$ a doubly connected region R bounded by two cycles without contact C and C$'$. Suppose further that this region R contains no singular point. I claim that Theorem XVIII applies to this region, that is, that we can sweep it out with infinitely many cycles K, all of which are cycles without contact or closed trajectories.

It is clear, moreover, that these cycles K must be arranged so as to divide R into two regions, the first bounded by K and C, and the second by K and C$'$. In other words, K cannot by itself form the boundary of a region R$'$ contained entirely in R. In fact, the index of this cycle is $-1$, whereas R, and therefore R$'$, would contain no singular point.

Now let us use any point M to divide each trajectory into half-trajectories like the half-characteristics of the first two parts\footnote{\emph{See} this volume, pp. 8 and 44.}. One half-trajectory consists of the points the moving point will pass through after passing through M, and the other consists of the points it passed through before arriving at M.

The half-trajectories then fall into three categories:

1\textsuperscript{o} Closed trajectories that stay entirely inside R;

2\textsuperscript{o} Half-trajectories that extend indefinitely without ever closing or leaving R;

\Folio{132}%
3\textsuperscript{o} Half-trajectories that leave R through one of the cycles C and C$'$.

We will begin by enclosing the closed trajectories in \emph{limit annuli}, as we did in Part II (p. 61). To do this, join a point of C to a point of C$'$ by any algebraic arc. We can divide this algebraic arc into finitely many arcs without contact. Through each endpoint of these various arcs I draw a short arc without contact. I have thus drawn a number of arcs without contact inside R, and I am sure that every half-trajectory of the first category will meet at least one of them.

Take any one of these arcs without contact, and let us see which of its points have a consequent. To do so, we agree that if the trajectory through a point $\mathrm{M}_0$ of the arc without contact leaves R or never comes back to meet the arc without contact, the point $\mathrm{M}_0$ will count as having no consequent. If, on the other hand, the trajectory through $\mathrm{M}_0$ meets the arc without contact again at a point $\mathrm{M}_1$ without having left R, the point $\mathrm{M}_1$ will be the consequent of $\mathrm{M}_0$.

Of the finitely many arcs without contact that I have drawn in R, some will not be met by any closed trajectory of the first category and must be discarded. The others will be met by at least one closed trajectory; I will call them \emph{auxiliary arcs}.

Take any auxiliary arc. On this arc we can always find points that have a consequent, for the point where a closed trajectory crosses it is its own consequent. Moreover, no trajectory starting from a point of the auxiliary arc will come to a saddle, since R contains none. The curve of consequence will therefore take one of the forms shown in Figure 11 (Part II, p. 50).

We saw that if a point $\mathrm{M}_0$ of an arc without contact is joined to its consequent $\mathrm{M}_1$ by a trajectory arc $\mathrm{M}_0\mathrm{P}\mathrm{M}_1$, the cycle $\mathrm{M}_0\mathrm{P}\mathrm{M}_1\mathrm{M}_0$ can be regarded as a cycle without contact. There would of course be an exception if the two points $\mathrm{M}_0$ and $\mathrm{M}_1$ coincided, in which case the cycle without contact would be a closed trajectory. We draw the cycles without contact obtained in this way for all points of the auxiliary arc that have a consequent. These cycles together will then form a limit annulus like those we considered in Part II.

This limit annulus will be swept out by a series of cycles without contact,
\Folio{133}%
some of which will be closed trajectories. Moreover, the limit annulus will divide R into two other regions of the same kind, R$'$ and R$''$, containing fewer auxiliary arcs.

By continuing in this way with the two regions R$'$ and R$''$, we will divide R into a number of limit annuli and a number of interannular regions, in the interior of which no closed trajectory can be drawn any longer (\emph{cf.} Part II, p. 63).

Consider one of these interannular regions. It will be just like R, except that no half-trajectory of the first category can be drawn in it. I claim that none of the second category can be drawn in it either.

Indeed, every half-trajectory of the second category has a limit cycle that could only be a half-trajectory of the first, for inside R the theorems of Chapter V apply without restriction. So a half-trajectory cannot stay inside the interannular region, which no trajectory of the first category traverses.

Thus an interannular region can contain only half-trajectories of the third category. It follows that every trajectory traversing this region ends in the two directions at two points on the cycles $\gamma$ and $\gamma'$ bounding it. The two endpoints cannot be on the same cycle $\gamma$, for an arc without contact cannot subtend a trajectory arc.

So every trajectory drawn in the interannular region goes from a point on the cycle $\gamma$ to a point on the cycle $\gamma'$, which shows that this region can be swept out by cycles without contact.

Theorem XVIII is thus proved for the region R.

A special case of interest is the one where the law of consequence on one of the auxiliary arcs is $t_1=t_0$. We would then see, by reasoning as we did at the end of Chapter XI and noting that R contains no singular point, that all trajectories traversing this region are closed.

Apart from this special case, all closed trajectories are limit cycles, and Theorem XVII, which says that these limit cycles are finite in number, extends readily. (So far, of course, we are speaking only of limit cycles and closed trajectories lying entirely inside R.)

\Folio{134}%
Theorems XVII and XVIII still hold when one of the cycles C and C$'$ bounding R becomes a closed trajectory instead of a cycle without contact. There would be an exception to Theorem XVII, however, if the cycle C were a closed trajectory that passes through a saddle.

To prove Theorems XVII and XVIII in their full generality, I still have to show that the sheet $\mathrm{S}_1$ can be divided into a number of regions like R.

For this we will first make a few preliminary remarks.

We saw that if we join two points $\mathrm{M}_0$ and $\mathrm{M}_1$ of an arc without contact by a trajectory arc $\mathrm{M}_0\mathrm{P}\mathrm{M}_1$, the cycle $\mathrm{M}_0\mathrm{M}_1\mathrm{P}\mathrm{M}_0$ can be regarded as a cycle without contact. That is, through each of its points we can draw a cycle without contact that differs infinitely little from $\mathrm{M}_0\mathrm{M}_1\mathrm{P}\mathrm{M}_0$.

Likewise, suppose that a trajectory arc $\mathrm{M}_0\mathrm{Q}\mathrm{M}_1$ ends at a point $\mathrm{M}_1$ of a cycle without contact $\mathrm{M}_1\mathrm{P}\mathrm{M}_1$. I claim that the cycle $\mathrm{M}_1\mathrm{P}\mathrm{M}_1\mathrm{Q}\mathrm{M}_0\mathrm{Q}\mathrm{M}_1$ can be regarded as a cycle without contact.

Indeed, let $\mathrm{M}_0'\mathrm{Q}'\mathrm{M}_1'$, $\mathrm{M}_0''\mathrm{Q}''\mathrm{M}_1''$, $\ldots$, $\mathrm{M}_0^k\mathrm{Q}^k\mathrm{M}_1^k$ be trajectory arcs differing infinitely little from $\mathrm{M}_0\mathrm{Q}\mathrm{M}_1$. We can always draw an arc that leaves the cycle without contact $\mathrm{M}_1\mathrm{P}\mathrm{M}_1$ at $\mathrm{M}_1'$, meets each of these trajectory arcs at only one point, passes through $\mathrm{M}_0$, and rejoins the cycle without contact at $\mathrm{M}_1^k$. The closed cycle $\mathrm{M}_1^k\mathrm{P}\mathrm{M}_1'\mathrm{Q}''\mathrm{M}_0\mathrm{M}_1^k$, which differs infinitely little from $\mathrm{M}_1\mathrm{P}\mathrm{M}_1\mathrm{Q}\mathrm{M}_0\mathrm{Q}\mathrm{M}_1$, will then be without contact.

Imagine now that we have drawn a number of cycles without contact (or closed trajectories) on the sheet $\mathrm{S}_1$, thus marking out on it a region P bounded by these various cycles without contact. (The region P may contain the whole sheet $\mathrm{S}_1$. For example, suppose $\mathrm{S}_1$ is a torus and we have drawn on it a meridian circle C that is a cycle without contact. The entire sheet $\mathrm{S}_1$ then forms a region P bounded by \emph{two} cycles, for we must distinguish the two sides of the cut we made in the torus.)

With this understood, I claim that through any point $\mathrm{M}_0$ of P we can draw a cycle without contact \emph{inside this region}. Indeed, consider the half-trajectory through $\mathrm{M}_0$. The following cases may arise:

1\textsuperscript{o} The half-trajectory may close without leaving P. This is the only exception: we cannot draw a cycle without contact through $\mathrm{M}_0$, but only a
closed trajectory.

\Folio{135}%
2\textsuperscript{o} Or the half-trajectory $\mathrm{M}_0\mathrm{Q}\mathrm{M}_1$ may leave P at $\mathrm{M}_1$ through one of the cycles without contact bounding it, for example the cycle $\mathrm{M}_1\mathrm{H}\mathrm{M}_1$. In this case, the cycle $\mathrm{M}_1\mathrm{H}\mathrm{M}_1\mathrm{Q}\mathrm{M}_0\mathrm{Q}\mathrm{M}_1$ can be regarded as a cycle without contact, as we have just seen.

3\textsuperscript{o} Or the half-trajectory may end at a node or a focus. This case reduces to the preceding one, since we can surround the node or focus by a small cycle without contact that the trajectory must cross to reach the node or focus.

4\textsuperscript{o} Or the half-trajectory may extend indefinitely without closing, reaching a node or a focus, or leaving P. We can then find an arc without contact in P that meets the half-trajectory at two points $\mathrm{N}_0$ and $\mathrm{N}_1$. It follows from Theorem VIII that we can join $\mathrm{M}_0$ to another point $\mathrm{M}_1$ of the half-trajectory by an arc without contact. In this case the cycle formed by the arc without contact $\mathrm{M}_0\mathrm{M}_1$ and the trajectory arc $\mathrm{M}_0\mathrm{M}_1$ can be regarded as a cycle without contact.

Thus we can always draw through $\mathrm{M}_0$, within P, a cycle without contact, which in some cases may be a closed trajectory.

If $\mathrm{M}_0$ is a saddle, not two but four half-trajectories end at it. We can then draw \emph{two} cycles without contact through $\mathrm{M}_0$, together forming a closed curve with a double point.

With this understood, here is how we will divide the sheet $\mathrm{S}_1$ into regions like R. We begin by surrounding all the nodes and all the foci with infinitesimal cycles without contact. Take any saddle in the region P thus determined. Through this saddle I can draw two cycles without contact; I will then have divided the sheet $\mathrm{S}_1$ into smaller regions P. I do the same at each saddle, and in the end I will have divided the sheet $\mathrm{S}_1$ into a number of regions R bounded by cycles without contact and containing no singular point.

I claim that each of these regions is doubly connected and bounded by only two cycles.

Suppose, in fact, that R is $q$-connected and bounded by $n$ cycles.

We have first (\emph{see} Riemann, \emph{loc. cit.}, p. 12)
\[
q>n>0,\qquad q\equiv n\pmod{2}.
\]

\Folio{136}%
Moreover, each cycle has index $-1$, and there is no singular point in the region. If we close off R by constructing a simply connected cap on each of its bounding cycles C, and then divide the region itself into simply connected domains by cycles C$'$, we obtain a kind of curvilinear polyhedron of genus $\frac{q-n}{2}$. Euler’s theorem will therefore give us
\[
\Sigma i+\Sigma i'=q-n-2,
\]
if we let $\Sigma i$ denote the sum of the indices of the cycles C and $\Sigma i'$ the sum of the indices of the cycles C$'$. Now we have
\[
\Sigma i=-n,
\qquad
\Sigma i'=0,
\]
whence
\[
q=2,\qquad n=2.
\]
\begin{flushright}Q. E. D.\end{flushright}

Thus all our regions are doubly connected and bounded by two cycles. We can therefore sweep out each of them with cycles without contact, which proves Theorem XVIII in its full generality.

Once we have constructed on the sheet $\mathrm{S}_1$ a series of cycles without contact and limit cycles lying one inside another, we can use them to construct the trajectories themselves.

If a cycle without contact divides $\mathrm{S}_1$ into two regions, the same trajectory cannot meet it at more than one point.

This will no longer be true if the cycle without contact does not divide $\mathrm{S}_1$ into two regions. But even then, the study of cycles without contact remains of the greatest importance. This will be clearer from the examples I will give in the next chapter.

\ornament

\par\Needspace{13\baselineskip}
\clearpage
\Unit{xv}
\Folio{137}%

\ChapHead{CHAPTER XV.}{THE PARTICULAR CASE OF THE TORUS.}

As we have seen, only surfaces of genus 1 can have no singular points. After the case of surfaces of genus zero, which really is no different from the cases we dealt with in the first two Parts, the simplest case that can arise is that of surfaces of genus 1 with no singular points. So that is the case we are going to study in detail.

To make things more concrete still, I will suppose that the surface $\mathrm{S}_1$ reduces to the torus
\[
z^2+\bigl(\mathrm{R}-\sqrt{x^2+y^2}\bigr)^2=r^2.
\]

But everything we say about the torus will apply to any surface of genus 1, which is no different from it as far as the geometry of position is concerned.

We will set
\[
\begin{aligned}x&=(\mathrm{R}+r\cos\omega)\cos\varphi,\\
y&=(\mathrm{R}+r\cos\omega)\sin\varphi,\\
z&=r\sin\omega.\end{aligned}
\]

We will put the differential equations in the form
\[
\frac{d\omega}{dt}=\Omega,\qquad \frac{d\varphi}{dt}=\Phi.
\]
$\Omega$ and $\Phi$ are to be polynomials in $\cos\omega$, $\sin\omega$, $\cos\varphi$, and $\sin\varphi$.

We also find
\[
\begin{gathered}\cos\varphi=\frac{x(x^2+y^2+z^2+\mathrm{R}^2-r^2)}{2\mathrm{R}(x^2+y^2)},\qquad \sin\varphi=\cos\varphi\frac{y}{x},\\
\sin\omega=\frac{z}{r},\qquad \cos\omega=\frac{x\cos\varphi+y\sin\varphi-\mathrm{R}}{r},\end{gathered}
\]
which shows that if $\Omega$ and $\Phi$ are polynomials in $\cos\omega$, $\sin\omega$, $\cos\varphi$, and $\sin\varphi$, then $\dfrac{dx}{dt}$, $\dfrac{dy}{dt}$, and $\dfrac{dz}{dt}$ will be rational functions of $x$, $y$, and $z$.

To follow the rest of the discussion, you should go back to Chapters VIII and IX (Part II). We will indeed apply the same methods and divide the torus into acyclic regions (furrowed by cycles
\Folio{138}%
without contact, none of which is a limit cycle), cyclic regions (furrowed by cycles without contact, among which there are certainly limit cycles), monocyclic regions (where there is one limit cycle \emph{and only one}), and doubtful regions (where we cannot say whether or not there is a limit cycle). The discussion will be complete when only acyclic and monocyclic regions remain.

So the problem comes down to finding out whether a region is cyclic, and whether it is monocyclic. Here are the rules we will use to decide. They are just the ones we set out in Chapter VIII.

1\textsuperscript{o} Let $\mathrm{R}$ be a doubly connected region bounded by two cycles without contact $\mathrm{C}$ and $\mathrm{C}'$, and let $\mathrm{AMB}$ be any algebraic arc cutting these two cycles at $\mathrm{A}$ and $\mathrm{B}$. Consider an observer following this arc and entering the region $\mathrm{R}$ at the point $\mathrm{A}$. If the half-trajectory that extends from $\mathrm{A}$ into the region $\mathrm{R}$ is on their right, we will say that the cycle $\mathrm{C}$ is positive. Otherwise it will be negative. Now suppose that as the observer follows this arc, they leave the region $\mathrm{R}$ at the point $\mathrm{B}$. Two half-trajectories start from this point $\mathrm{B}$, one extending inside $\mathrm{R}$ and the other outside it. We will consider this latter one. If it is on the observer’s right, the cycle $\mathrm{C}'$ is positive (\emph{cf.} Chap. VIII, p.~76).

If the two cycles have the same sign, the number of limit cycles in the region $\mathrm{R}$ has the same parity as the number of contacts of the arc $\mathrm{AMB}$. If the signs are opposite, the parity is different.

In particular, suppose the two cycles $\mathrm{C}$ and $\mathrm{C}'$ are two meridian circles $\varphi=\varphi_0$ and $\varphi=\varphi_1$. Suppose that $\Omega$ always has the same sign in the region $\mathrm{R}$ and on its boundary. Suppose that along the cycle $\mathrm{C}$ we have
\[
\frac{d\varphi}{dt}>0
\]
and that along the cycle $\mathrm{C}'$ we have
\[
\frac{d\varphi}{dt}<0.
\]

Let us take as our arc $\mathrm{AMB}$ the arc of the parallel $\omega=0$, which is without contact. The two cycles will have opposite signs. The number of limit cycles in $\mathrm{R}$ will therefore be odd. So this region is certainly cyclic.

2\textsuperscript{o} Let $\rho$ and $\theta$ be the polar coordinates of a point in a plane. Suppose
\Folio{139}%
we establish a relation between $\omega$ and $\varphi$ on the one hand and $\rho$ and $\theta$ on the other, such that the region $\mathrm{R}$ of the torus and a certain doubly connected region $\mathrm{R}_1$ of the plane correspond point by point and in a single-valued way. Suppose that once we have made all the transformations, the differential equation in question reads
\[
\frac{d\rho}{d\theta}=\varphi(\rho,\theta).
\]

If the region $\mathrm{R}$ contains more than two limit cycles\Slp{h139a}, there are bound to be points in the region where
\[
\frac{d\varphi}{d\rho}=0\qquad \text{or}\qquad \varphi=\infty
\]
(\emph{cf.} Chap. XIII, theorem XIX).

In particular, let
\[
\theta=\omega,\qquad \rho=\varphi+\mathrm{K},
\]
where $\mathrm{K}$ is any constant.

If neither the function $\Omega$ nor the function $\dfrac{d\Phi}{d\varphi}$ vanishes in the region $\mathrm{R}$, then the region $\mathrm{R}$ is certainly acyclic or monocyclic.

We will begin with the following example
\[
\frac{d\varphi}{dt}=a+b\cos\omega-\cos\varphi,\qquad \frac{d\omega}{dt}=c,
\]
where $a$, $b$, $c$ are constants such that
\[
a>b>0,\qquad a+b<1,\qquad c>0.
\]

We will set
\[
a+b=\cos\varphi_0,\qquad a-b=\cos\varphi_1,
\]
with the angles $\varphi_0$ and $\varphi_1$ between 0 and $\dfrac{\pi}{2}$.

Since $\dfrac{d\omega}{dt}$ never vanishes, all the parallels $\omega=\mathrm{const.}$ are cycles without contact. So here is a first system of cycles without contact, none of which is a limit cycle.

Now it is easy to see that if $\varphi$ lies between $\varphi_1$ and $2\pi-\varphi_1$, then $\dfrac{d\varphi}{dt}$ is positive, and that if $\varphi$ lies between $-\varphi_0$ and $+\varphi_0$, then $\dfrac{d\varphi}{dt}$ is negative. The torus is thus divided into four regions. In the regions
\[
\varphi_1<\varphi<2\pi-\varphi_1,\qquad -\varphi_0<\varphi<\varphi_0
\]
\Folio{140}%
all the meridians are cycles without contact (these are acyclic regions), and the regions $\mathrm{R}$ ($\varphi_0<\varphi<\varphi_1$) and $\mathrm{R}'$ ($-\varphi_1<\varphi<-\varphi_0$) are doubtful.

Take the region $\mathrm{R}$ in particular. I say first that it is cyclic, for we have
\[
\begin{aligned}\frac{d\varphi}{dt}>0&\qquad\text{for the cycle}\ \varphi=\varphi_1,\\
\frac{d\varphi}{dt}<0&\qquad\text{for the cycle}\ \varphi=\varphi_0,\end{aligned}
\]
and, moreover,
\[
\frac{d\omega}{dt}>0.
\]

So the two cycles without contact $\varphi=\varphi_1$ and $\varphi=\varphi_0$ that bound the region $\mathrm{R}$ have opposite signs if we take the arc without contact $\omega=0$ as the arc $\mathrm{AMB}$ mentioned above. So the region $\mathrm{R}$ contains at least one limit cycle.

And it cannot contain more than one, because if it contained two, then inside $\mathrm{R}$ we would have to have either $\Omega=0$ or $\dfrac{d\Phi}{d\varphi}=0$.

Now $\Omega$ never vanishes, and $\dfrac{d\Phi}{d\varphi}=\sin\varphi$ can vanish only for $\varphi=m\pi$, that is, outside $\mathrm{R}$.

So in the region $\mathrm{R}$ we can draw one limit cycle and only one. I call it $\mathrm{C}$.

For the same reason, in the region $\mathrm{R}'$ we can draw one limit cycle and only one, which I call $\mathrm{C}'$.

This leads us, then, to a second system of cycles without contact, among which there are two limit cycles $\mathrm{C}$ and $\mathrm{C}'$ and infinitely many meridians.

The two cycles $\mathrm{C}$ and $\mathrm{C}'$ divide the torus into two regions $\mathrm{P}$ and $\mathrm{P}'$, both furrowed by cycles without contact. Consider the moving point whose motion our differential equations define. If, at the beginning, this moving point is in one of the two regions $\mathrm{P}$ or $\mathrm{P}'$, it can never leave it. So if its coordinate $\varphi$ starts out between $\varphi_1$ and $2\pi-\varphi_1$, it will always stay between $\varphi_0$ and $2\pi-\varphi_0$.

Moreover, once the moving point crosses one of the cycles without contact of the second system, it can never cross it again. As time increases without bound, the moving point will approach one of the two cycles $\mathrm{C}$ and $\mathrm{C}'$ asymptotically.

\Folio{141}%
In other words, to go back to the language of Chapter X, the orbit of the moving point will be unstable.

The second example we will consider is even simpler than the preceding one.

I will simply write
\[
\frac{d\omega}{dt}=a,\qquad \frac{d\varphi}{dt}=b,
\]
where $a$ and $b$ are two positive constants. We see at once that all the parallels and all the meridians are cycles without contact, and that the general integral reads
\[
\frac{\omega}{a}=\frac{\varphi}{b}=\mathrm{const.}
\]

If the ratio $\dfrac{a}{b}$ is commensurable, all the trajectories are closed. So there is stability.

Now suppose the ratio $\dfrac{a}{b}$ is incommensurable. There will still be stability in this sense. If we take a portion $p$ of the torus, however small, any of the trajectories will cross it infinitely many times. If the moving point starts at a certain point $\mathrm{A}$, it will never pass through that point again, but it will pass through points infinitely close to it infinitely many times.

Consider the curve
\[
\omega=c\varphi+d,
\]
where $c$ is a commensurable constant and $d$ is any constant. This curve will be a closed cycle, and it is easy to see that it will always be a cycle without contact.

So we can draw infinitely many systems of cycles without contact on the torus, and among them there will be no limit cycles.

These two examples are already enough for us to see that the presence of a limit cycle is a sign of instability, and the absence of such a cycle a sign of stability. But to see this important fact more clearly, we must go further into the question.

From now on, we will suppose that $\omega$ and $\varphi$ always increase with time, that is, that $\Omega$ and $\Phi$ are always positive, and that there are no singular points on the torus.

Consider the meridian $\varphi=0$, which will be a cycle without contact. Let $\mathrm{M}(0)$
\Folio{142}%
be a point on this meridian where the moving point is initially. Its coordinates will be
\[
(\varphi=0,\ \omega=\omega_0).
\]
As time increases, $\omega$ and $\varphi$ will increase as well, so that $\varphi$ will eventually equal $2\pi$. The moving point will then have reached a point $\mathrm{M}(1)$ on the cycle without contact $\varphi=0$ from which we started. This will be the consequent of the point $\mathrm{M}(0)$, and its coordinates will be
\[
(\varphi=2\pi,\ \omega=\omega_1).
\]

The two quantities $\omega_0$ and $\omega_1$ will be related in a certain way, which is just the law of consequence from Chapter V. I will write this law in two forms
\[
\omega_1=\psi(\omega_0),\qquad \omega_0=\theta(\omega_1).
\]

Our hypotheses let us state the following principles about this law of consequence.

\emph{First principle.} --- The function $\psi$ is continuous.

\emph{Second principle.} --- The function $\psi$ always increases with $\omega_0$, so that
\[
\frac{d\omega_1}{d\omega_0}>0,
\]
and we also have
\[
\psi(\omega_0+2\pi)=\psi(\omega_0)+2\pi.
\]

\emph{Third principle.} --- The function $\psi$ is holomorphic for all real values of $\omega_0$.

It is also clear that the function $\theta$ has the same properties as the function $\psi$.

Now let $\mathrm{M}(1)$, $\mathrm{M}(2)$, \ldots, $\mathrm{M}(i)$ be the successive consequents and $\mathrm{M}(-1)$, $\mathrm{M}(-2)$, \ldots, $\mathrm{M}(-i)$ the successive antecedents of $\mathrm{M}(0)$. The equations giving their coordinates $\omega_1$, $\omega_2$, \ldots, $\omega_{-1}$, $\omega_{-2}$, \ldots{} are
\[
\begin{alignedat}{4}\omega_1&=\psi(\omega_0),&\qquad \omega_2&=\psi\psi(\omega_0),&\qquad \omega_3&=\psi\psi\psi(\omega_0),&\qquad &\ldots,\\
\omega_{-1}&=\theta(\omega_0),&\qquad \omega_{-2}&=\theta\theta(\omega_0),&\qquad \omega_{-3}&=\theta\theta\theta(\omega_0),&\qquad &\ldots.\end{alignedat}
\]

The points $\mathrm{M}$ form a set of points that I will call $\mathrm{P}$, following the notation Mr. Cantor adopted. I will write $\mathrm{P}'$ for the derived set of $\mathrm{P}$. This is the set of points with infinitely many
\Folio{143}%
points of the set $\mathrm{P}$ in their neighborhood. Finally, I will use
\[
\mathrm{D}(\mathrm{P},\mathrm{Q})
\]
for the set of points common to two sets $\mathrm{P}$ and $\mathrm{Q}$. For more details on sets of points and on the use of this notation, I refer you to several memoirs by Mr. Cantor, published in German in the \emph{Mathematische Annalen} (vols.~15, 17, 20, 21) and in French in the \emph{Acta mathematica} (vol.~2, pp.~349--408).

I can then ask myself the following questions.

1\textsuperscript{o} What are the properties of the set $\mathrm{P}$ of points $\mathrm{M}$ and of its derived sets?

2\textsuperscript{o} In what circular order are the points $\mathrm{M}$ arranged on the meridian circle $\varphi=0$?

I will first prove that we have
\[
\mathrm{D}(\mathrm{P},\mathrm{P}')=0
\]
or
\[
\mathrm{D}(\mathrm{P},\mathrm{P}')=\mathrm{P}.
\]
In other words, if the set $\mathrm{P}$ has a point in common with its derived set $\mathrm{P}'$, then all its points belong to that derived set.

Indeed, let $\mathrm{M}(i)$ be a point of $\mathrm{P}$ belonging to $\mathrm{P}'$. By the definition of $\mathrm{P}'$, there will be infinitely many points belonging to $\mathrm{P}$ in the neighborhood of $\mathrm{M}(i)$. So we can find a sequence of points
\[
\mathrm{M}(k_1),\quad \mathrm{M}(k_2),\quad \ldots,\quad \mathrm{M}(k_p),\quad \ldots
\]
that belong to $\mathrm{P}$ and are such that
\[
\lim\mathrm{M}(k_p)=\mathrm{M}(i)\qquad \text{for}\qquad p=\infty.
\]
Now let $\mathrm{M}(\nu)$ be any point of $\mathrm{P}$. Consider the points
\[
\mathrm{M}(k_1-i+\nu),\quad \mathrm{M}(k_2-i+\nu),\quad \ldots,\quad \mathrm{M}(k_p-i+\nu),\quad \ldots.
\]
Since the function $\psi$ is continuous, we have
\[
\lim\mathrm{M}(k_p-i+\nu)=\mathrm{M}(\nu)\qquad \text{for}\qquad p=\infty.
\]
So $\mathrm{M}(\nu)$, and consequently every point of $\mathrm{P}$, belongs to $\mathrm{P}'$.
\begin{flushright}Q. E. D.\end{flushright}

The condition $\mathrm{D}(\mathrm{P},\mathrm{P}')=0$, in the language of Chapter X, means
\Folio{144}%
that the trajectory is unstable. Indeed, since the point $\mathrm{M}(0)$ does not belong to $\mathrm{P}'$, the moving point will never return to the neighborhood of its starting point. There is an exception, however, when the trajectory is closed.

\Stmt
\hypertarget{poincare-xv-en-theorem-xx}{}\textsc{Theorem XX.} — \emph{If for all trajectories we have $\mathrm{D}(\mathrm{P},\mathrm{P}')=0$, there is certainly a limit cycle, unless all the trajectories are closed.}

\Stmt
Indeed, let $\mathrm{N}(0)$ be a point of $\mathrm{P}'$, in whose neighborhood there are by definition infinitely many points of $\mathrm{P}$. Let $\mathrm{Q}$ be the set of points $\mathrm{N}(i)$, that is, the successive antecedents and consequents of $\mathrm{N}(0)$.

There cannot be a point of $\mathrm{Q}$ in every interval between any two points of $\mathrm{P}$. For there are infinitely many such intervals in the neighborhood of $\mathrm{N}(0)$. There would then be infinitely many points of $\mathrm{Q}$ there, which is impossible by the hypothesis
\[
\mathrm{D}(\mathrm{Q},\mathrm{Q}')=0.
\]
So let $\mathrm{M}(0)$ and $\mathrm{M}(i)$ be two points of $\mathrm{P}$ with no point of $\mathrm{Q}$ between them. There will be none between $\mathrm{M}(i)$ and $\mathrm{M}(2i)$ either. For if the point $\mathrm{N}(k)$ were between $\mathrm{M}(i)$ and $\mathrm{M}(2i)$, the point $\mathrm{N}(k-i)$ would be between $\mathrm{M}(0)$ and $\mathrm{M}(i)$, since the function $\psi$ is always increasing. Nor will there be any in the interval between $\mathrm{M}(pi)$ and $\mathrm{M}(pi+i)$. Moreover, if the point $\mathrm{M}(i)$ is to the right of the point $\mathrm{M}(0)$, for example, the point $\mathrm{M}(pi+i)$ will be to the right of $\mathrm{M}(pi)$. So as $p$ increases, the second coordinate $\omega$ of the point $\mathrm{M}(pi)$ will always vary in the same direction. It will, for example, keep increasing, but it cannot increase without bound, or $\mathrm{N}(0)$ would lie in one of the intervals. This coordinate $\omega$ will therefore tend to a certain limit corresponding to a point $\mathrm{P}(0)$ on the meridian circle. So we have
\[
\lim\mathrm{M}(pi)=\mathrm{P}(0)\qquad \text{for}\qquad p=\infty.
\]
From this we deduce
\[
\begin{aligned}\lim\mathrm{M}(pi+k)&=\mathrm{P}(k),\\
\lim\mathrm{M}(pi+i)&=\mathrm{P}(i),\\
\mathrm{P}(0)&=\mathrm{P}(i).\end{aligned}
\]

So the $i$\textsuperscript{th} consequent of the point $\mathrm{P}(0)$ is the point itself. Thus the trajectory through this point is closed, and it is easy to see that it is a limit cycle.

The condition $\mathrm{D}(\mathrm{P},\mathrm{P}')=\mathrm{P}$ means that the trajectory is stable. Indeed, to say
\Folio{145}%
that the starting point $\mathrm{M}(0)$ belongs to $\mathrm{P}'$ is to say that the moving point will return to its neighborhood infinitely many times.

So if we have $\mathrm{D}(\mathrm{P},\mathrm{P}')=\mathrm{P}$ for all trajectories, stability is certain. This is what happens, for example, in the second of the examples given above.

But we can ask whether it might also happen that we have $\mathrm{D}(\mathrm{P},\mathrm{P}')=0$ for some trajectories and $\mathrm{D}(\mathrm{P},\mathrm{P}')=\mathrm{P}$ for others. That will be the source of all the difficulties we meet in what follows.

Before going further, I will prove the following lemma.

\hypertarget{poincare-xv-en-lemma}{}\emph{Let $\mathrm{M}(0)$ and $\mathrm{N}(0)$ be any two points, and $\mathrm{M}(i)$ and $\mathrm{N}(i)$ their $i$\textsuperscript{th} consequents. If both of these last two points lie in the interval $\mathrm{M}(0)$, $\mathrm{N}(0)$, I say there will be a limit cycle.}

Indeed, if this holds, then the two points $\mathrm{M}(2i)$ and $\mathrm{N}(2i)$ will both lie in the interval $\mathrm{M}(i)\,\mathrm{N}(i)$, the two points $\mathrm{M}(3i)$ and $\mathrm{N}(3i)$ in the interval $\mathrm{M}(2i)\,\mathrm{N}(2i)$, \ldots. So as $p$ increases, the second coordinate $\omega$ of the point $\mathrm{M}(pi)$ will always vary in the same direction, though it cannot go beyond a certain limit. We conclude, as above, that there is a point $\mathrm{P}(0)$ such that
\[
\lim\mathrm{M}(pi)=\mathrm{P}(0)\qquad \text{for}\qquad p=\infty,
\]
and consequently that there is a limit cycle.

Let us now work out the circular order of the points $\mathrm{M}(i)$, leaving aside the case in which there is a limit cycle and the order is easy to determine.

Let $\alpha_0$ be the length of the arc $\mathrm{M}(0)\,\mathrm{M}(1)$, $\alpha_1$ that of $\mathrm{M}(1)\,\mathrm{M}(2)$, \ldots, and, in general, $\alpha_i$ that of $\mathrm{M}(i)\,\mathrm{M}(i+1)$. I say that the ratio
\[
\frac{\alpha_i+\alpha_{i+1}+\cdots+\alpha_{i+n}}{n}
\]
will, as we let $n$ increase without bound, tend to a definite finite limit, independent of $i$ but incommensurable with $2\pi r$.

Starting from the point $\mathrm{M}(0)$, take an arc $\mathrm{L}$ of the meridian circle equal in length to $k$ full circumferences, that is, to $2k\pi r$, and suppose that
\begin{equation}
\alpha_0+\alpha_1+\cdots+\alpha_\nu<2k\pi r<\alpha_0+\alpha_1+\alpha_2+\cdots+\alpha_{\nu+1}.
\tag{1}\label{poincare-xv-en-f145-eq1}
\end{equation}
By this inequality there are $\nu+2$ points of $\mathrm{P}$ on the arc $\mathrm{L}$, namely $\mathrm{M}(0)$, $\mathrm{M}(1)$, \ldots, $\mathrm{M}(\nu+1)$, and there are no more.

\Folio{146}%
To understand this proposition properly and avoid confusion, we need to make the following observation.

The second coordinate $\omega$ of a point $\mathrm{M}$ on the meridian circle $\varphi=0$ is not fully determined, for we get back to the same point by increasing $\omega$ by a multiple of $2\pi$. If we specify $\omega_0$, however, the coordinate $\omega_i$ of the successive consequents $\mathrm{M}(i)$ will be \emph{fully} determined by the equations
\[
\omega_1=\psi(\omega_0),\qquad \omega_i=\psi(\omega_{i-1}).
\]
So we will assume that we have specified $\omega_0$, and we can treat $\omega_i$ as fully determined.

In some cases, in place of the coordinate $\omega_i$ itself, it may be helpful to consider a quantity congruent to $\omega_i$ modulo $2\pi$ and lying between $\alpha$ and $\alpha+2\pi$ (where $\alpha$ is the second coordinate of a certain point $\mathrm{N}$ on the meridian circle). We will denote this quantity by $(\omega_i,\alpha)$ and call it the coordinate of the point $\mathrm{M}(i)$ reduced relative to the point $\mathrm{N}$.

Thus in the proof of \hyperlink{poincare-xv-en-theorem-xx}{theorem XX}, we said that when we increased $p$, the second coordinate $\omega_{pi}$ of the point $\mathrm{M}(pi)$ always varied in the same direction, never going beyond a certain limit. We meant this coordinate reduced relative to $\mathrm{N}(0)$, as opposed to the quantity $\omega_{pi}$ itself as we have just defined it.

In what follows, by contrast, we will always mean the coordinate $\omega_i$ itself, unless we say otherwise.

Thus when I say that the arc $\mathrm{L}$ contains the $\nu+2$ successive consequents $\mathrm{M}(0)$, $\mathrm{M}(1)$, \ldots, $\mathrm{M}(\nu+1)$, I mean that the coordinates $\omega_0$, $\omega_1$, \ldots, $\omega_{\nu+1}$ lie between $\omega_0$ and $\omega_0+2k\pi$.

In writing the inequalities \eqref{poincare-xv-en-f145-eq1}, I assumed that the arcs $\alpha_0$, $\alpha_1$, \ldots, $\alpha_i$ were all positive. And indeed they are. I can always assume that
\[
\omega_1>\omega_0,
\]
since we cannot have $\omega_1=\omega_0$, or we would have a closed trajectory, which is ruled out by our hypothesis. And if we had $\omega_1<\omega_0$, we would count the arcs $\omega$ in the opposite direction.

The second principle then gives
\[
\omega_{i+1}>\omega_i
\]
or
\[
\alpha_i>0.
\]
\begin{flushright}Q. E. D.\end{flushright}

\Folio{147}%
Now let $\mathrm{N}(0)$ be any point between $\mathrm{M}(0)$ and $\mathrm{M}(1)$, and $\omega'_0$ its coordinate, so that
\[
\omega_0<\omega'_0<\omega_1.
\]
Let $\omega'_i$ be the coordinate of its $i$\textsuperscript{th} consequent $\mathrm{N}(i)$. I say that
\[
\omega_i<\omega'_i<\omega_{i+1}.
\]
For if we had
\[
\omega'_i<\omega_i,
\]
the two points $\mathrm{N}(0)$ and $\mathrm{N}(i)$ would lie between $\mathrm{M}(0)$ and $\mathrm{M}(i)$, and if we had
\[
\omega'_i>\omega_{i+1},
\]
the two points $\mathrm{M}(1)$ and $\mathrm{M}(i+1)$ would lie between $\mathrm{N}(0)$ and $\mathrm{N}(i)$. In both cases, by a \hyperlink{poincare-xv-en-lemma}{lemma} proved above, there would be a limit cycle, which is ruled out by our hypothesis.

Likewise, if we had
\[
\omega_k<\omega'_0<\omega_{k+1},
\]
we would deduce
\[
\omega_{i+k}<\omega'_i<\omega_{i+k+1}.
\]
Further, by the inequality \eqref{poincare-xv-en-f145-eq1}, we have
\[
\omega_{\nu+1}<\omega_0+2k\pi<\omega_{\nu+2},
\]
and since
\[
\omega_1+2k\pi=\psi(\omega_0+2k\pi),
\]
we get
\[
\omega_{\nu+2}<\omega_1+2k\pi<\omega_{\nu+3}.
\]
So if we take an arc equal in length to $2k\pi r$, that is, to $\mathrm{L}$, starting from the point $\mathrm{M}(1)$, there will be $\nu+2$ points of $\mathrm{P}$ on this arc, namely $\mathrm{M}(1)$, $\mathrm{M}(2)$, \ldots, $\mathrm{M}(\nu+2)$.

By the same reasoning, we would see that if we take an arc equal to $\mathrm{L}$ starting from a point of $\mathrm{P}$, there will be $\nu+2$ points of $\mathrm{P}$ on this arc.

Now if we take a point $\mathrm{N}$ on the arc $\alpha_0$ and then an arc equal to $\mathrm{L}$ starting from this point $\mathrm{N}$, this arc will certainly contain the points $\mathrm{M}(1)$, $\mathrm{M}(2)$, \ldots, $\mathrm{M}(\nu+1)$. It may or may not contain the point $\mathrm{M}(\nu+2)$, and it certainly will not contain $\mathrm{M}(\nu+3)$.

We could reason in the same way if the point $\mathrm{N}$ lay on any arc $\alpha_i$. This gives the following conclusion.

The number of points of $\mathrm{P}$ on any arc of length $2k\pi r$ is $\nu+1$ or $\nu+2$.

\Folio{148}%
If we give $k$ a different value $k'$, a different value $\nu'$ will result for $\nu$. I consider the two intervals, one between $\dfrac{\nu+1}{k}$ and $\dfrac{\nu+2}{k}$ and the other between $\dfrac{\nu'+1}{k'}$ and $\dfrac{\nu'+2}{k'}$. I say these two intervals will have a part in common. Indeed, consider an arc of length $2kk'\pi r$ with $\mathrm{M}$ points of $\mathrm{P}$ on it. We have
\[
\begin{aligned}(\nu+1)k'&<\mathrm{M}<(\nu+2)k',\\
(\nu'+1)k&<\mathrm{M}<(\nu'+2)k,\end{aligned}
\]
which proves the proposition. The same would hold if we considered three or more values of $k$ and their intervals instead of just two.

Thus if we give $k$ all its positive integer values, all the intervals $\dfrac{\nu+1}{k}$, $\dfrac{\nu+2}{k}$ will have a part in common, and the length of the interval will also tend to zero.

So $\dfrac{\nu+1}{k}$ and $\dfrac{\nu+2}{k}$ will tend to a common, finite, definite limit, which I call $\mu$\Slp{h148a}.

The number $\mu$ cannot be commensurable.

Indeed, if it were equal to 2, for example, we would have to have
\[
\nu+1=2k\qquad \text{or}\qquad \nu+2=2k.
\]
For $k=1$, let $\nu+1=2$, $\nu+2=3$.

We have, for $k>1$,
\[
\nu+2\geqq 2k+1,
\]
hence
\[
\nu+2=2k+1.
\]
We can easily deduce that the circular order of the points $\mathrm{M}(i)$, where the index $i$ is positive, is the reverse of the following order
\[
[\mathrm{M}(0),\ \mathrm{M}(2),\ \mathrm{M}(4),\ \ldots,\ \text{ad inf.};\ \mathrm{M}(1),\ \mathrm{M}(3),\ \ldots,\ \text{ad inf.}],
\]
which would imply that a limit cycle exists.

If, on the other hand, for $k=1$ we had $\nu+2=2$, then for $k>1$ we would have
\[
\nu+2\leqq 2k,
\]
\Folio{149}%
hence
\[
\nu+2=2k.
\]

The circular order would then be the reverse of the preceding one, and again there would be a limit cycle.

So $\mu$ is incommensurable.

We will obviously have
\[
\lim\frac{\alpha_i+\alpha_{i+1}+\cdots+\alpha_{i+n}}{n}=\frac{2\pi r}{\mu}\qquad \text{for}\qquad n=\infty,
\]
as we said we would.

So we can say that the circular order of the points of $\mathrm{P}$ is characterized by a certain incommensurable number $\mu$, and this is the result we will now try to state more precisely.

To make it clear that $\nu$ is a function of $k$, I will write $\nu(k)$ instead of $\nu$. I will then consider the $\nu(k)+2$ points
\begin{equation}
\mathrm{M}(0),\quad \mathrm{M}(1),\quad \mathrm{M}(2),\quad \ldots,\quad \mathrm{M}[\nu(k)+1].
\tag{2}\label{poincare-xv-en-f149-eq2}
\end{equation}
Let us see in what circular order they lie.

We must first put $\mathrm{M}(0)$, $\mathrm{M}(1)$, \ldots, $\mathrm{M}[\nu(1)+1]$ on the meridian circle in order of their indices. Then $\mathrm{M}[\nu(1)+2]$ will go between $\mathrm{M}(0)$ and $\mathrm{M}(1)$, $\mathrm{M}[\nu(1)+3]$ between $\mathrm{M}(1)$ and $\mathrm{M}(2)$, and so on up to $\mathrm{M}[\nu(2)+1]$, which will go between $\mathrm{M}[\nu(1)+1]$ and $\mathrm{M}(0)$. The next point $\mathrm{M}[\nu(2)+2]$ will go between $\mathrm{M}(0)$ and $\mathrm{M}(1)$. It remains to see whether it will go before or after $\mathrm{M}[\nu(1)+2]$. It will go before if
\[
\nu(2)+2=2\nu(1)+3
\]
and after if
\[
\nu(2)+2=2\nu(1)+4,
\]
the only two possibilities.

We go on in this way, and we will never have any trouble placing a new point if we know the $k$ numbers
\[
\nu(1),\quad \nu(2),\quad \ldots,\quad \nu(k).
\]
So the circular order of the points \eqref{poincare-xv-en-f149-eq2} depends only on these $k$ numbers, that is, on $\mu$, and is the same as the order of the quantities $\mu i-\mathrm{E}(\mu i)$. But we can take $k$ as large as we like.

So \emph{the circular order of the points $\mathrm{M}(i)$ depends only on the incommensurable number $\mu$, and it is the same as that of the quantities $\mu i-\mathrm{E}(\mu i)$} [$\mathrm{E}(x)$ denoting, as usual, the greatest integer contained in $x$].

\Folio{150}%
It follows immediately from this theorem that between any two points of $\mathrm{P}$ there are infinitely many others. So between any two points of $\mathrm{P}$ there will always be points of $\mathrm{P}'$.

Let $\mathrm{N}$ be any point of $\mathrm{P}'$. By definition, there will be infinitely many points of $\mathrm{P}$ in the neighborhood of this point. Between any two of them there will always be a point of $\mathrm{P}'$. So there are infinitely many points of $\mathrm{P}'$ in the neighborhood of $\mathrm{N}$. That is, $\mathrm{N}$ belongs to $\mathrm{P}''$, the derived set of $\mathrm{P}'$. So we can write
\[
\mathrm{D}(\mathrm{P}',\mathrm{P}'')=\mathrm{P}'.
\]

On the other hand, a theorem of general set theory gives
\[
\mathrm{D}(\mathrm{P}',\mathrm{P}'')=\mathrm{P}'',
\]
hence
\[
\mathrm{P}'=\mathrm{P}''.
\]
Thus $\mathrm{P}'$ coincides with its derived set. It is therefore one of the sets Mr. Cantor calls perfect.

But as we know, Mr. Cantor divides linear perfect sets into two classes, those that are condensed in no interval and those that are condensed in certain intervals.

We can therefore make three hypotheses, which we will state in ordinary language again.

1\textsuperscript{o} We can suppose that all the points of the meridian circumference $\varphi=0$ belong to $\mathrm{P}'$.

2\textsuperscript{o} We can next suppose that there are certain arcs of this circumference all of whose points belong to $\mathrm{P}'$, though this does not hold for all the points of the circumference.

3\textsuperscript{o} Finally, we can suppose that there is no arc of this circumference all of whose points belong to $\mathrm{P}'$.

I will begin by showing that the second hypothesis has to be rejected. Indeed, if we adopted it, we could find an arc $\mathrm{AB}$ on the circumference all of whose points belong to $\mathrm{P}'$, but such that if we extend it beyond $\mathrm{A}$ or beyond $\mathrm{B}$, some points of the extension do not belong to $\mathrm{P}'$.

Let $\mathrm{A}_i$ and $\mathrm{B}_i$ be the $i$\textsuperscript{th} consequents of $\mathrm{A}$ and $\mathrm{B}$. The $i$\textsuperscript{th} consequents of the various points of the arc $\mathrm{AB}$ will be the various points of the arc $\mathrm{A}_i\mathrm{B}_i$, and obviously they must all belong to $\mathrm{P}'$.

I say that the two arcs $\mathrm{AB}$ and $\mathrm{A}_i\mathrm{B}_i$ cannot have any part in common.
\Folio{151}%
For if $\mathrm{A}$ and $\mathrm{B}$ lay on the arc $\mathrm{A}_i\mathrm{B}_i$, or if $\mathrm{A}_i$ and $\mathrm{B}_i$ lay on the arc $\mathrm{AB}$, there would be a limit cycle, contrary to our hypothesis. Now if the point $\mathrm{A}_i$ lay on the arc $\mathrm{AB}$ and $\mathrm{B}_i$ outside this arc (or if $\mathrm{B}_i$ lay on the arc $\mathrm{AB}$ and $\mathrm{A}_i$ outside it), all the points of the arc $\mathrm{B}\mathrm{B}_i$ (or all those of the arc $\mathrm{A}\mathrm{A}_i$), which extends the arc $\mathrm{AB}$ beyond the point $\mathrm{B}$ (or the point $\mathrm{A}$), would belong to $\mathrm{P}'$, contrary to the hypothesis above.

Let $\mathrm{M}(0)$ be a point of $\mathrm{P}$ on the arc $\mathrm{AB}$. The point $\mathrm{M}(i)$ will lie on the arc $\mathrm{A}_i\mathrm{B}_i$ and hence outside $\mathrm{AB}$. But since $i$ is arbitrary, there would be no consequent or antecedent of $\mathrm{M}(0)$ on the arc $\mathrm{AB}$, that is, no point of $\mathrm{P}$ except $\mathrm{M}(0)$. Yet all the points of the arc $\mathrm{AB}$ can belong to $\mathrm{P}'$ only if there are infinitely many points of $\mathrm{P}$ on the arc.

So the second hypothesis has to be rejected, and we still have to examine the first and the third.

The first hypothesis can certainly hold, since we have seen that it does hold for the equations
\[
\frac{d\omega}{dt}=a,\qquad \frac{d\varphi}{dt}=b,
\]
when the ratio $\dfrac{a}{b}$ is incommensurable.

I say first that if all the points of the circumference belong to $\mathrm{P}'$, this will be true whatever trajectory we used to form the sets $\mathrm{P}$ and $\mathrm{P}'$. Indeed, consider another trajectory cutting the meridian circle at a certain number of points that form a set $\mathrm{Q}$.

I say that the derived set $\mathrm{Q}'$ of $\mathrm{Q}$, like $\mathrm{P}'$, will consist of all the points of the circumference. Indeed, let $\mathrm{N}(0)$ be any point of this circumference, $\mathrm{N}(i)$ its $i$\textsuperscript{th} consequent, and $\mathrm{Q}$ the set of points $\mathrm{N}(i)$. By hypothesis, there are infinitely many points of $\mathrm{P}$ in the neighborhood of $\mathrm{N}(0)$, namely $\mathrm{M}(k_1)$, $\mathrm{M}(k_2)$, \ldots, $\mathrm{M}(k_n)$.

As $n$ increases without bound, the expression $\mu k_n-\mathrm{E}(\mu k_n)$ tends to a certain limit $h$. This limit characterizes the position of the point $\mathrm{N}(0)$ on the circumference.

I mean that the three points $\mathrm{M}(j)$, $\mathrm{M}(k)$, and $\mathrm{N}(0)$ will occur in the same circular order as the three numbers $\mu j-\mathrm{E}(\mu j)$, $\mu k-\mathrm{E}(\mu k)$, and $h$, whatever the indices $j$ and $k$ may be.

\Folio{152}%
We could easily see that the position of $\mathrm{N}(i)$ is characterized in the same way by the number $h+\mu i-\mathrm{E}(h+\mu i)$, and conclude that on every arc of the circumference there are infinitely many points of $\mathrm{Q}$. This amounts to saying that all the points of the circumference belong to $\mathrm{Q}'$.

As we have just seen, any point on the circumference is characterized by a certain number $h$. This number $h$ reduces to $\mu i-\mathrm{E}(\mu i)$ for a point $\mathrm{M}(i)$ that belongs to $\mathrm{P}$ and has coordinate $\omega_i$. It reduces to zero at the point $\mathrm{M}(0)$, whose coordinate is $\omega_0$. Moreover, as $\omega_i$ varies from $\omega_0$ to $\omega_0+2\pi$, $h$ increases steadily from zero to 1. This follows because the points of the circumference follow one another in the same circular order as their characteristic numbers.

So $h$ is an increasing function of $\omega$ between the limits $\omega_0$ and $\omega_0+2\pi$. We can therefore write, as a convergent trigonometric series,
\[
2\pi h=\Sigma\mathrm{A}_m\cos m\omega+\Sigma\mathrm{B}_m\sin m\omega
\]
or
\begin{equation}
2\pi h-\omega=\Sigma\mathrm{A}'_m\cos m\omega+\Sigma\mathrm{B}'_m\sin m\omega=\theta(\omega).
\tag{2}\label{poincare-xv-en-f152-eq2}
\end{equation}

The function $\theta(\omega)$ represented by the series \eqref{poincare-xv-en-f152-eq2} will be a continuous periodic function of $\omega$. We can then write the law of consequence as
\[
\omega_1+\theta(\omega_1)=\omega_0+\theta(\omega_0)+2\pi\mu.
\]

Let $\mathrm{N}(0)$ be a point of the meridian circle with characteristic number $h$. Construct the trajectory through $\mathrm{N}(0)$ and extend it until it meets the meridian circle again at $\mathrm{N}(1)$. If we assign the characteristic number $h$ to each point of this arc of trajectory $\mathrm{N}(0)$, $\mathrm{N}(1)$ [except for the point $\mathrm{N}(1)$], every point of the torus will have one characteristic number and only one. The expression
\[
2\pi h-\omega+\mu\varphi
\]
will be a continuous periodic function of $\omega$ and $\varphi$, expressible by a trigonometric series of the following form
\begin{equation}
\mathrm{H}(\omega,\varphi)=\Sigma\mathrm{A}_{mn}\cos(m\omega+n\varphi+\lambda_{mn}).
\tag{3}\label{poincare-xv-en-f152-eq3}
\end{equation}

The general integral of the equations in question then reads
\[
\omega=\mu\varphi+\mathrm{H}(\omega,\varphi)+\mathrm{const.}
\]

So we know in advance that this general integral can be expressed using
\Folio{153}%
a trigonometric series, but we have no method for calculating the coefficients of that series.

In the case before us,
\[
\mathrm{D}(\mathrm{P},\mathrm{P}')=\mathrm{P}
\]
for all trajectories, and however small a region we draw on the torus, every trajectory crosses it infinitely many times.

Let us now come to the third hypothesis, which, as we will see, amounts to supposing that $\mathrm{D}(\mathrm{P},\mathrm{P}')=\mathrm{P}$ for some trajectories and that $\mathrm{D}(\mathrm{P},\mathrm{P}')=0$ for others.

So suppose $\mathrm{P}'$ forms a perfect set that is condensed in no interval or, to put it in ordinary language, that we cannot find any arc of the circumference all of whose points belong to $\mathrm{P}'$. Since $\mathrm{P}'$ is a perfect set, we can certainly find on the circumference an arc $\mathrm{A}(0)\,\mathrm{B}(0)$ whose endpoints belong to $\mathrm{P}'$ and none of whose other points belong to $\mathrm{P}'$ (\emph{cf.} \textsc{Cantor}, \emph{Acta mathematica}, vol.~IV, fasc.~4).

Then all the arcs $\mathrm{A}(i)\,\mathrm{B}(i)$ will have the same property. It follows that two arcs $\mathrm{A}(i)\,\mathrm{B}(i)$ and $\mathrm{A}(k)\,\mathrm{B}(k)$ will have no part in common.

Cantor proved that if we have on a circumference, for example, a perfect set of points that is condensed in no interval (\emph{loc. cit.}), the points of the circumference fall into three categories.

1\textsuperscript{o} The points of certain arcs, no point of which belongs to the set.

2\textsuperscript{o} The endpoints of these arcs, which obviously belong to the set.

3\textsuperscript{o} Finally, the points of the set that are not endpoints of such arcs.

In the case before us, the arcs whose points lie outside the set are the arcs $\mathrm{A}(i)\,\mathrm{B}(i)$, and their endpoints are the points $\mathrm{A}(i)$ and $\mathrm{B}(i)$ themselves. Finally, to get the other points of the set $\mathrm{P}'$, we look for the points with infinitely many points $\mathrm{A}(i)$ and $\mathrm{B}(i)$ in their neighborhood.

So there will also be three kinds of trajectories.

1\textsuperscript{o} I will mention first the two trajectories that pass, one through the point $\mathrm{A}(0)$, the other through $\mathrm{B}(0)$, and that I will call the two trajectories $\mathrm{A}$ and $\mathrm{B}$. For these two trajectories, we obviously have
\[
\mathrm{D}(\mathrm{P},\mathrm{P}')=\mathrm{P}.
\]

\Folio{154}%
2\textsuperscript{o} Next come the trajectories that meet one of the arcs $\mathrm{A}(i)\,\mathrm{B}(i)$ and therefore meet them all. If the point $\mathrm{C}(0)$ of one of these trajectories lies on the arc $\mathrm{A}(0)\,\mathrm{B}(0)$, its $i$\textsuperscript{th} consequent $\mathrm{C}(i)$ will lie on the arc $\mathrm{A}(i)\,\mathrm{B}(i)$. In the neighborhood of any point of $\mathrm{P}'$, there are infinitely many points $\mathrm{A}(i)$ and $\mathrm{B}(i)$, so there will also be infinitely many points $\mathrm{C}(i)$. Thus if $\mathrm{Q}$ denotes the set of points $\mathrm{C}(i)$ and $\mathrm{Q}'$ its derived set, we have
\[
\mathrm{Q}'=\mathrm{P}'.
\]

It is also clear that
\[
\mathrm{D}(\mathrm{Q},\mathrm{Q}')=0.
\]

3\textsuperscript{o} Finally, there are trajectories that pass through points of the third category and consequently meet none of the arcs $\mathrm{A}(i)\,\mathrm{B}(i)$. For these trajectories, the set $\mathrm{P}'$ is still the same, and we also have
\[
\mathrm{D}(\mathrm{P},\mathrm{P}')=\mathrm{P}.
\]

Thus the set $\mathrm{P}'$ is the same for all trajectories, and we have
\[
\mathrm{D}(\mathrm{P},\mathrm{P}')=\mathrm{P}\qquad \text{or}\qquad 0,
\]
depending on the trajectory we are considering.

The arcs $\mathrm{A}(i)\,\mathrm{B}(i)$ follow one another in the same circular order as the numbers $\mu i-\mathrm{E}(\mu i)$.

The formulas
\[
\begin{gathered}\omega_1+\theta(\omega_1)=\omega_0+\theta(\omega_0)+2\pi\mu,\\
\omega=\mu\varphi+\mathrm{H}(\omega,\varphi)+\mathrm{const.},\end{gathered}
\]
where $\theta(\omega)$ and $\mathrm{H}(\omega,\varphi)$ denote trigonometric series representing continuous periodic functions, still hold here, but they no longer have the same scope. Indeed, the function $\omega+\theta(\omega)$ stays constant all along the arc $\mathrm{A}(i)\,\mathrm{B}(i)$, and likewise we would find regions on the torus where the function $\mathrm{H}(\omega,\varphi)+\mu\varphi-\omega$ keeps a constant value.

It remains to see whether this third hypothesis, whose consequences we have just worked out in part, can hold. In other words, is it compatible with the three principles we stated above about the law of consequence,
\[
\omega_1=\psi(\omega_0),
\]
and with the particular form of the differential equations we are considering?

I can affirm that it is compatible with the first two principles, according to which the function $\psi$ is continuous and increasing.

\Folio{155}%
Is it also compatible with the third principle, according to which the function $\psi$ is holomorphic? That is what remains to be examined.

We would have to find an example in which the third hypothesis holds, which I have been unable to do so far, or prove that it is impossible in every case.

I have not been able to reach that result either, and in fact I believe the hypothesis can hold. But in certain particular cases we can prove that it does not, and that we have to stay with the first hypothesis.

Let $\mathrm{C}(0)$ be a point of the meridian circumference and $\mathrm{C}(1)$, $\mathrm{C}(2)$, \ldots, $\mathrm{C}(i)$ its first through $i$\textsuperscript{th} consequents. We stop when we reach an $(i+1)$\textsuperscript{th} consequent lying on the arc $\mathrm{C}(0)\,\mathrm{C}(1)$. Now let $\mathrm{M}_0$ and $m_0$, $\mathrm{M}_1$ and $m_1$, \ldots, $\mathrm{M}_{i-1}$ and $m_{i-1}$, $\mathrm{M}_i$ and $m_i$ be the greatest and least values the derivative $\dfrac{d\omega_1}{d\omega_0}$ can take, respectively on the arc $\mathrm{C}(0)\,\mathrm{C}(1)$, the arc $\mathrm{C}(1)\,\mathrm{C}(2)$, \ldots, the arc $\mathrm{C}(i-1)\,\mathrm{C}(i)$, and finally the arc $\mathrm{C}(i)\,\mathrm{C}(0)$. If
\[
\mathrm{M}_0\mathrm{M}_1\mathrm{M}_2\ldots\mathrm{M}_{i-1}\mathrm{M}_i<1\qquad \text{and}\qquad \mathrm{M}_0\mathrm{M}_1\mathrm{M}_2\ldots\mathrm{M}_{i-1}<1
\]
or if
\[
m_0m_1m_2\ldots m_{i-1}m_i>1\qquad \text{and}\qquad m_0m_1m_2\ldots m_{i-1}>1,
\]
we can be sure that the third hypothesis must be rejected.

By the same method we can find, in every case, an upper bound for any of the arcs $\mathrm{A}(i)\,\mathrm{B}(i)$ defined above. If $\mathrm{M}$ is the maximum and $m$ the minimum of the derivative $\dfrac{d\omega_1}{d\omega_0}$, all the arcs $\mathrm{A}(i)\,\mathrm{B}(i)$ are smaller than
\[
\frac{2\pi}{\dfrac{1}{1-\dfrac{1}{\mathrm{M}}}+\dfrac{1}{1-m}}.
\]
We can make one more observation. Take the point $\mathrm{A}(0)$ and the trajectory $\mathrm{A}$ through it. Let $\mathrm{C}(0)$ and $\mathrm{D}(0)$ be two points very close to $\mathrm{A}(0)$, one on the right and the other on the left of it, and let $\mathrm{C}$ and $\mathrm{D}$ be the trajectories through these points. We can imagine three moving points $a$, $c$, $d$ tracing these three trajectories at the same time in such a way that all three are always on the same meridian circle. Then as time increases, the distance $ac$ will tend to zero and the distance
\Folio{156}%
$ad$ will not tend to zero, however close the points $\mathrm{C}(0)$ and $\mathrm{D}(0)$ are to $\mathrm{A}(0)$. In the first hypothesis, by contrast, the distance between two moving points $a$ and $c$ tracing two different trajectories cannot tend to zero. I have no doubt that someone can put this observation to good use, though I myself have been unable to make anything of it.

All these considerations have yet to lead me to a solution of the main question, and they have not enabled me to prove rigorously that the third hypothesis can actually hold.

Many other questions arise, too, closely tied to the last one. For example, we can ask how the characteristic number $\mu$, defined above, varies as we vary the coefficients of the differential equations. We can prove that this variation is continuous. But we can suppose that for certain values of these coefficients there is a limit cycle. The number $\mu$ can then be regarded as commensurable. If, for other values of the coefficients, the number $\mu$ is incommensurable (or commensurable without a limit cycle), and if we vary these coefficients continuously so as to pass through the values that give a limit cycle, then for those values the number $\mu$ will always have either a maximum or a minimum. This is certainly a starting point for a series of studies that will no doubt be fruitful, and I think I should draw researchers’ attention to them.

I also hope to be able to give more complete results on these questions in a later Chapter of this Memoir. I will return to them, in fact, after raising a series of problems later in this work, very much like the preceding one but more delicate still, and closely tied to the important question of the convergence of trigonometric series, in particular those used in celestial mechanics.

Before I finish, I would like to explain briefly the connection I just pointed out between the problem we have been considering and the methods of celestial mechanics.

We have seen that the general integral of the equations in question could be put in the form
\[
\omega-\mu\varphi-\mathrm{H}(\omega,\varphi)=\mathrm{const.},
\]
with $\mathrm{H}$ a trigonometric series. Suppose that our differential equation
\Folio{157}%
reads
\[
\frac{d\omega}{d\varphi}=\mu_0+\alpha\mathrm{F},
\]
where $\mu_0$ is a constant, $\alpha$ a very small coefficient, and $\mathrm{F}$ a polynomial in $\cos\omega$, $\sin\omega$, $\cos\varphi$, $\sin\varphi$, or better still a trigonometric series
\[
\mathrm{F}=\Sigma\mathrm{A}_{mn}\cos(m\omega+n\varphi+\lambda_{mn}).
\]
Then we have
\[
(\mu_0+\alpha\mathrm{F})\left(1-\frac{d\mathrm{H}}{d\omega}\right)=\mu+\frac{d\mathrm{H}}{d\varphi}.
\]
Suppose $\mu$ and $\mathrm{H}$ can be expanded in powers of $\alpha$, so that
\[
\begin{aligned}\mu&=\mu_0+\mu_1\alpha+\mu_2\alpha^2+\ldots,\\
\mathrm{H}&=\mathrm{H}_1\alpha+\mathrm{H}_2\alpha^2+\mathrm{H}_3\alpha^3+\ldots.\end{aligned}
\]
This gives
\[
\begin{gathered}\begin{aligned}\mu_0\frac{d\mathrm{H}_1}{d\omega}+\frac{d\mathrm{H}_1}{d\varphi}&=\mathrm{F}-\mu_1,\\
\mu_0\frac{d\mathrm{H}_2}{d\omega}+\frac{d\mathrm{H}_2}{d\varphi}&=\frac{d\mathrm{H}_1}{d\omega}\mathrm{F}-\mu_2,\\
\mu_0\frac{d\mathrm{H}_3}{d\omega}+\frac{d\mathrm{H}_3}{d\varphi}&=\frac{d\mathrm{H}_2}{d\omega}\mathrm{F}-\mu_3,\end{aligned}\\
\makebox[12em]{\dotfill}.\end{gathered}
\]
We choose the constants $\mu_1$, $\mu_2$, $\mu_3$, \ldots{} so that the right-hand sides of the preceding equalities are trigonometric series with their constant term removed. It will then be possible (if $\mu_0$ is incommensurable) to find trigonometric series $\mathrm{H}_1$, $\mathrm{H}_2$, \ldots{} that \emph{formally} satisfy the preceding equations.

It is impossible not to be struck by how much this method of approximation resembles Mr. Lindstedt’s method in celestial mechanics, or to miss how closely the convergence of the procedure I have just described is tied to the convergence of the series used by the learned astronomer of Dorpat. But the problem we are dealing with here is obviously much simpler than the analogous questions in celestial mechanics, and though the difficulties are of the same kind, they are fewer and no doubt easier to overcome. That is what led me to dwell on the question I have taken up in this Chapter, and it will no doubt bring me back to it as I find new results.

\Folio{158}%
In the fourth Part of this work, I will take up the study of second-order differential equations. I am therefore setting aside the first-order equations for now, with the intention of returning later to the problems about these equations that still have no solution, and comparing them with the analogous problems that will arise for equations of higher order.

\begin{quote}Paris, January~15, 1885.\end{quote}
\ornament

\par\Needspace{15\baselineskip}
\clearpage
\Unit{sing}
\Folio{159}%
\begin{headc}
{\Large\bfseries ON THE SINGULAR POINTS}\\[0.8em]
{\small OF}\\[0.8em]
{\large\bfseries DIFFERENTIAL EQUATIONS}
\end{headc}

\shortline

\begin{headu}
\emph{Comptes rendus de l’Académie des Sciences}, vol. 94, pp.~416--418 (February~13, 1882).
\end{headu}

\shortline

I consider two simultaneous differential equations
\begin{equation*}
\frac{dx}{\mathrm{X}}=\frac{dy}{\mathrm{Y}}=\frac{dz}{\mathrm{Z}},
\tag{1}
\end{equation*}
where $\mathrm{X}$, $\mathrm{Y}$, and $\mathrm{Z}$ are polynomials in $x$, $y$, and $z$. If I take $x$, $y$, and $z$ to be the coordinates of a point in space, these two equations define infinitely many skew curves that I call \emph{characteristics}.

Through each point in space passes one characteristic and only one. The only points that fail to satisfy this rule are the \emph{singular points}, that is, the points of intersection of the three surfaces
\begin{equation*}
\mathrm{X}=0,\qquad \mathrm{Y}=0,\qquad \mathrm{Z}=0.
\tag{2}
\end{equation*}

In general, these three surfaces will not intersect along a curve, and the singular points will be isolated. To classify them, we will consider the equation in $\mathrm{S}$
\begin{equation*}
\begin{vmatrix}
\dfrac{d\mathrm{X}}{dx}-\mathrm{S} & \dfrac{d\mathrm{X}}{dy} & \dfrac{d\mathrm{X}}{dz}\\\noalign{\vskip 5pt}
\dfrac{d\mathrm{Y}}{dx} & \dfrac{d\mathrm{Y}}{dy}-\mathrm{S} & \dfrac{d\mathrm{Y}}{dz}\\\noalign{\vskip 5pt}
\dfrac{d\mathrm{Z}}{dx} & \dfrac{d\mathrm{Z}}{dy} & \dfrac{d\mathrm{Z}}{dz}-\mathrm{S}
\end{vmatrix}
=0.
\tag{3}
\end{equation*}

We will suppose that this equation has neither a multiple root nor a zero root, as will generally be the case. There will then be four kinds of singular points.

\Folio{160}%
% ON THE SINGULAR POINTS OF DIFFERENTIAL EQUATIONS.
1\textsuperscript{o} The \emph{nodes}. The roots of equation (3) are all real and have the same sign. All the characteristics entering a small sphere drawn around the singular point converge at that point. An example is the equation
\[
\frac{dx}{x}=\frac{dy}{y}=\frac{dz}{z},
\]
whose general integral can be written
\[
\frac{x}{a}=\frac{y}{b}=\frac{z}{c},
\]
where $a$, $b$, and $c$ are the constants of integration.

2\textsuperscript{o} The \emph{saddles}. The roots of equation (3) are all real, but they do not all have the same sign. Infinitely many characteristics, which together form a surface, converge at the singular point. Outside this surface there is one other characteristic that passes through the singular point. The others always stay at a finite distance from that point. An example is the equation
\[
\frac{dx}{x}=\frac{dy}{y}=\frac{dz}{-z},
\]
whose general integral can be written
\[
\frac{x}{a}=\frac{y}{b}=\frac{1}{cz}.
\]
Infinitely many characteristics,
\[
\frac{x}{a}=\frac{y}{b},\qquad z=0,
\]
all lying on the surface $z=0$, pass through the origin. So does the characteristic
\[
x=y=0.
\]
The others stay at a finite distance from the origin.

3\textsuperscript{o} The \emph{foci}. Equation (3) has one real root and two conjugate imaginary roots whose sum has the same sign as the real root. One characteristic, and only one, passes through the focus. The others wind around it in the form of spirals and corkscrews, approaching it asymptotically.

4\textsuperscript{o} The \emph{saddle-foci}. Equation (3) has one real root and two conjugate imaginary roots whose sum does not have the same sign as the real root. One characteristic, and only one, passes through the singular point. Infinitely many
\Folio{161}%
% ON THE SINGULAR POINTS OF DIFFERENTIAL EQUATIONS.
others, which together form a surface, wind around the point, approaching it asymptotically. The others stay at a finite distance from that point.

An interesting special case occurs when the three surfaces (2) intersect along a common curve, which is then a \emph{singular line}.

Consider a point on this singular line. At this point, equation (3) has a zero root. There is always a characteristic passing through the singular point, and it is the singular line itself.

The points of a singular line, in turn, are of three kinds.

1\textsuperscript{o} The \emph{nodes}. Equation (3) has a zero root and two real roots of the same sign. Near these points, infinitely many characteristics, which together form a surface, converge at each point of the singular line.

2\textsuperscript{o} The \emph{saddles}. Equation (3) has a zero root and two real roots of opposite signs. Two characteristics pass through each point of the singular line (besides the singular line itself). The others stay at a finite distance from that line.

3\textsuperscript{o} The \emph{foci}. Equation (3) has a zero root, and the other two are conjugate imaginary roots. All the characteristics then approach the singular line asymptotically.

We would find singularities of higher order at the points that separate the arcs of the singular line whose points are all nodes from the arcs whose points are all saddles and from those whose points are all foci.

\ornament
% H. P. — I.                                              21

\par\Needspace{13\baselineskip}
\Unit{byseries}
\Folio{162}%
\begin{headc}
{\large\bfseries ON THE INTEGRATION}\\[0.8em]
{\small OF}\\[0.8em]
{\Large\bfseries DIFFERENTIAL EQUATIONS}\\[0.8em]
{\large BY SERIES}
\end{headc}

\shortline

\begin{headu}
\emph{Comptes rendus de l’Académie des Sciences}, vol. 94, pp.~577--578 (February~27, 1882).
\end{headu}

\shortline

Cauchy proved long ago that if we have a set of simultaneous differential equations such as
\[
\frac{dy}{dx}=f_1(x,y,z,t),\qquad \frac{dz}{dx}=f_2(x,y,z,t),\qquad \frac{dt}{dx}=f_3(x,y,z,t),
\]
the integrals can be expanded in convergent series arranged in powers of $x-x_0$, where $x_0$ is the initial value of the variable $x$. Unfortunately, these series remain convergent only for small values of $x-x_0$. So in most applications, such as computing perturbations, other series have been preferred, trigonometric series in particular.

I thought it might be of some interest to see whether differential equations could be integrated by series that remain convergent for all \emph{real} values of the variable. Here is how we can proceed. We can reduce any system of algebraic relations between an equal number of functions of one independent variable and their derivatives to the following form
\begin{equation*}
\frac{dx_1}{\mathrm{X}_1}=\frac{dx_2}{\mathrm{X}_2}=\ldots=\frac{dx_n}{\mathrm{X}_n},
\tag{1}
\end{equation*}
where $\mathrm{X}_1$, $\mathrm{X}_2$, $\ldots$, and $\mathrm{X}_n$ are polynomials in $x_1$, $x_2$, $\ldots$, and $x_n$. I introduce
\Folio{163}%
% ON THE INTEGRATION OF DIFFERENTIAL EQUATIONS BY SERIES.
an auxiliary variable $s$ defined by the differential equation
\begin{equation*}
\frac{dx_1}{\mathrm{X}_1}=\frac{dx_2}{\mathrm{X}_2}=\ldots=\frac{dx_n}{\mathrm{X}_n}=\frac{ds}{\mathrm{X}_1^2+\mathrm{X}_2^2+\ldots+\mathrm{X}_n^2+1}.
\tag{2}
\end{equation*}

I prove that we can always find a number $\alpha$ such that $x_1$, $x_2$, $\ldots$, and $x_n$ can be expressed by series arranged in powers of
\[
\frac{e^{\alpha s}-1}{e^{\alpha s}+1}
\]
and convergent for all real values of $s$. The coefficients are rational functions of $\alpha$, of the coefficients of the polynomials $\mathrm{X}$, and of the initial values of the variables.

This formula lets us calculate $x_1$, $x_2$, $\ldots$, and $x_n$ as long as these quantities remain real and do not take values that make $\mathrm{X}_1$, $\mathrm{X}_2$, $\ldots$, and $\mathrm{X}_n$ all vanish at once. If, for example, we wanted to apply it to the equations of celestial mechanics, the series would remain convergent for all real values of time.

I wanted only to give an example showing that it was possible to integrate any differential equation by series that always converge for real values of the variable. But this problem has infinitely many solutions, and in each particular case we would have to find out which would be the most advantageous.

\ornament

\par\Needspace{13\baselineskip}
\Unit{trig}
\Folio{164}%
\begin{headc}
{\large ON}\\[0.8em]
{\Large\bfseries TRIGONOMETRIC SERIES}
\end{headc}

\shortline

\begin{headu}
\emph{Comptes rendus de l’Académie des Sciences}, vol. 101, pp.~1131--1134 (December~7, 1885).
\end{headu}

\shortline

Series of the following form
\[
\Sigma \mathrm{A}\sin\alpha t
\]
that converge without converging uniformly are of some interest because we come across similar series in celestial mechanics. In a communication I had the honor of presenting to the Academy on October~30, 1882, I showed that a function defined by such a series can become greater than any given quantity. But we may ask whether it “tends to infinity” (that is, whether after becoming greater than a given quantity it stays greater than that quantity), or whether its value oscillates with an amplitude that increases indefinitely. In the latter case, however large $t_0$ may be, we can always find a value of $t>t_0$ at which the function takes whatever value we wish.

I will show by two examples that both cases can occur. Let
\[
\mathrm{F}(t)=\sin t+\mathrm{A}\sin\frac{t}{2}+\mathrm{A}^2\sin\frac{t}{4}+\ldots+\mathrm{A}^n\sin\frac{t}{2^n}+\ldots.
\]
This series will converge absolutely if $\mathrm{A}<2$, but the convergence will fail to be uniform if $\mathrm{A}>1$. We then have
\[
\mathrm{F}(2t)=\mathrm{AF}(t)+\sin 2t,
\]
so
\begin{equation*}
\mathrm{F}(2t)>\mathrm{AF}(t)-1.
\tag{1}
\end{equation*}

\Folio{165}%
% ON TRIGONOMETRIC SERIES.
Now observe that, if we assume $t>0$,
\[
\sin t>t-\frac{t^3}{6},\qquad
\sin\frac{t}{2^n}>\frac{t}{2^n}\left(1-\frac{t^2}{6}\right),
\]
so
\begin{equation*}
\mathrm{F}(t)>\left(t-\frac{t^3}{6}\right)\frac{1}{1-\dfrac{\mathrm{A}}{2}}.
\tag{2}
\end{equation*}
Next take
\[
t_0<\frac{\sqrt{3}}{2},\qquad \text{hence}\qquad t_0-\frac{8t_0^3}{6}=\mathrm{B}>0.
\]
If $t_0<t<2t_0$, then by inequality (2) we will have
\[
\mathrm{F}(t)>\frac{\mathrm{B}}{1-\dfrac{\mathrm{A}}{2}}.
\]
Let $\theta$ be a positive quantity greater than 1. Set
\[
\mathrm{A}=\frac{2+\dfrac{2\theta}{\mathrm{B}}}{2+\dfrac{\theta}{\mathrm{B}}},\qquad
\frac{\theta}{\mathrm{A}-1}=\frac{1}{\mathrm{A}-1}+h\qquad(h>0.
\]
$\mathrm{A}$ will indeed satisfy the conditions
\[
1<\mathrm{A}<2.
\]

Inequality (2) then gives
\[
\mathrm{F}(t)>\frac{1}{\mathrm{A}-1}+h\qquad(t_0<t<2t_0).
\]
Then inequality (1) will give
\[
\begin{array}{@{}l@{\qquad}l@{}}
\mathrm{F}(t)>\dfrac{1}{\mathrm{A}-1}+\mathrm{A}h & (2t_0<t<4t_0),\\\noalign{\vskip 5pt}
\mathrm{F}(t)>\dfrac{1}{\mathrm{A}-1}+\mathrm{A}^2h & (4t_0<t<8t_0),\\\noalign{\vskip 5pt}
\multicolumn{2}{@{}l@{}}{\ldots\ldots\ldots\ldots\ldots\ldots\ldots\ldots\ldots\ldots\ldots\ldots,}\\\noalign{\vskip 5pt}
\mathrm{F}(t)>\dfrac{1}{\mathrm{A}-1}+\mathrm{A}^nh & (2^nt_0<t<2^{n+1}t_0).
\end{array}
\]
We see then that the function $\mathrm{F}(t)$ stays positive throughout and “tends to infinity”.

Now take
\[
\mathrm{F}(t)=\sin t-\mathrm{A}\sin\frac{t}{2}+\mathrm{A}^2\sin\frac{t}{4}-\ldots+(-\mathrm{A})^n\sin\frac{t}{2^n}\pm\ldots,
\]
\Folio{166}%
% ON TRIGONOMETRIC SERIES.
so that
\[
\mathrm{F}(2t)=-\mathrm{AF}(t)+\sin 2t,
\]
hence
\[
-\mathrm{AF}(t)-1<\mathrm{F}(2t)<-\mathrm{AF}(t)+1.
\]

If $\mathrm{A}$ is between 1 and 2, the series will converge without converging uniformly. We can therefore find a value of $t$ for which $\mathrm{F}(t)$ is as large as we please in absolute value. We can thus be sure that $\mathrm{F}(t)$ can take either a very large positive value or a very large negative one.

In the first case, we can write
\[
\mathrm{F}(t)>\frac{1}{\mathrm{A}-1}+h,
\]
with $h$ positive and as large as we please. Then we will have
\[
\mathrm{F}(2t)<-\frac{1}{\mathrm{A}-1}-\mathrm{A}h,
\]
and $\mathrm{F}(2t)$ will be very large and negative.

In the second case, we can write
\[
\mathrm{F}(t)<-\frac{1}{\mathrm{A}-1}-h,
\]
with $h$ positive and very large, and we will get
\[
\mathrm{F}(2t)>\frac{1}{\mathrm{A}-1}+\mathrm{A}h,
\]
so that $\mathrm{F}(2t)$ will be very large and positive.

We can therefore be sure that $\mathrm{F}(t)$ can take very large positive and very large negative values in succession. Consequently, the value of this function will keep oscillating, and the amplitude of the oscillations will grow beyond every bound. In other words, $\mathrm{F}(t)$ takes every possible value infinitely many times.

\ornament

\par\Needspace{13\baselineskip}
\clearpage
\Unit{curves4}
\Folio{167}%
\begin{headc}
{\Large ON CURVES DEFINED}\\[0.8em]
{\small BY}\\[0.8em]
{\large DIFFERENTIAL EQUATIONS}
\end{headc}
\shortline

\begin{headu}
\emph{Journal de Mathématiques}, 4th series, vol.~2, pp.~151--217 (1886).
\end{headu}
\shortline

\Joined\Unit{ch16}

\ChapHead{CHAPTER XVI.}{SECOND-ORDER EQUATIONS; SINGULAR POINTS.}

We now turn to the study of higher-order differential equations. Here is how we shall write them. Let $x$, $y$, and $z$ be the coordinates of a moving point in space, and let $t$ be an auxiliary variable that we shall take to represent time. We shall write
\begin{equation}\tag{1}
\frac{dx}{dt}=\mathrm{X},\qquad \frac{dy}{dt}=\mathrm{Y},\qquad \frac{dz}{dt}=\mathrm{Z}.
\end{equation}
$\mathrm{X}$, $\mathrm{Y}$, and $\mathrm{Z}$ will be polynomials in $x$, $y$, and $z$. It is clear, in fact, that any equation of the second order and first degree can easily be reduced to this form.

Likewise, any equation of order $(n-1)$ and of the first degree can be put in the form
\begin{equation}\tag{2}
\frac{dx_1}{dt}=\mathrm{X}_1,\qquad \frac{dx_2}{dt}=\mathrm{X}_2,\qquad \ldots,\qquad \frac{dx_n}{dt}=\mathrm{X}_n,
\end{equation}
where $\mathrm{X}_1$, $\mathrm{X}_2$, $\ldots$, $\mathrm{X}_n$ are polynomials in $x_1$, $x_2$, $\ldots$, $x_n$. If we are dealing with an equation of order $(n-1)$ and of higher degree, we can write
\[
\frac{dx_1}{dt}=\mathrm{X}_1,\qquad \frac{dx_2}{dt}=\mathrm{X}_2,\qquad \ldots,\qquad \frac{dx_n}{dt}=\mathrm{X}_n,
\]
\Folio{168}%
where $\mathrm{X}_1$, $\mathrm{X}_2$, $\ldots$, $\mathrm{X}_n$ are polynomials in $x_1$, $x_2$, $\ldots$, $x_n$ and $z$, and $z$ is a function of $x_1$, $x_2$, $\ldots$, $x_n$ related to these variables by an algebraic relation
\[
\mathrm{F}(x_1,x_2,\ldots,x_n,z)=0,
\]
whose left side is a polynomial.

Let us introduce a new variable $\tau$. We can then write
\[
\begin{gathered}
\frac{dx_1}{d\tau}=\mathrm{X}_1\frac{d\mathrm{F}}{dz},\qquad \frac{dx_2}{d\tau}=\mathrm{X}_2\frac{d\mathrm{F}}{dz},\qquad \ldots,\qquad \frac{dx_n}{d\tau}=\mathrm{X}_n\frac{d\mathrm{F}}{dz}, \\
\frac{dz}{d\tau}=-\mathrm{X}_1\frac{d\mathrm{F}}{dx_1}-\mathrm{X}_2\frac{d\mathrm{F}}{dx_2}-\ldots-\mathrm{X}_n\frac{d\mathrm{F}}{dx_n}.
\end{gathered}
\]

Since the right sides of these new equations are polynomials in the $x$ variables and in $z$, the equations reduce to form (2). The order simply goes up by one.

If we wish to use, for equations (2), the kind of geometric representation we have used so far, we must take $x_1$, $x_2$, $\ldots$, $x_n$ as the coordinates of a point in $n$-dimensional space.

Geometry is then only a language, which may be more or less advantageous. It no longer gives a representation that speaks to the senses. We may nevertheless find ourselves using this language from time to time.

With second-order equations of form (1), on the other hand, which are the ones we shall study in particular, geometric representation retains all its advantages, and we shall continue to use it constantly.

Sometimes, too, instead of considering the trajectories of the moving point $(x,y,z)$ throughout space, we shall need to consider only the portions of these trajectories within a certain region of space. We shall then no longer need to suppose that the functions $\mathrm{X}$, $\mathrm{Y}$, and $\mathrm{Z}$ are polynomials. We need only suppose that they behave like polynomials within the region under consideration.

It is easy to see that one and only one trajectory passes through each point of space. The only possible exceptions are the points at which all three functions $\mathrm{X}$, $\mathrm{Y}$, and $\mathrm{Z}$ vanish, which are called \emph{singular points}.

The three equations
\[
\mathrm{X}=0,\qquad \mathrm{Y}=0,\qquad \mathrm{Z}=0
\]
represent three algebraic surfaces. It may happen that all three surfaces pass through the same curve. Then all points of this curve are
\Folio{169}%
singular, and we have a \emph{singular curve}. We shall return to this important case later.

For now let us consider only isolated singular points. Two cases can occur.

1\textsuperscript{o} Either the derivatives $\dfrac{d\mathrm{X}}{dx}$, $\dfrac{d\mathrm{X}}{dy}$, $\dfrac{d\mathrm{X}}{dz}$; $\dfrac{d\mathrm{Y}}{dx}$, $\dfrac{d\mathrm{Y}}{dy}$, $\dfrac{d\mathrm{Y}}{dz}$; $\dfrac{d\mathrm{Z}}{dx}$, $\dfrac{d\mathrm{Z}}{dy}$, $\dfrac{d\mathrm{Z}}{dz}$ do not all vanish at once. This is the case we shall study in detail.

2\textsuperscript{o} Or else these nine derivatives all vanish at once. Briot and Bouquet’s methods reduce this case to the preceding one (\emph{Journal de l’École Polytechnique}, Cahier XXXVI).

Let us suppose, then, that the nine derivatives do not all vanish at once and form the equation in $\mathrm{S}$
\begin{equation}\tag{3}
\begin{vmatrix}
\dfrac{d\mathrm{X}}{dx}-\mathrm{S} & \dfrac{d\mathrm{X}}{dy} & \dfrac{d\mathrm{X}}{dz} \\\noalign{\vskip 5pt}
\dfrac{d\mathrm{Y}}{dx} & \dfrac{d\mathrm{Y}}{dy}-\mathrm{S} & \dfrac{d\mathrm{Y}}{dz} \\\noalign{\vskip 5pt}
\dfrac{d\mathrm{Z}}{dx} & \dfrac{d\mathrm{Z}}{dy} & \dfrac{d\mathrm{Z}}{dz}-\mathrm{S}
\end{vmatrix}=0.
\end{equation}

This equation will have neither zero roots nor multiple roots if the polynomials $\mathrm{X}$, $\mathrm{Y}$, and $\mathrm{Z}$ are the most general of their degrees. I shall say nothing about the particular case in which the equation in $\mathrm{S}$ has zero or multiple roots. I shall simply refer to what I said about analogous cases in the first Part of this work (3rd series, vol.~VII, p.~391)\footnote{\emph{See} this volume, p.~18.}.

With this exceptional case ruled out, we have the following five hypotheses to examine.

\Stmt
\emph{First hypothesis.} --- The three roots of the equation in $\mathrm{S}$ are real and have the same sign. [We can suppose they are positive.]

In this case the general integrals of equations (1) can be put in the form
\begin{equation}\tag{4}
\frac{\mathrm{H}_1^{\mathrm{S}_1}}{\mathrm{A}_1}=\frac{\mathrm{H}_2^{\mathrm{S}_2}}{\mathrm{A}_2}=\frac{\mathrm{H}_3^{\mathrm{S}_3}}{\mathrm{A}_3}.
\end{equation}

In these relations, $\mathrm{H}_1$, $\mathrm{H}_2$, and $\mathrm{H}_3$ are functions of $x$, $y$, and $z$, holomorphic in the neighborhood of the singular point and vanishing at that point. $\mathrm{S}_1$, $\mathrm{S}_2$, and $\mathrm{S}_3$ are the roots of equation (3), and $\mathrm{A}_1$, $\mathrm{A}_2$, and $\mathrm{A}_3$ are constants of integration.
% H. P. — I. / 22
\Folio{170}%
This theorem was proved in my inaugural thesis (Paris, Gauthier-Villars, 1879, p.~70).

It is easy to see that equations (4) represent infinitely many curves, all passing through the singular point.

Thus in the case at hand, every trajectory passing through the neighborhood of the singular point converges at that point. The singular point is then called a \emph{node}.

\Stmt
\emph{Second hypothesis.} --- The three roots of the equation in $\mathrm{S}$ are real but do not all have the same sign.

Suppose, for example, that $\mathrm{S}_1$ and $\mathrm{S}_2$ are positive and $\mathrm{S}_3$ is negative.

We shall then be unable, in general, to put the integrals of equations (1) in form (4).

But the theorem of Briot and Bouquet in the memoir cited above tells us that there are three particular integrals of equations (1) of the form
\[
x=\varphi_1(u),\qquad y=\varphi_2(u),\qquad z=\varphi_3(u),
\]
where $\varphi_1$, $\varphi_2$, and $\varphi_3$ are holomorphic functions of the same variable $u$ and vanish with that variable if we take the singular point as the origin.

Briot and Bouquet do not present the theorem in quite this form, but it is easy to pass from the statement of these two geometers to the one just given.

In the case at hand these three integrals are real, so we already know for certain that three trajectories, which I shall call $\mathrm{T}_1$, $\mathrm{T}_2$, and $\mathrm{T}_3$, pass through the singular point.

To take the analysis further, let us make a linear change of variables, or change of coordinates, taking the singular point as origin and the tangents to the three trajectories $\mathrm{T}_1$, $\mathrm{T}_2$, and $\mathrm{T}_3$ as axes. After this change of coordinates equations (1) will keep the same form, and the roots of the equation in $\mathrm{S}$ will stay the same. The only change is that the first-degree terms of $\mathrm{X}$, $\mathrm{Y}$, and $\mathrm{Z}$ will reduce to
\[
\mathrm{S}_1x,\qquad \mathrm{S}_2y,\qquad \mathrm{S}_3z.
\]

With that understood, I say that the partial differential equation
\[
\mathrm{X}\frac{dz}{dx}+\mathrm{Y}\frac{dz}{dy}=\mathrm{Z}
\]
will admit a holomorphic integral that vanishes with $x$ and $y$.

\Folio{171}%
Indeed, there is a series in ascending powers of $x$ and $y$ that formally satisfies this equation. To form the coefficients of this series, let us put
\[
\mathrm{X}=\mathrm{S}_1x-\mathrm{X}',\qquad \mathrm{Y}=\mathrm{S}_2y-\mathrm{Y}',\qquad \mathrm{Z}=\mathrm{S}_3z+\mathrm{Z}',
\]
and then ask whether there is a series
\[
z=\Sigma\alpha_{mn}x^my^n
\]
that satisfies the given equation, which we shall write as
\begin{equation}\tag{5}
\mathrm{S}_1x\frac{dz}{dx}+\mathrm{S}_2y\frac{dz}{dy}-\mathrm{S}_3z=\mathrm{X}'\frac{dz}{dx}+\mathrm{Y}'\frac{dz}{dy}+\mathrm{Z}'.
\end{equation}

The coefficient $\alpha_{mn}$ of $x^my^n$ in the series we are looking for will be given by the equation
\[
(m\mathrm{S}_1+n\mathrm{S}_2-\mathrm{S}_3)\alpha_{mn}=\beta,
\]
where $\beta$ is a collection of terms depending on the coefficients of $\mathrm{X}'$, $\mathrm{Y}'$, $\mathrm{Z}'$, and on the coefficients $\alpha_{pq}$ for which $p$ and $q$ are smaller than $m$ and $n$, respectively. (One of the indices $p$ or $q$ may, however, equal the corresponding index $m$ or $n$, but we cannot have both $p=m$ and $q=n$.)

It remains to prove that the series we have just found converges. There would be no difficulty if $\mathrm{S}_3$ were positive like $\mathrm{S}_1$ and $\mathrm{S}_2$. In that case, in fact, we would only need to refer to the theorem from my inaugural thesis that I have already cited above.

But here $\mathrm{S}_3$ is negative, and we must use an auxiliary equation
\begin{equation}\tag{5 \emph{bis}}
\mathrm{S}_1x\frac{dz}{dx}+\mathrm{S}_2y\frac{dz}{dy}-\Sigma_3z=\mathrm{X}''\frac{dz}{dx}+\mathrm{Y}''\frac{dz}{dy}+\mathrm{Z}''.
\end{equation}

In this equation, $\Sigma_3$ is a positive quantity smaller than $\mathrm{S}_1$ and smaller than $\mathrm{S}_2$. The polynomials $\mathrm{X}''$, $\mathrm{Y}''$, $\mathrm{Z}''$ come from replacing each term in $\mathrm{X}'$, $\mathrm{Y}'$, and $\mathrm{Z}'$ by its absolute value.

There will then be a series
\[
\Sigma\alpha'_{mn}x^my^n,
\]
which will formally satisfy equation (5 \emph{bis}), and this series will converge since $\Sigma_3$ is positive.

The coefficient $\alpha'_{mn}$ follows from the equation
\[
(m\mathrm{S}_1+n\mathrm{S}_2-\Sigma_3)\alpha'_{mn}=\beta',
\]
where $\beta'$ is formed from the coefficients of $\mathrm{X}''$, $\mathrm{Y}''$, $\mathrm{Z}''$ and from the $\alpha'_{pq}$, just as $\beta$ is
\Folio{172}%
formed from the coefficients of $\mathrm{X}'$, $\mathrm{Y}'$, $\mathrm{Z}'$ and from the $\alpha_{pq}$. All the $\alpha'_{mn}$ are positive. Indeed, if this holds for all the $\alpha'_{pq}$, then $\beta'$ will be positive, since the coefficients of $\mathrm{X}''$, $\mathrm{Y}''$, $\mathrm{Z}''$ are positive.

Moreover, $m\mathrm{S}_1+n\mathrm{S}_2-\Sigma_3$ is always positive.

I say now that
\[
|\alpha_{mn}|<\alpha'_{mn}.
\]

Indeed, if this holds for indices less than $m$ and $n$, we shall have
\[
|\beta|<\beta'.
\]

We also have
\[
m\mathrm{S}_1+n\mathrm{S}_2-\mathrm{S}_3>m\mathrm{S}_1+n\mathrm{S}_2-\Sigma_3,
\]
since $\Sigma_3$ is positive and $\mathrm{S}_3$ is negative. Hence
\[
|\alpha_{mn}|<\alpha'_{mn},
\]
which proves that the series
\[
\Sigma\alpha_{mn}x^my^n
\]
converges.

Thus equation (5) does admit a holomorphic integral, as I said it would. In geometric language, this means that a surface $\mathrm{U}$ passes through the singular point and that infinitely many trajectories lie on it. The trajectories $\mathrm{T}_1$ and $\mathrm{T}_2$ lie on this surface, but the same is not true of $\mathrm{T}_3$.

If in equations (1) we replace $z$ by the series $\Sigma\alpha_{mn}x^my^n$, these equations take the form
\begin{equation}\tag{6}
\frac{dx}{dt}=\mathrm{X},\qquad \frac{dy}{dt}=\mathrm{Y},
\end{equation}
where $\mathrm{X}$ and $\mathrm{Y}$ are holomorphic functions of $x$ and $y$ and vanish with these variables. Their first-degree terms reduce to $\mathrm{S}_1x$ and $\mathrm{S}_2y$, in that order.

This brings us back to the case of first-order equations, where we had only two variables, $x$ and $y$, representing the coordinates of a point in a plane. The curves defined by equations (6) will be the projections of the trajectories lying on the surface $\mathrm{U}$. It is easy to check that the singular point is a node for these plane curves. We can therefore conclude as follows.

\emph{All the trajectories lying on the surface $\mathrm{U}$ will cross at the singular point.}

Moreover, it is easy to check that the other trajectories do not
\Folio{173}%
pass through the singular point. After coming more or less close to it, they move away and leave its domain.

Thus infinitely many trajectories, which together form a surface, pass through the singular point, as does one other isolated trajectory. All the others remain at a finite distance from that point.

The singular point will then be called a \emph{saddle}.

\Stmt
\emph{Third hypothesis.} --- Equation (3) has one real root and two conjugate imaginary roots whose sum has the same sign as the real root.

Let
\[
\mathrm{S}_1=\alpha+\beta i,\qquad \mathrm{S}_2=\alpha-\beta i\qquad \text{and}\qquad \mathrm{S}_3
\]
be these three roots. As in the first hypothesis, the general integral of equations (1) can be written
\[
\frac{\mathrm{H}_1^{\mathrm{S}_1}}{\mathrm{A}_1}=\frac{\mathrm{H}_2^{\mathrm{S}_2}}{\mathrm{A}_2}=\frac{\mathrm{H}_3^{\mathrm{S}_3}}{\mathrm{A}_3}.
\]

We can also put
\[
\mathrm{H}_1=\mathrm{K}+i\mathrm{K}',\qquad \mathrm{H}_2=\mathrm{K}-i\mathrm{K}',
\]
with $\mathrm{K}$ and $\mathrm{K}'$ \emph{real} holomorphic functions of $x$, $y$, and $z$.

Consider the general equation
\begin{equation}\tag{7}
\mathrm{K}^2+\mathrm{K}'^{2}+\mathrm{H}_3^2=\mathrm{const.}
\end{equation}

This equation represents infinitely many surfaces that enclose one another and enclose the singular point.

It is easy to check that no trajectory can cut any of these surfaces at more than one point, if the constant on the right side is sufficiently small. Indeed, the equations of any trajectory can be written
\[
\begin{aligned}
\mathrm{K}+i\mathrm{K}'&=(\mathrm{C}+i\mathrm{D})\mathrm{H}_3^{\gamma+i\delta}, \\
\mathrm{K}-i\mathrm{K}'&=(\mathrm{C}-i\mathrm{D})\mathrm{H}_3^{\gamma-i\delta},
\end{aligned}
\]
where $\mathrm{C}$, $\mathrm{D}$, $\gamma$, and $\delta$ are four real constants. (Notice that along any one trajectory $\mathrm{H}_3$ must always keep the same sign.) The surfaces (7) are therefore surfaces \emph{without contact}, analogous to the cycles without contact studied in the preceding Parts.

Once a trajectory has entered the interior of one of the surfaces (7), it will keep approaching the singular point, but it
\Folio{174}%
can approach it only asymptotically (as with the \emph{foci} in the first Part of this work). For it is easy to see that it cannot pass through the singular point with a definite tangent.

There is, however, one exception. We saw that, according to Briot and Bouquet, there are three trajectories $\mathrm{T}_1$, $\mathrm{T}_2$, and $\mathrm{T}_3$ whose equations can be written
\[
x=\varphi_1(u),\qquad y=\varphi_2(u),\qquad z=\varphi_3(u),
\]
with $\varphi_1$, $\varphi_2$, and $\varphi_3$ holomorphic functions of the same variable $u$.

Here two of these trajectories are imaginary, but another one is real and has the equation
\[
\mathrm{K}=\mathrm{K}'=0.
\]
This trajectory passes through the singular point with a definite tangent.

Now there are infinitely many trajectories on the surface
\[
\mathrm{H}_3=0.
\]
These are spirals like those we encountered in the first Part. The others will also be spirals, traced on the surfaces with general equation
\[
\frac{\mathrm{K}^2+\mathrm{K}'^{2}}{\mathrm{H}_3^{\frac{\mathrm{S}_1+\mathrm{S}_2}{\mathrm{S}_3}}}=\mathrm{const.}
\]

Depending on the value of $\mathrm{S}_3$, these will be ordinary surfaces with a single tangent plane or surfaces like the one formed by revolving a parabola about the tangent at its vertex.

In the second case the trajectories could be compared to corkscrews rather than spirals.

Singular points of this kind may be called \emph{foci}.

\Stmt
\emph{Fourth hypothesis.} --- Equation (3) has one real root and two conjugate imaginary roots whose sum has the opposite sign from the real root.

The integrals of equations (1) can then no longer be put in form (4). The three trajectories $\mathrm{T}_1$, $\mathrm{T}_2$, $\mathrm{T}_3$ defined above still exist, but only one of them, $\mathrm{T}_1$, is real.

We can make a change of coordinates that carries the origin to the singular point and reduces the first-degree terms of $\mathrm{X}$, $\mathrm{Y}$, and $\mathrm{Z}$, in that order, to
\[
\alpha x+\beta y,\qquad \gamma x+\delta y\quad \text{and}\quad \mathrm{S}_3z.
\]

\Folio{175}%
It then follows (and we can prove it as in the second case) that the equation
\[
\mathrm{X}\frac{dz}{dx}+\mathrm{Y}\frac{dz}{dy}=\mathrm{Z}
\]
will admit a holomorphic integral in $x$ and $y$ that vanishes with these variables.

Thus there is a surface passing through the origin on which infinitely many trajectories are traced. Let
\[
z=\varphi(x,y)
\]
be the equation of this surface. If we replace $z$ by $\varphi(x,y)$ in $\mathrm{X}$ and $\mathrm{Y}$, equations (1) reduce to first order and represent plane curves, the projections onto the $xy$-plane of the trajectories traced on the surface in question. It is easy to see that for these plane curves the origin is a focus.

So there is a surface on which infinitely many trajectories are traced, winding like spirals around the singular point and approaching it asymptotically.

There is also one trajectory $\mathrm{T}_1$ that passes through this singular point. All the others remain at a finite distance from it.

Such a point may be called a \emph{saddle-focus}.

\Stmt
\emph{Fifth hypothesis.} --- Equation (3) has one real root and two conjugate imaginary roots whose sum is zero.

We must treat this fifth case as both limiting and exceptional, since it will not arise if the polynomials $\mathrm{X}$, $\mathrm{Y}$, and $\mathrm{Z}$ are the most general of their degrees.

In this fifth case, the integrals of equations (1) will generally not be expressible in form (4).

If this did happen, however, and we put
\[
\begin{aligned}
\mathrm{H}_1&=\mathrm{K}+i\mathrm{K}', & \mathrm{H}_2&=\mathrm{K}-i\mathrm{K}', \\
\mathrm{S}_1&=i\alpha, & \mathrm{S}_2&=-i\alpha,
\end{aligned}
\]
we could easily see that all the trajectories lie on surfaces of the form
\[
\mathrm{K}^2+\mathrm{K}'^{2}=\mathrm{const.}
\]
We would then have a real trajectory $\mathrm{T}_1$ passing through the singular point with equation
\[
\mathrm{K}=\mathrm{K}'=0.
\]

We shall also have a surface $\mathrm{H}_3=0$ passing through the singular point,
\Folio{176}%
on which infinitely many trajectories will be traced. The trajectories traced on this surface will be closed curves enclosing the singular point.

The surfaces $\mathrm{K}^2+\mathrm{K}'^{2}=\mathrm{const.}$ are like sheaths enclosing the trajectory $\mathrm{T}_1$. We might compare them to cylinders with axis $\mathrm{T}_1$ that had been bent and deformed along with that trajectory.

The trajectories traced on this surface are then something like helices whose pitch would steadily decrease, so that the curve approaches the surface $\mathrm{H}_3=0$ asymptotically instead of extending to infinity.

Such a singular point will be called a \emph{center}.

If, on the other hand, the integrals cannot be put in form (4), the singular point will have the same properties as a focus or a saddle-focus.

I shall go no further into this exceptional case, though I may return to it later if I need it for some application. For the moment I shall simply refer to Chapter XI, where I studied the analogous singular points of first-order equations in detail.

Thus, leaving aside the limiting case we have just considered, the four kinds of singular points for second-order equations are saddles, nodes, foci, and saddle-foci.

It would be easy to extend this theory to equations of order $n$.

Just notice how rapidly the number of kinds of singular points grows as $n$ increases. We have seen, in fact, that there are 3 for $n=1$ and 4 for $n=2$. It is easy to see that there are 8 for $n=3$ and 10 for $n=4$.

Let us now examine the particular case in which the three surfaces
\[
\mathrm{X}=0,\qquad \mathrm{Y}=0,\qquad \mathrm{Z}=0
\]
intersect along the same curve, which is then a singular curve.

We shall change variables by putting
\begin{equation}\tag{7}
x=\varphi_1(x',y',z'),\qquad y=\varphi_2(x',y',z'),\qquad z=\varphi_3(x',y',z'),
\end{equation}
where $\varphi_1$, $\varphi_2$, and $\varphi_3$ are holomorphic functions in the domain under consideration.

We can always choose these holomorphic functions so that the singular curve has the new equations
\[
x'=y'=0.
\]

Indeed, let
\[
f(x,y,z)=0,\qquad f_1(x,y,z)=0
\]
\Folio{177}%
be the equations of the singular curve, and let
\[
x=\alpha,\qquad y=\beta,\qquad z=\gamma
\]
be the coordinates of a point on this curve. Let $f_2(x,y,z)$ be any holomorphic function that vanishes at the point $\mathrm{M}$. We shall put
\begin{equation}\tag{8}
\begin{cases}
x'=f(x,y,z), \\
y'=f_1(x,y,z), \\
z'=f_2(x,y,z).
\end{cases}
\end{equation}

We can always choose the function $f_2$ so that the functional determinant of $f$, $f_1$, and $f_2$ is nonzero at the point $\mathrm{M}$, and hence so that equations (8) can be solved in form (7).

The only exception would be if the singular curve had a double point or any other singularity at the point $\mathrm{M}$, which we shall not suppose.

It follows that we can always suppose that the singular curve is the $z$-axis and that the point on it under consideration is the origin.

Then $\mathrm{X}$, $\mathrm{Y}$, and $\mathrm{Z}$ will have to vanish whenever $x$ and $y$ are both zero.

We shall now make a further change of variables, this time a linear one, which will therefore be a simple change of axes.

It is clear from what precedes that the first-degree terms of $\mathrm{X}$, $\mathrm{Y}$, and $\mathrm{Z}$ must be of the form
\[
\alpha x+\alpha'y,\qquad \beta x+\beta'y,\qquad \gamma x+\gamma'y.
\]

I shall keep the singular line as the $z$-axis, but I shall change the $xy$-plane and choose the new $xy$-plane so that $\gamma$ and $\gamma'$ vanish.

We shall then form the following equation, analogous to equation (3) but here only of the second degree
\begin{equation}\tag{9}
\begin{vmatrix}
\alpha-\mathrm{S} & \alpha' \\
\beta & \beta'-\mathrm{S}
\end{vmatrix}=0.
\end{equation}

If this equation has two real roots of the same sign, or two conjugate imaginary roots whose sum is nonzero, the partial differential equation
\[
\mathrm{X}\frac{dz}{dx}+\mathrm{Y}\frac{dz}{dy}=\mathrm{Z}
\]
will admit a holomorphic integral vanishing with $x$ and $y$. To see this, we need only
% H. P. — I. / 23
\Folio{178}%
take up the argument we used in the second hypothesis.

So there is a surface passing through the singular point on which infinitely many trajectories are traced. To study the trajectories on this surface we can reduce the problem to first-order equations. We need only replace $z$ in equations (1) by its value from the equation of the surface. We see then that, for the trajectories traced on this surface, the singular point is a node if the roots of equation (9) are real and have the same sign, and a focus if these roots are conjugate imaginary roots.

Thus at a node, as at every point of the singular line sufficiently near it, infinitely many trajectories cross.

Around a focus and around every nearby point of the singular line, infinitely many trajectories wind, approaching these points asymptotically.

It remains to consider the case in which the two roots of equation (9) are real and have opposite signs. In this case the theorem of Briot and Bouquet cited above tells us that there are still two trajectories that pass through the singular point with a definite tangent. These are the two trajectories we called $\mathrm{T}_1$ and $\mathrm{T}_2$. The trajectory $\mathrm{T}_3$ reduces to the singular line itself. All the other trajectories remain at a finite distance from the singular point. Such a singular point will be called a \emph{saddle}.

Thus there are two trajectories through a saddle, as through every sufficiently nearby point of the singular line. All the other trajectories remain at a finite distance from the singular line.

There will therefore be arcs on a singular line whose points are all nodes, others whose points are all foci, and others whose points are all saddles. The points separating these arcs from one another, as well as the multiple points of the singular line, will have special singularities that I shall not discuss here.

I shall end this Chapter by giving a very simple example of each of the cases treated above.

\medskip
\textsc{Isolated singular points}: 1\textsuperscript{o} \emph{Nodes.} --- Let
\[
\frac{dx}{x}=\frac{dy}{y}=\frac{dz}{z}=dt.
\]

The trajectories are straight lines passing through the origin.

\Folio{179}%
2\textsuperscript{o} \emph{Saddles.} --- Let
\[
\frac{dx}{x}=\frac{dy}{y}=\frac{dz}{-z}=dt.
\]

On the surface $z=0$, which passes through the origin, infinitely many trajectories are traced, all straight lines through the origin. In addition, the $z$-axis is also a trajectory through the origin.

The other trajectories, with equations
\[
xz=\mathrm{const.},\qquad yz=\mathrm{const.},
\]
are hyperbolas that remain at a finite distance from the origin.

3\textsuperscript{o} \emph{Foci.}
\[
\frac{dx}{x+y}=\frac{dy}{-x+y}=\frac{dz}{z}=dt.
\]

Here the $z$-axis is the trajectory $\mathrm{T}_1$ that passes through the origin.

The surface $\mathrm{H}_3=0$ is simply the $xy$-plane. The other trajectories are traced on cones of revolution. They all project onto the $xy$-plane as logarithmic spirals, so they all approach the origin asymptotically.

Notice that here the surfaces whose general equation we wrote in the form
\[
\frac{\mathrm{K}^2+\mathrm{K}'^{2}}{\mathrm{H}_3^{\frac{\mathrm{S}_1+\mathrm{S}_2}{\mathrm{S}_3}}}=\mathrm{const.}
\]
reduce to cones of revolution. So they have neither of the two forms I ascribed to these surfaces. We are in fact dealing with an exceptional case.

If our differential equations had been
\[
\frac{dx}{x+y}=\frac{dy}{-x+y}=\frac{dz}{\alpha z},
\]
these surfaces would have had a single tangent plane for $\alpha<1$, and for $\alpha>1$ they would have been shaped like the surface generated by revolving a parabola about the tangent at its vertex. The only exception, then, is the case $\alpha=1$.

4\textsuperscript{o} \emph{Saddle-foci.} --- Let
\[
\frac{dx}{x+y}=\frac{dy}{-x+y}=\frac{dz}{-z}=dt.
\]

One trajectory, the $z$-axis, passes through the origin. Infinitely many others
\Folio{180}%
are traced in the $xy$-plane and are logarithmic spirals approaching the origin asymptotically.

The other trajectories lie on the surfaces
\[
(x^2+y^2)z^2=\mathrm{const.}
\]
and consequently remain at a finite distance from the origin.

5\textsuperscript{o} \emph{Centers.} --- Let
\[
\frac{dx}{y}=\frac{dy}{-x}=\frac{dz}{z}=dt.
\]

The trajectories have the general equation
\[
x^2+y^2=r^2,\qquad \operatorname{arc\,tang}\frac{y}{x}=\log z+\mathrm{A},
\]
where $\mathrm{A}$ and $r^2$ are two constants of integration. The trajectories are traced on cylinders of revolution. Only one of them, the $z$-axis, passes through the origin. Infinitely many reduce to circles lying in the $xy$-plane. The others are curves that wind indefinitely around the cylinders as they approach the $xy$-plane asymptotically.

\medskip
\textsc{Points of a singular line}: 6\textsuperscript{o} \emph{Nodes.}
\[
\frac{dx}{x}=\frac{dy}{y}=\frac{dz}{0}.
\]

The trajectories are straight lines parallel to the $xy$-plane and meeting the $z$-axis, which is the singular line.

7\textsuperscript{o} \emph{Saddles.}
\[
\frac{dx}{x}=\frac{dy}{-y}=\frac{dz}{0}.
\]

The straight lines $z=\mathrm{const.}$, $x=0$, and the straight lines $z=\mathrm{const.}$, $y=0$, are trajectories that meet the $z$-axis, that is, the singular line. The others lie on the hyperbolic cylinders
\[
xy=\mathrm{const.}
\]
and remain at a finite distance from the origin.

8\textsuperscript{o} \emph{Foci.}
\[
\frac{dx}{x+y}=\frac{dy}{-x+y}=\frac{dz}{0}.
\]

\Folio{181}%
The trajectories are logarithmic spirals lying in planes parallel to the $xy$-plane. They envelop the singular line as they approach it asymptotically.
\shortline
\par\Needspace{11\baselineskip}
\Unit{xvii}
 \ChapHead{CHAPTER XVII.}{INTEGRATION BY SERIES.}

We have seen that any differential equation can always be put in the form
\begin{equation}
\frac{dx_1}{dt}=\mathrm{X}_1,\qquad \frac{dx_2}{dt}=\mathrm{X}_2,\qquad \ldots,\qquad \frac{dx_n}{dt}=\mathrm{X}_n,
\tag{1}
\end{equation}
where the $\mathrm{X}$ are polynomials.

If we take $t$ to represent time, these equations define the motion of a point in $n$-dimensional space.

As time increases indefinitely, one of the following will happen:

1\textsuperscript{o} The moving point stays at a finite distance and does not draw indefinitely closer to a singular point;

2\textsuperscript{o} Or the moving point recedes to infinity;

3\textsuperscript{o} Or the moving point passes through a singular point after a finite time;

4\textsuperscript{o} Or the moving point draws indefinitely closer to a focus;

5\textsuperscript{o} Or the moving point returns to the neighborhood of a singular point infinitely often at finite intervals, so that its distance from that point can become smaller than any given quantity, only to become finite again between successive passages.

In other words, the distance from the moving point to any singular point may stay finite (the first and second cases), or tend to zero (the third and fourth cases), or oscillate so as to become smaller than any given quantity $\varepsilon$ without \emph{staying} smaller than that quantity $\varepsilon$, and therefore without tending to 0 (the fifth case).

\Folio{182}%
There are thus five kinds of trajectories, and it is easy to construct examples of all five.

It would plainly be of great interest to express $x_1,x_2,\ldots,x_n$ by series arranged in terms of various functions of time and convergent for all \emph{real} values of time, from $t=-\infty$ to $t=+\infty$.

It is always possible to solve this problem, and I will give a solution. But by its very nature the problem can be solved in infinitely many ways. There is no reason, then, to think that the solution I am about to give is always the most advantageous. On the contrary, it is extremely unlikely that the same solution will suit all possible special cases equally well. For each equation we want to integrate, we will therefore have to look for a solution like the one I will develop, but not identical to it, and try to choose it well by taking our cue from the particular conditions of the problem.

Let us introduce a new variable $s$ by writing
\begin{equation}
\frac{dx_1}{ds}=\mathrm{Y}_1,\qquad \frac{dx_2}{ds}=\mathrm{Y}_2,\qquad \ldots,\qquad \frac{dx_n}{ds}=\mathrm{Y}_n,
\tag{2}
\end{equation}
so that
\[
\frac{ds}{dt}=\frac{\mathrm{X}_1}{\mathrm{Y}_1}=\frac{\mathrm{X}_2}{\mathrm{Y}_2}=\cdots=\frac{\mathrm{X}_n}{\mathrm{Y}_n}.
\]

The $\mathrm{Y}$ will be functions of $x_1,x_2,\ldots,x_n$ satisfying the following conditions.

For all real values of the $x$, and for all values of the $x$ whose imaginary parts are between $-\beta$ and $+\beta$, the functions $\mathrm{Y}$ are holomorphic and their modulus is less than $\mathrm{M}$.

If, then, we have simultaneously
\[
|\text{Imaginary part of }x_1|<\beta,
\quad |\text{Imaginary part of }x_2|<\beta,
\quad \ldots,
\quad |\text{Imaginary part of }x_n|<\beta,
\]
we will likewise have simultaneously
\[
|\mathrm{Y}_1|<\mathrm{M},
\quad |\mathrm{Y}_2|<\mathrm{M},
\quad \ldots,
\quad |\mathrm{Y}_n|<\mathrm{M}
\]

Let
\[
x_1^0,x_2^0,\ldots,x_n^0
\]
be a system of real values of
\[
x_1,x_2,\ldots,x_n.
\]
\Folio{183}%
Whenever
\[
|x_1-x_1^0|<\beta,
\quad |x_2-x_2^0|<\beta,
\quad \ldots,
\quad |x_n-x_n^0|<\beta,
\]
the functions $\mathrm{Y}$ will be holomorphic and their modulus will be less than $\mathrm{M}$.

If, then, we expand $\mathrm{Y}$ in ascending powers of
\[
x_1-x_1^0,\quad x_2-x_2^0,\quad \ldots,
\quad x_n-x_n^0,
\]
its coefficients will be smaller than those of
\[
\frac{\mathrm{M}\beta}{\beta-x_1-x_2-\cdots-x_n+x_1^0+x_2^0+\cdots+x_n^0}=\mathrm{Z}.
\]

Using the notation of Chapter XI, we will write
\[
\mathrm{Y}\ll \mathrm{Z},
\]
with the $\mathrm{Y}$ and $\mathrm{Z}$ understood to be expanded in powers of the $x_i-x_i^0$.

Let $s_0$ be the real value of $s$ corresponding to the values $x_i^0$ of the $x_i$. Starting from equations (2), we can expand the $x$ in powers of $s-s_0$:
\[
x_1=\varphi_1(s),\qquad x_2=\varphi_2(s),\qquad \ldots,\qquad x_n=\varphi_n(s).
\]

If we now suppose that there is another moving point whose coordinates $x$ satisfy the equations
\begin{equation}
\frac{dx_1}{ds}=\frac{dx_2}{ds}=\cdots=\frac{dx_n}{ds}=\mathrm{Z},
\tag{2 \textit{bis}}
\end{equation}
we can also expand the coordinates of this new point in powers of $s-s_0$:
\[
x_1=\psi_1(s),\qquad x_2=\psi_2(s),\qquad \ldots,
\qquad x_n=\psi_n(s).
\]

The coefficients of the series $\psi$ will all be positive and greater than the corresponding coefficients of the series $\varphi$.

Let us find the values of the $\psi$, that is, integrate equations (2 \textit{bis}). We first get
\[
x_1-x_1^0=x_2-x_2^0=\cdots=x_n-x_n^0.
\]

Call the common value of these quantities $u$. Equations (2 \textit{bis})
then reduce to
\[
\frac{du}{ds}=\frac{\mathrm{M}}{1-\frac{nu}{\beta}},
\]
whence
\[
u-\frac{n u^2}{2\beta}=\mathrm{M}(s-s_0)
\]
\Folio{184}%
and finally
\[
nu=\beta-\sqrt{\beta^2-2\beta n\mathrm{M}(s-s_0)}.
\]

The radical vanishes at
\[
s-s_0=\frac{\beta}{2\mathrm{M}n}.
\]

Thus the series $\psi$ converge whenever
\[
|s-s_0|<\frac{\beta}{2\mathrm{M}n}.
\]

So the same is true of the series $\varphi$.

Thus the functions $\varphi(s)$ are holomorphic inside a circle of radius $\dfrac{\beta}{2\mathrm{M}n}$ centered at any point $s_0$ on the axis X of real quantities.

If we draw a parallel on either side of X at a distance $\dfrac{\beta}{2\mathrm{M}n}$ from X, these two parallels, with equation
\[
\operatorname{Partie\ imaginaire\ de}\ s=\pm\frac{\beta}{2\mathrm{M}n},
\]
will bound a strip B of the plane inside which the functions $\varphi$ will be holomorphic.

Let us find a conformal mapping (\emph{ähnliche Abbildung}) of this strip onto a disk. Let
\[
\nu=\frac{e^{\alpha s}-1}{e^{\alpha s}+1},\qquad \text{with}\qquad s=s_1+is_2.
\]
Let us find the condition for
\[
\operatorname{mod}\nu<1.
\]
We get
\[
\nu=\frac{e^{\alpha s_1}(\cos \alpha s_2+i\sin \alpha s_2)-1}{e^{\alpha s_1}(\cos \alpha s_2+i\sin \alpha s_2)+1},
\]
\[
\operatorname{mod}^2\nu=\frac{(e^{\alpha s_1}\cos\alpha s_2-1)^2+e^{2\alpha s_1}\sin^2\alpha s_2}{(e^{\alpha s_1}\cos\alpha s_2+1)^2+e^{2\alpha s_1}\sin^2\alpha s_2},
\]
or
\[
\operatorname{mod}^2\nu=\frac{e^{2\alpha s_1}+1-2e^{\alpha s_1}\cos\alpha s_2}{e^{2\alpha s_1}+1+2e^{\alpha s_1}\cos\alpha s_2}.
\]

For this quantity to be less than 1 it is necessary and sufficient that $\cos\alpha s_2$ be positive, or that
\[
|\alpha s_2|<\frac{\pi}{2}.
\]

\Folio{185}%
In other words, the point $s$ must lie inside a strip between the two lines
\[
s_2=\pm\frac{\pi}{2\alpha}.
\]

If we take
\[
\alpha=\frac{n\mathrm{M}\pi}{\beta},
\]
this strip will be the strip B, and the relation between $\nu$ and $s$ will define a conformal mapping of B onto the disk of center 0 and radius 1.

If we now consider $x_1,x_2,\ldots,x_n$ as functions not of $s$ but of $\nu$, they will be holomorphic inside this disk. They can therefore be expanded in series arranged in ascending powers of $\nu$ and convergent whenever the modulus of $\nu$ is less than 1.

The coefficients of these series can be calculated recursively.

Indeed, there is only one system of series in ascending powers of
\[
\frac{e^{\alpha s}-1}{e^{\alpha s}+1},
\]
that formally satisfy equations (2).

These series converge for all real values of $s$, for when $s$ is real the modulus of $\nu$ is less than 1.

I will now show that we can always choose a variable $s$ satisfying the preceding conditions. We need only take
\[
\frac{ds}{dt}=\frac{\mathrm{X}_i}{\mathrm{Y}_i}=1+\mathrm{X}_1^2+\mathrm{X}_2^2+\cdots+\mathrm{X}_n^2.
\]

I claim, first, that
\[
\mathrm{Y}_i=\frac{\mathrm{X}_i}{1+\Sigma \mathrm{X}^2}
\]
is holomorphic for all real values of the $x$. Indeed, this function could fail to be holomorphic only if
\[
1+\Sigma \mathrm{X}^2=0,
\]
which cannot happen when the $x$ are real.

Second, if the $\mathrm{X}$ are real, $\mathrm{Y}_i$ is always less than $\frac12$ in absolute value.

Let $x_1^0,x_2^0,\ldots,x_n^0$ be a system of real values of the $x$, and let $\Delta$ be a
\Folio{186}%
domain made up of all systems of values of the $x$ such that
\[
|x_1-x_1^0|<\rho,
\quad |x_2-x_2^0|<\rho,
\quad \ldots,
\quad |x_n-x_n^0|<\rho.
\]

We can call the quantity $\rho$ the \emph{radius}, and the system of values $x_1^0,x_2^0,\ldots,x_n^0$ the \emph{center of the domain} $\Delta$.

We can always take the radius of $\Delta$ small enough that inside this domain the $\mathrm{Y}$ remain holomorphic and less than 1 in absolute value; but for $\rho$ we will choose the largest value satisfying this condition.

I now claim that $\rho$ always remains greater than a constant $\rho_0$, whatever the center of the domain $\Delta$. Indeed, as the center moves continuously, $\rho$ also varies continuously. $\rho$ can never vanish for a system of finite values of $x_1^0,x_2^0,\ldots,x_n^0$, for otherwise the functions $\mathrm{Y}$ would fail to be holomorphic there.

It remains to show that when the center of $\Delta$ recedes indefinitely, $\rho$ does not tend to 0.

Suppose, for example, that $x_1^0$ increases indefinitely while the other quantities $x_i^0$ may either increase indefinitely as well or remain finite.

Let us change variables by putting
\[
x_1=\frac1{y_1},\qquad x_2=\frac{y_2}{y_1},\qquad \ldots,
\qquad x_n=\frac{y_n}{y_1},
\]
\[
x_1^0=\frac1{y_1^0},\qquad x_2^0=\frac{y_2^0}{y_1^0},\qquad \ldots.
\]

We can suppose that as $x_1^0$ increases indefinitely, the quantities $y_2^0,\ldots,y_n^0$ tend to finite limits. If they did not, we would only have to make a linear change of the $x$ variables.

We can always suppose: 1\textsuperscript{o} that the polynomials $\mathrm{X}_1,\mathrm{X}_2,\ldots,\mathrm{X}_n$ all have the same degree $m$; 2\textsuperscript{o} that the terms of degree $m$ in these $n$ polynomials cannot all vanish unless all the variables $x_1,x_2,\ldots,x_n$ also vanish. Indeed, if this were not so, we would make a linear change of variables (I mean here a linear fractional substitution).

With these assumptions in place, we put
\[
\mathrm{X}_i=\frac{1}{y_1^m}\mathrm{X}_i',
\]
\Folio{187}%
and get
\[
\mathrm{Y}_i=\frac{y_1^m \mathrm{X}_i'}{y_1^{2m}+\mathrm{X}_1'^2+\mathrm{X}_2'^2+\cdots+\mathrm{X}_n'^2}.
\]

This function could fail to be holomorphic in the $y$ (when the $y$ are real) only if we had simultaneously
\[
y_1=\mathrm{X}_1'=\mathrm{X}_2'=\cdots=\mathrm{X}_n'=0.
\]
Now this is impossible by the assumptions made above.

So if
\[
y_1^0=0,
\quad y_2^0,\ldots,y_n^0
\]
are a system of real values of the $y$, we can find a quantity $\rho'$ such that the functions $\mathrm{Y}$ are holomorphic and of modulus less than 1 whenever
\[
|y_1|<\rho',\quad |y_2-y_2^0|<\rho',\quad \ldots,
\quad |y_n-y_n^0|<\rho'.
\]

This is enough to show that $\rho$ does not tend to 0.

It follows that there is a quantity $\rho_0$ that is always smaller than $\rho$ and hence such that the $\mathrm{Y}$ are holomorphic and of modulus less than 1 whenever the imaginary parts of all the $x$ are less than $\rho_0$ in absolute value. \begin{flushright}Q. E. D.\end{flushright}

Thus, with the variable $s$ defined as above, the $x$ can be expanded in powers of
\[
\frac{e^{\alpha s}-1}{e^{\alpha s}+1},
\]
and the expansion is valid for all real values of $s$ or of $t$.

We saw, however, that there would be a difficulty if the highest-degree terms of the polynomials $\mathrm{X}$ could all vanish at once. As we said, it would suffice then to change variables. But it is simpler to proceed as follows: we can always find a polynomial $\mathrm{Z}$ of degree $m$ such that the terms of degree $m$ in the $n+1$ polynomials $\mathrm{X}_1,\mathrm{X}_2,\ldots,\mathrm{X}_n$ and $\mathrm{Z}$ cannot all vanish unless all the $x$ vanish. We would then put
\[
\mathrm{Y}_i=\frac{\mathrm{X}_i}{1+\mathrm{X}_1^2+\mathrm{X}_2^2+\cdots+\mathrm{X}_n^2+\mathrm{Z}^2},
\]
and prove, as before, that the $\mathrm{Y}$ remain holomorphic and
\Folio{188}%
of modulus less than 1 whenever the imaginary parts of the $x$ are less in absolute value than a given quantity $\rho_0$.

The series we have just defined, arranged in powers of
\[
\frac{e^{\alpha s}-1}{e^{\alpha s}+1},
\]
will all represent a trajectory. It should be noted, however, that if this trajectory comes to a singular point, it must be regarded as cut at that singular point, which we will take as a stopping point. Indeed, the moving point cannot (by the very form of the equations) reach a singular point except at infinite values of $s$ and $t$.

Among the equations one might be tempted to treat by the preceding method are those of the three-body problem, to which it does in fact apply.

The expansions in ascending powers of
\[
\frac{e^{\alpha s}-1}{e^{\alpha s}+1}
\]
will then be valid for all values of time.

The only exception would be if the initial data were such that two of the three bodies collided after a finite time. In fact, $s$ would then become infinite at the instant of collision. The formulas would therefore be valid only up to the instant of collision; but it is clear that for times after the collision the problem is illusory.

Now let $t$ be the time [I mean the actual time here, not the auxiliary time I introduced somewhat arbitrarily in equations (1)]. If we knew in advance that the distance between any two of the three bodies always stayed above a given bound (it may, of course, increase indefinitely), we could assert that the coordinates of the three bodies can be expanded in powers of
\[
\frac{e^{\alpha t}-1}{e^{\alpha t}+1}
\]
in series that always converge.

I do not think, however, that much can be gained by applying this method to celestial mechanics. I only meant, I repeat, to give an example, not to set out a method to be applied in all
\Folio{189}%
cases. There are infinitely many ways of choosing the variable $s$; the choice I made was quite arbitrary, and nothing prevents us from devising infinitely many methods like the one I have just described.

\ornament

\par\Needspace{11\baselineskip}
\Unit{xviii}
 \ChapHead{CHAPTER XVIII.}{DISTRIBUTION OF SINGULAR POINTS.}

This whole chapter will be an application of a theorem of Mr. Kronecker’s. This theorem is the subject of two memoirs entitled \emph{Ueber Systeme von Functionen mehrerer Variabeln}, and they were published in the \emph{Monatsberichte} of the Berlin Academy (March 1869, August 1869).

Let
\[
\mathrm{F}(x,y,z)=0
\]
be any surface, which I will suppose to be closed.

Let $d\omega$ be any element of this surface. Let
\[
\mathrm{S}=+\sqrt{\mathrm{X}^2+\mathrm{Y}^2+\mathrm{Z}^2},
\qquad
\Sigma=+\sqrt{\frac{d\mathrm{F}^2}{dx^2}+\frac{d\mathrm{F}^2}{dy^2}+\frac{d\mathrm{F}^2}{dz^2}},
\]
\[
\mathrm{R}=\frac1{\Sigma}
\begin{vmatrix}
0 & \dfrac{d\mathrm{F}}{dx} & \dfrac{d\mathrm{F}}{dy} & \dfrac{d\mathrm{F}}{dz}\\\noalign{\vskip 5pt}
\mathrm{X} & \dfrac{d\mathrm{X}}{dx} & \dfrac{d\mathrm{X}}{dy} & \dfrac{d\mathrm{X}}{dz}\\\noalign{\vskip 5pt}
\mathrm{Y} & \dfrac{d\mathrm{Y}}{dx} & \dfrac{d\mathrm{Y}}{dy} & \dfrac{d\mathrm{Y}}{dz}\\\noalign{\vskip 5pt}
\mathrm{Z} & \dfrac{d\mathrm{Z}}{dx} & \dfrac{d\mathrm{Z}}{dy} & \dfrac{d\mathrm{Z}}{dz}
\end{vmatrix}.
\]

The integral
\[
-\frac1{4\pi}\int\frac{\mathrm{R}\,d\omega}{\mathrm{S}^3},
\]
taken over all elements of the surface in question or of any closed sheet of it, will be called the \emph{index} of the surface or sheet.

Let, for example,
\[
\mathrm{X}=x,\qquad \mathrm{Y}=y,\qquad \mathrm{Z}=z,
\]
\[
\mathrm{F}=x^2+y^2+z^2-a^2.
\]
\Folio{190}%
Our surface is then a sphere enclosing the origin, which is a node.

We get
\[
\mathrm{S}=\sqrt{x^2+y^2+z^2}=a,
\qquad
\Sigma=\sqrt{4x^2+4y^2+4z^2}=2a,
\]
\[
\mathrm{R}=\frac1{2a}
\begin{vmatrix}
0&2x&2y&2z\\
x&1&0&0\\
y&0&1&0\\
z&0&0&1
\end{vmatrix}
=-\frac{x^2+y^2+z^2}{a}=-a.
\]

The index is then equal to
\[
-\frac1{4\pi}\int\frac{-a\,d\omega}{a^3}
=\frac1{4\pi a^2}\int d\omega.
\]

But $\int d\omega$ is the area of our sphere, $\mathrm{F}=0$, that is, $4\pi a^2$. The index is therefore 1.

If $\mathrm{X}=x$, $\mathrm{Y}=y$, and $\mathrm{Z}=-z$, the origin is a saddle and the index is $-1$.

If $\mathrm{X}=x$, $\mathrm{Y}=-y$, and $\mathrm{Z}=-z$, the origin is again a saddle, but the index is $+1$.

If $\mathrm{X}=-x$, $\mathrm{Y}=-y$, and $\mathrm{Z}=-z$, the origin is a node and the index is $-1$.

Here now is the general theorem that follows readily from Mr. Kronecker’s.

We will distinguish two kinds of singular points: positive singular points, for which the determinant
\begin{equation}
\begin{vmatrix}
\dfrac{d\mathrm{X}}{dx}&\dfrac{d\mathrm{X}}{dy}&\dfrac{d\mathrm{X}}{dz}\\\noalign{\vskip 5pt}
\dfrac{d\mathrm{Y}}{dx}&\dfrac{d\mathrm{Y}}{dy}&\dfrac{d\mathrm{Y}}{dz}\\\noalign{\vskip 5pt}
\dfrac{d\mathrm{Z}}{dx}&\dfrac{d\mathrm{Z}}{dy}&\dfrac{d\mathrm{Z}}{dz}
\end{vmatrix}
\tag{1}
\end{equation}
is positive, and negative singular points, for which this determinant is negative.

It is easy to see that there are positive nodes, foci, saddles, and saddle-foci, and, on the other hand, negative nodes, foci, saddles, and saddle-foci.

This is the opposite of what happens in the case of first-order equations
\[
\frac{dx}{dt}=\mathrm{X},
\qquad
\frac{dy}{dt}=\mathrm{Y}.
\]
\Folio{191}%
In this case, indeed, all nodes and foci are positive, and all saddles are negative.

By Mr. Kronecker’s theorem, the index of any closed surface equals the number of positive singular points inside it minus the number of negative singular points.

Suppose now that the surface in question is a \emph{surface without contact}, that is, that at no real point of this surface do we have
\[
\frac{d\mathrm{F}}{dx}\mathrm{X}+\frac{d\mathrm{F}}{dy}\mathrm{Y}+\frac{d\mathrm{F}}{dz}\mathrm{Z}=0.
\]

I will first distinguish two species of surfaces without contact: the positive species, for which
\[
\frac{d\mathrm{F}}{dt}=\frac{d\mathrm{F}}{dx}\mathrm{X}+\frac{d\mathrm{F}}{dy}\mathrm{Y}+\frac{d\mathrm{F}}{dz}\mathrm{Z}>0,
\]
and the negative species, for which
\[
\frac{d\mathrm{F}}{dt}=\frac{d\mathrm{F}}{dx}\mathrm{X}+\frac{d\mathrm{F}}{dy}\mathrm{Y}+\frac{d\mathrm{F}}{dz}\mathrm{Z}<0.
\]

To distinguish the two species, we should choose $\mathrm{F}$ so that $\mathrm{F}$ is greater outside the closed surface than inside it.

With this understood, I will show that the index of a surface without contact depends only on its species and its genus (from the standpoint of \emph{Analysis Situs}, cf. Part III, Chap. XII).

I will show that the index of a surface of positive species does not change if we replace $\mathrm{X},\mathrm{Y}$ and $\mathrm{Z}$ by $\dfrac{d\mathrm{F}}{dx}$, $\dfrac{d\mathrm{F}}{dy}$, and $\dfrac{d\mathrm{F}}{dz}$, and that the index of a surface of negative species does not change if we replace $\mathrm{X},\mathrm{Y}$ and $\mathrm{Z}$ by $-\dfrac{d\mathrm{F}}{dx}$, $-\dfrac{d\mathrm{F}}{dy}$, and $-\dfrac{d\mathrm{F}}{dz}$.

In fact, let us represent the velocity of the moving point by an arrow whose projections on the three axes are $\mathrm{X},\mathrm{Y}$ and $\mathrm{Z}$. An arrow will therefore pass through each point of our surface. All these arrows point outward if the surface is positive, and all point inward if the surface is negative.

We will now vary $\mathrm{X},\mathrm{Y},\mathrm{Z}$ and $\mathrm{F}$ continuously, so as to deform the surface and vary the arrows. The index will
\Folio{192}%
not change, provided that at no time during the deformation does the velocity vanish at any point of the surface.

This is what happens if the surface remains without contact throughout and keeps its genus and its species.

Thus the index of a surface without contact depends only on its genus and species. In particular, we can replace $\mathrm{X},\mathrm{Y}$ and $\mathrm{Z}$ by $\pm\dfrac{d\mathrm{F}}{dx}$, $\pm\dfrac{d\mathrm{F}}{dy}$, $\pm\dfrac{d\mathrm{F}}{dz}$, taking the sign $+$ or the sign $-$ according as the surface is positive or negative.

In particular, consider a sphere without contact. We saw from the example above,
\[
\mathrm{X}=x,\qquad \mathrm{Y}=y,\qquad \mathrm{Z}=z,
\qquad \mathrm{F}=x^2+y^2+z^2-a^2,
\]
that such a sphere has index $+1$ if it is positive. Its index is $-1$ if it is negative, as we see by putting
\[
\mathrm{X}=-x,
\qquad \mathrm{Y}=-y,
\qquad \mathrm{Z}=-z,
\qquad \mathrm{F}=x^2+y^2+z^2-a^2.
\]

Thus a surface without contact of genus 0 has index $\pm1$, according as it is positive or negative. In the case of the first-order equations
\[
\frac{dx}{dt}=\mathrm{X},
\qquad \frac{dy}{dt}=\mathrm{Y},
\]
a cycle without contact always had index $+1$, whether it was positive or negative.

The following consequences follow from this:

Inside a positive surface without contact of genus 0, there is one more positive singular point than negative singular points; if the surface is negative, there is one fewer.

Inside a surface without contact of genus 0 there is always at least one singular point.

Similar considerations, in the first-order case, led us to a relation between the numbers of saddles, foci, and nodes. We can expect nothing of the sort here. That relation, in fact, was between the number of positive singular points (the nodes and foci) and the number of negative singular points (the saddles). But in the case before us now, a node, saddle, focus, or saddle-focus
\Folio{193}%
can be positive just as well as negative. This is what prevents the relation I have just mentioned from generalizing.

Now take a positive surface without contact of genus 0, and a second surface without contact of genus 0, negative and inside the first. Let E be the space between the two surfaces. The difference of their indices is 2. So there are two more positive than negative singular points in E. (There would be two fewer if the positive surface were inside the negative one.)

Thus between two surfaces without contact of genus 0 and of different species there are always at least two singular points.

Let us now find the index of a surface without contact of genus 1. Let
\[
\mathrm{F}=(x^2+y^2+z^2+a^2)^2-4a^2(x^2+y^2)=c^4
\]
be the general equation of a family of surfaces, with $c^4$ an arbitrary parameter (surfaces generated by revolving a system of Cassini ovals).

The surfaces $\mathrm{F}=c^4$ are of genus 0 if $c>a$, and of genus 1 if $c<a$. If $c=a$, the surface $\mathrm{F}=a^4$ has a conical point.

The differential equations of the orthogonal trajectories of these surfaces will be
\[
\frac{dx}{dt}=\frac{d\mathrm{F}}{dx},
\qquad
\frac{dy}{dt}=\frac{d\mathrm{F}}{dy},
\qquad
\frac{dz}{dt}=\frac{d\mathrm{F}}{dz}.
\]

For these trajectories there is only one singular point, the origin, and this point is positive, as is easy to check.

Moreover, for these same trajectories the surfaces $\mathrm{F}=c^4$ will be positive surfaces without contact.

Take, then, two surfaces $\mathrm{F}=b^4$ and $\mathrm{F}=d^4$, $(b^4<a^4<d^4)$: the first will have genus 1 and the second genus 0. The index of the second is $+1$; let $\mathrm{I}$ be the index of the first. The difference of the indices must equal the number of positive singular points between the two surfaces minus the number of negative singular points. Now there is one positive singular point between the surfaces and no negative one. So we have
\[
1-\mathrm{I}=+1,
\]
whence
\[
\mathrm{I}=0.
\]

Thus the index of a positive surface without contact of genus 1 is zero, and the same would hold for a negative surface without contact of genus 1.

\Folio{194}%
By reasoning in the same way, we would find that the index of a surface without contact of genus $p$ is $-(p-1)$ if it is positive, and $+(p-1)$ if it is negative.

The immediate consequence is that inside any surface without contact there are always singular points, unless the surface is of genus 1, in which case we know nothing.

Take two surfaces without contact, one outside the other, and let E be the space between them.

If both surfaces are positive or both negative, E always contains singular points unless the two surfaces have the same genus.

If one surface is positive and the other negative, E always contains singular points unless one is of genus 0 and the other of genus 2, or both are of genus 1.

It is easy to extend the preceding results to the general case of the equations
\[
\frac{dx_1}{\mathrm{X}_1}=\frac{dx_2}{\mathrm{X}_2}=\cdots=\frac{dx_n}{\mathrm{X}_n}=dt.
\]

Indeed, let
\[
\mathrm{F}(x_1,x_2,\ldots,x_n)=0
\]
be the equation of a manifold of the $(n-1)$\textsuperscript{st} dimension (\emph{Mannigfaltigkeit}) that will play the same role in $n$-dimensional space as a surface in ordinary space.

Let $d\omega$ be any element of this manifold. Let
\[
\mathrm{S}=+\sqrt{\mathrm{X}_1^2+\mathrm{X}_2^2+\cdots+\mathrm{X}_n^2},
\]
\[
\Sigma=+\sqrt{\left(\frac{d\mathrm{F}}{dx_1}\right)^2+\left(\frac{d\mathrm{F}}{dx_2}\right)^2+\cdots+\left(\frac{d\mathrm{F}}{dx_n}\right)^2}.
\]

Let $\Delta$ be a determinant in which the first entry of the first column is 0; the $(i+1)$\textsuperscript{th} entry of the first column is $\mathrm{X}_i$; the $(i+1)$\textsuperscript{th} entry of the first row is $\dfrac{d\mathrm{F}}{dx_i}$; and finally the $(k+1)$\textsuperscript{th} entry of the $(i+1)$\textsuperscript{th} column is $\dfrac{d\mathrm{X}_k}{dx_i}$.

Let $\varpi$ be the integral
\[
\int d\omega,
\]
taken over all elements of the manifold
\[
x_1^2+x_2^2+\cdots+x_n^2=1.
\]

\Folio{195}%
The integral
\[
-\frac1{\varpi}\int\frac{\Delta\,d\omega}{\Sigma \mathrm{S}^n},
\]
taken over all elements of the manifold $\mathrm{F}=0$, will be called the \emph{index} of this manifold.

We will distinguish positive and negative singular points as in the special case already studied, and we will find that the index of a manifold is equal to the number of positive singular points inside it minus the number of negative singular points.

But here there is an important point to make. To classify the singular points, we form the equation in $\mathrm{S}$,
\[
\begin{vmatrix}
\dfrac{d\mathrm{X}_1}{dx_1}-\mathrm{S} & \dfrac{d\mathrm{X}_1}{dx_2} & \cdots & \dfrac{d\mathrm{X}_1}{dx_n}\\\noalign{\vskip 5pt}
\dfrac{d\mathrm{X}_2}{dx_1} & \dfrac{d\mathrm{X}_2}{dx_2}-\mathrm{S} & \cdots & \dfrac{d\mathrm{X}_2}{dx_n}\\\noalign{\vskip 5pt}
\cdots & \cdots & \cdots & \cdots\\\noalign{\vskip 5pt}
\dfrac{d\mathrm{X}_n}{dx_1} & \dfrac{d\mathrm{X}_n}{dx_2} & \cdots & \dfrac{d\mathrm{X}_n}{dx_n}-\mathrm{S}
\end{vmatrix}=0.
\]

Suppose this equation of degree $n$ has $p$ positive real roots, $q$ negative real roots, $2r$ nonreal roots with positive real part, and $2s$ nonreal roots with negative real part. We have
\[
p+q+2r+2s=n.
\]

The four numbers $p,q,r,s$ will characterize the singular point and tell us the shape of the trajectories near it. However, the points $(p,q,r,s)$ and the points $(q,p,s,r)$ must be regarded as of the same species, that is, the shape of the trajectories is the same in both cases.

Thus, if we set $n=3$, we see that for the equations
\[
\frac{dx}{dt}=x,
\qquad
\frac{dy}{dt}=y,
\qquad
\frac{dz}{dt}=z,
\]
the origin, which is a singular point characterized by the four numbers $(3,0,0,0)$, is a node, just as it is for the equations
\[
\frac{dx}{dt}=-x,
\qquad
\frac{dy}{dt}=-y,
\qquad
\frac{dz}{dt}=-z,
\]
where it is characterized by the four numbers $(0,3,0,0)$.

\Folio{196}%
Now a singular point is positive if $q$ is even, and negative if $q$ is odd.

It is easy to see that if $n$ is even,
\[
p\equiv q\pmod 2,
\]
and if $n$ is odd,
\[
p\equiv q+1\pmod 2.
\]

It follows that if $n$ is even, the two singular points $(p,q,r,s)$ and $(q,p,s,r)$ are both positive or both negative. If, on the contrary, $n$ is odd, the two singular points have opposite signs.

It follows that if $n$ is even, two singular points of the same species always have the same sign, and that this is no longer so if $n$ is odd.

Thus for $n=2$, foci and nodes are always positive and saddles always negative, while for $n=3$, nodes (as well as foci, saddles, and saddle-foci) can be positive or negative.

As we did above for surfaces, we will define manifolds of the $(n-1)$\textsuperscript{st} dimension without contact, which fall into two species, positive and negative.

From the standpoint of \emph{Analysis Situs}, a manifold of the $(n-1)$\textsuperscript{st} dimension will be characterized by its $n-2$ orders of connectivity as defined by Riemann (\emph{Gesammelte Werke}; Leipzig, Teubner, 1876, p. 448) and by Brioschi (\emph{Annali di Matematica}, vol. V).

The index of a manifold without contact will depend only on its orders of connectivity and its species.

Now consider two manifolds without contact having the same orders of connectivity, one positive and the other negative. Their indices will be equal and of the same sign if $n$ is even, equal in magnitude and of opposite sign if $n$ is odd.

A simply connected positive manifold without contact has index $+1$. There will be one more positive than negative singular points inside it.

If $n$ is even, singular points of the same species will always have the same sign, and so we will have a relation between the numbers of singular points of the different species. We will have no such relation if $n$ is odd. Thus we found such a relation for $n=2$, and did not find one for $n=3$.

Let $\mathrm{M}$ and $\mathrm{M}'$ be two manifolds without contact having the same orders of
\Folio{197}%
connectivity, the first positive, the second negative, and the first outside the second. Let E be the space between M and M$'$.

When $n$ is odd, E will always contain singular points if the index of M is nonzero, and in particular if M is simply connected. If $n$ is even, on the other hand, we will be able to assert nothing.

\ornament

\par\Needspace{11\baselineskip}
\Unit{xix}
 \ChapHead{CHAPTER XIX.}{STUDY OF CLOSED CURVES.}

Among the trajectories of a moving point, defined by the equations
\[
\frac{dx}{\mathrm{X}}=\frac{dy}{\mathrm{Y}}=\frac{dz}{\mathrm{Z}}=dt,
\]
there may be some that are closed curves. We shall see that for trajectories that come close enough to a closed trajectory, we can develop a theory quite analogous to the one we developed in Chapter XVI for trajectories that come close enough to a singular point; so that to some extent these closed curves play the same role as singular points.

We would first have to know how to tell whether there are any closed trajectories; but for the moment I cannot go into this question in much detail. I shall confine myself here to giving a simple example, reserving the right to come back to the question later.

Let there be a torus without contact with no singular point inside it. Cut it by meridian planes, and suppose that these planes, too, have no contact with the trajectories inside the torus.

Let us take a particular system of coordinates. Suppose first that we have chosen the axis of the torus as the $z$-axis and its plane of symmetry as the $x,y$-plane, so that its equation is written
\[
\left(x^2+y^2+z^2+\mathrm{R}^2-r^2\right)^2=4\mathrm{R}^2(x^2+y^2).
\]
Next put
\[
z=\eta,
\qquad x=(\xi+\mathrm{R})\cos\omega,
\qquad y=(\xi+\mathrm{R})\sin\omega,
\]
\Folio{198}%
so that the equation of the torus becomes
\[
\xi^2+\eta^2=r^2.
\]
Since the meridian planes $\omega=\mathrm{const.}$ are without contact, $\dfrac{d\omega}{dt}$ will always have the same sign, positive, for example. As for the torus, to fix ideas I shall suppose that it is a negative surface without contact, so that once the moving point has entered the torus it cannot get out again. Through the point $\mathrm{M}_0$ inside the torus with coordinates
\[
\xi=\xi_0,
\qquad \eta=\eta_0,
\qquad \omega=0,
\]
I draw a trajectory; after a certain time $t$, the moving point, having started from its initial position $\mathrm{M}_0$, will be at a point $\mathrm{M}_1$ inside the torus whose coordinates are
\[
\xi=\xi_1,
\qquad \eta=\eta_1,
\qquad \omega=2\pi.
\]
Put
\[
\Xi=\xi_1-\xi_0,
\qquad \mathrm{H}=\eta_1-\eta_0;
\]
$\Xi$ and $\mathrm{H}$ will be holomorphic functions of $\xi_0$ and $\eta_0$. If we have
\[
\Xi=\mathrm{H}=0,
\]
the trajectory through the point $\mathrm{M}_0$ will be closed.

In the meridian plane $\omega=0$, let us call the following integral the \emph{index} of an arbitrary curve
\[
\mathrm{F}(\xi_0,\eta_0)=0:
\]
\[
-\frac1{2\pi}\int \frac{\mathrm{R}\,ds}{\mathrm{S}^2},
\]
taken over all the elements $ds$ of the curve. In this expression we put, as in Mr. Kronecker’s integral,
\[
\mathrm{S}=\sqrt{\Xi^2+\mathrm{H}^2},
\qquad
\Sigma=\sqrt{\frac{d\mathrm{F}^2}{d\xi_0^2}+\frac{d\mathrm{F}^2}{d\eta_0^2}},
\]
and
\[
\mathrm{R}=\frac1{\Sigma}
\begin{vmatrix}
0&\dfrac{d\mathrm{F}}{d\xi_0}&\dfrac{d\mathrm{F}}{d\eta_0}\\\noalign{\vskip 5pt}
\Xi&\dfrac{d\Xi}{d\xi_0}&\dfrac{d\Xi}{d\eta_0}\\\noalign{\vskip 5pt}
\mathrm{H}&\dfrac{d\mathrm{H}}{d\xi_0}&\dfrac{d\mathrm{H}}{d\eta_0}
\end{vmatrix}.
\]
Consider in particular the curve
\[
\xi_0^2+\eta_0^2=r^2,
\]
\Folio{199}%
that is, the meridian circle of the torus. If we observe that all along this curve we have
\[
\xi_0\Xi+\eta_0\mathrm{H}<0,
\]
and consequently
\[
\Xi\frac{d\mathrm{F}}{d\xi_0}+\mathrm{H}\frac{d\mathrm{F}}{d\eta_0}<0,
\]
we shall see without difficulty that the index of our meridian circle is equal to $+1$.

Thus there is at least one point $\xi_0,\eta_0$ inside this circle at which $\Xi$ and $\mathrm{H}$ vanish; hence there is a closed trajectory inside the torus. \begin{flushright}Q. E. D.\end{flushright}

Let me recall, moreover, that in a note published in volume I of the \emph{Bulletin astronomique}, entitled \emph{Sur certaines solutions particulières du problème des trois corps}, I showed that the equations of celestial mechanics admit certain particular integrals that may, from one point of view, be taken to represent closed trajectories.

Suppose, then, that in one way or another we have proved the existence of a closed trajectory. Let $s$ be the arc of this trajectory, measured from a certain origin, and let $l$ be the total length of the curve. We shall use a particular system of coordinates.

Let O be the origin of arcs, and M any point of the closed trajectory. Let $s$ be the arc OM. At M I draw a plane normal to the trajectory and, in this plane, two perpendicular axes through M. Let $x$ and $y$ be the coordinates of a point in this normal plane with respect to the two axes.

An arbitrary point of space will then be determined by the three coordinates $x,y$ and $s$. This system of coordinates is suitable for representing a point very close to the closed trajectory.

Let $\mathrm{P}_0$ be a point in the normal plane $s=0$ with coordinates $x_0,y_0$ and $0$. If $x_0$ and $y_0$ are sufficiently small, the trajectory through $\mathrm{P}_0$ will meet all the normal planes in succession, in such a way that $s$ keeps increasing. It will finally meet the normal plane $s=l$, which is just the plane $s=0$ itself, at a point $\mathrm{P}_1$ with coordinates $x_1,y_1$ and $l$. If $x_0$ and $y_0$ are small enough, $x_1$ and $y_1$ are holomorphic functions of $x_0$ and $y_0$ that vanish when these variables vanish.
Let
\[
x_1=\alpha x_0+\beta y_0+\mathrm{R},
\qquad
y_1=\gamma x_0+\delta y_0+\mathrm{R}',
\]
\Folio{200}%
where $\mathrm{R}$ and $\mathrm{R}'$ denote collections of terms of degree higher than one in $x_0$ and $y_0$.

Put
\[
s=\frac{lt}{2\pi};
\]
the differential equations can then be written
\[
\frac{dx}{dt}=\mathrm{X},
\qquad
\frac{dy}{dt}=\mathrm{Y}.
\]
The functions $\mathrm{X}$ and $\mathrm{Y}$ will be series expanded in ascending powers of $x$ and $y$, and convergent if $x$ and $y$ are small enough. The coefficients of these series will themselves be trigonometric series arranged in sines and cosines of multiples of $t$. Finally, $\mathrm{X}$ and $\mathrm{Y}$ will vanish when $x$ and $y$ vanish. Let
\[
hx+ky,
\qquad
h'x+k'y
\]
be the terms of degree one in $\mathrm{X}$ and $\mathrm{Y}$. The coefficients $h,k,h'$ and $k'$ will, as we have said, be trigonometric series. Consider the equations
\[
\frac{dx}{dt}=hx+ky,
\qquad
\frac{dy}{dt}=h'x+k'y.
\]
Their integrals will have the following form:
\begin{equation}
\left\{
\begin{aligned}
x&=\mathrm{A}_1e^{\lambda_1t}\varphi_1(t)+\mathrm{A}_2e^{\lambda_2t}\varphi_2(t),\\
y&=\mathrm{A}_1e^{\lambda_1t}\psi_1(t)+\mathrm{A}_2e^{\lambda_2t}\psi_2(t).
\end{aligned}
\right.
\tag{1}
\end{equation}
Here $\mathrm{A}_1$ and $\mathrm{A}_2$ are constants of integration, and $\varphi_1,\varphi_2,\psi_1$ and $\psi_2$ will be trigonometric series. As for $\lambda_1$ and $\lambda_2$, they are constants given by the equation
\[
\begin{vmatrix}
\alpha-e^{2\lambda\pi}&\beta\\
\gamma&\delta-e^{2\lambda\pi}
\end{vmatrix}=0
\]
or
\begin{equation}
\mathrm{S}^2-(\alpha+\delta)\mathrm{S}+(\alpha\delta-\beta\gamma)=0,
\qquad
\mathrm{S}=e^{2\lambda\pi}.
\tag{2}
\end{equation}

Let us now study the various cases that may arise.

\Stmt
\emph{First case.} --- It may happen that the two roots of the equation in $\mathrm{S}$ are nonreal complex conjugates, and that their modulus is not equal to 1.

We then find
\[
\lambda_1=\lambda+i\lambda',
\qquad
\lambda_2=\lambda-i\lambda',
\qquad
\mathrm{A}_1=\mathrm{A}e^{i\theta},
\qquad
\mathrm{A}_2=\mathrm{A}e^{-i\theta},
\]
\[
\varphi_1=\varphi+i\varphi',
\qquad
\varphi_2=\varphi-i\varphi',
\qquad
\psi_1=\psi+i\psi',
\qquad
\psi_2=\psi-i\psi',
\]
\Folio{201}%
where $\lambda,\lambda',\mathrm{A},\theta,\varphi,\varphi',\psi$ and $\psi'$ are real. Moreover, $\lambda$ is not zero. To fix ideas, we shall suppose that
\[
\lambda>0.
\]
Equations (1) become
\begin{equation}
\left\{
\begin{aligned}
x&=\mathrm{A}e^{\lambda t}\left[\cos(\lambda't+\theta)\varphi(t)-\sin(\lambda't+\theta)\varphi'(t)\right],\\
y&=\mathrm{A}e^{\lambda t}\left[\cos(\lambda't+\theta)\psi(t)-\sin(\lambda't+\theta)\psi'(t)\right].
\end{aligned}
\right.
\tag{1 \textit{bis}}
\end{equation}
Put
\[
\mathrm{F}(x,y,t)=\frac{(x\psi'-y\varphi')^2+(x\psi-y\varphi)^2}{(\varphi\psi'-\psi\varphi')^2}.
\]
The surfaces
\[
\mathrm{F}(x,y,t)=\mathrm{C}
\]
will be, if $x,y$ and consequently $\mathrm{C}$ are small enough, surfaces of genus 1 containing the closed trajectory in their interior.

If we replace $x$ and $y$ in $\mathrm{F}$ by their values in (1 \textit{bis}), we find
\[
\mathrm{F}=\mathrm{A}^2e^{2\lambda t},
\]
whence
\[
\frac{\partial \mathrm{F}}{\partial t}=2\lambda \mathrm{A}^2e^{2\lambda t}>0.
\]
But if we observe that equations (1 \textit{bis}) are the integrals of the differential equations
\[
\frac{dx}{dt}=hx+ky,
\qquad
\frac{dy}{dt}=h'x+k'y,
\]
we shall see that
\[
\frac{\partial \mathrm{F}}{\partial t}=\frac{d\mathrm{F}}{dt}+\frac{d\mathrm{F}}{dx}(hx+ky)+\frac{d\mathrm{F}}{dy}(h'x+k'y).
\]
We therefore have
\[
\frac{d\mathrm{F}}{dt}+\frac{d\mathrm{F}}{dx}(hx+ky)+\frac{d\mathrm{F}}{dy}(h'x+k'y)>0.
\]
But if $x$ and $y$ are small enough, $hx+ky$ and $h'x+k'y$ will differ so little from $\mathrm{X}$ and $\mathrm{Y}$ that we shall have
\[
\frac{d\mathrm{F}}{dt}+\mathrm{X}\frac{d\mathrm{F}}{dx}+\mathrm{Y}\frac{d\mathrm{F}}{dy}>0.
\]
Thus the surfaces $\mathrm{F}=\mathrm{C}$ are surfaces without contact if $\mathrm{C}$ is small enough.

If $\lambda>0$, these surfaces are positive, and the moving point keeps moving away from the closed trajectory. If, on the other hand, $\lambda<0$, our surfaces are negative, and the moving point approaches the closed trajectory asymptotically.

\Stmt
\Folio{202}%
\emph{Second case.} --- It may happen next that the equation in $\mathrm{S}$ has two positive real roots, both greater than 1. Then $\lambda_1$ and $\lambda_2$ are real and positive.

Put
\[
\xi=\frac{x\psi_2-y\varphi_2}{\varphi_1\psi_2-\varphi_2\psi_1},
\qquad
\eta=\frac{x\psi_1-y\varphi_1}{\varphi_1\psi_2-\varphi_2\psi_1},
\qquad
\mathrm{F}=\xi^2+\eta^2.
\]
As before, we could see that if $\mathrm{C}$ is small enough, the surfaces $\mathrm{F}=\mathrm{C}$ are surfaces of genus 1 containing the closed trajectory, and that in addition we have
\[
\frac{d\mathrm{F}}{dt}+\mathrm{X}\frac{d\mathrm{F}}{dx}+\mathrm{Y}\frac{d\mathrm{F}}{dy}>0,
\]
which shows that the surfaces $\mathrm{F}=\mathrm{C}$ are without contact and positive. This proves that the moving point, infinitely close to the closed trajectory at $t=-\infty$, keeps moving away from it.

If, on the other hand, the two roots of the equation in $\mathrm{S}$ were real, positive, and both less than 1, the same analysis would show that the surfaces $\mathrm{F}=\mathrm{C}$ are without contact and negative. Consequently the moving point would approach the closed trajectory asymptotically.

\Stmt
\emph{Third case.} --- The two roots of the equation in $\mathrm{S}$ are both real and positive, but one is greater and the other less than 1. Then both $\lambda$ are real and have opposite signs.

I say that in this case we can draw in the normal plane $s=0$ two curves K and K$'$ that meet the closed trajectory at the point $x=0,y=0,s=0$ and, in addition, have the two following properties:

1\textsuperscript{o} Their equation can be put in the form
\[
x=\varphi(u),
\qquad
y=\psi(u),
\]
where $\varphi$ and $\psi$ are holomorphic functions of one and the same variable $u$, vanishing when that variable vanishes;

2\textsuperscript{o} If the point $x_0,y_0$ is on one of the curves K or K$'$, so is the point $x_1,y_1$.

Indeed, by a linear change of variables we can always bring the relations connecting $x_1,y_1$ with $x_0,y_0$ to the following form:
\begin{equation}
\left\{
\begin{aligned}
y_1&=\mathrm{S}_1y_0+\Phi_1(x_0,y_0),\\
x_1&=\mathrm{S}_2x_0+\Phi_2(x_0,y_0),
\end{aligned}
\right.
\tag{3}
\end{equation}
\Folio{203}%
where $\Phi_1$
and $\Phi_2$ are series arranged in ascending powers of $x_0$ and $y_0$, beginning with terms of degree two.

Let
\[
y=\alpha_2x^2+\alpha_3x^3+\cdots+\alpha_nx^n+\cdots=\psi(x)
\]
be the equation of the curve K. We must have identically
\[
\mathrm{S}_1\psi(x_0)+\Phi_1[x_0,\psi(x_0)]
=\psi\{\mathrm{S}_2x_0+\Phi_2[x_0,\psi(x_0)]\}.
\]
Equating coefficients on the two sides of this equality gives a series of relations that will successively determine
\[
\alpha_2,
\quad \alpha_3,
\quad \ldots,
\quad \alpha_n,
\quad \ldots.
\]
We shall suppose that $\mathrm{S}_1>1>\mathrm{S}_2$. We can always find two positive quantities $\mathrm{M}$ and $\beta$ such that, using the notation of Chapter XI, we have
\[
-\Phi_1(x_0,y_0)\ll\frac{\mathrm{M}\beta^2(x_0+y_0)^2}{1-\beta(x_0+y_0)},
\qquad
\Phi_2(x_0,y_0)\ll\frac{\mathrm{M}\beta^2(x_0+y_0)^2}{1-\beta(x_0+y_0)}.
\]
\leavevmode\hypertarget{poincare-curves-en-3bis}{}This granted, consider, alongside equations (3), the auxiliary equations
\begin{equation}
\left\{
\begin{aligned}
y_1&=\mathrm{S}_1y_0-\frac{\mathrm{M}\beta^2(x_0+y_0)^2}{1-\beta(x_0+y_0)},\\
x_1&=\mathrm{S}_2x_0\Slp{h203a}+\frac{\mathrm{M}\beta^2(x_0+y_0)^2}{1-\beta(x_0+y_0)}.
\end{aligned}
\right.
\tag{3 \textit{bis}}
\end{equation}
If we reason about equations (3 \textit{bis}) as we did about equations (3), we shall see that there is a series
\[
y=\alpha'_2x^2+\alpha'_3x^3+\cdots+\alpha'_nx^n+\cdots=\psi'(x)
\]
satisfying the condition
\[
\mathrm{S}_1\psi'(x_0)-\frac{\mathrm{M}\beta^2[x_0+\psi'(x_0)]^2}{1-\beta[x_0+\psi'(x_0)]}
=\psi'\left\{\mathrm{S}_2x_0+\frac{\mathrm{M}\beta^2[x_0+\psi'(x_0)]^2}{1-\beta[x_0+\psi'(x_0)]}\right\}.
\]
Moreover, we have
\[
\psi(x)\ll\psi'(x).
\]
Now the series $\psi'(x)$ is convergent; for we get it by solving the equation\footnote{\emph{See} the Notes (J. D.).}
\[
\psi'=\frac{\mathrm{M}\beta^2}{\mathrm{S}_1-\mathrm{S}_2^2}(x+\psi')^2
+\frac{\mathrm{M}\beta^3}{\mathrm{S}_1-\mathrm{S}_2^3}(x+\psi')^3+\\[-0.2em]
\cdots+
\frac{\mathrm{M}\beta^n}{\mathrm{S}_1-\mathrm{S}_2^n}(x+\psi')^n+\cdots.
\]
The series $\psi$ is therefore convergent as well. \begin{flushright}Q. E. D.\end{flushright}

We could prove in the same way the existence of the curve K$'$, whose
equation would be
\[
x=\beta_2y^2+\beta_3y^3+\cdots+\beta_ny^n+\cdots.
\]
\Folio{204}%
Once the existence of the curves K and K$'$ is established, we can see without difficulty that the trajectories fall into three kinds:

1\textsuperscript{o} Those that meet the curve K$'$; the points describing these trajectories, infinitely close to the closed trajectory at $t=-\infty$, keep moving away from it;

2\textsuperscript{o} Those that meet the curve K, and that approach the closed trajectory asymptotically;

3\textsuperscript{o} Finally the other trajectories, which remain a finite distance away from the closed trajectory.

It would remain to examine the case in which one or both roots of the equation in $\mathrm{S}$ are negative; but it cannot happen that only one of the roots is negative, and if both are negative, we fall back on the formulas of the first case by setting
\[
\lambda'=\frac12.
\]
One cannot fail to be struck by the analogy between the preceding analysis and the theory of singular points. The first case (both $\lambda$ nonreal) corresponds to the case of foci; the second case (both $\lambda$ real and of the same sign) corresponds to the case of nodes; and the third (both $\lambda$ real and of opposite signs) corresponds to the case of saddles. We shall still have to examine an exceptional case, in which the two $\mathrm{S}$ are nonreal complex conjugates and have modulus 1. This case corresponds to the one we studied in detail in Chapter XI. We shall see the analogy hold for a while, and we shall find results quite like those of that chapter. But as we look more deeply into the matter, we shall see essential differences emerge, and we shall meet entirely new difficulties.

Let us put the differential equations in the form
\[
\frac{dx}{dt}=\mathrm{X}_1+\mathrm{X}_2+\cdots+\mathrm{X}_n+\cdots=\mathrm{X},
\]
\[
\frac{dy}{dt}=\mathrm{Y}_1+\mathrm{Y}_2+\cdots+\mathrm{Y}_n+\cdots=\mathrm{Y};
\]
$\mathrm{X}_i$ and $\mathrm{Y}_i$ will be homogeneous polynomials of degree $i$ in $x$ and $y$, with coefficients that are trigonometric series arranged in sines and cosines of multiples of $t$.

Now put
\[
\mathrm{F}=\mathrm{F}_2+\mathrm{F}_3+\cdots+\mathrm{F}_i+\cdots+\mathrm{F}_n,
\]
\Folio{205}%
where $\mathrm{F}$
is a polynomial in $x$ and $y$ whose coefficients are trigonometric series in $t$; and $\mathrm{F}_i$ will represent all the terms of degree $i$ in $x$ and $y$.

The polynomial $\mathrm{F}$ therefore contains no term of degree 0 or of degree 1. We shall try to determine $\mathrm{F}_2,\mathrm{F}_3,\ldots,\mathrm{F}_{p-1}$ so that in the expression
\[
\Phi=\frac{d\mathrm{F}}{dx}\mathrm{X}+\frac{d\mathrm{F}}{dy}\mathrm{Y}+\frac{d\mathrm{F}}{dt},
\]
all the terms of degree less than $p$ in $x$ and $y$ vanish.

If we put
\[
\Phi_{ik}=\frac{d\mathrm{F}_i}{dx}\mathrm{X}_k+\frac{d\mathrm{F}_i}{dy}\mathrm{Y}_k,
\]
we find
\begin{equation}
\left\{
\begin{aligned}
\frac{d\mathrm{F}_2}{dt}+\Phi_{21}&=0,\\
\frac{d\mathrm{F}_3}{dt}+\Phi_{31}&=-\Phi_{22},\\
\frac{d\mathrm{F}_4}{dt}+\Phi_{41}&=-\Phi_{32}-\Phi_{23},\\
&\hspace{1em}\cdots\cdots\cdots\cdots\cdots,\\
\frac{d\mathrm{F}_{p-1}}{dt}+\Phi_{p-1,1}&=-\Phi_{p-2,2}-\Phi_{p-3,3}-\cdots-\Phi_{2,p-2}.
\end{aligned}
\right.
\tag{4}
\end{equation}
The first of these equations will give us $\mathrm{F}_2$, the second $\mathrm{F}_3$, \ldots, and the $(p-2)$\textsuperscript{th} will give us $\mathrm{F}_{p-1}$, provided, of course, that it is possible to satisfy it.

Under the assumptions we have made about the roots of the equation in $\mathrm{S}$, it is always possible to satisfy the first of equations (4). Indeed, the integrals of the linear equations
\begin{equation}
\frac{dx}{dt}=\mathrm{X}_1,
\qquad
\frac{dy}{dt}=\mathrm{Y}_1
\tag{5}
\end{equation}
can, as in the first case, be put in the form (1 \textit{bis}), with the difference that $\lambda$ is zero; for the integrals of equations (5) we shall therefore have
\[
x=\mathrm{A}\left[\cos(\lambda't+\theta)\varphi(t)-\sin(\lambda't+\theta)\varphi'(t)\right],
\]
\[
y=\mathrm{A}\left[\cos(\lambda't+\theta)\psi(t)-\sin(\lambda't+\theta)\psi'(t)\right].
\]
If we put
\[
\xi=\frac{x\psi'-y\varphi'}{\varphi\psi'-\psi\varphi'},
\qquad
\eta=\frac{y\varphi-x\psi}{\varphi\psi'-\psi\varphi'},
\]
and take $\xi$ and $\eta$ as new variables in place of $x$ and $y$ (this is a linear change of variables so far as $x$ and $y$ are concerned, but
\Folio{206}%
not so far as $t$ is concerned), equations (5) become
\[
\frac{d\xi}{dt}=\lambda'\eta,
\qquad
\frac{d\eta}{dt}=-\lambda'\xi.
\]
We can always suppose that this change of variables has been made, and consequently that
\[
\mathrm{X}_1=\lambda'y,
\qquad
\mathrm{Y}_1=-\lambda'x.
\]
We shall therefore take
\[
\mathrm{F}_2=x^2+y^2.
\]
The other equations (4) can then be written
\begin{equation}
\frac{d\mathrm{F}_q}{dt}+\lambda'\left(y\frac{d\mathrm{F}_q}{dx}-x\frac{d\mathrm{F}_q}{dy}\right)=\mathrm{H}_q,
\tag{6}
\end{equation}
where $\mathrm{F}_q$ is a homogeneous polynomial of degree $q$ that we have to determine, and $\mathrm{H}_q$ is a polynomial of the same degree that we may take as given, since it depends only on $\mathrm{F}_2,\mathrm{F}_3,\ldots,\mathrm{F}_{q-1}$, which we must have calculated before $\mathrm{F}_q$. The coefficients of $\mathrm{H}_q$, like those of $\mathrm{F}_q$, are trigonometric series in $t$.

If we put
\[
x=\rho\cos\omega,
\qquad
 y=\rho\sin\omega,
\]
we find
\[
\mathrm{F}_q=\rho^q\varphi(\omega,t),
\qquad
\mathrm{H}_q=\rho^q\psi(\omega,t),
\]
where $\varphi(\omega,t)$ and $\psi(\omega,t)$ are trigonometric series depending on the two arguments $\omega$ and $t$.

Equation (6) then becomes
\begin{equation}
\frac{d\varphi}{dt}-\lambda'\frac{d\varphi}{d\omega}=\psi(\omega,t).
\tag{6 \textit{bis}}
\end{equation}
We can always find a trigonometric series $\varphi$ in $\omega$ and $t$ satisfying this equation, provided that the trigonometric series $\psi(\omega,t)$ contains no term $\mathrm{C}_0$ independent of $\omega$ and $t$ (and provided, moreover, that $\lambda'$ is irrational, as we shall assume).

If $\mathrm{C}_0$ is not zero, it is impossible to satisfy equation (6); but we can choose $\mathrm{F}_q$ so that we always have
\[
\frac{d\mathrm{F}_q}{dt}+\lambda'\left(y\frac{d\mathrm{F}_q}{dx}-x\frac{d\mathrm{F}_q}{dy}\right)<\mathrm{H}_q
\]
if $\mathrm{C}_0$ is positive (the inequality is reversed if $\mathrm{C}_0$ is negative).

\Folio{207}%
For this we shall take
\[
\mathrm{F}_q=\rho^q\varphi,
\qquad
\frac{d\varphi}{dt}-\lambda'\frac{d\varphi}{d\omega}=\psi-\mathrm{C}_0.
\]
If we now consider the polynomial of degree $q$,
\[
\mathrm{F}=\mathrm{F}_2+\mathrm{F}_3+\cdots+\mathrm{F}_q,
\]
the expression
\[
\Phi=\mathrm{X}\frac{d\mathrm{F}}{dx}+\mathrm{Y}\frac{d\mathrm{F}}{dy}+\frac{d\mathrm{F}}{dt}
\]
will be a series arranged in powers of $x$ and $y$, with coefficients that are trigonometric series in $t$. The terms of lowest degree in $\Phi$ will, moreover, reduce to
\[
-\mathrm{C}_0(x^2+y^2)^{q/2}.
\]
If, then, we consider the surfaces $\mathrm{F}=\mathrm{K}$, where K is a constant, these will be, if K is small enough, surfaces of genus 1 enclosing the closed trajectory; they will be without contact and positive if $\mathrm{C}_0$ is negative, and without contact and negative if $\mathrm{C}_0$ is positive.

Thus if not all the $\mathrm{C}_0$ vanish, we fall back on the first case, and there is instability.

The case in which all the $\mathrm{C}_0$ vanish seems at first quite exceptional, since infinitely many conditions have to be met for it to arise; it is nonetheless very important, not only because of the special difficulties it presents, but also because it is the one we come upon when studying the general equations of dynamics.

We first have to solve the following problem: how can we tell \emph{a priori} that all the $\mathrm{C}_0$ vanish at once? We cannot simply check that they do, since that would take infinitely many checks. Here is a simple rule for this.

If there is a function M that is holomorphic in $x,y$ and $t$, and moreover real, positive, and well defined at every point of the closed trajectory; and if in addition we have
\begin{equation}
\frac{d(\mathrm{M}\mathrm{X})}{dx}+\frac{d(\mathrm{M}\mathrm{Y})}{dy}+\frac{d\mathrm{M}}{dt}=0,
\tag{7}
\end{equation}
then we know in advance that all the $\mathrm{C}_0$ will vanish.

\Folio{208}%
I shall prove, in fact, that under these conditions there can be no surface
\[
\mathrm{F}=\mathrm{K}
\]
of genus 1 that encloses the closed trajectory and is also without contact.

Indeed, let us think for a moment of $x,y$ and $t$ as the three rectangular coordinates of a point in space. The points satisfying the conditions
\[
\mathrm{F}<\mathrm{K},
\qquad 0<t<2\pi
\]
will fill a certain volume V, bounded on the one hand by a sort of cylindrical surface $\mathrm{F}=\mathrm{K}$, and on the other by the two planes $t=0$, $t=2\pi$. Let $d\omega$ be any element of the surface $\mathrm{F}=\mathrm{K}$.

Let
\[
\Sigma=\sqrt{\frac{d\mathrm{F}^2}{dx^2}+\frac{d\mathrm{F}^2}{dy^2}+\frac{d\mathrm{F}^2}{dt^2}}.
\]
Green’s theorem gives us
\[
\iint \frac{\mathrm{M}}{\Sigma}\left(\frac{d\mathrm{F}}{dx}\mathrm{X}+\frac{d\mathrm{F}}{dy}\mathrm{Y}+\frac{d\mathrm{F}}{dt}\right)d\omega
+\iint \mathrm{M}\,dx\,dy-\iint \mathrm{M}\,dx\,dy
\]
\[
=\iiint\left[\frac{d(\mathrm{M}\mathrm{X})}{dx}+\frac{d(\mathrm{M}\mathrm{Y})}{dy}+\frac{d\mathrm{M}}{dt}\right]dx\,dy\,dt.
\]
On the left-hand side, the first integral is taken over all the elements of the surface $\mathrm{F}=\mathrm{K}$, the second over all the elements of the plane $t=2\pi$, and the third over all the elements of the plane $t=0$; finally, the integral on the right-hand side is taken over all the elements of the volume V.

The integral on the right-hand side vanishes by relation (7); the second and third integrals on the left-hand side cancel, since the function M takes the same value again when $t$ increases by $2\pi$.

The first integral would therefore have to vanish. But this is impossible, since $\dfrac{\mathrm{M}}{\Sigma}$ is always positive, and $\dfrac{d\mathrm{F}}{dx}\mathrm{X}+\dfrac{d\mathrm{F}}{dy}\mathrm{Y}+\dfrac{d\mathrm{F}}{dt}$ always has the same sign.

So there can be no surface without contact $\mathrm{F}=\mathrm{K}$. So all the $\mathrm{C}_0$ vanish. \begin{flushright}Q. E. D.\end{flushright}

Consider in particular the equation
\[
\frac{d^2x}{dt^2}=\varphi_1x+\varphi_2x^2+\cdots,
\]
where the $\varphi$ are trigonometric series arranged in sines and cosines
\Folio{209}%
of multiples of $t$ (for the moment we assume only one argument), which has been studied by Messrs. Gyldén, Lindstedt, and Callandreau. We can write this equation in the form
\[
\frac{dx}{dt}=y=\mathrm{X},
\qquad
\frac{dy}{dt}=\varphi_1x+\varphi_2x^2+\cdots=\mathrm{Y},
\]
which is precisely the form we are studying. It is easy to see that
\[
\frac{d\mathrm{X}}{dx}+\frac{d\mathrm{Y}}{dy}=0,
\]
and consequently that all the $\mathrm{C}_0$ vanish.

It follows that if we try to integrate the equation
\[
\mathrm{X}\frac{d\mathrm{F}}{dx}+\mathrm{Y}\frac{d\mathrm{F}}{dy}+\frac{d\mathrm{F}}{dt}=0
\]
by successive approximations, first neglecting the third powers of $x$ and $y$, then the fourth powers, and so on, no secular term will ever appear. This explains the success of Mr. Lindstedt’s method; we are now in a position to prove that this method must always succeed. Mr. Lindstedt had been able to establish this proposition only by imposing unnecessary restrictions that we can now dispense with.

If all the $\mathrm{C}_0$ vanish, there is a series
\[
\mathrm{F}=\mathrm{F}_2+\mathrm{F}_3+\cdots,
\]
arranged in ascending powers of $x$ and $y$ and in sines and cosines of multiples of $t$, and formally satisfying the equation
\[
\mathrm{X}\frac{d\mathrm{F}}{dx}+\mathrm{Y}\frac{d\mathrm{F}}{dy}+\frac{d\mathrm{F}}{dt}=0.
\]
If, then, this series converges, there will be a family of surfaces $\mathrm{F}=\mathrm{K}$ that are closed surfaces of genus 1 and on which the trajectories will be drawn.

Up to this point the analogy with the analysis of Chapter XI had been perfect, but it is now about to break down. In Chapter XI, the series $\mathrm{F}$ was always convergent; this will no longer be so here. The reason is that the integral of the equation
\begin{equation}
\frac{d\varphi}{dt}-\lambda'\frac{d\varphi}{d\omega}=\psi=\sum \mathrm{A}\cos(mt+n\omega+\theta)
\tag{6 \textit{bis}}
\end{equation}
\Folio{210}%
is written
\[
\varphi=\sum \frac{\mathrm{A}\sin(mt+n\omega+\theta)}{m-n\lambda'},
\]
and that the divisor $m-n\lambda'$ can be very small.

It follows that the trajectories will not always be drawn on a family of surfaces $\mathrm{F}=\mathrm{K}$. To see this more clearly, let us take a particular example.

We shall use a particular system of coordinates. Put, in fact,
\[
x=r\cos\omega,
\qquad
y=r\sin\omega.
\]
Then put
\[
\rho=\log\frac{(r-1)^2+z^2}{r},
\qquad
\varphi=\operatorname{arc\,tang}\frac{z}{r-1}
-\operatorname{arc\,tang}\frac{z}{r+1}.
\]
To each set of values of $\rho,\omega$ and $\varphi$ there will correspond one and only one point M of space; this point stays the same when $\omega$ or $\varphi$ increases by $2\pi$.

The surfaces $\rho=\mathrm{const.}$ are tori enclosing one another. The surface $\rho=-\infty$ reduces to the circle $r=1,z=0$; and if $\rho=-\infty$, the position of M is independent of $\varphi$. The surface $\rho=+\infty$ reduces to the $z$-axis, and if $\rho=+\infty$, the position of M is independent of $\omega$. The surfaces $\omega=\mathrm{const.}$ are planes through the $z$-axis. The surfaces $\varphi=\mathrm{const.}$ are spheres with their centers on the $z$-axis.

With this understood, consider the differential equations
\[
\frac{d\omega}{dt}=\alpha,
\qquad
\frac{d\varphi}{dt}=\beta,
\qquad
\frac{d\rho}{dt}=\sum \mathrm{A}_{mn}\cos(m\omega+n\varphi+\theta_{mn})=\Theta.
\]
I shall assume that the series $\Theta$ converges uniformly and absolutely for all values of $\omega$ and $\varphi$. Moreover, $m$ and $n$ may take all positive and negative integer values.

The general integral of these equations is
\[
\omega=\alpha t+\omega_0,
\qquad
\varphi=\beta t+\varphi_0,
\]
\[
\rho=\rho_0+\sum \frac{\mathrm{A}_{mn}}{m\alpha+n\beta}\left[\sin(m\omega+n\varphi+\theta_{mn})-\sin(m\omega_0+n\varphi_0+\theta_{mn})\right],
\]
where $\omega_0,\varphi_0$ and $\rho_0$ are constants of integration. In the last formula we shall take the term
\[
\mathrm{A}_{00}t.
\]
to be implicitly included.
\Folio{211}%
We may always suppose that the origin of time, the origin for $\omega$, and the unit of length have been chosen so that
\[
\omega_0=\varphi_0=\rho_0=0.
\]
To simplify the formulas, I shall also suppose that all the $\theta_{mn}$ vanish, leaving open the option of returning later to the general case. We are then left with
\[
\omega=\alpha t,
\qquad
\varphi=\beta t,
\]
\[
\rho=\mathrm{A}_{00}t+\sum \frac{\mathrm{A}_{m,n}}{m\alpha+n\beta}\sin(m\omega+n\varphi).
\]
Several cases may arise.

\Stmt
\emph{First case.} --- The ratio $\dfrac{\alpha}{\beta}$ is irrational, and $\mathrm{A}_{00}$ is not zero.

I say that we can then find a function $\mathrm{F}(\omega,\varphi)$ expandable in a trigonometric series and such that the surface
\[
\rho=\mathrm{F}(\omega,\varphi)
\]
is a surface without contact; that is, we have
\begin{equation}
\Theta>\alpha\frac{d\mathrm{F}}{d\omega}+\beta\frac{d\mathrm{F}}{d\varphi}
\tag{8}
\end{equation}
for all values of $\omega$ and $\varphi$, or else the reverse inequality.

I can write
\[
\Theta=\Theta_1+\Theta_2+\mathrm{A}_{00},
\]
with $\Theta_1$ containing only finitely many terms of $\Theta$, and $\Theta_2$ as small as we please (this is always possible, since the series $\Theta$ is absolutely and uniformly convergent).

I shall take
\[
|\Theta_2|<|\mathrm{A}_{00}|.
\]
Then let
\[
\Theta_1=\sum \mathrm{A}_{pq}\cos(p\omega+q\varphi)
\]
and
\[
\mathrm{F}=\sum \frac{\mathrm{A}_{pq}}{p\alpha+q\beta}\sin(p\omega+q\varphi)
\]
so that
\[
\alpha\frac{d\mathrm{F}}{d\omega}+\beta\frac{d\mathrm{F}}{d\varphi}=\Theta_1
\]
Inequality (8) now becomes
\[
\mathrm{A}_{00}+\Theta_2+\Theta_1>\Theta_1
\]
or
\[
\mathrm{A}_{00}>-\Theta_2,
\]
or else the reverse inequality, and one of the two
\Folio{212}%
obviously holds, since the absolute value of the left-hand side is greater than that of the right-hand side.

We are therefore in the case we have already studied, that of surfaces without contact enclosing the closed trajectory; there is instability.

\Stmt
\emph{Second case.} --- The ratio $\dfrac{\alpha}{\beta}$ is rational and $\mathrm{A}_{00}$ is zero.

To fix ideas, suppose that $\beta=1$ and that $\alpha$ is a positive integer. In this case there is no longer any advantage in supposing that the initial values $\omega_0,\varphi_0$ and $\rho_0$ of $\omega,\varphi$ and $\rho$ are zero. For brevity, put
\[
\mu=m\alpha+n\beta=m\alpha+n;
\]
$\mu$ will be an integer, and the same number $\mu$ will occur for infinitely many pairs of values of $m$ and $n$. We shall have $\mu=0$ if $n=-\alpha m$.

We then find
\[
\omega=\alpha t+\omega_0,
\qquad
\varphi=t+\varphi_0,
\]
\[
\rho=\rho_0+t\sum \mathrm{A}'_m\cos m(\omega_0-\alpha\varphi_0)
+\sum \frac{\mathrm{A}_{mn}}{\mu}\left[\sin(\mu t+m\omega_0+n\varphi_0)-\sin(m\omega_0+n\varphi_0)\right],
\]
where
\[
\mathrm{A}'_m=\mathrm{A}_{mn}
\qquad \text{for}\qquad n=-\alpha m,
\qquad \text{or}\qquad \mu=0.
\]
Here, since $\mu$ is always an integer, the trigonometric series giving $\rho$ is uniformly convergent.

As for the coefficient of $t$,
\[
\sum \mathrm{A}'_m\cos m(\omega_0-\alpha\varphi_0),
\]
it can be positive or negative, depending on the values of $\omega_0$ and $\varphi_0$. Thus, depending on the trajectory chosen, $\rho$ tends to $+\infty$ or $-\infty$ as time $t$ increases indefinitely.

There is therefore instability again, since $\rho$ does not stay finite, but it is an instability of quite a different kind from that of the first case; it is impossible, in fact, to construct a surface without contact.

The moving point approaches asymptotically either the $z$-axis or the circle $z=0,r=1$, according to the region in which its initial position lies. There are even closed trajectories, corresponding to the case in which
\[
\sum \mathrm{A}'_m\cos m(\omega_0-\alpha\varphi_0)=0.
\]

\Stmt
\emph{Third case.} --- The ratio $\dfrac{\alpha}{\beta}$ is
irrational and $\mathrm{A}_{00}$ is zero.

\Folio{213}%
We shall suppose once more that
\[
\omega_0=\varphi_0=\rho_0=0,
\]
so that we have
\[
\omega=\alpha t,
\qquad
\varphi=\beta t,
\qquad
\rho=\sum \frac{\mathrm{A}_{mn}}{\mu}\sin\mu t.
\]
It may happen that the series giving $\rho$ is uniformly convergent for all values of $t$, that is, that the series with positive terms
\begin{equation}
\sum \left|\frac{\mathrm{A}_{mn}}{\mu}\right|
\tag{9}
\end{equation}
converges. Then the whole trajectory will lie on the surface
\[
\rho=\sum \frac{\mathrm{A}_{mn}}{\mu}\sin(m\omega+n\varphi),
\]
which is of genus 1 and analogous to a torus. The form of the trajectories on this surface is quite like the one studied in Chapter XV.

\Stmt
\emph{Fourth case.} --- We shall make the same assumptions as in the preceding case, with the difference that the series
\[
\sum \frac{\mathrm{A}_{mn}}{\mu}\sin\mu t
\]
converges, but not uniformly, so that series (9) diverges.

This can happen. Suppose, for example, that
\[
\beta=1,
\qquad
\alpha>1,
\qquad
\mathrm{A}_{mn}=\left(\frac12\right)^{|m|+|n|}.
\]
We can then be sure that the series
\[
\sum \mathrm{A}_{mn}\cos(m\omega+n\varphi)
\]
converges absolutely and uniformly.

Now expand $\alpha$ as a continued fraction
\[
\alpha=a_1+\frac1{a_2+\dfrac1{a_3+\cdots}}.
\]
Let $\dfrac{\mathrm{P}_n}{\mathrm{Q}_n}$ be the $n$\textsuperscript{th} convergent to $\alpha$; we shall suppose that
\[
\frac{\mathrm{P}_n}{\mathrm{Q}_n}>\alpha>\frac{\mathrm{P}_{n+1}}{\mathrm{Q}_{n+1}}.
\]
\Folio{214}%
Consider the series
\begin{equation}
\sum \frac{\mathrm{A}_{mn}}{\mu}\sin\mu t
\tag{10}
\end{equation}
The coefficient of $\sin(\mathrm{P}_n-\mathrm{Q}_n\alpha)t$ in this series will be
\[
\frac1{2^{\mathrm{P}_n+\mathrm{Q}_n}}\frac1{\mathrm{P}_n-\mathrm{Q}_n\alpha}.
\]
We shall have
\[
\mathrm{P}_n-\mathrm{Q}_n\alpha<\frac1{\mathrm{Q}_{n+1}}
\]
and
\[
\mathrm{Q}_{n+1}=\mathrm{Q}_{n-1}+a_{n+1}\mathrm{Q}_n>a_{n+1}.
\]
Now I can choose the numbers $a_n$ arbitrarily; so I shall suppose, for example, that
\[
a_{n+1}=\mathrm{H}^{\mathrm{Q}_n},
\]
where H is an integer.

The coefficient of $\sin(\mathrm{P}_n-\mathrm{Q}_n\alpha)t$ will then be greater than
\[
\frac{\mathrm{H}^{\mathrm{Q}_n}}{2^{\mathrm{P}_n+\mathrm{Q}_n}}=\left(\frac{\mathrm{H}}{2^{\alpha+1}}\right)^{\mathrm{Q}_n}\frac1{2^{\mathrm{P}_n-\mathrm{Q}_n\alpha}}.
\]
It is easy to see that if H is greater than $2^{\alpha+1}$, this expression grows indefinitely with $n$. The coefficients of series (10) can therefore grow beyond all bounds, and consequently the series cannot converge uniformly.

Let us then suppose that this series does not converge uniformly.

I shall call a continuous surface that satisfies conditions analogous to those known as Dirichlet’s (in the study of Fourier series), and whose equation can therefore be written
\[
\rho=\sum \mathrm{B}_{mn}\cos(m\omega+n\varphi)+\sum \mathrm{C}_{mn}\sin(m\omega+n\varphi).
\]
a \emph{regular surface of genus 1}. A regular surface cannot be without contact.

If, for example, it were positive, we would indeed have at
all its points
\[
\frac{d\rho}{dt}-\frac{d\rho}{d\omega}\frac{d\omega}{dt}-\frac{d\rho}{d\varphi}\frac{d\varphi}{dt}>0
\]
or
\[
\mathrm{K}=\sum \mathrm{A}_{mn}\cos(m\omega+n\varphi)+\sum \mathrm{B}_{mn}(\alpha m+\beta n)\sin(m\omega+n\varphi)
\]
\[
\hspace{4em}-\sum \mathrm{C}_{mn}(\alpha m+\beta n)\cos(m\omega+n\varphi)>0
\]
\Folio{215}%
and consequently
\[
\int_0^{2\pi}d\omega\int_0^{2\pi}\mathrm{K}\,d\varphi>0.
\]
But this integral is zero, since $\mathrm{A}_{00}$ is assumed to vanish.

Nor can a trajectory lie entirely on a regular surface. For on this surface we would have to have
\[
\mathrm{K}=0
\]
and consequently
\[
\mathrm{B}_{mn}=0,
\qquad
\mathrm{C}_{mn}=\frac{\mathrm{A}_{mn}}{\alpha m+\beta n}.
\]
The series
\[
\sum \mathrm{C}_{mn}\sin(m\omega+n\varphi)
\]
would then not converge.

But there is more. We have
\[
\rho=\sum \frac{\mathrm{A}_{mn}}{m\alpha+n\beta}\sin(m\alpha+n\beta)t.
\]
The series on the right-hand side, which is not uniformly convergent, can become greater than any given quantity, as I showed in a note published in the \emph{Bulletin astronomique}, vol. I, p. 319.

Thus $\rho$ can grow without bound even though there is no surface without contact. But we may ask whether $\rho$ tends to infinity, that is, whether for any given quantity we can take $t$ so large that from time $t$ onward $\rho$ stays greater than that quantity; or whether the value of $\rho$ keeps oscillating in such a way that the amplitude of the oscillations grows without bound, and the upper and lower limits reached in these oscillations tend to $+\infty$ and $-\infty$, respectively. In the latter case, $\rho$ will pass through any given value infinitely many times.

It is easy to see that both cases can occur. Let D be a positive integer that is not a perfect square; let $u$ and $v$ be two positive integers such that
\[
u^2-\mathrm{D}v^2=1.
\]
Let
\[
(u-v\sqrt{\mathrm{D}})^n=u_n-v_n\sqrt{\mathrm{D}}=\lambda^n,
\]
where $u_n$ and $v_n$ are integers. We shall then take
\[
\frac{d\rho}{dt}=\Theta=\sum(\mathrm{A}\lambda)^n\cos(u_n\omega-v_n\varphi)
\qquad (n=0,1,2,\ldots\ \mathrm{ad\ inf.})
\]
\Folio{216}%
and
\[
\frac{d\omega}{dt}=\alpha=1,
\qquad
\frac{d\varphi}{dt}=\beta=\sqrt{\mathrm{D}},
\]
so that
\[
\rho=\sum \mathrm{A}^n\sin\lambda^nt.
\]
If $|\mathrm{A}|>1$, $|\mathrm{A}\lambda|<1$, this series converges, but not uniformly.

If A is positive and sufficiently large, while still less than $\dfrac1\lambda$, the value of $\rho$ tends to infinity; if, on the other hand, A is negative and lies between $-1$ and $-\dfrac1\lambda$, the value of $\rho$ oscillates with an amplitude that grows without bound.

For the proof, see a note I presented to the Academy of Sciences (\emph{Comptes rendus des séances de l’Académie des Sciences}, session of December~7, 1885)\footnote{This volume, p. 164.}.

Thus two cases can occur: either $\rho$ varies from $-\infty$ to $+\infty$, and everything happens as though $\mathrm{A}_{00}$ were not zero; or $\rho$ takes every possible value infinitely many times.

We shall obviously have
\[
|\Theta|<\mathrm{M},
\]
where M is a suitably chosen positive quantity. We shall therefore have
\[
\left|\frac{d\rho}{dt}\right|<\mathrm{M},
\qquad
|\rho|<|\mathrm{M}t|.
\]
With this understood, we shall set $\alpha=1$, so that at regular intervals of length $2\pi$, $\omega$ takes the values $0,2\pi,4\pi,\ldots,2n\pi,\ldots$, and the moving point is back in the plane $\omega=0$; at these times we shall also have
\[
\varphi=2\beta n\pi.
\]
Put
\[
\mathrm{R}(\varphi)=\varphi-2m\pi,
\]
where $m$ is an integer chosen so that $\mathrm{R}(\varphi)$ lies between 0 and $2\pi$.

If we consider the circle C with equations
\[
\rho=0,
\qquad
\omega=0,
\]
the position of a point on this circle will be determined by the value of $\mathrm{R}(\varphi)$, since
\[
\mathrm{R}(\varphi+2\pi)=\mathrm{R}(\varphi).
\]
The equations of our trajectory give us
\[
\rho=\sum \frac{\mathrm{A}_{mn}}{\mu}\sin\mu t=\Phi(t).
\]
\Folio{217}%
For $t=2n\pi$, $\omega\equiv0\ (\mathrm{mod.}\,2\pi)$, $\varphi=2\beta n\pi$,
\[
\rho=\Phi(2n\pi).
\]
To each point of the circle C for which
\[
\mathrm{R}(\varphi)=(2\beta n-2m)\pi
\qquad (n\ \text{and}\ m\ \text{integers}),
\]
there will therefore correspond a value of $\rho$, namely $\Phi(2n\pi)$. Let us consider this value of $\rho$ as a function of the point in question on the circle C, that is, as a function of $\mathrm{R}(\varphi)$, and call it
\[
\mathrm{F}[\mathrm{R}(\varphi)].
\]
This function will be discontinuous and will be well defined only at the points
\[
\mathrm{R}(\varphi)=(2\beta n-2m)\pi.
\]
I shall first show that on an arc of the circle C, \emph{however small the arc}, there are always points at which our function F is defined and has values as large as we please.

Indeed, consider the following point, which I call P,
\[
\rho=0,
\qquad
\omega=t,
\qquad
\varphi=\beta t.
\]
The values of $\omega$ and $\varphi$ are the same for our moving point and for P. This last point, moreover, stays on the torus $\rho=0$.

Let AB be the arc of the circle C that I am considering. It is easy to see that, however small this arc may be, we can find a quantity $h$ large enough to have the following property:

Let $t_0$ be any value of $t$, chosen arbitrarily; for some value of $t$ between $t_0$ and $t_0+h$, P will come onto the arc AB. In other words, the time between two successive passages of P through the arc AB is always less than $h$.

Take, then, a value of $t$ for which
\[
\rho=\Phi(t)
\]
is positive and very large; call this value $t_0$. We saw above that such values exist.

There will be a quantity $k$ less than $h$ such that the point P,
\[
\rho=0,
\qquad
\omega=t_0+k,
\qquad
\varphi=\beta(t_0+k),
\]
\Folio{218}%
lies on the arc AB. We shall then have
\[
\Phi(t_0+k)>\Phi(t_0)-\mathrm{M}k>\Phi(t_0)-\mathrm{M}h.
\]
Since $\Phi(t_0)$ is positive and very large, while M and $h$ are finite, $\Phi(t_0+k)$ will also be positive and very large. At the point of the circle C,
\[
\mathrm{R}(\varphi)=\mathrm{R}(\beta t_0+\beta k),
\]
which belongs to the arc AB, the value of $\mathrm{F}[\mathrm{R}(\varphi)]$ is therefore positive and very large. \begin{flushright}Q. E. D.\end{flushright}

We could show in the same way that $\mathrm{F}[\mathrm{R}(\varphi)]$ can become negative and very large in magnitude on the arc AB; for $\Phi(t)$ can become negative and very large in magnitude, either for positive or for negative values of $t$.

Now let
\[
\varphi_1,
\quad \varphi_2,
\quad \ldots,
\quad \varphi_n,
\quad \ldots
\]
be an infinite sequence of values of $\varphi$ such that
\[
\lim \mathrm{R}(\varphi_n)=\mathrm{A},
\qquad
\lim \mathrm{F}[\mathrm{R}(\varphi_n)]=\mathrm{F}_1.
\]
We say that $\mathrm{F}_1$ is one of the limit values of the function F at the point
\[
\mathrm{R}(\varphi)=\mathrm{A}.
\]
Suppose that at the two points
\[
\mathrm{R}(\varphi)=\mathrm{A}_0,
\qquad
\mathrm{R}(\varphi)=\mathrm{A}'_0
\]
the function F is well defined and has the values $\mathrm{F}_0$ and $\mathrm{F}'_0$, respectively. Suppose further that at the point $\mathrm{R}(\varphi)=\mathrm{A}_0$ it admits the limit value $\mathrm{F}_1$. I say that at the point $\mathrm{R}(\varphi)=\mathrm{A}'_0$ it will admit a limit value $\mathrm{F}'_1$, and that this value will be
\[
\mathrm{F}_1-\mathrm{F}_0+\mathrm{F}'_0.
\]
Indeed, under our assumptions there will be two integers $\lambda$ and $\lambda'$ such that
\[
\mathrm{R}(2\beta\lambda\pi)=\mathrm{A}_0,
\qquad
\mathrm{R}(2\beta\lambda'\pi)=\mathrm{A}'_0,
\]
\[
\Phi(2\lambda\pi)=\mathrm{F}_0,
\qquad
\Phi(2\lambda'\pi)=\mathrm{F}'_0,
\]
and there will also be a sequence of integers
\[
\mu_1,
\quad \mu_2,
\quad \ldots,
\quad \mu_n,
\quad \ldots
\]
such that
\[
\lim \mathrm{R}(2\beta\mu_n\pi)=\mathrm{A}_0,
\qquad
\lim \Phi(2\mu_n\pi)=\mathrm{F}_1.
\]
\Folio{219}%
Consider the infinite sequence of integers
\[
\mu_1+\lambda'-\lambda,
\quad
\mu_2+\lambda'-\lambda,
\quad \ldots,
\quad
\mu_n+\lambda'-\lambda,
\quad \ldots,
\]
and we shall obviously have
\[
\lim \mathrm{R}[2\pi(\mu_n+\lambda'-\lambda)\beta]=\mathrm{A}'_0.
\]
I say that
\[
\lim\Phi[2\pi(\mu_n+\lambda'-\lambda)]=\mathrm{F}'_1=\mathrm{F}_1+\mathrm{F}'_0-\mathrm{F}_0.
\]
Indeed, we have
\begin{equation}
\Phi[2\pi(\mu_n+\lambda'-\lambda)]-\Phi(2\pi\mu_n)
=\int_{2\pi\mu_n}^{2\pi(\mu_n+\lambda'-\lambda)}\frac{d\Phi}{dt}\,dt.
\tag{11}
\end{equation}
Now if we take into account the two conditions
\[
\lim \mathrm{R}(2\beta\mu_n\pi)=\mathrm{R}(2\beta\lambda\pi),
\]
\[
\lim \mathrm{R}[2\beta(\mu_n+\lambda'-\lambda)\pi]=\mathrm{R}(2\beta\lambda'\pi),
\]
we find for the limit of the right-hand side of (11)
\[
\int_{2\pi\lambda}^{2\pi\lambda'}\frac{d\Phi}{dt}\,dt=\mathrm{F}'_0-\mathrm{F}_0
\]
and for the limit of the left-hand side
\[
\mathrm{F}'_1-\mathrm{F}_1.
\]
We are thus left with
\[
\mathrm{F}'_1=\mathrm{F}_1+\mathrm{F}'_0-\mathrm{F}_0.
\]
\begin{flushright}Q. E. D.\end{flushright}

The function $\mathrm{F}[\mathrm{R}(\varphi)]$ was single-valued, but was defined only at particular points of the circle C. The function $\mathrm{F}_1[\mathrm{R}(\varphi)]$, which will now stand for any one of the limit values of F in the neighborhood of the point $\mathrm{R}(\varphi)$, will, on the contrary, be defined at every point of the circle C, but will no longer be single-valued.

Now let
\[
\mathrm{A}_1,
\quad \mathrm{A}_2,
\quad \ldots,
\quad \mathrm{A}_n,
\quad \ldots
\]
be an infinite sequence of points of the circle C with limit B.

Let
\[
\mathrm{F}_1,
\quad \mathrm{F}_2,
\quad \ldots,
\quad \mathrm{F}_n,
\quad \ldots
\]
be a sequence of limit values of F corresponding to the points $\mathrm{A}_1,\mathrm{A}_2,\ldots,\mathrm{A}_n,\ldots$, respectively. Let
\[
\lim \mathrm{F}_n=\mathrm{G}.
\]
I say that G will be one of the limit values of F at B.

Indeed, it follows from our assumptions that we can find infinitely many
\Folio{220}%
points $\mathrm{A}_n$ whose distance from B and the difference $\mathrm{G}-\mathrm{F}_n$ are as small as we please; and that, moreover, in the neighborhood of each such point $\mathrm{A}_n$ we can find infinitely many points M whose distance from $\mathrm{A}_n$ and the difference $\mathrm{F}_n-\mathrm{F}(\mathrm{M})$ are as small as we please. It follows that the limit of M is B and that G is the limit of $\mathrm{F}(\mathrm{M})$, so that G is one of the values of the function $\mathrm{F}_1(\mathrm{B})$ defined above. \begin{flushright}Q. E. D.\end{flushright}

I say now that if at a point M the function $\mathrm{F}[\mathrm{R}(\varphi)]$ takes the value $\mathrm{F}_0$, and if at the same time $\mathrm{F}_1$ is a limit value of this same function F at M, then $2\mathrm{F}_1-\mathrm{F}_0$ is also a limit value.

Indeed, we have an infinite sequence of points
\[
\mathrm{A}_1,
\quad \mathrm{A}_2,
\quad \ldots,
\quad \mathrm{A}_n,
\quad \ldots
\]
at which F has the values
\[
\mathrm{F}(\mathrm{A}_1),
\quad \mathrm{F}(\mathrm{A}_2),
\quad \ldots,
\quad \mathrm{F}(\mathrm{A}_n),
\quad \ldots,
\]
in that order, and under our assumptions the distance $\mathrm{A}_n\mathrm{M}$ tends to 0 and $\mathrm{F}(\mathrm{A}_n)$ tends to $\mathrm{F}_1$ as $n$ increases indefinitely. By a result proved above, one of the limit values of F at $\mathrm{A}_n$ will be
\[
\mathrm{F}_1+\mathrm{F}(\mathrm{A}_n)-\mathrm{F}(\mathrm{M})=\mathrm{F}_1-\mathrm{F}_0+\mathrm{F}(\mathrm{A}_n);
\]
As $n$ grows beyond all bounds, the point $\mathrm{A}_n$ will come to M and $\mathrm{F}(\mathrm{A}_n)$ will reduce to $\mathrm{F}_1$; so $2\mathrm{F}_1-\mathrm{F}_0$ will be a limit value of F at M.

Thus, if we consider the function $\mathrm{F}_1[\mathrm{R}(\varphi)]$ defined above, the following cases may arise:

1\textsuperscript{o} The function $\mathrm{F}_1$ may take only the values $\pm\infty$;

2\textsuperscript{o} Or the function $\mathrm{F}_1$ may take at M only the values $\pm\infty$ and $\mathrm{F}(\mathrm{M})$;

3\textsuperscript{o} Or the function $\mathrm{F}_1$ may take every possible value at every point M, and be not only not single-valued but completely undetermined;

4\textsuperscript{o} Or the function $\mathrm{F}_1$ may take at M infinitely many values differing from one another by a constant period. In other words, it will be a periodic function analogous to the arcsine.

The first of these possibilities can certainly occur [for we saw above that it can happen that the function $\Phi(t)$ tends to infinity and takes a given value again only finitely many times].

\Folio{221}%
I have every reason to believe that the same is true of the third; but that the fourth, on the contrary, will never occur. What precedes, however, is enough to give an idea of the great variety of cases that may arise.

1\textsuperscript{o} It may happen that $\rho$ can take a given value only finitely many times and tends to $\pm\infty$ as time increases indefinitely [if $\mathrm{A}_{00}$ is not zero, or again if $\mathrm{A}_{00}$ is zero but $\dfrac{\alpha}{\beta}$ is rational; or again, even though $\mathrm{A}_{00}$ is zero and $\dfrac{\alpha}{\beta}$ is irrational, if the series $\Phi(t)$ is not uniformly convergent and tends to infinity].

2\textsuperscript{o} But it may also happen that $\rho$ keeps oscillating between certain bounds, so as to take every value between those bounds again infinitely many times [if $\mathrm{A}_{00}$ is zero, $\dfrac{\alpha}{\beta}$ is irrational, and the series $\Phi(t)$ is uniformly convergent].

3\textsuperscript{o} Finally, it may happen that $\rho$ takes every possible value again infinitely many times [if $\mathrm{A}_{00}$ is zero, $\dfrac{\alpha}{\beta}$ is irrational, and the series $\Phi(t)$ does not converge uniformly and does not tend to infinity].

In the first case the moving point either keeps moving away from the closed trajectory $\rho=-\infty$ (if $\rho$ tends to $+\infty$), or approaches it asymptotically (if $\rho$ tends to $-\infty$). It can even happen that some trajectories keep moving away from the closed trajectory while others approach it asymptotically (if $\mathrm{A}_{00}$ is zero and $\dfrac{\alpha}{\beta}$ is rational).

In all these cases there is instability; that is, if at time $t=0$ the moving point is very close to the closed trajectory, either it will no longer be very close for very large positive values of $t$, or it was not very close for very large negative values of $t$.

In the second case, on the contrary, there is stability; that is, if at time $t=0$ the moving point is very close to the closed trajectory, it stays very close for all positive and negative values of $t$.

Finally, in the third case there is instability in the sense that if the moving point is very close to the closed trajectory at the origin of time, it may at certain times move far away from it. But there is stability, on the other hand, in
\Folio{222}%
the sense that after moving far away from the closed trajectory, the moving point will come very close to it again, and at certain times will once more be extremely close.

The simple example that we have just studied at length now allows us to return to the general case and to say the following:

From the fact that all the $\mathrm{C}_0$ vanish, we may not conclude that the series
\[
\mathrm{F}=\mathrm{F}_2+\mathrm{F}_3+\cdots,
\]
defined above converges, or that a point very close to the closed trajectory will always stay very close to it, or even that after moving away from this trajectory it will come close to it again.

It may happen that a point very close to the closed trajectory stays very close to it, or that it moves away infinitely many times and comes very close again infinitely many times, or finally that once it has moved away it stays very far away. These three cases, which are logically possible, can actually occur.

From what precedes, it is easy to see how deeply the difficulties encountered in celestial mechanics on account of small divisors and the near commensurability of the mean motions belong to the nature of things, and why they cannot be sidestepped. We are extremely likely to meet them again, whatever method we use.

\begin{flushleft} Paris, December~13, 1885. \end{flushleft}

\ornament

\Folio{223}%
\par\Needspace{13\baselineskip}
\clearpage
\Unit{poly}
\begin{headc} {\Large ON SERIES OF POLYNOMIALS} \end{headc} \shortline \begin{headu} \emph{Comptes rendus de l'Académie des Sciences}, vol.~96, pp.~637--639 (March~5, 1883). \end{headu} \shortline

We know how much analysis has made of functions defined by series whose $n^{\text{th}}$ term is a polynomial of degree $n$. In particular, the work of Messrs. Chebyshev, Darboux, Frobenius, Halphen, and Appell is well known. I have arrived at a result about these series that is incomplete, but may be of some interest because of its generality.

Consider a sequence of polynomials $\mathrm{P}_0$, $\mathrm{P}_1$, $\mathrm{P}_2$, $\ldots$, such that $\mathrm{P}_n$ is a polynomial of degree $n$ in $x$ and is related to the preceding $k$ polynomials by a recurrence relation
\[
\tag{1}
\mathrm{Q}_0\mathrm{P}_n+\mathrm{Q}_1\mathrm{P}_{n-1}+\mathrm{Q}_2\mathrm{P}_{n-2}+\mathrm{Q}_3\mathrm{P}_{n-3}+\cdots+\mathrm{Q}_k\mathrm{P}_{n-k}=0.
\]
In this relation I suppose that $\mathrm{Q}_i$ is a given polynomial in $x$ and $n$, of degree $i$ in $x$. I consider series of the form
\[
\tag{2}
\alpha_0\mathrm{P}_0+\alpha_1\mathrm{P}_1+\cdots+\alpha_n\mathrm{P}_n+\cdots,
\]
where the $\alpha$ are constant coefficients, and I look for the conditions under which they converge. The $x$-plane will be divided into two regions by a certain limiting curve; in one region series (2) will converge, in the other it will diverge. As we vary the coefficients $\alpha$, it is easy to see that the limiting curve will vary; but the different limiting curves will form a single family of curves enclosing one another, so that through each point of the plane there passes one and only one limiting curve. Thus, if $\mathrm{P}_n$ reduces to $x^n$, the limiting curves are circles with center at the origin, and if $\mathrm{P}_n$ reduces to the Legendre polynomial $\mathrm{X}_n$, they are ellipses with foci at $-1$ and $+1$. Let us try to determine these limiting curves. For this purpose
\Folio{224}%
consider the series
\[
\tag{3}
\mathrm{P}_0+z\mathrm{P}_1+\cdots+z^n\mathrm{P}_n+\cdots.
\]
If in this series we think for a moment of $x$ as a constant and $z$ as the independent variable, we see that it satisfies a linear differential equation whose coefficients are polynomials in $x$ and $z$. To find the limits of convergence of series (3), we must look for the singular points of this equation; we find them by setting the leading coefficient of the equation equal to zero, this coefficient being a polynomial in $x$ and $z$. Here is how to form it: let $\lambda$ be the highest power of $n$ on the left-hand side of (1); form the expression
\[
\mathrm{Q}_0+\mathrm{Q}_1z+\cdots+\mathrm{Q}_kz^k.
\]
If arranged in powers of $n$, this expression is written
\[
\mathrm{H}n^\lambda+\mathrm{K}n^{\lambda-1}+\cdots,
\]
where $\mathrm{H}$, $\mathrm{K}$, $\ldots$ are polynomials in $x$ and $z$. Then $\mathrm{H}$ is the coefficient we are looking for. The equation
\[
\mathrm{H}=0
\]
gives us the singular points. It will give us $k$ values of $z$, which I call $z_1$, $z_2$, $\ldots$, $z_k$, as functions of $x$. The smallest modulus of these $k$ quantities will also be a function of $x$, which I call $\varphi(x)$. The general equation of the limiting curves will then be
\[
\varphi(x)=\text{const.}
\]
If, for example, we have
\[
\mathrm{H}=z^2+2zx+1,
\]
the limiting curves will be ellipses with foci at $-1$ and $+1$.

If we have
\[
\mathrm{H}=(z-x+a)(z-x+b),
\]
the limiting curves will consist of two circular arcs, one centered at the point $a$, the other at the point $b$.

This method fails when the polynomial $\mathrm{H}$, arranged in powers of $z$, reduces to a single term; but we can get around the difficulty. Put, in fact,
\[
\mathrm{P}_n=\frac{\mathrm{R}_n}{(n!)^p},
\]
where $p$ is a given number, positive or negative, integral or fractional. We shall have
\Folio{225}%
a recurrence relation among the $\mathrm{R}_n$ of the form
\[
\mathrm{S}_0\mathrm{R}_n+\mathrm{S}_1\mathrm{R}_{n-1}+\cdots+\mathrm{S}_k\mathrm{R}_{n-k}=0,
\]
where the $\mathrm{S}$ are polynomials in $x$ and functions of $n$; we can choose $\mu$ so that
\[
\lim \frac{\mathrm{S}_0+\mathrm{S}_1z+\cdots+\mathrm{S}_kz^k}{n^\mu}=\mathrm{H}_1 \qquad (\text{for } n=\infty),
\]
where $\mathrm{H}_1$ is a polynomial in $x$ and $z$, and we will have been able to choose $p$ so that this polynomial, arranged in powers of $z$, contains more than one term. The polynomial $\mathrm{H}_1$ will then take the place of $\mathrm{H}$.

It would remain to find the conditions under which a given function $\mathrm{F}(x)$ can be expanded in a series of the form (2) inside a certain limiting curve. It \emph{must} be holomorphic inside this limiting curve. But I have not yet been able to prove rigorously that this condition is sufficient.

\ornament

\Folio{226}%
\par\Needspace{13\baselineskip}
\clearpage
\Unit{linear}
\begin{headc} {\Large ON LINEAR ORDINARY DIFFERENTIAL}\\[0.45em] {\large AND FINITE DIFFERENCE EQUATIONS} \end{headc} \shortline \begin{headu} \emph{American Journal of Mathematics}, vol.~VII, pp.~203--258, (1885). \end{headu} \shortline

\Joined\Unit{lin1}
\begin{headc} I. --- A brief study of irregular integrals. \end{headc}

The results I shall try to prove in this memoir concern both certain linear differential equations and analogous equations with finite differences. Some were already stated in a memoir that I submitted to the Academy of Sciences on June~1, 1880, for the Grand Prize in Mathematical Sciences and that has remained unpublished; the others, in a talk given to the Mathematical Society of France in November 1882 and in a note published in the \emph{Comptes rendus de l'Académie des Sciences} on March~5, 1883.

Let
\[
\tag{1}
\mathrm{P}_n\frac{d^ny}{dx^n}+\mathrm{P}_{n-1}\frac{d^{n-1}y}{dx^{n-1}}+\cdots+\mathrm{P}_1\frac{dy}{dx}+\mathrm{P}_0y=0
\]
be a linear differential equation in which the coefficients $\mathrm{P}$ are polynomials in $x$, which I shall suppose all have the same degree, namely degree $p$. I shall call $\mathrm{A}_i$ the coefficient of $x^p$ in the polynomial $\mathrm{P}_i$.

We are going to study how the integrals of equation (1) behave as $x$ increases indefinitely in a certain way, for example through positive real values. Until further notice, then, $x$ is understood to be real and positive, while the integrals $y$ and the coefficients of the polynomials $\mathrm{P}$ may be complex.

We shall need to consider the algebraic equation
\[
\tag{2}
\mathrm{A}_nz^n+\mathrm{A}_{n-1}z^{n-1}+\cdots+\mathrm{A}_1z+\mathrm{A}_0=0.
\]
\Folio{227}%
We shall first assume that this equation has no multiple roots, and even that no two roots have the same real part.

Mr. Fuchs’s methods do not apply to the problem before us, because the integrals of equation (1) are \emph{irregular} in the neighborhood of the point $x=\infty$. We must therefore use special methods.

We shall put
\[
\frac{\mathrm{P}_i}{\mathrm{P}_n}=\mathrm{Q}_i,
\qquad
\frac{\mathrm{A}_i}{\mathrm{A}_n}=\mathrm{B}_i
\]
and, supposing first that equation (1) is of the second order, we shall write it as
\[
\frac{d^2y}{dx^2}+\mathrm{Q}_1\frac{dy}{dx}+\mathrm{Q}_0y=0.
\]
Put
\[
y=e^{\int u\,dx};
\]
the differential equation becomes
\[
\frac{du}{dx}+u^2+\mathrm{Q}_1u+\mathrm{Q}_0=0.
\]
I say that as $x$ increases indefinitely, $u$ will tend to one of the roots of equation (2). Indeed, let $\alpha$ and $\beta$ be the two roots of this equation, so that
\[
(z-\alpha)(z-\beta)=z^2+\mathrm{B}_1z+\mathrm{B}_0
\]
and let the real part of $\alpha$ be greater than that of $\beta$.

Let
\[
\mathrm{V}=v+iv'=\log(u-\alpha)-\log(u-\beta).
\]
We find
\[
\frac{d\mathrm{V}}{dx}=(\beta-\alpha)\frac{u^2+\mathrm{Q}_1u+\mathrm{Q}_0}{u^2+\mathrm{B}_1u+\mathrm{B}_0}.
\]
We are going to study the sign of the real part of $\dfrac{d\mathrm{V}}{dx}$, that is, of $\dfrac{dv}{dx}$.

If we give $x$ a very large value, the differences $\mathrm{Q}_1-\mathrm{B}_1$ and $\mathrm{Q}_0-\mathrm{B}_0$ are very small, of the order of $\dfrac1x$. With this understood, we can prove the following results in turn.

Suppose that $\mathrm{Q}_1-\mathrm{B}_1$ and $\mathrm{Q}_0-\mathrm{B}_0$ have sufficiently small \emph{given} values, and let K be a given positive number. We can find two numbers $\varepsilon$ and $\varepsilon_1$ such that whenever
\[
|u-\alpha|>\varepsilon,
\qquad
|u-\beta|>\varepsilon_1
\]
\Folio{228}%
we also have
\[
\tag{3}
\left|\frac{u(\mathrm{Q}_1-\mathrm{B}_1)+(\mathrm{Q}_0-\mathrm{B}_0)}{u^2+\mathrm{B}_1u+\mathrm{B}_0}\right|<\mathrm{K}.
\]
Moreover, as $\mathrm{Q}_1-\mathrm{B}_1$ and $\mathrm{Q}_0-\mathrm{B}_0$ tend to zero together, with K fixed, $\varepsilon$ and $\varepsilon_1$ will also tend to zero together.

Second, we can always find a number K small enough for $\dfrac{dv}{dx}$ to be negative, like the real part of $(\beta-\alpha)$, whenever inequality (3) holds. It is enough for this that
\[
\mathrm{K}<\cos[\arg(\alpha-\beta)].
\]
Finally, we can find two numbers $k$ and $k_1$ such that the inequalities
\[
|u-\alpha|>\varepsilon,
\qquad
|u-\beta|>\varepsilon_1
\]
hold whenever $v$ lies between $k$ and $-k_1$.

We conclude from all this that if $x$ is sufficiently large, there are two numbers $k$ and $k_1$ such that $\dfrac{dv}{dx}$ is negative whenever $v$ lies between $k$ and $-k_1$; moreover, as $x$ keeps increasing without bound, $k$ and $k_1$ also keep increasing without bound.

Suppose that for a given value of $x$, $v$ has a certain initial value between $k$ and $-k_1$. We can be sure that $v$ will decrease as long as it is greater than $-k_1$, and that if after decreasing it happens to increase again, it can in any event never rise above $-k_1$ again.

Let $\mathrm{M}(h)$ be the greatest value $v$ can take as $x$ varies from $h$ to $+\infty$. As $h$ increases, $\mathrm{M}(h)$ will decrease, or at least can never increase. Thus as $h$ increases indefinitely, $\mathrm{M}(h)$ will tend to a limit, \emph{finite or infinite}, which I shall call $\mathrm{M}$. If $\mathrm{M}=-\infty$, we can be sure that $v$ tends to $-\infty$; whereas if $\mathrm{M}$ were finite, it might happen either that $v$ tends to the limit $\mathrm{M}$ or that $v$ tends to no limit at all. In the case before us, we have just seen that we can take $h$ large enough to have
\[
\mathrm{M}(h)<-k_1,
\]
whence
\[
\mathrm{M}<-k_1.
\]
But we can take $x$ large enough for $k_1$ to be as large as we please. We therefore have
\[
\mathrm{M}=-\infty
\]
or
\[
\lim v=-\infty,
\qquad
\lim u=\alpha.
\]
\begin{flushright}Q. E. D.\end{flushright}

\Folio{229}%
The preceding argument fails only if the initial value of $v$ does not lie between $k$ and $-k_1$. But we chose the initial value of $x$ arbitrarily; we might just as well have taken any value of this variable. For the argument to fail, then, whatever $x$ may be, $v$ must be greater than $k$ or less than $-k_1$. Now as $x$ tends to infinity, so do $k$ and $k_1$. So $v$ too tends to $\pm\infty$. So $u$ tends to $\beta$ or to $\alpha$. To sum up, the limit of $u$ is in general $\alpha$, but for a particular integral it can be $\beta$.

Let us go through the argument once more for equations of the third order. The equation
\[
\frac{d^3y}{dx^3}+\mathrm{Q}_2\frac{d^2y}{dx^2}+\mathrm{Q}_1\frac{dy}{dx}+\mathrm{Q}_0y=0
\]
can be written
\[
\tag{4}
\frac{d^2u}{dx^2}+\frac{du}{dx}(3u+\mathrm{Q}_2)+u^3+\mathrm{Q}_2u^2+\mathrm{Q}_1u+\mathrm{Q}_0=0.
\]
Let $\alpha$, $\beta$, $\gamma$ be the three roots of equation (2), arranged in decreasing order of their real parts. Alongside equation (4) we shall consider the equation
\[
\tag{4\,\textit{bis}}
\frac{d^2v}{dx^2}+\frac{dv}{dx}(3v+\mathrm{B}_2)+v^3+\mathrm{B}_2v^2+\mathrm{B}_1v+\mathrm{B}_0=0,
\]
whose general integral is
\[
v=\frac{\lambda\alpha e^{\alpha x}+\mu\beta e^{\beta x}+\nu\gamma e^{\gamma x}}{\lambda e^{\alpha x}+\mu e^{\beta x}+\nu e^{\gamma x}},
\]
where $\lambda$, $\mu$, $\nu$ are the constants introduced by integration. We shall look for a real function of the real and imaginary parts of $v$ and $\dfrac{dv}{dx}$ chosen so that its derivative is always negative. We shall then consider a function formed in the same way from the real and imaginary parts of $u$ and $\dfrac{du}{dx}$, and we shall see that the derivative of this new function is also always negative, provided the function itself lies between two given bounds, which tend to $\pm\infty$, respectively, as $x$ tends to $+\infty$. The method we shall follow is therefore in every respect like the one we used for the second-order case.

The function we are trying to form depends on $u$ and $\dfrac{du}{dx}$, and consequently on $y$, $\dfrac{dy}{dx}$, and $\dfrac{d^2y}{dx^2}$. It is better to introduce these quantities directly.

For brevity, let us use Lagrange’s notation, so that $y'$ denotes
\Folio{230}%
$\dfrac{dy}{dx}$ and $y''$ denotes $\dfrac{d^2y}{dx^2}$, and put
\[
\begin{aligned}
y&=\mathrm{X}+\mathrm{Y}+\mathrm{Z},\\
y'&=\alpha \mathrm{X}+\beta \mathrm{Y}+\gamma \mathrm{Z},\\
y''&=\alpha^2\mathrm{X}+\beta^2\mathrm{Y}+\gamma^2\mathrm{Z}.
\end{aligned}
\]
Differentiating gives us
\[
\begin{aligned}
y'&=\mathrm{X}'+\mathrm{Y}'+\mathrm{Z}',\\
y''&=\alpha \mathrm{X}'+\beta \mathrm{Y}'+\gamma \mathrm{Z}',\\
-\mathrm{Q}_2y''-\mathrm{Q}_1y'-\mathrm{Q}_0y&=\alpha^2\mathrm{X}'+\beta^2\mathrm{Y}'+\gamma^2\mathrm{Z}'.
\end{aligned}
\]
Put further
\[
\begin{aligned}
\alpha^3+\mathrm{Q}_2\alpha^2+\mathrm{Q}_1\alpha+\mathrm{Q}_0&=\mathrm{A}(\alpha-\beta)(\alpha-\gamma),\\
\beta^3+\mathrm{Q}_2\beta^2+\mathrm{Q}_1\beta+\mathrm{Q}_0&=\mathrm{B}(\beta-\alpha)(\beta-\gamma),\\
\gamma^3+\mathrm{Q}_2\gamma^2+\mathrm{Q}_1\gamma+\mathrm{Q}_0&=\mathrm{C}(\gamma-\alpha)(\gamma-\beta),
\end{aligned}
\]
and we find
\[
\begin{aligned}
\mathrm{X}'&=\alpha \mathrm{X}-(\mathrm{AX}+\mathrm{BY}+\mathrm{CZ}),\\
\mathrm{Y}'&=\beta \mathrm{Y}-(\mathrm{AX}+\mathrm{BY}+\mathrm{CZ}),\\
\mathrm{Z}'&=\gamma \mathrm{Z}-(\mathrm{AX}+\mathrm{BY}+\mathrm{CZ}).
\end{aligned}
\]
We then have
\[
\frac{d}{dx}\log\frac{\mathrm{Y}}{\mathrm{X}}
=\beta-\alpha+\mathrm{A}-\mathrm{B}-\mathrm{A}\frac{\mathrm{X}}{\mathrm{Y}}+\mathrm{B}\frac{\mathrm{Y}}{\mathrm{X}}+\mathrm{C}\left(\frac{\mathrm{Z}}{\mathrm{X}}-\frac{\mathrm{Z}}{\mathrm{Y}}\right)
=\beta-\alpha+\Delta,
\]
with analogous expressions for the logarithmic derivatives of $\dfrac{\mathrm{Z}}{\mathrm{X}}$ and $\dfrac{\mathrm{Z}}{\mathrm{Y}}$.

As $x$ increases indefinitely, A, B, and C, and consequently the correction term $\Delta$, tend to zero. For a given sufficiently large value of $x$, we can find a positive number $\varepsilon$ such that the expression
\[
(|\mathrm{A}|+|\mathrm{B}|+|\mathrm{C}|)\left(1+\frac2\varepsilon\right)
\]
is smaller than the real part of $\alpha-\beta$ and than that of $\beta-\gamma$. If all the absolute values
\[
\left|\frac{\mathrm{X}}{\mathrm{Y}}\right|,
\left|\frac{\mathrm{Y}}{\mathrm{X}}\right|,
\left|\frac{\mathrm{X}}{\mathrm{Z}}\right|,
\left|\frac{\mathrm{Z}}{\mathrm{X}}\right|,
\left|\frac{\mathrm{Y}}{\mathrm{Z}}\right|,
\left|\frac{\mathrm{Z}}{\mathrm{Y}}\right|
\]
are then greater than $\varepsilon$, we shall have
\[
|\Delta|<(|\mathrm{A}|+|\mathrm{B}|+|\mathrm{C}|)\left(1+\frac2\varepsilon\right),
\]
and consequently the logarithmic derivatives of $\dfrac{\mathrm{Y}}{\mathrm{X}}$, $\dfrac{\mathrm{Z}}{\mathrm{Y}}$, and $\dfrac{\mathrm{Z}}{\mathrm{X}}$ will have negative real parts, so that
\[
\frac{d}{dx}\log\left|\frac{\mathrm{Y}}{\mathrm{X}}\right|<0,
\qquad
\frac{d}{dx}\log\left|\frac{\mathrm{Z}}{\mathrm{X}}\right|<0,
\qquad
\frac{d}{dx}\log\left|\frac{\mathrm{Z}}{\mathrm{Y}}\right|<0.
\]
\Folio{231}%
Moreover, as $x$ increases indefinitely, $\varepsilon$ will tend to zero. Let us add that the logarithmic derivative of $\left|\dfrac{\mathrm{Y}}{\mathrm{X}}\right|$ remains negative even if $\left|\dfrac{\mathrm{Z}}{\mathrm{X}}\right|$ or $\left|\dfrac{\mathrm{Z}}{\mathrm{Y}}\right|$ is smaller than $\varepsilon$. Similarly, we shall have
\[
\frac{d}{dx}\log\left|\frac{\mathrm{Z}}{\mathrm{X}}\right|<0,
\qquad\text{even if }\left|\frac{\mathrm{Y}}{\mathrm{Z}}\right|\text{ or }\left|\frac{\mathrm{Y}}{\mathrm{X}}\right|<\varepsilon,
\]
\[
\frac{d}{dx}\log\left|\frac{\mathrm{Z}}{\mathrm{Y}}\right|<0,
\qquad\text{even if }\left|\frac{\mathrm{X}}{\mathrm{Z}}\right|\text{ or }\left|\frac{\mathrm{X}}{\mathrm{Y}}\right|<\varepsilon.
\]

Now let H be the greater of the two quantities $\left|\dfrac{\mathrm{Y}}{\mathrm{X}}\right|$ and $\left|\dfrac{\mathrm{Z}}{\mathrm{X}}\right|$. What is the condition for H to be a decreasing function of $x$? I say that it is enough for H to lie between $\varepsilon$ and $\dfrac1\varepsilon$, with $\varepsilon$ of course assumed to be less than 1.

Indeed, we can make two assumptions:
\[
\begin{array}{rl}
1^\circ& \mathrm{H}=\left|\dfrac{\mathrm{Y}}{\mathrm{X}}\right|>\left|\dfrac{\mathrm{Z}}{\mathrm{X}}\right|;
\end{array}
\]
we then have
\[
\left|\frac{\mathrm{Y}}{\mathrm{X}}\right|>\varepsilon,
\qquad
\left|\frac{\mathrm{X}}{\mathrm{Z}}\right|>\left|\frac{\mathrm{X}}{\mathrm{Y}}\right|>\varepsilon,
\qquad
\left|\frac{\mathrm{Y}}{\mathrm{Z}}\right|>1>\varepsilon,
\]
and consequently
\[
\frac{d\mathrm{H}}{dx}=\frac{d}{dx}\left|\frac{\mathrm{Y}}{\mathrm{X}}\right|<0.
\]
\begin{flushright}Q. E. D.\end{flushright}
\[
\begin{array}{rl}
2^\circ& \mathrm{H}=\left|\dfrac{\mathrm{Z}}{\mathrm{X}}\right|>\left|\dfrac{\mathrm{Y}}{\mathrm{X}}\right|;
\end{array}
\]
we then have
\[
\left|\frac{\mathrm{Z}}{\mathrm{X}}\right|>\varepsilon,
\qquad
\left|\frac{\mathrm{Z}}{\mathrm{Y}}\right|>1>\varepsilon,
\qquad
\left|\frac{\mathrm{X}}{\mathrm{Y}}\right|>\left|\frac{\mathrm{X}}{\mathrm{Z}}\right|>\varepsilon,
\]
and consequently
\[
\frac{d\mathrm{H}}{dx}=\frac{d}{dx}\left|\frac{\mathrm{Z}}{\mathrm{X}}\right|<0.
\]
\begin{flushright}Q. E. D.\end{flushright} Thus H decreases whenever it lies between $\varepsilon$ and $\dfrac1\varepsilon$. Now for $x=\infty$ we have
\[
\lim\varepsilon=0.
\]
So we also have
\[
\lim \mathrm{H}=0,
\qquad
\lim\frac{\mathrm{Y}}{\mathrm{X}}=0,
\qquad
\lim\frac{\mathrm{Z}}{\mathrm{X}}=0,
\]
from which we readily deduce
\[
\lim u=\lim\frac{y'}{y}=\alpha.
\]
\begin{flushright}Q. E. D.\end{flushright}

There would be an exception only if H always stayed greater than $\dfrac1\varepsilon$, in which
\Folio{232}%
case its
limit would be infinite. In that case, we always have
\[
\left|\frac{\mathrm{Z}}{\mathrm{X}}\right|>\varepsilon,
\qquad
\left|\frac{\mathrm{Y}}{\mathrm{X}}\right|>\varepsilon,
\]
whenever $\left|\dfrac{\mathrm{Z}}{\mathrm{Y}}\right|$ lies between $\varepsilon$ and $\dfrac1\varepsilon$. Indeed, we have either
\[
\mathrm{H}=\left|\frac{\mathrm{Y}}{\mathrm{X}}\right|>\frac1\varepsilon>\varepsilon,
\qquad
\left|\frac{\mathrm{Z}}{\mathrm{Y}}\right|>\varepsilon,
\qquad
\left|\frac{\mathrm{Y}}{\mathrm{Z}}\right|>\varepsilon,
\]
whence
\[
\left|\frac{\mathrm{Z}}{\mathrm{X}}\right|=\left|\frac{\mathrm{Z}}{\mathrm{Y}}\right|\left|\frac{\mathrm{Y}}{\mathrm{X}}\right|>1>\varepsilon,
\]
or
\[
\mathrm{H}=\left|\frac{\mathrm{Z}}{\mathrm{X}}\right|>\frac1\varepsilon>\varepsilon,
\qquad
\left|\frac{\mathrm{Z}}{\mathrm{Y}}\right|>\varepsilon,
\qquad
\left|\frac{\mathrm{Y}}{\mathrm{Z}}\right|>\varepsilon,
\]
whence
\[
\left|\frac{\mathrm{Y}}{\mathrm{X}}\right|=\left|\frac{\mathrm{Y}}{\mathrm{Z}}\right|\left|\frac{\mathrm{Z}}{\mathrm{X}}\right|>1>\varepsilon.
\]
We must conclude that the function $\left|\dfrac{\mathrm{Z}}{\mathrm{Y}}\right|$ decreases whenever it lies between $\varepsilon$ and $\dfrac1\varepsilon$; as we have shown several times, it follows that this function \emph{in general} tends to zero, and can also, \emph{but exceptionally}, tend to infinity. In the first case we have
\[
\lim u=\beta,
\]
and in the second
\[
\lim u=\gamma.
\]
\begin{flushright}Q. E. D.\end{flushright}

There is no need to dwell on this to see that the argument applies to an equation of any order. In every case the limit of the logarithmic derivative of $y$ is one of the roots of equation (2).

The fact that the limit of $\dfrac{y'}{y}$ is equal to a finite, definite number $\alpha$ does not necessarily mean that $\dfrac{y}{e^{\alpha x}}$ tends to a finite, definite limit; for if, for example, we had $y=xe^{\alpha x}$, we would find
\[
\lim\frac{y'}{y}=\alpha,
\qquad
\lim\frac{y}{e^{\alpha x}}=\infty.
\]
Only in a later section shall we prove that the limit of $\dfrac{y}{x^m e^{\alpha x}}$ is in general finite and definite.

For the moment suppose that $x$ tends to infinity in such a way that
\[
x=\rho\lambda,
\qquad
\lambda=e^{i\omega},
\]
where $\rho$
\Folio{233}%
increases indefinitely through positive real values and $\lambda$ is a constant quantity of argument $\omega$ and modulus 1. It is easy to reduce this case to the preceding one.

Indeed, equation (1) becomes
\[
\tag{1\,\textit{bis}}
\frac{\mathrm{P}_n}{\lambda^n}\frac{d^ny}{d\rho^n}+\frac{\mathrm{P}_{n-1}}{\lambda^{n-1}}\frac{d^{n-1}y}{d\rho^{n-1}}+\cdots+\frac{\mathrm{P}_1}{\lambda}\frac{dy}{d\rho}+\mathrm{P}_0y=0,
\]
where the new variable $\rho$ increases indefinitely through positive real values.

Equation (2) for the new variable and the new equation (1\,\textit{bis}) is written
\[
\tag{2\,\textit{bis}}
\mathrm{A}_nz^n+\mathrm{A}_{n-1}\lambda z^{n-1}+\cdots+\mathrm{A}_1\lambda^{n-1}z+\mathrm{A}_0\lambda^n=0,
\]
and if the roots of equation (2) were
\[
\tag{5}
\alpha_1,\ \alpha_2,\ \ldots,\ \alpha_n,
\]
those of equation (2\,\textit{bis}) are
\[
\alpha_1\lambda,\ \alpha_2\lambda,\ \ldots,\ \alpha_n\lambda.
\]
When $x$ increased through positive values, we had
\[
\tag{6}
\frac{dy}{y\,dx}=\alpha_i,
\]
where $\alpha_i$ is one of the roots in (5). Similarly, here we shall have
\[
\frac{dy}{y\,d\rho}=\alpha_k\lambda,
\]
where $\alpha_k$ is again one of the roots in (5); whence
\[
\tag{6\,\textit{bis}}
\frac{dy}{y\,dx}=\alpha_k.
\]
But there is a difference between the case of equation (6) and that of equation (6\,\textit{bis}). When $x$ varies through positive values, the limit $\alpha_i$ of $\dfrac{dy}{y\,dx}$ is, \emph{in general}, leaving aside the exceptional cases mentioned above, the root of equation (5) with the greatest real part. If, on the other hand, $x=\rho\lambda$, the limit $\alpha_k$ of $\dfrac{dy}{y\,dx}$ will, in \emph{general}, be the root of equation (5) for which the real part of $\alpha_k\lambda$ is as large as possible.

At the beginning of this section we assumed that equation (2) has no
\Folio{234}%
multiple roots and that it has no two roots with the same real part. Let us see, however, what would happen if this equation had two roots with the same real part.

First suppose that these two roots are not the ones with the greatest real part. In particular, in the third-order case, where we called the three roots in question $\alpha$, $\beta$, and $\gamma$, suppose that the real part of $\alpha$ is greater than those of $\beta$ and $\gamma$, the real part of $\beta$ being equal to that of $\gamma$. Looking back at the preceding argument, we would see that if $y$ is the \emph{general} integral of equation (1), the ratio
\[
u=\frac{dy}{y\,dx}
\]
still has limit $\alpha$, and that the argument fails only in the exceptional cases mentioned above (when the initial value of H is greater than $\dfrac1\varepsilon$), and therefore for certain particular integrals of equation (1).

Second, if equation (2) has no multiple roots, equation (2\textsuperscript{\emph{bis}}) will have two roots with the same real part only for certain particular values of $\lambda$, and consequently the difficulty we are speaking of here will arise only for certain \emph{exceptional} values of the argument $\omega$ of $x$.

There remains the case in which equation (2) has multiple roots. Let us return to the third-order case with roots $\alpha$, $\beta$, and $\gamma$, and suppose that $\alpha=\beta$. If we wanted to repeat the argument we made when we assumed the three roots distinct, we would put
\[
\begin{aligned}
y&=\mathrm{X}+\mathrm{Y}+\mathrm{Z},\\
y'&=\alpha \mathrm{X}+\mathrm{Y}\left(\alpha+\frac1x\right)+\gamma \mathrm{Z},\\
y''&=\alpha^2\mathrm{X}+\mathrm{Y}\left(\alpha^2+\frac{2\alpha}{x}\right)+\gamma^2\mathrm{Z},
\end{aligned}
\]
and we would see that the limit of $\dfrac{y'}{y}$ is equal to $\alpha$ in general, and to $\gamma$ for a certain particular integral.

We can, moreover, cover all these particular cases in the following result, which has no exceptions and which we shall use later.

Suppose that $x$ tends to infinity through positive real values. Let $a$ be a number whose real part is greater than those of all the
roots of
\Folio{235}%
equation (2). We shall have
\[
\lim ye^{-ax}=0.
\]
where $y$ is any integral of equation (1).

We can then find two numbers $b$ and $c$ such that the real part of $b$ is less than that of $a$ and greater than that of $c$, and the real part of $c$ is greater than those of all the roots of equation (2).

With this understood, consider the differential equation of order $n+1$
\[
\tag{1\textsuperscript{\emph{ter}}}
\sum c\mathrm{P}_k\frac{d^ky}{dx^k}-\sum \mathrm{P}_k\frac{d^{k+1}y}{dx^{k+1}}=0.
\]
This equation admits all the integrals of equation (1), and in addition the integral $e^{cx}$, so that its general integral is written
\[
\lambda e^{cx}+y_1,
\]
where $\lambda$ is an arbitrary constant and $y_1$ is the general integral of equation (1).

Equation (2) for equation (1\textsuperscript{\emph{ter}}) is written
\[
\tag{2\textsuperscript{\emph{ter}}}
(z-c)\sum \mathrm{A}_kz^k=0,
\]
and has the same roots as equation (2), plus the root $c$, whose real part is greater than those of all the others.

It follows that the expression $\dfrac{y'}{y}$ has limit $c$ when $y$ is the general integral of equation (1\textsuperscript{\emph{ter}}).

There is an exception, however, for certain particular integrals of this equation. These exceptional integrals, moreover, are none other than the integrals of equation (1) itself.

From this we can conclude that starting at a certain value $x_0$ of $x$ we have
\[
\text{real part of }\frac{y'}{y}<b,
\]
from which we deduce
\[
|y|<|y_0e^{b(x-x_0)}|,
\]
where $y_0$ is the value of $y$ at $x=x_0$, or else
\[
|ye^{-ax}|<|y_0e^{-bx_0}|\,|e^{(b-a)x}|,
\]
Since the real part of $(b-a)$ is negative, the limit of the right-hand side is zero, and we therefore have
\[
\lim ye^{-ax}=0.
\]
At first this result appears to apply only to integrals for which $\dfrac{y'}{y}$ tends to $c$, and not to hold for the exceptional integrals of equation (1\textsuperscript{\emph{ter}}), namely the integrals of equation (1). But any such integral can always be viewed as the difference of two nonexceptional integrals. The result therefore holds for any integral of equation (1). \begin{flushright}Q. E. D.\end{flushright}

If
\[
x=\rho\lambda
\]
and $\rho$ tends to infinity through positive real values; and if $a$ is a number such that the real part of $a\lambda$ is greater than the real part of any root of equation (2) multiplied by $\lambda$, we still have
\[
\lim ye^{-ax}=0.
\]

Notice that nowhere in the preceding argument did we rely on the coefficients P of equation (1) being polynomials in $x$. The results stated above therefore still hold provided that the ratios
\[
\frac{\mathrm{P}_{n-1}}{\mathrm{P}_n},\quad
\frac{\mathrm{P}_{n-2}}{\mathrm{P}_n},\quad
\ldots,\quad
\frac{\mathrm{P}_1}{\mathrm{P}_n},\quad
\frac{\mathrm{P}_0}{\mathrm{P}_n}
\]
tend to finite, definite values as $x$ increases indefinitely.

We supposed, on the other hand, that the polynomials P all had the same degree. The results would still hold if one or more of the polynomials
\[
\mathrm{P}_{n-1},\quad \mathrm{P}_{n-2},\quad \ldots,\quad \mathrm{P}_1,\quad \mathrm{P}_0
\]
were of degree less than $p$ while $\mathrm{P}_n$ remained of degree $p$. But this would no longer be so if the degree of $\mathrm{P}_n$ were less than that of any of the other polynomials. In that case, equation (1) would fall into another class of linear equations that we shall study later.

\par\Needspace{9\baselineskip}
\Unit{finite}

\Folio{236}%
\begin{headc}
II. --- Finite difference equations.
\end{headc}

Before pursuing the consequences of the preceding results, we will extend them to finite difference equations of the following form:
\[
\tag{1}
\mathrm{P}_ku_{n+k}+\mathrm{P}_{k-1}u_{n+k-1}+\cdots+\mathrm{P}_1u_{n+1}+\mathrm{P}_0u_n=0,
\]
where the coefficients $\mathrm{P}$ are polynomials of order $p$ in the index $n$ of the
\Folio{237}%
function $u_n$. It is easy to see the analogy between this equation and the linear equations we considered in the preceding section. For if we set
\[
\Delta u_n=u_{n+1}-u_n,\qquad
\Delta^2u_n=\Delta u_{n+1}-\Delta u_n,\qquad \ldots,
\]
equation (1) becomes
\[
\mathrm{R}_k\Delta^ku_n+\mathrm{R}_{k-1}\Delta^{k-1}u_n+\cdots+\mathrm{R}_1\Delta u_n+\mathrm{R}_0u_n=0,
\]
where the coefficients $\mathrm{R}$ are polynomials in $n$.

We will denote by $\mathrm{A}_i$ the coefficient of $n^p$ in the polynomial $\mathrm{P}_i$, and we will consider the equation
\[
\tag{2}
\mathrm{A}_kz^k+\mathrm{A}_{k-1}z^{k-1}+\cdots+\mathrm{A}_1z+\mathrm{A}_0=0.
\]
Let us also set
\[
\frac{\mathrm{P}_i}{\mathrm{P}_k}=\mathrm{Q}_i,\qquad \frac{\mathrm{A}_i}{\mathrm{A}_k}=\mathrm{B}_i.
\]

Leaving aside for now the exceptional case in which equation (2) has two equal roots or two roots of the same modulus, I will prove the following result:

As $n$ tends to infinity, the ratio $\dfrac{u_{n+1}}{u_n}$ tends to one of the roots of equation (2), and in general to the one with the greatest modulus.

To fix ideas, suppose the equation is of the third order. It reads
\[
u_{n+3}+\mathrm{Q}_2u_{n+2}+\mathrm{Q}_1u_{n+1}+\mathrm{Q}_0u_n=0.
\]
Let $\alpha$, $\beta$, $\gamma$ be the three roots of equation (2), arranged in decreasing order of modulus. Set
\[
\begin{aligned}
u_n&=\mathrm{X}_n+\mathrm{Y}_n+\mathrm{Z}_n,\\
u_{n+1}&=\alpha \mathrm{X}_n+\beta \mathrm{Y}_n+\gamma \mathrm{Z}_n,\\
u_{n+2}&=\alpha^2\mathrm{X}_n+\beta^2\mathrm{Y}_n+\gamma^2\mathrm{Z}_n.
\end{aligned}
\]
It follows that
\[
\begin{aligned}
u_{n+1}&=\mathrm{X}_{n+1}+\mathrm{Y}_{n+1}+\mathrm{Z}_{n+1},\\
u_{n+2}&=\alpha \mathrm{X}_{n+1}+\beta \mathrm{Y}_{n+1}+\gamma \mathrm{Z}_{n+1},\\
u_{n+3}&=\alpha^2\mathrm{X}_{n+1}+\beta^2\mathrm{Y}_{n+1}+\gamma^2\mathrm{Z}_{n+1}.
\end{aligned}
\]
Let us also set
\[
\begin{aligned}
\alpha^3+\mathrm{Q}_2\alpha^2+\mathrm{Q}_1\alpha+\mathrm{Q}_0&=\mathrm{A}(\alpha-\beta)(\alpha-\gamma),\\
\beta^3+\mathrm{Q}_2\beta^2+\mathrm{Q}_1\beta+\mathrm{Q}_0&=\mathrm{B}(\beta-\alpha)(\beta-\gamma),\\
\gamma^3+\mathrm{Q}_2\gamma^2+\mathrm{Q}_1\gamma+\mathrm{Q}_0&=\mathrm{C}(\gamma-\alpha)(\gamma-\beta).
\end{aligned}
\]
\Folio{238}%
We then have
\[
\begin{aligned}
\mathrm{X}_{n+1}&=\alpha \mathrm{X}_n-(\mathrm{A}\mathrm{X}_n+\mathrm{B}\mathrm{Y}_n+\mathrm{C}\mathrm{Z}_n),\\
\mathrm{Y}_{n+1}&=\beta \mathrm{Y}_n-(\mathrm{A}\mathrm{X}_n+\mathrm{B}\mathrm{Y}_n+\mathrm{C}\mathrm{Z}_n),\\
\mathrm{Z}_{n+1}&=\gamma \mathrm{Z}_n-(\mathrm{A}\mathrm{X}_n+\mathrm{B}\mathrm{Y}_n+\mathrm{C}\mathrm{Z}_n).
\end{aligned}
\]
From this we get
\[
\frac{\mathrm{Y}_{n+1}}{\mathrm{X}_{n+1}}\frac{\mathrm{X}_n}{\mathrm{Y}_n}
=\frac{\beta-\left(\mathrm{A}\frac{\mathrm{X}_n}{\mathrm{Y}_n}+\mathrm{B}+\mathrm{C}\frac{\mathrm{Z}_n}{\mathrm{Y}_n}\right)}
       {\alpha-\left(\mathrm{A}+\mathrm{B}\frac{\mathrm{Y}_n}{\mathrm{X}_n}+\mathrm{C}\frac{\mathrm{Z}_n}{\mathrm{X}_n}\right)}
\]
with analogous formulas for
\[
\frac{\mathrm{Z}_{n+1}}{\mathrm{X}_{n+1}}\frac{\mathrm{X}_n}{\mathrm{Z}_n}
\quad \text{and} \quad
\frac{\mathrm{Z}_{n+1}}{\mathrm{Y}_{n+1}}\frac{\mathrm{Y}_n}{\mathrm{Z}_n}.
\]

It follows that we can find a number $\varepsilon$ such that
\[
\begin{aligned}
&\text{if}\quad
\left|\frac{\mathrm{X}_n}{\mathrm{Y}_n}\right|,\quad
\left|\frac{\mathrm{Y}_n}{\mathrm{X}_n}\right|,\quad
\left|\frac{\mathrm{X}_n}{\mathrm{Z}_n}\right|
\quad\text{and}\quad
\left|\frac{\mathrm{Y}_n}{\mathrm{Z}_n}\right|>\varepsilon,
&&\text{we have}\quad
\left|\frac{\mathrm{Y}_{n+1}}{\mathrm{X}_{n+1}}\frac{\mathrm{X}_n}{\mathrm{Y}_n}\right|<1\\
&\text{if}\quad
\left|\frac{\mathrm{X}_n}{\mathrm{Z}_n}\right|,\quad
\left|\frac{\mathrm{Z}_n}{\mathrm{X}_n}\right|,\quad
\left|\frac{\mathrm{X}_n}{\mathrm{Y}_n}\right|
\quad\text{and}\quad
\left|\frac{\mathrm{Z}_n}{\mathrm{Y}_n}\right|>\varepsilon,
&&\text{we have}\quad
\left|\frac{\mathrm{Z}_{n+1}}{\mathrm{X}_{n+1}}\frac{\mathrm{X}_n}{\mathrm{Z}_n}\right|<1;\\
&\text{if}\quad
\left|\frac{\mathrm{Y}_n}{\mathrm{Z}_n}\right|,\quad
\left|\frac{\mathrm{Z}_n}{\mathrm{Y}_n}\right|,\quad
\left|\frac{\mathrm{Y}_n}{\mathrm{X}_n}\right|
\quad\text{and}\quad
\left|\frac{\mathrm{Z}_n}{\mathrm{X}_n}\right|>\varepsilon,
&&\text{we have}\quad
\left|\frac{\mathrm{Z}_{n+1}}{\mathrm{Y}_{n+1}}\frac{\mathrm{Y}_n}{\mathrm{Z}_n}\right|<1.
\end{aligned}
\]

Moreover, as $n$ increases indefinitely, $\mathrm{A}$, $\mathrm{B}$, and $\mathrm{C}$ tend to zero. So does $\varepsilon$.

Let $\mathrm{H}$ be the greater of the two quantities $\left|\dfrac{\mathrm{Y}_n}{\mathrm{X}_n}\right|$ and $\left|\dfrac{\mathrm{Z}_n}{\mathrm{X}_n}\right|$. I say that $\mathrm{H}$ will be a function of $n$ that decreases whenever it is between $\varepsilon$ and $\dfrac{1}{\varepsilon}$.

Indeed, two cases can arise:
\[
\begin{gathered}
1^\circ\qquad \mathrm{H}=\left|\frac{\mathrm{Y}_n}{\mathrm{X}_n}\right|>\left|\frac{\mathrm{Z}_n}{\mathrm{X}_n}\right|,\\
\left|\frac{\mathrm{X}_n}{\mathrm{Y}_n}\right|=\frac{1}{\mathrm{H}}>\varepsilon,\quad
\left|\frac{\mathrm{Y}_n}{\mathrm{X}_n}\right|>\varepsilon,\quad
\left|\frac{\mathrm{X}_n}{\mathrm{Z}_n}\right|>\left|\frac{\mathrm{X}_n}{\mathrm{Y}_n}\right|>\varepsilon,\quad
\left|\frac{\mathrm{Y}_n}{\mathrm{Z}_n}\right|>1>.
\end{gathered}
\]
Thus $\left|\dfrac{\mathrm{Y}_n}{\mathrm{X}_n}\right|$ decreases, and consequently so does $\mathrm{H}$.
\[
\begin{gathered}
2^\circ\qquad \mathrm{H}=\left|\frac{\mathrm{Z}_n}{\mathrm{X}_n}\right|>\left|\frac{\mathrm{Y}_n}{\mathrm{X}_n}\right|,\\
\left|\frac{\mathrm{X}_n}{\mathrm{Y}_n}\right|>\left|\frac{\mathrm{X}_n}{\mathrm{Z}_n}\right|>\varepsilon,\quad
\left|\frac{\mathrm{Z}_n}{\mathrm{X}_n}\right|>\varepsilon,\quad
\left|\frac{\mathrm{Z}_n}{\mathrm{Y}_n}\right|>1>\varepsilon.
\end{gathered}
\]
Thus $\left|\dfrac{\mathrm{Z}_n}{\mathrm{X}_n}\right|$ decreases, and consequently so does $\mathrm{H}$.

\Folio{239}%
It follows that $\mathrm{H}$ tends to zero, as we showed in the preceding section, unless it stays above $\dfrac{1}{\varepsilon}$.

If $\mathrm{H}$ is always greater than $\dfrac{1}{\varepsilon}$, I say that $\left|\dfrac{\mathrm{Z}_n}{\mathrm{Y}_n}\right|$ is a function that keeps decreasing if it is between $\varepsilon$ and $\dfrac{1}{\varepsilon}$. Indeed, we then have
\par
1\textsuperscript{o} either
\[
\mathrm{H}=\left|\frac{\mathrm{Y}_n}{\mathrm{X}_n}\right|>\frac{1}{\varepsilon}>\varepsilon,\qquad
\left|\frac{\mathrm{Z}_n}{\mathrm{Y}_n}\right|>\varepsilon,\qquad
\left|\frac{\mathrm{Y}_n}{\mathrm{Z}_n}\right|>\varepsilon,
\]
and consequently
\[
\left|\frac{\mathrm{Z}_n}{\mathrm{X}_n}\right|=\left|\frac{\mathrm{Z}_n}{\mathrm{Y}_n}\right|\left|\frac{\mathrm{Y}_n}{\mathrm{X}_n}\right|>1>\varepsilon.
\]
2\textsuperscript{o} or
\[
\mathrm{H}=\left|\frac{\mathrm{Z}_n}{\mathrm{X}_n}\right|>\frac{1}{\varepsilon}>\varepsilon,\qquad
\left|\frac{\mathrm{Z}_n}{\mathrm{Y}_n}\right|>\varepsilon,\qquad
\left|\frac{\mathrm{Y}_n}{\mathrm{Z}_n}\right|>\varepsilon,
\]
and consequently
\[
\left|\frac{\mathrm{Y}_n}{\mathrm{X}_n}\right|=\left|\frac{\mathrm{Y}_n}{\mathrm{Z}_n}\right|\left|\frac{\mathrm{Z}_n}{\mathrm{X}_n}\right|>1>\varepsilon.
\]

In both cases the function $\left|\dfrac{\mathrm{Z}_n}{\mathrm{Y}_n}\right|$ is decreasing. By repeating the argument we have already made many times, we conclude that $\left|\dfrac{\mathrm{Z}_n}{\mathrm{Y}_n}\right|$ tends to zero in general and to infinity in the exceptional case.

There are therefore three possible cases:

First case, \emph{general}:
\[
\lim \mathrm{H}=0,\qquad
\lim\left|\frac{\mathrm{Z}_n}{\mathrm{X}_n}\right|=\lim\left|\frac{\mathrm{Y}_n}{\mathrm{X}_n}\right|=0,\qquad
\lim\frac{u_{n+1}}{u_n}=\alpha.
\]

Second case, \emph{exceptional}:
\[
\lim \mathrm{H}=\infty,\qquad
\lim\left|\frac{\mathrm{X}_n}{\mathrm{Y}_n}\right|=\lim\left|\frac{\mathrm{Z}_n}{\mathrm{Y}_n}\right|=0,\qquad
\lim\frac{u_{n+1}}{u_n}=\beta.
\]
Third case, more exceptional still:
\[
\lim \mathrm{H}=\lim\left|\frac{\mathrm{Z}_n}{\mathrm{Y}_n}\right|=\infty,\qquad
\lim\left|\frac{\mathrm{X}_n}{\mathrm{Z}_n}\right|=\lim\left|\frac{\mathrm{Y}_n}{\mathrm{Z}_n}\right|=0,\qquad
\lim\frac{u_{n+1}}{u_n}=\gamma.
\]

The same argument applies without difficulty to equations of order higher than the third. I will only outline it here for the fourth-order case.

Let $\alpha$, $\beta$, $\gamma$, $\delta$ be the roots of equation (2), arranged in decreasing order of modulus. We will set
\[
u_{n+i}=\alpha^i\mathrm{X}_n+\beta^i\mathrm{Y}_n+\gamma^i\mathrm{Z}_n+\delta^i\mathrm{T}_n
\qquad (i=0,1,2,3).
\]

\Folio{240}%
We will next prove that there is a number $\varepsilon$ that tends to zero with $\dfrac{1}{n}$ and has the following properties:

1\textsuperscript{o} The function $\left|\dfrac{\mathrm{Y}_n}{\mathrm{X}_n}\right|$, or $\left|\dfrac{\mathrm{Y}}{\mathrm{X}}\right|$ if we drop the index $n$ for brevity, decreases whenever $\left|\dfrac{\mathrm{Y}}{\mathrm{X}}\right|$, $\left|\dfrac{\mathrm{X}}{\mathrm{Y}}\right|$, $\left|\dfrac{\mathrm{X}}{\mathrm{Z}}\right|$, $\left|\dfrac{\mathrm{X}}{\mathrm{T}}\right|$, $\left|\dfrac{\mathrm{Y}}{\mathrm{Z}}\right|$, $\left|\dfrac{\mathrm{Y}}{\mathrm{T}}\right|$ are greater than $\varepsilon$.

2\textsuperscript{o} The same is true of $\left|\dfrac{\mathrm{Z}}{\mathrm{X}}\right|$ whenever $\left|\dfrac{\mathrm{Z}}{\mathrm{X}}\right|$, $\left|\dfrac{\mathrm{X}}{\mathrm{Z}}\right|$, $\left|\dfrac{\mathrm{X}}{\mathrm{Y}}\right|$, $\left|\dfrac{\mathrm{X}}{\mathrm{T}}\right|$, $\left|\dfrac{\mathrm{Z}}{\mathrm{Y}}\right|$, $\left|\dfrac{\mathrm{Z}}{\mathrm{T}}\right|$ are greater than $\varepsilon$. And so on, taking in turn the functions $\left|\dfrac{\mathrm{T}}{\mathrm{X}}\right|$, $\left|\dfrac{\mathrm{Z}}{\mathrm{Y}}\right|$, $\left|\dfrac{\mathrm{T}}{\mathrm{Y}}\right|$, $\left|\dfrac{\mathrm{T}}{\mathrm{Z}}\right|$, which decrease under analogous conditions that are easy to form by permuting the letters.

Let $\mathrm{H}$, then, be the greatest of the quantities
\[
\left|\frac{\mathrm{Y}}{\mathrm{X}}\right|,\qquad
\left|\frac{\mathrm{Z}}{\mathrm{X}}\right|,\qquad
\left|\frac{\mathrm{T}}{\mathrm{X}}\right|
\]
and $\mathrm{H}_1$ the greater of the quantities
\[
\left|\frac{\mathrm{Z}}{\mathrm{Y}}\right|,\qquad
\left|\frac{\mathrm{T}}{\mathrm{Y}}\right|.
\]
We prove that $\mathrm{H}$ decreases when it lies between $\varepsilon$ and $\dfrac{1}{\varepsilon}$. We conclude that in general $\mathrm{H}$ tends to zero, and consequently that $\dfrac{u_{n+1}}{u_n}$ tends to $\alpha$.

There is an exception when $\mathrm{H}$ is always greater than $\dfrac{1}{\varepsilon}$, but then we prove that $\mathrm{H}_1$ is always decreasing if it is between $\varepsilon$ and $\dfrac{1}{\varepsilon}$. We conclude that in general $\mathrm{H}_1$ tends to zero and $\dfrac{u_{n+1}}{u_n}$ to $\beta$.

There is a further exception when $\mathrm{H}_1$ is always greater than $\dfrac{1}{\varepsilon}$, but then we prove that $\left|\dfrac{\mathrm{T}}{\mathrm{Z}}\right|$ is always decreasing if it is between $\varepsilon$ and $\dfrac{1}{\varepsilon}$. We conclude that in general $\left|\dfrac{\mathrm{T}}{\mathrm{Z}}\right|$ tends to zero, and $\dfrac{u_{n+1}}{u_n}$ to $\gamma$.

Finally, one last case remains, more exceptional still than the two preceding ones, in which $\left|\dfrac{\mathrm{T}}{\mathrm{Z}}\right|$ stays greater than $\dfrac{1}{\varepsilon}$. Then $\dfrac{u_{n+1}}{u_n}$ tends to $\delta$.

I still have to examine the cases in which equation (2) has two equal roots or two roots of the same modulus.

First suppose there are three roots $\alpha$, $\beta$, $\gamma$, two of them equal, for example
\[
\alpha=\beta,\qquad |\alpha|=|\beta|>|\gamma|.
\]

\Folio{241}%
We will set
\[
\begin{aligned}
u_n&=\mathrm{X}_n+\mathrm{Y}_n+\mathrm{Z}_n,\\
u_{n+1}&=\alpha\left(1+\frac{1}{n}\right)\mathrm{X}_n+\alpha \mathrm{Y}_n+\gamma \mathrm{Z}_n,\\
u_{n+2}&=\alpha^2\left(1+\frac{2}{n}\right)\mathrm{X}_n+\alpha^2\mathrm{Y}_n+\gamma^2\mathrm{Z}_n,
\end{aligned}
\]
which gives
\[
\begin{aligned}
u_{n+1}&=\mathrm{X}_{n+1}+\mathrm{Y}_{n+1}+\mathrm{Z}_{n+1},\\
u_{n+2}&=\alpha\left(1+\frac{1}{n+1}\right)\mathrm{X}_{n+1}+\alpha \mathrm{Y}_{n+1}+\gamma \mathrm{Z}_{n+1},\\
u_{n+3}&=\alpha^2\left(1+\frac{2}{n+1}\right)\mathrm{X}_{n+1}+\alpha^2\mathrm{Y}_{n+1}+\gamma^2\mathrm{Z}_{n+1}.
\end{aligned}
\]

Let us now set
\[
\begin{aligned}
\alpha^3+\mathrm{Q}_2\alpha^2+\mathrm{Q}_1\alpha+\mathrm{Q}_0&=\mathrm{A},\\
3\alpha^2+2\mathrm{Q}_2\alpha+\mathrm{Q}_1&=\mathrm{B},\\
\gamma^3+\mathrm{Q}_2\gamma^2+\mathrm{Q}_1\gamma+\mathrm{Q}_0&=\mathrm{C}.
\end{aligned}
\]
We get
\[
\begin{aligned}
\mathrm{X}_{n+1}&=\left(1+\frac{1}{n}\right)\alpha \mathrm{X}_n+\mathrm{A}',\\
\mathrm{Y}_{n+1}&=\alpha \mathrm{Y}_n+\mathrm{B}',\\
\mathrm{Z}_{n+1}&=\gamma \mathrm{Z}_n+\mathrm{C}',
\end{aligned}
\]
where $\mathrm{A}'$, $\mathrm{B}'$, and $\mathrm{C}'$ are linear functions of $\mathrm{A}$, $\mathrm{B}$, and $\mathrm{C}$, with coefficients that depend on $\mathrm{X}_n$, $\mathrm{Y}_n$, $\mathrm{Z}_n$. $\mathrm{A}$, $\mathrm{B}$, and $\mathrm{C}$ tend to zero as $n$ increases indefinitely, and we would see, as before, that in general the same is true of $\mathrm{A}'$, $\mathrm{B}'$, and $\mathrm{C}'$. It follows that, \emph{in general},
\[
\lim\frac{\mathrm{Y}_n}{\mathrm{X}_n}=\lim\frac{\mathrm{Z}_n}{\mathrm{Y}_n}=0,\qquad
\lim\frac{u_{n+1}}{u_n}=\alpha.
\]

Here is a property that still holds even when equation (2) admits roots of the same modulus and that therefore allows no exceptions.

Let $a$ be a quantity whose modulus is greater than that of every root of equation (2). The expression $\dfrac{u_n}{a^n}$ tends to zero as $n$ increases indefinitely.

The proof would be the same as for the corresponding property of differential equations, proved at the end of the preceding section.

\Unit{lin3}
\begin{headc}
III. --- Laplace transformation.
\end{headc}

Let us now return to differential equations. We saw in section I that if we consider the general integral $y$ of the equation
\[
\tag{1}
\sum \mathrm{P}_k\frac{d^ky}{dx^k}=0,
\]
\Folio{242}%
studied in that section, the logarithmic derivative
\[
\frac{1}{y}\frac{dy}{dx}
\]
tends to a certain limit $\alpha$, but we could not conclude \emph{immediately} that $ye^{-\alpha x}$ tends to a finite, definite limit. Yet this is what happens \emph{in general}. To prove it, though, we will have to use the Laplace transformation.

Here is how this transformation works. We set
\[
y=\int v e^{zx}\,dz,
\]
where $v$ is a function of $z$ that remains to be determined and the integral is taken along a suitably chosen imaginary path. Integration by parts gives
\[
xy=\int vx e^{zx}\,dz=[v e^{zx}]-\int\frac{dv}{dz} e^{zx}\,dz.
\]
We will have to choose the path of integration so that the boundary term from this integration by parts vanishes, while the integral $y$ itself does not.

Next we have
\[
x^2y=-\int\frac{dv}{dz}x e^{zx}\,dz
=-\left[\frac{dv}{dz}e^{zx}\right]+\int\frac{d^2v}{dz^2}e^{zx}\,dz,
\]
or, if we assume that the boundary term is zero,
\[
x^2y=\int\frac{d^2v}{dz^2}e^{zx}\,dz.
\]
And so on. We will have
\[
x^iy=(-1)^i\int\frac{d^iv}{dz^i}e^{zx}\,dz
\qquad (i=0,1,2,\ldots,p),
\]
provided we have chosen the path of integration so that the boundary terms from the successive integrations by parts vanish, that is,
\[
\left[\frac{d^iv}{dz^i}e^{zx}\right]=0
\qquad (i=0,1,2,\ldots,p-1).
\]
Likewise, we will have
\[
x^i\frac{d^ky}{dx^k}=(-1)^i\int\frac{d^i(vz^k)}{dz^i}e^{zx}\,dz,
\]
\Folio{243}%
provided that the boundary terms
\[
\left[\frac{d^iv}{dz^i}z^ke^{zx}\right]
\]
vanish at both limits of integration.

If we write equation (1) in the form
\[
\sum \mathrm{C}_{ik}x^i\frac{d^ky}{dx^k}=0
\qquad
\left(\begin{array}{l}
i=0,1,2,\ldots,p\\
k=0,1,2,\ldots,n
\end{array}\right),
\]
the transformed equation becomes
\[
\tag{3}
\sum \mathrm{C}_{ik}(-1)^i\frac{d^i(vz^k)}{dz^i}=0.
\]

To find the singular points of this equation (3), we need only set the coefficient of $\dfrac{d^pv}{dz^p}$ equal to zero. This gives the equation
\[
\sum \mathrm{C}_{pk}z^k=0,
\]
or, returning to the notation of section I,
\[
\tag{2}
\sum \mathrm{A}_kz^k=0,
\]
which is equation (2) of that section.

We should add to these singular points the point $\infty$, where the integrals are \emph{irregular} for equation (3) as for equation (1). If equation (2) has no multiple root, as we will first suppose, the coefficient of $\dfrac{d^pv}{dz^p}$ vanishes only to the first order at each of the singular points. It follows that at each of these points the determining equation has $(p-1)$ roots equal to $0$, $1$, $2$, $\ldots$, $p-2$, with the $p$\textsuperscript{th} arbitrary. They are therefore \emph{regular} singular points.

We must now choose the path of integration to meet the conditions we have set ourselves. We must choose the two limits of the path so that at each we have
\[
\frac{d^iv}{dz^i}z^ke^{zx}=0
\qquad
\left(\begin{array}{l}
i=0,1,2,\ldots,p-1\\
k=0,1,2,\ldots,n
\end{array}\right).
\]
If one of these limits is at a finite distance, we must have
\[
\frac{d^iv}{dz^i}=0
\qquad (i=0,1,2,\ldots,p-1),
\]
\Folio{244}%
without the integral $v$ being identically zero. \emph{This limit must therefore be a singular point.} This condition, moreover, is insufficient. At this singular point, where, as we have seen, $(p-1)$ of the roots of the determining equation have the values $0$, $1$, $2$, $\ldots$, $p-2$, the $p$\textsuperscript{th} root of the equation must also be greater than $(p-1)$, and the integral $v$ must in addition be suitably chosen.

Now suppose one of the limits is at infinity. We must have
\[
\lim\frac{d^iv}{dz^i}e^{zx}=0,
\]
and first of all
\[
\lim ve^{zx}=0.
\]
This is the time to use the proposition proved at the end of section I. Let us form the equation that plays the same role for equation (3) as equation (2) does for equation (1). It reads
\[
\tag{4}
\sum \mathrm{C}_{in}(-1)^ix^i=0,
\]
if we call the indeterminate in this equation $x$.

The equation that gives the singular points of equation (1), on the other hand, reads
\[
\sum \mathrm{C}_{in}x^i=0.
\]
Thus if $\alpha_1$, $\alpha_2$, $\ldots$, $\alpha_q$ are the distinct singular points of equation (1), the $q$ distinct roots of equation (4) are $-\alpha_1$, $-\alpha_2$, $\ldots$, $-\alpha_q$. Applying the principles of section I, we see from this that
\[
\lim ve^{zx}=0,
\]
if $z$ is real and positive and if, writing $\mathrm{R}(u)$ for the real part of an imaginary quantity $u$, we have
\[
\mathrm{R}(x)<\mathrm{R}(\alpha_1),\qquad
\mathrm{R}(x)<\mathrm{R}(\alpha_2),\qquad
\ldots,\qquad
\mathrm{R}(x)<\mathrm{R}(\alpha_q).
\]
Now if $z$ is imaginary, and if we have
\[
\begin{gathered}
\arg z=\lambda,\\
\mathrm{R}(xe^{-i\lambda})<\mathrm{R}(\alpha_1e^{-i\lambda}),\quad
\mathrm{R}(xe^{-i\lambda})<\mathrm{R}(\alpha_2e^{-i\lambda}),\quad
\ldots,\quad
\mathrm{R}(xe^{-i\lambda})<\mathrm{R}(\alpha_qe^{-i\lambda}),
\end{gathered}
\]
the product $ve^{zx}$ will tend to zero as $z$ increases indefinitely with argument $\lambda$. It is also clear that the same will hold for the various expressions
\[
\frac{d^iv}{dz^i}z^ke^{zx}.
\]

\Folio{245}%
The assumptions (5) thus suffice for the path of integration to meet the conditions we have set ourselves.

We may also note that if the point $x$ is outside the convex polygon that has some of the points $\alpha$ as vertices and leaves all the others inside, we can always find a value of $\lambda$ satisfying inequalities (5).

So suppose the point $x$ is outside this polygon, which I will call $\mathrm{P}$. Here is the path of integration we will have the point $z$ follow. We will start at infinity with an argument satisfying inequalities (5), and after tracing a certain path we will return to infinity with either the same argument or a different one that also satisfies these same inequalities. The path we have thus traced must of course enclose a certain number of singular points [that is, roots of equation (2)], for otherwise the integral
\[
y=\int v e^{zx}\,dz
\]
would be identically zero.

We may suppose that this path encloses \emph{only one} singular point. Indeed, a contour enclosing, for example, the singular points $a_1$ and $a_2$ can always be split into two others, the first enclosing only the point $a_1$, and the second only the point $a_2$. So the integrals we would get by considering contours that enclose several singular points would only be linear combinations of those we are about to consider, which are generated by contours enclosing only one singular point.

Let $a$ be the singular point enclosed, which we will first suppose is a \emph{simple} root of equation (2). Its determining equation, of degree $p$, has, as we have seen, $(p-1)$ roots equal to $0$, $1$, $2$, $\ldots$, $p-2$, with the $p$\textsuperscript{th} equal to $\mu$ and different from $(p-1)$.

It follows that the point $a$ \emph{is not a singular point} for $p-1$ \emph{linearly independent} integrals of equation (3) and that the $p$\textsuperscript{th} integral is given by
\[
v_p=(z-a)^\mu\Phi(z),
\]
with $\Phi(z)$ holomorphic in a neighborhood of the point $a$. The general integral is therefore
\[
v=\mathrm{A}(z-a)^\mu\Phi(z)+\psi(z)=\mathrm{A}v_p+\psi(z),
\]
\Folio{246}%
with $\psi(z)$ holomorphic in a neighborhood of the point $a$. We then have
\[
\int\psi(z)e^{zx}\,dz=0,
\]
so
\[
y=\int v e^{zx}\,dz=\mathrm{A}\int v_p e^{zx}\,dz.
\]

Thus, if we disregard the constant factor $\mathrm{A}$, the integral $y$ is independent of the choice of the integral $v$.

What happens now if $a$ is a double root of equation (2)?

In that case the general integral reads
\[
v=\mathrm{A}v_p+\mathrm{B}v_{p-1}+\psi(z),
\]
with $\mathrm{A}$ and $\mathrm{B}$ two arbitrary constants, $\Phi(z)$ holomorphic in a neighborhood of the point $a$, and $v_p$ and $v_{p-1}$ two particular integrals. We then get
\[
y=\int v e^{zx}\,dz=\mathrm{A}\int v_p e^{zx}\,dz+\mathrm{B}\int v_{p-1}e^{zx}\,dz.
\]

Thus, whatever choice we make for the integral $v$, we can never get more than two linearly independent integrals for $y$.

Likewise if $a$ is a multiple root of higher order.

Thus to each simple root of equation (2) there corresponds one integral of equation (1), and to each multiple root of order $m$ there correspond $m$ integrals of that same equation. In this way we get $n$ integrals of equation (1) in all, and since this equation is of order $n$, we have its general integral. True, we would still have to prove that these $n$ integrals are linearly independent, but that will follow from several propositions we will establish later.

So far we have examined only the case in which both limits of integration are infinite. From what precedes, it is easy to foresee that the integrals we get by supposing one or both limits finite will only be linear combinations of the ones we already know.

Let us consider again a point $a$ that is a simple root of (2), and let
\[
0,\quad 1,\quad 2,\quad \ldots,\quad p-2,\quad \mu
\]
be the roots of the corresponding determining equation. Let
\[
v_p=(z-a)^\mu\Phi(z)
\]
\Folio{247}%
be an integral of (3), where $\Phi(z)$ is holomorphic in a neighborhood of the point $a$. Let
\[
y_1=\int v_p e^{zx}\,dz
\]
be the corresponding integral of (1), the quadrature being carried out along the contour defined above, which encloses the singular point $z=a$.

Let us now consider the integral
\[
y_2=\int_a^\infty v_p e^{zx}\,dz.
\]

We will assume, as we always can, that the path of integration stays inside the contour along which we took the integral $y$. If
\[
\mu>p-1,
\]
the integral $y_2$ will be finite and will be one of the integrals of equation (1), as we saw above. But it is easy to see that we will have
\[
y_1=y_2(1-e^{2i\pi\mu}).
\]

Thus the two integrals $y_1$ and $y_2$ differ only by a constant factor. It follows at the same time that the integral $y_2$ is an integral of equation (1) whenever it is finite, that is, whenever
\[
\mu>-1.
\]

Let $a_1$, $a_2$, $\ldots$, $a_n$ be the roots of equation (2), which we will suppose are all simple. Let
\[
0,\quad 1,\quad 2,\quad \ldots,\quad p-2,\quad \mu_i
\]
be the roots of the determining equation for the singular point $a_i$. There will always be an integral of the form
\[
\mathrm{V}_i=(z-a_i)^{\mu_i}\Phi_i(z),
\]
where $\Phi_i(z)$ is holomorphic in a neighborhood of the point $a_i$. From this we conclude that there is an integral of equation (1),
\[
\mathrm{Y}_i=\int_{a_i}^\infty \mathrm{V}_i e^{zx}\,dz,
\]
provided that
\[
\mu_i>-1.
\]

Let us first suppose, then, that all the $\mu$ are greater than $-1$, so
\Folio{248}%
that the $n$ integrals $\mathrm{Y}_i$ exist. Or better still, let us first suppose that all the $\mu$ are greater than $(p-1)$.

Let us join an arbitrary point $b$ to each of the singular points $a_1$, $a_2$, $\ldots$, $a_n$ by paths $l_1$, $l_2$, $\ldots$, $l_n$. Let $c_{ik}$ be the value at the point $b$ of the $k$\textsuperscript{th} derivative of $\mathrm{V}_i$ when the variable goes from the point $a_i$ to the point $b$ along the path $l_i$.

Let us now set
\[
\mathrm{T}_i=\int_{a_i}^b \mathrm{V}_i e^{zx}\,dz,
\]
the integral being taken, of course, along $l_i$.

Applying integration by parts to the integral $\mathrm{T}_i$, we get
\[
\tag{6}
\begin{aligned}
x^m\mathrm{T}_i&=x^{m-1}e^{bx}c_{i0}-x^{m-2}e^{bx}c_{i1}+x^{m-3}e^{bx}c_{i2}\\
&\qquad \pm\ldots\pm e^{bx}c_{i,m-1}\mp\int\frac{d^m\mathrm{V}_i}{dz^m}e^{zx}\,dz.
\end{aligned}
\]

Now let $d_{i.k.q}$ be the value at the point $b$ of the $k$\textsuperscript{th} derivative of $\mathrm{V}_i z^q$. Likewise, we get
\[
\tag{7}
x^m\frac{d^q\mathrm{T}_i}{dx^q}
=x^{m-1}e^{bx}d_{i.0.q}-x^{m-2}e^{bx}d_{i.1.q}+\cdots
\mp\int\frac{d^m(\mathrm{V}_i z^q)}{dz^m}e^{zx}\,dz.
\]

Moreover, it is clear that the $d_{i.k.q}$ can be expressed very simply in terms of $b$ and the $c_{i.k}$.

It follows from what precedes that if we substitute $\mathrm{T}_i$ for $y$ in equation (1), the result of the substitution will be
\[
\tag{8}
\Delta(\mathrm{T}_i)=g_{i.p-1}x^{p-1}e^{bx}+g_{i.p-2}x^{p-2}e^{bx}
+\cdots+g_{i.0}e^{bx},
\]
where the coefficients $g_{i.k}$ are easy to calculate in terms of the $c_{i.k}$. If $n$ is greater than $p$, we can find $n$ numbers
\[
h_1,\quad h_2,\quad \ldots,\quad h_n
\]
satisfying the following conditions:
\[
\tag{9}
\sideset{}{_i}\sum_{1}^{n}h_i g_{i.k}=0
\qquad (k=0,1,2,\ldots,p-1).
\]
The number of linearly independent solutions of equations (9) will thus be $(n-p)$.

We will then have
\[
\Delta(\sum h_i \mathrm{T}_i)=0,
\]
which means that $\sum h_i \mathrm{T}_i$ is an integral of equation (1). It is an
\Folio{249}%
integral taken along a complex path that nevertheless stays at a finite distance.

There are always $(n-p)$ linearly independent integrals of this kind. These integrals differ essentially from those with an infinite limit. The latter are valid only when the point $x$ is outside the polygon $\mathrm{P}$, as we saw above. By contrast, integrals such as $\sum h_i \mathrm{T}_i$, that is, integrals taken along a contour at a finite distance, are valid \emph{whatever $x$ may be}. Moreover, they are holomorphic throughout the plane.

Let us set
\[
\mathrm{U}_i=\int_b^\infty \mathrm{V}_i e^{zx}\,dz,
\]
so
\[
\mathrm{Y}_i=\mathrm{T}_i+\mathrm{U}_i.
\]

Moreover, equations (9) can be replaced by the following simpler equations
\[
\sum h_i c_{ik}=0.
\]

To see this, we need only find the expression for the coefficients $g_{ik}$ in terms of the $c_{ik}$. But from the equations thus transformed, we easily deduce the following identity:
\[
\sum h_i \mathrm{V}_i=0,
\]
which holds whatever $z$ may be. Consequently, we have
\[
\sum h_i \mathrm{U}_i=0,\qquad \sum h_i \mathrm{T}_i=\sum h_i \mathrm{Y}_i.
\]

These relations first show that the new integral $\sum h_i \mathrm{T}_i$ is not linearly independent of the integrals $\mathrm{Y}_i$ we already know. They show next that, even when the $\mu$ are not all greater than $(p-1)$, the expression $\sum h_i \mathrm{T}_i$ remains an integral of equation (1) provided that the $\mathrm{T}_i$ and the $\mathrm{Y}_i$ are finite, that is, provided that all the $\mu$ are greater than $-1$.

Finally, what happens if the $\mu$ are not all greater than $-1$? The difficulty is easy to get around. Starting at the point $b$, let us trace a closed contour that returns to the point $b$ after enclosing the singular point $a_i$. Let us do the same for each of the singular points. We will thus have $n$ closed contours $l_1$, $l_2$, $\ldots$, $l_n$. Let us call $\mathrm{T}_i$ the integral
\[
\int \mathrm{V}_i e^{zx}\,dz,
\]
\Folio{250}%
taken along the contour $l_i$, or, which comes to the same thing, the integral
\[
\int v e^{zx}\,dz
\]
along the same contour, where $v$ denotes \emph{any} integral of equation (3). Let us call $c_{ik}$ the amount by which the $k$\textsuperscript{th} derivative of $\mathrm{V}_i$ increases as we trace the contour $l_i$, starting from the point $b$ as the initial value and returning to the point $b$ as the final value. Likewise, let us call $d_{i.k.q}$ the amount by which the $k$\textsuperscript{th} derivative of $\mathrm{V}_i z^q$ increases under the same circumstances.

With this notation, equations (6), (7), and (8) will still hold. Consequently, if we have $n$ numbers $h_i$ satisfying the equations
\[
\tag{10}
\sum h_i c_{i,k}=0,
\]
the expression $\sum h_i \mathrm{T}_i$ will be an integral of equation (1). Moreover, this expression has the remarkable property of being holomorphic throughout the plane.

Now equations (10) admit $(n-p)$ linearly independent solutions.

Therefore, \emph{if $n>p$, equation (1) will have $(n-p)$ integrals holomorphic throughout the plane.}

This theorem can also be proved directly.

I will say no more about this Laplace transformation, which, as is well known, lets us integrate equation (1) when $p=1$.

\Unit{lin4}
\begin{headc}
IV. --- A closer study of irregular integrals.
\end{headc}

We will now use the preceding expressions for the integrals of equation (1) to study, more precisely and in greater depth than we could in Section I, how they behave as $x$ increases indefinitely.

Let us first prove the following result. The integral
\[
\mathrm{J}=\int ve^{zx}\,dz
\]
(if $x$ is positive and very large, if $|v|$ always stays below a certain quantity $\mathrm{M}$, and if the path of integration always stays to the left of the imaginary axis) will tend to zero as $x$ increases indefinitely.

Indeed, let $\mathrm{L}$ be the total length of the path of integration and $-\xi$ the greatest
\Folio{251}%
value of the real part of $z$, so that along the path of integration we have
\[
\mathrm{R}(z)\leqq-\xi.
\]

Then we have
\[
\int |dz|=\mathrm{L},\qquad |e^{zx}|\leqq e^{-\xi x},
\]
which finally gives
\[
|\mathrm{J}|\leqq \mathrm{ML} e^{-\xi x},
\]
and
\[
\lim \mathrm{J}=0\qquad \text{for }x=\infty.
\]
\begin{flushright}Q. E. D.\end{flushright}

Let us now turn to the case where the path of integration, always keeping to the left of the straight line
\[
\mathrm{R}(z)=-\xi,
\]
extends to infinity at one end. We will also suppose that, as $z$ increases indefinitely along the path of integration, we can find a number $\lambda$ such that
\[
\lim ve^{\lambda z}=0.
\]

As Section I shows, this is always possible for the functions $v$ we have to consider.

Let us make one more assumption about the path of integration. We will suppose that it consists of an arc of a curve lying at a finite distance, followed by a portion of a straight line extending to infinity. In all the cases we have already considered or will have to consider later, nothing prevents us from making this assumption. Under these conditions, we can find a number $\mu$ such that the integral
\[
\int |e^{\mu z}\,dz|
\]
is equal to a finite quantity $\mathrm{L}$. We can also find a number $\mathrm{M}$ such that we always have
\[
|ve^{\lambda z}|<\mathrm{M}.
\]
We can always take $\lambda$ and $\mu$ to be real. We then have
\[
\mathrm{J}=\int ve^{\lambda z}\cdot e^{z(x-\lambda-\mu)}\cdot e^{\mu z}\,dz,
\]
which gives
\[
|\mathrm{J}|<\mathrm{LM} e^{-\xi(x-\lambda-\mu)},
\]
as $x$ increases indefinitely. Hence
\[
\lim \mathrm{J}=0.
\]
\begin{flushright}Q. E. D.\end{flushright}

\Folio{252}%
In the same way, we could easily see that $x^m\mathrm{J}$ still tends to zero, however large the exponent $m$ may be.

We will now study the following integral
\[
\mathrm{J}=\int_0^a ve^{zx}\,dz.
\]
The upper limit of integration can be a finite quantity $a$ or can be infinite, but the path of integration will always stay to the left of the imaginary axis. The function $v$ will satisfy the same conditions as above. I will also suppose that in a neighborhood of the point zero the function $v$ can be expanded in a series of the following form
\[
\tag{1}
\mathrm{A}_0z^\alpha+\mathrm{A}_1z^{\alpha+1}+\mathrm{A}_2z^{\alpha+2}+\cdots,
\]
where $\alpha$ is arbitrary.

I say that under these conditions
\[
x^{\alpha+1}\mathrm{J}\quad\text{tends to }\quad -\Gamma(\alpha+1)\mathrm{A}_0
\]
as $x$ increases indefinitely.

Indeed, we can always assume
\[
|\mathrm{A}_n|<\mu\rho^n,
\]
with $\mu$ and $\rho$ suitably chosen so that the radius of the circle of convergence of series (1) is equal to $\frac{1}{\rho}$.

We can split the path of integration into two parts, the first inside a circle drawn with the point zero as center and $r$ as radius ($r\rho<1$), the second outside this circle. We then have
\[
\mathrm{J}=\mathrm{K}+\mathrm{H},
\]
where $\mathrm{K}$ and $\mathrm{H}$ are the two parts of the integral corresponding to the two parts of the path of integration. From the preceding result we have
\[
\lim x^{\alpha+1}\mathrm{H}=0.
\]
It remains to find the limit of $x^{\alpha+1}\mathrm{K}$.

We can write
\[
v=\mathrm{A}_0z^\alpha+\mathrm{A}_1z^{\alpha+1}+\cdots+\mathrm{A}_mz^{\alpha+m}+\mathrm{R}_m,
\]
where $\mathrm{R}_m$ is the remainder of series (1). We then have
\[
\tag{2}
\begin{aligned}
\mathrm{K}={}&\mathrm{A}_0\int z^\alpha e^{zx}\,dz+\mathrm{A}_1\int z^{\alpha+1}e^{zx}\,dz+\cdots\\
&+\mathrm{A}_m\int z^{\alpha+m}e^{zx}\,dz+\int \mathrm{R}_m e^{zx}\,dz,
\end{aligned}
\]
\Folio{253}%
with the integrals taken along the first part of the path of integration. We have
\[
|\mathrm{R}_m|<\frac{\mu(r\rho)^{m+1}r^\alpha}{1-r\rho},\qquad |e^{zx}|<1.
\]
So if $l$ is the length of the first part of the path of integration, we get
\[
\left|\int \mathrm{R}_m e^{zx}\,dz\right|<\frac{l\mu(r\rho)^{m+1}r^\alpha}{1-r\rho}.
\]

We can always take $m$ large enough to make the right-hand side of this inequality as small as we like. But we can go further still. Suppose, as we always can, that the first part of the path of integration is straight and, to make things still more definite, that it reduces to the line segment $0$, $-r$. Then
\[
\left|x^{\alpha+1}\int_0^{-r} z^\alpha e^{zx}\,dz\right|
<\left|x^{\alpha+1}\int_0^{-\infty} z^\alpha e^{zx}\,dz\right|
=\Gamma(\alpha+1),
\]
or
\[
x^{\alpha+1}\int_0^{-r}|z^\alpha e^{zx}\,dz|<\Gamma(\alpha+1),
\]
or finally
\[
\left|x^{\alpha+1}\int \mathrm{R}_m e^{zx}\,dz\right|
<\frac{\Gamma(\alpha+1)\mu(r\rho)^{m+1}}{1-r\rho}.
\]
Since $r\rho$ is less than $1$, we can take $m$ large enough, whatever $x$ may be, to make the right-hand side of this inequality less than $\frac{\varepsilon}{r}$, where $r$ is independent of $x$.

The number $m$ is now fixed, and we will vary $x$. The $q$\textsuperscript{th} term on the right-hand side of expression (2) is
\[
\mathrm{T}_q=\mathrm{A}_q\int_0^{-r}z^{\alpha+q}e^{zx}\,dz.
\]
Let us find the limit of $\mathrm{T}_qx^{a+1}$. To do so, put
\[
\mathrm{U}_q=\mathrm{A}_q\int_{-r}^{-\infty}z^{\alpha+q}e^{zx}\,dz;
\]
we have
\[
\lim x^{\alpha+1}\mathrm{U}_q=0,
\]
and hence
\[
\begin{aligned}
\lim x^{\alpha+1}\mathrm{T}_q&=\lim x^{\alpha+1}\mathrm{A}_q\int_0^{-\infty}z^{\alpha+q}e^{zx}\,dz\\
&=\lim\frac{-\Gamma(\alpha+q+1)\mathrm{A}_q}{x^q}.
\end{aligned}
\]
This limit is zero if $q$ is positive and $-\Gamma(\alpha+1)\mathrm{A}_0$ if $q$ is zero. So
\Folio{254}%
if we multiply each of the first $m$ terms on the right-hand side of (2) by $x^{\alpha+1}$, the first of the resulting products will have limit $-\mathrm{A}_0\Gamma(\alpha+1)$, and the others zero. Now we can always take $x$ large enough for each of these products to differ from its limit by less than
\[
\frac{\varepsilon}{2m}.
\]
We will then have
\[
|x^{\alpha+1}\mathrm{K}+\mathrm{A}_0\Gamma(\alpha+1)|<\varepsilon,
\]
and hence
\[
\lim x^{\alpha+1}\mathrm{J}=\lim x^{a+1}\mathrm{K}=-\mathrm{A}_0\Gamma(\alpha+1).
\]
\begin{flushright}Q. E. D.\end{flushright}

Finally, we will consider the following integral
\[
\mathrm{J}=\int ve^{zx}\,dz,
\]
taken along a contour that encloses the point zero.

I will suppose that inside this contour the function $v$ is holomorphic everywhere except at the point zero, and that near this point the same function can be put in the form (1). Notice that in this expression (1) we no longer have to assume $\alpha>-1$, as we had to in the preceding example.

We will let $x$ increase indefinitely through positive real values. We can therefore suppose that the contour of integration is made up as follows.

1\textsuperscript{o} A portion of a straight line $\mathrm{AB}$ coming from infinity and ending at a certain point $\mathrm{B}$.

2\textsuperscript{o} An arbitrary arc of a curve $\mathrm{BC}$ going from the point $\mathrm{B}$ to the point $\mathrm{C}=-r$, where $r$ is a very small positive quantity. These first two portions of the contour lie wholly to the left of the imaginary axis.

3\textsuperscript{o} A circle drawn with the point zero as center and $r$ as radius, starting at the point $\mathrm{C}$ and ending at the point $\mathrm{C}$.

4\textsuperscript{o} and 5\textsuperscript{o} The arc $\mathrm{CB}$ and the straight line $\mathrm{BA}$, traversed in the reverse direction.

We will then put
\[
\mathrm{J}=\mathrm{H}+\mathrm{K}+\mathrm{H}',
\]
where $\mathrm{H}$ refers to the portion $\mathrm{ABC}$ of the contour, $\mathrm{H}'$ to the portion $\mathrm{CBA}$, and $\mathrm{K}$ to the little circle of radius $r$.

The preceding result then gives
\[
\lim x^{\alpha+1}\mathrm{J}=\lim x^{\alpha+1}\mathrm{K}.
\]

\Folio{255}%
On the other hand, we have
\[
\begin{aligned}
x^{\alpha+1}\mathrm{K}={}&\mathrm{A}_0x^{\alpha+1}\int z^\alpha e^{zx}\,dz+\cdots
+\mathrm{A}_mx^{\alpha+1}\int z^{\alpha+m}e^{zx}\,dz\\
&+\int \mathrm{R}_m x^{\alpha+1}e^{zx}\,dz.
\end{aligned}
\]
We can always take $m$ large enough that $\alpha+m$ is positive. In that case the integral
\[
\int \mathrm{R}_m x^{\alpha+1}e^{zx}\,dz,
\]
taken along the circle of radius $r$, is equal to
\[
(1-e^{2i\pi\alpha})\int_0^{-r}\mathrm{R}_m x^{\alpha+1}e^{zx}\,dz.
\]
It is therefore less in absolute value than
\[
|1-e^{2i\pi\alpha}|\frac{\Gamma(\alpha+1)\mu(r\rho)^{m+1}}{1-r\rho},
\]
and tends uniformly to zero as $m$ increases indefinitely, whatever $x$ may be.

Similarly, we have
\[
\begin{gathered}
\lim x^{\alpha+1}\int z^{\alpha+q}e^{zx}\,dz=0\qquad (q>0),\\
\lim x^{\alpha+1}\int z^\alpha e^{zx}\,dz=-(1-e^{2i\pi\alpha})\Gamma(\alpha+1).
\end{gathered}
\]
From this, by the same reasoning as above, we get
\[
\lim x^{\alpha+1}\mathrm{J}=\lim x^{\alpha+1}\mathrm{K}=(e^{2i\pi\alpha}-1)\mathrm{A}_0\Gamma(\alpha+1).
\]
\begin{flushright}Q. E. D.\end{flushright}

The right-hand side takes the indeterminate form $0\times\infty$ when $\alpha$ is a negative integer. But in this case it is easy to see that the function under the $\int$ sign is meromorphic inside the contour of integration. So we have
\[
\mathrm{J}=2i\pi\left[\mathrm{A}_0\frac{x^{-\alpha-1}}{(-\alpha-1)!}
+\mathrm{A}_1\frac{x^{-\alpha-2}}{(-\alpha-2)!}+\cdots+\mathrm{A}_{-\alpha-2}x+\mathrm{A}_{-\alpha-1}\right].
\]

To pass to the case where the singular point enclosed by the contour of integration is an arbitrary point $a$ instead of zero, we need only change $z$ to $z+a$. To pass to the case where $x$ increases indefinitely with argument $\lambda$ instead of through positive real values, we need only change $x$ to $xe^{i\lambda}$ at the same time as we change $z$ to $ze^{-i\lambda}$. The results follow immediately from those stated above.

\Folio{256}%
It is easy to see how we can apply what precedes to the integrals of equation (1). Let
\[
a_1,\quad a_2,\quad \ldots,\quad a_n
\]
be the $n$ roots of the determining equation for the singular point $a_i$\Slp{h256a}, and let $v_i$ be the integral that can be put in the form
\[
(z-a_i)^{\mu_i}\Phi_i(z),
\]
where $\Phi_i$ is holomorphic near the point $a_i$.

We will let $x$ tend to $\infty$ with argument $\lambda$. Now let $l_i$ be a path of integration with both endpoints at infinity, enclosing the singular point $a_i$. We will suppose that as $z$ tends to infinity along this contour, its argument tends to a limit $\lambda'$ such that
\[
\frac{\pi}{2}<\lambda+\lambda'<\frac{3\pi}{2},
\]
for example, to $\pi-\lambda$.

Finally, let
\[
y_i=\int v_i e^{zx}\,dz,
\]
with the integral taken along the path $l_i$.

To specify the contour $l_i$ completely, we will make it up of 1\textsuperscript{o} the straight line $a_i+\mathrm{R}e^{i(\pi-\lambda)}$, $a_i+\varepsilon e^{i(\pi-\lambda)}$, where $\mathrm{R}$ and $\varepsilon$ are quantities, the first infinitely large and the second infinitely small, 2\textsuperscript{o} a full circle drawn with the point $a_i$ as center and $\varepsilon$ as radius, and 3\textsuperscript{o} the straight line $a_i+\varepsilon e^{i(\pi-\lambda)}$, $a_i+\mathrm{R}e^{i(\pi-\lambda)}$, traversed in the reverse direction. This contour can also be replaced by any equivalent contour.

Under these conditions, as $x$ increases indefinitely with argument $\lambda$, the integral $y_i$ will behave like
\[
e^{a_i x}x^{-\mu_i-1},
\]
that is, the ratio
\[
y_i e^{-a_i x}x^{\mu_i+1}
\]
will tend to a finite and definite limit.

Such is the result the Laplace transformation gives us, more complete than the one we reached in Section I.

Notice first the important part played in this result by the argument $\lambda$ with which $x$ increases indefinitely. We can conclude that the integrals of equation (1) behave differently depending on how $x$ tends to infinity.

\Folio{257}%
Another important consequence is that the $n$ integrals
\[
y_1,\quad y_2,\quad \ldots,\quad y_n
\]
are linearly independent.

Indeed, let $x$ increase through positive real values, and suppose that the $n$ quantities
\[
a_1,\quad a_2,\quad \ldots,\quad a_n
\]
are arranged in order of increasing real part. (We can always suppose that no two of these quantities have the same real part, since otherwise we would let $x$ increase indefinitely with an argument other than zero.)

Let
\[
\mathrm{A}_i=\lim e^{-a_i x}x^{\mu_i+1}y_i
\qquad (\mathrm{A}_i\ \text{different from zero }).
\]
Suppose there is a linear identity among our $n$ integrals
\[
\tag{3}
\mathrm{C}_1y_1+\mathrm{C}_2y_2+\cdots+\mathrm{C}_ny_n=0.
\]
Let us multiply the identity by
\[
e^{-a_n x}x^{\mu_n+1},
\]
and let $x$ increase indefinitely. In the limit the identity becomes
\[
\mathrm{C}_n\mathrm{A}_n=0,\qquad \text{hence }\qquad \mathrm{C}_n=0.
\]

Let us strike out the last term of identity (3), multiply it by
\[
e^{-a_{n-1}x}x^{\mu_{n-1}+1},
\]
and set $x=\infty$. Again we have
\[
\mathrm{C}_{n-1}\mathrm{A}_{n-1}=0,\qquad \text{hence }\qquad \mathrm{C}_{n-1}=0.
\]

Continuing in this way, we could prove, one by one, that the coefficients $\mathrm{C}$ all vanish, which shows that our $n$ integrals are linearly independent. The Laplace transformation therefore leads to the general integral of equation (1).

It is easy to extend this reasoning to the case where equation (2) has multiple roots.

In Section I we saw that if
\[
\mathrm{R}(a_n)>\mathrm{R}(a_{n-1})>\mathrm{R}(a_{n-2})>\cdots>\mathrm{R}(a_1),
\]
there \emph{may} be certain particular integrals whose logarithmic derivative tends to $a_{n-1}$, to $a_{n-2}$, \ldots{} or to $a_1$, instead of tending to $a_n$ as it does for the general integral. The principles of that first section, however,
\Folio{258}%
did not let us assert that these particular integrals actually existed. What we have just said proves that these particular integrals exist.

As an application of what precedes, let us ask the following question.

\emph{Determine whether equation} (1) \emph{admits a polynomial as an integral.}

First, one of the roots of equation (2) must be zero. Let us suppose it is simple. Take, for example,
\[
a_i=0.
\]
Next, the quantity we called $\mu_i$ must be a negative integer. When $\mu_i$ is an integer, there is in general no integral of equation (3) of the form
\[
v_i=(z-a_i)^{\mu_i}\Phi_i(z),
\]
for the singular point $a_i$ is in general a \emph{logarithmic} singular point. If the integral $v$ contains logarithms, the integral
\[
y_i=\int ve^{zx}\,dz,
\]
taken along a contour $l_i$ enclosing the point zero, cannot reduce to a polynomial.

But in certain particular cases the singular point zero is nonlogarithmic, and there is an integral of the form
\[
v_i=z^{\mu_i}\Phi_i(z),
\]
where $\Phi_i$ is holomorphic near the point zero. The function $ve^{zx}$ is then meromorphic inside the contour $l_i$, so the integral $y_i$ reduces to a polynomial.

Thus, for equation (1) to admit a polynomial as an integral, the following conditions are necessary and sufficient.

1\textsuperscript{o} equation (2) must have a zero root.

2\textsuperscript{o} one of the roots of the determining equation for the corresponding singular point of equation (3) must be a negative integer.

3\textsuperscript{o} that singular point must be nonlogarithmic.

We can also check this directly.

\Folio{259}%
\Unit{lin5}
\begin{headc}
V. --- Study of the group of equation (1).
\end{headc}

Everyone knows what is meant by the \emph{group of a linear equation}. When the independent variable traces a closed contour around a singular point, the integrals of the equation undergo a linear substitution, and it is the combination of these substitutions that generates the group of the equation.

We also know that a linear substitution is characterized chiefly by its multipliers, and that the multipliers of the substitution for a singular point can be found immediately when the integrals are regular near that point. Indeed, they follow easily from the determining equation for that point.

Things are different when the singular point is irregular, that is, when the integrals are not regular near that point. To compute the multipliers, we then have only methods of approximation, some faster than others.

This is what happens at one of the singular points of equation (1), namely at the point $x=\infty$. Indeed, this point will in general be \emph{irregular}. For it to be regular, given that the polynomial $\mathrm{P}_n$ has degree $p$, the polynomial $\mathrm{P}_{n-1}$ would have to be of degree at most $(p-1)$, the polynomial $\mathrm{P}_{n-2}$ degree at most $(p-2)$, and so on. In that case all the roots of equation (2) would be zero. Setting aside this very particular case, we have no quick way to find the multipliers of the substitution $\mathrm{S}$ that the integrals of equation (1) undergo when the point $x$ traces a circle of very large radius.

The group of equation (3) is derived from $n$ fundamental substitutions corresponding to the different singular points of this equation, that is, to the different roots of equation (2). If these roots are simple, the corresponding singular points are regular. So we can easily find the multipliers of these fundamental substitutions, but to compute the coefficients of the group itself we have to use methods of approximation.

There is, however, a connection between the group of equation (3) and the substitution $\mathrm{S}$ that I would like to bring out. If we take the group of equation (3) as known, I say that we will know the substitution $\mathrm{S}$ as well.

Here is how we will specify the coefficients of the group of equation (3). Let us consider an arbitrary singular point $a_i$ of this equation. Let
\[
0,\quad 1,\quad 2,\quad \ldots,\quad p-2,\quad \mu_i
\]
\Folio{260}%
be the roots of its determining equation and
\[
v_{i,1},\quad v_{i,2},\quad \ldots,\quad v_{i,p}
\]
the corresponding integrals, so that
\[
\begin{aligned}
v_{ik}&=(z-a_i)^{k-1}\Phi(z)\qquad (k=1,2,\ldots,p-1),\\
v_{ip}&=(z-a_i)^{\mu_i}\Phi(z),
\end{aligned}
\]
where $\Phi(z)$ is holomorphic near the point $a_i$. Let $b_i$ be a point very near the point $a_i$. Let us do the same for each of the singular points and draw $b_ib_j$. When the variable $z$ goes from $b_i$ to $b_j$ along the straight line $b_ib_j$, the integrals $v_{ik}$ will take certain values that can be expressed linearly in terms of the integrals $v_{j.k}$.

In other words, there will be a linear substitution $\mathrm{S}_{ij}$ that changes the integrals $v_{ik}$ into the integrals $v_{jk}$, so that we can write in the usual symbolic notation
\[
v_{jk}=v_{ik}\cdot \mathrm{S}_{ij}.
\]
Knowing the substitutions $\mathrm{S}_{ij}$ is enough to determine the group of equation (3). These are, in fact, the substitutions I called \emph{auxiliary} in my memoir Sur les groupes des équations linéaires (\emph{Acta mathematica}, vol.~4, p.~207, 1884).\footnote{\emph{Œuvres}, vol.~II, p.~300.} Notice that these substitutions are not independent of one another.

It is easy to see that if we know $(n-1)$ of the substitutions $\mathrm{S}_{ij}$ (suitably chosen), we will know all the others (\emph{loc. cit.}, p.~207). To make the notation more symmetric, however, we will keep the $n(n-1)$ substitutions $\mathrm{S}_{ij}$ and $\mathrm{S}_{ji}$.

We will finish defining the integrals $v_{ik}$ by adopting the following convention.

1\textsuperscript{o} if $k=p$, $\Phi(z)$ reduces to $1$ for $z=a_i$.

2\textsuperscript{o} if $k<p$, $\Phi(z)$ reduces to $1$ and its first $(p-1-k)$ derivatives vanish for $z=a_i$.

With that settled, let us first suppose that $x$ is real, positive, and very large. Suppose the straight lines $a_ib_i$, which are very short, are parallel to the real axis and arranged so that
\[
\mathrm{R}(b_i)<\mathrm{R}(a_i).
\]

Let $\mathrm{D}_i$ be a ray parallel to this axis, starting at the point $b_i$ and extending to infinity in the direction of negative real parts. Let $\mathrm{C}_i$ be a circle drawn with
\Folio{261}%
the point $a_i$ as center and $a_ib_i$ as radius. Let $l_i$ be a contour made up of the straight line $\mathrm{D}_i$, the circle $\mathrm{C}_i$, and the straight line $\mathrm{D}_i$ traversed in reverse. Put
\[
y_i=\int v_{ip}e^{zx}\,dz,
\]
with the integral taken along the contour $l_i$.

Now suppose we have an arbitrary path $\mathrm{E}_i$ starting at the point $b_i$ and extending to infinity in such a way that the argument of $z$ tends to the limit $\pi$. Let $\mathrm{L}_i$ be a contour made up of the path $\mathrm{E}_i$, the circle $\mathrm{C}_i$, and the path $\mathrm{E}_i$ traversed in reverse. Let us try to evaluate the integral
\[
\mathrm{J}=\int v_{ip}e^{zx}\,dz,
\]
along the contour $\mathrm{L}_i$.

I can always suppose that the path $\mathrm{E}_i$ has been replaced by an equivalent contour $\mathrm{E}'_i$, that is, such that we can deform $\mathrm{E}_i$ continuously into $\mathrm{E}'_i$ without crossing any singular point. This leaves the value of the integral $\mathrm{J}$ unchanged.

Now we can always find a path $\mathrm{E}'_i$ equivalent to $\mathrm{E}_i$ and constructed as follows. The path will be a broken line whose vertices are points $c_j$ infinitely near various singular points $a_j$. The first of these vertices will be $b_i=c_i$. The next vertex will be $c_j$, infinitely near a singular point $a_j$, but possibly different from $b_j$. Then comes $c_k$, infinitely near a singular point $a_k$, and so on. Finally, the broken line $\mathrm{E}'_i$ will end in a ray starting at the last vertex, parallel to the real axis and directed toward negative real parts.

We can suppose that the contour made up of the broken line $\mathrm{E}'_i$ and the ray $\mathrm{D}_i$ contains no singular points in its interior apart from those infinitely near one of the vertices of $\mathrm{E}'_i$. It is obviously possible to deform this contour continuously until it passes infinitely close to each of the singular points it contains in its interior (and to do so without making it cross any singular point).

Suppose now we study what becomes of the integral $v_{ip}$ as the variable $z$ starts from the point $b_i$ and traces the broken line $\mathrm{E}'_i$. When we reach a vertex $c_j$ of this broken line, infinitely near a singular point $a_j$, and so are in the neighborhood of that singular point, we can express the integral $v_{ip}$ linearly in terms of the $p$ integrals
\[
v_{j.1},\quad v_{j.2},\quad \ldots,\quad v_{j.p},
\]
\Folio{262}%
so that we have
\[
\tag{4}
v_{i.p}=\mathrm{A}^i_{j.1}v_{j.1}+\mathrm{A}^i_{j.2}v_{j.2}+\cdots+\mathrm{A}^i_{j.p}v_{j.p}.
\]
We can take the coefficients $\mathrm{A}^i_{j.k}$ as known, for their values follow immediately from the substitutions $\mathrm{S}_{ij}$, that is, from knowing the group of equation (3).

With that settled, we can decompose the contour $\mathrm{L}_i$ as follows. Let $\lambda_i$ be the contour made up of the broken line $\mathrm{E}'_i$ and the ray $\mathrm{D}_i$. We will replace $\mathrm{L}_i$ by the contour $\lambda_i$, the contour $l_i$, and the contour $\mathrm{C}_i$ traversed in reverse. The whole contour we get is obviously equivalent to $\mathrm{L}_i$.

The integral
\[
\int v_{ip}e^{zx}\,dz,
\]
taken along $l_i$, is simply $y_i$.

If we call $\mathrm{K}$ the same integral taken along $\lambda_i$, we have
\[
\mathrm{J}=\mathrm{K}(1-e^{2i\pi\mu_i})+y_i.
\]
Now if the contour $\lambda_i$ contains a number of singular points
\[
a_j,\quad a_{j'},\quad a_{j''},\quad \ldots,
\]
we can replace it by the corresponding contours
\[
l_j,\quad l_{j'},\quad l_{j''},\quad \ldots.
\]
The integral
\[
\int v_{ip}e^{zx}\,dz,
\]
taken along $l_j$, reduces by relation (4) to
\[
y_j \mathrm{A}^i_{jp},
\]
and so, finally,
\[
\tag{5}
\mathrm{J}=(1-e^{2i\pi\mu_i})\Sigma_j \mathrm{A}^i_{jp}y_j+y_i.
\]
We see that if $\mu_i$ is a negative integer and the point $a_i$ is nonlogarithmic, we are left with
\[
\mathrm{J}=y_i,
\]
whatever the path $\mathrm{L}_i$ may be.

With that settled, let us see what becomes of the integral $y_i$ when $x$ starts from a very large positive real value and returns to it after tracing a circle of very large radius. As $x$ varies in this way, we will have to deform the contour $l_i$ along which the integral $y_i$ is taken. For if
\Folio{263}%
we left this contour as it was, as soon as the argument of $x$ exceeded $\frac{\pi}{2}$ the integral would cease to be finite, since the absolute value of $e^{xz}$ could exceed any given quantity.

Here is how we must deform the contour $l_i$. We keep the circle $\mathrm{C}_i$, but we replace the ray $\mathrm{D}_i$, traversed twice in opposite directions, by an arbitrary line $\mathrm{E}_i$ that starts at the point $b_i$, extends to infinity, and must likewise be traversed twice in opposite directions.

\begin{center}
\hypertarget{poincare-linear-en-fig-1}{{\small Fig. 1.}}\par\nobreak\vskip 3pt 
\begin{tikzpicture}[x=1cm,y=1cm]
  \coordinate (PoincareLinearJoin) at (3.85,2.7);
  \coordinate (PoincareLinearA) at (4.12,2.7);
  \draw (0.10,2.7) -- (PoincareLinearJoin);
  \draw (PoincareLinearA) circle[radius=0.27cm];
  \draw (PoincareLinearJoin) -- (2.59,3.49) -- (5.00,4.46)
    -- (6.51,1.05) -- (3.82,0.07) -- (0,0.07);
  \fill (PoincareLinearA) circle[radius=0.75pt] node[right,inner sep=0.8pt] {\small $a$};
  \fill (2.88,3.47) circle[radius=0.75pt] node[right,inner sep=1pt] {$b$};
  \fill (4.90,4.22) circle[radius=0.75pt] node[below,inner sep=1pt] {$c$};
  \fill (6.26,1.21) circle[radius=0.75pt] node[left,inner sep=1pt] {$d$};
  \fill (3.78,0.26) circle[radius=0.75pt] node[above,inner sep=1pt] {$e$};
  \node[below left,inner sep=1pt] at (PoincareLinearJoin) {$b_i$};
  \node[right,inner sep=2pt] at (4.39,2.7) {$\mathrm{C}_i$};
  \node[below right,inner sep=1pt] at (0.07,2.7) {$\mathrm{D}_i$};
  \node[below right,inner sep=1pt] at (0,0.07) {$\mathrm{F}_i$};
\end{tikzpicture}
\end{center}

We will always arrange for the argument of $x$ at each instant to equal $\pi$ minus the argument that $z$ takes as it recedes indefinitely along the line $\mathrm{E}_i$. Moreover, the line $\mathrm{E}_i$ must come from the ray $\mathrm{D}_i$ by continuous deformation, and must do so without ever crossing any singular point.

When the argument of $x$ has returned to zero after a full circle, the line $\mathrm{E}_i$ (which, as we saw, we can always take to be a broken line $\mathrm{E}'_i$) will take a final form $\mathrm{F}_i$, and the argument of $z$ at infinity on $\mathrm{F}_i$ will equal $\pi$.

Thus in \hyperlink{poincare-linear-en-fig-1}{figure 1}, we have assumed there are $5$ singular points $a$, $b$, $c$, $d$, $e$ and have drawn the circle $\mathrm{C}_i$, the straight line $\mathrm{D}_i$, and the line $\mathrm{F}_i$.

The integral taken along the contour made up of the line $\mathrm{F}_i$, the circle $\mathrm{C}_i$, and the line $\mathrm{F}_i$ traversed in reverse can be computed by the procedure we gave a little earlier. Its value will be
\[
(1-e^{2i\pi\mu_i})\Sigma \mathrm{A}^i_{j.p}y_j+y_i,
\]
with the same notation as at the beginning of this section.

\Folio{264}%
But this integral is simply what $y_i$ becomes after $x$ has traced a very large circle.

We therefore have the final value of $y_i$ expressed linearly in terms of the initial values of the $n$ integrals $y_1$, $y_2$, \ldots, $y_n$. In other words, when we know the group of equation (3), we also know the linear substitution that the integrals of equation (1) undergo when the variable $x$ traces a circle of very large radius. \hfill\mbox{Q. E. D.}

We can also make the following observation. If $\mu_i$ is a negative integer and the point $a_i$ is nonlogarithmic, the final value of $y_i$ is the same as the initial value. The linear substitution we are considering does not alter this integral. We could have foreseen this, since we saw that in this case the integral reduces to a polynomial.

\Unit{lin6}
\begin{headc}
VI. --- Generalization of Sections I and II.
\end{headc}

In Section II we considered the finite difference equation
\[
\tag{1}
\mathrm{P}_k u_{n+k}+\mathrm{P}_{k-1}u_{n+k-1}+\cdots+\mathrm{P}_1u_{n+1}+\mathrm{P}_0u_n=0,
\]
where the coefficients are polynomials of order $p$ in $n$. We saw that the limit of the ratio
\[
\frac{u_{n+1}}{u_n}
\]
was in general the root of greatest modulus of the equation
\[
\tag{2}
\mathrm{A}_k z^k+\mathrm{A}_{k-1}z^{k-1}+\cdots+\mathrm{A}_1z+\mathrm{A}_0=0,
\]
where $\mathrm{A}_i$ denotes the coefficient of $n^p$ in $\mathrm{P}_i$.

We then put
\[
\frac{\mathrm{P}_i}{\mathrm{P}_k}=\mathrm{Q}_i,\qquad \frac{\mathrm{A}_i}{\mathrm{A}_k}=\mathrm{B}_i,
\]
which gives
\[
\mathrm{B}_i=\lim \mathrm{Q}_i\qquad (n=\infty)
\]
and we saw that equations (1) and (2) can be replaced by these equations
\[
\tag{1\textsuperscript{\emph{bis}}}
u_{n+k}+\mathrm{Q}_{k-1}u_{n+k-1}+\cdots+\mathrm{Q}_0u_n=0,
\]
\[
\tag{2\textsuperscript{\emph{bis}}}
z^k+\mathrm{B}_{k-1}z^{k-1}+\cdots+\mathrm{B}_0=0.
\]

We also saw that the result still holds when $\mathrm{Q}_i$, instead of being the quotient of two polynomials of degree $p$ in $n$, is \emph{any} function of $n$ that tends to the limit $\mathrm{B}_i$ as $n$ increases indefinitely.

\Folio{265}%
If one of the quantities $\mathrm{B}_i$ is infinite, we conclude that the ratio $\dfrac{u_{n+1}}{u_n}$ increases indefinitely with $n$. This happens in particular when the polynomial $\mathrm{P}_k$ has lower degree than the polynomials $\mathrm{P}_i$ that follow it.

We must then use the following device.

Put
\[
u_n=(n!)^\mu v_n,
\]
where $\mu$ is a positive real constant to be determined so that $\dfrac{v_{n+1}}{v_n}$ tends to a finite limit.

Equation (1~\emph{bis}) becomes
\[
\begin{aligned}
v_{n+k}&+\frac{\mathrm{Q}_{k-1}}{(n+k)^\mu}v_{n+k-1}\\
&+\frac{\mathrm{Q}_{k-2}}{[(n+k)(n+k-1)]^\mu}v_{n+k-2}+\cdots=0,
\end{aligned}
\]
and we must determine $\mu$ so that for $n=\infty$ the expressions
\[
\tag{3}
\frac{[(n+i)!]^\mu \mathrm{Q}_i}{[(n+k)!]^\mu}
\]
are all finite without all being zero. To do so, we need only consider the degree in $n$ of each of these expressions, that is, the exponent of the power of $n$ by which we must divide it for the quotient to tend to a finite limit as $n$ increases indefinitely. Suppose that the coefficient $\mathrm{P}_i$ of equation (1) is a polynomial of degree $p_i$ in $n$. Then $\mathrm{Q}_i$ has degree $(p_i-p_k)$. Now
\[
\frac{(n+k)!}{(n+i)!}
\]
is a polynomial of order $k-i$ in $n$. So the degree in $n$ of expression (3) is
\[
p_i-p_k-\mu(k-i).
\]
We must therefore give $\mu$ the smallest value that satisfies the inequalities
\[
\tag{4}
p_k+\mu k\geqq p_i+\mu i.
\]
If we choose precisely this smallest value for $\mu$, all these inequalities will hold, so the expressions (3) will all tend to a finite limit, and at least one of the inequalities will reduce to an equality, so the expressions (3) will not all tend to zero.

We can find this smallest value of $\mu$ graphically as follows. Mark all the points with abscissa $i$ and ordinate $p_i$, construct the convex polygon that encloses them all, and
\Folio{266}%
the side of the polygon that ends at the point $(k,p_k)$ will give us $\mu$ by its slope. In \hyperlink{poincare-linear-en-fig-2}{figure 2} we have an example of how to determine $\mu$ in this way, taking
\[
k=5,\qquad p_5=p_4=p_2=2,\qquad p_3=p_1=3,\qquad p_0=4.
\]

\begin{center}
\hypertarget{poincare-linear-en-fig-2}{{\small Fig. 2.}}\Slp{h266a}\par\nobreak\vskip 3pt 
\begin{tikzpicture}[x=0.78cm,y=0.88cm]
  \draw (0,0) -- (7.2,0);
  \draw (0,0) -- (0,3.8) node[above,inner sep=2pt] {$\mathrm{F}$}
    -- (2.9,3.0) node[above,inner sep=2pt] {$\mathrm{C}$}
    -- (5.0,1.9) node[right,inner sep=2pt] {$\mathrm{A}$} -- (5.0,0);
  \draw (2.9,3.0) -- (2.9,0);
  \draw[dashed] (1.05,0) -- (1.05,2.77);
  \draw[dashed] (2.0,0) -- (2.0,1.38);
  \draw[dashed] (3.92,0) -- (3.92,1.77);
  \fill (1.05,2.77) circle[radius=0.85pt] node[left,inner sep=2pt] {$\mathrm{E}$};
  \fill (2.0,1.38) circle[radius=0.85pt] node[left,inner sep=2pt] {$\mathrm{D}$};
  \fill (3.92,1.77) circle[radius=0.85pt] node[left,inner sep=2pt] {$\mathrm{B}$};
\end{tikzpicture}
\end{center}

The points $\mathrm{A}$, $\mathrm{B}$, $\mathrm{C}$, $\mathrm{D}$, $\mathrm{E}$, $\mathrm{F}$ correspond, in order, to the polynomials $\mathrm{P}_5$, $\mathrm{P}_4$, $\mathrm{P}_3$, $\mathrm{P}_2$, $\mathrm{P}_1$, $\mathrm{P}_0$, and it is the slope of side $\mathrm{AC}$ of the polygon $\mathrm{ACFD}$ that gives the value of $\mu$.

Let $\mathrm{C}_i$ be the limit of expression (3) for $n=\infty$. We form the equation
\[
\tag{2\textsuperscript{\emph{ter}}}
z^k+\mathrm{C}_{k-1}z^{k-1}+\cdots+\mathrm{C}_1z+\mathrm{C}_0=0.
\]

Let $\alpha$ be the root of this equation with the greatest modulus. We have
\[
\lim\frac{u_{n+1}}{u_n}(n+1)^{-\mu}=\alpha\qquad (\text{for }n=\infty).
\]

Suppose now that all the $\mathrm{B}_i$ are zero. The ratio $\dfrac{u_{n+1}}{u_n}$ will tend to zero. To see how this ratio tends to zero, we again look for the smallest value of $\mu$ that satisfies inequalities (4). This time the value will be negative. Once again we put
\[
u_n=(n!)^\mu v_n,
\]
and equation (1\textsuperscript{\emph{bis}}) becomes
\[
\tag{1\textsuperscript{\emph{ter}}}
v_{n+k}+\sum\left[\frac{(n+i)!}{(n+k)!}\right]^\mu \mathrm{Q}_i v_{n+i}=0;
\]
we then form the equation\Slp{h266b}
\[
\tag{2\textsuperscript{\emph{ter}}}
z^k+\Sigma \mathrm{C}_i z^i=0,
\]
where $\mathrm{C}_i$ denotes the limit, as $n$ tends to infinity, of the coefficient of $v_{n+i}$ in equation (1\textsuperscript{\emph{ter}}).

If we then denote by $\alpha$ the root of (2\textsuperscript{\emph{ter}}) with the
\Folio{267}%
greatest modulus, we have
\[
\lim\frac{u_{n+1}}{u_n}(n+1)^{-\mu}=\alpha\qquad (\text{for }n=\infty).
\]
The same method can be applied to the equations
\[
\tag{1}
\mathrm{P}_n\frac{d^ny}{dx^n}+\mathrm{P}_{n-1}\frac{d^{n-1}y}{dx^{n-1}}+\cdots+\mathrm{P}_1\frac{dy}{dx}+\mathrm{P}_0y=0,
\]
\[
\tag{2}
\mathrm{A}_n z^n+\mathrm{A}_{n-1}z^{n-1}+\cdots+\mathrm{A}_1z+\mathrm{A}_0=0,
\]
\[
\tag{1\textsuperscript{\emph{bis}}}
\frac{d^ny}{dx^n}+\mathrm{Q}_{n-1}\frac{d^{n-1}y}{dx^{n-1}}+\cdots+\mathrm{Q}_1\frac{dy}{dx}+\mathrm{Q}_0y=0,
\]
\[
\tag{2\textsuperscript{\emph{bis}}}
z^n+\mathrm{B}_{n-1}z^{n-1}+\cdots+\mathrm{B}_1z+\mathrm{B}_0=0,
\]
considered in Section II.

Suppose some of the $\mathrm{B}$ become infinite, or all the $\mathrm{B}$ become zero. In the first case the logarithmic derivative of $y$ will tend to infinity, and in the second to zero.

We can always find two numbers $\mathrm{C}_i$ and $\mu_i$ such that
\[
\lim\frac{\mathrm{Q}_i}{\mathrm{C}_i x^{\mu_i}}=1\qquad (\text{for }x=\infty).
\]
\[
\text{If }\mu_i=0,\enspace \mathrm{B}_i=\mathrm{C}_i;
\qquad \text{if }\mu_i>0,\enspace \mathrm{B}_i=\infty;
\qquad \text{if }\mu_i<0,\enspace \mathrm{B}_i=0.
\]

Then we consider the equation
\[
\tag{2\textsuperscript{\emph{ter}}}
z^n+\mathrm{C}_{n-1}x^{\mu_{n-1}}z^{n-1}+\cdots+\mathrm{C}_1x^{\mu_1}z+\mathrm{C}_0x^{\mu_0}=0.
\]

If we put $z=tx^\lambda$ in this equation, it becomes
\[
t^n+\Sigma \mathrm{C}_i x^{\mu_i-\lambda(n-i)}t^i=0.
\]

We give $\lambda$ a value for which all the exponents $\mu_i-\lambda(n-i)$ are zero or negative, with at least one zero. Setting $x=\infty$ in the preceding equation gives
\[
\tag{2\textsuperscript{\emph{quater}}}
t^n+\Sigma \mathrm{C}'_i t^i=0,
\]
where
\[
\begin{aligned}
\mathrm{C}'_i&=\mathrm{C}_i\qquad \text{if }\mu_i=\lambda(n-i),\\
\mathrm{C}'_i&=0\phantom{{}_i}\qquad \text{if }\mu_i<\lambda(n-i).
\end{aligned}
\]

The roots of equation (2\textsuperscript{\emph{quater}}) in $t$ will then all be finite and at least one will be nonzero. I will call $\alpha$ the root with the greatest real part. I say that in general we will have
\[
\lim x^{-\lambda}\frac{dy}{y\,dx}=\alpha.
\]

\Folio{268}%
To prove this, let us change variables by putting
\[
\xi=x^\rho,
\]
where $\rho$ is an exponent still to be determined. We then get
\[
\frac{d^ky}{dx^k}=\Sigma_i \mathrm{D}_{ik}x^{i\rho-k}\frac{d^iy}{d\xi^i}
\qquad (i=1,2,\ldots,k),
\]
where the $\mathrm{D}$ are numerical coefficients.

Equation (1\textsuperscript{\emph{bis}}) then becomes
\[
\tag{$1^a$}
\Sigma \mathrm{Q}_k\mathrm{D}_{ik}x^{i\rho-k}\frac{d^iy}{d\xi^i}=0.
\]

In this equation the coefficient of $\dfrac{d^ny}{d\xi^n}$ is
\[
\mathrm{D}_{nn}x^{n\rho-n}.
\]

Put
\[
\mathrm{R}_n=1,\qquad
\mathrm{R}_i=\frac{\Sigma \mathrm{Q}_k \mathrm{D}_{ik}x^{i\rho-k}}{\mathrm{D}_{nn}x^{n\rho-n}}.
\]

Let us replace the letter $x$ in $\mathrm{R}_i$ by its value $\xi^{\frac{1}{\rho}}$. Equation ($1^a$) then becomes
\[
\tag{$1^b$}
\Sigma \mathrm{R}_i\frac{d^iy}{d\xi^i}=0.
\]

What is the degree of the coefficient $\mathrm{R}_i$ in $\xi$? The degree of $\mathrm{Q}_k$ is $\dfrac{\mu_k}{\rho}$. Put
\[
\nu_k=\frac{\mu_k}{\rho}+\frac{n-k}{\rho}.
\]

The degree of $\mathrm{R}_i$ in $\xi$ will be the greatest of the $(n-i+1)$ quantities
\[
\nu_k+i-n\qquad (k=i,i+1,i+2,\ldots,n).
\]

We want the degrees of all the $\mathrm{R}_i$ to be zero or negative, with at least one zero. We will therefore choose $\rho$ to satisfy the inequalities
\[
\frac{\mu_k+n-k}{\rho}+i-n\leqq 0\qquad (i=1,2,\ldots,k).
\]
The degree of $\mathrm{R}_0$, moreover, is $\dfrac{\mu_0+n}{\rho}-n$. So the preceding inequalities reduce to the following
\[
\frac{\mu_k+n-k}{\rho}+k-n\leqq 0\qquad (k=0,1,2,\ldots,n-1)
\]
or
\[
\rho\geqq\frac{\mu_k+n-k}{n-k}.
\]

\Folio{269}%
We take $\rho$ to be the smallest value that satisfies these inequalities. Let us compare $\rho$ with the quantity we called $\lambda$ above. This quantity was defined by the inequalities
\[
\mu_k-\lambda(n-k)\leqq 0
\]
or
\[
\lambda\geqq\frac{\mu_k}{n-k}.
\]
So we have
\[
\rho=\lambda+1.
\]

If we give $\rho$ this value, the coefficients $\mathrm{R}_i$ tend to finite limits as $x$ increases indefinitely. The conclusions of Section II therefore apply to equation (1\textsuperscript{\emph{bis}}). So let us form equation (2\textsuperscript{\emph{bis}}), which plays the same role for (1\textsuperscript{\emph{bis}}) as (2) does for (1). If we put
\[
\lim \mathrm{R}_i=\mathrm{E}_i\qquad (x=\infty),
\]
this equation is written
\[
\tag{$2^b$}
\Sigma \mathrm{E}_i z^i=0,
\]
and if $\beta$ is its root with the greatest real part, in general we have
\[
\lim\frac{dy}{y\,d\xi}=\lim\frac{x^{-\lambda}}{\rho}\frac{dy}{y\,dx}=\beta.
\]
We still have to determine $\mathrm{E}_i$.

To do this, let us return to the expression
\[
\mathrm{R}_i=\Sigma \mathrm{Q}_k\frac{\mathrm{D}_{ik}}{\mathrm{D}_{nn}}x^{(i-n)\rho-k+n}.
\]

Among the terms on the right-hand side, there may be some whose degree in $x$ is negative and others whose degree in $x$ is zero. We can disregard the former, whose limit is obviously zero as $x$ tends to infinity.

Now if $k>i$, inequalities (5) show that the degree in $x$ of
\[
\mathrm{Q}_k x^{(i-n)\rho-k+n}
\]
is always negative. We are left with
\[
\mathrm{E}_i=\lim \mathrm{Q}_i\frac{\mathrm{D}_{ii}}{\mathrm{D}_{nn}}x^{(i-n)(\rho-1)}.
\]
Now it is easy to see that
\[
\mathrm{D}_{ii}=\rho^i,
\]
so we are left with
\[
\mathrm{E}_i=\mathrm{C}_i\rho^{i-n},\qquad \text{if }\mu_i=\lambda(n-i),
\]
and
\[
\mathrm{E}_i=0,\qquad \text{if }\mu_i<\lambda(n-i).
\]

\Folio{270}%
So to pass from equation (2\textsuperscript{\emph{bis}}) to equation (2\textsuperscript{\emph{quater}}), we need only put
\[
z=\frac{t}{\rho},
\]
which gives
\[
\beta=\frac{\alpha}{\rho}
\]
and
\[
\lim x^{-\lambda}\frac{dy}{y\,dx}=\alpha.
\]
\begin{flushright}Q. E. D.\end{flushright}

We can draw an important conclusion from this. Let $\gamma$ be a positive real number greater than the real part of $\dfrac{\alpha}{\rho}$. I say that
\[
v=ye^{-\gamma x^\rho}
\]
will tend to zero as $x$ increases indefinitely through positive real values. Indeed, we get
\[
\frac{dv}{v\,dx}=\frac{dy}{y\,dx}-\gamma\rho x^\lambda,
\]
hence
\[
\lim x^{-\lambda}\frac{dv}{v\,dx}=\alpha-\gamma\rho,
\]
or
\[
\lim\mathrm{R}\left(x^{-\lambda}\frac{dv}{v\,dx}\right)=\mathrm{R}(\alpha-\gamma\rho)<0,
\]
where $\mathrm{R}(u)$ still denotes the real part of $u$. Now let $\delta$ be a positive number such that
\[
\mathrm{R}(\alpha-\gamma\rho)<-\delta<0.
\]
Then, from a certain value $x_0$ of $x$ on, we have
\[
\mathrm{R}\left(\frac{dv}{v\,dx}\right)<-\delta x^\lambda,
\]
hence
\[
|v|<|v_0|e^{-\frac{\delta x^\rho}{\rho}},
\]
where $v_0$ denotes the value of $v$ for $x=x_0$,
\[
\text{and so }\qquad \lim v=0.
\]
\begin{flushright}Q. E. D.\end{flushright}

This proposition, like the analogous result proved at the end of Section I, admits no exception.

One last remark. Since $\rho$ is necessarily real and positive, the preceding method fails when for all the $\mu_k$ we have
\[
\frac{\mu_k}{n-k}+1\leqq 0
\]
\Folio{271}%
or
\[
\mu_k\leqq -(n-k).
\]

But we need not worry about this exceptional case, for the integrals of equation (1) are then \emph{regular} for very large $x$.

% Printed running head: SUR LES ÉQUATIONS LINÉAIRES AUX DIFFÉRENTIELLES ORDINAIRES, ETC.
\Unit{lin7}
\begin{headc} \textbf{VII. --- Series of polynomials.} \end{headc}

The conclusions of sections II and VI have an important application. Indeed, they allow us to solve the following problem.

Let
\[
\mathrm{P}_0(x),\quad \mathrm{P}_1(x),\quad \mathrm{P}_2(x),\quad\ldots,\quad \mathrm{P}_n(x),\quad\ldots
\]
be infinitely many polynomials in $x$, linked by a recurrence relation of the following form:
\[
\tag{1} \mathrm{Q}_k\mathrm{P}_{n+k}+\mathrm{Q}_{k-1}\mathrm{P}_{n+k-1}+\cdots+\mathrm{Q}_1\mathrm{P}_{n+1}+\mathrm{Q}_0\mathrm{P}_n=0,
\]
where the $\mathrm{Q}$ are polynomials in $n$ and $x$. Now form the series
\[
\tag{2} \alpha_0\mathrm{P}_0+\alpha_1\mathrm{P}_1+\cdots+\alpha_n\mathrm{P}_n+\cdots,
\]
in which the $\alpha$ are arbitrary constant coefficients. This series will converge as long as the point $x$ remains inside a certain region of the plane, and will diverge when the point $x$ leaves that region. The question is which curve bounds this region of convergence.

I had given a solution to this problem in a talk to the French Mathematical Society in November 1882 and in a Note I presented to the Paris Academy of Sciences on March~5, 1883\footnote{This volume, p.~223.}.

Here is the method I used. I considered the following series:
\[
\tag{3} y=\mathrm{P}_0+z\mathrm{P}_1+\cdots+z^n\mathrm{P}_n+\cdots
\]
which represents a function of $z$ and $x$. It is easy to see that this function satisfies a differential equation of the following form:
\[
\tag{4} \mathrm{R}_p\frac{d^py}{dz^p}+\mathrm{R}_{p-1}\frac{d^{p-1}y}{dz^{p-1}}+\cdots+\mathrm{R}_1\frac{dy}{dz}+\mathrm{R}_0y=\mathrm{S},
\]
where the coefficients $\mathrm{R}$ and the known term $\mathrm{S}$ are polynomials in $x$
\Folio{272}%
and $z$\footnote{The integer $p$ is the highest degree of the $\mathrm{Q}_i$ in $n$, and the coefficient $\mathrm{R}_{p-i}$ is the product of $z^{p-i}$ and a polynomial in $z$ of degree $k$. The proof will be given later.\par\hfill (J. D.)}. We find the singular points of the integrals of this equation (by treating $x$ for a moment as a constant and $z$ as the only variable) by setting the coefficient $\mathrm{R}_p$ equal to zero. Let
\[
z=\alpha
\]
be the root of the equation $\mathrm{R}_p=0$ (an algebraic equation in $z$) with the smallest modulus. The necessary and sufficient condition for the series (3) to converge (leaving aside certain exceptional cases) is that
\[
\operatorname{mod} z<\operatorname{mod}\alpha.
\]
Now $\alpha$ is obviously a function of $x$. Thus for any given value of $z$, the equation of the curve bounding the region of convergence of the series (3) in the $x$-plane will be
\[
\operatorname{mod}\alpha=\operatorname{mod} z.
\]
We easily conclude that if the coefficients of the series (2) are such that $\sqrt[n]{\alpha_n}$ tends to a finite, definite limit as $n$ increases indefinitely, the equation of the curve bounding the region of convergence of the series (2) will be
\[
\operatorname{mod}\alpha=\mathrm{const.}
\]
As we can see, this method has the drawback that it is open to objection when $\sqrt[n]{\alpha_n}$ does not tend to a definite limit.

Since then Mr. Pincherle has published a memoir in the \emph{Annali di Matematica} in which he uses the same method to treat similar questions. (\emph{Sui sistemi di funzioni analitiche \ldots}, 2nd series, vol.~12.)

Mr. Pincherle takes an arbitrary function $\Phi(x,z)$ and expands it in a series in ascending powers of $x$ and $z$. He then arranges the series by powers of $z$ to get
\[
\tag{5} \Phi(x,z)=\Phi_0+\Phi_1z+\Phi_2z^2+\cdots+\Phi_nz^n+\cdots,
\]
with $\Phi_0$, $\Phi_1$, $\Phi_2$, \ldots\ functions of $x$. If we know the singular points of $\Phi(x,z)$ considered as a function of $z$, we can easily find the conditions for the series (5) to converge, as we have just seen. He next considers the more general series
\[
\tag{$5^{\mathit{bis}}$} \alpha_0\Phi_0+\alpha_1\Phi_1+\cdots+\alpha_n\Phi_n+\cdots,
\]
\Folio{273}%
where the $\alpha$ are arbitrary coefficients, and determines its conditions of convergence by looking for a number such that
\[
\lim\alpha_n(\mathrm{R}+\varepsilon)^{-n}=0,\qquad \lim\alpha_n(\mathrm{R}-\varepsilon)^{-n}=\infty\qquad(\text{for } n=\infty),
\]
however small the positive quantity $\varepsilon$ may be. It is then clear that the series ($5^{\mathit{bis}}$) will converge or diverge along with
\[
\Phi_0+\Phi_1\mathrm{R}+\Phi_2\mathrm{R}^2+\cdots+\Phi_n\mathrm{R}^n+\cdots.
\]

This method, which Mr. Pincherle and I used almost simultaneously, has the drawback I pointed out above. That is what led me to give it up and use the results of sections II and VI of this memoir instead.

The recurrence relation (1) is entirely analogous to equation (1) of section II. The polynomials $\mathrm{P}_n$ play the same role here as the unknown quantities $u_n$ played there, and the coefficients $\mathrm{Q}$ are polynomials in $n$, provided that we treat $x$ for a moment as a constant.

The rule in that section will therefore let us determine the limit of the ratio
\[
\frac{\mathrm{P}_{n+1}}{\mathrm{P}_n}\qquad(\text{for } n=\infty).
\]

Indeed, suppose that the polynomials $\mathrm{Q}$ are of order $p$ in $n$, and let $\mathrm{A}_i$ be the coefficient of $n^p$ in $\mathrm{Q}_i$. Form the equation
\[
\tag{6} \mathrm{A}_kz^k+\mathrm{A}_{k-1}z^{k-1}+\cdots+\mathrm{A}_1z+\mathrm{A}_0=0.
\]
It will be analogous to equation (2) of section II.

Notice that the coefficients $\mathrm{A}$ are functions of $x$.

Suppose $\alpha$ is the root of equation (6) with the largest modulus. Then $\alpha$ will also be a function of $x$, and in general we will have
\[
\tag{7} \lim\frac{\mathrm{P}_{n+1}}{\mathrm{P}_n}=\alpha
\]
and, consequently,
\[
\tag{8} \lim\left|\frac{\mathrm{P}_{n+1}}{\mathrm{P}_n}\right|=|\alpha|.
\]

With that settled, under what conditions does the series (2) converge?

Form the power series
\[
\tag{9} \alpha_0+\alpha_1t+\alpha_2t^2+\cdots+\alpha_nt^n+\cdots.
\]

% p. 273 printer signature H. P. --- I., 35
\Folio{274}%
It will have a certain radius of convergence $\rho$, that is, it will converge provided that
\[
|t|<\rho.
\]

I say that if we leave aside certain exceptional cases, which we will return to later, the necessary and sufficient condition for the series (2) to converge will be
\[
|\alpha|<\rho.
\]

Indeed, consider a value of $x$ for which this condition holds. We can always find a number $t$ such that
\[
|\alpha|<|t|<\rho.
\]

For this value of $t$ the series (9) will converge. Moreover, from some index onward we will have
\[
\begin{aligned} |\mathrm{P}_n|&<t^n,\\ |\alpha_n\mathrm{P}_n|&<|\alpha_nt^n|. \end{aligned}
\]

Thus all the terms of the series (2) will be smaller in absolute value than the corresponding terms of a convergent series. So the series (2) will converge.\hfill Q. E. D.

Suppose, on the contrary, that
\[
|\alpha|>\rho.
\]

We will choose $t$ so that
\[
|\alpha|>|t|>\rho.
\]
The series (9) will then diverge, and the series (2), each of whose terms is greater in absolute value than the corresponding term of the series (9), will diverge as well.\hfill Q. E. D.

It follows that the \emph{curves of convergence} of series of the form (2), that is, the curves bounding the regions of the plane in which series of this form converge, have the general equation
\[
|\alpha|=\mathrm{const.}
\]

Here are some examples. First let
\[
(n^2+1)\mathrm{P}_{n+2}-2n^2x\mathrm{P}_{n+1}+(n^2+x^2)\mathrm{P}_n=0
\]
be the recurrence relation connecting three consecutive polynomials $\mathrm{P}$.

Let us form equation (6). It will read
\[
z^2-2zx+1=0,
\]
\Folio{275}%
and its solutions will be
\[
z=x\pm\sqrt{x^2-1}.
\]
We conclude that the curves of convergence have equations
\[
\left|x\pm\sqrt{x^2-1}\right|=\mathrm{const.}
\]
provided we choose the sign $+$ or the sign $-$ so that the left-hand side is as large as possible.

Set
\[
x=\frac12\left(\xi+\frac1\xi\right).
\]
Then we get
\[
x^2-1=\frac14\left(\xi-\frac1\xi\right)^2,
\]
hence
\[
x\pm\sqrt{x^2-1}=\xi\quad\text{or}\quad\frac1\xi.
\]

Each value of $x$ corresponds to two values of $\xi$ whose product is equal to $1$. So one will have modulus greater than $1$ and the other modulus less than $1$. We will choose the one with modulus greater than $1$. Then we will have
\[
|\xi|>\left|\frac1\xi\right|
\]
and consequently the curves of convergence will have the equation
\[
|\xi|=\mathrm{const.}
\]

Let
\[
|\xi|=t,\qquad \xi=te^{i\Phi}.
\]
Then we get
\[
x=\frac12\left(t+\frac1t\right)\cos\Phi+\frac i2\left(t-\frac1t\right)\sin\Phi.
\]
The coordinates of the point $x$ will be given by
\[
\frac12\left(t+\frac1t\right)\cos\Phi\quad\text{and}\quad\frac12\left(t-\frac1t\right)\sin\Phi.
\]

To get the curves of convergence, we must give $t$ a constant value and vary $\Phi$ from $0$ to $2\pi$. This gives an ellipse with foci at the points $\pm1$. These ellipses, then, are the curves of convergence of series of the form
\[
\alpha_0\mathrm{P}_0+\alpha_1\mathrm{P}_1+\alpha_2\mathrm{P}_2+\cdots+\alpha_n\mathrm{P}_n+\cdots.
\]

\Folio{276}%
As a second example, suppose the recurrence relation (1) reads
\[
(n^2+1)\mathrm{P}_{n+2}-2n^2x\mathrm{P}_{n+1}+(n^2x^2-n^2)\mathrm{P}_n=0.
\]

Equation (6) will read
\[
z^2-2zx+x^2-1=0,
\]
and will have roots
\[
z=x\pm1.
\]

Thus if $\rho$ is the radius of convergence of the series $\sum\alpha_nt^n$, the conditions for convergence of the series $\sum\alpha_n\mathrm{P}_n$ will be
\[
|x+1|<\rho,\qquad |x-1|<\rho.
\]

The region of convergence will therefore consist of the part common to two circles drawn with radius $\rho$ from the points $+1$ and $-1$ as centers. The curves of convergence will thus be made up of two circular arcs of the same radius with those two points as centers, ending at their points of intersection on the imaginary axis.

Notice that these two circles intersect only if their radius is greater than $1$. So the series $\sum\alpha_n\mathrm{P}_n$ converges for no value of $x$ if the series $\sum\alpha_n$ fails to converge.

Let us now turn to the exceptional cases I mentioned above and that we had set aside for the time being. The first of these cases occurs when equation (6) has two unequal roots with the same modulus, greater than that of all the others. In general this case will occur only for particular values of $x$, unless equation (6) is of the form
\[
[z-\varphi(x)][z-e^{i\alpha}\varphi(x)]\Phi(z,x)=0,
\]
where $\alpha$ denotes a constant, $\varphi(x)$ a function of $x$, and $\Phi$ a polynomial in $z$. In that event the exceptional case we are discussing will occur for all values of $x$ or throughout a region of the plane. But one could show that the results set out in this section still hold. So we need not worry about this first exceptional case.

The second case is more important. We saw in section II that if $u_n$ is the general integral of equation (1) of that section, and if $\alpha$, $\beta$, \ldots, $\lambda$ are the roots of equation (2) in order of decreasing modulus, then \emph{in general} we have
\[
\lim\frac{u_{n+1}}{u_n}=\alpha,
\]
\Folio{277}%
but for \emph{certain particular integrals} we can have
\[
\lim\frac{u_{n+1}}{u_n}=\beta,\ \gamma,\ \ldots\quad\text{or}\quad\lambda.
\]
Let us apply this to the case at hand. We may choose our first $k$ polynomials $\mathrm{P}_0$, $\mathrm{P}_1$, \ldots, $\mathrm{P}_{k-1}$ arbitrarily, with the succeeding polynomials $\mathrm{P}_k$, $\mathrm{P}_{k+1}$, \ldots\ determined in turn by the recurrence relation (1).

Let $\alpha$, $\beta$, \ldots, $\lambda$ be the roots of equation (6) in order of decreasing modulus. We will have \emph{in general}
\[
\lim\frac{\mathrm{P}_{n+1}}{\mathrm{P}_n}=\alpha.
\]
That is, if we choose the first $k$ polynomials $\mathrm{P}_i$ arbitrarily, this relation can fail to hold only for certain particular choices, and we can then have
\[
\lim\frac{\mathrm{P}_{n+1}}{\mathrm{P}_n}=\beta,\ \gamma,\ \ldots\quad\text{or}\quad\lambda.
\]
So for certain particular choices of the first polynomials there can be an exception. Under what condition can such an exceptional case occur?

To find out, let us try to form equation (4). Write the coefficient $\mathrm{Q}_i$ of relation (1) in the following form:
\[
\begin{aligned} \mathrm{Q}_i={}&\mathrm{A}_{i.p}(n+i)_p+\mathrm{A}_{i.p-1}(n+i)_{p-1}+\cdots\\ &+\mathrm{A}_{i.2}(n+i)_2+\mathrm{A}_{i.1}(n+i)_1+\mathrm{A}_{i.0}(n+i)_0, \end{aligned}
\]
where the $\mathrm{A}$ are polynomials in $x$ and where
\[
n_q=n(n-1)\cdots(n-q+1),\qquad n_1=n,\qquad n_0=1.
\]

It is easy now to write down equation (4). In fact, of the two expressions
\[
\mathrm{R}_q=\sum_{m=0}^k \mathrm{C}_{qm}z^m\cdot z^q,\qquad \sum \mathrm{C}_{qm}z^m\cdot z^q\frac{d^qy}{dz^q},
\]
let the second be the left-hand side of an equation of the form (4). Replace $y$ with the series $\sum \mathrm{P}_nz^n$ and observe that $z^q\frac{d^qy}{dz^q}=\sum n_qz^n\mathrm{P}_n$. The left-hand side then becomes
\[
\begin{aligned} \sum_n z^{n+k}\sum_{q=0}^{q=p}\bigl[&n_q\mathrm{C}_{qk}\mathrm{P}_n+(n+1)_q\mathrm{C}_{q,k-1}\mathrm{P}_{n+1}\\ &+\cdots+(n+k)_q\mathrm{C}_{q,0}\mathrm{P}_{n+k}\bigr]. \end{aligned}
\]

We must arrange for all the terms in which the exponent of $z$
\Folio{278}%
exceeds a certain limit to disappear. Notice that the coefficient of $z^{n+k}$ depends only on $\mathrm{P}_n$, \ldots, $\mathrm{P}_{n+k}$ and can be written as
\[
\sum_{i=0}^{i=k}\mathrm{P}_{n+i}\bigl[(n+i)_p\mathrm{C}_{p,k-i}+(n+i)_{p-1}\mathrm{C}_{p-1,k-i}+\cdots+(n+i)_0\mathrm{C}_{0,k-i}\bigr].
\]

For it to vanish by virtue of relation (1) and the expression for the $\mathrm{Q}_i$, it is enough to take $\mathrm{C}_{q.k-i}=\mathrm{A}_{i,q}$, with $q$ ranging from $0$ to $p$ and $i$ from $0$ to $k$\footnote{H. Poincaré's exposition has been modified slightly here. He had introduced, without needing it, the expansion of the $\mathrm{A}_{iq}$ in powers of $x$: $\mathrm{A}_{iq}=\sum \mathrm{B}_{iqh}x^h$. The result therefore holds even when the $\mathrm{A}_{iq}$ are no longer polynomials in $x$ [and hence neither are the $\mathrm{P}_n$].\par\hfill (J. D.)}.

The left-hand side of equation (4) can therefore be written as
\[
\sum_{q=0}^{q=p}\left(\sum_{m=0}^{m=k}\mathrm{A}_{k-m,q}z^m\right)\cdot z^q\frac{d^qy}{dz^q}
\]
or again, replacing the index $m$ by the index $i=k-m$, which also ranges between $0$ and $k$, as
\[
\sum \mathrm{A}_{iq}z^{q+k-i}\frac{d^qy}{dz^q}.
\]
We can find the right-hand side just as easily. The polynomial $\mathrm{P}_n$ is defined only for positive values of $n$. Let us agree, by definition, to write
\[
\mathrm{P}_{-1}=\mathrm{P}_{-2}=\cdots=\mathrm{P}_{-n}={.}=0.
\]

When we calculate the coefficient of $z^{n+k}$ on the left-hand side of relation (4) for $n=-1$, $-2$, \ldots, $-k$, the result will not be zero. Call these results $\Pi_1$, $\Pi_2$, \ldots, $\Pi_k$.

We then see that substituting $y=\sum \mathrm{P}_nz^n$ into the left-hand side of equation (4) gives
\[
\Pi_1z^{k-1}+\Pi_2z^{k-2}+\cdots+\Pi_k.
\]

Equation (4) will therefore read
\[
\tag{4} \sum \mathrm{A}_{i,q}z^{k-i+q}\frac{d^qy}{dz^q}=\sum\Pi_mz^{k-m}.
\]

Thus in the first of the examples given above, the left-hand side (4) will read
\[
\frac{d^2y}{dz^2}(z^4-2xz^3+z^2)+\frac{dy}{dz}(z^3+2xz^2-3z)+y(x^2z^2-2xz+5).
\]

\Folio{279}%
In general an equation of the form
\[
\sum \mathrm{R}_i\frac{d^iy}{dz^i}=\mathrm{S}
\]
(the $\mathrm{R}$ and $\mathrm{S}$ being polynomials in $z$) will have at least one holomorphic particular integral in the neighborhood of the point $z=0$ (and consequently in the neighborhood of any point $z$).

The only exceptions would be if all the polynomials $\mathrm{R}$ vanished at once for $z=0$, or if the point $z=0$ were a logarithmic singular point or, more generally, a singular point whose determining equation has integer roots.

It follows that if the equation with the right-hand side suppressed
\[
\sum \mathrm{R}_i\frac{d^iy}{dz^i}=0
\]
admits $p$ linearly independent holomorphic integrals, the equation with the right-hand side will admit $(p+1)$ (or none, in the exceptional cases just discussed).

So if we return to equation (4), which is the one at hand, the point $z=0$ is an ordinary singular point of the equation without a right-hand side, whose determining equation in general has no integer roots. Thus in general the equation with the right-hand side will admit one holomorphic integral and only one. It is the integral
\[
\sum \mathrm{P}_nz^n.
\]

Now set the coefficient of $\frac{d^py}{dz^p}$ equal to zero, which gives
\[
\tag{9} z^p\sum \mathrm{A}_{k-m,p}z^m=0
\]
and, treating $x$ as a constant in this equation, consider the various values of $z$ that make the left-hand side vanish\footnote{This equation (9) reduces to (6) when $z$ is replaced by $\frac1z$.\par\hfill (J. D.)}. Let $\alpha$ be the value with the smallest modulus (apart from $z=0$, of course). In the neighborhood of the point $z=\alpha$ [if $\alpha$ is a simple root of equation (9)], equation (4) with the right-hand side will in general admit $p$ linearly independent holomorphic integrals $j_1$, $j_2$, \ldots, $j_p$ and a $(p+1)$\textsuperscript{st} nonholomorphic one $j_{p+1}$ whose expansion will be easy to find.

These expansions will be valid inside a certain circle with the
\Folio{280}%
point $\alpha$ as its center. We may call this circle the \emph{domain} of the point $\alpha$, just as the circle with zero as center and $|\alpha|$ as radius, inside which the series $\sum \mathrm{P}_nz^n$ certainly converges, will be called the domain of the point zero.

These two domains overlap. If in their common part $\sum \mathrm{P}_nz^n$ can be expressed linearly in terms of $j_1$, $j_2$, \ldots, $j_p$, the series $\sum \mathrm{P}_nz^n$ will converge for moduli of $z$ greater than $|\alpha|$, and we will have
\[
\lim\left|\frac{\mathrm{P}_{n+1}}{\mathrm{P}_n}\right|<\left|\frac1\alpha\right|.
\]
But this will not happen in general.

I will say no more about this second exceptional case, which would call for a closer study, and pass to a third exceptional case no less important than the first two.

Let us return to the recurrence relation (1) and suppose that in this relation the coefficients $\mathrm{Q}_i$, considered as polynomials in $n$, are all of lower degree than the first of them, $\mathrm{Q}_k$, or that one of the coefficients $\mathrm{Q}_i$ is of higher degree than $\mathrm{Q}_k$. Then equation (6) will have all its roots zero, or it will have an infinite root. We called $\alpha$ the root of this equation (6) with the largest modulus. Here we will have
\[
|\alpha|=0\quad\text{or}\quad\infty
\]
and, consequently,
\[
\lim\left|\frac{\mathrm{P}_{n+1}}{\mathrm{P}_n}\right|=0\quad\text{or}\quad\infty.
\]

So the method set out above for finding the curves of convergence of the series $\sum\alpha_n\mathrm{P}_n$ fails, and this is where the principles of section VI apply. Set
\[
\mathrm{P}_n=\mathrm{P}'_n(n!)^\mu.
\]
The series $\sum\alpha_n\mathrm{P}_n$ become
\[
\sum\alpha_n(n!)^\mu \mathrm{P}'_n
\]
and are arranged in the polynomials $\mathrm{P}'_n$ instead of the polynomials $\mathrm{P}_n$. The curves of convergence of series of the form $\sum\alpha_n\mathrm{P}'_n$ will therefore be the same as those of series of the form $\sum\alpha_n\mathrm{P}_n$.

The recurrence relation
\[
\tag{1} \sum \mathrm{Q}_i\mathrm{P}_{n+i}=0
\]
becomes
\[
\sum \mathrm{Q}'_i\mathrm{P}'_{n+i}=0,
\]
\Folio{281}%
where
\[
\mathrm{Q}'_i=\mathrm{Q}_i\left[\frac{(n+i)!}{n!}\right]^\mu.
\]

We saw in section VI that we can always find a positive or negative value of $\mu$ such that none of the functions $\mathrm{Q}'_i$ (considered as functions of $n$) is of higher order than $\mathrm{Q}'_k$ and at least one of them is not of lower order.

Let $q$ then be the degree of $\mathrm{Q}'_k$, so that
\[
\lim\frac{\mathrm{Q}'_k}{n^q}=\mathrm{A}'_k\qquad(n=\infty)
\]
and let
\[
\lim\frac{\mathrm{Q}'_i}{n^q}=\mathrm{A}'_i\qquad(n=\infty).
\]

We will form the equation
\[
\tag{$6^{\mathit{bis}}$} \sum \mathrm{A}'_iz^i=0
\]
whose roots will all be finite and will not all be zero. \hypertarget{poincare-linear-en-281}{}We will call the one with the largest modulus $\alpha'$. In general $|\alpha'|$ will be a function of $x$, and the curves of convergence we seek will have the general equation
\[
|\alpha'|=\mathrm{const.}
\]

As an example I will take the Legendre polynomials\footnote{H. Poincaré adopts the definition $\mathrm{P}_n=\frac{d^n}{dx^n}(x^2-1)^n$ here, that is, $\mathrm{P}_n=2^nn!\mathrm{X}_n$, where $\mathrm{X}_n$ is the usual notation.\par\hfill (J. D.)}, which are linked by the well-known recurrence relation,
\[
\tag{1} \mathrm{P}_{n+2}-2x(2n+3)\mathrm{P}_{n+1}+4(n+1)^2\mathrm{P}_n=0.
\]

In this case equation (6) reads
\[
4=0,
\]
and we easily see that it has two infinite roots, so the general method fails. Then set
\[
\mathrm{P}_n=\mathrm{P}'_n(n!)^\mu.
\]

Relation (1) becomes
\[
\mathrm{P}'_{n+2}(n+2)^\mu(n+1)^\mu-2x(2n+3)(n+1)^\mu \mathrm{P}'_{n+1}+4(n+1)^2\mathrm{P}'_n=0
\]
and if we take $\mu=1$, it reads
\[
\tag{$1^{\mathit{bis}}$} (n^2+3n+2)\mathrm{P}'_{n+2}-2x(2n+3)(n+1)\mathrm{P}'_{n+1}+4(n+1)^2\mathrm{P}'_n=0,
\]
% p. 281 printer signature H. P. --- I., 36
\Folio{282}%
from which we deduce the equation
\[
\tag{$6^{\mathit{bis}}$} z^2-4xz+4=0.
\]

Since this equation has roots given by
\[
\frac12z=x\pm\sqrt{x^2-1},
\]
we deduce, as above, that the curves of convergence are ellipses with foci at the points $\pm1$, a well-known result.

Another exceptional case, which Mr. Gourier was kind enough to point out to me, is the one in which the roots of equation (6) or equation (6 \emph{bis}) are independent of $x$.

Let us take as an example the polynomials $\mathrm{P}_n$ defined by the relation
\[
\frac{d^n}{dx^n}(e^{-x^2})=\mathrm{P}_ne^{-x^2},
\]
and linked by the recurrence law
\[
\tag{1} \mathrm{P}_{n+2}+2x\mathrm{P}_{n+1}+2(n+1)\mathrm{P}_n=0.
\]
Since the equation
\[
\tag{6} 2=0
\]
has infinite roots, we will set
\[
\mathrm{P}_n=\mathrm{P}'_n(n!)^{\frac12},
\]
which gives the equations
\[
\tag{$1^{\mathit{bis}}$} \sqrt{(n+1)(n+2)}\,\mathrm{P}'_{n+2}+2x\sqrt{n+1}\,\mathrm{P}'_{n+1}+2(n+1)\mathrm{P}'_n=0,
\]
\[
\tag{$6^{\mathit{bis}}$} z^2+2=0.
\]

The roots of equation ($6^{\mathit{bis}}$) are $\pm\sqrt{-2}$ and consequently are independent of $x$, so the preceding rules again fail.

To deal with this exceptional case, let us first imagine a recurrence relation
\[
\tag{1} \sum \mathrm{Q}_i\mathrm{P}_{n+i}=0,
\]
whose coefficients $\mathrm{Q}_i$ are polynomials in $n$ and $x$ [which, as we can see, is not the case for relation ($1^{\mathit{bis}}$)], and form the corresponding equations (4)
\Folio{283}%
and (6)
\[
\tag{4} \sum \mathrm{R}_q\frac{d^qy}{dz^q}=\mathrm{S},
\]
\[
\tag{6} \sum \mathrm{A}_iz^i=0.
\]

Let $\alpha$ be the root of (6) with the largest modulus. Suppose this root is independent of $x$.

What can we then say about the series $\sum\alpha_n\mathrm{P}_n$? If the radius of convergence of the series $\sum\alpha_nt^n$ is greater than $|\alpha|$, the series $\sum\alpha_n\mathrm{P}_n$ \emph{always} converges. If that radius is smaller than $|\alpha|$, the series $\sum\alpha_n\mathrm{P}_n$ never converges. Finally, if that radius is equal to $|\alpha|$, we can say nothing, or rather, the test based on the limit of the ratio $\frac{u_{n+1}}{u_n}$ fails. We must therefore turn to other tests for convergence of a series, for instance the following one.

Set
\[
\frac{u_{n+1}}{u_n}=1-\frac{\beta_n}{n},
\]
and look for the limit of $\beta_n$ for $n=\infty$. If the real part of this limit is greater than $1$, the series converges. If its real part is less than $1$, the series diverges.

Let us apply this principle to the problem at hand.

Write relation (1) in the following form, arranging by descending powers of $n$:
\[
n^p\sum \mathrm{A}_i\mathrm{P}_{n+i}+n^{p-1}\sum \mathrm{B}_i\mathrm{P}_{n+i}+\cdots=0,
\]
where the $\mathrm{A}_i$ and the $\mathrm{B}_i$ are polynomials in $x$ independent of $n$. We know that the equation
\[
\tag{6} \sum \mathrm{A}_iz^i=0
\]
has a root independent of $x$. We may suppose that this root equals $1$, for if it were equal to $\alpha$, we would set
\[
\mathrm{P}_n=\alpha^n\mathrm{P}'_n,
\]
and replace the polynomials $\mathrm{P}_n$ by the polynomials $\mathrm{P}'_n$, which would leave the curves of convergence as they are.

We will therefore have
\[
\sum \mathrm{A}_i=0.
\]

I call the left-hand side of equation (6) $\mathrm{F}(z)$. Then we will have
\[
\mathrm{F}(1)=0.
\]

\Folio{284}%
So let
\[
\mathrm{P}_{n+1}=\mathrm{P}_n\left(1-\frac{\beta_n}{n}\right),\qquad \mathrm{P}_{n+2}=\mathrm{P}_n\left(1-\frac{\beta_n}{n}\right)\left(1-\frac{\beta_{n+1}}{n+1}\right)\cdots.
\]

Now let us write the recurrence relation (1), replacing the $\mathrm{P}$ by these values and arranging by descending powers of $n$. Dividing by $\mathrm{P}_n$, we will have
\[
n^p\sum \mathrm{A}_i-n^{p-1}\sum \mathrm{A}_i\gamma_{n.i}+n^{p-1}\sum \mathrm{B}_i+\text{terms in }n^{p-2},\ n^{p-3},\ \ldots=0.
\]

In this formula we have set
\[
\gamma_{n.i}=\beta_n+\beta_{n+1}+\mathinner{.\mkern3mu.}+\beta_{n+i-1}.
\]
If $\lim\beta_n=\beta$, we will have
\[
\lim\gamma_{n.i}=i\beta.
\]

If we notice that $\sum \mathrm{A}_i=0$, we see that the term in $n^{p-1}$, the first term, can be written as
\[
n^{p-1}\left(\sum \mathrm{B}_i-\sum \mathrm{A}_i\gamma_{ni}\right).
\]

In the limit this term must vanish, which gives
\[
\beta\sum i\mathrm{A}_i=\sum \mathrm{B}_i
\]
or
\[
\beta=\frac{\sum \mathrm{B}_i}{\sum i\mathrm{A}_i}=\frac{\sum \mathrm{B}_i}{\mathrm{F}'(1)}.
\]

Consider then a series
\[
\sum\alpha_n\mathrm{P}_n,
\]
where
\[
\frac{\alpha_{n+1}}{\alpha_n}=1-\frac{\gamma_n}{n},\qquad\lim\gamma_n=\gamma.
\]
The condition for convergence will be
\[
\mathrm{R}(\beta+\gamma)>1.
\]

It follows that the curves of convergence have the general equation
\[
\mathrm{R}(\beta)=\mathrm{const.}
\]
or
\[
\mathrm{R}\left[\frac{\sum \mathrm{B}_i}{\mathrm{F}'(1)}\right]=\mathrm{const.}
\]

This result can be connected to the study of equation (4) as follows. For this equation the point $z=\frac1\alpha$ is a singular point, but we showed above how we can always suppose $\alpha=1$. So the singular point we have to consider is $z=1$. We then have
\[
\lim\frac{\mathrm{P}_{n+1}}{\mathrm{P}_n}=1,
\]
\Folio{285}%
and the series $\sum \mathrm{P}_nz^n$, which is an integral of equation (4), converges in the circle of radius $1$. We will suppose that the point $z=1$ is a simple root of equation (6). The roots of the corresponding determining equation will then be
\[
0,\quad 1,\quad 2.\quad\ldots,\quad p-2,\quad \mu.
\]

Let us find the value of $\mu$. In the notation used a little earlier, the left-hand side of equation (4) is
\[
\sum \mathrm{A}_{iq}\frac{d^qy}{dx^q}z^{k+q-i}.
\]
Now if we notice that this notation gives
\[
\begin{aligned} \mathrm{A}_i&=\mathrm{A}_{ip},\\ \mathrm{B}_i&=\mathrm{A}_{i,p-1}+\mathrm{A}_{ip}\left[pi-\frac{(p-1)(p-2)}2\right], \end{aligned}
\]
we see that the first two terms on the left-hand side of equation (4) are
\[
\begin{aligned} &\sum \mathrm{A}_iz^{k+p-i}\frac{d^py}{dz^p}-p\sum i\mathrm{A}_iz^{k+p-i-1}\frac{d^{p-1}y}{dz^{p-1}}\\ &\qquad+\frac{(p-1)(p-2)}2\sum \mathrm{A}_iz^{k+p-i-1}\frac{d^{p-1}y}{dz^{p-1}}+\sum \mathrm{B}_iz^{k+p-i-1}\frac{d^{p-1}y}{dz^{p-1}}. \end{aligned}
\]
At $z=1$, the coefficient of $\frac{d^py}{dz^p}$ vanishes, and if we divide by $z-1$, the quotient reduces to $-\mathrm{F}'(1)$. The coefficient of $\frac{d^{p-1}y}{dz^{p-1}}$ reduces to
\[
\sum \mathrm{B}_i-p\mathrm{F}'(1).
\]
The determining equation then reads
\[
\begin{aligned} &-\mathrm{F}'(1)\rho(\rho-1)\cdots(\rho-p+1)\\ &\qquad+\left[\sum \mathrm{B}_i-p\mathrm{F}'(1)\right]\rho(\rho-1)\cdots(\rho-p+2)=0. \end{aligned}
\]

From this we get
\[
\mu=\frac{\sum \mathrm{B}_i}{\mathrm{F}'(1)}-1
\]
or
\[
\mu=\beta-1.
\]

It is easy to see the flaw in this argument. It \emph{assumes} that the limit $\beta$ exists. I think there would be no difficulty in \emph{proving} that it exists, but that would take me too far.

Let us now talk about the cases in which the preceding method does not apply. First, let us go back to the example we discussed above and consider
\Folio{286}%
the polynomials
\[
\mathrm{P}_n=e^{x^2}\frac{d^n}{dx^n}(e^{-x^2}).
\]

Equation ($1^{\mathit{bis}}$), ordered by descending powers of $n$, will read
\[
n(\mathrm{P}'_{n+2}+2\mathrm{P}'_n)+\sqrt n\cdot 2x\mathrm{P}'_{n+1}+\left(\frac32\mathrm{P}'_{n+2}+2\mathrm{P}'_n\right)+\cdots=0.
\]
The term in $\sqrt n$ keeps the preceding method from applying. And there is a further difficulty, also peculiar to the case at hand. Indeed, the equation
\[
\tag{$6^{\mathit{bis}}$} z^2+2=0
\]
has two roots with the same modulus. We conclude that we can set
\[
\mathrm{P}'_n=\mathrm{Q}_n+\mathrm{R}_n,
\]
with $\mathrm{Q}_n$ and $\mathrm{R}_n$ functions of $x$ such that
\[
\lim\frac{\mathrm{Q}_{n+1}}{\mathrm{Q}_n}=+i\sqrt 2,\qquad \lim\frac{\mathrm{R}_{n+1}}{\mathrm{R}_n}=-i\sqrt 2,
\]
while in general $\frac{\mathrm{P}'_{n+1}}{\mathrm{P}'_n}$ does not tend to any limit.

Moreover $\mathrm{Q}_n$ and $\mathrm{R}_n$ satisfy the same recurrence relation as $\mathrm{P}'_n$. So set
\[
\mathrm{Q}_n=\mathrm{Q}'_ni^n2^{\frac n2},\qquad \mathrm{R}_n=\mathrm{R}'_n(-i)^n\cdot 2^{\frac n2}.
\]
Then we get
\[
\tag{$1^{\mathit{ter}}$} n(-\mathrm{Q}'_{n+2}+\mathrm{Q}'_n)+\sqrt{2n}\,2ix\mathrm{Q}'_{n+1}+\cdots=0,
\]
\[
\tag{$1^{\mathit{quater}}$} n(-\mathrm{R}'_{n+2}+\mathrm{R}'_n)-\sqrt{2n}\cdot 2ix\mathrm{R}'_{n+1}+\cdots=0.
\]

Next set
\[
\mathrm{Q}'_{n+1}=\mathrm{Q}'_n\left(1-\frac{\beta_n}{\sqrt n}\right);\qquad \mathrm{Q}'_{n+2}=\mathrm{Q}'_{n+1}\left(1-\frac{\beta_{n+1}}{\sqrt{n+1}}\right).
\]

Relation ($1^{\mathit{ter}}$), arranged by descending powers of $n$, will read
\[
\sqrt n(\beta_n+\beta_{n+1})+\sqrt{2n}\,2ix\mathrm{Q}'_{n+1}+\cdots=0,
\]
hence
\[
\lim\beta_n=-ix\sqrt 2,\qquad\text{for}\qquad(n=\infty).
\]
If we likewise set
\[
\mathrm{R}'_{n+1}=\mathrm{R}'_n\left(1-\frac{\beta'_n}{\sqrt n}\right),
\]
we will find
\[
\lim\beta'_n=2ix\sqrt 2\Slp{h286c}.
\]

\Folio{287}%
Now take the series
\[
\sum\alpha_n\mathrm{Q}'_n
\]
and let
\[
\frac{\alpha_{n+1}}{\alpha_n}=1-\frac{\gamma_n}{\sqrt n},\qquad \lim\gamma_n=\gamma=\gamma_0+i\gamma_1.
\]

The condition for convergence will be
\[
\text{real part of }(\gamma+2ix\sqrt 2)>0.
\]

Consequently the conditions for the series
\[
\sum\alpha_n\mathrm{P}'_n
\]
to converge will read
\[
(\text{imaginary part of }x)^2<\frac18\gamma_0^2.
\]

Thus the regions of convergence are bounded by two straight lines parallel to the real axis and lying at equal distances on either side of it. A pair of these lines together forms a curve of convergence.

Likewise, suppose the coefficients of relation (1) are polynomials in $n$. In that case the preceding difficulty would be out of the way, but the method set out above would still fail if $\mathrm{F}'(1)$ were zero. Here is how we would have to proceed in this case:

1\textsuperscript{o} Suppose $\mathrm{F}'(1)$ is zero without $\sum \mathrm{B}_i$ being zero. We will set
\[
\mathrm{P}_{n+1}=\mathrm{P}_n\left(1-\frac{\beta}{\sqrt n}-\frac{\gamma_n}{n}\right).
\]

To fix ideas, suppose $k=2$. Relation (1) will read
\[
\begin{aligned} &\mathrm{Q}_2\left(1-\frac{\beta}{\sqrt{n+1}}-\frac{\gamma_{n+1}}{n+1}\right)\left(1-\frac{\beta}{\sqrt n}-\frac{\gamma_n}{n}\right)\\ &\qquad+\mathrm{Q}_1\left(1-\frac{\beta}{\sqrt n}-\frac{\gamma_n}{n}\right)+\mathrm{Q}_0=0. \end{aligned}
\]

Arranging by descending powers of $n$ and setting
\[
\mathrm{Q}_i=\mathrm{A}_in^p+\mathrm{B}_in^{p-1}+\cdots,
\]
we get
\[
\begin{aligned} &n^p(\mathrm{A}_2+\mathrm{A}_1+\mathrm{A}_0)-\beta n^{p-\frac12}(2\mathrm{A}_2+\mathrm{A}_1)+n^{p-1}(\mathrm{B}_2+\mathrm{B}_1+\mathrm{B}_0)\\ &\qquad+\mathrm{A}_2n^{p-1}\beta^2+n^{p-1}(\gamma_{n+1}\mathrm{A}_2+\gamma_n\mathrm{A}_2+\gamma_n\mathrm{A}_1)+\cdots=0. \end{aligned}
\]
Let
\[
\lim\gamma_n=\gamma,
\]
so that
\[
\lim(\gamma_{n+1}\mathrm{A}_2+\gamma_n\mathrm{A}_2+\gamma_n\mathrm{A}_1)=\gamma \mathrm{F}'(1).
\]
\Folio{288}%
Then, taking into account
\[
\begin{aligned} \mathrm{F}(1)&=\mathrm{A}_2+\mathrm{A}_1+\mathrm{A}_0&&=0,\\ \mathrm{F}'(1)&=2\mathrm{A}_2+\mathrm{A}_1&&=0, \end{aligned}
\]
and dividing by $n^{p-1}$, we get
\[
\mathrm{A}_2\beta^2+\mathrm{B}_2+\mathrm{B}_1+\mathrm{B}_0+\mathrm{H}=0,
\]
with $\mathrm{H}$ representing terms that vanish as $\frac1n$ does. So we get
\[
\beta^2=\frac{-\sum \mathrm{B}_i}{\mathrm{A}_2}.
\]

The curves of convergence have the general equation
\[
\text{real part of }\beta=\mathrm{const.}
\]

2\textsuperscript{o} Now suppose $\mathrm{F}'(1)$ and $\sum \mathrm{B}_i$ are both zero. In that case the point $z=1$ is a singular point of equation (4) in whose neighborhood the integrals are regular. (They are irregular when $\mathrm{F}'(1)$ is zero without $\sum \mathrm{B}_i$ being zero.) The roots of the determining equation will be
\[
0,\quad 1,\quad 2,\quad 3,\quad\ldots,\quad p-3,\quad \mu'\quad\text{and}\quad\mu''.
\]
If we set
\[
\mathrm{P}_{n+1}=\mathrm{P}_n\left(1-\frac{\beta_n}{n}\right),
\]
we will have
\[
\lim\beta_n=\mu+1,
\]
where $\mu$ is the one of the roots $\mu'$ and $\mu''$ with the smaller real part.

\Unit{lin8}
\begin{headc} \textbf{VIII. --- Summary.} \end{headc}

I set myself several aims in this work, but the first and most important was to contribute to the study of the integrals of linear equations in the neighborhood of a given point. Indeed, although our knowledge is fairly complete on this point when the given point is a singular point with regular integrals, we know almost nothing about irregular integrals. I thought there might be some use in showing how to find a simple function whose ratio to the integral under study tends to unity as we approach the singular point. This was a first step in the study of these irregular integrals.

\Folio{289}%
To reach this goal I had to enlist the Laplace transformation, and along the way I was led to complete the theory of this transformation, as recent advances in our knowledge of imaginary variables now allow us to do. I came across two theorems this way, which can, incidentally, be proved easily without the aid of the Laplace transformation.

First, if a linear equation of order $n$ has polynomials of degree $p$ in $x$ as coefficients, it will admit $(n-p)$ independent integrals holomorphic in the whole plane.

The second theorem can make it easier to find cases in which a linear equation admits a polynomial as an integral.

Linear differential equations bear the closest analogy to linear finite difference equations, or in other words, to linear recurrence relations between $(k+1)$ consecutive quantities
\[
u_{n+k},\quad u_{n+k-1},\quad\ldots,\quad u_{n+1},\quad u_n.
\]

The analogy extends to the results, and the same method that allows us to study the irregular integrals of differential equations gives us, in the case of recurrence relations, the limit of the ratio $\frac{u_{n+1}}{u_n}$ as $n$ goes to infinity.

We can apply this result at once to find the curves of convergence of series arranged in [recurrent] polynomials, that is, series of the form
\[
\alpha_0\mathrm{P}_0+\alpha_1\mathrm{P}_1+\cdots+\alpha_n\mathrm{P}_n+\cdots,
\]
when the $\mathrm{P}$ are polynomials in $x$ and there is a recurrence relation between $k+1$ consecutive polynomials.

These considerations show how I came to bring together in a single paper investigations that seem very different, and explain a lack of unity that I ask the reader to be kind enough to excuse.

\begin{flushleft} Paris, November~10, 1884. \end{flushleft}

\ornament
% p. 289 printer signature H. P. --- I., 37

\par\Needspace{16\baselineskip}
\clearpage
\Unit{irreg}
\Folio{290}%
\begin{headc}
{\small ON}\\[0.45em]
{\Large THE IRREGULAR INTEGRALS}\\[0.45em]
{\small OF}\\[0.45em]
{\large LINEAR EQUATIONS}
\end{headc}

\shortline
\begin{headu}
\emph{Acta mathematica}, vol.~8, pp.~295--344 (1886).
\end{headu}
\shortline

\Joined\Unit{irr1}
\begin{headc}
\textbf{I. --- Asymptotic series.}
\end{headc}

Every mathematician knows the curious properties of Stirling's series. This series
\[
\log\Gamma(x+1)=\frac{1}{2}\log(2\pi)+\left(x+\frac{1}{2}\right)\log x-x+\frac{\mathrm{B}_1}{1\cdot 2}\frac{1}{x}-\frac{\mathrm{B}_2}{3\cdot 4}\frac{1}{x^2}+\frac{\mathrm{B}_3}{5\cdot 6}\frac{1}{x^3}\Slp{h290a}-\ldots
\]
is always divergent. Yet we can legitimately use it for very large values of $x$. Indeed, after decreasing very rapidly, the terms go on to grow beyond all bounds. But if we stop at the smallest term, the error in the value of $\log\Gamma(x+1)$ is very small.

In other words, Stirling's series represents the function $\log\Gamma(x+1)$ asymptotically. That is, if $\mathrm{S}_n$ is the sum of the first terms of the series up to and including the term
\[
\pm\frac{\mathrm{B}_n}{2n(2n-1)}\frac{1}{x^n},
\]
the expression
\[
x^{n+1}[\log\Gamma(x+1)-\mathrm{S}_n]
\]
will tend to zero as $x$ grows indefinitely.

There are obviously infinitely many series whose terms decrease
\Folio{291}%
very rapidly and then grow beyond all bounds. If, for example,
\[
\mathrm{A}_1,\quad \mathrm{A}_2,\quad \ldots,\quad \mathrm{A}_n,\quad \ldots
\]
is a sequence of numbers all less than $1$ that do not tend to zero, the series
\[
\frac{\mathrm{A}_1}{x}\cdot 1+\frac{\mathrm{A}_2}{x^2}\cdot 1\cdot 2+\ldots+\frac{\mathrm{A}_n}{x^n}\cdot 1\cdot 2\cdot 3\ldots n+\ldots
\]
will be divergent, and we will find terms in it as large as we please. Still, if $x$ is very large, the first terms decrease very rapidly. Thus if $x=n$ and $n$ is very large, the $n$\textsuperscript{th} term
\[
\frac{\mathrm{A}_n}{n^n}1\cdot 2\ldots n<1\left(1-\frac{1}{n}\right)\left(1-\frac{2}{n}\right)\ldots\left(1-\frac{n-1}{n}\right)<ne^{-n}
\]
is extremely small.

I will say that a divergent series
\[
\tag{1}
\mathrm{A}_0+\frac{\mathrm{A}_1}{x}+\frac{\mathrm{A}_2}{x^2}+\ldots+\frac{\mathrm{A}_n}{x^n}+\ldots,
\]
in which the sum of the first $(n+1)$ terms is $\mathrm{S}_n$, represents a function $\mathrm{J}(x)$ \emph{asymptotically} if the expression
\[
x^n(\mathrm{J}-\mathrm{S}_n)
\]
tends to zero as $x$ grows indefinitely. Indeed, if $x$ is sufficiently large, we will have
\[
x^n(\mathrm{J}-\mathrm{S}_n)<\varepsilon,
\]
with $\varepsilon$ very small. The error
\[
\mathrm{J}-\mathrm{S}_n=\frac{\varepsilon}{x^n}
\]
in the function $\mathrm{J}$ when we take the first $n+1$ terms of the series is then extremely small. Moreover, it is much smaller than the error we make by taking only $n$ terms, which is equal to
\[
\mathrm{J}-\mathrm{S}_{n-1}=\frac{\mathrm{A}_n+\varepsilon}{x^n},
\]
with $\varepsilon$ very small and $\mathrm{A}_n$ finite.

It follows that series (1) will behave just like Stirling's series. If $x$ is very large, its terms will first decrease rapidly and then grow beyond all bounds, and despite its divergence we will be justified in using it to calculate $\mathrm{J}$. For brevity I will also sometimes call series (1) an \emph{asymptotic series}.

\Folio{292}%
We can multiply two asymptotic series by one another using the same rules as for ordinary series. Indeed, suppose that, asymptotically,
\[
\tag{2}
\left\{
\begin{aligned}
\mathrm{J}(x)&=\mathrm{A}_0+\frac{\mathrm{A}_1}{x}+\frac{\mathrm{A}_2}{x^2}+\ldots+\frac{\mathrm{A}_n}{x^n}+\ldots,\\
\mathrm{J}'(x)&=\mathrm{A}'_0+\frac{\mathrm{A}'_1}{x}+\frac{\mathrm{A}'_2}{x^2}+\ldots+\frac{\mathrm{A}'_n}{x^n}+\ldots,
\end{aligned}
\right.
\]
where $\mathrm{S}_n$ and $\mathrm{S}'_n$ are defined as above,
\[
\begin{aligned}
\mathrm{S}_n&=\mathrm{A}_0+\frac{\mathrm{A}_1}{x}+\ldots+\frac{\mathrm{A}_n}{x^n},\\
\mathrm{S}'_n&=\mathrm{A}'_0+\frac{\mathrm{A}'_1}{x}+\ldots+\frac{\mathrm{A}'_n}{x^n}.
\end{aligned}
\]
The two equations (2) mean that
\[
\tag{3}
\lim_{x=\infty}x^n(\mathrm{J}-\mathrm{S}_n)=\lim_{x=\infty}x^n(\mathrm{J}'-\mathrm{S}'_n)=0.
\]

Let us multiply our two series by the same rule we would use if they were convergent. Let their product be
\[
\Sigma=\mathrm{B}_0+\frac{\mathrm{B}_1}{x}+\frac{\mathrm{B}_2}{x^2}+\ldots+\frac{\mathrm{B}_n}{x^n}+\ldots
\]
and let $\Sigma_n$ be the sum of its first $n+1$ terms.

Since $\mathrm{S}_n$, $\mathrm{S}'_n$, and $\Sigma_n$ are simply polynomials in $\dfrac{1}{x}$, we will obviously have
\[
\lim x^n(\mathrm{S}_n\mathrm{S}'_n-\Sigma_n)=0.
\]
In addition, we have
\[
\lim\frac{\mathrm{J}}{\mathrm{S}_n}=\lim\frac{\mathrm{J}'}{\mathrm{S}'_n}=1,\qquad
\lim\frac{\mathrm{J}}{\mathrm{A}_0}=\lim\frac{\mathrm{J}'}{\mathrm{A}'_0}=1.
\]
This follows immediately from equations (3).

We then have
\[
\begin{gathered}
\mathrm{J}=\mathrm{S}_n+\frac{\varepsilon}{x^n},\qquad \mathrm{J}'=\mathrm{S}'_n+\frac{\varepsilon'}{x^n},\\
\lim\varepsilon=\lim\varepsilon'=0,
\end{gathered}
\]
so that
\[
\mathrm{J}\mathrm{J}'=\mathrm{S}_n\mathrm{S}'_n+\frac{\mathrm{S}'_n\varepsilon+\mathrm{S}_n\varepsilon'+\dfrac{\varepsilon\varepsilon'}{x^n}}{x^n}.
\]
$\mathrm{S}'_n$ tends to $\mathrm{A}'_0$ and $\varepsilon$ to zero, so $\mathrm{S}'_n\varepsilon$ tends to zero. Similarly, $\mathrm{S}_n\varepsilon'$ and $\dfrac{\varepsilon\varepsilon'}{x^n}$ tend to zero. Thus
\[
\lim x^n(\mathrm{J}\mathrm{J}'-\mathrm{S}_n\mathrm{S}'_n)=0
\]
and consequently
\[
\lim x^n(\mathrm{J}\mathrm{J}'-\Sigma_n)=0,
\]
\Folio{293}%
which means that we have, asymptotically,
\[
\tag*{\text{Q. E. D.}}
\mathrm{J}\mathrm{J}'=\mathrm{B}_0+\frac{\mathrm{B}_1}{x}+\frac{\mathrm{B}_2}{x^2}+\ldots..
\]

In particular, we may square an asymptotic series or raise it to any power. Now let
\[
\tag{4}
\mathrm{F}(z)=\mathrm{B}_0+\mathrm{B}_1z+\ldots+\mathrm{B}_nz^n+\ldots
\]
be a holomorphic function of $z$ in the neighborhood of $z=0$. This time the series on the right-hand side will be convergent. Let
\[
\mathrm{S}=\mathrm{A}_0+\frac{\mathrm{A}_1}{x}+\ldots
\]
be a divergent series representing a function $\mathrm{J}$ asymptotically. If we raise the series $\mathrm{S}-\mathrm{A}_0$ to the power $n$ by the same rule as if it were convergent, we will get a series $(\mathrm{S}-\mathrm{A}_0)^n$ ordered in powers of $\dfrac{1}{x}$ and representing $(\mathrm{J}-\mathrm{A}_0)^n$ asymptotically.

Next, let us form the divergent series
\[
\mathrm{B}_0+\mathrm{B}_1(\mathrm{S}-\mathrm{A}_0)+\ldots+\mathrm{B}_n(\mathrm{S}-\mathrm{A}_0)^n+\ldots
\]
and arrange it in increasing powers of $\dfrac{1}{x}$. We will get a divergent series
\[
\Sigma=\mathrm{C}_0+\frac{\mathrm{C}_1}{x}+\frac{\mathrm{C}_2}{x^2}+\ldots+\frac{\mathrm{C}_n}{x^n}+\ldots,
\]
in which the sum of the first $(n+1)$ terms will be $\Sigma_n$. I say that it will represent the function $\mathrm{F}(\mathrm{J}-\mathrm{A}_0)$ asymptotically.

Indeed, $\Sigma_n$ and
\[
\Sigma'_n=\mathrm{B}_0+\mathrm{B}_1(\mathrm{S}_n-\mathrm{A}_0)+\mathrm{B}_2(\mathrm{S}_n-\mathrm{A}_0)^2+\ldots+\mathrm{B}_n(\mathrm{S}_n-\mathrm{A}_0)^n
\]
are two polynomials in $\dfrac{1}{x}$ whose terms of degree less than $(n+1)$ do not differ. So we will have
\[
\lim_{x=\infty}x^n(\Sigma_n-\Sigma'_n)=0.
\]

I now say that
\[
\lim x^n[\mathrm{F}(\mathrm{J}-\mathrm{A}_0)-\Sigma'_n]=0.
\]
Indeed, we will obviously have
\[
\lim x^n[\mathrm{B}_k(\mathrm{J}-\mathrm{A}_0)^k-\mathrm{B}_k(\mathrm{S}_n-\mathrm{A}_0)^k]=0,
\]
\Folio{294}%
since $(\mathrm{S}-\mathrm{A}_0)^k$ represents $(\mathrm{J}-\mathrm{A}_0)^k$ asymptotically. Setting
\[
\mathrm{T}_n=\mathrm{B}_0+\mathrm{B}_1(\mathrm{J}-\mathrm{A}_0)+\ldots+\mathrm{B}_n(\mathrm{J}-\mathrm{A}_0)^n,
\]
we get
\[
\lim x^n(\mathrm{T}_n-\Sigma'_n)=0.
\]
It remains to prove that
\[
\lim x^n(\mathrm{F}-\mathrm{T}_n)=0.
\]
Now we have
\[
\mathrm{F}-\mathrm{T}_n=\mathrm{B}_{n+1}(\mathrm{J}-\mathrm{A}_0)^{n+1}+\mathrm{B}_{n+2}(\mathrm{J}-\mathrm{A}_0)^{n+2}+\ldots
\]
or, since series (4) is convergent,
\[
|\mathrm{F}-\mathrm{T}_n|<\mathrm{M}|\mathrm{J}-\mathrm{A}_0|^{n+1}<\mathrm{M}|x(\mathrm{J}-\mathrm{A}_0)|^{n+1}\frac{1}{x^{n+1}},
\]
with $\mathrm{M}$ an assignable positive constant. Now we have
\[
\lim x(\mathrm{J}-\mathrm{A}_0)=\mathrm{A}_1,\qquad \lim x^n\frac{1}{x^{n+1}}=0,
\]
so
\[
\tag*{\text{Q. E. D.}}
\lim x^n|\mathrm{F}-\mathrm{T}_n|=0.
\]

Thus we may substitute an asymptotic series into the expansion of a holomorphic function just as we would a convergent series.

For example, let
\[
\mathrm{S}=\frac{\mathrm{A}_1}{x}+\frac{\mathrm{A}_2}{x^2}+\ldots
\]
be a series representing a function $\mathrm{J}$ asymptotically. Let us square it, cube it, and so on, and call the resulting divergent series $\mathrm{S}^2$, $\mathrm{S}^3$, \ldots.

Let us form the series
\[
1+\mathrm{S}+\mathrm{S}^2+\mathrm{S}^3+\ldots+\mathrm{S}^n+\ldots
\]
and arrange it in increasing powers of $\dfrac{1}{x}$. We will get a series $\Sigma$ that represents the function
\[
\frac{1}{1-\mathrm{J}}
\]
asymptotically. This shows that we can divide one asymptotic series by another provided that the first term $\mathrm{A}_0$ of the divisor series is nonzero.

Indeed, if for example we have
\[
\begin{aligned}
\mathrm{S}&=\mathrm{A}_0+\frac{\mathrm{A}_1}{x}+\ldots=\mathrm{J},\\
\mathrm{S}'&=\mathrm{A}'_0+\frac{\mathrm{A}'_1}{x}+\ldots=\mathrm{J}',
\end{aligned}
\]
\Folio{295}%
the series $\dfrac{\mathrm{J}'}{\mathrm{J}}$ will be represented asymptotically by the divergent series
\[
\frac{\mathrm{S}'}{\mathrm{A}_0}+\frac{\mathrm{S}'}{\mathrm{A}_0^2}(\mathrm{A}_0-\mathrm{S})+\frac{\mathrm{S}'}{\mathrm{A}_0^3}(\mathrm{A}_0-\mathrm{S})^2+\ldots,
\]
which is easy to form.

We may integrate an asymptotic series [term by term]. Thus if we have, asymptotically,
\[
\mathrm{J}=\frac{\mathrm{A}_2}{x^2}+\frac{\mathrm{A}_3}{x^3}+\ldots+\frac{\mathrm{A}_n}{x^n}+\ldots=\mathrm{S},
\]
I say that we will have, asymptotically,
\[
\int_x^\infty \mathrm{J}\,dx=\frac{\mathrm{A}_2}{x}+\frac{\mathrm{A}_3}{2x^2}+\ldots+\frac{\mathrm{A}_n}{(n-1)x^{n-1}}+\ldots=\mathrm{S}'.
\]

Indeed, the first equation means that we can take $x$ large enough that
\[
|\mathrm{J}-\mathrm{S}_n|<\frac{\varepsilon}{x^n},
\]
however small $\varepsilon$ may be.

We deduce that
\[
\left|\int_x^\infty \mathrm{J}\,dx-\int_x^\infty \mathrm{S}_n\,dx\right|<\frac{\varepsilon}{(n-1)x^{n-1}},
\]
which means that $\mathrm{S}'$ represents $\int \mathrm{J}\,dx$ asymptotically.
\begin{flushright}Q. E. D.\end{flushright}

Differentiating an asymptotic series [term by term], on the other hand, would not be permitted.

If $\mathrm{F}$, $\Phi$, and $\mathrm{J}$ are three functions of $x$, we will sometimes also say that $\mathrm{J}$ is represented asymptotically by the series
\[
\Phi+\mathrm{F}\mathrm{A}_0+\frac{\mathrm{F}\mathrm{A}_1}{x}+\frac{\mathrm{F}\mathrm{A}_2}{x^2}+\ldots
\]
when the series
\[
\mathrm{A}_0+\frac{\mathrm{A}_1}{x}+\frac{\mathrm{A}_2}{x^2}+\ldots
\]
represents the function $\dfrac{\mathrm{J}-\Phi}{\mathrm{F}}$ asymptotically.

It follows, for example, from the preceding analysis that if we set
\[
\mathrm{F}=e^{-x}x^x\sqrt{2\pi x},
\]
\Folio{296}%
we will have, asymptotically,
\[
\Gamma(x+1)=\mathrm{F}+\frac{\mathrm{C}_1\mathrm{F}}{x}+\frac{\mathrm{C}_2\mathrm{F}}{x^2}+\ldots,
\]
where the $\mathrm{C}$ are coefficients that are easy to calculate. The first few are
\[
\mathrm{C}_1=\frac{\mathrm{B}_1}{1\cdot 2},\qquad \mathrm{C}_2=-\frac{\mathrm{B}_2}{3\cdot 4}+\frac{\mathrm{B}_1^2}{8},\qquad \ldots.
\]

So far we have said that $x$ grows indefinitely, without saying how. It was understood, though, that this variable grew through positive real values. It is obvious, however, that the theory is unchanged if we suppose that $x$ tends to infinity with a fixed argument other than zero.

Here is a very important observation for what follows. A divergent series cannot represent one and the same function $\mathrm{J}$ for every argument with which $x$ tends to infinity.

Indeed, I say that
\[
x^2\left(\mathrm{J}-\mathrm{A}_0-\frac{\mathrm{A}_1}{x}-\frac{\mathrm{A}_2}{x^2}\right)
\]
cannot tend to zero for all arguments of $x$ (or at least cannot tend to zero uniformly). Otherwise $\mathrm{J}$ would be a holomorphic function of $\dfrac{1}{x}$, and the series would be convergent.

We may ask whether, for a given argument of $x$, one and the same series can represent several different functions asymptotically. The answer must be yes.

To see this, we need only check that there are functions $\mathrm{J}$ represented asymptotically by a series all of whose terms are zero, that is, functions such that
\[
\lim \mathrm{J}x^n=0
\]
whatever $n$ may be, as $x$ grows indefinitely through positive values.

This is indeed the case for the function
\[
\mathrm{J}=e^{-x}.
\]

On the other hand, for a given argument of $x$, one and the same function can be represented asymptotically by only one series.

\Folio{297}%
\Unit{irr2}
\begin{headc}
\textbf{II. --- Normal series.}
\end{headc}

I will now briefly recall the main results Mr. Fuchs and Mr. Thomé obtained on linear equations.

Let
\[
\tag{1}
\mathrm{P}_n\frac{d^ny}{dx^n}+\mathrm{P}_{n-1}\frac{d^{n-1}y}{dx^{n-1}}+\ldots+\mathrm{P}_1\frac{dy}{dx}+\mathrm{P}_0y=0
\]
be an equation in which the coefficients $\mathrm{P}$ are polynomials in $x$. I propose to study the integrals for very large values of $|x|$.

If the degrees of the polynomials $\mathrm{P}_n$, $\mathrm{P}_{n-1}$, \ldots, $\mathrm{P}_0$ decrease at every step, there are $n$ series of the following form
\[
\tag{2}
x^\alpha\left(\mathrm{A}_0+\frac{\mathrm{A}_1}{x}+\frac{\mathrm{A}_2}{x^2}+\ldots\right)
\]
that formally satisfy the equation and that, moreover, converge if $|x|$ is large enough. In other words, there are $n$ regular integrals.

The values of $\alpha$ are given by a certain determining equation. There is an exception if the difference between two roots of this equation becomes an integer. In that case $\log x$ can enter the series.

If the degrees of the polynomials $\mathrm{P}$ never increase but do not always decrease, and if the degree of $\mathrm{P}_0$ is less than that of $\mathrm{P}_n$, in some cases there are $m$ series of the form (2) $(m<n)$ that formally satisfy the equation, but they do not always converge.

Finally, setting aside certain limited and exceptional cases that I will discuss later, one can prove that there are $n$ series of the following form
\[
\tag{3}
e^{\mathrm{Q}}x^\alpha\left(\mathrm{A}_0+\frac{\mathrm{A}_1}{x}+\frac{\mathrm{A}_2}{x^2}+\ldots\right)
\]
that formally satisfy the equation, with $\mathrm{Q}$ a polynomial in $x$. A series of this kind will be called a \emph{normal} series, and its \emph{order} will be $p$ if the polynomial $\mathrm{Q}$ is of order $p$.

Unfortunately, these normal series do not always converge. If one of them converges, we will say that the equation admits a \emph{normal integral}. But that will happen only in exceptional cases.

Let us now examine several exceptional cases.

Assuming that the polynomial $\mathrm{Q}$ is known, $\alpha$ will be given by a
\Folio{298}%
determining equation. If this equation has two or more roots that differ from one another by an integer, there may be an exception, and in place of a normal series proper we may find a series of the following form
\[
e^{\mathrm{Q}} x^\alpha[\psi_0+\log x\cdot\psi_1+\log^2 x\cdot\psi_2+\ldots+\log^q x\cdot\psi_q],
\]
where the $\psi$ are series ordered in increasing powers of $\dfrac{1}{x}$.

We will call a series of this kind a \emph{logarithmic normal series} of order $p$.

Let $a$ be the coefficient of $x^p$ in $\mathrm{Q}$, and suppose that none of the normal series satisfying equation (1) is of order greater than $p$. Then $a$ will be given by a certain equation that is easy to form.

If this equation has multiple roots, the method for forming normal series may break down. In a thesis recently defended before the Paris Faculty of Sciences, Mr. Fabry has shown that in this case we can form series of the following form
\[
e^{\mathrm{Q}}x^\alpha\psi,
\]
where $\mathrm{Q}$ is a polynomial of degree $>(p-1)n$ and $\leqq pn$ in $x^{\frac{1}{n}}$, and where $\psi$ is ordered in increasing powers of $x^{-\frac{1}{n}}$. These series, generally divergent, formally satisfy equation (1).

I will call a series of this kind an \emph{abnormal series} of order $p$.

Let us see how the order of the normal series is related to the degree of the polynomials $\mathrm{P}$. Let $\mathrm{M}_i$ be the degree of $\mathrm{P}_i$. Let
\[
\mathrm{N}_i=\frac{\mathrm{M}_i-\mathrm{M}_n}{n-i}.
\]
Let $h$ be the largest of the $n$ quantities $\mathrm{N}_i$. Let $p$ be the integer that equals $h$ or is immediately above it. We find that all the normal or abnormal series that formally satisfy equation (1) are of order at most $p$.

I will prove the converse.

I will call the number $h$ the \emph{rank} of equation (1). I will show that if $n$ normal series of order at most $p$ formally satisfy a linear equation of the form (1), then that equation is of rank at most $p$.

Indeed, dividing the equation by $\mathrm{P}_n$, we can write it as
\[
\frac{d^ny}{dx^n}+\mathrm{F}_{n-1}\frac{d^{n-1}y}{dx^{n-1}}+\mathrm{F}_{n-2}\frac{d^{n-2}y}{dx^{n-2}}+\ldots+\mathrm{F}_1\frac{dy}{dx}+\mathrm{F}_0y=0,
\]
where the $\mathrm{F}$ are convergent series ordered in
\Folio{299}%
decreasing powers of $x$. The series $\mathrm{F}_i$ will begin with a term $x^{\mathrm{M}_i-\mathrm{M}_n}$ and at least one of the series $\mathrm{F}_i$ will begin with a term $x^{h(n-i)}$.

With this understood, let
\[
\mathrm{S}_1,\quad \mathrm{S}_2,\quad \ldots,\quad \mathrm{S}_n
\]
be $n$ normal series of order $p$ that formally satisfy the equation. Let us call $\mathrm{S}_i^k$ the $k$\textsuperscript{th} derivative of $\mathrm{S}_i$, formed by the ordinary rules of calculus, differentiating each term as if the series were convergent and then putting the terms in order. Let us form an array with $n$ rows and $(n+1)$ columns in which the $i$\textsuperscript{th} entry in the first column is $\mathrm{S}_i$ and the $i$\textsuperscript{th} entry in the $(k+1)$\textsuperscript{th} column is $\mathrm{S}_i^k$. Let $\Delta_k$ be the determinant formed by deleting the $k$\textsuperscript{th} column of the array. We will calculate this determinant by the usual rules, and we will get a divergent series that we will order in the same way as the series $\mathrm{S}$.

As for the quotient
\[
\frac{\Delta_{i+1}}{\Delta_{n+1}},
\]
if we carry out the division by the ordinary rule for dividing series, we get a series ordered in decreasing powers of $x$. It must be identical to $\pm \mathrm{F}_i$, and so it is convergent.

But it is easy to see from the very way the series is formed that it can only begin with a term of order at most $p(n-i)$ in $x$.

So we have
\[
\tag*{\text{Q. E. D.}}
h\leqq p.
\]

Moreover, suppose we have an equation of rank $(p+1)$, and that we form the equation giving the coefficient of $x^{p+1}$ in the polynomials $\mathrm{Q}$. If all the normal series were of order $p$ or below, all the roots of this equation would have to be zero, and it is easy to see that the rank of the differential equation would then drop.

\Unit{irr3}
\begin{headc}
\textbf{III. --- The first-order case.}
\end{headc}

We will begin by restricting ourselves to the case where all the normal series are of first order, that is, where in the equation
\[
\tag{1}
\mathrm{P}_n\frac{d^ny}{dx^n}+\mathrm{P}_{n-1}\frac{d^{n-1}y}{dx^{n-1}}+\ldots+\mathrm{P}_1\frac{dy}{dx}+\mathrm{P}_0y=0
\]
none of the polynomials $\mathrm{P}$ has degree exceeding the degree $m$ of $\mathrm{P}_n$. Let $\mathrm{A}_i$ then be
\Folio{300}%
the coefficient of $x^m$ in $\mathrm{P}_i$. We will form the equation
\[
\mathrm{A}_na^n+\mathrm{A}_{n-1}a^{n-1}+\ldots+\mathrm{A}_1a+\mathrm{A}_0=0.
\]

Let $a_1$, $a_2$, \ldots, $a_n$ be the roots of this equation. I will first suppose that they are all distinct. Equation (1) will then be satisfied by $n$ first-order normal series of the following form
\[
e^{a_1x}x^{\alpha_1}\varphi_1,\quad e^{a_2x}x^{\alpha_2}\varphi_2,\quad \ldots,\quad e^{a_nx}x^{\alpha_n}\varphi_n,
\]
where $\alpha_1$, $\alpha_2$, \ldots, $\alpha_n$ are suitably chosen constants and $\varphi_1$, $\varphi_2$, \ldots, $\varphi_n$ are series ordered in increasing powers of $\dfrac{1}{x}$.

Let us consider the Laplace transform of our equation (1). For this I refer to my memoir \emph{sur les équations linéaires aux différentielles ordinaires et aux différences finies}, published in volume 7 of the \emph{American Journal of Mathematics}\footnote{This volume, p.~226.}. This transform can be written
\[
\tag{3}
\mathrm{Q}_m\frac{d^mv}{dz^m}+\mathrm{Q}_{m-1}\frac{d^{m-1}v}{dz^{m-1}}+\ldots+\mathrm{Q}_1\frac{dv}{dz}+\mathrm{Q}_0v=0.
\]
The $\mathrm{Q}$ are polynomials of degree at most $n$ in $z$, and we have
\[
\mathrm{Q}_m=(z-a_1)(z-a_2)\ldots(z-a_n).
\]
Equation (3) then admits $n$ simple singular points,
\[
z=a_1,\quad z=a_2,\quad \ldots,\quad z=a_n.
\]

Let us form the determining equation for the singular point $z=a_i$. The roots of this equation will be
\[
0,\quad 1,\quad 2,\quad \ldots,\quad m-2,\quad \beta_i.
\]
I will first suppose that $\beta_i$ is neither a positive nor a negative integer. There will then be $(m-1)$ integrals of equation (3) that are holomorphic in the neighborhood of the point $z=a_i$ and an $m$\textsuperscript{th}, which I will call $v_i$ and which will have the following form
\[
\tag{4}
v_i=(z-a_i)^{\beta_i}+\mathrm{C}_1(z-a_i)^{\beta_i+1}+\mathrm{C}_2(z-a_i)^{\beta_i+2}+\ldots..
\]

Let us now construct a closed contour $k_i$ as follows. With the point $a_i$ as center and a very small radius, let us draw a circle. Through the point $a_i$
\Folio{301}%
let us draw a straight line parallel to the axis of real quantities and extend it indefinitely in the direction of negative real quantities. It will intersect our small circle at a certain point $b_i$. We now form the contour $k_i$ as follows. We first follow the line I just defined from infinity to the point $b_i$, then go around the small circle back to the point $b_i$, and finally return from the point $b_i$ to infinity along the line.

If we go back to the memoir cited (\emph{American Journal of Mathematics}, vol.~7), we will see that the following integral
\[
\mathrm{J}_i=\int v_i e^{zx}\,dz
\]
taken along the contour $k_i$ is an integral of equation (1) provided that the real part of $x$ is sufficiently large, and in particular if $x$ is positive and very large.

We will split this integral $\mathrm{J}_i$ into three others,
\[
\mathrm{J}_i=\mathrm{J}'_i+\mathrm{J}''_i+\mathrm{J}'''_i.
\]
The first, $\mathrm{J}'_i$, is taken along our line from infinity to $b_i$. The second, $\mathrm{J}''_i$, is taken along the small circle centered at the point $a_i$ and passing through the point $b_i$. The third, $\mathrm{J}'''_i$, is taken along the line on the way back from $b_i$ to infinity.

I showed in the memoir cited that we can find two quantities $\mathrm{D}$ and $\mathrm{D}'$ such that
\[
\lim\frac{\mathrm{J}'_i}{x^{-1}e^{b_ix}}=\mathrm{D},\qquad \lim\frac{\mathrm{J}'''_i}{x^{-1}e^{b_ix}}=\mathrm{D}',
\]
as $x$ tends to infinity through positive real values.

Since, by construction, the real part of $b_i$ is less than that of $a_i$, we can conclude that
\[
\lim x^qe^{-a_ix}(\mathrm{J}'_i+\mathrm{J}'''_i)=0,
\]
whatever $q$ may be.

Let us write
\[
v_i=(z-a_i)^{\beta_i}+\mathrm{C}_1(z-a_i)^{\beta_i+1}+\ldots+\mathrm{C}_k(z-a_i)^{\beta_i+k}+\mathrm{R}_k,
\]
where $\mathrm{R}_k$ is the remainder of series (4). I can take the radius of our small circle small enough for this series to converge.

We then have
\[
\mathrm{J}''_i=\int(z-a_i)^{\beta_i}e^{zx}\,dz+\ldots+\mathrm{C}_k\int(z-a_i)^{\beta_i+k}e^{zx}\,dz+\int \mathrm{R}_ke^{zx}\,dz,
\]
where the integrals are taken along the small circle.

\Folio{302}%
I showed in the memoir cited that the following expression
\[
x^qe^{-a_ix}\int \mathrm{R}_ke^{zx}\,dz
\]
tends to zero \emph{uniformly} for all values of $x$ as $k$ grows indefinitely.

Moreover, this holds whatever $q$ may be.

On the other hand, the following expression
\[
\int(z-a_i)^h e^{zx}\,dz
\]
is represented asymptotically by the expression
\[
(e^{2i\pi h}-1)\Gamma(h+1)x^{-h-1}e^{a_ix}.
\]

I mean that the difference between these two expressions, multiplied by $x^qe^{-a_ix}$, tends to zero as $x$ grows indefinitely.

It follows that $\mathrm{J}''_i$, and consequently $\mathrm{J}_i$, is represented asymptotically by the following series
\[
\begin{aligned}
&\frac{e^{2i\pi\beta_i}-1}{x^{\beta_i+1}}e^{a_ix}\Gamma(\beta_i+1)+\mathrm{C}_1\frac{e^{2i\pi\beta_i}-1}{x^{\beta_i+2}}e^{a_ix}\Gamma(\beta_i+2)\\
&\qquad {}+\mathrm{C}_2\frac{e^{2i\pi\beta_i}-1}{x^{\beta_i+3}}e^{a_ix}\Gamma(\beta_i+3)+\ldots.
\end{aligned}
\]
Now it is easy to check that this series is just the normal series
\[
e^{a_ix}x^{\alpha_i}\varphi_i
\]
that we defined above. (We have $\alpha_i=-\beta_i-1$.)

Thus, \emph{a first-order normal series, even when it is divergent, asymptotically represents one of the integrals of the equation it formally satisfies.}

Up to a constant factor, this normal series can be written
\[
\frac{e^{a_ix}}{x^{\beta_i+1}}+\mathrm{C}_1(\beta_i+1)\frac{e^{a_ix}}{x^{\beta_i+2}}+\mathrm{C}_2(\beta_i+1)(\beta_i+2)\frac{e^{a_ix}}{x^{\beta_i+3}}+\ldots..
\]

Thus, to each simple singular point of equation (3) there will correspond an integral of equation (1) and a normal series that represents it asymptotically. So far I have supposed that $x$ tends to infinity through positive real values, but this remains true when $x$ tends to infinity with a given argument other than zero.

\Folio{303}%
There is one thing, however, that we must watch for. To each singular point $a_i$ there corresponds an integral of (1), whatever the argument of $x$ may be. But when this argument varies, the integral does not stay the same. For certain values of the argument, the integral changes abruptly into another that is not its analytic continuation. I explained this in detail in section V of the memoir cited.

Since the same normal series always corresponds to a given singular point, it follows that the same normal series will not represent the same integral asymptotically as the argument $x$ varies, except in exceptional cases.

Let us now turn to the particular cases.

We will first suppose that, with $\beta_i$ an integer, the integral $v_i$ contains a logarithm. Let
\[
v_i=\varphi+\log(z-a_i)\psi,
\]
where $\varphi$ and $\psi$ are holomorphic in the neighborhood of $z=a_i$. We will then have
\[
\mathrm{J}_i=\int e^{zx}[\varphi+\psi\log(z-a_i)]\,dz=\int e^{zx}\psi\,dz\log(z-a_i),
\]
the integrals being taken along $k_i$. Here too we will have
\[
\mathrm{J}_i=\mathrm{J}'_i+\mathrm{J}''_i+\mathrm{J}'''_i,
\]
on dividing the contour $k_i$ into three parts as above. In addition,
\[
\lim x^qe^{-a_ix}(\mathrm{J}'_i+\mathrm{J}'''_i)=0.
\]

Let
\[
\psi=\mathrm{C}_0(z-a_i)^{\beta_i}+\mathrm{C}_1(z-a_i)^{\beta_i+1}+\ldots
\]
be a series that we suppose converges all along the small circle.

We will then have
\[
x^qe^{-a_ix}\mathrm{J}''_i=\sum \mathrm{C}_k\int(z-a_i)^{\beta_i+k}e^{zx}\log(z-a_i)e^{-a_ix}x^q\,dz,
\]
where the integral is taken along the small circle. The series on the right-hand side will converge uniformly whatever $x$ may be, as we said above. It remains, then, to find the asymptotic value of the integral
\[
j_{i,k}=\int(z-a_i)^{\beta_i+k}e^{zx}\log(z-a_i)\,dz
\]
taken along the small circle. On the other hand, let us call $j_{ik}$ the same integral taken along the whole contour $k_i$ and split it into three parts,
\[
j_{ik}=j'_{ik}+j''_{ik}+j'''_{ik},
\]
\Folio{304}%
just as we did with the integral $\mathrm{J}_i$ itself. We will again have
\[
\lim x^qe^{-a_ix}(j'_{ik}+j'''_{ik})=0,
\]
so the asymptotic value of $j''_{ik}$ will be the same as that of $j_{ik}$.

Let us therefore calculate $j_{ik}$. We have
\[
\int(z-a_i)^h e^{zx}\,dz=(e^{2i\pi h}-1)\Gamma(h+1)x^{-h-1}e^{a_ix},
\]
when the integral is taken along the contour $k_i$. Differentiating with respect to $h$, we get
\[
\begin{aligned}
\int(z-a_i)^h e^{zx}\log(z-a_i)\,dz={}&2i\pi e^{2i\pi h}\Gamma(h+1)x^{-h-1}e^{a_ix}\\
&{}+(e^{2i\pi h}-1)\mathrm{D},
\end{aligned}
\]
where $\mathrm{D}$ denotes the derivative of $\Gamma(h+1)x^{-h-1}e^{a_ix}$ with respect to $h$. If we set $h=\beta_i+k$ and take into account the fact that $\beta_i$ is an integer, we get
\[
j_{ik}=2i\pi\Gamma(\beta_i+k+1)x^{-\beta_i-k-1}e^{a_ix}.
\]
It follows that $\mathrm{J}_i$ is represented asymptotically by the series
\[
\sum \mathrm{C}_kj_{ik}=2i\pi\sum \mathrm{C}_k\Gamma(\beta_i+k+1)x^{-\beta_i-k-1}e^{a_ix},
\]
which is precisely the normal series
\[
e^{a_ix}x^{\alpha_i}\varphi_i.
\]

So the theorem proved above still holds in this case.

The formula giving $\mathrm{J}_i$ when we know $v_i$ fails if $\beta_i$ is a positive integer and there is no logarithm in the integral $v_i$, for then the integral
\[
\int v_i e^{zx}\,dz
\]
taken along the contour $k_i$ is zero. We should then replace the contour $k_i$ with a different path of integration. For this path we take a straight line drawn from $a_i$ parallel to the axis of real quantities and extended indefinitely in the direction of negative real quantities. We will see in this way that the theorem still holds. I must add that if $\beta_i$ is a positive integer and $v_i$ contains no logarithm, then $\beta_i$ will have to be greater than $(m-1)$.

Consider, for example, the equation
\[
x^2\frac{d^2y}{dx^2}=(\alpha^2 x^2+2)y,
\]
\Folio{305}%
which admits the integrals
\[
e^{\alpha x}\left(\frac{1}{x}-\alpha\right)\quad\text{and}\quad e^{-\alpha x}\left(\frac{1}{x}+\alpha\right)
\]
and whose Laplace transform is
\[
(z^2-\alpha^2)\frac{d^2v}{dz^2}+4z\frac{dv}{dz}=0,
\]
which admits the integrals
\[
v_0=1\quad\text{and}\quad v_1=\int\frac{dz}{(z^2-\alpha^2)^2}=\mathrm{F}+\mathrm{C}\log\frac{z-\alpha}{z+\alpha},
\]
where $\mathrm{C}$ is a constant and $\mathrm{F}$ a rational function.

We will consider two closed contours $k$ and $k'$, formed like the contour $k_1$ defined above, the first enclosing the point $\alpha$ and the second the point $-\alpha$. We will then take the integrals
\[
\int_k v_1 e^{zx}\,dz\quad\text{and}\quad \int_{k'} v_1 e^{zx}\,dz
\]
and so get two integrals of the equation in $y$. Now, up to the constant factor $-4\alpha^3$, we have
\[
v_1=\log(z-\alpha)+\frac{\alpha}{z-\alpha}+\Phi,
\]
with $\Phi$ holomorphic in the neighborhood of the point $z=\alpha$. So we will have
\[
\int_k v_1 e^{zx}\,dz=\int_k e^{zx}\,dz\left[\log(z-\alpha)+\frac{\alpha}{z-\alpha}\right]=2i\pi e^{\alpha x}\left(\frac{1}{x}-\alpha\right).
\]
Similarly, the second integral would give us
\[
2i\pi e^{-\alpha x}\left(\frac{1}{x}+\alpha\right).
\]

We have thus integrated the equation in $y$ using only the integral $v_1$ and without using the integral $v_0$. For our purposes, however, it is important to show that we could get something from this last integral.

Let us draw a straight line from the point $\alpha$ and extend it indefinitely in one direction. If $v_0$ and its derivative vanished at the point $\alpha$, the integral
\[
\int v_0 e^{zx}\,dz
\]
\Folio{306}%
taken along this line would be an integral of the equation in $y$, and there would be nothing to add. But $v_0$ does not vanish.

Here, then, is what we will do. Set
\[
y'=e^{\alpha x}\frac{d^2}{dx^2}(ye^{-\alpha x}).
\]
$y'$, like $y$, will satisfy a second-order equation that is easy to form. To get the Laplace transform of this equation, we need only set
\[
v'=v(z-\alpha)^2
\]
in the transform of the equation in $y$.
One of the integrals will therefore be
\[
v'_0=v_0(z-\alpha)^2=(z-\alpha)^2.
\]
Since this integral and its derivative vanish at the point $\alpha$, the integral
\[
\int v'_0 e^{zx}\,dz=\int(z-\alpha)^2e^{zx}\,dz
\]
taken along the line that ends at the point $\alpha$ will satisfy the equation in $y'$. We will therefore have
\[
y'=\int(z-\alpha)^2e^{zx}\,dz=\mathrm{C}\frac{e^{\alpha x}}{x^3},
\]
where $\mathrm{C}$ is a constant factor. From this we get
\[
y=\mathrm{C}e^{\alpha x}\left(\frac{1}{x}+\beta+\gamma x\right),
\]
where $\beta$ and $\gamma$ are two constants of integration. We see that we must take
\[
\beta=-\alpha,\qquad \gamma=0.
\]

If now $\beta_i$ is a negative integer and there is no logarithm in $v_i$, the integral $\mathrm{J}_i$ reduces on its own to $e^{a_ix}$ multiplied by a polynomial in $x$.

It remains to examine the case where two roots of equation (2) become equal to one another. Equation (3) then admits a double singular point that I will call $a_i$. The integrals of (3) may then be irregular in the neighborhood of this point. In the case of simple singular points, on the other hand, this was impossible.

I will come back to this case later. For now I will only point out that it is the one in which equation (1) admits no normal series, but only abnormal series of the kind discussed above.

But under certain conditions, the integrals of equation (3) can be
\Folio{307}%
regular in the neighborhood of the point $z=a_i$. There will then be a determining equation whose roots will be
\[
0,\quad 1,\quad 2,\quad \ldots,\quad m-3,\quad \beta_i,\quad \beta'_i.
\]
There will then be two integrals $v_i$ and $v'_i$ of the form
\[
\begin{aligned}
v_i&=(z-a_i)^{\beta_i}\varphi_i,\\
v'_i&=(z-a_i)^{\beta'_i}\varphi'_i,
\end{aligned}
\]
with $\varphi_i$ and $\varphi'_i$ holomorphic in the neighborhood of $z=a_i$. Then the integrals
\[
\mathrm{J}_i=\int v_i e^{zx}\,dz,\qquad \mathrm{J}'_i=\int v'_i e^{zx}\,dz
\]
taken along the contour $k_i$ will be two integrals of equation (1) represented asymptotically by two normal series that are easy to form.

In the particular case where $\beta_i$ and $\beta'_i$ differ by an integer, one of the two integrals $v_i$ and $v'_i$ contains a logarithm, and consequently one of the two normal series representing $\mathrm{J}_i$ and $\mathrm{J}'_i$ asymptotically becomes logarithmic.

In summary, when all the normal series are of first order, any one of them represents one of the integrals of equation (1) asymptotically. But in general, the integral represented in this way by one and the same normal series will not remain the same for every argument with which $x$ grows indefinitely.

\Unit{irr4}
\begin{headc}\textbf{IV. --- Normal integrals.}\end{headc}

When a normal series converges, it represents an integral of equation (1), and we call it a
normal integral.

As in the preceding section, we shall restrict ourselves to the case where all the normal series
are of the first order. Then let
\[
\tag{2}
v_i=(z-a_i)^{\beta_i}+\mathrm{C}_1(z-a_i)^{\beta_i+1}+\mathrm{C}_2(z-a_i)^{\beta_i+2}+\ldots
\]
be an integral of equation (3), the Laplace transform of equation (1). The corresponding
integral $\mathrm{J}_i$ of equation (1) will be
\[
\mathrm{J}_i=\mathrm{A}\int v_i e^{zx}\,dz
\]
($\mathrm{A}$ being a constant factor). As we have seen, this integral will be represented asymptotically
by the normal series
\[
\tag{4}
\frac{e^{a_i x}}{x^{\beta_i+1}}+\mathrm{C}_1(\beta_i+1)\frac{e^{a_i x}}{x^{\beta_i+2}}+\mathrm{C}_2(\beta_i+1)(\beta_i+2)\frac{e^{a_i x}}{x^{\beta_i+3}}+\ldots.
\]

\Folio{308}%
For this normal series to converge for sufficiently large values of $x$, it is necessary and
sufficient that the expression
\[
\sqrt[n]{\mathrm{C}_n(\beta_i+1)(\beta_i+2)\ldots(\beta_i+n)}
\]
tend to a finite limit as $n$ goes to infinity. But on the other hand we have
\[
\lim\sqrt[n]{(\beta_i+1)(\beta_i+2)\ldots(\beta_i+n)}=\infty\qquad \text{for }n=\infty.
\]
So for series (4) to converge it is necessary that
\[
\lim\sqrt[n]{\mathrm{C}_n}=0,
\]
and consequently that series (2) converge throughout the plane.

Thus $v_i$ must be of the following form
\[
(z-a_i)^{\beta_i}\varphi(z),
\]
where $\varphi(z)$ is holomorphic throughout the plane.

I say that this condition is sufficient.

If it is satisfied and we turn to the memoir just cited, we shall see that we can always find
three positive numbers $b$, $c$, and $h$ such that
\[
|v_i|<b e^{c|z-a_i|}
\]
if
\[
|z-a_i|>h.
\]

Let us next consider the integral
\[
\mathrm{J}_i=\int v_i e^{zx}\,dz,
\]
taken along a straight line drawn from the point $a_i$ and extended indefinitely with argument
$\omega+\pi$, where $\omega$ is the argument of $x$. This integral will always be finite and
will be a holomorphic function of $x$ for all very large values of $x$. Moreover, $\mathrm{J}_i
x^{\beta_i}$ will be single-valued and will return to its original value when we take $x$ around
an infinitely large closed contour.

I shall split this integral into two parts, $\mathrm{J}_i'$ taken along the part of the line defined
above from the point $z=a_i$ to the point
\[
z=a_i-h e^{i\omega}
\]
and $\mathrm{J}_i''$ taken along the second part of this line from the latter point to infinity.

Then, on setting $z=a_i+t$, we have
\[
|\mathrm{J}_i'' e^{-a_i x}|<\int^\infty b e^{[c-|x|]t}\,dt,
\]
\Folio{309}%
from which we readily conclude that, \emph{whatever the argument of $x$ may be}, the expression
\[
x^{\beta_i+2}\mathrm{J}_i''e^{-a_i x}
\]
tends uniformly to zero.

As for $\mathrm{J}_i'$, it is easy to evaluate. Write
\[
v_i=(z-a_i)^{\beta_i}+\mathrm{C}_1(z-a_i)^{\beta_i+1}+w_i,
\]
where $w_i$ is a sequence of terms whose first term is $\mathrm{C}_2(z-a_i)^{\beta_i+2}$.

We have
\[
\mathrm{J}_i'=\int[(z-a_i)^{\beta_i}+\mathrm{C}_1(z-a_i)^{\beta_i+1}]e^{zx}\,dz+\int w_i e^{zx}\,dz.
\]
We can prove that
\[
x^{\beta_i+2}\mathrm{J}_i'e^{-a_i x}
\]
tends uniformly to zero. Similarly, if we set
\[
\mathrm{J}_i'''=\int[(z-a_i)^{\beta_i}+\mathrm{C}_1(z-a_i)^{\beta_i+1}]e^{zx}\,dz
\]
and if the first two terms of the normal series representing $\mathrm{J}_i$ asymptotically are
\[
\mathrm{A} e^{a_i x}x^{-\beta_i-1}+\mathrm{B} e^{a_i x}x^{-\beta_i-2}=\mathrm{H},
\]
we would see that
\[
x^{\beta_i+3}e^{-a_i x}(\mathrm{J}_i'''-\mathrm{H})
\]
tends uniformly to zero.

Let us therefore set
\[
x=\frac{1}{t};\qquad \mathrm{L}_i=\mathrm{J}_i e^{-a_i x}x^{\beta_i+1}.
\]
Treating $\mathrm{L}_i$ as a function of $t$, we find
\[
\mathrm{L}_i=\mathrm{A}+(\mathrm{B}+\varepsilon)t,
\]
where $\varepsilon$ tends to zero as $t$ tends to zero, uniformly whatever the argument of $t$
may be. Moreover, it will be a single-valued function of $t$. It will therefore be a holomorphic
function of $t$ in the neighborhood of $t=0$. Thus $\mathrm{L}_i$ can be expanded in a convergent series
in powers of $t$. \hfill\textsc{Q. E. D.}

This reasoning implicitly assumes that $\beta_i$ is positive and greater than $m-1$, since only in
that case is the integral $\mathrm{J}_i$ finite and an integral of equation (1) when it is taken along
the straight line we used, ending at the point $a_i$. If this were otherwise, we would replace
that line by a closed contour like the contour $k_i$ of the preceding section, made up of a
small circle and a straight line traversed twice in opposite directions.
\Folio{310}%
This line must have argument $\omega+\pi$, where $\omega$ is the argument of $x$. In all other
respects the reasoning would be exactly the same.

We should also observe that in the preceding argument we did not have to rely on the fact that
$v_i$ was an integral of a linear equation. Or rather, we used it only to establish that there
are three positive numbers $b$, $c$, and $h$ such that
\[
|v_i|<b e^{c|z-a_i|}\qquad \text{if}\qquad |z-a_i|>h.
\]
In other words, we only had to assume that the logarithmic derivative of $v_i$ tends uniformly
to a finite limit as $z$ grows indefinitely with a given argument.

Let $\varphi(z)$ then be any entire function with this property. Let
\[
\varphi(z)=\mathrm{C}_0+\mathrm{C}_1 z+\mathrm{C}_2 z^2+\ldots.
\]
We assume that as $z$ grows indefinitely with a given argument, the logarithmic derivative of
$\varphi$ tends to a definite finite limit, which may of course vary when the argument of $z$
varies.

Let us form the integral
\[
\mathrm{J}=\int\varphi(z)e^{zx}\,dz,
\]
taken along a straight line starting at zero and extending indefinitely with argument
$\omega+\pi$, where $\omega$ is the argument of $x$.

$\mathrm{J}$ will be represented asymptotically by the series
\[
\frac{\mathrm{C}_0}{x}+\frac{\mathrm{C}_1}{x^2}+\frac{2\mathrm{C}_2}{x^3}+\ldots+\frac{\mathrm{C}_n\underline{\vert n}}{x^{n+1}}+\ldots.
\]
By the preceding argument, this series must converge for large values of $x$. Therefore
\[
\sqrt[n]{\underline{\vert n} \mathrm{C}_n}
\]
tends to a finite limit as $n$ grows indefinitely. This property holds for all entire functions
$\varphi(z)$ that satisfy the condition stated above.

This result should be compared with the one I obtained in a note entitled \emph{Sur les
fonctions entières} (\emph{Bulletin de la Société mathématique de France}, vol.~11, 1883, no.~4,
pp.~136--144).

From this analysis it follows that for a normal series to converge, it is necessary and
\Folio{311}%
sufficient that the integral $v_i$ corresponding to it in the Laplace transform be equal to a
holomorphic function multiplied by a power of $(z-a_i)$.

But we should add that we have set aside the case where $v_i$ contains logarithms and $\beta_i$
is an integer.

Let us therefore set
\[
v_i=v_i'+w_i'\log(z-a_i).
\]
Then $v_i'$ will be holomorphic or meromorphic in the neighborhood of the point $z=a_i$. If it
is meromorphic, we shall write
\[
v_i'=v_i''+w_i''=v_i''+\frac{\mathrm{G}_1}{z-a_i}+\frac{\mathrm{G}_2}{(z-a_i)^2}+\ldots+\frac{\mathrm{G}_r}{(z-a_i)^r}.
\]

As for $w_i'$, we shall write it as
\[
w_i'=\mathrm{C}_0+\mathrm{C}_1(z-a_i)+\mathrm{C}_2(z-a_i)^2+\ldots.
\]

We shall then have
\[
\mathrm{J}_i=\int v_i''e^{zx}\,dz+\int w_i''e^{zx}\,dz+\int w_i'\log(z-a_i)e^{zx}\,dz.
\]
The first integral is zero. The second is equal to $e^{a_i x}$ multiplied by a polynomial of degree $(r-1)$ in $x$. As for the third, it is represented asymptotically by the
series
\[
e^{a_i x}2i\pi[\mathrm{C}_0\Gamma(1)x^{-1}+\mathrm{C}_1\Gamma(2)x^{-2}+\mathrm{C}_2\Gamma(3)x^{-3}+\ldots].
\]
For this series to converge, it is obviously necessary that
\[
\lim\sqrt[n]{\mathrm{C}_n}=0
\]
and hence that $w_i'$ be a holomorphic function throughout the plane, while $v_i'$ may be
arbitrary.

This condition is also sufficient. Indeed, whatever the argument of $x$ may be, we have
\[
\mathrm{J}_i=\int v_i''e^{zx}\,dz+\int w_i'\log(z-a_i)e^{zx}\,dz.
\]
Since the first integral is equal to $e^{a_i x}$ multiplied by a polynomial in $x$, we
need not concern ourselves with it. As for the second, if $w_i'$ is holomorphic throughout the
plane, it will always be represented asymptotically by the same normal series, and if we vary
the argument of $x$ it will represent one and the same function of $x$, single-valued and
continuous. By reasoning once more as above, we would see that the corresponding normal series
must therefore converge. \begin{flushright}\textsc{Q. E. D.}\end{flushright}

\Folio{312}%
If $\beta_i$ is a positive integer and there is no logarithm in $v_i$, which requires that
\[
\beta_i>m-1,
\]
then the necessary and sufficient condition for the corresponding normal series to converge is
that $v_i$ be holomorphic throughout the plane.

Finally, if $\beta_i$ is a negative integer and there is no logarithm in $v_i$, the
corresponding normal series will always converge, for it will reduce to a polynomial
multiplied by an exponential.

I have little to add about the case where two simple singular points $a_i$ and $a_j$ coalesce
into a single double singular point $a_i$. If the integrals are irregular, there is no normal
series and we must set this case aside. If the integrals are regular, there is a determining
equation whose roots will be
\[
0,\quad 1,\quad 2,\quad \ldots,\quad m-3,\quad \beta_i,\quad \beta_i'.
\]
If $\beta_i$ and $\beta_i'$ do not differ by an integer, there is nothing to change in what
precedes. If $\beta_i$ and $\beta_i'$ differ by an integer, then in general an integral $v_i$
will be of the following form
\[
(z-a_i)^{\beta_i}[\varphi+\varphi'\log(z-a_i)],
\]
where $\varphi$ and $\varphi'$ are holomorphic in the neighborhood of the point $z=a_i$. For the
corresponding normal series to converge, it is necessary and sufficient that $\varphi$ and
$\varphi'$ be holomorphic throughout the plane.

Let us now consider an equation (1) and its transform (3). Suppose that the latter has only
simple singular points and that none of the $\beta_i$ is an integer. Then we shall have $n$
normal series, each corresponding to a function
\[
v_i=(z-a_i)^{\beta_i}\varphi_i,
\]
with $\varphi_i$ holomorphic at $z=a_i$.

A normal series will converge if the corresponding function $\varphi_i$ is entire. Equation (1)
will have exactly as many normal integrals as equation (3) has integrals equal to an entire
function multiplied by a power of $(z-a)$.

Two or more normal integrals of (1) cannot correspond to the same integral of (3). This will no
longer hold if several of the $\beta_i$ are integers and there are logarithms. Suppose, for
example, that for an integral of (3) we have
\[
v_i=\varphi+\psi\log(z-a)+\theta\log(z-b),
\]
\Folio{313}%
where $\psi$ and $\theta$ are holomorphic throughout the plane and $\varphi$ is holomorphic
in the neighborhood of the points $a$ and $b$, with the functions otherwise arbitrary.

The two integrals
\[
\int_k v_i e^{zx}\,dz\qquad \text{and}\qquad \int_{k'} v_i e^{zx}\,dz
\]
($k$ and $k'$ being two contours like $k_i$, the first enclosing the point $a$ and the second
the point $b$) will be two normal integrals of equation (1).

Consider, for example, the following equation
\[
\tag{$1'$}
x^2\frac{d^2y}{dx^2}=(\alpha^2x^2+\beta)y,
\]
whose Laplace transform will be
\[
\tag{$3'$}
(z^2-\alpha^2)\frac{d^2v}{dz^2}+4z\frac{dv}{dz}+(2-\beta)v=0.
\]
This is a hypergeometric equation whose singular points are
\[
\alpha,\quad -\alpha,\quad \infty
\]
with determining equations whose respective roots are
\[
0,\quad -1;\quad 0,\quad -1;\quad -\frac{3}{2}\pm\sqrt{\frac{1}{4}+\beta}.
\]

For an integral in the neighborhood of the singular point $\alpha$, for example, to take the
form
\[
\psi+\varphi\log(z-\alpha),
\]
where $\varphi$ is holomorphic throughout the plane, one of the roots of the determining
equation for the point $z=\infty$ must be an integer. This happens only if
\[
\beta=n(n+1),
\]
where $n$ is an integer. Let us therefore suppose that $\beta=n(n+1)$. Then equation (3') admits
a polynomial $\mathrm{P}$ in $z$ as an integral. A second integral will be of the form
\[
v=\mathrm{P}\log\frac{z-\alpha}{z+\alpha}+\mathrm{Q},
\]
with $\mathrm{Q}$ meromorphic in the neighborhood of the points $z=\alpha$, $z=-\alpha$. Thus the
integral
\[
\int v e^{zx}\,dz
\]
taken in turn along two contours like $k_i$, enclosing
\Folio{314}%
the point $z=\alpha$ and the point $z=-\alpha$ respectively, will give us two normal integrals
of equation (1). In this way we recover a result given some time ago by Liouville, which, since
Mr. Halphen’s work, is only a special case of a more general theory.

As a second example we shall choose the following equation considered by Mr. Halphen (\emph{Sur
la réduction des équations linéaires aux formes intégrables}, p.~180)
\[
\tag{$1''$}
x^3\frac{d^3y}{dx^3}+(1-n^2)x\frac{dy}{dx}-\left(1-n^2+\frac{1}{2}mx^3\right)y=0.
\]

Let us form the Laplace transform. We find
\[
\tag{$3''$}
\left(z^3-\frac{1}{2}m\right)\frac{d^3v}{dz^3}+9z^2\frac{d^2v}{dz^2}+(19-n^2)z\frac{dv}{dz}+v(8-2n^2)=0.
\]

Let us set
\[
\frac{1}{2}m=+\alpha^3
\]
and let $j$ be a cube root of unity.

The singular points will be
\[
\alpha,\quad \alpha j,\quad \alpha j^2\quad \text{and}\quad \infty.
\]
For the singular points at a finite distance, the roots of the determining equation will be
\[
1,\quad 0\quad \text{and}\quad -1.
\]
For the singular point $\infty$ they will be given by
\[
\rho(\rho-1)(\rho-2)+9\rho(\rho-1)+(19-n^2)\rho+8-2n^2=0
\]
or
\[
\rho^3+6\rho^2+(12-n^2)\rho+8-2n^2=0.
\]
This equation has the root $-2$. Removing it leaves
\[
\rho^2+4\rho+4-n^2=0
\]
whose roots are $-2\pm n$.

In the neighborhood of the point $z=\alpha$, the logarithmic integral $v$ can be put in the form
\[
\varphi+\psi\log(z-\alpha),
\]
with $\varphi$ meromorphic and $\psi$ holomorphic in the neighborhood of that point.

For the corresponding normal series to converge, it is necessary and sufficient that $\psi$ be
holomorphic throughout the plane. Then $\psi$ must correspond to the root $(-2+n)$
\Folio{315}%
of the third determining equation and must be a polynomial of degree $(n-2)$. Then $n$
must be an integer. Moreover, $\psi$ must be an integral of equation (3).

The same thing happens in the neighborhood of the points $z=\alpha j$, $z=\alpha j^2$, so that
for equation (1) to admit a normal integral, equation (3) must admit a polynomial as an
integral.

Let us therefore set
\[
\psi=\sum \mathrm{A}_i z^i.
\]
We find
\[
(i+2)(i+n+2)(i-n+2)\mathrm{A}_i=\alpha^3(i+3)(i+2)(i+1)\mathrm{A}_{i+3}.
\]

We shall take the polynomial to be of degree $(n-2)$ and take
\[
i\equiv n-2\qquad(\bmod 3).
\]
Then this equation will let us compute all the coefficients of the polynomial $\psi$ by
recurrence unless one of the factors
\[
i+2,\quad i+n+2,\quad i-n+2
\]
vanishes, which cannot happen since
\[
i>0,\qquad i<n-4.
\]
So if $n$ is an integer greater than $4$, there will always be a polynomial satisfying
equation (3).

To go further, let us set $z^3=t$. Equation (3) will become
\[
\begin{aligned} &27(t-\alpha^3)t^2\frac{d^3v}{dt^3}+54t(t-\alpha^3)\frac{d^2v}{dt^2}+6(t-\alpha^3)\frac{dv}{dt}\\
&\quad+81t^2\frac{d^2v}{dt^2}+54t\frac{dv}{dt}+3t(19-n^2)\frac{dv}{dt}+(8-2n^2)v=0.\end{aligned}
\]

There are now only three singular points
\[
0,\quad 1\quad \text{and}\quad \infty
\]
and the roots of the determining equations are, respectively,
\[
\begin{array}{ccc}0,&\dfrac{1}{3},&\dfrac{2}{3};\\\noalign{\vskip 5pt}
0,&1,&-1;\\\noalign{\vskip 5pt}
-\dfrac{2}{3},&-\dfrac{2}{3}+\dfrac{n}{3},&-\dfrac{2}{3}-\dfrac{n}{3}.\end{array}
\]
Suppose that $n$ is not divisible by $3$, and to be more definite let
\[
n\equiv 1\qquad(\bmod 3).
\]

\Folio{316}%
Let $\mathrm{X}$, $\mathrm{Y}$, $\mathrm{Z}$ be three integrals of the equation in $t$, the second reducing to $\psi$. I
shall choose these three integrals so that when the point $t$ goes around the point $0$, they
undergo the linear substitution
\[
\begin{vmatrix}1&0&0\\
0&j&0\\
0&0&j^2\end{vmatrix}.
\]

When we go around the point $1$, our integrals will undergo the linear substitution
\[
\begin{vmatrix}a&b&c\\
0&1&0\\
a'&b'&c'\end{vmatrix}.
\]
Since the roots of the determining equation are $0$, $1$, and $-1$, we must have identically in
$\mathrm{S}$
\[
\begin{vmatrix}a-\mathrm{S}&b&c\\
0&1-\mathrm{S}&0\\
a'&b'&c'-\mathrm{S}\end{vmatrix}=(1-\mathrm{S})^3.
\]
Moreover, since only one integral is logarithmic, we must have
\[
ab'-ba'=b';\qquad cb'-c'b=-b.
\]
When the point $t$ traces a contour of very large radius, the three integrals will undergo the
linear substitution
\[
\begin{vmatrix}a&bj&cj^2\\
0&j&0\\
a'&b'j&c'j^2\end{vmatrix}.
\]
But at the point $t=\infty$, the roots of the determining equation are $-\dfrac{2}{3}$,
$\dfrac{n-2}{3}$, $\dfrac{-n-2}{3}$, and so they are equal, \emph{up to integers}, to $0$,
$\dfrac{1}{3}$, and $\dfrac{2}{3}$. It follows that we have identically
\[
\begin{vmatrix}a-\mathrm{S}&bj&cj^2\\
0&j-\mathrm{S}&0\\
a'&b'j&c'j^2-\mathrm{S}\end{vmatrix}=1-\mathrm{S}^3.
\]
Since these conditions suffice to show that
\[
a=c'=1,\qquad a'c=0,
\]
\Folio{317}%
we would be led to the following hypotheses.
\[
\begin{array}{r@{\qquad}ccc}1^{\circ}&&a'=c=0;&\\
2^{\circ}&a'=1,&c=0,&b=0;\\
3^{\circ}&c=1,&a'=0,&b'=0.\end{array}
\]
The last two hypotheses are unacceptable, for they would lead us to suppose that equation (3'')
has a second integral holomorphic throughout the plane, which could only be a polynomial. Now that is plainly impossible.

We must therefore adopt the first hypothesis, and we can conclude that equation (3'') has an
integral of the form
\[
v=\psi\log(z^3-\alpha^3)+\mathrm{M},
\]
where $\psi$ is the polynomial defined above and $\mathrm{M}$ is meromorphic throughout the plane.

We would reach the same result if we had
\[
n\equiv 2\qquad(\bmod 3).
\]
From this we conclude that the integral
\[
\int v e^{zx}\,dz
\]
taken in turn along three contours like $k_i$, enclosing the point $\alpha$, the point $\alpha
j$, and the point $\alpha j^2$ respectively, will give us three normal integrals of equation
(1).

If $\beta_i$ is a negative integer and the corresponding integral $v_i$ is not logarithmic, the
corresponding integral $\mathrm{J}_i$ will always be normal. Let us return, for example, to equations
(1'') and (3'') and set $n=1$ in them. The preceding theory then seems to fail, for equation
(3'') no longer admits a polynomial as an integral. The general integral of equation
(3'') is then
\[
v=\frac{\mathrm{A}+\mathrm{B}z+\mathrm{C}z^2}{z^3-\alpha^3},
\]
where $\mathrm{A}$, $\mathrm{B}$, and $\mathrm{C}$ are arbitrary constants. We then have neither an entire integral nor a
logarithmic integral, but the integrals are meromorphic in the neighborhood of the three
singular points. Equation (1'') must therefore still have three normal integrals, which is also
easy to verify.

When $\beta_i$ is a positive integer and the integral $v_i$ is not logarithmic, one and the same
integral of (3), holomorphic throughout the plane, can yield
\Folio{318}%
several normal integrals of (1). Thus if equation (3) admits an integral holomorphic throughout
the plane that vanishes, along with its first $(n-1)$ derivatives, at $k$ distinct points (which
must then be apparent singular points), equation (1) will admit $k$ normal integrals.

In the examples we considered above [equations (1') and (1'')], all the integrals of the Laplace
transforms (3') and (3'') were regular. This will happen whenever $\mathrm{P}_n$ is of degree $n$ and
divisible by $x^n$, $\mathrm{P}_{n-1}$ is divisible by $x^{n-1}$, $\mathrm{P}_{n-2}$ is divisible by $x^{n-2}$,
\ldots, and $\mathrm{P}_1$ is divisible by $x$.

Suppose that equation (1) satisfies these conditions. Then all the integrals of equation (3)
will be regular both at a finite distance and in the neighborhood of the point $z=\infty$. So if
it admits an integral equal to an entire function multiplied by a power of $z-a_i$, this entire
function can only be a polynomial.

We conclude that if equation (1) satisfies the stated conditions, a normal series can converge
only if it terminates.

It is easy to form equations that admit a given number of normal integrals.

Take a linear equation
\[
\mathrm{Q}_n\frac{d^n u}{dz^n}+\mathrm{Q}_{n-1}\frac{d^{n-1}u}{dz^{n-1}}+\ldots+\mathrm{Q}_1\frac{du}{dz}+\mathrm{Q}_0u=0,
\]
where the polynomials $\mathrm{Q}$ are of degree $m<n$. This equation will admit $(n-m)$ integrals
holomorphic throughout the plane. Then let us set
\[
u=v(z-a)^n.
\]
Now $v$ will also satisfy a linear equation (3''') that is easy to form. The Laplace transform
of (3''') will then obviously have $(n-m)$ normal integrals.

\Unit{irr5}
\begin{headc}\textbf{V. --- The second-order case.}\end{headc}

We shall now try to extend to the general case the results we have so far obtained only by
supposing that all the normal series are of the first order and consequently that all the
polynomials $\mathrm{P}$ have degree equal to or less than that of $\mathrm{P}_n$.

Consider an equation
\[
\tag{1}
\mathrm{P}_n\frac{d^n y}{dx^n}+\mathrm{P}_{n-1}\frac{d^{n-1}y}{dx^{n-1}}+\ldots+\mathrm{P}_1\frac{dy}{dx}+\mathrm{P}_0 y=0,
\]
\Folio{319}%
where the degrees of the polynomials $\mathrm{P}_n$ increase in the following fashion. For example, $\mathrm{P}_n$
will have degree $m$, $\mathrm{P}_{n-1}$ degree at most $(m+1)$, $\mathrm{P}_{n-2}$ degree at most $(m+2)$, and so
on, with $\mathrm{P}_1$ of degree at most $(m+n-1)$ and $\mathrm{P}_0$ of degree at most $(m+n)$. It will then
generally happen that equation (1) admits $n$ normal series of the second order
\[
\varphi_1(x),\quad\varphi_2(x),\quad\ldots,\quad\varphi_n(x).
\]
We shall also have
\[
\varphi_i(x)=e^{a_i x^2+b_i x}x^{\alpha_i}\psi_i\left(\frac{1}{x}\right),
\]
where $\psi\left(\dfrac{1}{x}\right)$ is a series arranged in increasing powers of
$\dfrac{1}{x}$, but generally divergent.

Let $y=f(x)$ be any integral of equation (1). Let us set
\[
u=f(x)f(-x).
\]
It is easy to see that $u$ satisfies a linear equation of order $n^2$
\[
\tag{2}
\mathrm{Q}_{n^2}\frac{d^{n^2}u}{dx^{n^2}}+\mathrm{Q}_{n^2-1}\frac{d^{n^2-1}u}{dx^{n^2-1}}+\ldots+\mathrm{Q}_1\frac{du}{dx}+\mathrm{Q}_0u=0,
\]
where the coefficients $\mathrm{Q}$ are polynomials in $x$.

This equation will admit the following $n^2$ normal series
\[
\begin{array}{@{}l@{\quad}l@{\quad}c@{\quad}l@{}}\varphi_1(x)\varphi_1(-x),&\varphi_2(x)\varphi_1(-x),&\ldots,&\varphi_n(x)\varphi_1(-x);\\
\varphi_1(x)\varphi_2(-x),&\varphi_2(x)\varphi_2(-x),&\ldots,&\varphi_n(x)\varphi_2(-x);\\
\ldots\ldots\ldots\ldots,&\ldots\ldots\ldots\ldots,&\ldots,&\ldots\ldots\ldots\ldots;\\
\varphi_1(x)\varphi_n(-x),&\varphi_2(x)\varphi_n(-x),&\ldots,&\varphi_n(x)\varphi_n(-x),\end{array}
\]
all of which are of the second order. Thus the degrees of the polynomials $\mathrm{Q}$ will increase in
such a way that the degree of $\mathrm{Q}_{n^2-h}$ cannot exceed that of $\mathrm{Q}_{n^2}$ by more than $h$.

Moreover, by the way equation (2) is formed, it must stay the same when we change $x$ to $-x$.
It follows that any one polynomial $\mathrm{Q}$ can contain only powers of $x$ of the same parity. Each
of the polynomials $\mathrm{Q}$ will be either an even or an odd function. If $\mathrm{Q}_{n^2}$ is even,
$\mathrm{Q}_{n^2-1}$ will be odd, $\mathrm{Q}_{n^2-2}$ will be even, and so on. The reverse will hold if $\mathrm{Q}_{n^2}$
is odd.

Let us now set
\[
x^2=t.
\]
We shall have
\[
\frac{d^p u}{dx^p}=\sum\frac{\underline{\vert p}}{\underline{\vert p-q}\,\underline{\vert 2q-p}}(2x)^{2q-p}\frac{d^q u}{dt^q}\qquad(q\le p;\ p\le 2q).
\]

\Folio{320}%
Equation (2), which can be written
\[
\sum \mathrm{Q}_p\frac{d^p u}{dx^p}=0\qquad (p\ge 0;\ p\le n^2),
\]
will therefore become
\[
\sum\sum \mathrm{Q}_p(2x)^{2q-p}\frac{\underline{\vert p}}{\underline{\vert p-q}\,\underline{\vert 2q-p}}\frac{d^q u}{dt^q}=0,
\]
or
\[
\sum \mathrm{R}_q\frac{d^q u}{dt^q}=0.
\]
The $\mathrm{R}_q$ are polynomials defined as follows.
\[
\mathrm{R}_q=\sum \mathrm{Q}_p(2x)^{2q-p}\frac{\underline{\vert p}}{\underline{\vert p-q}\,\underline{\vert 2q-p}}\qquad (p\ge q;\ p\le 2q;\ p\le n^2).
\]
In particular we shall have
\[
\mathrm{R}_{n^2}=\mathrm{Q}_{n^2}(2x)^{n^2}.
\]

Let $m$ be the degree of $\mathrm{Q}_{n^2}$. The degree of $\mathrm{Q}_p$ will be at most $(m+n^2-p)$. The degree
of $\mathrm{R}_{n^2}$ (in $x$) will be equal to $(m+n^2)$. The degree of $\mathrm{Q}_p(2x)^{2q-p}$ will be at most
$(m+n^2+2q-2p)$. But we observe that $(q-p)$ is at most zero, so we see that the degree of
$\mathrm{Q}_p(2x)^{2q-p}$, and consequently that of $\mathrm{R}_q$, is at most $(m+n^2)$.

So the degree of any of the polynomials $\mathrm{R}_q$ is at most the degree of $\mathrm{R}_{n^2}$.

We can always suppose that $(m+n^2)$ is even. For if it were odd, we would multiply equation (2)
by $x$, increasing $m$ by one. Then $\mathrm{Q}_{n^2}$ will be an even or odd function according as $m$
is even or odd. Moreover, the polynomials $\mathrm{Q}_p$ must alternate between even and odd functions.
It follows that $\mathrm{Q}_p(2x)^{2q-p}$ and consequently $\mathrm{R}_q$ are always even.

So if we replace $x^2$ by $t$, $\mathrm{R}_q$ is a polynomial in $t$.

Equation (3) then has the same form as (1), but its rank is now $1$, down from $2$, to use the
terminology of section 2.

Take, for example, the equation
\[
\tag{$1'$}
x\frac{d^2y}{dx^2}-(x^3+1)y=0.
\]
Let $y_1$ be what we get when we change $x$ to $-x$ in $y$. We have
\[
x\frac{d^2y_1}{dx^2}-(x^3-1)y_1=0.
\]
Let $u=yy_1$. We shall denote by $y'$, $y_1'$, $u'$, $y''$, etc. the successive derivatives
\Folio{321}%
of $y$, $y_1$, and $u$. Taking the differential equations into account, we find
\[
\tag{$5'$}
\left\{\begin{aligned}u&=yy_1,\\
u'&=y'y_1+yy_1';\\
u''&=2x^2yy_1+2y'y_1',\\
u'''&=4xyy_1+\left(4x^2+\frac{2}{x}\right)yy_1'+\left(4x^2-\frac{2}{x}\right)y'y_1,\\
u^{\mathrm{IV}}&=\left(8x^4+4-\frac{4}{x^2}\right)yy_1+\left(12x-\frac{2}{x^2}\right)yy_1'\\
&\quad+\left(12+\frac{2}{x^2}\right)y'y_1+8x^2y'y_1'.\end{aligned}\right.
\]

Eliminating the four quantities $yy_1$, $y'y_1$, $yy_1'$, $y'y_1'$ from these five equations
(5'), we arrive at the equation
\[
\tag{$2'$}
x^2\frac{d^4u}{dx^4}+x\frac{d^3u}{dx^3}-4x^4\frac{d^2u}{dx^2}-16x^3\frac{du}{dx}-(8x^2-4)u=0.
\]
It is easy to verify that this equation has rank $2$.

Next we find
\[
\begin{aligned} \mathrm{R}_4&=\mathrm{Q}_4(2x)^4=16x^6,\\
\mathrm{R}_3&=\mathrm{Q}_4(2x)^2\cdot 12+\mathrm{Q}_3(2x)^3=56x^4,\\
\mathrm{R}_2&=\mathrm{Q}_4\cdot 12+\mathrm{Q}_3(2x)\cdot 6+\mathrm{Q}_2(2x)^2=-16x^6+24x^2,\\
\mathrm{R}_1&=\mathrm{Q}_2\cdot 2+\mathrm{Q}_1(2x)=-40x^4,\\
\mathrm{R}_0&=\mathrm{Q}_0=-8x^2+4.\end{aligned}
\]
This finally gives the equation
\[
\tag{$3'$}
4t^3\frac{d^4u}{dt^4}+14t^2\frac{d^3u}{dt^3}-(4t^3-6t)\frac{d^2u}{dt^2}-10t^2\frac{du}{dt}-(2t-1)u=0,
\]
which, as we see, has rank $1$.

Thus integrating equation (1) reduces to integrating equation (3), which has rank $1$. We shall
therefore form the Laplace transform (4) of equation (3) and get $u$ in the form of a definite
integral.

Once we know $u$, how can we find $y$?

Let us call $y_1$ what $y$ becomes when we change $x$ to $-x$ in it. We find $n^2+1$ equations
of the following form.
\[
\tag{5}
\frac{d^\alpha u}{dx^\alpha}=\sum_{\beta\gamma}\mathrm{F}_{\alpha\beta\gamma}\frac{d^\beta y}{dx^\beta}\frac{d^\gamma y_1}{dx^\gamma}\qquad\begin{pmatrix}\alpha=0,\,1,\,2,\,\ldots,\,n^2\\
\beta=0,\,1,\,2,\,\ldots,\,n-1\\
\gamma=0,\,1,\,2,\,\ldots,\,n-1\end{pmatrix}.
\]
In these equations, the $\mathrm{F}_{\alpha\beta\gamma}$ are rational functions of $x$.

Naturally, $\dfrac{d^0u}{dx^0}$ stands for $u$. These equations are like equations (5') written
above.

\Folio{322}%
If we use a determinant to eliminate from these $(n^2+1)$ equations the $n^2$ products
\[
\tag{6}
\frac{d^\beta y}{dx^\beta}\frac{d^\gamma y_1}{dx^\gamma},
\]
we get equation (2). Let us now retain only the first $n^2$ equations (5), those in which
$\alpha$ takes successively the values
\[
\alpha=0,\ 1,\ 2,\ \ldots,\ n^2-1.
\]
Then we can solve the $n^2$ equations for the $n^2$ products (6) (as though these $n^2$ products
were independent variables), provided, of course, that the corresponding determinant is nonzero,
which we shall assume. We shall return below to the particular case where this determinant
vanishes.

In particular we can express
\[
yy_1\quad \text{and}\quad y_1\frac{dy}{dx}
\]
in the following form.
\[
\begin{aligned}yy_1&=\Phi_0u+\Phi_1\frac{du}{dx}+\Phi_2\frac{d^2u}{dx^2}+\ldots+\Phi_{n^2-1}\frac{d^{n^2-1}u}{dx^{n^2-1}},\\[0.3em]
y_1\frac{dy}{dx}&=\Phi_0'u+\Phi_1'\frac{du}{dx}+\ldots\ldots\ldots+\Phi_{n^2-1}'\frac{d^{n^2-1}u}{dx^{n^2-1}}.\end{aligned}
\]
This finally gives
\[
\frac{dy}{y\,dx}=\frac{\displaystyle\sum\Phi_p'\frac{d^p u}{dx^p}}{\displaystyle\sum\Phi_p\frac{d^p u}{dx^p}}.
\]

If $u$ is known, this equation will give $y$ by a simple quadrature.

We can also reach this result in infinitely many ways by computing
\[
y\frac{d^\alpha y_1}{dx^\alpha}\quad \text{and}\quad \frac{dy}{dx}\frac{d^\alpha y_1}{dx^\alpha}.
\]
It will not happen that all these quantities are zero at once.

Let us now see what we would have to do if the determinant vanished and we therefore could not
solve equations (5) for the $n^2$ products (6).

To see this, let us set $n=2$ and write equations (5) using
\Folio{323}%
Lagrange’s notation again.
\[
\tag{$5''$}
\left\{\begin{aligned}u&=yy_1,\\
u'&=y'y_1+yy_1',\\
u''&=\mathrm{A}yy_1+\mathrm{B}yy_1'+\mathrm{C}y'y_1+\mathrm{D}y'y_1',\\
u'''&=\mathrm{A}'yy_1+\mathrm{B}'yy_1'+\mathrm{C}'y'y_1+\mathrm{D}'y'y_1'.\end{aligned}\right.
\]
The letters $\mathrm{A}$, $\mathrm{B}$, $\mathrm{C}$, $\mathrm{D}$, $\mathrm{A}'$, $\mathrm{B}'$, $\mathrm{C}'$, $\mathrm{D}'$ will be rational functions of $x$ for
which the determinant
\[
\begin{vmatrix}1&0&0&0\\
0&1&1&0\\
\mathrm{A}&\mathrm{B}&\mathrm{C}&\mathrm{D}\\
\mathrm{A}'&\mathrm{B}'&\mathrm{C}'&\mathrm{D}'\end{vmatrix}
\]
is zero. We shall assume, though, that the minors of the first order are not all zero at once.
We can then write
\[
\begin{aligned} yy_1&=u,\\
yy_1'&=\alpha u+\beta u'+\gamma u''+\delta u'''+\varepsilon y'y_1',\\
y'y_1&=\alpha' u+\beta' u'+\gamma' u''+\delta' u'''+\varepsilon' y'y_1',\end{aligned}
\]
where $\alpha$, $\beta$, $\gamma$, etc. are rational in $x$. Multiplying the last two equations
and replacing $yy_1$ in the product by $u$, we get an equation of the second degree in $y'y_1'$.
It follows that $y'y_1'$ and consequently $yy_1$, $yy_1'$, $y'y_1$, and finally $\dfrac{y'}{y}$
are algebraic functions of $x$, $u$, $u'$, $u''$, and $u'''$.

So whenever the determinant
\[
\sum\pm \mathrm{F}_{\alpha\beta\gamma}\qquad \begin{pmatrix}\alpha=0,\,1,\,2,\,\ldots,\,n^2-1\\
\beta=0,\,1,\,2,\,\ldots,\,n-1\\
\gamma=0,\,1,\,2,\,\ldots,\,n-1\end{pmatrix}
\]
is zero, the expression
\[
\frac{dy}{y\,dx}
\]
will cease to be rational and will instead be an algebraic function of $x$, $u$, and its
derivatives. Thus once we know $u$, we can deduce $y$ by a simple quadrature.

It is now easy to extend to the general case what we have just said about equations of rank $2$.
Suppose that (1) is an equation of rank $p$ and is satisfied by $n$ normal series of order $p$.
Let
\[
y=f(x)
\]
\Folio{324}%
be any integral of equation (1). Let us set
\[
u=f(x)f(\alpha x)f(\alpha^2x)\ldots f(\alpha^{p-1}x),
\]
where $\alpha$ is one of the primitive $p$\textsuperscript{th} roots of unity.

Then $u$ will satisfy a linear differential equation (2) of rank $p$ and order $n^p$ whose
coefficients are polynomials in $x$. The equation must stay the same if we change $x$ to $\alpha
x$. It follows that if we write this equation in the form
\[
\tag{2}
\sum \mathrm{Q}_n\frac{d^h u}{dx^h}-\sum \mathrm{A}_{hk}x^k\frac{d^h u}{dx^h},
\]
we must have
\[
k-h\equiv\text{a constant}\qquad(\bmod p).
\]

Multiplying the equation by a suitably chosen power of $x$ gives
\[
k\equiv h\qquad(\bmod p).
\]

Let us now set
\[
x^p=t.
\]
With this change of variable, equation (2) becomes
\[
\tag{3}
\sum \mathrm{R}_q\frac{d^q u}{dt^q}=0,
\]
where the $\mathrm{R}_q$ are polynomials in $t$. This equation (3) will have rank $1$.

Suppose we find $u$ from it. How shall we find $y$? We get $n^p+1$ equations
\[
\tag{5}
\left\{\begin{gathered}\frac{d^\alpha u}{dx^\alpha}=\sum \mathrm{F}_{\alpha\beta\gamma\ldots\lambda}\frac{d^\beta y}{dx^\beta}\frac{d^\gamma y_1}{dx^\gamma}\ldots\frac{d^\lambda y_{p-1}}{dx^\lambda}\\
(\alpha=0,\,1,\,2,\,\ldots,\,n^p;\ \beta,\,\gamma,\,\ldots,\,\lambda=0,\,1,\,2,\,\ldots,\,n-1).\end{gathered}\right.
\]
In these equations, the $\mathrm{F}$ are rational functions of $x$, and $y_q$ denotes the function
$f(\alpha^q x)$.

From the first $n^p$ equations (5) we shall get the $n^p$ products
\[
\frac{d^\beta y}{dx^\beta},\quad\frac{d^\gamma y}{dx^\gamma},\quad\ldots,\quad\frac{d^\lambda y_{p-1}}{dx^\lambda}.
\]
Indeed, if we regard these $n^p$ products as independent variables, the first $n^p$ equations
(5) will be linear in those $n^p$ variables. We can therefore solve them, provided their
determinant is nonzero.

\Folio{325}%
We shall thus get
\[
\begin{aligned} yy_1y_2\ldots y_{p-1}&=\sum\Phi_q\frac{d^q u}{dx^q}\\[0.4em]
\frac{dy}{dx}y_1y_2\ldots y_{p-1}&=\sum\Phi_q'\frac{d^q u}{dx^q}\end{aligned}\qquad (q=0,\,1,\,2,\,\ldots,\,n^p-1),
\]
where the $\Phi$ are rational in $x$. From this we get
\[
\frac{dy}{y\,dx}=\frac{\displaystyle\sum\Phi_q'\frac{d^q u}{dx^q}}{\displaystyle\sum\Phi_q\frac{d^q u}{dx^q}},
\]
so that the logarithmic derivative of $y$ is a rational function of $x$, $u$, and its
derivatives.

If the determinant of equations (5) were zero, this logarithmic derivative would cease to be
rational and would instead be an algebraic function of $x$, $u$, and its derivatives.

In every case, if we suppose $u$ is known, we can find $y$ by a simple quadrature.

\Unit{irr6}
\begin{headc}
\textbf{VI. --- Generalization of Sections III and IV.}
\end{headc}

What is the condition for equation (1), considered in the preceding section, to have a normal integral, that is, for one of the normal series that satisfy it to converge?

To be definite, suppose that this equation
\[
\tag{1}
\mathrm{P}_n\frac{d^ny}{dx^n}+\mathrm{P}_{n-1}\frac{d^{n-1}y}{dx^{n-1}}+\cdots+\mathrm{P}_0y=0
\]
is of rank 2, and let
\[
e^{ax^2+bx}\varphi(x)
\]
be a normal series that satisfies it. We will look for the condition under which this series converges. If it converges, so does
\[
e^{ax^2-bx}\varphi(-x)
\]
and so does the product
\[
\mathrm{S}=e^{2at}\varphi(\sqrt{t})\varphi(-\sqrt{t}),
\]
where we have set
\[
t=x^2.
\]

But this normal series $\mathrm{S}$, which is of the first order, will formally satisfy
\Folio{326}%
the equation
\[
\tag{3}
\sum \mathrm{R}_q\frac{d^qu}{dt^q}=0,
\]
which we will form as in the preceding section, calling $y_1$ what $y$ becomes when we change $x$ to $-x$, and setting $u=yy_1$ and $t=x^2$.

But equation (3) is of rank 1. For it to admit a normal integral, it is therefore necessary and sufficient that its Laplace transform (4) admit an integral of the following form:
\[
v=(z-a)^\alpha\mathrm{G}(z),
\]
where $\mathrm{G}(z)$ is an entire function of $z$.

This condition is therefore also necessary for equation (1) to have a normal integral.

I say it is sufficient too. For suppose it holds. Then we can find an integral of equation (3) of the form
\[
\tag{6}
u=e^{2at}t^\lambda\varphi(t)=e^{2ax^2}x^{2\lambda}\varphi(x^2),
\]
where $\varphi$ denotes a function holomorphic in $\dfrac{1}{t}$ at $t=\infty$.

We saw in the preceding section that if the determinant of equations (5) is nonzero, we have
\[
\begin{aligned}
yy_1&=\sum \Phi_q\frac{d^qu}{dx^q},\\
\frac{dy}{dx}y_1&=\sum \Phi'_q\frac{d^qu}{dx^q},
\end{aligned}
\]
where the $\Phi$ and the $\Phi'$ are rational in $x$. If in these equations we replace $u$ by its value (6) and then divide one equation by the other, we get
\[
\frac{dy}{y\,dx}=2ax+b+\frac{c}{x}+\frac{d}{x^2}+\frac{e}{x^3}+\cdots.
\]
For it is easy to see that
\[
\frac{\displaystyle\sum \Phi'_q\frac{d^qu}{dx^q}}{\displaystyle\sum \Phi_q\frac{d^qu}{dx^q}}
\]
can be expanded in a series in increasing powers of $\dfrac{1}{x}$.

\Folio{327}%
We can easily deduce that
\[
y=e^{ax^2+bx}\psi(x)x^c,
\]
where $\psi$ is a convergent series arranged in increasing powers of $\dfrac{1}{x}$. The condition stated above as necessary is therefore also sufficient.

It is still sufficient if the determinant of equations (5) vanishes. We then have
\[
\frac{dy}{y\,dx}=\mathrm{F}\left(x,u,\frac{du}{dx},\ldots,\frac{d^{n^2-1}u}{dx^{n^2-1}}\right),
\]
where $\mathrm{F}$ is the expression for an algebraic function. Moreover, the function $\mathrm{F}$ is homogeneous of degree zero in $u$, $\dfrac{du}{dx}$, $\ldots$, $\dfrac{d^{n^2-1}u}{dx^{n^2-1}}$.

So if we replace $u$ in it by its expression (6), the exponential $e^{2ax^2}$ that occurs in this expression will disappear. This shows that after the substitution the point $x=\infty$ will be an algebraic singular point of the function $\mathrm{F}$ (which now depends only on $x$, since we have replaced $u$ by a known function of $x$).

We can therefore expand $\mathrm{F}$ in decreasing powers (integer or fractional) of $x$. If we have only integer powers, we will get
\[
\frac{dy}{y\,dx}=2ax+b+\frac{c}{x}+\cdots,
\]
and we are back in the preceding case. If, on the other hand, we had fractional powers, we would find
\[
y=e^{\varphi\left(x^{\frac{1}{p}}\right)}x^c\psi\left(x^{\frac{1}{p}}\right),
\]
where $\varphi$ is the expression for a polynomial and $\psi$ the expression for a holomorphic function.

Equation (1) would therefore have to be satisfied by an abnormal series, and we have made no such assumption.

We must therefore conclude that in all cases the stated condition is necessary and sufficient for an equation of rank 2 to have a normal integral. The same reasoning would show that this holds for an equation of any rank.

Suppose now that the normal series we are considering, which satisfies equation (1), does not converge. Let
\[
\mathrm{S}=e^{ax^2+bx}x^\lambda\varphi(x)
\]
be this divergent normal series. Let us form the series
\[
\mathrm{S}_1=e^{ax^2-bx}x^\lambda\varphi(-x)
\]
\Folio{328}%
and multiply these two series together. We will find
\[
\mathrm{S}'=\mathrm{S}\mathrm{S}_1=e^{2at}t^\lambda\varphi(\sqrt{t})\varphi(-\sqrt{t})
\qquad (t=x^2)
\]
and $\mathrm{S}'$ will be a normal series of the first order in $t$ that formally satisfies equation (3), which is of rank 1. This series $\mathrm{S}'$ will then represent a certain integral $u$ of that equation asymptotically, by what we proved in Section III.

If we now set
\[
\frac{dy}{y\,dx}=\frac{\displaystyle\sum \Phi'_q\frac{d^qu}{dx^q}}{\displaystyle\sum \Phi_q\frac{d^qu}{dx^q}}
\]
(with the $\Phi$ and the $\Phi'$ having the same meaning as above), $y$ will be an integral of equation (1).

I say that $y$ will be represented asymptotically by the series $\mathrm{S}$.

Indeed, by the usual rules of calculation we can form the following series:
\[
\sum \Phi'_q\frac{d^q\mathrm{S}'}{dx^q}\qquad \text{and}\qquad
\sum \Phi_q\frac{d^q\mathrm{S}'}{dx^q}.
\]
This gives us two divergent series that will represent asymptotically
\[
\sum \Phi'_q\frac{d^qu}{dx^q}\qquad \text{and}\qquad
\sum \Phi_q\frac{d^qu}{dx^q}.
\]

This needs a word of explanation. To establish the asymptotic equalities
\[
\tag{7}
\sum \Phi'_q\frac{d^q\mathrm{S}'}{dx^q}=\sum \Phi'_q\frac{d^qu}{dx^q};
\qquad
\sum \Phi_q\frac{d^q\mathrm{S}'}{dx^q}=\sum \Phi_q\frac{d^qu}{dx^q},
\]
we have to accept that $\dfrac{d^qu}{dx^q}$ is represented asymptotically by $\dfrac{d^q\mathrm{S}'}{dx^q}$ in the same way that $u$ is represented by $\mathrm{S}'$. Now the principles of Section I do not in general allow us to differentiate an asymptotic equality as we would an ordinary equality.

But this difficulty cannot stop us here. Indeed, $u$ satisfies a linear equation of order $n^2$ and rank 1, namely equation (3). It follows immediately that $\dfrac{d^qu}{dt^q}$ must satisfy a linear equation (8) which, like equation (3), will be of order $n^2$ and rank 1. By reasoning about equation (8) as we did about equation (3), we would see that this equation is satisfied
\Folio{329}%
formally by a normal series and that this series represents one of the integrals of the equation asymptotically. We could then easily check that this integral is $\dfrac{d^qu}{dt^q}$ and that this series is $\dfrac{d^q\mathrm{S}'}{dt^q}$. So we have asymptotically
\[
\frac{d^qu}{dt^q}=\frac{d^q\mathrm{S}'}{dt^q}
\]
and consequently
\[
\frac{d^qu}{dx^q}=\frac{d^q\mathrm{S}'}{dx^q}.
\]
We therefore also have asymptotically
\[
\begin{aligned}
yy_1
&=\sum \Phi_q\frac{d^q\mathrm{S}'}{dx^q}
=e^{2ax^2}\left(\alpha_0x^\lambda+\alpha_1x^{\lambda-1}+\alpha_2x^{\lambda-2}+\cdots\right),\\
\frac{dy}{dx}y_1
&=\sum \Phi'_q\frac{d^q\mathrm{S}'}{dx^q}
=e^{2ax^2}\left(\beta_0x^{\lambda+1}+\beta_1x^\lambda+\beta_2x^{\lambda-1}+\cdots\right).
\end{aligned}
\]
It is also easy to check that
\[
\beta_0=2a\alpha_0.
\]
We will therefore have asymptotically
\[
\begin{aligned}
\frac{e^{-2ax^2}}{\alpha_0x^\lambda}yy_1
&=1+\frac{\alpha_1}{\alpha_0}x^{-1}+\frac{\alpha_2}{\alpha_0}x^{-2}+\cdots=1+\Sigma_1,\\
\frac{e^{-2ax^2}}{\alpha_0x^\lambda}\frac{dy}{dx}y_1
&=2ax+\frac{\beta_1}{\alpha_0}+\frac{\beta_2}{\alpha_0}x^{-1}+\cdots=\Sigma_2.
\end{aligned}
\]

If we therefore set
\[
\begin{aligned}
\frac{e^{-2ax^2}}{\alpha_0x^\lambda}yy_1&=1+\omega_1,\\
\frac{e^{-2ax^2}}{\alpha_0x^\lambda}\frac{dy}{dx}y_1&=\omega_2,
\end{aligned}
\]
the functions $\omega_1$ and $\omega_2$ will be represented asymptotically by the series $\Sigma_1$ and $\Sigma_2$, and we will have
\[
\frac{dy}{y\,dx}=\frac{\omega_2}{1+\omega_1}.
\]
But
\[
\frac{1}{1+\omega_1}=1-\omega_1+\omega_1^2-\cdots
\]
is a holomorphic function of $\omega_1$ at $\omega_1=0$. So by the principles of Section I we can substitute its asymptotic expression $\Sigma_1$ into it, following the usual rules of calculation. We will get a divergent series $\Sigma_3$ that will represent $\dfrac{1}{1+\omega_1}$ asymptotically.

\Folio{330}%
But by the principles of that same section, we are entitled to multiply the two asymptotic equalities
\[
\begin{aligned}
\omega_2&=\Sigma_2,\\
\frac{1}{1+\omega_1}&=\Sigma_3,
\end{aligned}
\]
by the usual rules of calculation, which gives us asymptotically
\[
\frac{dy}{y}=dx\,\Sigma_3\Sigma_2.
\]

If I also remind you that the principles of Section I allow us to integrate asymptotic equalities as we do ordinary equalities, I will write
\[
\log y=\int dx\,\Sigma_3\Sigma_2,
\]
which shows that $\log y$ can be represented asymptotically by a certain series that we can easily form and that we will write as
\[
ax^2+bx+\lambda\log x+\frac{\gamma_1}{x}+\frac{\gamma_2}{x^2}+\cdots
=ax^2+bx+\lambda\log x+\Sigma_4.
\]

Let us now set
\[
y=e^{ax^2+bx}x^\lambda e^\eta.
\]
Then $\eta$ will be represented asymptotically by $\Sigma_4$. But $e^\eta$ is a holomorphic function of $\eta$ at $\eta=0$, so I can substitute for $\eta$ its asymptotic expression $\Sigma_4$, which gives asymptotically
\[
y=e^{ax^2+bx}x^\lambda e^{\Sigma_4}.
\]
It follows that $y$ is represented asymptotically by a series of normal form that cannot differ from $\mathrm{S}$.

The asymptotic equality
\[
y=\mathrm{S}
\]
is therefore proved.

But we should observe that we cannot regard every integral of linear equation (2) as the product of an integral $y$ of equation (1) and what that same integral becomes when we change $x$ to $-x$, or even as the product of an integral $y$ of equation (1) and an integral $y_1$ of equation $(1')$, obtained by changing $x$ to $-x$ in equation (1). This property belongs to only certain particular integrals of equation (2).

\Folio{331}%
It follows that if we derive $y$ from the equality
\[
\tag{8}
\frac{dy}{y\,dx}=\frac{\displaystyle\sum \Phi'_q\frac{d^qu}{dx^q}}{\displaystyle\sum \Phi_q\frac{d^qu}{dx^q}},
\]
the resulting value of $y$ will be an integral of equation (1) only if we have chosen certain particular integrals of equation (2) for $u$. Among these particular integrals, however, we can find $n^2$ that are linearly independent.

It is easy to see that among the integrals of equation (2) there is one (which I will call $u_1$) that is represented asymptotically by a normal series $\mathrm{S}_1$ (assuming, for example, to be definite, that $x$ increases indefinitely through positive real values) and is such that we can find $(n^2-1)$ others whose ratio to $u_1$ tends to zero as $x$ increases indefinitely.

Let $u_2$, $u_3$, $\ldots$, $u_{n^2}$ denote these $(n^2-1)$ integrals. We will have
\[
\lim\frac{u_2}{u_1}=0,\qquad
\lim\frac{u_3}{u_1}=0,\qquad
\ldots,\qquad
\lim\frac{u_{n^2}}{u_1}=0.
\]
The general integral of equation (2) will then be of the form
\[
\mathrm{A}_1u_1+\mathrm{A}_2u_2+\cdots+\mathrm{A}_{n^2}u_{n^2},
\]
and will be represented asymptotically by the series $\mathrm{A}_1\mathrm{S}_1$ provided that $\mathrm{A}_1$ is nonzero. Thus the most general integral of equation (2) will be represented asymptotically by a normal series.

Let us now turn from the most general integral of equation (2) to the most general among those that, when substituted for $u$ in equation (8), give $y$ as an integral of equation (1). If we want this to happen, we cannot choose the constants of integration $\mathrm{A}_1$, $\mathrm{A}_2$, $\ldots$, $\mathrm{A}_{n^2}$ arbitrarily. Certain quadratic relations (9) must hold between them. But even if we assume that these quadratic equations (9) are satisfied, $\mathrm{A}_1$ will in general be nonzero. So the most general integral of equation (2) among those satisfying relations (9) is still represented asymptotically by a normal series.

It follows from this and from the arguments above that the \emph{most general} integral of equation (1) will be represented asymptotically by a normal series.

\Folio{332}%
It is in this sense that we can regard the results of Section III as generalized.

The preceding argument applies in the same way if, because the determinant of equations (5) vanishes, the expression $\dfrac{dy}{y\,dx}$ ceases to be rational and becomes an algebraic function of $x$, $u$, and its derivatives. Indeed, this argument rests on the principle proved in Section I that all the usual operations except differentiation apply to asymptotic equalities. In general we cannot differentiate an asymptotic equality. But by what we saw above, in the particular case where $u$ is an integral of a linear equation, we can differentiate the asymptotic equality
\[
u=\mathrm{S}'.
\]

So there is no difficulty.

The preceding argument would require no changes if equation (1) had arbitrary rank in place of rank 2.

Thus the results of Sections III and IV can be extended to the most general case, with the restrictions stated above.

I can therefore state the following result, which will conclude this paper:

The most general integral of an equation of arbitrary rank is represented asymptotically by one of the normal series that formally satisfy that same equation.

There may be an exception if the equation admits abnormal series.

\begin{quote}
\small Paris, February~7, 1886.
\end{quote}

\ornament

\par\Needspace{13\baselineskip}
\clearpage
\Unit{thome}
\Folio{333}%
\noindent\rule{\linewidth}{0.4pt}\par
\begin{headc}
{\large REMARKS}\\[0.45em]
{\small ON}\\[0.45em]
{\Large THE IRREGULAR INTEGRALS}\\[0.45em]
{\small OF}\\[0.45em]
{\large LINEAR EQUATIONS}\\[0.45em]
{\small (REPLY TO MR. THOMÉ)}
\end{headc}
\shortline
\begin{headu}
\emph{Acta mathematica}, vol.~10, pp.~310--312 (1887).
\end{headu}
\shortline

I have published two papers on the irregular integrals of linear equations, the first, \emph{Sur les équations linéaires aux différentielles ordinaires et aux différences finies}, in the \emph{American Journal of mathematics} (vol.~7, 1885, pp.~203--258), the second, \emph{Sur les intégrales irrégulières des équations linéaires}, in \emph{Acta mathematica} (vol.~8, 1886, pp.~295--344). These two papers prompted Mr. Thomé to write a \emph{Bemerkung zur Theorie der linearen Differentialgleichungen}, which he had printed in the \emph{Journal de Crelle} (vol.~101, 1887) and which I cannot leave unanswered.

Take a linear equation of the following form:
\[
\tag{1}
\mathrm{P}_n\frac{d^ny}{dx^n}+\mathrm{P}_{n-1}\frac{d^{n-1}y}{dx^{n-1}}+\cdots+\mathrm{P}_1\frac{dy}{dx}+\mathrm{P}_0y=0,
\]
where the $\mathrm{P}$ are polynomials in $x$, all of the same degree $m$.

One can prove that for very large $x$ this equation admits $n$ integrals of the following form:
\[
x^{\rho_i}\psi_i\qquad (i=1,2,\ldots,n),
\]
where the $\psi$ are convergent series that extend infinitely in both directions, in positive and negative powers of $x$. But there is no way to determine the exponents $\rho$ and the coefficients of the series $\psi$.

\Folio{334}%
On the other hand, we find $n$ series that I will call \emph{normal series} and that \emph{formally} satisfy equation (1). These series, which are generally divergent, are of the form
\[
e^{a_ix}x^{r_i}\varphi_i\qquad (i=1,2,\ldots,n),
\]
where the $\varphi$ are series arranged in negative powers of $x$. I have proved two theorems about this:

1\textsuperscript{o}\enspace For a normal series to converge, it is necessary and sufficient that the Laplace transform of equation (1) admit an integral holomorphic throughout the plane.

2\textsuperscript{o}\enspace Even when a normal series diverges, it represents one of the integrals of equation (1) \emph{asymptotically} as $x$ increases indefinitely with a fixed argument.

Mr. Thomé attacks both theorems, but from two different points of view. As for the first, he does not dispute its correctness, but he declares it of no interest. This is a difficult point to argue about.

According to Mr. Thomé, it is as hard to ascertain whether the transformed equation has a holomorphic integral as it is to tell whether the normal series converges. I readily agree, but I think that when we are faced with two equally insoluble problems, it is not useless to show that they reduce to each other.

One would think Mr. Thomé expected me to state the conditions for the convergence of normal series explicitly. It was not in my power to do so. These conditions can obviously be expressed by relations between the $(n+1)(m+1)$ coefficients of the polynomials $\mathrm{P}$, but these relations are not algebraic. All we can do is study the transcendents that enter into them. In establishing that convergence is tied to a property of the group of the transformed equation, I was showing at the same time that these transcendents are closely connected with other functions I studied in my paper \emph{Sur les groupes des équations linéaires} (\emph{Acta mathematica}, vol.~4, 1884, pp.~201--311)\footnote{\emph{Œuvres} de H. Poincaré, vol.~II, p.~300.}. The results I have given on these two classes of transcendents are admittedly very incomplete. But it is likely that no others will be found for some time. That is what
\Folio{335}%
led me to publish them, though I share Mr. Thomé’s regret about the gaps that still remain.

As for the second theorem, Mr. Thomé considers it false, and that is because he interprets it as follows:

The same normal series would always represent the same integral asymptotically, whatever argument $x$ has as it increases indefinitely. It would follow that the exponents $r_i$ would have to equal the exponents $\rho_i$.

I never said anything so foolish, and Mr. Thomé has no grounds for attributing it to me. All of Section V of the paper in the \emph{American Journal} is devoted to proving the opposite, and I repeated the opposite several times in the paper in \emph{Acta mathematica}, particularly in the last two lines of page 309 and the first eight lines of page 310.

As for those ten lines, I admit I would have done better to underline them. But when it came to Section V, I could not imagine an entire section escaping the notice of even the most inattentive reader.

I can foresee Mr. Thomé’s reply: but, he will say, if you cannot give us the values of the exponents $\rho$ explicitly, your work is of no interest. I am sorry, but it is impossible to determine them explicitly. We have to make do with methods of approximation that we can carry on indefinitely, and that is what I did in the end, in Section V, by reducing the problem to finding the group of a linear equation, a question I had treated, though incompletely, in the paper cited from \emph{Acta mathematica} (vol.~4).

\begin{quote}
\small Paris, July~24, 1887.
\end{quote}

\ornament

\par\Needspace{17\baselineskip}
\clearpage
\Unit{extract}
\Folio{336}%
\begin{headc}
{\large EXCERPT}\\[0.65em]
{\small FROM AN}\\[0.85em]
{\Large UNPUBLISHED MEMOIR BY HENRI POINCARÉ}\footnotemark
\end{headc}

\shortline
\begin{headu}
\emph{Acta mathematica}, vol.~39, pp.~58--93 (1923).
\end{headu}
\shortline

\footnotetext{This Memoir was first published by Mr. Mittag-Leffler in Volume 39 of \emph{Acta mathematica}. As is well known, the eminent Swedish mathematician devoted Volume 38 of the same journal to a survey of H. Poincaré’s masterly work in its many aspects. In this Volume we have already drawn on the part of that survey entitled “Analyse des travaux scientifiques de H. Poincaré faite par lui-même.” Volume 39 brings Karl Weierstrass, Henri Poincaré, and Sonja Kowalewsky together in a common feeling of gratitude. Alongside a lecture on the life of Weierstrass, it includes extensive correspondence by these scholars and the unpublished Memoir in question. We take this opportunity to thank Mr. Mittag-Leffler publicly for the important service he has thus rendered to Science.

In presenting H. Poincaré’s unpublished Memoir, Mr. N.-E. Nörlund adds some remarks from which we draw most of what follows:

[\,\ldots\,]\Slp{h336a}

Here we have the first sketch of H. Poincaré’s work on integrating linear differential equations with rational coefficients by means of the \emph{single-valued} transcendental functions obtained by regarding the independent variable as a function of the quotient of two solutions of a second-order equation. All of Volume II of these \emph{Works} can be seen as a development, exceptional in its scope and depth, of the remarks made in this first work.\hfill (J. D.)}

In the latest issue of the Journal de Borchardt\footnote{Vol.~89, 1880, pp.~151--169.}, Mr. Fuchs published a Memoir summarized in a letter to Mr. Hermite printed in the
\Folio{337}%
\emph{Comptes rendus}\footnote{Vol.~90, 1880, pp.~678--680.}. This Memoir concerns second-order equations. I will assume that the differential equation under consideration has been reduced to the canonical form
\[
\frac{d^2y}{dx^2}=\mathrm{Q}y.
\]

Mr. Fuchs proves that, \emph{under certain conditions}, if $f(x)$ and $\varphi(x)$ are two [linearly distinct] integrals of the given equation:

1\textsuperscript{o} If we set
\[
\frac{f(x)}{\varphi(x)}=z,
\]
$x$ is a meromorphic function of $z$;

2\textsuperscript{o} If we set
\[
\begin{aligned}
\int_0^x f(x)\,dx+\int_0^{x_1} f(x_1)\,dx_1&=u_1,\\
\int_0^x \varphi(x)\,dx+\int_0^{x_1} \varphi(x_1)\,dx_1&=u_2,
\end{aligned}
\]
every symmetric rational function of $x$ and $x_1$ is a meromorphic function of $u_1$ and $u_2$.

The latter result allows him to define functions analogous to Abelian functions. But I will deal here only with the first, which allows us to define functions analogous to doubly periodic functions.

\emph{Mr. Fuchs’s conditions are not necessary and sufficient} for this first result to be true.

For $x$ to be a meromorphic function, the difference between the roots of the determining equation must be an aliquot part of unity at every singular point, including the point $\infty$.

Indeed, take any value of $z$,
\[
z=a,
\]
that does not correspond to a singular point of the given equation. We have
\[
f(x)-z\varphi(x)=0,
\]
from which we can expand $x$ in powers of $z-a$, unless the two expressions
\[
\begin{gathered}
f(x)-a\varphi(x),\\
f'(x)-a\varphi'(x)
\end{gathered}
\]
\Folio{338}%
vanish simultaneously. But since we have assumed that the value $z=a$ corresponds to a value of $x$ that is not a singular point of the given equation, these two expressions could vanish at this value of $x$ only if
\[
f(x)-a\varphi(x)
\]
were identically zero, that is, if $f(x)$ and $\varphi(x)$ were not linearly independent, which was ruled out.

Now suppose that $a$ corresponds to a singular point $x=b$ at a finite distance. Then, with $f_1(x)$ and $f_2(x)$ functions of $x$, holomorphic and $\gtrless0$ at $x=b$, with $\alpha$, $\beta$, $\gamma$, $\delta$ constants, and with $\rho_1$ and $\rho_2$ the roots of the determining equation, we have
\[
\begin{aligned}
&\alpha(x-b)^{\rho_1}f_1(x)+\beta(x-b)^{\rho_2}f_2(x)\\
&\qquad+z\bigl[\gamma(x-b)^{\rho_1}f_1(x)+\delta(x-b)^{\rho_2}f_2(x)\bigr]=0,
\end{aligned}
\]
or, if the real part of $\rho_1$ $>$ the real part of $\rho_2$,
\[
(x-b)^{\rho_1-\rho_2}f_1(x)(\alpha+\gamma z)+f_2(x)(\beta+\delta z)=0.
\]

For $z=a$ we must have $x=b$, that is,
\[
\beta+\delta a=0.
\]

Besides, we have
\[
\alpha+\gamma a\gtrless0,
\]
since otherwise we would have
\[
\frac{\alpha}{\beta}=\frac{\gamma}{\delta},
\]
which we have not assumed. Thus we have
\[
(x-b)^{\rho_1-\rho_2}
=-\frac{f_2(x)}{f_1(x)}\frac{\delta(z-a)}{\alpha+\gamma a+\gamma(z-a)},
\]
or
\[
(\rho_1-\rho_2)\mathrm{L}(x-b)=\mathrm{L}(z-a)+
\mathrm{L}\frac{-\delta f_2(x)}{f_1(x)[\alpha+\gamma a+\gamma(z-a)]},
\]
or
\[
\frac{\mathrm{L}(z-a)}{\mathrm{L}(x-b)}
=\rho_1-\rho_2-
\frac{\displaystyle\mathrm{L}\frac{-\delta f_2(x)}{f_1(x)[\alpha+\gamma a+\gamma(z-a)]}}
{\mathrm{L}(x-b)},
\]
or, for $z=a$, $x=b$,
\[
\lim\frac{\mathrm{L}(z-a)}{\mathrm{L}(x-b)}=\rho_1-\rho_2;
\]
now if $x$ is a holomorphic function of $z$ at $z=a$, we have
\[
x-b=\mathrm{A}_n(z-a)^n+\mathrm{A}_{n+1}(z-a)^{n+1}+\ldots,
\]
\Folio{339}%
or
\[
\lim\frac{\mathrm{L}(z-a)}{\mathrm{L}(x-b)}=\frac1n,
\]
and hence
\[
\rho_1-\rho_2=\frac1n.
\]

Thus \emph{the difference between the roots of the determining equation must be an aliquot part of unity}.

Conversely, if
\[
\rho_1-\rho_2=\frac1n,
\]
we get
\[
\mathrm{F}(x,z)=(x-b)f_1^n(x)(\alpha+\gamma z)^n
+(-1)^{n-1}f_2^n(x)(\beta+\delta z)^n=0,
\]
and from this we can find $x$ as a holomorphic function of $z$, since at $z=a$,
\[
\frac{d\mathrm{F}}{dx}=f_1^n(x)(\alpha+\gamma a)^n
\]
does not vanish.

The same argument applies if, for $z=a$, $x=\infty$.

\emph{Consequence}: For $x$ to be a meromorphic function of $z$ --- whenever $z$ takes a value corresponding to a finite value of $x$ that is not a singular point, a finite value of $x$ that is a singular point, or an infinite value of $x$ --- it is necessary and sufficient for $(\rho_1-\rho_2)$ to be an aliquot part of unity at every singular point, including the point $\infty$.

These conditions are therefore necessary for $x$ to be a meromorphic function of $z$ throughout the plane.

\emph{Are they sufficient?} They would be if we could show that we can reach every value of $z$ by taking $x$ a \emph{finite} number of times around \emph{finite} contours on the sphere. This is what Mr. Fuchs seems to have assumed without proof.

If that were so, if $z$ took every possible value as $x$ traced an arbitrary contour in the plane while crossing each of the cuts (which can be made between the singular points) only a finite number of times, then $x$ as a function of $z$ would be meromorphic throughout the plane and indeed \emph{throughout the sphere}, and consequently \emph{rational}.

It would follow that equation (1) admits an algebraic integral. This happens sometimes, but it does not always happen, as Mr. Fuchs himself has proved.

\Folio{340}%
Thus by tracing a certain given contour (enclosing more than one singular point) an infinite number of times, we reach a singular value of $z$ that we could not reach by tracing finite contours a finite number of times.

If there are only one or two of these singular values of $z$ on the sphere, there is no difficulty.

Indeed, let $\alpha$ and $\beta$ be these two singular values. We set
\[
z=\frac{\beta e^{it}+\alpha}{e^{it}+1}.
\]

Then $z$ cannot equal $\alpha$ or $\beta$ at any finite value of $t$. Thus for all finite values of $t$, $x$ is a meromorphic function of $z$ and consequently of $t$. Thus $x$ is a monodromic function of $t$ throughout the plane, and consequently throughout the sphere. By a change of variables, then, we are back in the case where $x$ is meromorphic throughout the plane. Only now it is in $t$, not in $z$, that $x$ is meromorphic. For it to be meromorphic in $z$ as well, $x$, regarded as a function of $t$, would have to admit the period $2\pi$, which we cannot tell \emph{a priori}.

If there are more than two singular values on the sphere, such a device no longer works. Whatever change of variable we make, at least one singular point will remain at a finite distance, and for $x$ to be monodromic throughout the plane, $x$ will have to be monodromic in the neighborhood of that singular point. Now \emph{Mr. Fuchs’s proof does not apply to such points}.

This objection does not arise in the analogous proofs one finds in the theory of elliptic or Abelian functions. Take, for instance,
\[
\int_0^x\frac{dx}{\sqrt{(1-x^2)(1-k^2x^2)}}=z.
\]

It is easy to prove that $x$ is meromorphic in $z$ at every value of $z$ that we can reach by taking $x$ a finite number of times around a finite contour on the sphere. We can conclude that $x$ is monodromic throughout the plane, and consequently throughout the sphere, since $z$ tends to infinity when we take $x$ an infinite number of times around any contour.

Nothing of the sort happens in the theory of linear differential equations.

\Folio{341}%
I think I have shown that Mr. Fuchs’s proof is inadequate. Still, let us look at the question from yet another point of view.

We can always put the differential equation in the form
\[
\tag{1}
\frac{d^2y}{dx^2}=\mathrm{Q}y,
\]
where $\mathrm{Q}$ is a function of $x$.

Setting $\dfrac{dy}{dx}=t$, we find\footnote{[Provided we set $z=\dfrac{y_1}{y}$, since we can take $y\dfrac{dy_1}{dx}-y_1\dfrac{dy}{dx}=1$.]} the following differential equations connecting the functions $x$, $y$, $z$, $t$:
\[
\frac{dx}{dz}=y^2,\qquad
\frac{dy}{dz}=ty^2,\qquad
\frac{dt}{dz}=\mathrm{Q}y^3.
\]

For $x$ to be a meromorphic function of $z$, it is necessary and sufficient that, \emph{whenever $z$ is finite, all} the relations between $x$ and $z$ derived from these differential equations be of the form
\[
x=\text{a monodromic function of }z,
\]
or
\[
z=\mathrm{const.}
\]

Now $x$, $y$, $t$ are meromorphic in $z$, except:

\hspace*{2em}1\textsuperscript{o}\quad When\quad $\mathrm{Q}=\infty$;

\hspace*{2em}2\textsuperscript{o}\quad When\quad $x=\infty$;

\hspace*{2em}3\textsuperscript{o}\quad When\quad $y=\infty$;

\hspace*{2em}4\textsuperscript{o}\quad When\quad $t=\infty$.

\emph{Mr. Fuchs has examined only the first two exceptions. The other two remain to be examined.} Let $y=\infty$, then. How can $y$ become infinite? Suppose that $x$ traces a certain contour $\mathrm{C}$ infinitely many times. Suppose that there are two integrals $f$ and $\varphi$ of equation (1) that change into $\alpha f$ and $\beta\varphi$, respectively, when $x$ traces this contour once, and let
\[
y=\lambda f+\mu\varphi.
\]

After $x$ has traced the contour $\mathrm{C}$ $m$ times, $y$ will have changed into
\[
\lambda\alpha^m f+\mu\beta^m\varphi;
\]
but the particular form of equation (1) allows us to assume
\[
\alpha\beta=1.
\]

\Folio{342}%
Thus, unless $\operatorname{mod}\alpha=1$, we have
\[
\text{limit of }y\ (\text{for }m=\infty)=\infty.
\]

Let $y=\infty$, then. Set $y=\dfrac1\eta$. The differential equations become
\[
\frac{dx}{\eta}=\frac{d\eta}{-\eta^3t}
=\frac{dt}{\mathrm{Q}}=\frac{dz}{\eta^3},
\]
and their integrals, if $\mathrm{Q}\gtrless0$, $t\gtrless\infty$, reduce to
\[
\eta=0,\qquad x=\mathrm{const.},\qquad z=\mathrm{const.}
\]

Since the relation between $x$ and $z$ here reduces to $z=\mathrm{const.}$, there is no difficulty.

Suppose, then, that $\mathrm{Q}=0$. Setting
\[
\eta=\eta_1 z^{\frac12},\qquad t=t_1 z^{-\frac12},
\]
we get
\[
\frac{dz}{\eta_1^3 z}=\frac{dx}{\eta_1}
=\frac{d\eta_1}{-\eta_1^3t_1-\frac12\eta_1^4}
=\frac{dt_1}{\mathrm{Q}+\frac12 t_1\eta_1^3}.
\]

We still have to prove that $x$ stays holomorphic in $z$ when we have
\[
\eta_1=\mathrm{Q}=0,\qquad t_1\gtrless\infty,
\]
and this is what Mr. Fuchs has not done.

We would then have to examine the following cases:
\[
\begin{gathered}
t=\infty,\\
y=\mathrm{Q}=\infty,\qquad y=t=\mathrm{Q}=\infty,\qquad y=x=\infty,\\
y=t=x=\infty.
\end{gathered}
\]

These considerations show, I think, that Mr. Fuchs’s proof is inadequate and that we must study the question more closely.

Let us first take an example cited by Mr. Fuchs, namely equation (1) (\emph{Journal de Borchardt}, 2nd Heft, 89th Band, p.~168):
\[
\tag{1}
\frac{d^2y}{dx^2}=\left[-\frac{2}{9(x-a_1)^2}
+\frac{5}{18(x-a_1)(x-a_2)}-\frac{35}{144(x-a_2)^2}\right]y.
\]

This equation has three singular points:
\[
a_1,\quad a_2\quad\text{and}\quad\infty.
\]

The difference between the roots of the fundamental determining equation is:
\[
\begin{array}{ll}
\text{for }a_1,&\frac13;\\[0.35em]
\text{for }a_2,&\frac16;\\[0.35em]
\text{for }\infty,&\frac12.
\end{array}
\]

\Folio{343}%
On the sphere representing the values of $x$, let us make two cuts, one from $a_2$ to $a_1$, the other from $a_2$ to infinity.

Let $z=\dfrac{f(x)}{\varphi(x)}$, where $f(x)$ and $\varphi(x)$ are two integrals of equation (1). We can always choose them so that $z$ changes into $-z$ when $x$ goes around infinity, that is, when it traces a closed contour crossing the second cut.

When $x$ crosses the first cut so as to go around $a_1$, $z$ will change into $z'$, where $z'$ is related to $z$ by an equation of the form
\[
\frac{z'-\alpha}{z'-\beta}=e^{\frac{2i\pi}{3}}\frac{z-\alpha}{z-\beta}.
\]

Thus when $x$ goes around $a_2$ so as to cross the two cuts in succession, $z$ will change into $z''$, where
\[
\tag{2}
\frac{z''-\alpha}{z''-\beta}=e^{\frac{2i\pi}{3}}\frac{z+\alpha}{z+\beta}.
\]

Now the roots of the determining equation for $a_2$ differ by $\frac16$, so $z$ must be related to $z''$ by an equation of the form
\[
\tag{3}
\frac{z''-\gamma}{z''-\delta}=e^{\frac{i\pi}{3}}\frac{z-\gamma}{z-\delta}.
\]

Equating (2) and (3), we find by easy algebra that $\alpha\beta$ is zero, so that
\[
\alpha\quad\text{or}\quad\beta=0;
\]
let us take, for example,
\[
\alpha=0,\qquad\text{and then}\qquad\delta=0.
\]

If we now set
\[
z=\frac1t,
\]
$x$ will be a function of $t$ that does not change when we change
\[
\begin{gathered}
t\quad\text{into}\quad -t,\\
t\quad\text{into}\quad\beta'+e^{\frac{2i\pi}{3}}(t-\beta'),\\
t\quad\text{into}\quad\gamma'+e^{\frac{i\pi}{3}}(t-\gamma'),\qquad
\text{where}\quad\beta\beta'=\gamma\gamma'=1;
\end{gathered}
\]
we conclude from this that the function does not change when we change
\[
t\quad\text{into}\quad
t+\beta'\bigl(1-e^{\frac{2i\pi}{3}}\bigr)+\gamma'\bigl(1+e^{\frac{2i\pi}{3}}\bigr)
\]
\Folio{344}%
or
\[
t\quad\text{into}\quad
t+\gamma'\bigl(1-e^{\frac{i\pi}{3}}\bigr)+\beta'\bigl(1+e^{\frac{i\pi}{3}}\bigr).
\]

Moreover, if we make an infinite number of changes
\[
\text{from}\quad t\quad\text{to}\quad -t,
\]
or
\[
\text{from}\quad t\quad\text{to}\quad \beta'+e^{\frac{2i\pi}{3}}(t-\beta'),
\]
or
\[
\text{from}\quad t\quad\text{to}\quad \gamma'+e^{\frac{i\pi}{3}}(t-\gamma'),
\]
either we make $t$ tend to infinity or we keep going around in a cycle consisting of a finite number of values of $t$. It follows that there is only one singular point
\[
t=\infty.
\]

Now $x$ can cease to be monodromic in $t$ only at values of $t$ corresponding to singular points. Thus $x$ is monodromic for all finite values of $t$. Hence $x$ is meromorphic throughout the plane.

\emph{Consequently, $x$ is a doubly periodic function of $t$.}

The figure will give some idea of the properties of this function. The parallelograms of periods are
\[
\mathrm{A}_1\mathrm{A}_2\mathrm{A}_5\mathrm{A}_6,\quad
\mathrm{A}_2\mathrm{A}_3\mathrm{A}_6\mathrm{A}_7,\quad
\mathrm{A}_5\mathrm{A}_6\mathrm{A}_{10}\mathrm{A}_{11},\quad\ldots.
\]

\begin{center}
\begin{minipage}{\linewidth}
\centering
{\small\textbf{Fig. 1.}}\\[0.35em]
\begin{tikzpicture}[x=1.38cm,y=-2.39023cm,line join=round,line width=.42pt,
    every node/.style={inner sep=.8pt,font=\scriptsize}]
\foreach \row/\col in {0/0,0/2,0/4,0/6,1/1,1/3,1/5,2/0,2/2,2/4,2/6}{
  \foreach \h in {1,...,11}{
    \draw[line width=.22pt]
      ({\col+\h/12},{\row}) -- ({\col+\h/24},{\row+\h/24});
    \draw[line width=.22pt]
      ({\col+1-\h/12},{\row+1}) -- ({\col+1-\h/24},{\row+1-\h/24});
  }
}
\foreach \row in {0,...,3}{\draw (0,\row)--(7,\row);}
\foreach \row in {0,1,2}{
  \foreach \col in {0,...,6}{
    \draw (\col,\row)--({\col+1},{\row+1});
    \draw ({\col+1},\row)--(\col,{\row+1});
  }
}
\foreach \col/\lab in {0/1,2/2,4/3,6/4}{
  \node[above] at (\col,0) {$\mathsf{A}_{\lab}$};
  \node[above] at ({\col+1},0) {$\mathsf{A}'_{\lab}$};
}
\foreach \col/\lab in {0/1,2/2,4/3,6/4}{
  \node[right] at ({\col+.55},.5) {$\mathsf{A}''_{\lab}$};
}
\foreach \col/\lab in {1/5,3/6,5/7,7/8}{
  \node[above right] at ({\col+.02},1) {$\mathsf{A}_{\lab}$};
}
\foreach \col/\lab in {2/5,4/6,6/7}{
  \node[below right] at ({\col+.02},1) {$\mathsf{A}'_{\lab}$};
}
\foreach \col/\lab in {1/5,3/6,5/7}{
  \node[right] at ({\col+.55},1.5) {$\mathsf{A}''_{\lab}$};
}
\node[below left] at (0,2) {$\mathsf{A}_9$};
\foreach \col/\lab in {1/9,3/10,5/11,7/12}{
  \node[below right] at ({\col+.02},2) {$\mathsf{A}'_{\lab}$};
}
\foreach \col/\lab in {2/10,4/11}{
  \node[above right] at ({\col+.02},2) {$\mathsf{A}_{\lab}$};
}
\node[below right] at (6,2) {$\mathsf{A}_{12}$};
\foreach \col/\lab in {0/9,2/10,4/11,6/12}{
  \node[right] at ({\col+.55},2.5) {$\mathsf{A}''_{\lab}$};
}
\foreach \col/\lab in {0/13,2/14,4/15,6/16}{
  \node[below] at (\col,3) {$\mathsf{A}'_{\lab}$};
}
\foreach \col/\lab in {1/14,3/15,5/16,7/17}{
  \node[below] at (\col,3) {$\mathsf{A}_{\lab}$};
}
\end{tikzpicture}
\end{minipage}
\end{center}

These parallelograms are rhombi made up of two equilateral triangles.

We divide each of them into two equilateral triangles (each equal to one eighth
\Folio{345}%
of the area of the parallelogram), which we hatch, and a regular hexagon, which we leave blank.

The function $x$ does not change when $t$ turns:

1\textsuperscript{o} Through $180^\circ$ about a vertex of one of the hatched triangles;

2\textsuperscript{o} Or through $120^\circ$ about the center of one of these triangles;

3\textsuperscript{o} Or through $60^\circ$ about the center of one of the regular hexagons left blank.

Once we know $x$ as a function of $t$, we can easily integrate equation (1). Indeed, its integrals are:
\[
\sqrt{\frac{dx}{dt}},\qquad t\sqrt{\frac{dx}{dt}}.
\]

Now if $x$ is a doubly periodic function of $t$, an algebraic equation will relate $x$ to $\dfrac{dx}{dt}$. \emph{One of the integrals will therefore be algebraic in $x$.} In fact, if we form equation (1), we find
\[
\frac{d^2y}{dx^2}
=\left[-\frac{2}{9(x-a_1)^2}+\frac5{18(x-a_1)(x-a_2)}-\frac{35}{144(x-a_2)^2}\right]y
\]
whose integrals are obviously
\[
y_1=(x-a_1)^{\frac13}(x-a_2)^{\frac5{12}}
\]
and
\[
y_2=(x-a_1)^{\frac13}(x-a_2)^{\frac5{12}}
\int(x-a_1)^{-\frac23}(x-a_2)^{-\frac56}\,dx.
\]

Thus we have
\[
\frac{y_2}{y_1}=t=\int(x-a_1)^{-\frac23}(x-a_2)^{-\frac56}\,dx,
\]
from which we do indeed find $x$ as a doubly periodic function of $t$.

\Stmt
\emph{Remark.} --- Equation (1), then, admits only one algebraic integral, and it does admit one. In fact, it belongs to a very large class of differential equations that have one algebraic integral and only one.

Let
\[
\tag{4}
\frac{d^2y}{dx^2}=y\left[\sum\frac{\mathrm{A}_i}{(x-a_i)^2}
+\sum\frac{2\mathrm{B}_{ik}}{(x-a_i)(x-a_k)}\right].
\]

This equation will admit an algebraic integral provided we have
\[
\mathrm{B}_{ik}=\left[\frac12\pm\sqrt{\frac14+\mathrm{A}_i}\right]
\left[\frac12\pm\sqrt{\frac14+\mathrm{A}_k}\right].
\]

\Folio{346}%
We find the second integral by a simple quadrature\footnote{If we set $\alpha_i=\frac12\pm\sqrt{\frac14+\mathrm{A}_i}$, these conditions are sufficient (they are necessary only in the case of three singular points) for $y_1=\Pi(x-a_i)^{\alpha_i}$ to satisfy the equation. For this integral to be algebraic, we must therefore also require, once we have fixed the signs of the radicals, that all these radicals be \emph{commensurable}. The second integral $y_2=y_1\displaystyle\int\frac{dx}{y_1^2}$ then gives
\[
\frac{y_2}{y_1}=t=\int\frac{dx}{y_1^2}.
\]
\hfill (J. D.)}.

\shortline

The example just given shows that in certain cases Mr. Fuchs’s theorem holds and $x$ is a doubly periodic function of $z$.

Let us see how this can happen. \emph{Let us set ourselves the problem of finding when $x$ is a function of $z$ that can be reduced to doubly periodic functions.}

Or, what comes to the same thing, let us find when $x$ is a function of $z$ with only \emph{one} or \emph{two} singular points on the sphere representing the values of $z$.

Suppose Mr. Fuchs’s theorem is true, that is, that $x$ is a monodromic function of $z$. It will be a function of $z$ that returns to the same value when we change $z$ into $z'$, where
\[
\tag{5}
z'=\frac{az+b}{a'z+b'},
\]
(and this for infinitely many sets of values of $a$, $b$, $a'$, $b'$).

Now we can always put relation (5) between $z$ and $z'$ in the form
\[
\tag{6}
\frac{z'-\alpha}{z'-\beta}=\lambda\frac{z-\alpha}{z-\beta}
\]
or in the form
\[
\tag{7}
\frac1{z'-\alpha}=\frac1{z-\alpha}+\lambda.
\]

\begin{headc}\textbf{First case.}\end{headc}

Suppose that $x$ does not change when we change $z$ into $z'_0$, or into $z'_1$, or into $z'_2$, $\ldots$, and that \emph{all} the quantities $z'_0$, $z'_1$, $z'_2$, $\ldots$ are related to $z$ by relations that we can put in the form (6) in such a way that
\[
\lambda=e^{2i\pi h},
\]
\Folio{347}%
where $h$ is rational. In this case the number of quantities $z'_0$, $z'_1$, $z'_2$, $\ldots$ must be finite, and $x$ will be a rational function of $z$. Equation (1) will be algebraically integrable.

\begin{headc}\textbf{Second case.}\end{headc}

Suppose that $x$ does not change when we change $z$ into $z'$, where
\[
\frac{z'-\alpha}{z'-\beta}=\lambda\frac{z-\alpha}{z-\beta}
\qquad(\operatorname{mod}\lambda\gtrless1).
\]

If we set
\[
\frac{z-\alpha}{z-\beta}=t,
\]
$x$ will be a monodromic function of $t$ that does not change when we change $t$ into $\lambda t$.

There will then be two singular points:
\[
t=0,\qquad t=\infty.
\]

There could be no more without there being infinitely many, since $t=0$ and $t=\infty$ are the only points that remain fixed when we change $t$ into $\lambda t$. When $x$ goes around one of the singular points of equation (1), $t$ changes into $t'$, where
\[
\tag{8}
\frac{t'-a}{t'-b}=\lambda_1\frac{t-a}{t-b};
\]
here
\[
\lambda_1=e^{\frac{2i\pi}{n}},
\]
with $n$ an integer. If there are to be only finitely many singular points, substitution (8) must preserve the set of points
\[
t=0,\qquad t=\infty.
\]

Now this can happen in two ways:

1\textsuperscript{o} If substitution (8) leaves the point $t=0$ fixed and also leaves the point $t=\infty$ fixed.

For this to happen, substitution (8) must read
\[
t'=t e^{\frac{2i\pi}{n}}.
\]

2\textsuperscript{o} If substitution (8) changes the point $t=0$ into $t=\infty$ and the point $t=\infty$ into $t=0$.

\Folio{348}%
Such an interchange can take place only if substitution (8) changes $t$ into $t'$ and $t'$ into $t$, that is, if
\[
\lambda_1=-1.
\]

If in equation (8) we set
\[
\lambda_1=-1,\qquad t=0,\qquad t'=\infty,
\]
we get
\[
\frac{a}{b}=-1,
\]
whence
\[
\frac{t'-a}{t'+a}=-\frac{t-a}{t+a},
\]
or
\[
tt'-a^2=0,
\]
or finally
\[
t'=\frac{a^2}{t}.
\]

Thus, if there are to be only finitely many singular points, $t$ must change either into $te^{\frac{2i\pi}{n}}$ or into $\dfrac{a^2}{t}$ when $x$ goes around one of the singular points of equation (1).

We will therefore have a monodromic function of $t$ that will not change when we change
\[
t\quad\text{into}\quad\lambda t,
\]
or $t$ into
\[
te^{\frac{2i\pi}{n_1}},\quad te^{\frac{2i\pi}{n_2}},\quad\ldots,\quad te^{\frac{2i\pi}{n_h}},
\]
or $t$ into
\[
\frac{\mathrm{K}_1}{t},\quad\frac{\mathrm{K}_2}{t},\quad\ldots,\quad\frac{\mathrm{K}_p}{t},
\]
and consequently when we multiply $t$ by $\dfrac{\mathrm{K}_1}{\mathrm{K}_2}$, $\dfrac{\mathrm{K}_1}{\mathrm{K}_3}$, $\ldots$, $\dfrac{\mathrm{K}_1}{\mathrm{K}_p}$, or again by $e^{\frac{2i\pi}{m}}$, where $m$ is the least common multiple of $n_1$, $n_2$, $\ldots$, $n_k$.

If we now set
\[
t=e^u,
\]
$x$ will be a monodromic function of $u$ that does not change when we change $u$ into $u+\mathrm{L}\lambda$, or $u$ into $u+\dfrac{2i\pi}{m}$, or $u$ into $u+\mathrm{L}\mathrm{K}_1-\mathrm{L}\mathrm{K}_2$ or into $u+\mathrm{L}\mathrm{K}_1-\mathrm{L}\mathrm{K}_3$, $\ldots$, or into $u+\mathrm{L}\mathrm{K}_1-\mathrm{L}\mathrm{K}_p$.

This function therefore has a certain number of periods. These periods must be compatible, that is, we must be able to find commensurable quantities
\[
\alpha_2,\quad\alpha_3,\quad\ldots,\quad\alpha_p
\]
\Folio{349}%
such that
\[
\alpha_2\mathrm{L}\lambda+\mathrm{L}\mathrm{K}_1-\mathrm{L}\mathrm{K}_2,\quad
\alpha_3\mathrm{L}\lambda+\mathrm{L}\mathrm{K}_1-\mathrm{L}\mathrm{K}_3,\quad\ldots,\quad
\alpha_p\mathrm{L}\lambda+\mathrm{L}\mathrm{K}_1-\mathrm{L}\mathrm{K}_p
\]
are commensurable with $2i\pi$.

We can always assume
\[
\lambda=\frac{\mathrm{K}_1}{\mathrm{K}_2},
\]
since we took for $\lambda$ \emph{any one} of the quantities by which we can multiply $t$ without changing $x$. We must then be able to find commensurable quantities $\alpha_3$, $\ldots$, $\alpha_p$ such that
\[
\alpha_3\mathrm{L}\frac{\mathrm{K}_2}{\mathrm{K}_1}+\mathrm{L}\frac{\mathrm{K}_3}{\mathrm{K}_1},\quad
\alpha_4\mathrm{L}\frac{\mathrm{K}_2}{\mathrm{K}_1}+\mathrm{L}\frac{\mathrm{K}_4}{\mathrm{K}_1},\quad\ldots,\quad
\alpha_p\mathrm{L}\frac{\mathrm{K}_2}{\mathrm{K}_1}+\mathrm{L}\frac{\mathrm{K}_p}{\mathrm{K}_1}
\]
are commensurable with $2i\pi$. Thus:

\emph{Condition I.} --- 1\textsuperscript{o} The logarithms of the moduli of $\dfrac{\mathrm{K}_2}{\mathrm{K}_1}$, $\dfrac{\mathrm{K}_3}{\mathrm{K}_1}$, $\ldots$ must be commensurable with one another.

\emph{Condition II.} --- 2\textsuperscript{o} The quantities
\[
-\frac{\displaystyle\mathrm{L}\operatorname{mod}\frac{\mathrm{K}_3}{\mathrm{K}_1}}
{\displaystyle\mathrm{L}\operatorname{mod}\frac{\mathrm{K}_2}{\mathrm{K}_1}}\,
\mathrm{L}\frac{\mathrm{K}_2}{\mathrm{K}_1}+\mathrm{L}\frac{\mathrm{K}_3}{\mathrm{K}_1},\qquad\ldots
\]
must be commensurable with $2i\pi$.

If these conditions hold, $x$ will be a doubly periodic function of $u$.

Let us continue this discussion. First, observe that when $x$ goes around a singular point $a$ of equation (1), $t$ can never change into
\[
te^{\frac{2i\pi}{n}},
\]
as it seemed at first sight it might.

Indeed, if it did, then at $x=a$, $t$ would be zero or infinite, that is, it would go to a singular point, \emph{which is absurd}.

Whenever $x$ goes around a singular point of equation (1), $t$ will change into $\dfrac{\mathrm{K}_1}{t}$, or $\dfrac{\mathrm{K}_2}{t}$, $\ldots$, or $\dfrac{\mathrm{K}_p}{t}$.

Thus at every singular point of equation (1), the difference between the roots of the fundamental determining equation is $\frac12$.

\Stmt
\Folio{350}%
\textsc{Problem.} --- \emph{Can a doubly periodic function give rise in this way to a second-order linear differential equation?}

\Stmt
Let $h$ and $k$ be the two periods of $x$ regarded as a doubly periodic function of $u$. We will write
\[
\mathrm{A}\equiv0\qquad[\operatorname{mod}(h,k)]
\]
when we have
\[
\mathrm{A}=mh+nk,
\]
where $m$ and $n$ are real integers.

We must have
\[
\begin{gathered}
\mathrm{L}\mathrm{K}_1-\mathrm{L}\mathrm{K}_2
\equiv\mathrm{L}\mathrm{K}_1-\mathrm{L}\mathrm{K}_3
\equiv\ldots\equiv\mathrm{L}\mathrm{K}_1-\mathrm{L}\mathrm{K}_p
\equiv0\quad[\operatorname{mod}(h,k)],\\
2i\pi\equiv0\qquad[\operatorname{mod}(h,k)].
\end{gathered}
\]

For a single value of $x$, $u$ can take infinitely many values. Let $u_1$ be one of them. The others must satisfy one of the congruences
\[
\begin{gathered}
u\equiv u_1,\quad
u\equiv\mathrm{L}\mathrm{K}_1-u_1,\quad
u\equiv\mathrm{L}\mathrm{K}_2-u_1,\quad\ldots,\\
u\equiv\mathrm{L}\mathrm{K}_p-u_1\qquad[\operatorname{mod}(h,k)],
\end{gathered}
\]
that is, one of the two congruences
\[
u\equiv u_1,\qquad
u\equiv\mathrm{L}\mathrm{K}_1-u_1\quad[\operatorname{mod}(h,k)],
\]
since obviously
\[
\mathrm{L}\mathrm{K}_1-u_1\equiv\mathrm{L}\mathrm{K}_2-u_1
\equiv\ldots\equiv\mathrm{L}\mathrm{K}_p-u_1\qquad[\operatorname{mod}(h,k)].
\]

There are only two values in the parallelogram of periods satisfying these congruences. Thus $x$ is a doubly periodic function of $u$ with two poles. We will assume that these poles are $-a$ and $+a$, that is, that
\[
\mathrm{L}\mathrm{K}_1=0;
\]
we can always do this, since otherwise we would only have to multiply $t$ by a suitable factor.

We will then set
\[
x=\Lambda(u);
\]
we have
\[
\frac{dx}{du}=0
\]
whenever
\[
u\equiv0\qquad\text{or}\qquad u\equiv\frac h2,
\]
or
\[
u\equiv\frac k2\qquad\text{or}\qquad u\equiv\frac{h+k}{2}
\qquad[\operatorname{mod}(h,k)].
\]

\Folio{351}%
Whenever $\dfrac{dx}{du}\gtrless0$, we can expand $u$ in ascending powers of $(x-a)$ if $x$ is finite, or of $\dfrac1x$ if $x$ is infinite.

Suppose, on the other hand, that $u=0$, and let
\[
\Lambda(0)=\alpha.
\]

When $x$ goes around the point $\alpha$, $u$ changes into $-u$, and $u$ is zero for $x=\alpha$. Finally, we have
\[
x-\alpha=\mathrm{A}_2u^2+\mathrm{A}_3u^3+\ldots,
\]
where $\mathrm{A}_2\gtrless0$. From this we deduce
\[
u=\sqrt{x-\alpha}\,[\mathrm{B}_0+\mathrm{B}_1(x-\alpha)+\mathrm{B}_2(x-\alpha)^2+\ldots],
\]
where $\mathrm{B}_0\gtrless0$.

Likewise, if we let
\[
\Lambda\left(\frac h2\right)=\beta,\qquad
\Lambda\left(\frac k2\right)=\gamma,\qquad
\Lambda\left(\frac{h+k}2\right)=\delta,
\]
we will have
\[
\begin{aligned}
u-\frac h2&=\sqrt{x-\beta}\,[\mathrm{B}'_0+\mathrm{B}'_1(x-\beta)+\mathrm{B}'_2(x-\beta)^2+\ldots],\\
u-\frac k2&=\sqrt{x-\gamma}\,[\mathrm{B}''_0+\mathrm{B}''_1(x-\gamma)+\mathrm{B}''_2(x-\gamma)^2+\ldots],\\
u-\frac{h+k}2&=\sqrt{x-\delta}\,[\mathrm{B}'''_0+\mathrm{B}'''_1(x-\delta)+\mathrm{B}'''_2(x-\delta)^2+\ldots],
\end{aligned}
\]
where
\[
\mathrm{B}'_0\gtrless0,\qquad\mathrm{B}''_0\gtrless0,\qquad\mathrm{B}'''_0\gtrless0.
\]

Now let
\[
\begin{aligned}
y_1&=e^{-\frac u2}\sqrt{\frac{d\Lambda}{du}},\\[0.35em]
y_2&=e^{\frac u2}\sqrt{\frac{d\Lambda}{du}}.
\end{aligned}
\]

Infinitely many values of $u$ correspond to the same value of $x$. Let $u_0$ be one of them. The others will be
\[
\begin{gathered}
u_0+mh+nk,\\
-u_0+mh+nk,
\end{gathered}
\]
where $m$ and $n$ are integers. We will have
\[
\begin{aligned}
\Lambda(u_0+mh+nk)&=\Lambda(u_0),\\
\Lambda(-u_0+mh+nk)&=\Lambda(u_0),
\end{aligned}
\]
from which, by differentiation, we get
\[
\begin{aligned}
\Lambda'(u_0+mh+nk)&=\Lambda'(u_0),\\
-\Lambda'(-u_0+mh+nk)&=\Lambda'(u_0).
\end{aligned}
\]

\Folio{352}%
If we set $u=u_0$ in the formulas for $y_1$ and $y_2$, we find for these functions the values
\[
y_{10}\quad\text{and}\quad y_{20}.
\]

If we now set
\[
u=u_0+mh+nk,
\]
we find
\[
\begin{aligned}
y_1&=\pm y_{10}\,e^{-\frac{mh+nk}{2}},\\
y_2&=\pm y_{20}\,e^{+\frac{mh+nk}{2}}.
\end{aligned}
\]

If we now set
\[
u=-u_0+mh+nk,
\]
we get
\[
\begin{aligned}
y_1&=\pm\sqrt{-1}\,y_{20}\,e^{-\frac{mh+nk}{2}},\\
y_2&=\pm\sqrt{-1}\,y_{10}\,e^{\frac{mh+nk}{2}}.
\end{aligned}
\]

Thus $y_1$ and $y_2$ are functions of $x$ that can take infinitely many values for each value of $x$. But if $y_{10}$ and $y_{20}$ are one pair of values of these functions, all the other pairs will be of the form
\[
\begin{aligned}
y_1&=\alpha\,y_{10}+\beta\,y_{20},\\
y_2&=\alpha'y_{10}+\beta'y_{20},
\end{aligned}
\]
and moreover the determinant
\[
\alpha\beta'-\alpha'\beta
\]
will always equal $1$. This means that $y_1$ and $y_2$ satisfy an equation of the form
\[
\frac{d^2y}{dx^2}=\mathrm{U}y,
\]
where $\mathrm{U}$ is a function of $x$ that is monodromic throughout the plane.

To study the function $\mathrm{U}$ we must give $x$ every possible value on the sphere, and it is enough to give it each value just once. We can do this by giving $u$ all the values inside the parallelogram of periods.

If we first give $u$ a value such that
\[
\frac{dx}{du}\gtrless0,
\]
it is clear that $y_1$ and $y_2$ can be expanded in powers of $x-a$ if $x$ is finite. Moreover, neither $y_1$ nor $y_2$ vanishes. This means that $\mathrm{U}$ is holomorphic in $x$ if $x$ is finite.

\Folio{353}%
Now set $u=0$. We then have
\[
\begin{aligned}
u&=\sqrt{x-\alpha}\,[\mathrm{B}_0+\mathrm{B}_1(x-\alpha)+\ldots],\\
x-\alpha&=\mathrm{A}_2u^2+\mathrm{A}_3u^3+\ldots,
\end{aligned}
\]
which gives
\[
\frac{dx}{du}=2\mathrm{A}_2u+3\mathrm{A}_3u^2+\ldots,
\]
or
\[
\frac{d\Lambda}{du}=\frac{dx}{du}
=\sqrt{x-\alpha}\,[\mathrm{C}_0+\mathrm{C}_1(x-\alpha)+\ldots]
\]
with
\[
\mathrm{C}_0\gtrless0,
\]
or else
\[
\sqrt{\frac{d\Lambda}{du}}=\sqrt[4]{x-\alpha}\,[\mathrm{D}_0+\mathrm{D}_1(x-\alpha)+\ldots]
\]
with
\[
\mathrm{D}_0\gtrless0.
\]

Moreover,
\[
e^{-\frac u2}
=[\mathrm{E}_0+\mathrm{E}_1(x-\alpha)+\ldots]
+\sqrt{x-\alpha}\,[\mathrm{F}_0+\mathrm{F}_1(x-\alpha)+\ldots],
\]
where
\[
\mathrm{E}_0\gtrless0,\qquad\mathrm{F}_0\gtrless0,
\]
or finally
\[
y_1=\sqrt[4]{x-\alpha}\,[a_0+a_1(x-\alpha)+\ldots]
+\sqrt{x-\alpha}\,\sqrt[4]{x-\alpha}\,[b_0+b_1(x-\alpha)+\ldots]
\]
and
\[
y_2=\sqrt[4]{x-\alpha}\,[a_0+a_1(x-\alpha)+\ldots]
-\sqrt{x-\alpha}\,\sqrt[4]{x-\alpha}\,[b_0+b_1(x-\alpha)+\ldots].
\]

Here
\[
a_0\gtrless0,\qquad b_0\gtrless0.
\]

Thus at $x=\alpha$, $\mathrm{U}$ has a double pole. The point $x=\alpha$ is therefore a singular point of the equation
\[
\frac{d^2y}{dx^2}=\mathrm{U}y,
\]
and the roots of the corresponding determining equation are
\[
\frac14\qquad\text{and}\qquad\frac34.
\]

We reach the same result by setting
\[
u=\frac h2,\qquad u=\frac k2,\qquad u=\frac{h+k}{2},
\]
and consequently
\[
x=\beta,\qquad x=\gamma,\qquad x=\delta.
\]

\textsc{Consequence.} --- $\mathrm{U}$ \emph{is a meromorphic function of $x$ throughout the sphere. It is therefore a rational function.}

\Folio{354}%
The equation
\[
\frac{d^2y}{dx^2}=\mathrm{U}y
\]
therefore has rational coefficients. It has four singular points at a finite distance, and at these four singular points the roots of the determining equation are
\[
\frac14\qquad\text{and}\qquad\frac34.
\]

We conclude:

\emph{We can always form a linear differential equation with rational coefficients that can be integrated by means of a given doubly periodic function with two poles.}

If we choose this doubly periodic function (with periods $h$ and $k$) so that
\[
2i\pi\equiv0\qquad[\operatorname{mod}(h,k)],
\]
$x$ will be a monodromic function of $u$ with period $2i\pi$. \emph{It will therefore be a monodromic function of $t$ and consequently of $z$.}

Consequently, there are cases in which Mr. Fuchs’s theorem is true.

If, on the contrary, we choose this doubly periodic function so that we do not have
\[
2i\pi\equiv0\qquad[\operatorname{mod}(h,k)]
\]
$x$ will be a monodromic function of $u$. But since it does not have the period $2i\pi$, \emph{it will not be monodromic in $t$, nor consequently in $z$.}

\emph{Thus there are cases in which Mr. Fuchs’s theorem is false, even though the conditions this mathematician laid down are fulfilled.}

Let us try to form linear differential equations satisfying the preceding conditions.

These equations will read
\[
\begin{aligned}
\frac1y\frac{d^2y}{dx^2}
&=\frac{\mathrm{A}_2}{(x-\alpha)^2}+\frac{\mathrm{B}_2}{(x-\beta)^2}
+\frac{\mathrm{C}_2}{(x-\gamma)^2}+\frac{\mathrm{D}_2}{(x-\delta)^2}\\
&\qquad+\frac{\mathrm{A}_1}{x-\alpha}+\frac{\mathrm{B}_1}{x-\beta}
+\frac{\mathrm{C}_1}{x-\gamma}+\frac{\mathrm{D}_1}{x-\delta}.
\end{aligned}
\]

For the roots of the determining equation at the four singular points $\alpha$, $\beta$, $\gamma$, $\delta$ to be
\Folio{355}%
$\frac14$ and $\frac34$, we must have
\[
\tag{9}
\mathrm{A}_2=\mathrm{B}_2=\mathrm{C}_2=\mathrm{D}_2=-\frac3{16}.
\]

Now set $x=\dfrac1z$ and study the equation in the neighborhood of $z=0$. We get
\[
\begin{aligned}
z^4\frac{d^2y}{dz^2}+2z^3\frac{dy}{dz}
&=\biggl[\frac{\mathrm{A}_2z^2}{(1-\alpha z)^2}
+\frac{\mathrm{B}_2z^2}{(1-\beta z)^2}+\frac{\mathrm{C}_2z^2}{(1-\gamma z)^2}
+\frac{\mathrm{D}_2z^2}{(1-\delta z)^2}\\
&\qquad+\frac{\mathrm{A}_1z}{1-\alpha z}+\frac{\mathrm{B}_1z}{1-\beta z}
+\frac{\mathrm{C}_1z}{1-\gamma z}+\frac{\mathrm{D}_1z}{1-\delta z}\biggr]y.
\end{aligned}
\]

1\textsuperscript{o} In the neighborhood of $z=0$ the integrals of the equation must be regular. Thus the coefficient of $z$ in the expansion of the right-hand side must vanish. Thus
\[
\tag{10}
\mathrm{A}_1+\mathrm{B}_1+\mathrm{C}_1+\mathrm{D}_1=0;
\]

2\textsuperscript{o} The roots of the determining equation must equal $0$ and $-1$. Thus the coefficient of $z^2$ in the expansion of the right-hand side must vanish, giving
\[
\tag{11}
\mathrm{A}_2+\mathrm{B}_2+\mathrm{C}_2+\mathrm{D}_2
+\mathrm{A}_1\alpha+\mathrm{B}_1\beta+\mathrm{C}_1\gamma+\mathrm{D}_1\delta=0;
\]

3\textsuperscript{o} The expansions of the integrals must contain no logarithms. Thus the coefficient of $z^3$ must vanish as well, that is, we have
\[
\tag{12}
2\mathrm{A}_2\alpha+2\mathrm{B}_2\beta+2\mathrm{C}_2\gamma+2\mathrm{D}_2\delta
+\mathrm{A}_1\alpha^2+\mathrm{B}_1\beta^2+\mathrm{C}_1\gamma^2+\mathrm{D}_1\delta^2=0.
\]

The equation we have formed still depends on five parameters. In fact, we started with twelve parameters:
\[
\begin{array}{cccc}
\alpha&\beta&\gamma&\delta.\\
\mathrm{A}_2&\mathrm{B}_2&\mathrm{C}_2&\mathrm{D}_2.\\
\mathrm{A}_1&\mathrm{B}_1&\mathrm{C}_1&\mathrm{D}_1,
\end{array}
\]
and we have found the seven equations (9), (10), (11), (12) connecting these twelve parameters.

Now consider any doubly periodic function with two poles. We can write this function as
\[
\mathrm{A}\,\mathrm{Z}(u-a)-\mathrm{A}\,\mathrm{Z}(u-b)+\mathrm{B}=\Lambda(u).
\]

This function $\Lambda(u)$ depends on six parameters, namely:

\Folio{356}%
1\textsuperscript{o} The two periods $h$ and $k$;

2\textsuperscript{o} The two poles $a$ and $b$;

3\textsuperscript{o} The residue corresponding to the two poles, that is, $\mathrm{A}$;

4\textsuperscript{o} The constant $\mathrm{B}$.

If two functions $\Lambda(u)$ differ neither in the periods $h$ and $k$ nor in the quantities $\mathrm{A}$ and $\mathrm{B}$, but only in the poles $a$ and $b$, and if, moreover, $(a-b)$ has the same value for both functions, these functions will give rise to the same differential equation.

If, on the contrary, the two functions differ in any other way, they cannot give rise to the same differential equation.

Thus the most general function $\Lambda(u)$ gives rise to a differential equation depending on five parameters and only five.

\emph{Thus for the equation}
\[
\tag{13}
\begin{aligned}
\frac1y\frac{d^2y}{dx^2}
&=\frac{\mathrm{A}_2}{(x-\alpha)^2}+\frac{\mathrm{B}_2}{(x-\beta)^2}
+\frac{\mathrm{C}_2}{(x-\gamma)^2}+\frac{\mathrm{D}_2}{(x-\delta)^2}\\
&\qquad+\frac{\mathrm{A}_1}{x-\alpha}+\frac{\mathrm{B}_1}{x-\beta}
+\frac{\mathrm{C}_1}{x-\gamma}+\frac{\mathrm{D}_1}{x-\delta}
\end{aligned}
\]
\emph{to be integrable by means of doubly periodic functions, it is necessary and sufficient that the twelve parameters entering into it satisfy relations} (9), (10), (11) \emph{and} (12).

With one more condition, we could determine the periods of $\Lambda(u)$ in such a way that Mr. Fuchs’s theorem would be true. But this is not so in general.

\begin{headc}\textbf{Third case.}\end{headc}

Suppose that $x$ is a monodromic function of $z$ and is unchanged when we replace $z$ by $z'$, where
\[
\frac{1}{z'-\alpha}=\frac{1}{z-\alpha}+\lambda.
\]

Put
\[
\frac{1}{z-\alpha}=t.
\]
Then $x$ will be a monodromic function of $t$ with period $\lambda$. There will be only one singular point
\[
t=\infty,
\]
for if there were any more, there would be infinitely many.

\Folio{357}%
When $x$ goes around one of the singular points of equation (1), $t$ will change to $t'$, where
\[
\tag{14} \frac{t'-\gamma}{t'-\delta}=e^{\frac{2i\pi}{n}}\frac{t-\gamma}{t-\delta}.
\]
And this substitution (14) must leave fixed the only singular point $t=\infty$, so it must take the form
\[
t'-\gamma=e^{\frac{2i\pi}{n}}(t-\gamma).
\]
Thus $x$ will be a monodromic function of $t$ and will be unchanged when $t$ changes to
\[
t+\lambda,
\]
or to
\[
\gamma_1+e^{\frac{2i\pi}{n_1}}(t-\gamma_1),\quad \gamma_2+e^{\frac{2i\pi}{n_2}}(t-\gamma_2),\quad \ldots,\quad \gamma_p+e^{\frac{2i\pi}{n_p}}(t-\gamma_p).
\]
It is easy to see that by combining these different substitutions in every possible way we can show that $x$ has a number of different periods.

These periods must therefore be compatible, and if they are, $x$ is a doubly periodic function of $t$.

We could now discuss the compatibility of these periods. I will leave that aside, for in the case before us \emph{differential equation (1) always has an algebraic integral and another that we can find by quadrature}, as I am about to show.

Suppose we have
\[
x=\Lambda(t),
\]
with $\Lambda(t)$ a doubly periodic function of $t$. Then we have
\[
\begin{aligned}y_1&=\sqrt{\frac{d\Lambda}{dt}},\\[0.35em]y_2&=t\sqrt{\frac{d\Lambda}{dt}}\end{aligned}
\]
for the two integrals of equation (1). Clearly an algebraic relation connects $y_1$ and $x$, and $t$, and hence $y_2$, can be calculated as a function of $x$ by quadrature.

So, by what we saw above, if the given linear differential equation (1) can be written
\[
\frac{1}{y}\frac{d^2y}{dx^2}=\sum\frac{\mathrm{A}_i}{(x-a_i)^2}+\sum\frac{2\mathrm{B}_{ik}}{(x-a_i)(x-a_k)}
\]

\Folio{358}%
(\emph{see} p.~345), we must have the relations
\[
\tag{15} \mathrm{B}_{ik}=\left[\frac12\pm\sqrt{\frac14+\mathrm{A}_i}\right]\left[\frac12\pm\sqrt{\frac14+\mathrm{A}_k}\right]
\]
[where the radicals are commensurable].

Note that if conditions (15) and Mr. Fuchs’s conditions are both met, Mr. Fuchs’s theorem will always hold.

An example is the equation we studied above, on page 342 and the pages that follow.

\Stmt
\emph{Summary.} --- Let us sum up this long discussion.

For equation (1) to be integrable by means of a doubly periodic function, it is necessary and sufficient that one of the following two conditions hold.

1\textsuperscript{o} Either it satisfies conditions (15) and also Mr. Fuchs’s conditions,

2\textsuperscript{o} Or it is of the form (13) and satisfies conditions (9), (10), (11), (12), in which case it will also satisfy Mr. Fuchs’s conditions.

In the first case there is always an algebraic integral, and Mr. Fuchs’s theorem always holds. In the second case there is no algebraic integral, and Mr. Fuchs’s theorem is sometimes true and sometimes false.

\begin{headc}\textbf{A particular case.}\end{headc}

We will now give special attention to a very important particular case, the one in which there are only two singular points $a_1$ and $a_2$ at a finite distance. Then equation (1) takes the form
\[
\frac{1}{y}\frac{d^2 y}{dx^2}=\frac{\mathrm{A}_1}{(x-a_1)^2}+\frac{2\mathrm{B}}{(x-a_1)(x-a_2)}+\frac{\mathrm{A}_2}{(x-a_2)^2}.
\]

Let $\rho_1$, $\rho_2$ and $r$ be the differences between the roots of the determining equations for
\[
x=a_1,\qquad x=a_2\qquad \text{and}\qquad x=\infty,
\]
respectively. $\mathrm{A}_1$, $\mathrm{B}$ and $\mathrm{A}_2$ are completely determined as functions of $\rho_1$, $\rho_2$ and $r$.

\Folio{359}%
If Mr. Fuchs’s conditions are met, we have
\[
\rho_1=\frac{1}{n_1},\qquad \rho_2=\frac{1}{n_2},\qquad r=\frac{1}{p},
\]
where $n_1$, $n_2$ and $p$ are integers. \emph{Let us make no such assumption for the moment.}

As we have supposed up to now, let $\varphi(x)$ and $f(x)$ be two solutions of equation (1), and let
\[
\frac{f(x)}{\varphi(x)}=z.
\]

We can always choose $f(x)$ and $\varphi(x)$ so that when $x$ goes around $a_1$, $z$ changes to $\lambda z$, where
\[
\lambda=e^{2i\pi\rho_1}.
\]

With this understood, when $x$ goes around $a_2$, $z$ will change to $z'$, where
\[
\tag{16} \frac{z'-\alpha}{z'-\beta}=\mu\frac{z-\alpha}{z-\beta},\qquad \mu=e^{2i\pi\rho_2}.
\]

We can also always choose $f(x)$ and $\varphi(x)$ so that $\alpha=1$, for example (or $\beta=1$ if $\alpha=0$). When $x$ goes around $\infty$, $z$ will change to $z''$, where
\[
\tag{17} \frac{z''-\gamma}{z''-\delta}=\nu\frac{z-\gamma}{z-\delta},\qquad \nu=e^{2i\pi r}.
\]

If $x$ goes around $a_1$ and then around $a_2$, it is as though it had gone around infinity in a certain direction, so $z$ changes to $z''$. Now $z$ changes first to $\lambda z$ when $x$ goes around $a_1$, so when $x$ goes around $a_2$, $\lambda z$ must change to $z''$. That is,
\[
\tag{18} \frac{z''-\alpha}{z''-\beta}=\mu\frac{\lambda z-\alpha}{\lambda z-\beta}.
\]

Let us equate the coefficients in equations (17) and (18). If equation (17), when expanded, reads
\[
azz''+bz+cz''+d=0,
\]
we will have
\[
\nu^2-\nu\frac{b^2+c^2-2ad}{ad-bc}+1=0.
\]

Now equation (18), when expanded, reads
\[
zz''\lambda(1-\mu)+z\lambda(\beta\mu-\alpha)+z''(\alpha\mu-\beta)+\alpha\beta(1-\mu)=0.
\]
We therefore have
\[
\frac{a}{\lambda(1-\mu)}=\frac{b}{\lambda(\beta\mu-\alpha)}=\frac{c}{\alpha\mu-\beta}=\frac{d}{\alpha\beta(1-\mu)}
\]
\Folio{360}%
and consequently
\[
\begin{aligned}(\nu^2+1)\bigl[\alpha\beta\lambda(1-\mu)^2-\lambda(\beta\mu-\alpha)(\alpha\mu-\beta)\bigr]&\\{}-\nu\bigl[\lambda^2(\beta\mu-\alpha)^2+(\alpha\mu-\beta)^2-2\alpha\beta\lambda(1-\mu)^2\bigr]&=0\end{aligned}
\]
or
\[
\resizebox{.96\linewidth}{!}{$\displaystyle \begin{aligned}\alpha^2\bigl[(\nu^2+1)\lambda\mu-\nu(\lambda^2+\mu^2)\bigr]+\beta^2\bigl[(\nu^2+1)\lambda\mu-\nu(\lambda^2\mu^2+1)\bigr]&\\{}-2\alpha\beta\bigl[(\nu^2+1)\lambda\mu-\nu\lambda(1-\mu)^2-\nu\mu(\lambda^2+1)\bigr]&=0\end{aligned}$}.
\]
Thus $\dfrac{\alpha}{\beta}$ is given by a quadratic equation. Let us form its discriminant. We get
\[
\resizebox{.96\linewidth}{!}{$\displaystyle \begin{aligned}\Lambda={}&\bigl[(\nu^2+1)\lambda\mu-\nu\lambda(1-\mu)^2-\nu\mu(\lambda^2+1)\bigr]^2\\&-\bigl[(\nu^2+1)\lambda\mu-\nu(\lambda^2+\mu^2)\bigr]\bigl[(\nu^2+1)\lambda\mu-\nu(\lambda^2\mu^2+1)\bigr]\end{aligned}$},
\]
or
\[
\resizebox{.96\linewidth}{!}{$\displaystyle \begin{aligned}\Lambda={}&\nu(\nu^2+1)\lambda\mu(1+\lambda^2+\mu^2+\lambda^2\mu^2-2\lambda+4\lambda\mu-2\lambda\mu^2-2\mu\lambda^2-2\mu)\\&+2\nu^2\lambda\mu(1+\lambda^2+\mu^2+\lambda^2\mu^2-2\lambda+4\lambda\mu-2\lambda\mu^2-2\mu\lambda^2-2\mu)\end{aligned}$},
\]
or finally
\[
\Lambda=\lambda\mu\nu(\nu+1)^2(\lambda-1)^2(\mu-1)^2,
\]
from which we get
\[
\resizebox{.96\linewidth}{!}{$\displaystyle \frac{\alpha}{\beta}=\frac{(\nu^2+1)\lambda\mu-\nu\lambda(1-\mu)^2-\nu\mu(\lambda^2+1)\pm(\nu+1)(\lambda-1)(\mu-1)\sqrt{\lambda\mu\nu}}{(\nu^2+1)\lambda\mu-\nu(\lambda^2+\mu^2)}$}.
\]

Which of the two roots should we choose? That is easy to decide. Indeed, suppose first that $\lambda=\lambda_0$, $\mu=\mu_0$, $\nu=\nu_0$, with $\lambda_0$, $\mu_0$ and $\nu_0$ chosen so that equation (1) has an algebraic integral. Then we can choose the root without difficulty. Next we let $\lambda$, $\mu$, $\nu$ vary continuously from their initial values $\lambda_0$, $\mu_0$, $\nu_0$ to arbitrary values, letting $\dfrac{\alpha}{\beta}$ vary continuously as well. We will therefore never be at a loss to tell which of the two values of $\dfrac{\alpha}{\beta}$ is the right one.

Take two equations $\mathrm{E}$ and $\mathrm{E}'$ of the form (1). Suppose that for the first, the differences between the roots of the determining equations for $a_1$, $a_2$ and $\infty$ are, respectively,
\[
\rho_1,\quad \rho_2,\quad r,
\]
and that for the second these differences are
\[
\rho'_1,\quad \rho'_2,\quad r'.
\]

Suppose that the quantities $\rho_1-\rho'_1$, $\rho_2-\rho'_2$, $r-r'$ are integers. Then $\lambda$, $\mu$, $\nu$ will have the same values for the two equations $\mathrm{E}$ and $\mathrm{E}'$. The quadratic equation in $\dfrac{\alpha}{\beta}$ will be the same for the two differential equations $\mathrm{E}$ and $\mathrm{E}'$. Must we choose the same root?

\Folio{361}%
Notice that the two roots of the equation in $\dfrac{\alpha}{\beta}$ exchange places when $\lambda$, $\mu$ or $\nu$ traces a simple contour around zero. So we will pass from one root to the other or come back to the same root depending on whether the number of simple contours traced around zero by $\lambda$, $\mu$ or $\nu$ is odd or even.

Now when $\lambda$ traces a simple contour around zero, $\rho_1$ changes to $\rho_1+1$ or $\rho_1-1$. When $\mu$ goes around zero, $\rho_2$ changes to $\rho_2+1$ or $\rho_2-1$. When $\nu$ goes around zero, $r$ changes to $r+1$ or $r-1$.

So we must take the same value of $\dfrac{\alpha}{\beta}$ for the two equations $\mathrm{E}$ and $\mathrm{E}'$, or two different values, depending on whether
\[
\rho_1-\rho'_1+\rho_2-\rho'_2+r-r'\equiv 0\pmod{2}
\]
or
\[
\rho_1-\rho'_1+\rho_2-\rho'_2+r-r'\equiv 1\pmod{2}.
\]
Thus if $\rho_1-\rho'_1$, $\rho_2-\rho'_2$, $r-r'$ are integers and their sum is even, we can choose two integrals of equation $\mathrm{E}$,
\[
\varphi(x)\quad\text{and}\quad f(x),
\]
and two integrals of equation $\mathrm{E}'$,
\[
\varphi'(x)\quad\text{and}\quad f'(x),
\]
so that when $x$ traces any closed contour, the final values of $\varphi'(x)$ and $f'(x)$ are expressed linearly in terms of their initial values \emph{by the same formula} that expresses the final values of $\varphi(x)$ and $f(x)$ as linear functions of their initial values.

\Stmt
\emph{Remark.} --- From what precedes, when equation (1) has only two singular points at a finite distance, we can always express the final values of its integrals as linear functions of their initial values, assuming that $x$ has traced any closed contour, and consequently \emph{tell whether} these integrals are algebraic.

\begin{headc}\textbf{Discussion.}\end{headc}

Suppose that Mr. Fuchs’s conditions are met. We have
\[
\resizebox{.96\linewidth}{!}{$\displaystyle \lambda=\cos 2\pi\rho_1+i\sin 2\pi\rho_1,\qquad \mu=\cos 2\pi\rho_2+i\sin 2\pi\rho_2,\qquad \nu=\cos 2\pi r+i\sin 2\pi r$},
\]
\Folio{362}%
which gives
\[
\resizebox{.96\linewidth}{!}{$\displaystyle \frac{\alpha}{\beta}=\frac{\left(\nu+\frac{1}{\nu}\right)-\left(\mu+\frac{1}{\mu}\right)-\left(\lambda+\frac{1}{\lambda}\right)+2\pm\left(\sqrt{\nu}+\frac{1}{\sqrt{\nu}}\right)\left(\sqrt{\lambda}-\frac{1}{\sqrt{\lambda}}\right)\left(\sqrt{\mu}-\frac{1}{\sqrt{\mu}}\right)}{\left(\nu+\frac{1}{\nu}\right)-\left(\frac{\lambda}{\mu}+\frac{\mu}{\lambda}\right)}$}
\]
or
\[
\resizebox{.96\linewidth}{!}{$\displaystyle \frac{\alpha}{\beta}=\frac{\cos 2\pi r-\cos 2\pi\rho_1-\cos 2\pi\rho_2+1\mp 4\cos\pi r\sin\pi\rho_1\sin\pi\rho_2}{\cos 2\pi r-\cos 2\pi(\rho_1-\rho_2)}$}.
\]

In this formula, $\dfrac{\alpha}{\beta}$ is expressed as a monodromic function of $\rho_1$, $\rho_2$ and $r$.

So by continuity the root we want will either \emph{always} be the one that corresponds to the sign $+$, or \emph{always} the one that corresponds to the sign $-$. By taking an equation with an algebraic integral as an example, we could easily decide which sign to take.

Take, for instance,
\[
y=(x-a_1)^{\frac12-\frac{\rho_1}{2}}(x-a_2)^{\frac12-\frac{\rho_2}{2}}.
\]

This function satisfies the differential equation
\[
\begin{aligned}\frac{1}{y}\frac{d^2y}{dx^2}={}&\frac{\left(\frac12-\frac{\rho_1}{2}\right)\left(-\frac12-\frac{\rho_1}{2}\right)}{(x-a_1)^2}+\frac{2\left(\frac12-\frac{\rho_1}{2}\right)\left(\frac12-\frac{\rho_2}{2}\right)}{(x-a_1)(x-a_2)}\\&+\frac{\left(\frac12-\frac{\rho_2}{2}\right)\left(-\frac12-\frac{\rho_2}{2}\right)}{(x-a_2)^2},\end{aligned}
\]
and clearly the difference between the roots of the determining equation here is
\[
\begin{array}{ll}\text{for}\ a_1,&\rho_1;\\ \text{for}\ a_2,&\rho_2;\\ \text{for}\ \infty,&1-\rho_1-\rho_2.\end{array}
\]

So put $r=1-\rho_1-\rho_2$, and we get
\[
\resizebox{.96\linewidth}{!}{$\displaystyle \frac{\alpha}{\beta}=\frac{\left\{\begin{gathered}(1-\cos 2\pi\rho_1)(1-\cos 2\pi\rho_2)-\sin 2\pi\rho_1\sin 2\pi\rho_2\\\mp[-\sin 2\pi\rho_1\sin 2\pi\rho_2+(1-\cos 2\pi\rho_1)(1-\cos 2\pi\rho_2)]\end{gathered}\right\}}{-2\sin 2\pi\rho_1\sin 2\pi\rho_2}$}.
\]
Now clearly in the particular case before us we must have $\dfrac{\alpha}{\beta}=0$. So whenever
\[
r=1-\rho_1-\rho_2,
\]
we must take the sign $-$. And by continuity we must take the sign $-$ whatever $r$, $\rho_1$ and $\rho_2$ may be.

So whatever $r$, $\rho_1$ and $\rho_2$ may be, we have
\[
\frac{\alpha}{\beta}=\frac{\cos 2\pi r-\cos 2\pi\rho_1-\cos 2\pi\rho_2+1-4\cos\pi r\sin\pi\rho_1\sin\pi\rho_2}{\cos 2\pi r-\cos 2\pi(\rho_1-\rho_2)}.
\]

\Folio{363}%
If Mr. Fuchs’s conditions are met, this value is real.

Suppose in particular that
\[
\rho_2=\frac12.
\]
We get
\[
\frac{\alpha}{\beta}=\frac{\cos 2\pi r-\cos 2\pi\rho_1+2-4\cos\pi r\sin\pi\rho_1}{\cos 2\pi r+\cos 2\pi\rho_1}.
\]

Now drop the assumption
\[
\rho_2=\frac12
\]
and return to the general expression. We will see that it simplifies to
\[
\frac{\alpha}{\beta}=\frac{\cos\frac{\pi}{2}(\rho_1+\rho_2-r)\cos\frac{\pi}{2}(\rho_1+\rho_2+r)}{\cos\frac{\pi}{2}(\rho_1-\rho_2+r)\cos\frac{\pi}{2}(\rho_1-\rho_2-r)}
\]
or, again, to
\[
\frac{\alpha}{\beta}=\frac{\cos\pi r+\cos\pi(\rho_1+\rho_2)}{\cos\pi r+\cos\pi(\rho_1-\rho_2)}.
\]

In general, let $\varphi(x)$ and $f(x)$ be two integrals of a second-order equation. When $x$ traces a certain closed contour, the final values of these integrals are given as linear functions of the initial values by formulas
\[
\begin{aligned}\mathrm{A}\varphi(x)+\mathrm{B}f(x),\\ \mathrm{C}\varphi(x)+\mathrm{D}f(x).\end{aligned}
\]

In general, we do not know how to calculate $\mathrm{A}$, $\mathrm{B}$, $\mathrm{C}$, $\mathrm{D}$. But if the closed contour contains only one singular point, we can always find the roots of the following equation in $\omega$
\[
(\mathrm{A}-\omega)(\mathrm{D}-\omega)-\mathrm{BC}=0.
\]

In general, we can no longer do this when the contour contains more than one singular point.

But as we have just seen, if there are only two singular points at a finite distance, we can always do this calculation, whatever the contour. By taking care in choosing the integrals $\varphi(x)$ and $f(x)$, we can even calculate the coefficients $\mathrm{A}$, $\mathrm{B}$, $\mathrm{C}$, $\mathrm{D}$ themselves.

This will let us discuss Mr. Fuchs’s theorem more fully in this particular case.

\Folio{364}%
To be specific, suppose that
\[
\rho_1=\frac14,\qquad \rho_2=\frac12,\qquad r=\frac16.
\]
Then $x$ will be unchanged when we replace
\[
z\quad\text{by}\quad iz,
\]
or
\[
\frac{z-\alpha}{z-\beta}\quad\text{by}\quad -\frac{z-\alpha}{z-\beta},
\]
or
\[
\frac{z-\gamma}{z-\delta}\quad\text{by}\quad e^{\frac{2i\pi}{6}}\frac{z-\gamma}{z-\delta}.
\]

We will call the first of these changes operation $\mathrm{L}$, the second operation $\mathrm{M}$, and the third operation $\mathrm{N}$. For example, for the composite operation consisting of $l$ applications of $\mathrm{L}$, then $m$ of $\mathrm{M}$, then $n$ of $\mathrm{N}$ and then $l_1$ more of $\mathrm{L}$, we will use the notation
\[
\mathrm{L}^l\mathrm{M}^m\mathrm{N}^n\mathrm{L}^{l_1}.
\]

We will have
\[
\frac{\alpha}{\beta}=\frac{\sqrt{3}-\sqrt{2}}{\sqrt{3}+\sqrt{2}}.
\]
So $\dfrac{\alpha}{\beta}$ is positive, and one could easily see that the argument of $\dfrac{\gamma}{\alpha}$ is $\dfrac{\pi}{4}$.

I now suppose that we make two straight cuts in the plane representing the values of $x$, one from $a_1$ to $a_2$, the other from $a_2$ to infinity. Suppose $a_1$ and $a_2$ are real. Suppose the integrals $\varphi(x)$ and $f(x)$ have been chosen so that if
\[
\frac{\varphi(x)}{f(x)}=z,
\]
then $z=0$ for $x=a_1$ and $z=1$ for $x=a_2$, or $\alpha=1$.

We can always make all these assumptions.

When $x$ follows the cut from $a_1$ to $a_2$ on one side of the cut, the side we will call $\mathrm{A}$, $\varphi(x)$ and $f(x)$ will stay real, so $z$ will be real and will vary along a straight line from $0$ to $\alpha$, that is, from $0$ to $1$. When $x$ follows this same cut on the other side, the argument of
\[
\frac{\varphi(x)}{f(x)}=z,
\]
an expression that contains the factor
\[
(x-a_1)^{\frac14},
\]
\Folio{365}%
will be constant and equal to $\dfrac{\pi}{2}$. So $z$ will vary from $0$ to $\alpha\sqrt{-1}$, or from $0$ to $\sqrt{-1}$.

When $x$ follows the cut from $a_2$ to infinity on side $\alpha$\Slp{h365a}, the argument of
\[
\frac{z-\alpha}{z-\beta},
\]
which was zero when $x$ followed side $\mathrm{A}$ of the cut $a_1a_2$, becomes $\dfrac{\pi}{2}$. For the expression
\[
\frac{z-\alpha}{z-\beta}
\]
contains the factor $(x-a_2)^{\frac12}$, and as we follow the straight line $a_1a_2\infty$ past $a_2$, we see the argument of $(x-a_2)$ increase by $\pi$.

When $x$ traces this cut $a_2\infty$, $z$ will therefore trace in its own plane an arc of the circle with diameter $\alpha\beta$, running from $\alpha$ to $\beta$.

In the same way we could prove that when $x$ traces this same cut on the other side, $z$ follows an arc of the circle with $\alpha\sqrt{-1}$, $\beta\sqrt{-1}$ as the endpoints of a diameter, running from $\alpha\sqrt{-1}$ to $\gamma$.

It follows that if \emph{$x$ traces out its entire plane without crossing any cut, $z$ will stay inside the quadrilateral with straight and curved sides $\alpha\mathrm{o}\alpha'\gamma$.}

\begin{center}
{\small Fig. 2.}\par\nobreak\smallskip
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round,font=\small]
\draw[thin] (-3.38,0)--(3.38,0) (0,-3.38)--(0,3.38)
(-2.28,-2.28)--(2.73,2.73) (-2.28,2.28)--(2.28,-2.28);
\draw[semithick] (0,0) circle[radius=2.55];
\draw[semithick] (4.38,3.606)--(4.417,3.606);
\draw[semithick] (4.417,3.606) arc[start angle=90,end angle=195,radius=3.606];
\foreach \rot in {90,180,270}{
\begin{scope}[rotate=\rot]
\draw[semithick] (4.417,0) ++(165:3.606) arc[start angle=165,end angle=195,radius=3.606];
\end{scope}
}
\fill (0,0) circle[radius=1.05pt];
\node[below right,inner sep=2pt] at (0,0) {$\mathrm{o}$};
\node[below left] at (-2.55,0) {$\mathrm{H}$};
\node[below right] at (2.55,0) {$\mathrm{H}'$};
\node[below right,inner sep=1.2pt] at (.81,0) {$\alpha$};
\node[above right,inner sep=1.8pt] at (0,.81) {$\alpha'$};
\node[below left,inner sep=1.2pt] at (-.81,0) {$\alpha_1$};
\node[below right,inner sep=1.8pt] at (0,-.81) {$\alpha'_1$};
\node[right,inner sep=2pt] at (.934,.934) {$\gamma$};
\node[below right,inner sep=1.5pt] at (.934,-.934) {$\gamma_1$};
\node[below left,inner sep=1.5pt] at (-.934,-.934) {$\gamma_2$};
\node[left,inner sep=1.5pt] at (-.934,.934) {$\gamma_3$};
\node[below,inner sep=2pt] at (3.483,3.483) {$\delta$};
\end{tikzpicture}
\end{center}

In figure 2, $\alpha$ represents the complex quantity $\alpha$. The points $\alpha'$, $\alpha_1$, $\alpha'_1$ represent the quantities $\alpha\sqrt{-1}$, $-\alpha$, $-\alpha\sqrt{-1}$. The points $\gamma$, $\gamma_1$, $\gamma_2$, $\gamma_3$ represent $\gamma$, $-\gamma\sqrt{-1}$, $-\gamma$, $\gamma\sqrt{-1}$.

The circle $\gamma_1\alpha\gamma\delta$ is the circle with diameter $\alpha\beta$. Let us
\Folio{366}%
now allow $x$ to cross the cut $a_1a_2$. Then, to see the region to which $z$ will be confined, let us apply to the polygon $\alpha\mathrm{o}\alpha'\gamma$ the operations
\[
\mathrm{L},\quad \mathrm{L}^2,\quad \mathrm{L}^3
\]
and we will get the curvilinear quadrilateral
\[
\gamma\gamma_1\gamma_2\gamma_3.
\]
Its circles meet at the vertices of the quadrilateral at angles of $60^\circ$.

With $\mathrm{O}$ as center, let us draw a circle $\mathrm{HH}'$ intersecting the circle $\alpha\gamma\delta$ orthogonally.

This circle is unchanged by the operations $\mathrm{L}$, $\mathrm{M}$, $\mathrm{N}$.

Now the quadrilateral $\gamma\gamma_1\gamma_2\gamma_3$ lies entirely inside this circle. If $x$ traces any contour in its plane, $z$ stays in this quadrilateral or in its image under one of the operations formed by combining $\mathrm{L}$, $\mathrm{M}$, $\mathrm{N}$. Now all these images are inside the circle $\mathrm{HH}'$, since the image of a point inside this circle is itself inside the circle. \emph{So whatever contour $x$ traces in its plane, $z$ can never leave the circle $\mathrm{HH}'$.}

Another thing to notice is that all the images of the circles $\gamma\gamma_1$, $\gamma_1\gamma_2$, $\gamma_2$, $\gamma_3$, $\ldots$ under any operation formed by combining $\mathrm{L}$, $\mathrm{M}$, $\mathrm{N}$ cut the circle $\mathrm{HH}'$ orthogonally.

Now I suppose we allow $x$ to cross a greater number of cuts. Then the region traced out by $z$ will spread farther and farther. To see this, we must add to the quadrilateral $\gamma\gamma_1\gamma_2\gamma_3$ a number of these images formed by repeating the operations $\mathrm{L}$, $\mathrm{M}$, $\mathrm{N}$ a number of times.

A few definitions first. By the \emph{conjugate} of a point $a$ I will mean the point $a_1$ at the foot of the perpendicular dropped from $a$ to the polar of $a$ with respect to the circle $\mathrm{HH}'$.

By operation $\mathrm{S}$ with respect to the point $a$, I mean the operation that replaces
\[
\frac{z-a}{z-a_1}\quad\text{by}\quad e^{\frac{2i\pi}{6}}\frac{z-a}{z-a_1}.
\]

If $a$ is the image of $\gamma$ under an operation formed by combining $\mathrm{L}$, $\mathrm{M}$, $\mathrm{N}$, then the operation $\mathrm{S}$ will be one of the operations formed by combining $\mathrm{L}$, $\mathrm{M}$, $\mathrm{N}$.

I will use the name quadrilaterals $\mathrm{Q}$ for the different curvilinear quadrilaterals that are the
\Folio{367}%
images of the quadrilateral $\gamma\gamma_1\gamma_2\gamma_3$ under an operation formed by combining $\mathrm{L}$, $\mathrm{M}$, $\mathrm{N}$.

Consider any curvilinear polygon $\mathrm{P}$ that can be decomposed into a number of quadrilaterals $\mathrm{Q}$. To the different quadrilaterals $\mathrm{Q}$ that make up this polygon, I apply the operations $\mathrm{S}$, $\mathrm{S}^2$, $\mathrm{S}^3$, $\mathrm{S}^4$, $\mathrm{S}^5$ with respect to each of their vertices. Except for quadrilaterals with a vertex on the perimeter of the polygon, these operations will only reproduce quadrilaterals $\mathrm{Q}$ already in the polygon $\mathrm{P}$. But when applied to quadrilaterals with a vertex on the perimeter of the polygon, these operations lead to new quadrilaterals, which \emph{I will annex} to the polygon $\mathrm{P}$ to form a larger polygon $\mathrm{P}'$. \emph{This transformation of $\mathrm{P}$ into $\mathrm{P}'$ will be called operation $\mathrm{T}$.}

Now let us apply operation $\mathrm{T}$ to the quadrilateral $\gamma\gamma_1\gamma_2\gamma_3$, and I will get a first polygon $\mathrm{P}_1$. I apply operation $\mathrm{T}$ again to this polygon and get a second polygon $\mathrm{P}_2$, then a third $\mathrm{P}_3$, and so on. The polygons $\mathrm{P}_m$ are regions that $z$ can traverse without our having to make $x$ cross infinitely many cuts.

I say that the angles of the polygon $\mathrm{P}_1$ are equal to $60^\circ$ or to $120^\circ$. Indeed, consider figure 3, which gives a rough picture of the decomposition of the polygon $\mathrm{P}_1$ into quadrilaterals $\mathrm{Q}$.
\begin{center}
{\small Fig. 3.}\par\nobreak\smallskip
\begin{tikzpicture}[x=1.43cm,y=1.43cm,line cap=round,line join=round,
every node/.style={inner sep=1.7pt,font=\scriptsize}]
\draw (-1,-1) rectangle (1,1);
\draw (1,1)--(1.76,1)--(2.02,.65)--(1.57,.49)--(1,1)--(1.29,1.77)--(1.87,1.69)--(1.76,1);
\draw (1.57,.49)--(1.57,-.49)--(2.02,-.74)--(1.57,-1)--(1,-1)--(1.57,-.49);
\draw (1,-1)--(1,-1.56)--(1.79,-1.86)--(1.57,-1);
\draw (1,-1)--(.43,-1.56)--(.65,-2.03)--(1,-1.56);
\draw (.43,-1.56)--(-.43,-1.56)--(-.68,-2.03)--(-1,-1.56)--(-1,-1)--(-.43,-1.56);
\draw (-1,-1.56)--(-1.9,-1.79)--(-1.63,-1)--(-1,-1);
\draw (-1,-1)--(-1.61,-.43)--(-2.04,-.7)--(-1.63,-1);
\draw (-1.61,-.43)--(-1.61,.47)--(-2.04,.74)--(-1.58,1)--(-1,1)--(-1.61,.47);
\draw (-1.58,1)--(-1.9,1.9)--(-1,1.63)--(-1,1);
\draw (-1,1.63)--(-.70,2.08)--(-.41,1.59)--(-1,1);
\draw (-.41,1.59)--(.43,1.59)--(.99,2.08)--(1.29,1.77)
(1,1)--(.43,1.59);
\node[right] at (1.87,1.69) {$\mathrm{A}_1$};
\node[right] at (2.02,.65) {$\mathrm{A}_2$};
\node[right] at (2.02,-.74) {$\mathrm{A}_3$};
\node[right] at (1.79,-1.86) {$\mathrm{A}_4$};
\node[below] at (.65,-2.03) {$\mathrm{A}_5$};
\node[below] at (-.68,-2.03) {$\mathrm{A}_6$};
\node[below left] at (-1.90,-1.79) {$\mathrm{A}_7$};
\node[left] at (-2.04,-.70) {$\mathrm{A}_8$};
\node[left] at (-2.04,.74) {$\mathrm{A}_9$};
\node[above left] at (-1.90,1.90) {$\mathrm{A}_{10}$};
\node[above] at (-.70,2.08) {$\mathrm{A}_{11}$};
\node[above] at (.99,2.08) {$\mathrm{A}_{12}$};
\node[right] at (1.76,1) {$\mathrm{B}_1$};
\node[right] at (1.57,.49) {$\mathrm{B}_2$};
\node[above right] at (1.57,-.49) {$\mathrm{B}_3$};
\node[below right] at (1.57,-1) {$\mathrm{B}_4$};
\node[below right] at (1,-1.56) {$\mathrm{B}_5$};
\node[below left] at (.43,-1.56) {$\mathrm{B}_6$};
\node[below right] at (-.43,-1.56) {$\mathrm{B}_7$};
\node[below left] at (-1,-1.56) {$\mathrm{B}_8$};
\node[below left] at (-1.63,-1) {$\mathrm{B}_9$};
\node[above left] at (-1.61,-.43) {$\mathrm{B}_{10}$};
\node[below left] at (-1.61,.47) {$\mathrm{B}_{11}$};
\node[above left] at (-1.58,1) {$\mathrm{B}_{12}$};
\node[above left] at (-1,1.63) {$\mathrm{B}_{13}$};
\node[above right] at (-.41,1.59) {$\mathrm{B}_{14}$};
\node[above left] at (.43,1.59) {$\mathrm{B}_{15}$};
\node[above right] at (1.29,1.77) {$\mathrm{B}_{16}$};
\end{tikzpicture}
\end{center}
In this figure, the circular arcs have been replaced by straight lines. Since the angles of the quadrilaterals $\mathrm{Q}$ are all equal to $60^\circ$, we see that the angles of the polygon $\mathrm{P}_1$
\[
\mathrm{A}_1,\quad \mathrm{A}_2,\quad \ldots,\quad \mathrm{A}_{12}\quad\text{are}\quad 60^\circ
\]
and
\[
\mathrm{B}_1,\quad \mathrm{B}_2,\quad \ldots,\quad \mathrm{B}_{16}\quad\text{are}\quad 120^\circ.
\]

\begin{flushright}Q. E. D.\end{flushright}

Moreover, we never have two angles of $60^\circ$ in a row. Let us turn to the polygon $\mathrm{P}_2$.

\Folio{368}%
In figures 4 and 5, the angles marked $\mathrm{A}$ are $60^\circ$ and those marked $\mathrm{B}$ are $120^\circ$.

In general, the quadrilaterals \emph{annexed} to the polygon $\mathrm{P}_1$ fall into two categories. 1\textsuperscript{o} Those with only one vertex in common with $\mathrm{P}_1$ and three with $\mathrm{P}_2$. Of the angles of $\mathrm{P}_2$ at these three vertices, one is $60^\circ$ and two are $120^\circ$. 2\textsuperscript{o} Those with two vertices in common with $\mathrm{P}_1$ and two with $\mathrm{P}_2$. The two corresponding angles of $\mathrm{P}_2$ are $120^\circ$.

In figures 4 and 5, the solid lines represent a portion of the polygon $\mathrm{P}_1$ divided into quadrilaterals $\mathrm{Q}$, and the dotted quadrilaterals are those we must \emph{annex} to the polygon $\mathrm{P}_1$ to form the polygon $\mathrm{P}_2$. In the figure on the left we consider a portion of the perimeter of $\mathrm{P}_1$ where an angle of $120^\circ$ follows one of $60^\circ$. In the figure on the right we consider a portion of that perimeter where two angles of $120^\circ$ follow each other. Just by looking at the figures we see that the angles of the polygon $\mathrm{P}_2$ are again $60^\circ$ and $120^\circ$.
\begin{center}
\begin{minipage}[t]{.46\linewidth}\centering
{\small Fig. 4.}\par\nobreak\smallskip
\begin{tikzpicture}[x=.010cm,y=-.010cm,line cap=round,
every node/.style={inner sep=1pt,font=\scriptsize}]
\draw (182,343)--(184,244)--(338,259)--(286,374) (338,259)--(402,365);
\draw[densely dotted] (184,244)--(60,231)--(60,156)--(187,124)--(184,244)
--(271,156)--(338,259)--(338,190)--(376,157)--(391,210)--(338,259)
--(485,272)--(500,233)--(391,210) (485,272)--(466,326)
(187,124)--(260,101)--(271,156)--(338,190)
(60,231)--(59,328)--(184,244)
(59,328)--(92,374)--(92,433)--(150,433);
\node[above left] at (60,156) {A};
\node[above left] at (187,124) {B};
\node[above] at (260,101) {A};
\node[above right] at (271,156) {B};
\node[above left] at (338,190) {B};
\node[above right] at (376,157) {A};
\node[above right] at (391,210) {B};
\node[above right] at (500,233) {A};
\node[right] at (485,272) {B};
\node[left] at (60,231) {B};
\node[left] at (59,328) {A};
\node[right] at (92,374) {B};
\node[left] at (92,433) {A};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[t]{.53\linewidth}\centering
{\small Fig. 5.}\par\nobreak\smallskip
\begin{tikzpicture}[x=.0084cm,y=-.0084cm,line cap=round,
every node/.style={inner sep=1pt,font=\scriptsize}]
\draw (766,432)--(769,355)--(894,274)--(1104,314)--(1015,443)
(894,274)--(899,403) (1104,314)--(1193,443);
\draw[densely dotted] (769,355)--(723,305)--(772,252)--(894,274)
--(887,118)--(775,139)--(772,252)
(887,118)--(1005,97)--(1034,183)--(894,274)
(1034,183)--(1098,216)--(1104,314)--(1207,225)--(1154,183)--(1098,216)
(1207,225)--(1278,251)--(1278,340)--(1104,314)
(1278,340)--(1337,389)--(1285,440);
\node[above left] at (775,139) {A};
\node[above] at (887,118) {B};
\node[above] at (1005,97) {A};
\node[above right] at (1034,183) {B};
\node[above] at (1098,216) {B};
\node[above] at (1154,183) {A};
\node[above right] at (1207,225) {B};
\node[above right] at (1278,251) {A};
\node[right] at (1278,340) {B};
\node[right] at (1337,389) {A};
\node[above left] at (772,252) {B};
\node[left] at (723,305) {A};
\end{tikzpicture}
\end{minipage}
\end{center}

In the same way we could prove that this also holds for the angles of the polygon $\mathrm{P}_3$, and in general for those of the polygon $\mathrm{P}_m$.

\Stmt
\emph{Consequence.} --- The polygons $\mathrm{P}_m$ are curvilinear polygons whose sides are arcs of certain circles that cut the circle $\mathrm{HH}'$ orthogonally and whose angles are all salient.

Now that we have settled these preliminaries, we can ask the following question.

Does the function
\[
x=\Theta(z),
\]
which, as we have seen, \emph{does not exist} when the modulus of $z$ is greater than $\mathrm{OH}$, remain meromorphic when the modulus of $z$ is less than $\mathrm{OH}$?

To settle this question, let us go back to what was said in
\Folio{369}%
Note VI\footnote{
\textsc{Note VI.} --- Here is how we can see where Mr. Fuchs’s proof falls short. I suppose that on the sphere representing the values of $x$ I join each singular point to the point $\infty$ by a cut. If we make $x$ trace a path subject to the condition that it cross the various cuts at most $m$ times, the point representing $z$ will trace a path that must stay in a certain region $\mathrm{R}_m$ of the sphere. As $m$ increases, the region $\mathrm{R}_m$ will spread farther and farther.
\par
If, as it spreads, the region $\mathrm{R}_m$ comes to overlap itself in part, so that the point representing $z$ can arrive in two different ways at a certain point of the sphere, clearly $x$ will fail to be a monodromic function of $z$. If, on the other hand, this cannot happen, $x$ will be monodromic in $z$.
\par
Now we can imagine the region $\mathrm{R}_m$ partly overlapping itself in two different ways, as the following figures show.
\begin{center}
{\small Fig. 6.}\par\nobreak\smallskip
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
\def\ExtraitLeftBand{(-2,.82) .. controls (-.56,.86) and (.46,.71) .. (.46,.18)
.. controls (.46,-.45) and (-.58,-.91) .. (-2,-1.55)}
\def\ExtraitRightBand{(2,1.03) .. controls (.41,1.09) and (-.49,.62) .. (-.49,-.04)
.. controls (-.49,-.54) and (.80,-1.07) .. (2,-.89)}
\begin{scope}
\clip (0,0) circle[radius=1.62];
\begin{scope}
\clip \ExtraitLeftBand --cycle;
\foreach \u in {-4,-3.85,...,4}{\draw[thin] (\u,-2)--++(3.05,4);}
\end{scope}
\begin{scope}
\clip \ExtraitRightBand --cycle;
\foreach \u in {-4,-3.85,...,4}{\draw[thin] (\u,-2)--++(-3.05,4);}
\end{scope}
\draw \ExtraitLeftBand;
\draw \ExtraitRightBand;
\end{scope}
\draw (0,0) circle[radius=1.62];
\begin{scope}[xshift=4.8cm]
\begin{scope}
\clip (0,0) circle[radius=1.62];
\begin{scope}
\clip (-2,.94)--(2,.88)--(2,-.92)--(-2,-.83)--cycle;
\foreach \u in {-4,-3.85,...,4}{\draw[thin] (\u,-2)--++(3.05,4);}
\end{scope}
\draw (-2,.94)--(2,.88) (2,-.92)--(-2,-.83);
\end{scope}
\draw (0,0) circle[radius=1.62];
\end{scope}
\end{tikzpicture}
\end{center}

\begin{center}
{\small Fig. 7.}\par\nobreak\smallskip
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
\draw (0,0) circle[radius=1.62] (4.8,0) circle[radius=1.62];
\def\ExtraitRing{(.03,.54) .. controls (-.99,1.06) and (-1.30,-.46) .. (-.14,-.77)
.. controls (1.14,-1.11) and (1.70,-.34) .. (1.14,.36)
.. controls (.91,.66) and (.32,.90) .. (.03,.54)
.. controls (-.30,.26) and (-.22,-.28) .. (.23,-.17)
.. controls (.68,-.08) and (.48,.34) .. (.03,.54)}
\begin{scope}
\clip \ExtraitRing;
\foreach \u in {-3,-2.85,...,3}{\draw[thin] (\u,-1.35)--++(1.4,2.7);}
\end{scope}
\begin{scope}
\clip (.03,.54) .. controls (-.30,.26) and (-.22,-.28) .. (.23,-.17)
.. controls (.68,-.08) and (.48,.34) .. (.03,.54);
\foreach \v in {-.3,-.17,...,.65}{\draw[thin] (-.45,\v)--++(1,.17);}
\end{scope}
\draw \ExtraitRing;
\end{tikzpicture}
\end{center}
\par
In these figures the two circles represent the two hemispheres. The parts left blank are the portions of the sphere outside the region $\mathrm{R}_m$. The region $\mathrm{R}$ is hatched, and we see two layers of hatching in the portions of the sphere where the region $\mathrm{R}_m$ overlaps itself.
\par
Mr. Fuchs proved that the region $\mathrm{R}_m$ cannot partly overlap itself \emph{in the first way}, since he showed that when $z$ traces an infinitely small circle \emph{inside the region} $\mathrm{R}_m$, $x$ returns to the same value.
\par
\emph{But he did not prove that the region $\mathrm{R}_m$ cannot partly overlap itself in the second way.}}. Recall that in that Note we considered certain regions $\mathrm{R}_m$, and I showed that the condition for $x$ to remain monodromic in $z$ is that the region $\mathrm{R}_m$ never overlap itself in part.

We also saw that this region $\mathrm{R}_m$ can partly overlap itself in two different ways, either by leaving all the rest of the sphere on the same side of its contour, or by forming a sort of ring, so that the part of the sphere outside $\mathrm{R}_m$ is divided into two separate regions and we cannot go from one to the other without crossing $\mathrm{R}_m$.

\Folio{370}%
Recall that Mr. Fuchs’s proof means that the region $\mathrm{R}_m$ cannot overlap itself in the first way. Let us see, then, whether it can overlap itself in the second way.

Now in this case the regions $\mathrm{R}_m$ are represented by the polygons $\mathrm{P}_m$, or at least the polygons $\mathrm{P}_m$ can play exactly the same role in the proof.

Consider the sphere with the circle $\mathrm{HH}'$ as a great circle, and project the figure in the plane of this great circle \emph{stereographically} onto the sphere. The polygons $\mathrm{P}_m$ will project to curvilinear spherical polygons $\mathrm{H}_m$. Their sides will be small circles cutting $\mathrm{HH}'$ orthogonally and therefore lying in planes perpendicular to the plane of that great circle, and their angles will all be salient.

Now project the figure \emph{orthogonally} onto the plane of the great circle $\mathrm{HH}'$. The polygons $\mathrm{H}_m$ will project to rectilinear polygons $\mathrm{K}_m$ whose angles will all be salient.

Now clearly a rectilinear polygon all of whose angles are salient cannot partly overlap itself in the second way.

So the polygons $\mathrm{K}_m$, and therefore the polygons $\mathrm{P}_m$, cannot partly overlap themselves in the second way.

So $x$ is meromorphic in $z$ inside the polygons $\mathrm{P}_m$.

But as $m$ tends to infinity, the polygons $\mathrm{P}_m$ get closer and closer to the circle $\mathrm{HH}'$. Indeed, if they did not, as $m$ tends to infinity the polygon $\mathrm{P}_m$ would tend to a certain contour $\mathrm{P}$, which would have to be a closed contour without a double point and be reproduced by all the operations formed by combining $\mathrm{L}$, $\mathrm{M}$, $\mathrm{N}$. Only the circle $\mathrm{HH}'$ can do this.

\emph{So $x$ is meromorphic in $z$ inside the circle $\mathrm{HH}'$.}

The function $x$, as we have seen, does not exist throughout the plane, so we cannot say outright that it is an \emph{analytic function} of $z$. But it is a \emph{perfectly determined function} of this variable. This is how we must understand Mr. Fuchs’s theorem \emph{in this case}, and in any event it is enough for the consequences that this mathematician draws from it.

Let us make a few remarks about the function $x$.

First, it can be represented by a convergent series. Indeed, $\dfrac{1}{x-\lambda}$, with $\lambda$ suitably chosen, is a meromorphic function of $z$ that stays finite all along the perimeter of the quadrilateral $\gamma\gamma_1\gamma_2\gamma_3$, and consequently all
\Folio{371}%
along the perimeter of the polygon $\mathrm{P}_m$. Moreover, as $m$ tends to infinity, the perimeter of this polygon stays finite.

So the [Cauchy] integral
\[
\int\frac{d\zeta}{(x-\lambda)(z-\zeta)}
\]
taken along the polygon $\mathrm{P}_m$ stays finite as $m$ tends to infinity.

Now this integral is equal, on the one hand, to a convergent series arranged in powers of $z$, and on the other, to $-f(z)$ plus a series of terms in
\[
\frac{\mathrm{A}}{z-a}
\]
that are easy to form. Indeed, let $a$ be one of the poles of the function $\dfrac{1}{x-\lambda}$. We will have a term in
\[
\frac{1}{z-a}.
\]

Suppose we know that $x$ is unchanged when we replace
\[
z\quad\text{by}\quad\frac{hz+k}{h'z+k'}.
\]
Then we have another pole
\[
z=-\frac{k-ak'}{h-ah'}
\]
with residue
\[
\frac{k'h-h'k}{(h-ah')^2},
\]
which gives us the term
\[
\frac{k'h-h'k}{(h-ah')^2}\frac{1}{z+\dfrac{k-ak'}{h-ah'}}.
\]

The sum of all these terms, after we subtract $f(z)$ and multiply by $2i\pi$, represents the integral in question. Of course, we must take only the terms for poles inside $\mathrm{P}_m$.

We then have
\[
f(z)=\sum\frac{\mathrm{A}}{z-a}+\varphi(z),
\]
where $\varphi(z)$ is holomorphic in $z$. As $m$ tends to infinity, $\varphi(z)$, which equals the integral divided by $2i\pi$, tends to a finite limit, while $\displaystyle\sum\frac{\mathrm{A}}{z-a}$ becomes an infinite series. This infinite series therefore converges.

\Folio{372}%
\emph{So $f(z)$ can be put in the form
\[
\sum\frac{\mathrm{A}}{z-a}+\varphi(z),
\]
where $\varphi(z)$ is holomorphic inside the circle $\mathrm{HH}'$ and $\displaystyle\sum\frac{\mathrm{A}}{z-a}$ is a convergent series whose general term is easy to form.}

One more remark. Take a differential equation
\[
\frac{d^2y}{dx^2}=y\left[\frac{\mathrm{A}_1}{(x-a_1)^2}+\frac{2\mathrm{B}+2}{(x-a_1)(x-a_2)}+\frac{\mathrm{A}_2}{(x-a_2)^2}\right]
\]
such that
\[
\rho_1=1+\frac14,\qquad \rho_2=1+\frac12,\qquad r=2+\frac16,
\]
for example.

To avoid confusing the variable $x$ in this new equation with the one in the old equation, let us call it $x_1$ but keep writing
\[
z=\frac{\varphi_1(x_1)}{f_1(x_1)},
\]
where $\varphi_1(x_1)$ and $f_1(x_1)$ are suitably chosen integrals of the new equation. Then $z$ will be a function of $x_1$ with infinitely many values, but we will get them all by applying to any one of them all the operations formed by combining $\mathrm{L}$, $\mathrm{M}$, $\mathrm{N}$ (\emph{see} p.~364). Now $x$ is a monodromic function of $z$ that is unchanged when we apply any one of these operations to that variable. \emph{So $x$ is monodromic in $x_1$. Here again, however, $x$ does not exist for all values of $x_1$. This function exists only for those values of $x_1$ for which $z$ lies inside the circle $\mathrm{HH}'$.}

\begin{headc}\textbf{Final remarks.}\end{headc}

We can use the method we have just employed whenever there are only two singular points. The difficulty increases with the number of these points. Let us see how we should approach the question if, for example, there were three singular points.

Let $a_1$ and $a_2$ be two of these singular points. Suppose they are real and that the coefficients of the differential equation are also real. Join these two points by a straight cut and join the other singular points by cuts in the same way.

\Folio{373}%
When $x$ traces the cut $a_1a_2$ on one side, $z$ will remain real and vary from $\alpha$ to $\beta$. When we apply to the different points of this line segment the various operations that leave $x$ unchanged when applied to the variable $z$, the successive images of this line segment will form an infinite set of circular arcs.

\emph{For Mr. Fuchs’s theorem to hold, it is necessary and sufficient that none of these circular arcs intersect the line segment.} \ornament

\par\Needspace{13\baselineskip}
\clearpage
\Unit{drach}
\Folio{375}%
\begin{headc}
{\Large\bfseries NOTES AND ERRATA}
\end{headc}

\shortline

Pages 1 to 152 were printed in their final form under G.~Darboux’s direction. That is why they are numbered in Roman numerals.

\textbf{1.} Page \textsc{xliv}, line~19:

Several papers have made it possible to complete the results of Briot and Bouquet and of H.~Poincaré, and to extend them to an equation
\[
\frac{dy}{dx}=\frac{a\,x+b\,y+\ldots}{a'x+b'y+\ldots},\qquad
\text{where}\qquad ab'-ba'\ne 0,
\]
and also to more general cases.

The following deserve special mention:

E.~\textsc{Picard}, \emph{Traité d’Analyse}, vol.~III, 2nd edition, pp.~23--30; \emph{C. R. Acad. Sc.}, Paris, \textbf{87}, 1878, pp.~430, 743; \emph{Bulletin Soc. math. France}, vol.~\textbf{12}, 1883--1884, p.~48.

I.~\textsc{Bendixson}, \emph{Öfversigt Vetensk. Akad. förhandl.} (Stockholm), vol.~\textbf{51}, 1894, pp.~141--151; vol.~\textbf{52}, 1895, p.~81.

J.~\textsc{Horn}, \emph{Zeit. Math. Phys.}, vol.~\textbf{49}, 1903, p.~246; \emph{Arch. Math. Phys.}, 3rd series, vol.~\textbf{8}, 1905, p.~237.

E.~\textsc{Lindelöf}, \emph{Acta Soc. scient. Fennicæ}, vol.~\textbf{22}, 1897, Memoir no.~7, pp.~1--26.

H.~\textsc{Dulac}, \emph{J. Éc. Polyt.}, 2nd series, issue~\textbf{9}, 1904, pp.~1--125; \emph{Ann. Univ. Grenoble}, vol.~\textbf{17}, 1905, p.~1; \emph{Journ. Math. pures et app.}, 6th series, vol.~\textbf{2}, 1906, p.~381; \emph{Bull. Sc. math.}, 2nd series, vol.~\textbf{32}, 1908, pp.~230--252.

When an integral $y(x)$ of a first-order equation is defined by a relation
\[
f(x,y)=\mathrm{C},
\]
where $\mathrm{C}$ is the constant of integration, it may happen that if $x$ tends to $x_0$, that is, if $|x-x_0|$ tends to zero, then without any further condition the corresponding value $y$ of one of the branches $y(x)$ tends to $y_0$. The point $x_0$ is then a point of \emph{determination} for $y(x)$. But there are cases in which the limit of the values that $y$ takes depends on the path that $x$ follows, that is, on the \emph{last elements} of this path. We must regard the branch $y(x)$ as an integral \emph{whose value at $x_0$ is $y_0$} if this value is the limit of $y$ along certain paths $\mathrm{L}$ on which $|x-x_0|$ tends to zero. These paths $\mathrm{L}$ sweep out an area around $x_0$. The only conditions they must satisfy are inequalities. The point $x_0$ is then a point of \emph{indetermination} for the function $y(x)$.

\Folio{376}%
% 376 — NOTES ET ERRATA.
Consider Briot and Bouquet’s equation
\[
x\frac{dy}{dx}=\lambda y+\alpha x+\ldots;
\]
if $\lambda$ is neither \emph{zero} nor a \emph{positive integer} nor a \emph{negative real quantity}, this equation has solutions $y(x)$ that are not holomorphic but can be expanded in a series in powers of $x$ and $x^\lambda$ converging when $|x|$ and $|x^\lambda|$ are sufficiently small. These solutions depend on an arbitrary constant $\mathrm{C}$.

Let $\lambda=a+ib$ with $a$ \emph{negative}. Then $y$ tends to zero with $x$ only if the path $\mathrm{L}$ followed by $x=r\,e^{i\theta}$ eventually stays between two spirals with equation $r=e^{-m\theta}$, with $m>0$, $m>\dfrac{-b}{a}$ and $\theta$ increasing indefinitely through positive values, or else between two similar spirals, $-\theta$ increasing indefinitely through positive values, when
\[
m<0,\qquad m>\frac{-b}{a}.
\]

This last case can occur only when $b$ is negative.

Now let $a$ be \emph{positive}. The modulus of $x^\lambda$, which is $e^{a\log r-b\theta}$, tends to zero along every path $\mathrm{L}$ on which $r$ tends to zero and $\theta$ remains finite. But we can also take as our path $\mathrm{L}$ any path that eventually stays between two spirals $r=e^{-m\theta}$, provided $m$ and $am+b$ are positive, $\theta$ increasing indefinitely through positive values.

If $\lambda$ is not a positive integer, there is a solution $y(x)$ holomorphic in $x$ and vanishing with $x$, and there is only one.

If $\lambda$ is a \emph{positive integer} $m$, in general there is no solution holomorphic in $x$ and vanishing with $x$. Briot and Bouquet’s transformation
\[
y=x\left(z+\frac{\alpha}{1-m}\right)
\]
reduces the given equation to the form
\[
x\frac{dz}{dx}=(m-1)z+\alpha_1x+\ldots,
\]
where $m$ is replaced by $(m-1)$. Applying the transformation repeatedly thus leads to an equation
\[
x\frac{dt}{dx}=t+\alpha_{m-1}x+\ldots
\]
and the necessary and sufficient condition for the existence of a solution $t$ holomorphic in $x$ and zero for $x=0$ [and hence also of a solution $y$] is that $\alpha_{m-1}$ be zero.

Apart from this solution, the equation has, according to H.~Poincaré, infinitely many solutions that can be expanded in powers of $x$ and $x\log x$ when the moduli of these quantities are sufficiently small. The paths $\mathrm{L}$ one must follow for $y$ to tend to zero with $x$ are all those along which $r$ and $r\theta$ both tend to zero.

If $\lambda$ is a \emph{negative real quantity}, apart from the holomorphic solution $y$ there is none that vanishes with $x$ in such a way that $\dfrac{dy}{dx}$ tends to a limit, or that vanishes as $x$ tends to zero along a path $\mathrm{L}$ with a tangent at the origin.

When $\lambda$ is negative and \emph{rational}, H.~Dulac has shown that in general there are infinitely many integrals $y$ that tend to zero with $x$ along suitable paths $\mathrm{L}$. He gives as an
\Folio{377}%
% NOTES ET ERRATA. — 377
example the equation
\[
x\frac{dy}{dx}=y(1+xy)
\]
whose general integral is
\[
1+xy\log x=\mathrm{C}xy.
\]

H.~Poincaré studied the case $\lambda=1$ in detail in the real domain (\emph{Theory of Centers}). \emph{See} this volume, p.~95.

Finally, when $\lambda=0$, E.~\textsc{Picard} (\emph{Traité d’Analyse}, vol.~III, 2nd edition, 1896, p.~36) shows that besides the holomorphic integral there are infinitely many other integrals $y$ that tend to zero with $x$ along suitable paths $\mathrm{L}$.

\textbf{2.} Page \textsc{xlvii}, line~17: \emph{for} “chaquet erme”, \emph{read} “chaque terme”.

\textbf{3.} \Go{e-cr80}{Page~1}, line~4: \emph{for} “24~avril 1881”, \emph{read} “22~mars 1880”.

\textbf{4.} \Go{e-cr80}{Page~1}, line~4 from the bottom: \emph{for} “deux points caractéristiques”, \emph{read} “deux caractéristiques”.

\textbf{5.} Page~2, line~9, \emph{for} “:”, \emph{read} “\hspace*{1.5em}”

\textbf{6.} Page~8, line~9: \emph{for} “la caractéristique”, \emph{read} “si la caractéristique”,

\textbf{7.} Page~8, line~25: \emph{for} “hypothèse”, \emph{read} “l’hypothèse”.

\textbf{8.} Page~8, line~30: \emph{for} “qui”, \emph{read} “(qui”.

\textbf{9.} Page~9, line~1: \emph{for} $\beta$, \emph{read} $\beta_i$.

\textbf{10.} Page~12, line~19: \emph{for} “la même”, \emph{read} “de la même”.

\textbf{11.} Page~13, footnote: \emph{for} “ce Tome”, \emph{read} “ce Tome, p.~\textsc{xlix}”.

\textbf{12.} Page~20, last line: \emph{for} $\dfrac{dz}{z\mathrm{X}_1}$, \emph{read} $\dfrac{-dz}{z\mathrm{X}_1}$.

\textbf{13.} Page~33, last line: \emph{for} “axe”, \emph{read} “angle”.

\textbf{14.} Page~37, line~4 from the bottom: \emph{for} $\mu'$, $\mu$, \emph{read} $\beta'$, $\beta$.

\textbf{15.} Page~51, first line: \emph{for} “valeurs de”, \emph{read} “valeurs”.

\textbf{16.} Page~69, line~6: \emph{for} “trait plein”, \emph{read} “trait pointillé”.

\textbf{17.} Page~75, line~11 and note (\textsuperscript{1}): Add to the left-hand side of the inequality the term
\[
4\left(\frac{\partial\mathrm{X}}{\partial x}\frac{\partial\mathrm{Y}}{\partial y}
-\frac{\partial\mathrm{X}}{\partial y}\frac{\partial\mathrm{Y}}{\partial x}\right)
\left[\left(\frac{\partial^2\mathrm{F}}{\partial x\,\partial y}\right)^2
-\frac{\partial^2\mathrm{F}}{\partial x^2}\frac{\partial^2\mathrm{F}}{\partial y^2}\right].
\]

\textbf{18.} Page~75, line~13: \emph{for} $y\,\dfrac{d\mathrm{F}_1}{dx}$, \emph{read} $y\,\dfrac{d\mathrm{F}_1}{dy}$.

% Gathering mark at the foot of p. 377: H. P. — I.    48
\Folio{378}%
% 378 — NOTES ET ERRATA.
\textbf{19.} Page~87, line~1: The Note in question is reproduced on \Go{e-sing}{page~159} of this volume.

\textbf{20.} Page~92, line~14: \emph{for} “occupé un temps”, \emph{read} “occupé au temps”.

\textbf{21.} Page~98, line~8: \emph{for} $-\dfrac{d\rho}{d\omega}$, \emph{read} $-\dfrac{d\varphi}{d\omega}$.

\textbf{22.} Page~101, line~19 and note (\textsuperscript{1}): The exact value of $\mathrm{F}_6$ is
\[
-\frac{x^6}{4}-\frac{3}{2}x^4y^2+\frac{3}{4}x^2y^4,
\]
which gives
\[
\mathrm{H}_8=\frac{3}{4}x^8-6x^6y^2+\frac{39}{4}x^4y^4-\frac{3}{2}x^2y^6,
\]
from which we find, by the method indicated,
\[
\mathrm{C}_0=\frac{9}{64}\Slp{h378b}.
\]

\textbf{23.} Page~202, line~22: \emph{for} “aux points”, \emph{read} “au point”.

\textbf{24.} \hyperlink{poincare-curves-en-3bis}{Page~203}, line~14: In formulas $(3\,\textit{bis})$ and from there to the bottom of the page, replace $\mathrm{S}_2$ throughout by $\mathrm{S}_1$, which is larger. Like the use of majorant functions for $-\Phi_1$ and $\Phi_2$, this tends to increase the moduli of the coefficients of $\psi(x)$.

We then choose the function $\psi'(x)$ so that the curve
\[
y=\psi'(x)
\]
remains invariant under the transformation
\[
y_1=\mathrm{S}_1y_0-\frac{\mathrm{M}\beta^2(x_0+y_0)^2}{1-\beta(x_0+y_0)};\qquad
x_1+y_1=\mathrm{S}_1(x_0+y_0).
\]

Put
\[
x_0+y_0=z_0,\qquad x_1+y_1=z_1
\]
and let us first look for a curve
\[
x=\Phi(z)=\gamma_1z+\gamma_2z^2+\ldots+\gamma_nz^n+\ldots
\]
invariant under the transformation in $x$ and $z$
\[
z_1=\mathrm{S}_1z_0;\qquad
x_1=\mathrm{S}_1x_0+\frac{\mathrm{M}\beta^2z_0^2}{1-\beta z_0},
\]
which gives the condition
\[
\Phi(\mathrm{S}_1z_0)=\mathrm{S}_1\Phi(z_0)+\frac{\mathrm{M}\beta^2z_0^2}{1-\beta z_0}.
\]

For $|z_0|<\dfrac{1}{\beta}$, equating the coefficients of like powers of $z_0$ on the two sides gives at once
\[
\gamma_1=1\qquad\text{and}\qquad \gamma_n(\mathrm{S}_1-\mathrm{S}_1^n)=-\mathrm{M}\beta^n.
\]

\Folio{379}%
% NOTES ET ERRATA. — 379
The equation $x_0=\Phi(z_0)$ now reads, in terms of $x_0$ and $y_0$,
\[
y_0=\frac{\mathrm{M}\beta^2}{\mathrm{S}_1-\mathrm{S}_1^2}(x_0+y_0)^2+\ldots
+\frac{\mathrm{M}\beta^n}{\mathrm{S}_1-\mathrm{S}_1^n}(x_0+y_0)^n+\ldots,
\]
where the series on the right converges, since $\mathrm{S}_1>1$.

Since $y_0=\psi'(x_0)$, this is indeed the equation in the text. The implicit function $y_0$ can therefore also be expanded in a convergent series in powers of $x_0$.

The following continued the study, in the neighborhood of a double point, of curves invariant under point transformations in two variables:

T.~\textsc{Levi-Civita}, \emph{Sopra alcuni criteri di instabilità} (\emph{Annali di Matematica}, 3rd series, vol.~V, 1901).

J.~\textsc{Hadamard}, \emph{Sur l’itération et les solutions asymptotiques des équations différentielles} (\emph{Bulletin de la Soc. math. de France}, vol.~XXVI, 1901).

S.~\textsc{Lattès}, \emph{Sur les équations fonctionnelles qui définissent une courbe ou une surface invariante par une transformation} (\emph{Annali di Matematica}, 3rd series, vol.~XIII, 1906).

\textbf{25.} \hyperlink{poincare-linear-en-fig-2}{Page~266}, Figure~2: The points $\mathrm{E}$, $\mathrm{C}$ lie on one line parallel to the horizontal axis, and $\mathrm{D}$, $\mathrm{B}$, $\mathrm{A}$ on another.

\textbf{26.} \hyperlink{poincare-linear-en-281}{Page~281}, line~13: \emph{for} $\alpha$, \emph{read} $\alpha'$.

\begin{flushright}
\textsc{Jules} DRACH.
\end{flushright}

\begin{headc}
{\small END OF VOLUME I.}
\end{headc}

\par\Needspace{13\baselineskip}
\clearpage
\Unit{contents}
\Folio{381}%

\begin{headc}\Large CONTENTS OF VOLUME I.\end{headc}

\begingroup\small

\noindent\hfill Pages.\par

\noindent\begin{minipage}{\linewidth}\hangindent=1.2em\hangafter=1\relax\Go{e-pref}{\textsc{Preface}, by Mr. Paul \textsc{Appell}\nobreak\dotfill\mbox{\, \textsc{v}}}\end{minipage}\par

\begin{headc}\Go{e-part}{\textsc{First section}: \emph{Pure analysis}.}\end{headc}

\noindent\begin{minipage}{\linewidth}\hangindent=1.2em\hangafter=1\relax\Go{e-analysis}{Analysis of the scientific work of Henri Poincaré, by Poincaré himself (\emph{Acta mathematica}, vol.~38, 1921, pp.~1--135). First Part: Differential equations, pp.~35--64\nobreak\dotfill\mbox{\, \textsc{i}}}\end{minipage}\par

\noindent\begin{minipage}{\linewidth}\hangindent=1.2em\hangafter=1\relax\Go{e-early}{Note on the properties of functions defined by differential equations (\emph{Journal de l’École Polytechnique}, Cahier 45, 1878, pp.~13--26)\nobreak\dotfill\mbox{\, \textsc{xxxvi}}}\end{minipage}\par

\noindent\begin{minipage}{\linewidth}\hangindent=1.2em\hangafter=1\relax\Go{e-thesis}{On the properties of functions defined by partial differential equations (\emph{Theses} presented to the Faculty of Sciences of Paris, August~1, 1879)\nobreak\dotfill\mbox{\, \textsc{xlix--cxxxii}}}\end{minipage}\par

\noindent\begin{minipage}{\linewidth}\hangindent=1.2em\hangafter=1\relax\Go{e-cr80}{On curves defined by a differential equation (\emph{Comptes rendus de l’Académie des Sciences}, vol.~90, March~22, 1880, pp.~673--675)\nobreak\dotfill\mbox{\, 1}}\end{minipage}\par

\noindent\begin{minipage}{\linewidth}\hangindent=1.2em\hangafter=1\relax\Go{e-memoire}{Memoir on curves defined by a differential equation (\emph{Journal de Mathématiques}, 3rd series, vol.~7, 1881, pp.~375--422, and vol.~8, 1882, pp.~251--296)\nobreak\dotfill\mbox{\, 3}}\end{minipage}\par

\noindent\begin{minipage}{\linewidth}\hangindent=1.2em\hangafter=1\relax\Go{e-cr81}{On curves defined by differential equations (\emph{Comptes rendus de l’Académie des Sciences}, vol.~93, December~5, 1881, pp.~951--952)\nobreak\dotfill\mbox{\, 85}}\end{minipage}\par

\noindent\begin{minipage}{\linewidth}\hangindent=1.2em\hangafter=1\relax\Go{e-cr84}{Id. (\emph{Comptes rendus de l’Académie des Sciences}, vol.~98, February~4, 1884, pp.~287--289).\nobreak\dotfill\mbox{\, 87}}\end{minipage}\par

\noindent\begin{minipage}{\linewidth}\hangindent=1.2em\hangafter=1\relax\Go{e-curves3}{On curves defined by differential equations (\emph{Journal de Mathématiques pures et appliquées}, 4th series, vol.~1, 1885, pp.~167--244)\Slp{h381c}\nobreak\dotfill\mbox{\, 90}}\end{minipage}\par

\noindent\begin{minipage}{\linewidth}\hangindent=1.2em\hangafter=1\relax\Go{e-byseries}{On the integration of differential equations by series (\emph{Comptes rendus de l’Académie des Sciences}, vol.~94, February~27, 1882, pp.~577--578)\nobreak\dotfill\mbox{\, 162}}\end{minipage}\par

\noindent\begin{minipage}{\linewidth}\hangindent=1.2em\hangafter=1\relax\Go{e-trig}{On trigonometric series (\emph{Comptes rendus de l’Académie des Sciences}, vol.~101, December~7, 1885, pp.~1131--1134)\nobreak\dotfill\mbox{\, 164}}\end{minipage}\par

\noindent\begin{minipage}{\linewidth}\hangindent=1.2em\hangafter=1\relax\Go{e-curves4}{On curves defined by differential equations (\emph{Journal de Mathématiques}, 4th series, vol.~2, 1886, pp.~151--217)\nobreak\dotfill\mbox{\, 167}}\end{minipage}\par

\noindent\begin{minipage}{\linewidth}\hangindent=1.2em\hangafter=1\relax\Go{e-poly}{On series of polynomials (\emph{Comptes rendus de l’Académie des Sciences}, vol.~96, March~5, 1883, pp.~637--639)\nobreak\dotfill\mbox{\, 223}}\end{minipage}\par

\noindent\begin{minipage}{\linewidth}\hangindent=1.2em\hangafter=1\relax\Go{e-linear}{On linear ordinary differential and finite difference equations (\emph{American Journal of Mathematics}, vol.~VII, 1885, pp.~203--258)\nobreak\dotfill\mbox{\, 226}}\end{minipage}\par

\noindent\begin{minipage}{\linewidth}\hangindent=1.2em\hangafter=1\relax\Go{e-irreg}{On the irregular integrals of linear equations (\emph{Acta mathematica}, vol.~8, 1886, pp.~295--344)\nobreak\dotfill\mbox{\, 290}}\end{minipage}\par

\Folio{382}%

\noindent\begin{minipage}{\linewidth}\hangindent=1.2em\hangafter=1\relax\Go{e-thome}{Remarks on the irregular integrals of linear equations (Reply to Mr.~Thomé) (\emph{Acta mathematica}, vol.~10, 1887, pp.~310--312)\nobreak\dotfill\mbox{\, 333}}\end{minipage}\par

\noindent\begin{minipage}{\linewidth}\hangindent=1.2em\hangafter=1\relax\Go{e-extract}{Excerpt from an unpublished memoir by Henri Poincaré (\emph{Acta mathematica}, vol.~39, 1923, pp.~58--93)\nobreak\dotfill\mbox{\, 336}}\end{minipage}\par

\noindent\begin{minipage}{\linewidth}\hangindent=1.2em\hangafter=1\relax\Go{e-drach}{\textsc{Notes} and \textsc{Errata}, by Mr.~Jules \textsc{Drach}\nobreak\dotfill\mbox{\, 375}}\end{minipage}\par

\noindent\begin{minipage}{\linewidth}\hangindent=1.2em\hangafter=1\relax\Go{e-contents}{\textsc{Table of Contents}\nobreak\dotfill\mbox{\, 381}}\end{minipage}\par

\begin{headc}\textsc{End of the Contents of Volume I.}\end{headc}

\endgroup

% colophon

\shortline

\begin{headc}\small PARIS. --- PRINTED BY GAUTHIER-VILLARS ET C\textsuperscript{ie}\\56530-27\qquad Quai des Grands-Augustins, 55.\end{headc}

\shortline

\clearpage\endgroup
\pagestyle{guide}
\Drop{glossary}{0}{Glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 1}{Glossary}
\noindent Each entry leads to the page of the print on which the term is explained or first stands, in both texts. The two numbers on the right are pages of this reader. The line below names works in English that use the term; they are listed \Go{sources}{at the end}. Where no work is named, the word is ordinary mathematical English. ``Our own rendering'' means that we found no established English word. The line also says how the matter is called today, where that has changed.\par\smallskip
\noindent Much of the vocabulary of this subject is Poincaré's own: node, focus, saddle and center for the singular points, limit cycle, cycle without contact, consequent. English has taken most of it over. Where he has a word that later authors replaced, the translation keeps his.\par
\par\medskip
\TermHeading
\Subhead{Singular points}\Rule
\TermRow{1}{point singulier}{singular point}{f-III}{\Go{ref-9}{Andronow--Chaikin}, \Go{ref-8}{Ince}, \Go{ref-2}{Goursat II}; where $\mathrm{X}$ and $\mathrm{Y}$ vanish together, or a point of the equator that plays the same part}
\TermRow{2}{col}{saddle}{f-XXIV}{\Go{ref-9}{Andronow--Chaikin}, \Go{ref-10}{Minorsky}, \Go{ref-8}{Ince}; two branches of characteristics cross there}
\TermRow{3}{nœud}{node}{f-XXIV}{\Go{ref-9}{Andronow--Chaikin}, \Go{ref-10}{Minorsky}, \Go{ref-8}{Ince}; infinitely many characteristics run into it}
\TermRow{4}{foyer}{focus}{f-XXIV}{\Go{ref-9}{Andronow--Chaikin}, \Go{ref-10}{Minorsky}, \Go{ref-8}{Ince}; the characteristics wind around it like a logarithmic spiral}
\TermRow{5}{centre}{center}{f-XXIV}{\Go{ref-9}{Andronow--Chaikin}; the characteristics around it are closed curves; the exceptional case}
\TermRow{6}{col-foyer}{saddle-focus}{f-XXVIII}{a singular point in space}
\TermRow{7}{point ordinaire}{ordinary point}{f-III}{}
\TermRow{8}{point d'arrêt}{stopping point}{f-XXIII}{our own rendering; a point at which a characteristic would end}
\TermRow{9}{point anguleux}{corner point}{f-33}{}
\TermRow{10}{point double}{double point}{f-2}{\Go{ref-1}{Goursat I}, \Go{ref-19}{Jessop}}
\Subhead{Curves on the sphere}\Rule
\TermRow{11}{caractéristique}{characteristic}{f-XVI}{a curve that satisfies the differential equation. From chapter XII on he says \emph{trajectoire}; now also \emph{path} or \emph{orbit}}
\TermRow{12}{demi-caractéristique; demi-trajectoire}{half-characteristic; half-trajectory}{f-5}{\Go{ref-10}{Minorsky}; the part of the curve on one side of a point}
\TermRow{13}{trajectoire}{trajectory}{f-XXII}{\Go{ref-10}{Minorsky}, \Go{ref-12}{New Methods III}}
\TermRow{14}{trajectoire fermée}{closed trajectory}{f-114}{\Go{ref-10}{Minorsky}; Andronow and Chaikin have \emph{closed path}}
\TermRow{15}{projection gnomonique}{gnomonic projection}{f-1}{\Go{ref-15}{Ford}; from the center of the sphere. It puts the points at infinity of the plane on the equator}
\TermRow{16}{équateur}{equator}{f-6}{}
\TermRow{17}{cycle; polycycle}{cycle; polycycle}{f-10}{a closed curve on the sphere without double points; one with double points}
\TermRow{18}{spirale}{spiral}{f-7}{\Go{ref-9}{Andronow--Chaikin}; a curve that meets some cycle in one point only}
\TermRow{19}{système topographique}{topographic system}{f-11}{our own rendering; cycles and polycycles that lie like the contour lines of a map}
\TermRow{20}{sommet; fond}{summit; bottom}{f-11}{our own rendering; the points of a topographic system through which no cycle passes}
\TermRow{21}{courbe des contacts}{curve of contacts}{f-12}{\Go{ref-10}{Minorsky}; the locus of the points where the cycles of a topographic system touch characteristics}
\TermRow{22}{coefficient angulaire}{slope}{f-6}{the tangent of the angle of direction}
\Subhead{Contacts and consequents}\Rule
\TermRow{23}{contact}{contact}{f-33}{a point where a curve touches a characteristic}
\TermRow{24}{cycle sans contact}{cycle without contact}{f-XXIV}{\Go{ref-9}{Andronow--Chaikin}; a closed curve that no characteristic touches}
\TermRow{25}{arc sans contact}{arc without contact}{f-38}{\Go{ref-9}{Andronow--Chaikin}}
\TermRow{26}{sous-tendre; sur-tendre}{to subtend; to supertend}{f-7}{our own rendering; said of an arc that joins two points of a characteristic, by the side on which the rest of the characteristic lies}
\TermRow{27}{conséquent; antécédent}{consequent; antecedent}{f-46}{\Go{ref-12}{New Methods III}; the next and the last point in which a characteristic meets the same arc without contact}
\TermRow{28}{loi de conséquence}{law of consequence}{f-46}{our own rendering; the relation between a point and its consequent; now \emph{return map} or \emph{Poincaré map}}
\TermRow{29}{cycle limite}{limit cycle}{f-XXIV}{\Go{ref-9}{Andronow--Chaikin}, \Go{ref-10}{Minorsky}; his own word, now in general use}
\TermRow{30}{cycle frontière}{boundary cycle}{f-63}{our own rendering; one of the two cycles without contact that bound a limit annulus}
\TermRow{31}{anneau limite}{limit annulus}{f-61}{our own rendering; the ring of cycles without contact around a limit cycle}
\TermRow{32}{région interannulaire}{interannular region}{f-63}{our own rendering}
\TermRow{33}{région acyclique, monocyclique, cyclique, douteuse}{acyclic, monocyclic, cyclic, doubtful region}{f-74}{our own rendering; by the number of limit cycles that the region is known to hold}
\TermRow{34}{arc auxiliaire}{auxiliary arc}{f-132}{our own rendering}
\TermRow{35}{indice}{index}{f-25}{\Go{ref-9}{Andronow--Chaikin}, \Go{ref-10}{Minorsky}; of a cycle, of a singular point, of a closed surface; with the opposite of today's sign}
\TermRow{36}{stabilité}{stability}{f-XXVII}{\Go{ref-9}{Andronow--Chaikin}, \Go{ref-11}{Birkhoff}, \Go{ref-12}{New Methods III}; the moving point always comes back as near as we like to where it was}
\TermRow{37}{petits diviseurs}{small divisors}{f-222}{\Go{ref-12}{New Methods III}, \Go{ref-13}{Moulton}}
\TermRow{38}{terme séculaire}{secular term}{f-89}{\Go{ref-13}{Moulton}, \Go{ref-12}{New Methods III}; a term that grows with the time}
\Subhead{Surfaces}\Rule
\TermRow{39}{surface sans contact}{surface without contact}{f-XXIX}{our own rendering}
\TermRow{40}{espèce positive, négative}{positive, negative species}{f-191}{our own rendering; of a surface without contact, by the direction in which the trajectories cross it}
\TermRow{41}{nappe}{sheet}{f-XXVII}{\Go{ref-4}{Forsyth 1893}, \Go{ref-16}{Harkness--Morley 1893}}
\TermRow{42}{genre}{genus}{f-XXVII}{\Go{ref-15}{Ford}; of a surface: the number of its holes. Forsyth says \emph{class}}
\TermRow{43}{tore}{torus}{f-XXVII}{\Go{ref-11}{Birkhoff}, \Go{ref-20}{Kellogg}}
\TermRow{44}{simplement connexe}{simply connected}{f-X}{\Go{ref-4}{Forsyth 1893}, \Go{ref-16}{Harkness--Morley 1893}}
\TermRow{45}{multiplicité}{manifold}{f-194}{\Go{ref-11}{Birkhoff}, \Go{ref-18}{Klein}}
\TermRow{46}{Analysis situs; géométrie de situation}{Analysis situs; geometry of position}{f-I}{\Go{ref-14}{Halsted}, \Go{ref-11}{Birkhoff}; now topology}
\Subhead{Differential equations and series}\Rule
\TermRow{47}{intégrale}{integral}{f-II}{\Go{ref-1}{Goursat I}, \Go{ref-5}{Forsyth II}, \Go{ref-8}{Ince}; also a solution of a differential equation}
\TermRow{48}{intégrale générale; intégrale particulière}{general integral; particular integral}{f-XX}{\Go{ref-6}{Forsyth III}, \Go{ref-8}{Ince}}
\TermRow{49}{équation aux différences partielles}{partial differential equation}{f-XLIX}{\Go{ref-1}{Goursat I}, \Go{ref-5}{Forsyth II}, \Go{ref-8}{Ince}; he also writes \emph{aux dérivées partielles}}
\TermRow{50}{équation aux différences finies}{finite difference equation}{f-236}{\Go{ref-3}{Whittaker--Watson}, \Go{ref-7}{Forsyth IV}, \Go{ref-8}{Ince}; these books: \emph{difference equation}}
\TermRow{51}{calcul des limites}{calculus of limits}{f-III}{\Go{ref-5}{Forsyth II}; Cauchy's method of comparison with a series with larger positive coefficients; Goursat's \emph{dominant functions}, now \emph{majorants}}
\TermRow{52}{fonction holomorphe}{holomorphic function}{f-III}{\Go{ref-16}{Harkness--Morley 1893}, \Go{ref-4}{Forsyth 1893}, \Go{ref-7}{Forsyth IV}}
\TermRow{53}{fonction algébroïde}{algebroid function}{f-LII}{a root of an algebraic equation whose coefficients are holomorphic}
\TermRow{54}{fonction uniforme; fonction monodrome}{single-valued function}{f-VIII}{\Go{ref-2}{Goursat II}, \Go{ref-16}{Harkness--Morley 1893}, \Go{ref-17}{Hancock 1910}; never \emph{uniform function} in this translation}
\TermRow{55}{déterminant fonctionnel}{functional determinant}{f-LII}{\Go{ref-1}{Goursat I}; the Jacobian}
\TermRow{56}{équation déterminante}{determining equation}{f-243}{\Go{ref-7}{Forsyth IV}, \Go{ref-8}{Ince}, \Go{ref-3}{Whittaker--Watson}; these books: \emph{indicial equation}}
\TermRow{57}{intégrale irrégulière}{irregular integral}{f-V}{\Go{ref-7}{Forsyth IV}}
\TermRow{58}{série normale; intégrale normale}{normal series; normal integral}{f-297}{\Go{ref-7}{Forsyth IV}, \Go{ref-8}{Ince}; an exponential of a polynomial times a power of $x$ and a series; an integral if the series converges}
\TermRow{59}{représenter asymptotiquement}{to represent asymptotically}{f-290}{\Go{ref-8}{Ince}, \Go{ref-7}{Forsyth IV}; the notion comes from the memoir of 1886}
\TermRow{60}{transformée, transformation de Laplace}{Laplace transform, Laplace transformation}{f-241}{\Go{ref-8}{Ince}}
\TermRow{61}{relation de récurrence}{recurrence relation}{f-223}{\Go{ref-3}{Whittaker--Watson}, \Go{ref-8}{Ince}}
\TermRow{62}{courbe de convergence}{curve of convergence}{f-274}{our own rendering; the boundary of the region in which a series of polynomials converges}
\TermRow{63}{courbe limite}{limiting curve}{f-223}{}
\TermRow{64}{groupe d'une équation linéaire}{group of a linear equation}{f-259}{the substitutions of its integrals when $x$ goes around the singular points; now the monodromy group}
\TermRow{65}{terme tout connu}{constant term}{f-98}{the term without the variable}
\TermRow{66}{dérivée logarithmique}{logarithmic derivative}{f-XX}{\Go{ref-1}{Goursat I}, \Go{ref-17}{Hancock 1910}}
\Subhead{Functions and groups}\Rule
\TermRow{67}{fonction fuchsienne; groupe fuchsien}{Fuchsian function; Fuchsian group}{f-XI}{\Go{ref-4}{Forsyth 1893}, \Go{ref-7}{Forsyth IV}, \Go{ref-15}{Ford}}
\TermRow{68}{fonction thêtafuchsienne; fonction zêtafuchsienne}{thetafuchsian function; zetafuchsian function}{f-XVI}{\Go{ref-4}{Forsyth 1893}, \Go{ref-7}{Forsyth IV}}
\TermRow{69}{groupe discontinu}{discontinuous group}{f-IX}{\Go{ref-4}{Forsyth 1893}, \Go{ref-15}{Ford}}
\TermRow{70}{cercle fondamental}{fundamental circle}{f-X}{\Go{ref-4}{Forsyth 1893}, \Go{ref-7}{Forsyth IV}; Ford: \emph{principal circle}}
\TermRow{71}{polygone générateur}{generating polygon}{f-XV}{\Go{ref-15}{Ford}; Ford: \emph{fundamental region}; now \emph{fundamental polygon}}
\TermRow{72}{groupe kleinéen}{Kleinian group}{f-XIII}{\Go{ref-4}{Forsyth 1893}, \Go{ref-15}{Ford}}
\TermRow{73}{fonction hyperfuchsienne}{hyperfuchsian function}{f-XIII}{\Go{ref-15}{Ford}; Picard's functions of two variables}
\TermRow{74}{fonction doublement périodique}{doubly periodic function}{f-337}{\Go{ref-2}{Goursat II}, \Go{ref-16}{Harkness--Morley 1893}, \Go{ref-17}{Hancock 1910}}
\TermRow{75}{fonction abélienne}{Abelian function}{f-XII}{\Go{ref-16}{Harkness--Morley 1893}, \Go{ref-18}{Klein}, \Go{ref-4}{Forsyth 1893}}
\Subhead{Ways of speaking}\Rule
\TermRow{76}{géomètre}{mathematician}{f-U903}{}
\TermRow{77}{point mobile}{moving point}{f-XXIV}{}
\TermRow{78}{imaginaire}{complex, nonreal}{f-13}{\emph{complex} where a real value is allowed, \emph{nonreal} where it is not}
\TermRow{79}{incommensurable}{irrational}{f-XXVII}{of a number; in celestial mechanics, of a ratio of mean motions}
\TermRow{80}{polynome entier}{polynomial}{f-V}{\Go{ref-2}{Goursat II}, \Go{ref-1}{Goursat I}}
\TermRow{81}{premier membre}{left-hand side}{f-XXXVIII}{\Go{ref-1}{Goursat I}, \Go{ref-3}{Whittaker--Watson}}
\clearpage\Drop{symbols}{0}{Notation}
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Notation}
\noindent Both languages have the signs of the print. This page explains those that are no longer used, or that have a meaning of their own in this volume. The links on the right open the page on which a sign is introduced or first stands.\par
\Subhead{Conventions of this edition}
\noindent The notes at the foot of the page are numbered through the volume; the print numbers them on every page. The title pages keep the wording of the print. Titles of works stay in their own language in the translation. Figures 1 to 32 of the memoir on curves are pictures of the drawings in the print; the figures of the later papers are drawn anew. A small circle in the French text marks a \Go{misprints}{misprint of the print}. A small dot, in both texts, marks a place on which there is a remark.\par
\Subhead{How the volume refers to itself}
\KSym{II}{\textbf{(64, 78, 83)}}{In Poincaré's account of his work, the numbers of his papers in the \Go{e-anb}{bibliography} at its end.}
\KSym{85}{Chapter XI}{The chapters of the memoir on curves are counted through its four parts, from I to XIX. The formulas are counted anew in every chapter or paper.}
\KSym{XLIV}{(J.~D.)}{A note by Jules Drach, who prepared the volume. His longer notes stand at the \Go{e-drach}{end}.}
\KSym{336}{$[\,\ldots\,]$}{Here lines of the print are \Go{leftout}{left out} in this edition.}
\Subhead{Quantities and series}
\KSym{XXXVI}{$\gtrless 0, \quad \lessgtr 0$}{Different from zero, now $\neq 0$.}
\KSym{XLI}{$\mathrm{mod}.\,\alpha$}{The absolute value of a real or complex quantity, now $\lvert\alpha\rvert$. In a congruence \emph{mod} has the usual meaning.}
\KSym{XLII}{$\mathrm{L}\,x$}{The natural logarithm.}
\KSym{XXXIX}{$1.2\ldots n$}{The product of the numbers from $1$ to $n$. The volume also has $\underline{\vert n}$ for it (\Go{e-f-310}{p.~310}), and $n!$, as today (\Go{e-f-105}{p.~105}).}
\KSym{XXXVIII}{$\dfrac{d^{m+n}y}{d^mx\,d^nz}$}{A mixed partial derivative, now $\frac{\partial^{m+n}y}{\partial x^m\,\partial z^n}$. The straight $d$ also stands for partial derivatives.}
\KSym{XXVIII}{$\mathrm{E}(\mu i)$}{The integral part of $\mu i$.}
\KSym{108}{$f(\rho)\ll\varphi(\rho)$}{Every coefficient of the series $f$ is smaller than the coefficient of $\varphi$ with the same power of $\rho$. Now $\varphi$ is called a majorant of $f$.}
\Subhead{Curves}
\KSym{6}{$(x,y,1), \quad (x,y,2)$}{The two points of the sphere that belong to the point $(x,y)$ of the plane: the one in the first hemisphere and the one in the second.}
\KSym{25}{ind.~ABCDA}{The index of a cycle. Poincaré counts it with the opposite of today's sign: around a node or a focus it is $-1$, around a saddle $+1$ (\Go{e-f-26}{p.~26}). On \Go{e-f-121}{p.~121} the letter $\mathrm{J}$ stands for it.}
\KSym{28}{$\mathrm{N}, \quad \mathrm{F}, \quad \mathrm{C}$}{The numbers of nodes, foci and saddles, after the French \emph{nœud}, \emph{foyer}, \emph{col}.}
\KSym{46}{$\mathrm{M}_0, \quad \mathrm{M}_1$}{A point of an arc without contact and its consequent, the next point in which the same characteristic meets the arc.}
\KSym{142}{$\mathrm{M}(0),\ \mathrm{M}(1),\ \ldots\ \mathrm{M}(i)$}{In the chapter on the torus, the points in which a trajectory meets the meridian $\varphi=0$ one after another. The points $\mathrm{M}(-1),\mathrm{M}(-2),\ldots$ come before $\mathrm{M}(0)$.}

\clearpage\Drop{misprints}{0}{Misprints of the print}
\Banner{EDITORIAL APPENDIX \quad / \quad 3}{Misprints of the print}
\noindent The French text follows the print, misprints included; it was compared with photographs of the print twice. A small circle in the text marks a misprint and leads to this list. The translation gives the corrected reading. The right reading comes from a calculation, from the same formula elsewhere in the book or from the sentence itself; the last column says which, where it is not obvious. The spelling of the time is no misprint. Places that Drach corrects in his notes at the end of the volume bear his name.\par\medskip
\MisHeading
\Mis{h1005a}{f-V}{p.~\textsc{v}}{$\mathrm{T}_1^{\lambda_1},\ \ldots,\ \mathrm{T}_n^{\lambda_n}$}{$\mathrm{T}_1^{\frac1{\lambda_1}},\ \ldots,\ \mathrm{T}_n^{\frac1{\lambda_n}}$}{as on p.~\textsc{cx}}
\Mis{h1016a}{f-XVI}{p.~\textsc{xvi}}{li}{il}{letters exchanged}
\Mis{h1024a}{f-XXIV}{p.~\textsc{xxiv}}{centres}{nœuds}{so on p.~\textsc{xxvii} and p.~29, Corollary~I}
\Mis{h1032a}{f-XXXII}{p.~\textsc{xxxii}}{par des équations}{par les équations}{title of the thesis, p.~\textsc{xlix}}
\Mis{h1032b}{f-XXXII}{p.~\textsc{xxxii}}{1786}{1886}{year of the volume}
\Mis{h1033a}{f-XXXIII}{p.~\textsc{xxxiii}}{Bd XXX}{Bd XIX}{the volume of 1882}
\Mis{h1033b}{f-XXXIII}{p.~\textsc{xxxiii}}{t. 76}{t. 126}{the volume of 1898}
\Mis{h1039a}{f-XXXIX}{p.~\textsc{xxxix}}{à $x$}{à $x$ ou à $z$}{the step from $n$ to $n+1$ needs $z$}
\Mis{h1039b}{f-XXXIX}{p.~\textsc{xxxix}}{$d^\alpha x\,d^\beta y$}{$d^\alpha x\,d^\beta z$}{the derivative as it stands three times before}
\Mis{h1039c}{f-XXXIX}{p.~\textsc{xxxix}}{$\alpha<m$, $\beta<n$}{$\alpha\le m$, $\beta\le n$, $\alpha+\beta<m+n$}{so a little below, where only the derivative with $\alpha=m$, $\beta=n$ is left out}
\Mis{h1042a}{f-XLII}{p.~\textsc{xlii}}{$\mathrm{L}e^{\lambda'}-\mathrm{L}e^{\lambda}$, $\lambda'-\lambda$}{$\mathrm{L}e^{-\lambda'}-\mathrm{L}e^{-\lambda}$, $\lambda-\lambda'$}{the limits of the powers just above}
\Mis{h1043a}{f-XLIII}{p.~\textsc{xliii}}{$z\beta$}{$r\beta$}{$\rho=e^r$; there is no $z$ here}
\Mis{h1044a}{f-XLIV}{p.~\textsc{xliv}}{$f(x,y)$, $f_1(x,y)$}{$f(x,y,z)$, $f_1(x,y,z)$}{two unknown functions $y$ and $z$, as in the first form}
\Mis{h1047a}{f-XLVII}{p.~\textsc{xlvii}}{chaquet erme}{chaque terme}{Drach's no.~2}
\Mis{h1047c}{f-XLVII}{p.~\textsc{xlvii}}{$q<r$}{$q\le r$}{the power of $\frac1{1-\lambda}$ is at most $m+p=r$, p.~\textsc{xlvi}}
\Mis{h1050a}{f-L}{p.~\textsc{l}}{Tome XXXVI}{Cahier XXXVI}{so on p.~13; the volume is XXI (1856)}
\Mis{h1056a}{f-LVI}{p.~\textsc{lvi}}{$\cdots \mathrm{S}_m$}{$\cdots=\mathrm{S}_m$}{a sign is missing}
\Mis{h1062a}{f-LXII}{p.~\textsc{lxii}}{$\varphi_n$}{$\varphi_p$}{there are $p$ equations in Lemma IV}
\Mis{h1063a}{f-LXIII}{p.~\textsc{lxiii}}{$\lambda_{n+1}f$ in $x_1$ and $x_n$}{$\alpha_{1,n+1}f$, $\alpha_{n,n+1}f$}{put $y_{n+1}=f$ in the formulas for $x_1$ and $x_n$}
\Mis{h1071a}{f-LXXI}{p.~\textsc{lxxi}}{fonctions de $\mathrm{J}$}{fonctions $\mathrm{J}$}{the $\mathrm{J}$ are the functions}
\Mis{h1078a}{f-LXXVIII}{p.~\textsc{lxxviii}}{$y_1-\omega_1$}{$p_1-\omega_1$}{as in Theorem III on this page}
\Mis{h1080a}{f-LXXX}{p.~\textsc{lxxx}}{homolorphe}{holomorphe}{spelling}
\Mis{h1081a}{f-LXXXI}{p.~\textsc{lxxxi}}{p.~\textsc{lxiii}}{p.~\textsc{lxix}}{Remark~I stands there}
\Mis{h1083a}{f-LXXXIII}{p.~\textsc{lxxxiii}}{$\mathrm{K}_1-\mathrm{K}_2-\mathrm{K}_3$}{$\mathrm{K}_2-\mathrm{K}_1-\mathrm{K}_3$}{$\alpha$ is so defined on p.~\textsc{lxxxii}}
\Mis{h1083b}{f-LXXXIII}{p.~\textsc{lxxxiii}}{$\frac{d\varphi}{dx_3}$}{$\frac{d\varphi}{dx_2}$}{second term of the sum}
\Mis{h1090a}{f-XC}{p.~\textsc{xc}}{$\mathrm{D}_1\Delta\lambda$}{$\mathrm{D}_2\Delta\lambda$}{the pattern of the table: the group of $\mathrm{D}_2$}
\Mis{h1091a}{f-XCI}{p.~\textsc{xci}}{$\frac{d^2\Delta \mathrm{U}}{d\alpha^2}$}{$\frac{d\Delta \mathrm{U}}{d\alpha}$}{the equation for $\frac{d\lambda}{d\alpha}$; so in the lines around it}
\Mis{h1092a}{f-XCII}{p.~\textsc{xcii}}{$\frac{d}{d\alpha}\mathrm{D}\Delta \mathrm{U}$}{$\frac{d^2}{d\alpha^2}\mathrm{D}\Delta \mathrm{U}$}{$\mathrm{A}_2$ has the factor $\alpha^2$ in $\Delta \mathrm{U}$}
\Mis{h1092b}{f-XCII}{p.~\textsc{xcii}}{$\mathrm{D}\Delta^2$}{$\mathrm{D}\Delta^3\mathrm{U}$}{so on p.~\textsc{lxxxix}}
\Mis{h1094a}{f-XCIV}{p.~\textsc{xciv}}{$\ldots+\lambda\frac{d\theta}{dx_1}\omega'_i=0$}{$\ldots+\lambda\frac{d\theta}{dx_1}\omega'_i+\lambda\frac{d\theta}{dx_i}=0$}{the last term is missing for $i=2,3,\ldots,n$; the same system in the other form, on the next page, has it}
\Mis{h1096a}{f-XCVI}{p.~\textsc{xcvi}}{$1_1$}{$1$}{a stray index}
\Mis{h1096b}{f-XCVI}{p.~\textsc{xcvi}}{$-\cdots$}{$+\cdots$}{sign}
\Mis{h1096c}{f-XCVI}{p.~\textsc{xcvi}}{$x$, $x=z=0$}{$x_1$, $x_1=z=0$}{the variables are $x_1$ and $z$}
\Mis{h1098a}{f-XCVIII}{p.~\textsc{xcviii}}{$\mathrm{F}$}{$\mathrm{F}_1$}{the system (20)}
\Mis{h1103a}{f-CIII}{p.~\textsc{ciii}}{$\frac{d\mathrm{X}_r}{dx_2}\mathrm{D}_1z$}{$\frac{d\mathrm{X}_r}{dx_1}\mathrm{D}_1z$}{by the definition of $\mathrm{D}_1$ on this page}
\Mis{h1104a}{f-CIV}{p.~\textsc{civ}}{$\frac{\mathrm{M}}{\alpha^2\mathrm{K}}$}{$\frac{\mathrm{KM}}{\alpha^2}$}{only so are the derivatives of $\mathrm{K}\mathrm{X}'_r$ the larger ones, as 4\textsuperscript{o} says}
\Mis{h1107a}{f-CVII}{p.~\textsc{cvii}}{$\gamma_{11}\alpha_{11}+\gamma_{12}\alpha_{12}+\cdots$, $\gamma_{11}\alpha_{21}+\gamma_{12}\alpha_{22}+\cdots+\gamma_{1n}\alpha_{nn}$, \ldots}{$\gamma_{11}\alpha_{11}+\gamma_{12}\alpha_{21}+\cdots$, $\gamma_{11}\alpha_{12}+\gamma_{12}\alpha_{22}+\cdots+\gamma_{1n}\alpha_{n2}$, \ldots}{the terms of the first degree of $\mathrm{X}_i$ are $\sum\alpha_{ik}x_k$; the indices of every $\alpha$ change places}
\Mis{h1108a}{f-CVIII}{p.~\textsc{cviii}}{dégré}{degré}{accent}
\Mis{h1110a}{f-CX}{p.~\textsc{cx}}{$\ldots=\frac{dx_n}{\mathrm{X}_n}=0$}{$\ldots=\frac{dx_n}{\mathrm{X}_n}$}{the quotients are equal to one another, not to zero}
\Mis{h1110b}{f-CX}{p.~\textsc{cx}}{$\mathrm{T}_0$}{$\mathrm{T}_1$}{first of the $n$ equations}
\Mis{h1111a}{f-CXI}{p.~\textsc{cxi}}{$t^{n+1}$}{$t^{\lambda_{n+1}}$}{as in the other equations (31)}
\Mis{h1114a}{f-CXIV}{p.~\textsc{cxiv}}{$\mu_0$}{$\mu_1$}{so in the next lines}
\Mis{h1116a}{f-CXVI}{p.~\textsc{cxvi}}{$p$}{$\beta$}{as in (37 \emph{bis}) and on the next page}
\Mis{h1117a}{f-CXVII}{p.~\textsc{cxvii}}{les $\mathrm{T}$}{les $\mathrm{K}$}{so on p.~\textsc{cxxi}}
\Mis{h1120a}{f-CXX}{p.~\textsc{cxx}}{$\gtrless=0$}{$\gtrless0$}{one sign too many}
\Mis{h1120b}{f-CXX}{p.~\textsc{cxx}}{$\mathrm{B}\beta_1$}{$\mathrm{B}\beta_2$}{real part of $(\mathrm{A}-i\mathrm{B})\lambda_2$}
\Mis{h1123a}{f-CXXIII}{p.~\textsc{cxxiii}}{$\beta_n$}{$\beta_{n-1}$}{so in the line above}
\Mis{h1123b}{f-CXXIII}{p.~\textsc{cxxiii}}{$\frac1{\mathrm{K}}$}{$\frac1{\mathrm{K}_0}$}{$\mathrm{K}_0$ goes with $\beta_{1,0},\ldots,\eta_0$}
\Mis{h1123c}{f-CXXIII}{p.~\textsc{cxxiii}}{$\mathrm{A}^{\prime(i)}$}{$\mathrm{A}_1^{\prime(i)}$}{index, as on p.~\textsc{cxxi}}
\Mis{h1125a}{f-CXXV}{p.~\textsc{cxxv}}{$\varepsilon_1=0$}{$\varepsilon=0$}{real part zero, imaginary part positive}
\Mis{h1127a}{f-CXXVII}{p.~\textsc{cxxvii}}{$\frac{dz}{dx_2}=p_1$}{$\frac{dz}{dx_2}=p_2$}{so four lines below}
\Mis{h1128a}{f-CXXVIII}{p.~\textsc{cxxviii}}{$\frac1{\alpha^{\mathrm{K}}}$}{$\frac1{\alpha_{\mathrm{K}}}$}{index printed as an exponent}
\Mis{h1128b}{f-CXXVIII}{p.~\textsc{cxxviii}}{pour tout $t=0$}{pour $t=0$}{a single value}
\Mis{h1128c}{f-CXXVIII}{p.~\textsc{cxxviii}}{$z_0\int$}{$z_0+\int$}{the plus sign is missing}
\Mis{h1a}{f-1}{p.~1}{24 avril 1880}{22 mars 1880}{Drach's no.~3, which quotes the year as 1881}
\Mis{h1b}{f-1}{p.~1}{deux points caractéristiques}{deux caractéristiques}{Drach's no.~4}
\Mis{h2a}{f-2}{p.~2}{courbes : fermées}{courbes fermées}{Drach's no.~5}
\Mis{h8a}{f-8}{p.~8}{la caractéristique n’est pas}{si la caractéristique n’est pas}{Drach's no.~6}
\Mis{h8b}{f-8}{p.~8}{d’après hypothèse}{d’après l’hypothèse}{Drach's no.~7}
\Mis{h8c}{f-8}{p.~8}{qui}{(qui}{Drach's no.~8}
\Mis{h9a}{f-9}{p.~9}{$\beta$}{$\beta_i$}{Drach's no.~9}
\Mis{h12a}{f-12}{p.~12}{tome XXXVI}{Cahier XXXVI}{so on the next page}
\Mis{h13a}{f-13}{p.~13}{ce Tome}{ce Tome, p.~\textsc{xlix}}{Drach's no.~11}
\Mis{h18a}{f-18}{p.~18}{$(a_1+b_2)^2-b_1a_2+a_1b_2$}{$(a_1+b_2)^2+4(b_1a_2-a_1b_2)$}{the discriminant of equation (5)}
\Mis{h20a}{f-20}{p.~20}{$\frac{dz}{z\mathrm{X}_1}$}{$\frac{-dz}{z\mathrm{X}_1}$}{Drach's no.~12}
\Mis{h29a}{f-29}{p.~29}{l’une des valeurs des $\frac h2$ valeurs}{l’une des $\frac h2$ valeurs}{word printed twice}
\Mis{h29b}{f-29}{p.~29}{$2\mathrm{E}'$}{$2\mathrm{C}'$}{the relation below has $\mathrm{C}'$}
\Mis{h29c}{f-29}{p.~29}{$\alpha_{2n}$}{$\alpha_{2n-1}$}{there are $2n$ points, and the first is $\alpha_0$}
\Mis{h31a}{f-31}{p.~31}{ACHD}{ACHDA}{so in the last display; the cycle closes at A}
\Mis{h32a}{f-32}{p.~32}{l’équation}{l’équateur}{the case left aside a little above}
\Mis{h33a}{f-33}{p.~33}{axe}{angle}{Drach's no.~13, which gives the page as 31}
\Mis{h34a}{f-34}{p.~34}{coube}{courbe}{spelling}
\Mis{h37a}{f-37}{p.~37}{$\theta_2$}{$\theta'_2$}{two different polynomials, p.~36}
\Mis{h37b}{f-37}{p.~37}{$(\alpha'+\beta'\mu)(\lambda+\mu)$}{$(\alpha+\beta\mu)(\lambda+\mu)$}{only so does the simplified form follow}
\Mis{h37c}{f-37}{p.~37}{$\mu'$, $\mu$}{$\beta'$, $\beta$}{Drach's no.~14}
\Mis{h38a}{f-38}{p.~38}{quant}{quand}{spelling}
\Mis{h38b}{f-38}{p.~38}{$t=n$}{$t=\pi$}{the end of the arc}
\Mis{h43a}{f-43}{p.~43}{$\mathrm{F}=0$}{$\mathrm{F}=\mathrm{F}(x_0,y_0)$}{so in the paragraph before}
\Mis{h49a}{f-49}{p.~49}{ne passe pas}{ne passe}{after \emph{pour aucune valeur}: no characteristic in between passes through a saddle}
\Mis{h49b}{f-49}{p.~49}{\emph{fig.} 11}{\emph{fig.} 10}{the figure that follows}
\Mis{h51a}{f-51}{p.~51}{valeurs de $\gamma_0$}{valeurs $\gamma_0$}{Drach's no.~15}
\Mis{h57a}{f-57}{p.~57}{à l’extérieur de B}{à l’intérieur de B}{the proof needs the same position for A and B, as in the two other cases}
\Mis{h59a}{f-59}{p.~59}{CGBEAL}{CGBEALDFC}{so just above}
\Mis{h61a}{f-61}{p.~61}{$\varphi(t_0)$}{$\varphi_1(t_0)$}{the law of consequence just above is $t_1=\varphi_1(t_0)$}
\Mis{h62a}{f-62}{p.~62}{E et D}{B et D}{there is no E in fig.~21}
\Mis{h66a}{f-66}{p.~66}{NBN$'$B}{NBN$'$B$'$}{so in the figure}
\Mis{h69a}{f-69}{p.~69}{trait plein}{trait pointillé}{Drach's no.~16}
\Mis{h69b}{f-69}{p.~69}{$(x^2+y^2)(x^2+y^2-1)$}{$(x^2+y^2)(x^2+y^2-1)=0$}{the equation of a curve}
\Mis{h70a}{f-70}{p.~70}{$(x^2+y^2-2x-8$}{$(x^2+y^2-2x-8)$}{bracket}
\Mis{h75a}{f-75}{p.~75}{ques es}{que ses}{a displaced letter}
\Mis{h75c}{f-75}{p.~75}{$\mathrm{Y}\frac{d\mathrm{F}_1}{dx}$}{$\mathrm{Y}\frac{d\mathrm{F}_1}{dy}$}{Drach's no.~18}
\Mis{h75d}{f-75}{p.~75}{$\mathrm{F}_1=\mathrm{K}$}{$\mathrm{F}_1=\mathrm{K}_1$}{so in the rest of the paragraph}
\Mis{h77a}{f-77}{p.~77}{$\varphi(\rho)$}{$\varphi(\rho,\omega)$}{so in the differential equation above}
\Mis{h79a}{f-79}{p.~79}{$\xi_1$ et $\xi_1$}{$\xi_1$ et $\xi'_1$}{so in the next lines}
\Mis{h83a}{f-83}{p.~83}{où}{d’où}{the formula follows from the two before it}
\Mis{h92a}{f-92}{p.~92}{$h$ est commensurable avec $2\pi$}{$h$ est commensurable}{$\rho$ has the period $2\pi h$ in $\omega$}
\Mis{h92b}{f-92}{p.~92}{un temps}{au temps}{Drach's no.~20}
\Mis{h93a}{f-93}{p.~93}{$h$ est incommensurable avec $2\pi$}{$h$ est incommensurable}{$\rho$ has the period $\frac{\pi}{h}$ in $\omega$}
\Mis{h96a}{f-96}{p.~96}{$\alpha,\,0,\,\gamma$}{$\alpha,\,\gamma,\,0$}{the coefficients of the first equation (2)}
\Mis{h98a}{f-98}{p.~98}{$-\frac{d\rho}{d\omega}$}{$-\frac{d\varphi}{d\omega}$}{Drach's no.~21}
\Mis{h101a}{f-101}{p.~101}{$\frac{3\beta-\alpha}{2}$}{$\frac{3\beta-\alpha}{4}$}{calculated from $\mathrm{H}_4$ and $\mathrm{F}_4$ above; what follows needs only that it is not zero}
\Mis{h103a}{f-103}{p.~103}{$z'_q$}{$z_q$}{so on p.~102}
\Mis{h105a}{f-105}{p.~105}{voirque}{voir que}{space}
\Mis{h107a}{f-107}{p.~107}{$\frac{\mathrm{H}_n\omega^n}{n!}\cdots$}{$\frac{\mathrm{H}_n\omega^n}{n!}+\cdots$}{the plus sign is missing}
\Mis{h110a}{f-110}{p.~110}{$\mathrm{R}=\rho^2+\cdots$}{$\mathrm{R}=\mathrm{R}_2\rho^2+\cdots$}{coefficient missing}
\Mis{h110b}{f-110}{p.~110}{abolue}{absolue}{spelling}
\Mis{h112a}{f-112}{p.~112}{$y$ en $-y$, $x$ en $-x$}{$y$ en $-y$, sans changer $x$}{the two points are symmetric about the $x$-axis, as the next sentence says}
\Mis{h118a}{f-118}{p.~118}{$(1-z)^n\mathrm{F}_n$}{$(1-z)^{n-2}\mathrm{F}_n$}{the term $\mathrm{F}_k$ has the factor $z^{n-k}(1-z)^{k-2}$}
\Mis{h119a}{f-119}{p.~119}{chacun d’eux … rencontré}{chacune d’elles … rencontrée}{the regions are meant}
\Mis{h127a}{f-127}{p.~127}{$\mathrm{ABA}_1\mathrm{B}_1$}{$\mathrm{ABB}_1\mathrm{A}_1$}{order of the four points on the cycle}
\Mis{h149a}{f-149}{p.~149}{$h$}{$k$}{the numbers are $\nu(1),\ \ldots,\ \nu(k)$}
\Mis{h155a}{f-155}{p.~155}{$\mathrm{A}(0)\,\mathrm{A}(1)$}{$\mathrm{C}(0)\,\mathrm{C}(1)$}{the arcs $\mathrm{C}(0)\mathrm{C}(1),\ \ldots,\ \mathrm{C}(i)\mathrm{C}(0)$ are used next}
\Mis{h161a}{f-161}{p.~161}{3\textsuperscript{e}}{3\textsuperscript{o}}{third point of the list}
\Mis{h172a}{f-172}{p.~172}{$\mathrm{S}_1y$}{$\mathrm{S}_2y$}{$\mathrm{X}=\mathrm{S}_1x-\mathrm{X}'$, $\mathrm{Y}=\mathrm{S}_2y-\mathrm{Y}'$, pp.~170 and 171}
\Mis{h183a}{f-183}{p.~183}{eeux}{ceux}{spelling}
\Mis{h194a}{f-194}{p.~194}{ou enfin}{où enfin}{accent missing}
\Mis{h196a}{f-196}{p.~196}{$(q,p,r,s)$}{$(q,p,s,r)$}{so on p.~195}
\Mis{h199a}{f-199}{p.~199}{$>0$}{$<0$}{twice the sum just above}
\Mis{h200a}{f-200}{p.~200}{d’intégration $\varphi_1$}{d’intégration; $\varphi_1$}{semicolon missing}
\Mis{h201a}{f-201}{p.~201}{$\mathrm{A},\mathrm{A}'$}{$\mathrm{A},\theta$}{the letters of the formulas just above}
\Mis{h202a}{f-202}{p.~202}{aux points}{au point}{Drach's no.~23}
\Mis{h204a}{f-204}{p.~204}{K, K$'$}{K$'$, K}{K and K$'$ interchanged: on K, $x$ is multiplied by $\mathrm{S}_2<1$ at each turn}
\Mis{h205a}{f-205}{p.~205}{$(p-1)$\textsuperscript{ième}}{$(p-2)$\textsuperscript{ième}}{the first gives $\mathrm{F}_2$; so on p.~96}
\Mis{h205b}{f-205}{p.~205}{$x\psi-y\varphi$}{$y\varphi-x\psi$}{sign; the equations $\frac{d\xi}{dt}=\lambda'\eta$, $\frac{d\eta}{dt}=-\lambda'\xi$ then hold}
\Mis{h206a}{f-206}{p.~206}{(1)}{(4)}{the equations for the $\mathrm{F}_q$, p.~205}
\Mis{h208a}{f-208}{p.~208}{$t=0$, $t=2\pi$}{$t=2\pi$, $t=0$}{interchanged: the normal points outward, and the third integral has the minus sign}
\Mis{h211a}{f-211}{p.~211}{$\cos(m\omega+n\varphi)$, $\sin(m\omega+n\varphi$}{$\cos(p\omega+q\varphi)$, $\sin(p\omega+q\varphi)$}{the coefficients have the indices $p$, $q$}
\Mis{h214a}{f-214}{p.~214}{$+\frac{d\rho}{d\omega}\frac{d\omega}{dt}+\frac{d\rho}{d\varphi}\frac{d\varphi}{dt}$, $+\sum \mathrm{C}_{mn}$}{$-\frac{d\rho}{d\omega}\frac{d\omega}{dt}-\frac{d\rho}{d\varphi}\frac{d\varphi}{dt}$, $-\sum \mathrm{C}_{mn}$}{signs; with them the first line gives the second}
\Mis{h218a}{f-218}{p.~218}{$\mathrm{F}(t_0)$, $\mathrm{F}(t_0+k)$}{$\Phi(t_0)$, $\Phi(t_0+k)$}{as in the inequality above}
\Mis{h218b}{f-218}{p.~218}{F et $\mathrm{F}_0$}{$\mathrm{F}_0$ et $\mathrm{F}'_0$}{so in the formula below}
\Mis{h219a}{f-219}{p.~219}{$2\mu\pi_n$}{$2\pi\mu_n$}{lower limit; the left side has $\Phi(2\pi\mu_n)$}
\Mis{h219b}{f-219}{p.~219}{$\int_{2\pi\lambda}^{2\pi'}$}{$\int_{2\pi\lambda}^{2\pi\lambda'}$}{a letter is missing}
\Mis{h219c}{f-219}{p.~219}{$\mathrm{F}[(\varphi)]$}{$\mathrm{F}[\mathrm{R}(\varphi)]$}{a letter is missing}
\Mis{h219d}{f-219}{p.~219}{limites}{limite}{one point}
\Mis{h220a}{f-220}{p.~220}{$\mathrm{F}[\mathrm{B}(\varphi)]$}{$\mathrm{F}[\mathrm{R}(\varphi)]$}{a wrong letter}
\Mis{h223a}{f-223}{p.~223}{Fröbenius}{Frobenius}{the name of the mathematician}
\Mis{h223b}{f-223}{p.~223}{facon}{façon}{cedilla}
\Mis{h226a}{f-226}{p.~226}{p.~1--56}{p.~203--258}{the 56 pages of the journal; so in the note on p.~336}
\Mis{h226b}{f-226}{p.~226}{analognes}{analogues}{a turned letter}
\Mis{h228a}{f-228}{p.~228}{$|u-\alpha|<\varepsilon$, $|u-\beta|<\varepsilon_1$}{$|u-\alpha|>\varepsilon$, $|u-\beta|>\varepsilon_1$}{the condition of p.~227}
\Mis{h232a}{f-232}{p.~232}{$e^{ax}$}{$e^{\alpha x}$}{so in the next display}
\Mis{h235a}{f-235}{p.~235}{même}{mêmes}{spelling}
\Mis{h240a}{f-240}{p.~240}{$\frac{1}{x}$}{$\frac{1}{n}$}{the variable of this section is $n$}
\Mis{h241a}{f-241}{p.~241}{$u$}{$u_n$}{the index is missing}
\Mis{h248a}{f-248}{p.~248}{les $p$ intégrales}{les $n$ intégrales}{one $\mathrm{Y}_i$ for each root $a_1,\ \ldots,\ a_n$}
\Mis{h248b}{f-248}{p.~248}{$\mathrm{V}_iz_q$}{$\mathrm{V}_iz^q$}{exponent, as in (7)}
\Mis{h248c}{f-248}{p.~248}{$\frac{d^q\mathrm{T}_i}{dz^q}$}{$\frac{d^q\mathrm{T}_i}{dx^q}$}{$\mathrm{T}_i$ is a function of $x$}
\Mis{h250a}{f-250}{p.~250}{parlant}{partant}{a wrong letter}
\Mis{h253a}{f-253}{p.~253}{$+\infty$}{$-\infty$}{$\mathrm{U}_q$ completes $\mathrm{T}_q$ to the integral from $0$ to $-\infty$}
\Mis{h253b}{f-253}{p.~253}{$\mathrm{A}_1$}{$\mathrm{A}_q$}{coefficient of $\mathrm{T}_q$}
\Mis{h256b}{f-256}{p.~256}{$\pi-\alpha$}{$\pi-\lambda$}{the same line as under 1\textsuperscript{o}}
\Mis{h258a}{f-258}{p.~258}{sngulier}{singulier}{spelling}
\Mis{h262a}{f-262}{p.~262}{$y_i\mathrm{A}^i_{jp}$}{$y_j\mathrm{A}^i_{jp}$}{as the sum in (5) shows}
\Mis{h263a}{f-263}{p.~263}{$l_i$}{$b_i$}{$l_i$ is a contour; see p.~261 and fig.~1}
\Mis{h266c}{f-266}{p.~266}{$y^k$}{$z^k$}{an equation in $z$}
\Mis{h267a}{f-267}{p.~267}{$\lambda_i$}{$\mu_i$}{the exponents of the equation before}
\Mis{h272a}{f-272}{p.~272}{functioni}{funzioni}{the title of Pincherle's paper}
\Mis{h273a}{f-273}{p.~273}{qne}{que}{a turned letter}
\Mis{h273b}{f-273}{p.~273}{qne}{que}{a turned letter}
\Mis{h274a}{f-274}{p.~274}{adsolue}{absolue}{a wrong letter}
\Mis{h275a}{f-275}{p.~275}{$\xi|$}{$|\xi|$}{the first bar is missing}
\Mis{h276a}{f-276}{p.~276}{$|x+1[$}{$|x+1|$}{a bracket for a bar}
\Mis{h277a}{f-277}{p.~277}{ou}{on}{a turned letter}
\Mis{h277b}{f-277}{p.~277}{$\mathrm{A}_{1.2}$, $\mathrm{A}_{1.0}$}{$\mathrm{A}_{i.2}$, $\mathrm{A}_{i.0}$}{first index as in the other terms}
\Mis{h277c}{f-277}{p.~277}{$(n+k)_0$}{$(n+k)_q$}{every term of the bracket has the index $q$}
\Mis{h278a}{f-278}{p.~278}{$\mathrm{A}_{i,k}$}{$\mathrm{A}_{i,q}$}{as just above}
\Mis{h279a}{f-279}{p.~279}{$\frac{d^iy}{dx^i}$}{$\frac{d^iy}{dz^i}$}{the variable is $z$}
\Mis{h280a}{f-280}{p.~280}{$>$}{$<$}{the radius of convergence is then greater than $|\alpha|$}
\Mis{h281a}{f-281}{p.~281}{$\alpha$}{$\alpha'$}{Drach's no.~26}
\Mis{h286a}{f-286}{p.~286}{$\mathrm{P}'_{n+1}$}{$2\mathrm{P}'_n$}{expand (1\textsuperscript{\emph{bis}}) in powers of $n$}
\Mis{h286b}{f-286}{p.~286}{$\mathrm{Q}_{n+2}$}{$\mathrm{Q}'_{n+2}$}{the relation is for $\mathrm{Q}'$}
\Mis{h292a}{f-292}{p.~292}{$n$ premiers}{$n+1$ premiers}{so that $\Sigma_n$ ends with $\frac{\mathrm{B}_n}{x^n}$, like $\mathrm{S}_n$}
\Mis{h295a}{f-295}{p.~295}{$\mathrm{S}$}{$\mathrm{S}'$}{the series is called $\mathrm{S}'$ below}
\Mis{h299a}{f-299}{p.~299}{$\mathrm{A}_t$}{$\mathrm{A}_i$}{coefficient of $x^m$ in $\mathrm{P}_i$}
\Mis{h300a}{f-300}{p.~300}{$\frac{d^mv}{dx^m}$}{$\frac{d^mv}{dz^m}$}{the equation is in $z$}
\Mis{h301a}{f-301}{p.~301}{$z-\alpha_i$}{$z-a_i$}{series (4) is in powers of $z-a_i$}
\Mis{h305a}{f-305}{p.~305}{$e^{ax}$}{$e^{\alpha x}$}{a wrong letter}
\Mis{h308a}{f-308}{p.~308}{$x=\infty$}{$n=\infty$}{the limit is taken in $n$}
\Mis{h309a}{f-309}{p.~309}{$\mathrm{J}_1'''$}{$\mathrm{J}_i'''$}{index}
\Mis{h309b}{f-309}{p.~309}{$n$}{$m-1$}{as on pp.~304 and 312}
\Mis{h310a}{f-310}{p.~310}{$x^n$}{$x^{n+1}$}{compare the first terms}
\Mis{h313a}{f-313}{p.~313}{$\varphi$ et $\theta$}{$\psi$ et $\theta$}{the coefficients of the logarithms, p.~312}
\Mis{h313b}{f-313}{p.~313}{$\frac{d^2v}{dx^2}$}{$\frac{d^2v}{dz^2}$}{the equation is in $z$}
\Mis{h313c}{f-313}{p.~313}{$-\frac34$}{$-\frac32$}{roots of $r^2+3r+2-\beta=0$}
\Mis{h313d}{f-313}{p.~313}{$\frac{z-a}{z+a}$}{$\frac{z-\alpha}{z+\alpha}$}{the singular points are $\alpha$ and $-\alpha$}
\Mis{h316a}{f-316}{p.~316}{$cj$}{$cj^2$}{as in the next determinant}
\Mis{h316b}{f-316}{p.~316}{$a=c=1$}{$a=c'=1$}{from $a+c'=2$ and $a+c'j^2=1+j^2$}
\Mis{h317a}{f-317}{p.~317}{2\textsuperscript{o}}{3\textsuperscript{o}}{third of the three cases}
\Mis{h319a}{f-319}{p.~319}{$\mathrm{R}$}{$\mathrm{Q}$}{the coefficients of (2) are called $\mathrm{Q}$}
\Mis{h320a}{f-320}{p.~320}{$(2x)_{2q-p}$}{$(2x)^{2q-p}$}{exponent}
\Mis{h321a}{f-321}{p.~321}{$4t^3+6t$}{$4t^3-6t$}{one quarter of $\mathrm{R}_2=-16x^6+24x^2$, with $x^2=t$}
\Mis{h321b}{f-321}{p.~321}{équattion}{équation}{spelling}
\Mis{h321c}{f-321}{p.~321}{$dx_0$}{$dx^0$}{exponent}
\Mis{h322a}{f-322}{p.~322}{$\frac{d^\gamma y}{dx^\gamma}$}{$\frac{d^\gamma y_1}{dx^\gamma}$}{products of derivatives of $y$ and $y_1$}
\Mis{h323a}{f-323}{p.~323}{$yy'$}{$yy_1$}{by ($5''$)}
\Mis{h324a}{f-324}{p.~324}{$y_{n-1}$}{$y_{p-1}$}{$u$ has the $p$ factors $y,\ \ldots,\ y_{p-1}$}
\Mis{h325a}{f-325}{p.~325}{$\varphi(x)$}{$\varphi(-x)$}{$x$ is changed to $-x$}
\Mis{h329a}{f-329}{p.~329}{réprésente}{représente}{accent}
\Mis{h329b}{f-329}{p.~329}{$\Phi'_q$}{$\Phi_q$}{so on p.~326}
\Mis{h329c}{f-329}{p.~329}{$a\alpha_0$}{$2a\alpha_0$}{since $\frac{1}{y}\frac{dy}{dx}=2ax+b+\cdots$, p.~326}
\Mis{h329d}{f-329}{p.~329}{$\frac{dy_1}{dx}$}{$\frac{dy}{dx}y_1$}{the second relation}
\Mis{h329e}{f-329}{p.~329}{$ax+\frac{\beta_1}{\beta_0}+\frac{\beta_2}{\beta_0}x^{-1}$}{$2ax+\frac{\beta_1}{\alpha_0}+\frac{\beta_2}{\alpha_0}x^{-1}$}{divide by $\alpha_0x^\lambda e^{2ax^2}$}
\Mis{h330a}{f-330}{p.~330}{sêrie}{série}{accent}
\Mis{h330b}{f-330}{p.~330}{$\Sigma_1$}{$\Sigma_4$}{the series is called $\Sigma_4$ below}
\Mis{h356a}{f-356}{p.~356}{$(x-\gamma)^3$}{$(x-\gamma)^2$}{as on p.~354}
\Mis{h360a}{f-360}{p.~360}{$\nu^2-1$}{$\nu^2+1$}{half the coefficient of $\alpha\beta$, as in $\Lambda$}
\Mis{h366a}{f-366}{p.~366}{$\gamma_2$, $\gamma_3$}{$\gamma_2\gamma_3$}{the circle through two of the points}
\Mis{h377a}{f-377}{p.~377}{caractérijtique}{caractéristique}{a wrong letter, in Drach's list itself}
\Mis{h377b}{f-377}{p.~377}{31}{33}{the place stands on p.~33}
\Mis{h378a}{f-378}{p.~378}{ligue}{ligne}{a turned letter}
\Mis{h378c}{f-378}{p.~378}{213}{203}{formulas (3 \emph{bis}) stand on p.~203}
\Mis{h381a}{f-381}{p.~381}{\textsc{il}}{\textsc{xlix}}{the thesis begins on p.~\textsc{xlix}}
\Mis{h381b}{f-381}{p.~381}{14 fév.}{4 février}{heading on p.~87; the 14th was a Thursday}
\Mis{h381d}{f-381}{p.~381}{1883}{1885}{heading on p.~164}
\Mis{h381e}{f-381}{p.~381}{163}{164}{the paper begins on p.~164; so in the note on p.~216}
\Mis{h381f}{f-381}{p.~381}{9 mars}{5 mars}{heading on p.~223; the 9th was a Friday}
\Mis{h381g}{f-381}{p.~381}{222}{223}{the paper begins on p.~223; so in the note on p.~271}
\Mis{h381h}{f-381}{p.~381}{p.~1--56}{p.~203--258}{so in the note on p.~336}
\Mis{h381i}{f-381}{p.~381}{225}{226}{the paper begins on p.~226; so in the note on p.~300}
\Subhead{Remarks on the content}
\noindent These places stand unchanged in both texts, except those where words of the print are \Go{leftout}{left out}; there our own words say what they contain. A small dot in the text leads here.\par\medskip
\Rule
\Rem{h1040a}{f-XL}{p.~\textsc{xl}}{}{Equality has to be allowed: $\Sigma\alpha\le m$. The powers below are then at most $\frac{\alpha}{a}$, $\frac{\Sigma\alpha}{a}$ and $\frac{m}{a}$, as the statement on p.~\textsc{xxxix} has it.}
\Rem{h1046a}{f-XLVI}{p.~\textsc{xlvi}}{}{In equation (2) the letter $\alpha$ already stands for $\lambda-\frac{df}{dy}$; both meanings occur in what follows.}
\Rem{h1046b}{f-XLVI}{p.~\textsc{xlvi}}{}{The third line needs $t=\frac{x^\lambda-x}{1-\lambda}$, that is, $x^\lambda=x+(1-\lambda)t$ on p.~\textsc{xlv}: then $x\frac{dt}{dx}=\lambda t-x$, and for $\lambda=1$ this $t$ becomes $-x\mathrm{L}x$, as in the theorem.}
\Rem{h1047b}{f-XLVII}{p.~\textsc{xlvii}}{}{$x'$ and $t'$ are not defined. If they are the values of the variables in the new series, the quotient is right, and the sentence below should speak of the moduli of $x'$ and $t'$.}
\Rem{h10a}{f-10}{p.~10}{}{From here on $\omega_2$ is an end of an arc of the equator on which all the points $\omega_i$ lie; the third hypothesis provides such an arc.}
\Rem{h16a}{f-16}{p.~16}{}{So written, the two are not conjugate. In the integral the exponents matter only up to a common factor, and a conjugate pair $\delta-i\gamma$, $\delta+i\gamma$, multiplied by $i$, becomes the pair written here.}
\Rem{h24a}{f-24}{p.~24}{}{The edition of 1928 changed the wording here.}
\Rem{h34b}{f-34}{p.~34}{}{The edition of 1928 changed several signs here and on the next two pages.}
\Rem{h47a}{f-47}{p.~47}{}{These arcs are without contact. What is meant is that the characteristic meets one of them in more than one point.}
\Rem{h53a}{f-53}{p.~53}{}{Only the first example follows. The second is the curve CEFGHD of figure~15: there three branches from one saddle and three from another meet the arc without contact.}
\Rem{h68a}{f-68}{p.~68}{}{With $t=cz^2+\cdots$ the equation gives $2c=-4c+5$, so that $t=\frac56z^2+\cdots$ and not $-\frac52z^2+\cdots$. The characteristic then lies in the other quarter of the sphere, the second hypothesis is the right one, and figure~25 has to be changed to agree with it.}
\Rem{h70b}{f-70}{p.~70}{}{The terms of highest degree have here the form $x\mathrm{Z}$, $y\mathrm{Z}$, and the equator is then not a characteristic (p.~31): the characteristics cross it. The same holds in the fifth example and in the three examples of Chapter~IX.}
\Rem{h75b}{f-75}{p.~75}{}{The right condition for an isolated point of the curve of contacts at the origin is, with indices for derivatives, $[\mathrm{F}_{xy}(\mathrm{Y}_y-\mathrm{X}_x)+\mathrm{F}_{xx}\mathrm{X}_y-\mathrm{F}_{yy}\mathrm{Y}_x]^2+4(\mathrm{X}_x\mathrm{Y}_y-\mathrm{X}_y\mathrm{Y}_x)(\mathrm{F}_{xy}^2-\mathrm{F}_{xx}\mathrm{F}_{yy})<0$. Drach's no.~17 adds the second term; the first one has to be changed as well.}
\Rem{h82a}{f-82}{p.~82}{}{This holds when $t$ decreases: $\frac{d\rho}{dt}$ is $-2-2\cos\omega\le0$ on $\rho=1$ and $18-18\cos\omega\ge0$ on $\rho=3$.}
\Rem{h87a}{f-87}{p.~87}{}{This Note is printed on p.~159 of the present volume (Drach's no.~19).}
\Rem{h101b}{f-101}{p.~101}{}{The right $\mathrm{F}_6$ is in Drach's no.~22 (p.~378). By the definition used here his $\mathrm{H}_8$ has to change its sign, so that $\mathrm{C}_0=-\frac{9}{64}$. The origin is a focus all the same, but the trajectories leave it as $t$ grows.}
\Rem{h106a}{f-106}{p.~106}{}{Equation (5) has more than one solution $\zeta$. The statement holds for the one that is equal to $\rho$ when $\varphi=0$, and 1\textsuperscript{o} and 2\textsuperscript{o} are about this one.}
\Rem{h139a}{f-139}{p.~139}{}{Two limit cycles are enough, and the text uses it so: see the end of this page and p.~140.}
\Rem{h148a}{f-148}{p.~148}{}{On the next pages $\mu$ is the inverse of this number. From here to the formula for the limit on p.~149, read $\frac1\mu$ for $\mu$.}
\Rem{h203a}{f-203}{p.~203}{}{Drach's no.~24 (p.~378) puts $\mathrm{S}_1$ for $\mathrm{S}_2$ from here to the foot of the page and gives the proof in full.}
\Rem{h256a}{f-256}{p.~256}{}{The $a_i$ are the roots of equation (2); the root of the determining equation at $a_i$ that belongs to $v_i$ is $\mu_i$. Some words seem to have dropped out.}
\Rem{h266a}{f-266}{p.~266}{}{The points $\mathrm{E}$, $\mathrm{C}$ should lie on one parallel to the horizontal axis, and so should $\mathrm{D}$, $\mathrm{B}$, $\mathrm{A}$ (Drach's no.~25).}
\Rem{h266b}{f-266}{p.~266}{}{The number (2\textsuperscript{\emph{ter}}) stands twice on this page, for the case of growth and for that of decrease.}
\Rem{h286c}{f-286}{p.~286}{}{There is a factor $2$ too many in (1\textsuperscript{\emph{ter}}) and (1\textsuperscript{\emph{quater}}): the coefficient is $\sqrt{2n}\,ix$. Hence $\lim\beta_n=-\frac{ix}{\sqrt2}$ and $\lim\beta'_n=\frac{ix}{\sqrt2}$; the condition on p.~287 becomes: real part of $\bigl(\gamma\pm\frac{ix}{\sqrt2}\bigr)>0$, and the series converges for $(\text{imaginary part of }x)^2<2\gamma_0^2$. A calculation with $n=6000$ confirms it.}
\Rem{h290a}{f-290}{p.~290}{}{Stirling's series has only odd powers of $\frac1x$: the terms are $\pm\frac{\mathrm{B}_n}{2n(2n-1)}\frac{1}{x^{2n-1}}$. The value of $\mathrm{C}_2$ on p.~296 comes from the series as printed; the right one is $\mathrm{C}_2=\frac{\mathrm{B}_1^2}{8}=\frac{1}{288}$.}
\Rem{h336a}{f-336}{p.~336}{}{We leave out the lines that Drach took from N.-E. Nörlund’s remarks in \emph{Acta mathematica} 39, p.~58. Nörlund died in 1981, and his words are protected in the European Union until the end of 2051. They say that the Academy had asked, for its Grand Prize of 1880, for progress in some important point of the theory of linear differential equations in one independent variable; that the first part of Poincaré’s memoir was worked out in the two memoirs printed before this one; and that the second part, given here, grew out of his reading of the memoir by Fuchs, which had reached him at the beginning of May 1880. Drach gives June~1, 1880, as the day on which the Academy received the memoir, Nörlund May~28.}
\Rem{h365a}{f-365}{p.~365}{}{Probably side $\mathrm{A}$ is meant, as two lines below and on p.~364.}
\Rem{h378b}{f-378}{p.~378}{}{By the definition of $\mathrm{H}_8$ on p.~101 the signs of $\mathrm{H}_8$ and $\mathrm{C}_0$ are the opposite ones.}
\Rem{h381c}{f-381}{p.~381}{}{After this entry the contents leave out the Note \emph{Sur les points singuliers des équations différentielles}, p.~159.}
\clearpage\Drop{sources}{0}{Works cited in the glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 4}{Works cited in the glossary}
\noindent The numbers after a work lead back to the entries of the glossary that name it.\par\medskip
\GRef{1}{Édouard Goursat, \emph{A Course in Mathematical Analysis}, vol.~I, translated by Earle Raymond Hedrick. Boston: Ginn, 1904.\enspace{\sffamily\footnotesize \Go{g-10}{10}, \Go{g-47}{47}, \Go{g-49}{49}, \Go{g-55}{55}, \Go{g-66}{66}, \Go{g-80}{80}, \Go{g-81}{81}}}
\GRef{2}{Édouard Goursat, \emph{A Course in Mathematical Analysis}, vol.~II, part~I, translated by Earle Raymond Hedrick and Otto Dunkel. Boston: Ginn, 1916.\enspace{\sffamily\footnotesize \Go{g-1}{1}, \Go{g-54}{54}, \Go{g-74}{74}, \Go{g-80}{80}}}
\GRef{3}{Edmund Taylor Whittaker and George Neville Watson, \emph{A Course of Modern Analysis}, third edition. Cambridge: University Press, 1920.\enspace{\sffamily\footnotesize \Go{g-50}{50}, \Go{g-56}{56}, \Go{g-61}{61}, \Go{g-81}{81}}}
\GRef{4}{Andrew Russell Forsyth, \emph{Theory of Functions of a Complex Variable}. Cambridge: University Press, 1893.\enspace{\sffamily\footnotesize \Go{g-41}{41}, \Go{g-44}{44}, \Go{g-52}{52}, \Go{g-67}{67}, \Go{g-68}{68}, \Go{g-69}{69}, \Go{g-70}{70}, \Go{g-72}{72}, \Go{g-75}{75}}}
\GRef{5}{Andrew Russell Forsyth, \emph{Theory of Differential Equations}, part~II, \emph{Ordinary Equations, not Linear}, vol.~II. Cambridge: University Press, 1900.\enspace{\sffamily\footnotesize \Go{g-47}{47}, \Go{g-49}{49}, \Go{g-51}{51}}}
\GRef{6}{Andrew Russell Forsyth, \emph{Theory of Differential Equations}, part~II, \emph{Ordinary Equations, not Linear}, vol.~III. Cambridge: University Press, 1900.\enspace{\sffamily\footnotesize \Go{g-48}{48}}}
\GRef{7}{Andrew Russell Forsyth, \emph{Theory of Differential Equations}, part~III, \emph{Ordinary Linear Equations}, vol.~IV. Cambridge: University Press, 1902.\enspace{\sffamily\footnotesize \Go{g-50}{50}, \Go{g-52}{52}, \Go{g-56}{56}, \Go{g-57}{57}, \Go{g-58}{58}, \Go{g-59}{59}, \Go{g-67}{67}, \Go{g-68}{68}, \Go{g-70}{70}}}
\GRef{8}{Edward Lindsay Ince, \emph{Ordinary Differential Equations}. New York: Dover, 1944 (first published in London, 1927).\enspace{\sffamily\footnotesize \Go{g-1}{1}, \Go{g-2}{2}, \Go{g-3}{3}, \Go{g-4}{4}, \Go{g-47}{47}, \Go{g-48}{48}, \Go{g-49}{49}, \Go{g-50}{50}, \Go{g-56}{56}, \Go{g-58}{58}, \Go{g-59}{59}, \Go{g-60}{60}, \Go{g-61}{61}}}
\GRef{9}{A.~A.~Andronow and C.~E.~Chaikin, \emph{Theory of Oscillations}, English language edition edited under the direction of Solomon Lefschetz. Princeton: University Press, 1949.\enspace{\sffamily\footnotesize \Go{g-1}{1}, \Go{g-2}{2}, \Go{g-3}{3}, \Go{g-4}{4}, \Go{g-5}{5}, \Go{g-18}{18}, \Go{g-24}{24}, \Go{g-25}{25}, \Go{g-29}{29}, \Go{g-35}{35}, \Go{g-36}{36}}}
\GRef{10}{Nicolas Minorsky, \emph{Introduction to Non-Linear Mechanics}. Ann Arbor: J.~W.~Edwards, 1947.\enspace{\sffamily\footnotesize \Go{g-2}{2}, \Go{g-3}{3}, \Go{g-4}{4}, \Go{g-12}{12}, \Go{g-13}{13}, \Go{g-14}{14}, \Go{g-21}{21}, \Go{g-29}{29}, \Go{g-35}{35}}}
\GRef{11}{George David Birkhoff, \emph{Dynamical Systems}. New York: American Mathematical Society, 1927.\enspace{\sffamily\footnotesize \Go{g-36}{36}, \Go{g-43}{43}, \Go{g-45}{45}, \Go{g-46}{46}}}
\GRef{12}{Henri Poincaré, \emph{New Methods of Celestial Mechanics}, vol.~III, translated for NASA (Technical Translation F-452). Washington, 1967.\enspace{\sffamily\footnotesize \Go{g-13}{13}, \Go{g-27}{27}, \Go{g-36}{36}, \Go{g-37}{37}, \Go{g-38}{38}}}
\GRef{13}{Forest Ray Moulton, \emph{An Introduction to Celestial Mechanics}, second revised edition. New York: Macmillan, 1914.\enspace{\sffamily\footnotesize \Go{g-37}{37}, \Go{g-38}{38}}}
\GRef{14}{Henri Poincaré, \emph{The Foundations of Science}, translated by George Bruce Halsted. New York: The Science Press, 1921.\enspace{\sffamily\footnotesize \Go{g-46}{46}}}
\GRef{15}{Lester R.~Ford, \emph{An Introduction to the Theory of Automorphic Functions}. London: G.~Bell, 1915.\enspace{\sffamily\footnotesize \Go{g-15}{15}, \Go{g-42}{42}, \Go{g-67}{67}, \Go{g-69}{69}, \Go{g-71}{71}, \Go{g-72}{72}, \Go{g-73}{73}}}
\GRef{16}{James Harkness and Frank Morley, \emph{A Treatise on the Theory of Functions}. New York: Macmillan, 1893.\enspace{\sffamily\footnotesize \Go{g-41}{41}, \Go{g-44}{44}, \Go{g-52}{52}, \Go{g-54}{54}, \Go{g-74}{74}, \Go{g-75}{75}}}
\GRef{17}{Harris Hancock, \emph{Lectures on the Theory of Elliptic Functions}, vol.~I. New York: Wiley, 1910.\enspace{\sffamily\footnotesize \Go{g-54}{54}, \Go{g-66}{66}, \Go{g-74}{74}}}
\GRef{18}{Felix Klein, \emph{The Evanston Colloquium: Lectures on Mathematics}, reported by Alexander Ziwet. New York: Macmillan, 1894.\enspace{\sffamily\footnotesize \Go{g-45}{45}, \Go{g-75}{75}}}
\GRef{19}{C.~M.~Jessop, \emph{A Treatise on the Line Complex}. Cambridge: University Press, 1903.\enspace{\sffamily\footnotesize \Go{g-10}{10}}}
\GRef{20}{Oliver Dimon Kellogg, \emph{Foundations of Potential Theory}. Berlin: Springer, 1929.\enspace{\sffamily\footnotesize \Go{g-43}{43}}}
\clearpage\Drop{edition}{0}{Text, sources and credits}
\Banner{EDITORIAL APPENDIX \quad / \quad 5}{Text, sources and credits}
\noindent This is the first volume of the \emph{Œuvres de Henri Poincaré}, in French and in English. It came out in Paris with Gauthier-Villars in 1928, under the auspices of the Academy of Sciences; Paul Appell edited it with the help of Jules Drach. It holds Poincaré's papers on differential equations from 1878 to 1887, his thesis among them, an excerpt from a memoir of 1880 that was first printed in 1923, and his own account of this part of his work. Volume~II, with the papers on Fuchsian functions, had come out in 1916. It is not in this edition.\par

\Subhead{\AtKey{leftout}What is left out}
\noindent Two kinds of passages in the print are left out here, in both languages, because their words are or may be protected in the European Union.\par\smallskip
\noindent\hangindent=1.5em\hangafter=1 On \Go{e-f-336}{p.~336}, in the note with which Drach opens the memoir of 1880, the lines that repeat nearly word for word a note by Niels Erik Nörlund in \emph{Acta mathematica} 39 (1923), p.~58. Nörlund died in 1981. The sign $[\,\ldots\,]$ stands in their place.\par
\noindent\hangindent=1.5em\hangafter=1 Nine footnotes signed R.~G., on pp.~\Go{e-f-10}{10}, \Go{e-f-24}{24}, \Go{e-f-34}{34}, \Go{e-f-53}{53}, \Go{e-f-68}{68}, \Go{e-f-75}{75}, \Go{e-f-101}{101}, \Go{e-f-106}{106} and \Go{e-f-148}{148}. The volume does not say who this is, so we do not know when these words become free.\par\smallskip
\noindent What these passages say is told in our own words among the \Go{slip-h10a}{remarks}. Everything else that stands in the print is here.\par

\Subhead{The author}
\noindent Henri Poincaré was born in Nancy on 29~April 1854 and died in Paris on 17~July 1912. The first paper of this volume came out in 1878, the thesis in 1879, and the memoir on the curves from 1881 on. Paul Appell (1855--1930) and Jules Drach (1871--1949) were professors at the Paris Faculty of Sciences. Drach went over the manuscripts and the proofs and wrote the \Go{e-drach}{notes and errata} at the end. Pages 1 to 152 had been printed earlier, under the direction of Gaston Darboux (\Go{e-f-375}{p.~375}).\par

\Subhead{Earlier translations}
\noindent We know of no earlier English translation of these papers. The memoir on the curves was translated into Russian by E.~Leontovich and A.~Mayer, in a volume edited by A.~A.~Andronov (Moscow and Leningrad, 1947). The later history of the memoir of 1880 is told by Jeremy Gray and Scott Walter in their edition of its supplements, \href{https://henripoincarepapers.univ-nantes.fr/chp/text/hp1997ts.html}{\emph{Trois suppléments sur la découverte des fonctions fuchsiennes}} (1997).\par

\Subhead{Reading the text}
\noindent The \Go{list-1}{contents} give the page of every paper and chapter in both languages. The words at the head of a page open the same section in the other language. The numbers in the right margin are the page numbers of the print, and each opens the same page in the other language. In the translation the number stands beside the line in which the page begins, to within a few words. The \Go{symbols}{guide to the notation} explains Poincaré's signs, the \Go{glossary}{glossary} his words. The table of contents printed in the volume leaves out the note of p.~159 and has some wrong page numbers and dates; they are in the list of misprints.\par

\Subhead{The French text}
\noindent The text is an AI transcription. It was read against photographs of the print page by page, twice. Mistakes had been put into it on purpose, and the readers were not told; in the second reading they found 474 of 485. The doubtful places were decided on photographs of two copies. Every word was looked up in a French dictionary by a program. The text keeps the spelling, the punctuation and the misprints of the print. The \Go{misprints}{misprints}, 219 in all, are listed with their corrections. Those that Drach corrected himself, at the end of the volume, are marked with his name.\par

\Subhead{The English text}
\noindent The English text is an AI translation, made from the text of this edition. The model was told to imagine the author speaking today: every sentence translated in full and clear at the first reading, the author's images kept, the English as formal as the author meant to sound, and nothing added. The instructions in full are \href{https://github.com/KokunoYumeto/poincare-oeuvres-tome-1/blob/main/how_it_was_made.yaml}{on GitHub}. A program compared the formulas, page marks and notes with the original. The whole translation was then read beside the original, paragraph by paragraph, and corrected. Mistakes had been put in for this reading too: in the older parts, more than half of the volume, all 133 were found, and in the rest of this volume and three other books 58 of~60.\par

\Subhead{Transcription, translation and editing}
\begingroup\small
\noindent The front matter, pp.~I--CXXIX, 1--136 and 182--235 were transcribed by ChatGPT at reasoning effort ultra before 24~October 2026. OpenAI GPT-6.2 Sol at reasoning effort max transcribed pp.~137--181 and 236--382 on 27~December 2026, in thirteen parts, translated them and drew their figures; on the same day it made a new translation of the older parts. OpenAI GPT-6.3 Astra at reasoning effort max (Codex) put the parts together. Claude Sonnet 5.6 at effort medium read the transcription against the print, in 21 runs the first time and 20 the second, and Claude Opus 5.5 at effort high decided doubtful places. Claude Opus 5.5 at effort medium, in three runs, read the English of the newer parts beside the original, Claude Opus 5.6 at effort max that of the older parts.
The translator and the readers noted places where the book itself seemed wrong. Claude Opus 5.5 at effort high looked them up in the photographs, and other runs of Claude Opus 5.5 and 5.6 at effort high tried to refute each correction by calculation. Claude Opus 5.6 at effort max decided what remained, added the misprints it found itself, made the glossary, the guide to the notation and the remarks, and set the reader.\par\smallskip
\noindent Both readings used the photographs of the \href{https://archive.org/details/uvresdehenripoin01poin}{copy of the University of Connecticut} at the Internet Archive; for doubtful places those of the \href{https://gallica.bnf.fr/ark:/12148/bpt6k3371j}{Bibliothèque nationale de France} were used too. The pictures of Figures 1 to 32 come from the Connecticut copy. Nothing else of the photographs is reproduced. The editable source is \href{https://github.com/KokunoYumeto/poincare-oeuvres-tome-1}{on GitHub}.\par\smallskip
\noindent The text printed here is in the public domain in the European Union and in the United States. The project dedicates its rights in the transcription, translation, drawing, editing and typesetting to \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. The works cited in the glossary and in the notes keep their own terms. The edition is published for educational, non-profit purposes. If you hold rights in a part of it and object to its publication, please \href{https://github.com/KokunoYumeto/poincare-oeuvres-tome-1/issues}{open an issue on GitHub}, and we will take that part down.\par\endgroup

\end{document}